\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,mathrsfs,microtype,booktabs,enumitem,graphicx}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\dimen\footins=9.2in
\skip\footins=6pt plus 4pt minus 2pt
\hypersetup{
  pdftitle={Every Closed Riemannian 8-Manifold Contains Infinitely Many Minimal Hypersurfaces},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{openquestion}[theorem]{Open Question}
\theoremstyle{remark}

\numberwithin{equation}{section}
\makeatletter\renewcommand{\paragraph}{\@startsection{paragraph}{4}{0pt}{0.6\baselineskip}{-0.6em}{\normalfont\itshape}}\makeatother

\title[Infinitely Many Minimal Hypersurfaces in Dimension 8]{Every Closed Riemannian 8-Manifold Contains Infinitely Many Minimal Hypersurfaces}
\author{Dave Goel}

\begin{document}

\maketitle
\thispagestyle{empty}

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25647695}{December 26, 2026, 05:35 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/JBPDB.TGNMH}{mathpreprints.org/JBPDB.TGNMH}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
In 1982, Yau conjectured that every closed Riemannian $3$-manifold contains infinitely many minimal surfaces. Song proved the corresponding statement for minimal hypersurfaces in ambient dimensions $3$ to $7$ for every smooth metric. From dimension $8$ on, minimal hypersurfaces can develop singular points, and the existence of infinitely many minimal hypersurfaces was previously known only for $C^\infty$-generic metrics (Li in all dimensions $\ge 8$; Li and Wang in dimension $8$) or under curvature hypotheses such as positive Ricci curvature (Marques and Neves). We prove the conjecture in dimension $8$ for every smooth metric: every closed smooth Riemannian $8$-manifold contains infinitely many distinct connected closed locally stable (in small balls) minimal hypersurfaces, each smoothly embedded outside at most finitely many isolated singular points, with no orientability, curvature, or genericity assumption. Following Song's cylindrical-end contradiction strategy, we bypass the singular boundary of a minimal-boundary core from the inside via smooth forced mean curvature flow exhaustions, a conformal collar, a geodesic-distance avoidance principle, and a uniform cylindrical Weyl law.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/JBPDB.TGNMH}{mathpreprints.org/JBPDB.TGNMH} and \href{https://github.com/david44hello/paper_minimal_hypersurfaces_dimension_8/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-26, 05:35 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25647695}{doi:10.5281/zenodo.25647695} (latest \href{https://doi.org/10.5281/zenodo.25647694}{25647694}) \textperiodcentered{} \href{https://github.com/david44hello/paper_minimal_hypersurfaces_dimension_8/tree/v1}{GitHub v1}
\item \textbf{2026-12-26, 17:20 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25662775}{doi:10.5281/zenodo.25662775} \textperiodcentered{} \href{https://github.com/david44hello/paper_minimal_hypersurfaces_dimension_8/tree/v2}{GitHub v2}
\item \textbf{2027-01-02, 20:45 UTC} --- v3: \href{https://doi.org/10.5281/zenodo.25908091}{doi:10.5281/zenodo.25908091} (latest \href{https://doi.org/10.5281/zenodo.25647694}{25647694}) \textperiodcentered{} \href{https://github.com/david44hello/paper_minimal_hypersurfaces_dimension_8/tree/v3}{GitHub v3}
\end{itemize}}
\footnotetext[2]{\raggedright\urlstyle{same}Lean source link (when available): \url{https://github.com/david44hello/paper_minimal_hypersurfaces_dimension_8/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction}\label{sec:intro}

In Problem~88 of his 1982 \emph{Problem Section}~\cite[Problem~88]{Yau82}, S.-T.~Yau conjectured that every closed three-dimensional Riemannian manifold contains infinitely many distinct closed immersed minimal surfaces. Over the past decade, Almgren--Pitts min-max theory~\cite{Pit81} has driven dramatic progress toward the higher-dimensional generalization of Yau's conjecture: does every closed smooth Riemannian $(n+1)$-manifold $(M^{n+1}, g)$ ($n + 1 \ge 3$) contain infinitely many distinct closed minimal hypersurfaces with optimal regularity (smooth for $3 \le n + 1 \le 7$, and smoothly embedded outside a closed singular set of Hausdorff dimension at most $n - 7$ for $n + 1 \ge 8$)?

\begin{figure}[t!]
\centering
\includegraphics[width=\textwidth]{figures/fig1_yau_conjecture_landscape.pdf}
\caption{Resolution of Yau's conjecture across ambient dimensions $n+1 \ge 3$ and classes of Riemannian metrics. Each panel retains previously proved regimes in pale green and shades unresolved regimes in hatched gray. Panel~(a) shows the positive-Ricci and Frankel-property results of Marques--Neves~\cite{MN16, MN17}; (b)~adds the $C^\infty$-generic results of Irie--Marques--Neves~\cite{IMN18}, Li~\cite{Li23}, and Li--Wang~\cite{LW25}; (c)~adds Song's proof for every smooth metric below the Simons cone threshold~\cite{Son23}; and (d)~shows Theorem~\ref{thm:main}, which establishes infinitely many optimal-regularity locally stable minimal hypersurfaces for every smooth metric in dimension $n+1 = 8$ (complete smoothness remaining open; see Open Question~\ref{oq:smoothness}), leaving arbitrary smooth metrics open in dimensions $n+1 \ge 9$.}
\label{fig:landscape}
\end{figure}

\begin{figure}[t!]
\centering
\includegraphics[width=\textwidth]{figures/fig2_dim8_geometric_mechanism.pdf}
\caption{Geometric comparison of the cylindrical-end confinement strategy under the contradiction hypothesis~\eqref{eq:star}. \textbf{(a)}~In dimensions $3 \le n+1 \le 7$~\cite{Son23}, a smooth minimal boundary $\partial U$ admits a uniform contracting Fermi collar and free-boundary regularity~\cite{LZ21} applies; both break down at an isolated cone singularity $p \in \mathrm{Sing}(\partial \widehat{U})$ in dimension~$8$. \textbf{(b)}~In this paper, asymptotic limits of forced mean-convex mean curvature flows with $c_k \downarrow 0$ starting from a smooth prescribed-mean-curvature barrier $E_{c_0}$ exhaust $\mathrm{int}(\widehat{U})$ by smooth domains $U_k$. Near each $\partial U_k$, an exponential conformal collar $\tilde g_k = \phi_k^2 g$ and boundary elimination (Lemma~\ref{lem:bdry-elim}) confine the min-max varifolds $V_k^{(p)} \Subset \mathrm{int}(U_k)$, while geodesic-distance avoidance anchors every component of $V_k^{(p)}$ to $\overline{E_{c_0}}$ and rules out boundary collapse onto $\partial \widehat{U}$ as $k \to \infty$.}
\label{fig:mechanism}
\end{figure}

In dimensions $3 \le n + 1 \le 7$, where locally stable minimal hypersurfaces are smooth~\cite{SS81}, Yau's conjecture was established in stages. First, Marques--Neves~\cite{MN17} proved it for metrics with positive Ricci curvature, and more generally for metrics satisfying the Frankel property; they also extended this Frankel-property theorem to minimal hypersurfaces with optimal regularity in all higher dimensions~\cite{MN16}, \cite[Remark~1.6]{MN17}. Next, Irie--Marques--Neves~\cite{IMN18} (using the all-dimension Weyl law of Liokumovich--Marques--Neves~\cite{LMN18}) and Marques--Neves--Song~\cite{MNS19} established the conjecture for $C^\infty$-generic metrics, with density and equidistribution. Finally, Antoine Song~\cite{Son23} proved the conjecture for \emph{every} smooth Riemannian metric in dimensions $3 \le n + 1 \le 7$ (see also Zhou~\cite{Zho20} for the Multiplicity One Theorem for generic metrics).

In dimensions $n + 1 \ge 8$, the presence of minimal hypercone singularities (beginning with the Simons cone in $\mathbb{R}^8$~\cite{Sim68}) creates fundamental analytical obstructions. Using Almgren--Pitts $(2p+1)$-parameter realizations and Schoen--Simon--Wickramasekera compactness~\cite{SS81, Wic14}, Yangyang Li~\cite{Li23} adapted the Irie--Marques--Neves perturbation argument to prove the existence of infinitely many optimal-regularity minimal hypersurfaces for $C^\infty$-generic metrics in every dimension $n + 1 \ge 8$. In dimension $n + 1 = 8$, Yangyang Li and Zhihan Wang~\cite{LW25} further showed that for $C^\infty$-generic metrics the resulting minimal hypersurfaces are smooth, nondegenerate, and dense, and occur with multiplicity one. For \emph{arbitrary} smooth Riemannian metrics in dimension $n + 1 = 8$, without any genericity assumption, Yau's conjecture has remained open.

In this paper, we settle Yau's conjecture for every smooth Riemannian metric in dimension~$8$. By a \emph{closed minimal hypersurface} in $(M^8, g)$, we mean a compact set $\Sigma \subset M^8$ whose associated multiplicity-one $7$-varifold is integral and stationary for area and has no classical singularities; its \emph{singular set} consists of the points of $\Sigma$ near which $\Sigma$ is not a smoothly embedded hypersurface. We call $\Sigma$ \emph{locally stable} if every point of $M^8$ has a neighborhood in which the second variation of area is nonnegative for all variations compactly supported away from the singular set (Definition~\ref{def:lsmh} gives the precise formulation). This is a condition on small balls only, and $\Sigma$ need not be stable as a whole: every smooth closed embedded minimal hypersurface is locally stable.

\begin{theorem}[Yau's conjecture for every smooth metric in dimension~$8$]\label{thm:main}
Let $(M^8, g)$ be any closed smooth $8$-dimensional Riemannian manifold. Then $(M^8, g)$ contains infinitely many distinct connected closed locally stable minimal hypersurfaces, each of which has optimal regularity (smoothly embedded outside at most finitely many isolated singular points).
\end{theorem}

\subsection*{What Is Taken from Song's Proof, and What Is New}

The strategy is that of Song~\cite{Son23}, as summarized in Figures~\ref{fig:landscape} and~\ref{fig:mechanism}. From his paper we take the reduction to a core domain obtained by cutting along minimal hypersurfaces that are area-minimizing on at least one side, the manifold with cylindrical ends and its smooth compact approximations, the cylindrical Weyl law, and the final arithmetic lemma~\cite[Lemma~14]{Son23}.

Four new ingredients make this strategy work in the presence of singularities. First, we construct the core using sets of finite perimeter and establish a strong maximum principle for singular hypersurfaces with ordered constant mean curvatures (Section~\ref{sec:core} and Appendix~\ref{app:core}). Second, we exhaust the core from inside by smooth domains obtained from a forced mean curvature flow (Section~\ref{sec:mcf} and Appendices~\ref{app:mcf}--\ref{app:translators}). Third, we confine the min-max hypersurfaces without free-boundary regularity theory and prevent boundary concentration via a geodesic-distance avoidance principle (Section~\ref{sec:collar} and Appendix~\ref{app:collar}). Fourth, we prove a cylindrical Weyl law whose error term is independent of the exhaustion, together with a single-ball parity argument showing that one-sided limits have even multiplicity (Section~\ref{sec:contradiction} and Appendix~\ref{app:weyl}).

\subsection*{Outline of the Proof and Organization of the Paper}

In dimensions $3 \le n + 1 \le 7$, Song's proof~\cite{Son23} proceeds by contradiction. Assuming that $(M, g)$ contains only finitely many closed smooth minimal hypersurfaces, one cuts $M$ along stable minimal hypersurfaces to isolate a compact core $U$ that has minimal boundary, satisfies the Frankel property, and admits an area gap. One then perturbs $g$ in a smooth tubular collar of $\partial U$ to make the collar strictly contracting, glues straight cylindrical ends $\partial U \times [0, \infty)$ along $\partial U$, and uses Li--Zhou's free-boundary regularity theorem~\cite{LZ21} to realize the cylindrical $p$-widths $\omega_p(\mathcal{C}(U))$ by closed minimal hypersurfaces strictly inside $\mathrm{int}(U)$. The linear growth of these widths given by the cylindrical Weyl law then contradicts Song's arithmetic lemma~\cite[Lemma~14]{Son23}.

In dimension~$8$, four obstructions arise at successive stages of this argument:
\begin{enumerate}
\item \emph{Singular core boundaries:} A locally stable minimal hypersurface $\Sigma \subset (M^8, g)$ may have finitely many isolated singular points, so cutting along $\Sigma$ yields a singular boundary $\partial \widehat{U}$ that admits neither a smooth Fermi collar nor a contracting conformal deformation near $\mathrm{Sing}(\partial \widehat{U})$.
\item \emph{Jump-free smooth exhaustion:} To recover smooth contracting collars, we wish to exhaust $\mathrm{int}(\widehat{U})$ from within by smooth domains $U_k \Subset \mathrm{int}(\widehat{U})$ with constant outward mean curvature $H_g^{\mathrm{out}}(\partial U_k) \equiv c_k \downarrow 0$ and boundary areas approaching $\mathcal{H}^7_g(\partial \widehat{U})$. Global prescribed-mean-curvature minimizers can jump across interior barriers as $c \downarrow 0$, whereas forced mean curvature flows in dimension~$8$ could in principle form isolated singularities, multiplicity-$2$ sheets, or slits.
\item \emph{Confining min-max hypersurfaces without free-boundary regularity or boundary concentration:} Free-boundary regularity~\cite[Theorem~5.2]{LZ21} and Sharp's bounded-index compactness~\cite{Sha17} are established only in dimensions $3 \le n + 1 \le 7$. Moreover, even when each cylindrical width $\omega_p(\mathcal{C}(U_k), h_k)$ is realized by a stationary $7$-varifold $V_k^{(p)}$ inside $\mathrm{int}(U_k)$, the exhaustion limit $V_\infty^{(p)} = \lim_{k \to \infty} V_k^{(p)}$ could still lose mass onto the singular boundary $\partial \widehat{U}$.
\item \emph{Uniform cylindrical Weyl law and parity of one-sided limits:} Because the curvatures $\|A_g(\partial U_k)\|_{L^\infty}$ may blow up as $k \to \infty$, the error constant in the cylindrical Weyl law for $\mathcal{C}(U_k)$ must stay bounded independently of $k$. We also need a lower bound on the cylindrical $1$-width valid in all dimensions, together with a proof---without multi-component replacement theorems---that min-max exhaustion limits supported on one-sided hypersurfaces have even multiplicity.
\end{enumerate}

To keep the main narrative self-contained and transparent, Sections~\ref{sec:core}--\ref{sec:contradiction} present the full conceptual proof of Theorem~\ref{thm:main} together with every main theorem, proposition, and short geometric derivation, while the lengthier measure-theoretic, parabolic, and Almgren--Pitts technical proofs are collected in Appendices~\ref{app:core}--\ref{app:weyl}.

In Section~\ref{sec:core}, assuming that the collection $\mathcal{M}_{\mathrm{fin}} := \mathcal{M}_{\mathrm{loc}}(M^8, g)$ of connected closed locally stable minimal hypersurfaces is finite, we build the \emph{Singular Good Core} $\widehat{U}$ purely via sets of finite perimeter, establish its Singular Frankel Property and area gap (Proposition~\ref{prop:good-core}), and rule out $\partial \widehat{U} = \emptyset$ (Proposition~\ref{prop:nonempty-bdry}). A self-contained strong maximum principle for singular hypersurfaces with strictly ordered constant mean curvatures $c_1 < c_2$ (Lemma~\ref{lem:sing-smp}) then yields a smooth starting barrier $E_{c_0} \Subset \mathrm{int}(\widehat{U})$ of constant mean curvature $c_0$ together with smooth outer barriers $E_{c'}$ for arbitrarily small $c' \in (0, c_0)$ (Proposition~\ref{prop:pmc-barriers}).

In Section~\ref{sec:mcf}, we evolve $\partial E_{c_0}$ outward by forced mean-convex mean curvature flow with normal speed $v_{\mathrm{out}} = H_g^{\mathrm{out}} - c$ ($0 < c < c_0$). Combining Ilmanen's elliptic regularization in a $9$-dimensional cylinder, a two-sheet separation lemma built from a capped half-torus barrier and parabolic $\varepsilon$-regularity, and a Simons--Kato smoothness lemma for complete stable hypersurfaces lying on one side of a cone in $\mathbb{R}^8$ (Appendices~\ref{app:mcf} and~\ref{app:translators}), we show that for all but countably many $c \in (0, c_0)$ the asymptotic limit $\partial \Omega_\infty^{(c)}$ is smooth, has multiplicity one, and contains no slits, producing the smooth exhaustion $U_k \uparrow \mathrm{int}(\widehat{U})$ of Theorem~\ref{thm:mcf-exhaustion}.

In Section~\ref{sec:collar}, we construct an explicit exponential conformal metric $\tilde g_k = \phi_k(t)^2 g$ in a collar of signed distance $t$ from $\Sigma^{(k)} = \partial U_k$ that makes $\Sigma^{(k)}$ minimal with a strictly contracting collar, while ensuring that every $\tilde g_k$-stationary varifold satisfies the exact $g$-mean curvature bound $|\vec{H}_g| \le c_k - \eta_k < c_k$ independently of $\|A_g(\Sigma^{(k)})\|_{L^\infty}$ (Proposition~\ref{prop:conformal} and Lemma~\ref{lem:g-first-var}). Bypassing low-dimensional free-boundary regularity via all-dimension relative mod-$2$ selection and boundary elimination (Appendix~\ref{app:collar}), we realize each cylindrical width inside $\mathrm{int}(U_k)$ (Theorem~\ref{thm:confined-minmax}). A viscosity avoidance principle for the geodesic distance (Lemma~\ref{lem:avoidance}) then forces every component of $V_k^{(p)}$ to meet $\overline{E_{c_0}}$, ruling out boundary concentration as $k \to \infty$ (Theorem~\ref{thm:exhaust-limit}).

In Section~\ref{sec:contradiction}, we establish a cylindrical Weyl law with an error constant independent of $k$ (Lemma~\ref{lem:Amax-bounds} and Proposition~\ref{prop:unif-weyl}), prove even multiplicity for one-sided exhaustion limits via single-ball mod-$2$ replacement and White's flat-chain convergence theorem (Proposition~\ref{prop:even-mult}, with full details in Appendix~\ref{app:weyl}), and apply Song's arithmetic lemma~\cite[Lemma~14]{Son23} to complete the proof of Theorem~\ref{thm:main}. Section~\ref{sec:discussion} discusses the remaining case $n + 1 \ge 9$ and states several open problems and conjectures. On a first reading, one may follow Sections~\ref{sec:core}--\ref{sec:contradiction} directly and consult Appendices~\ref{app:core}--\ref{app:weyl} as needed for the technical proofs.
\section{The Singular Good Core, Singular Frankel Property, and Smooth PMC Barriers}\label{sec:core}

To prove Theorem~\ref{thm:main}, it suffices to treat a single connected component of $(M^8, g)$; accordingly, we assume throughout Sections~\ref{sec:core}--\ref{sec:contradiction} that $(M^8, g)$ is a connected closed smooth Riemannian $8$-manifold. Following Schoen--Simon~\cite{SS81} and Wickramasekera~\cite{Wic14}, we work with locally stable stationary integral $7$-varifolds having no classical singularities.

\subsection{Locally Stable Minimal Hypersurfaces and Structural Decomposition}\label{subsec:lsmh}

For any stationary integral $7$-varifold $V$ in a smooth Riemannian $8$-manifold $(N^8, g)$, we denote by $\mathrm{Reg}(V)$ the set of points $x \in \mathrm{spt}\|V\|$ admitting a neighborhood $U \ni x$ in which $\mathrm{spt}\|V\| \cap U$ is a smoothly embedded $7$-submanifold, and set $\mathrm{Sing}(V) := \mathrm{spt}\|V\| \setminus \mathrm{Reg}(V)$. Recall from Wickramasekera~\cite[Section~2 and Theorem~18.1]{Wic14} that $V$ has \emph{no classical singularities} (equivalently, satisfies the $\alpha$-Structural Hypothesis for some $\alpha \in (0, 1/2)$) if no singular point $p \in \mathrm{Sing}(V)$ admits an open neighborhood $U \ni p$ in which $V \llcorner U$ corresponds to a union of at least three embedded $C^{1,\alpha}$ hypersurfaces-with-boundary meeting only along their common $6$-dimensional $C^{1,\alpha}$ boundary submanifold $L \ni p$, with constant positive integer multiplicity on each constituent hypersurface-with-boundary; in particular, any $V$ with $\mathcal{H}^6(\mathrm{Sing}(V)) = 0$ has no classical singularities.

\begin{definition}[Locally stable minimal hypersurface]\label{def:lsmh}
Let $(N^8, g)$ be a smooth Riemannian $8$-manifold. A non-empty compact subset $\Sigma \subset N^8$ is called a \emph{(connected closed) locally stable minimal hypersurface} (abbreviated \emph{LSMH}) in $(N^8, g)$ if its associated multiplicity-one $7$-varifold $|\Sigma|$ is a nonzero stationary integral $7$-varifold in $(N^8, g)$ with $\mathrm{spt}\||\Sigma|\| = \Sigma$ and no classical singularities, $\Sigma$ is connected, and for every $p \in N^8$ there exists an open geodesic normal coordinate ball $U_p = B_{r_p}(p) \ni p$ (chosen small enough that $r_p < \frac{1}{4}\inf_{q \in \overline{B_{r_p}(p)}} \mathrm{inj}_g(q)$, so every open geodesic ball $B \subset U_p$ is itself a geodesic normal coordinate ball) in which $|\Sigma|$ is stable on $\mathrm{Reg}(|\Sigma|) \cap U_p$, meaning that the second variation of $7$-dimensional area along every compactly supported smooth ambient vector field $X \in C_c^\infty(U_p \setminus \mathrm{Sing}(|\Sigma|); TN^8)$ is nonnegative. Equivalently, denoting by $N(\mathrm{Reg}(|\Sigma|))$ the normal bundle of $\mathrm{Reg}(|\Sigma|)$ in $(N^8, g)$ and by $\nabla^\perp$ its induced normal connection, every compactly supported smooth normal section $Y \in \Gamma_c(\mathrm{Reg}(|\Sigma|) \cap U_p; N(\mathrm{Reg}(|\Sigma|)))$ satisfies the invariant stability inequality
\[
\int_{\mathrm{Reg}(|\Sigma|) \cap U_p} \Big(|\nabla^\perp Y|_g^2 - \big(|A_g|^2 + \mathrm{Ric}_g(\nu, \nu)\big)|Y|_g^2\Big)\, d\mathcal{H}^7_g \ge 0
\]
(where $\mathrm{Ric}_g(\nu, \nu)$ is independent of the local choice of unit normal $\pm\nu$, tangential components vanish in the second variation by stationarity, and any $Y \in \Gamma_c(\mathrm{Reg}(|\Sigma|) \cap U_p; N(\mathrm{Reg}(|\Sigma|)))$ extends to an ambient vector field $X \in C_c^\infty(U_p \setminus \mathrm{Sing}(|\Sigma|); TN^8)$ via a normal tubular neighborhood of $\mathrm{spt}(Y)$ in $U_p \setminus \mathrm{Sing}(|\Sigma|)$). In particular, on \emph{every} open subset $W \subset \mathrm{Reg}(|\Sigma|) \cap U_p$ that admits a continuous unit normal $\nu$, substituting $Y = \varphi \nu$ yields the full scalar stability inequality $\int_W (|\nabla \varphi|_g^2 - (|A_g|^2 + \mathrm{Ric}_g(\nu, \nu))\varphi^2)\, d\mathcal{H}^7_g \ge 0$ for all $\varphi \in C_c^1(W)$. By Lemma~\ref{lem:local-twosided} below, on every geodesic normal coordinate ball $B \subset U_p$ (in particular, every open geodesic ball $B \subset U_p$, by our choice of $r_p$) satisfying $\mathcal{H}^6(\mathrm{Sing}(|\Sigma|) \cap B) = 0$ (in particular, whenever $\mathcal{H}^\gamma(\mathrm{Sing}(|\Sigma|) \cap B) = 0$ for all $\gamma > 0$), $\mathrm{Reg}(|\Sigma|) \cap B$ is globally two-sided in $B$, so normal-bundle stability on $U_p$ supplies the exact scalar stability hypothesis (${\mathcal S2}$)/(${\mathcal S^\star 2}$) of Wickramasekera's Riemannian regularity theorem~\cite[Section~3, Section~18, and Theorem~18.1]{Wic14} for both two-sided and one-sided hypersurfaces in arbitrary (possibly nonorientable) ambient $8$-manifolds (and, once $\mathcal{H}^5(\mathrm{Sing}(|\Sigma|)) = 0$ is established, also of Schoen--Simon~\cite[Theorem~4]{SS81}). Crucially, there is no circularity in invoking Lemma~\ref{lem:local-twosided} prior to~\cite[Theorem~18.1]{Wic14}: in~\cite[Section~3, Hypothesis~(${\mathcal S2}$); Section~18, Step~2(i)/(viii)]{Wic14}, scalar stability is required only conditionally on open balls $B \subset U_p$ that already satisfy $\mathcal{H}^\gamma(\mathrm{Sing}(|\Sigma|) \cap B) = 0$ for every $\gamma > 0$ (strictly stronger than $\mathcal{H}^6(\mathrm{Sing}(|\Sigma|) \cap B) = 0$ in dimension~$7$), because stability enters the proof of~\cite[Theorem~18.1]{Wic14} solely via Schoen--Simon sheeting on regions where the induction hypothesis has already reduced the singular-set dimension. We write $\mathrm{Reg}(\Sigma) := \mathrm{Reg}(|\Sigma|)$ and $\mathrm{Sing}(\Sigma) := \mathrm{Sing}(|\Sigma|)$. We say that $\Sigma$ is \emph{two-sided} if $\mathrm{Reg}(\Sigma)$ admits a global smooth unit normal vector field in $(N^8, g)$, and \emph{one-sided} otherwise.
\end{definition}

Let $\mathcal{M}_{\mathrm{loc}}(M^8, g)$ denote the collection of all connected closed locally stable minimal hypersurfaces in $(M^8, g)$. Since every $\Sigma \in \mathcal{M}_{\mathrm{loc}}(M^8, g)$ satisfies the $\alpha$-structural hypothesis (no classical singularities) and local normal-bundle stability on geodesic normal coordinate balls $U_p$ (supplying Wickramasekera's scalar stability hypothesis (${\mathcal S2}$)/(${\mathcal S^\star 2}$) on every normal coordinate sub-ball $B \subset U_p$ with $\mathcal{H}^6$-null singular set by Lemma~\ref{lem:local-twosided}), Wickramasekera~\cite[Theorem~18.1]{Wic14} implies optimal regularity: in dimension $n = 7$, $\mathrm{Sing}(\Sigma)$ is discrete (and in particular $\mathcal{H}^5(\mathrm{Sing}(\Sigma)) = 0$, after which Schoen--Simon~\cite[Theorem~4]{SS81} also applies locally), hence finite by compactness of $\Sigma$ ($\#\mathrm{Sing}(\Sigma) < \infty$). In particular, if $\mathcal{M}_{\mathrm{loc}}(M^8, g)$ is infinite, then Theorem~\ref{thm:main} holds immediately. To prove Theorem~\ref{thm:main}, we therefore argue by contradiction and assume throughout Sections~\ref{sec:core}--\ref{sec:contradiction} that:
\begin{equation}\label{eq:star}
\mathcal{M}_{\mathrm{fin}} := \mathcal{M}_{\mathrm{loc}}(M^8, g) \quad \text{is finite.}
\tag{$\star$}
\end{equation}

We first record the exact structural decomposition of any locally stable stationary integral $7$-varifold with no classical singularities in an $8$-manifold.

\begin{proposition}[Structural decomposition]\label{prop:decomp}
Let $V$ be a nonzero stationary integral $7$-varifold in a smooth Riemannian $8$-manifold $(N^8, g)$ with compact support $\mathrm{spt}\|V\| \Subset N^8$, such that $V$ has no classical singularities (in particular, this holds whenever $\mathcal{H}^6(\mathrm{Sing}(V)) = 0$) and for every $p \in N^8$ there exists an open neighborhood $U_p \ni p$ in which $V$ is stable on $\mathrm{Reg}(V) \cap U_p$. Then:
\begin{enumerate}
\item $\mathrm{Sing}(V)$ is a finite set, and $\mathrm{Reg}(V) = \mathrm{spt}\|V\| \setminus \mathrm{Sing}(V)$ has finitely many connected components $R_1, \dots, R_L$.
\item The closures $\Sigma_i := \overline{R_i}$ ($1 \le i \le L$) are pairwise disjoint ($\Sigma_i \cap \Sigma_j = \emptyset$ for $i \neq j$), and each $\Sigma_i$ is a connected closed locally stable minimal hypersurface in $(N^8, g)$ with $\mathrm{Reg}(\Sigma_i) = R_i$ and $\mathrm{Sing}(\Sigma_i) = \Sigma_i \cap \mathrm{Sing}(V)$.
\item There exist positive integers $m_1, \dots, m_L \in \mathbb{Z}_{\ge 1}$ such that
\[
V = \sum_{i=1}^L m_i |\Sigma_i|.
\]
\end{enumerate}
\end{proposition}

We prove Proposition~\ref{prop:decomp} in Appendix~\ref{app:core} using Lemma~\ref{lem:local-twosided}, Wickramasekera's regularity theorem~\cite[Theorem~18.1]{Wic14}, and Ilmanen's strong maximum principle~\cite{Ilm96}.

\subsection{Cutting Along Singular Hypersurfaces and BV Minimization}\label{subsec:bv-min}

Let $\mathcal{F} = \{\Sigma_1, \dots, \Sigma_r\} \subset \mathcal{M}_{\mathrm{fin}}$ be a (possibly empty) pairwise disjoint collection of connected closed locally stable minimal hypersurfaces in $(M^8, g)$, and let $W$ be a connected component of $M^8 \setminus \bigcup_{i=1}^r \Sigma_i$. Because each $\Sigma_i$ has only finitely many isolated singular points with connected smooth links in $S^7$, each singular point locally divides $M^8$ into two connected sides; completing $W$ in its intrinsic path metric yields a compact domain $\widehat{W}$ that embeds isometrically into an open smooth Riemannian $8$-manifold $(\widetilde{W}, g)$ with smooth exterior collars attached along each boundary component of $\partial \widehat{W}$ (Lemma~\ref{lem:collar-ext} in Appendix~\ref{app:core}).

Write $\partial \widehat{W} = \partial_+ \widehat{W} \sqcup \partial_- \widehat{W}$ as a partition of the boundary components of $\partial \widehat{W}$ (allowing $\partial_+ \widehat{W} = \emptyset$), and let $B^+, B^- \subset \widetilde{W} \setminus \widehat{W}$ denote the open exterior collars adjacent to $\partial_+ \widehat{W}$ and $\partial_- \widehat{W}$, so that $\widetilde{W} \setminus \widehat{W} = B^+ \sqcup B^-$. Homological perimeter minimizers in $\widehat{W}$ separate cleanly from $\partial \widehat{W}$, even across its isolated singular points.

\begin{lemma}[Unconstrained regularity and separation of BV minimizers against minimal boundaries]\label{lem:bv-sep}
Let $E_{\min} \subset \widetilde{W}$ be a Caccioppoli set (set of finite perimeter) minimizing $\mathrm{Per}_g(E; \widetilde{W})$ over the admissible class
\[
\mathcal{E}(\widehat{W}; \partial_+ \widehat{W}) := \{E \subset \widetilde{W} \text{ measurable} : B^+ \subset E \subset \widetilde{W} \setminus B^-\}.
\]
A minimizer exists by the direct method in $BV$, since $B^+ \in \mathcal{E}(\widehat{W}; \partial_+ \widehat{W})$ has finite perimeter $\mathcal{H}^7_g(\partial_+ \widehat{W}) < \infty$ and all competitors agree with $B^+$ outside the compact set $\widehat{W}$. Then the multiplicity-one integral $7$-varifold $V := |\partial^* E_{\min}|$ is a stationary, locally stable integral $7$-varifold in $(\widetilde{W}, g)$, and every connected component $\Sigma'$ of $\mathrm{spt}\|V\|$ is either:
\begin{itemize}
\item one of the boundary components $S_j \subset \partial \widehat{W}$, or
\item a closed connected two-sided locally stable minimal hypersurface contained strictly in $\mathrm{int}(\widehat{W})$ which is locally area-minimizing on both sides (i.e., there exists $\delta > 0$ with $N_\delta(\Sigma') \Subset \mathrm{int}(\widehat{W})$ such that $E_{\min} \cap N_\delta(\Sigma')$ minimizes $\mathrm{Per}_g(\cdot; N_\delta(\Sigma'))$ among all Caccioppoli sets agreeing with $E_{\min}$ outside $N_{\delta/2}(\Sigma')$).
\end{itemize}
\end{lemma}

We prove Lemma~\ref{lem:bv-sep} in Appendix~\ref{app:core} via local minimal-foliation calibration, BV submodularity, and Ilmanen's strong maximum principle~\cite{Ilm96}.

\subsection{Construction of the Singular Good Core, Singular Frankel Property, and Area Gap}\label{subsec:good-core}

We now replace Song's smooth-foliation Lemmas~11--13~\cite{Son23} with a pure BV construction in dimension~$8$.

\begin{definition}[Inward locally area-minimizing boundary]\label{def:inward-min}
Let $\widehat{W} \Subset (\widetilde{W}, g)$ be a compact domain obtained by cutting $(M^8, g)$ along finitely many pairwise disjoint elements of $\mathcal{M}_{\mathrm{fin}}$. A boundary component $S \subset \partial \widehat{W}$ is called \emph{inward locally area-minimizing in $\widehat{W}$} if there exists $\delta_S > 0$ (with $\overline{N_{\delta_S}(S)} \cap (\partial \widehat{W} \setminus S) = \emptyset$) such that for every Caccioppoli set $E \subset \widehat{W}$ with $\widehat{W} \setminus N_{\delta_S}(S) \subset E$, we have
\[
\mathrm{Per}_g(E; \widetilde{W}) \ge \mathrm{Per}_g(\widehat{W}; \widetilde{W}) \qquad \text{(equivalently, } \mathcal{H}^7_g(\partial^* E \cap \overline{N_{\delta_S}(S)}) \ge \mathcal{H}^7_g(S)\text{).}
\]
Similarly, a hypersurface $\Gamma \in \mathcal{M}_{\mathrm{fin}}$ contained in $\mathrm{int}(\widehat{W})$ is called \emph{locally area-minimizing on at least one side} if, after cutting $\widehat{W}$ along $\Gamma$, at least one of the resulting new boundary components coming from $\Gamma$ is inward locally area-minimizing in the cut manifold.
\end{definition}

Let $\mathcal{A}$ be the collection of all connected compact domains $\widehat{W}$ obtained by cutting $(M^8, g)$ along a (possibly empty) pairwise disjoint subset of $\mathcal{M}_{\mathrm{fin}}$ such that every boundary component of $\partial \widehat{W}$ is inward locally area-minimizing in $\widehat{W}$. Since $(M^8, g) \in \mathcal{A}$ (with $\partial M^8 = \emptyset$) and $\mathcal{M}_{\mathrm{fin}}$ is finite by~\eqref{eq:star}, there are only finitely many subsets $\mathcal{F} \subset \mathcal{M}_{\mathrm{fin}}$, and for each $\mathcal{F}$ the complement $M^8 \setminus \bigcup_{\Sigma \in \mathcal{F}} \Sigma$ has only finitely many connected components (by compactness of $M^8$ and local separation of each $\Sigma$ from Lemma~\ref{lem:collar-ext}(2)); hence $\mathcal{A}$ is nonempty and finite (up to isometry).

Choose $\widehat{U} \in \mathcal{A}$ minimizing the $8$-volume $\operatorname{Vol}_g(\widehat{U})$, and among all elements of $\mathcal{A}$ of minimal $8$-volume, maximizing the number of boundary components $\#\pi_0(\partial \widehat{U})$. We call $\widehat{U}$ the \emph{Singular Good Core}.

\begin{proposition}[Properties of the Singular Good Core $\widehat{U}$]\label{prop:good-core}
Assume~\eqref{eq:star}. Then the Singular Good Core $\widehat{U} \Subset (\widetilde{U}, g)$ satisfies:
\begin{enumerate}
\item \emph{(No locally area-minimizing interior hypersurface from either side)} No $\Gamma \in \mathcal{M}_{\mathrm{fin}}$ contained in $\mathrm{int}(\widehat{U})$ is locally area-minimizing on either side.
\item \emph{(Singular Frankel Property)} Any two elements $\Gamma_1, \Gamma_2 \in \mathcal{M}_{\mathrm{fin}}$ contained in $\mathrm{int}(\widehat{U})$ intersect ($\Gamma_1 \cap \Gamma_2 \neq \emptyset$).
\item \emph{(Singular Area Gap)} If $\partial \widehat{U} = S_1 \sqcup \dots \sqcup S_q \neq \emptyset$, then for every $\Gamma \in \mathcal{M}_{\mathrm{fin}}$ contained in $\mathrm{int}(\widehat{U})$:
\begin{itemize}
\item $\Gamma$ cannot be two-sided and non-separating in $\widehat{U}$;
\item if $\Gamma$ is two-sided and separating in $\widehat{U}$, then $\mathcal{H}^7_g(\Gamma) > \max_{1 \le j \le q} \mathcal{H}^7_g(S_j)$;
\item if $\Gamma$ is one-sided in $\widehat{U}$, then $2\mathcal{H}^7_g(\Gamma) > \max_{1 \le j \le q} \mathcal{H}^7_g(S_j)$.
\end{itemize}
\end{enumerate}
\end{proposition}

We prove Proposition~\ref{prop:good-core} in Appendix~\ref{app:core}: minimizing $8$-volume over inward locally area-minimizing cut domains rules out interior locally area-minimizing hypersurfaces, and applying Lemma~\ref{lem:bv-sep} to any putative pair of disjoint interior hypersurfaces or small-area competitor yields the Singular Frankel Property and the strict area gap.

\subsection{Ruling Out the Empty-Boundary Case \texorpdfstring{$\partial \widehat{U} = \emptyset$}{dU = empty}}\label{subsec:nonempty-bdry}

We next show that under~\eqref{eq:star}, the Singular Good Core must have non-empty boundary.

\begin{proposition}[Non-empty boundary of $\widehat{U}$]\label{prop:nonempty-bdry}
Assume~\eqref{eq:star}. Then $\partial \widehat{U} \neq \emptyset$.
\end{proposition}

We prove Proposition~\ref{prop:nonempty-bdry} in Appendix~\ref{app:core} by combining $(2p+1)$-parameter min-max realizations with singular Lusternik--Schnirelmann theory and the Gromov--Guth sublinear bound.

\subsection{Singular Comparison Principle and Smooth PMC Starting and Outer Barriers}\label{subsec:barriers}

Before constructing the smooth PMC starting barrier $E_{c_0}$ and outer barriers $E_{c'}$ inside $\mathrm{int}(\widehat{U})$, we prove a completely general, self-contained singular comparison principle for hypersurfaces with ordered constant mean curvatures in dimension~$8$. This lemma will be used both here (for $c_1 = 0 < c_2$) and in Section~\ref{sec:mcf} (for $0 < c_1 < c_2$ and $c_1 = -c < +c = c_2$).

Throughout this paper, for any smooth oriented $d$-dimensional hypersurface $S = \partial \Omega$ bounding an open domain $\Omega$ in a Riemannian $(d+1)$-manifold (with $d = 7$ in $(M^8, g)$ and $d = 8$ in the $9$-dimensional product cylinder $(\widehat{M}^8 \times \mathbb{R}, \hat g + dz^2)$ introduced in Section~\ref{sec:mcf}) with outward unit normal $\nu_{\mathrm{out}}$ (pointing out of $\Omega$) and inward unit normal $\nu_{\mathrm{in}} = -\nu_{\mathrm{out}}$, we use the mean curvature vector $\vec{H}_g(S) := \sum_{i=1}^d (\nabla^g_{e_i} e_i)^\perp$ and scalar outward mean curvature
\[
H_g^{\mathrm{out}}(S) := \langle \vec{H}_g(S), \nu_{\mathrm{out}} \rangle_g = -\langle \vec{H}_g(S), \nu_{\mathrm{in}} \rangle_g = \operatorname{div}_{S, g}(\nu_{\mathrm{in}}),
\]
so that the first variation of area under an outward displacement $f \nu_{\mathrm{out}}$ is $\delta_g \mathrm{Per}_g(\Omega)(f \nu_{\mathrm{out}}) = -\int_{\partial \Omega} H_g^{\mathrm{out}} f\, d\mathcal{H}^d_g$. For any real parameter $c \in \mathbb{R}$, any relatively compact open comparison region $W \Subset N$ in a Riemannian $(d+1)$-manifold $(N, g)$, and any locally finite-perimeter set $E \subset N$, we define the local prescribed-mean-curvature functional
\begin{equation}\label{eq:Fc}
\mathcal{F}_c(E; W) := \mathrm{Per}_g(E; W) + c \operatorname{Vol}_g(E \cap W),
\end{equation}
and write $\mathcal{F}_c(E) := \mathcal{F}_c(E; N) = \mathrm{Per}_g(E; N) + c \operatorname{Vol}_g(E)$ whenever both $\mathrm{Per}_g(E; N)$ and $\operatorname{Vol}_g(E)$ are finite (in particular on compact domains $N$ such as $\widehat{U}$). Under any smooth compactly supported outward variation $f \nu_{\mathrm{out}}$ of $\partial E$ supported in $W \Subset N$, its first variation is $\delta_g \mathcal{F}_c(E; W)(f \nu_{\mathrm{out}}) = \int_{\partial E \cap W} (c - H_g^{\mathrm{out}}) f\, d\mathcal{H}^d_g$, so critical points of $\mathcal{F}_c$ satisfy $H_g^{\mathrm{out}} \equiv c$.

\begin{lemma}[Singular strong maximum principle for $H_2 > H_1$ in dimension~$8$]\label{lem:sing-smp}
Let $(N^8, g)$ be a smooth Riemannian $8$-manifold, and let $\Omega_2 \subset \Omega_1 \subset N^8$ be open sets of locally finite perimeter whose boundaries $S_i = \partial \Omega_i$ ($i = 1, 2$) satisfy:
\begin{enumerate}
\item $V_i := |S_i| = |\partial^* \Omega_i|$ is a multiplicity-one integral $7$-varifold of locally finite mass in $(N^8, g)$ with $\mathrm{spt}\|V_i\| = S_i = \partial \Omega_i$, finite singular set $\mathrm{Sing}(S_i)$, constant outward mean curvature $H_g^{\mathrm{out}}(\mathrm{Reg}(S_i)) \equiv c_i$ ($c_1 < c_2$, $c_1, c_2 \in \mathbb{R}$), and global generalized first variation $\delta_g V_i(X) = -c_i \int_{\Omega_i} \operatorname{div}_g(X)\, dV_g$ for all $X \in C_c^\infty(N^8; TN^8)$ (equivalently, $\vec{H}_g(V_i) = c_i \nu_{\mathrm{out}, i}$ globally across $\mathrm{Sing}(S_i)$);
\item each $S_i$ is locally stable for the local functional $\mathcal{F}_{c_i}(\cdot; W)$ on $\mathrm{Reg}(S_i)$ (i.e., for every point of $\mathrm{Reg}(S_i)$ there exists a relatively compact open neighborhood $W \Subset N^8$ on which the second variation of $\mathcal{F}_{c_i}(\cdot; W)$ is nonnegative for all smooth variations compactly supported in $\mathrm{Reg}(S_i) \cap W$);
\item at every $p \in \mathrm{Sing}(S_i)$, every varifold tangent cone of $V_i$ at $p$ is a multiplicity-one regular (smooth away from $0$) stable minimal hypercone in $\mathbb{R}^8$.
\end{enumerate}
Then $S_1 \cap S_2 = \emptyset$.
\end{lemma}

We prove Lemma~\ref{lem:sing-smp} in Appendix~\ref{app:core} via doubling-scale blow-up at a touching singularity and an exact radial ODE analysis valid even at the borderline stability exponent $\mu_1 = -25/4$.

The next proposition supplies the two smooth prescribed-mean-curvature barriers driving the exhaustion: a fixed inner barrier $E_{c_0} \Subset \mathrm{int}(\widehat{U})$ that serves both as the initial hypersurface for the forced mean curvature flow of Section~\ref{sec:mcf} and as the geometric anchor for the avoidance principle of Section~\ref{sec:collar}, together with outer barriers $E_{c'}$ ($c' \downarrow 0$) controlling the limiting boundary area.

Let $\partial \widehat{U} = S_1 \sqcup \dots \sqcup S_q \neq \emptyset$ (Proposition~\ref{prop:nonempty-bdry}), ordered so that $\mathcal{H}^7_g(S_1) = \max_{1 \le j \le q} \mathcal{H}^7_g(S_j) > 0$. Let $\{\Gamma_1, \dots, \Gamma_R\} \subset \mathcal{M}_{\mathrm{fin}}$ be the (finite, possibly empty) collection of all connected closed LSMHs contained in $\mathrm{int}(\widehat{U})$. Set $K_{\mathrm{int}} := \bigcup_{i=1}^R \Gamma_i \Subset \mathrm{int}(\widehat{U})$ (with $K_{\mathrm{int}} = \emptyset$ if $R = 0$). Fix $\delta_0 > 0$ so small that:
\begin{enumerate}
\item $\widehat{U} \setminus N_{\delta_0}(\partial \widehat{U}) \neq \emptyset$, and the closed tubular neighborhoods $\overline{N_{\delta_0}(S_j)} \cap \widehat{U}$ ($1 \le j \le q$) are pairwise disjoint and disjoint from $K_{\mathrm{int}}$;
\item each $S_j$ ($1 \le j \le q$) is inward locally area-minimizing in $N_{\delta_0}(S_j) \cap \widehat{U}$;
\item let $K_0 \Subset \mathrm{int}(\widehat{U})$ be a compact \emph{connected} domain containing $\widehat{U} \setminus N_{\delta_0/2}(\partial \widehat{U})$ (constructed directly by covering the compact set $\widehat{U} \setminus N_{\delta_0/2}(\partial \widehat{U}) \Subset \mathrm{int}(\widehat{U})$ with finitely many open geodesic balls compactly contained in $\mathrm{int}(\widehat{U})$, joining their centers by finitely many compact smooth paths in the connected open manifold $\mathrm{int}(\widehat{U})$, and taking the closure of a small connected open neighborhood of their union in $\mathrm{int}(\widehat{U})$), and set $\eta_0 := \operatorname{dist}_g(K_0, \partial \widehat{U}) \in (0, \delta_0/2]$.
\end{enumerate}
If $R \ge 1$, fix $\varepsilon_0 > 0$ small enough (using Proposition~\ref{prop:good-core}(3)) that for every $i \in \{1, \dots, R\}$:
\begin{equation}\label{eq:gap}
\begin{cases}
\mathcal{H}^7_g(\Gamma_i) > \mathcal{H}^7_g(S_1) + 4\varepsilon_0 & \text{if } \Gamma_i \text{ is two-sided}, \\[4pt]
2\mathcal{H}^7_g(\Gamma_i) > \mathcal{H}^7_g(S_1) + 4\varepsilon_0 & \text{if } \Gamma_i \text{ is one-sided}.
\end{cases}
\tag{$\dagger$}
\end{equation}
(If $R = 0$, set $\varepsilon_0 := 1$.) Note that $K_{\mathrm{int}} \Subset \mathrm{int}(K_0) \subset K_0 \Subset \mathrm{int}(\widehat{U})$.

For each $c > 0$, consider the prescribed-mean-curvature functional $\mathcal{F}_c(E) = \mathrm{Per}_g(E; \widetilde{U}) + c \operatorname{Vol}_g(E)$ from~\eqref{eq:Fc}
over all Caccioppoli sets $K_0 \subset E \subset \widehat{U}$. Under an outward normal variation $f \nu_{\mathrm{out}}$, $\delta \mathcal{F}_c(E)(f \nu_{\mathrm{out}}) = \int_{\partial E} (c - H_g^{\mathrm{out}}(\partial E)) f\, d\mathcal{H}^7_g$, so critical points satisfy $H_g^{\mathrm{out}}(\partial E) \equiv c > 0$.

\begin{proposition}[Smooth PMC starting barrier $E_{c_0}$ and dense smooth outer barriers $E_{c'}$]\label{prop:pmc-barriers}
There exists $c_{\max} > 0$ such that for all but at most countably many $c \in (0, c_{\max}]$, there exists a connected open domain $E_c$ with completely smooth boundary $\partial E_c$ such that:
\begin{enumerate}
\item $K_0 \Subset E_c \Subset \mathrm{int}(\widehat{U})$ (in particular, $\partial E_c \subset \bigsqcup_{j=1}^q (N_{\delta_0/2}(S_j) \cap \mathrm{int}(\widehat{U}))$);
\item $H_g^{\mathrm{out}}(\partial E_c) \equiv c > 0$ everywhere on $\partial E_c$;
\item for every $j \in \{1, \dots, q\}$,
\[
\mathcal{H}^7_g(S_j) \le \mathcal{H}^7_g(\partial E_c \cap N_{\delta_0/2}(S_j)) \le \mathcal{H}^7_g(S_j) + c \operatorname{Vol}_g(N_{\delta_0/2}(S_j) \cap \widehat{U});
\]
\item \emph{Strict nesting:} whenever $0 < c_1 < c_2 \le c_{\max}$ are both smooth values, $E_{c_2} \Subset E_{c_1}$.
\end{enumerate}
In particular, fixing one such smooth value $c_0 \in (0, c_{\max}]$ with $c_0 \operatorname{Vol}_g(\widehat{U}) < \varepsilon_0$ yields a connected smooth starting barrier $E_{c_0} \Subset \mathrm{int}(\widehat{U})$ satisfying $\mathcal{H}^7_g(\partial E_{c_0} \cap N_{\delta_0/2}(S_j)) \le \mathcal{H}^7_g(S_j) + \varepsilon_0$ for every $j = 1, \dots, q$, together with connected smooth outer barriers $E_{c'} \Subset \mathrm{int}(\widehat{U})$ ($E_{c_0} \Subset E_{c'}$) for arbitrarily small $c' \in (0, c_0)$ satisfying $\mathcal{H}^7_g(\partial E_{c'}) \to \mathcal{H}^7_g(\partial \widehat{U})$ as $c' \downarrow 0$.
\end{proposition}

We prove Proposition~\ref{prop:pmc-barriers} in Appendix~\ref{app:core} via $\mathcal{F}_c$-minimization, Lemma~\ref{lem:sing-smp}, and Hardt--Simon blow-up regularity~\cite{HS85}.

\section{Forced Mean-Convex Mean Curvature Flow Exhaustion in Dimension 8}\label{sec:mcf}

Continuing under the contradiction hypothesis~\eqref{eq:star} of Section~\ref{sec:core}, let $\widehat{U} \Subset (\widetilde{U}, g)$ be the Singular Good Core from Proposition~\ref{prop:good-core} with non-empty boundary $\partial \widehat{U} = S_1 \sqcup \dots \sqcup S_q$, and let $E_{c_0} \Subset \mathrm{int}(\widehat{U})$ be the smooth PMC starting barrier from Proposition~\ref{prop:pmc-barriers} (accompanied by smooth outer barriers $E_{c'}$ with $c' \downarrow 0$). Embedding a compact smooth neighborhood of $\widehat{U}$ in $(\widetilde{U}, g)$ isometrically into a closed smooth Riemannian $8$-manifold $(\widehat{M}^8, \hat g)$ (with $\hat g \equiv g$ on $\widehat{U}$), we avoid the jumps of global PMC minimizers by flowing $\partial E_{c_0}$ outward along forced mean curvature flow in $(\widehat{M}^8, \hat g)$, obtaining the following smooth, jump-free exhaustion theorem.

\begin{theorem}[Smooth jump-free forced-MCF exhaustion of $\widehat{U}$]\label{thm:mcf-exhaustion}
There exists a strictly decreasing sequence $c_k \downarrow 0$ in $(0, \min(c_0, 1))$ and smooth compact connected domains $U_k \Subset \mathrm{int}(\widehat{U})$ such that:
\begin{enumerate}
\item each $U_k$ has completely smooth boundary $\Sigma^{(k)} := \partial U_k$ with constant outward $g$-mean curvature $H_g^{\mathrm{out}}(\Sigma^{(k)}) \equiv c_k > 0$;
\item $E_{c_0} \Subset \mathrm{int}(U_k)$, $U_k \subset \mathrm{int}(U_{k+1}) \Subset \mathrm{int}(\widehat{U})$, and $\bigcup_{k=1}^\infty \mathrm{int}(U_k) = \mathrm{int}(\widehat{U})$, with $\mathcal{H}^7_g(\Sigma^{(k)}) \to \mathcal{H}^7_g(\partial \widehat{U})$ as $k \to \infty$;
\item for each $k$, the unique non-fattening open viscosity level-set solution $\{\Omega_t^{(c_k)}\}_{t \ge 0}$ of the outward forced mean curvature flow $v_{\mathrm{out}} = H_g^{\mathrm{out}} - c_k$ starting from $\Omega_0^{(c_k)} = E_{c_0}$ satisfies
\[
\begin{aligned}
&\overline{\Omega_{t_1}^{(c_k)}} \subset \Omega_{t_2}^{(c_k)} \quad (0 \le t_1 < t_2 < \infty), \qquad \text{and} \\
&\bigcup_{t \ge 0} \Omega_t^{(c_k)} = \mathrm{int}(U_k) \quad \text{(zero slits; hence $U_k = \overline{\bigcup_{t \ge 0} \Omega_t^{(c_k)}}$).}
\end{aligned}
\]
\end{enumerate}
\end{theorem}

We summarize the four main steps establishing Theorem~\ref{thm:mcf-exhaustion}; their full proofs appear in Appendices~\ref{app:mcf} and~\ref{app:translators}.

\begin{enumerate}
\item \emph{Forced level-set flow, elliptic regularization, and inward $\mathcal{F}_c$-minimality (Appendix~\ref{app:mcf}, Lemma~\ref{lem:forced-mcf}):} Starting from a fixed smooth defining function $u_0$ for $E_{c_0}$, we run the forced mean-convex level-set flow $v_{\mathrm{out}} = H_g^{\mathrm{out}} - c$ ($0 < c < c_0$) on $(\widehat{M}^8, \hat g)$ and set $\Omega_\infty^{(c)} := \bigcup_{t \ge 0} \Omega_t^{(c)} \Subset \mathrm{int}(\widehat{U})$. Using Ilmanen's elliptic regularization~\cite{Ilm94} in a weighted $BV_{\mathrm{loc}}$ class on $\widehat{M}^8 \times (0, \infty)$ together with an exact translator calibration and BV submodularity, we prove that $\Omega_t^{(c)}$ is strictly time-nested, non-fattening, and inward $\mathcal{F}_c$-minimizing for every $t \in [0, \infty]$, with unit-density Brakke flow $\mu_t^{(c)} = |\partial^* \Omega_t^{(c)}|$ at all continuity times.
\item \emph{Nine-dimensional translator compactness and uniform two-sheet separation (Appendices~\ref{app:mcf}--\ref{app:translators}, Lemmas~\ref{lem:inward-compact}, \ref{lem:translator-compact}, and~\ref{lem:two-sheet}):} Lifting to the translating forced Brakke flows $\Sigma_\varepsilon(t)$ in $\widehat{M}^8 \times \mathbb{R}$, we derive localized forced Huisken monotonicity and quantitative clearing-out, then prove White's Key Lemma in $\mathbb{R}^9$ and a uniform two-sheet separation theorem near multiplicity-$2$ planes $2|P_0|$ using a compactly capped $9$-dimensional half-torus barrier, equidistant medial-axis symmetry, and parabolic $\varepsilon$-regularity~\cite{KT14, TT16, Whi05}.
\item \emph{Optimal regularity, multiplicity one, and zero slits (Appendix~\ref{app:translators}, Lemma~\ref{lem:mcf-reg}):} Combining the two-sheet sheeting estimate with the $c > 0$ Hopf maximum principle and Lemma~\ref{lem:sing-smp} (applied to $c_1 = -c < c = c_2$) excludes both flat and non-flat multiplicity-$2$ tangent cones on the limit boundary $\Gamma^{(c)} := \partial \Omega_\infty^{(c)}$. Thus $\Gamma^{(c)}$ has optimal regularity (finitely many isolated singularities), exact multiplicity one, and zero slits: $\Omega_\infty^{(c)} = \mathrm{int}(\overline{\Omega_\infty^{(c)}})$.
\item \emph{One-sided cone smoothness and co-countable smoothness (Appendix~\ref{app:translators}, Lemmas~\ref{lem:one-sided-smooth} and~\ref{lem:generic-smooth}):} By a self-contained Simons--Kato argument in $\mathbb{R}^8$~\cite{SSY75, Sim68}, any complete stable minimal hypersurface lying on one side of a regular minimal hypercone must either coincide with the cone or be completely smooth. A monotonicity-and-blow-up comparison across the strictly nested family $\{\Gamma^{(c)}\}_{c \in (0, c_0)}$ then forces $\Gamma^{(c)}$ to be completely smooth outside an at most countable exceptional set $\mathcal{S} \subset (0, c_0)$, and shows that $\bigcup_{c \in (0, c_0) \setminus \mathcal{S}} \Omega_\infty^{(c)} = \mathrm{int}(\widehat{U})$.
\end{enumerate}

Assuming Lemmas~\ref{lem:forced-mcf}, \ref{lem:mcf-reg}, and~\ref{lem:generic-smooth} from Appendices~\ref{app:mcf} and~\ref{app:translators}, Theorem~\ref{thm:mcf-exhaustion} follows directly.

\begin{proof}[Proof of Theorem~\ref{thm:mcf-exhaustion}]
Choose any strictly decreasing sequence $c_k \downarrow 0$ in $(0, \min(c_0, 1)) \setminus \mathcal{S}$, and set $U_k := \overline{\Omega_\infty^{(c_k)}}$ with $\Sigma^{(k)} := \partial U_k$. Note that $\Omega_\infty^{(c_k)}$ (and hence $U_k$) is connected: by inward $\mathcal{F}_{c_k}$-minimality (Lemma~\ref{lem:forced-mcf}(3)) and connectedness of $E_{c_0}$ (Proposition~\ref{prop:pmc-barriers}), deleting any connected component of $\Omega_\infty^{(c_k)}$ disjoint from $E_{c_0}$ would strictly decrease $\mathcal{F}_{c_k}$. Property~(1) follows from Lemmas~\ref{lem:mcf-reg}(1) and~\ref{lem:generic-smooth}(2), Property~(3) from Lemmas~\ref{lem:forced-mcf}(1) and~\ref{lem:mcf-reg}(2), and the exhaustion $E_{c_0} \Subset \mathrm{int}(U_k)$, $U_k \subset \mathrm{int}(U_{k+1}) \Subset \mathrm{int}(\widehat{U})$, $\bigcup_{k=1}^\infty \mathrm{int}(U_k) = \mathrm{int}(\widehat{U})$ from Lemmas~\ref{lem:forced-mcf}(2) and~\ref{lem:generic-smooth}(1),(3).

It remains only to verify exact area convergence $\mathcal{H}^7_g(\Sigma^{(k)}) \to \mathcal{H}^7_g(\partial \widehat{U})$. Since each $S_j \subset \partial \widehat{U}$ is inward locally area-minimizing in $N_{\delta_0}(S_j) \cap \widehat{U}$ and $\Sigma^{(k)} \subset N_{\delta_0/2}(\partial \widehat{U}) \cap \widehat{U}$, we have $\liminf_{k \to \infty} \mathcal{H}^7_g(\Sigma^{(k)}) \ge \mathcal{H}^7_g(\partial \widehat{U})$. Conversely, fix any $\varepsilon > 0$ and use Proposition~\ref{prop:pmc-barriers} to pick a smooth outer barrier $E_{c'} \Subset \mathrm{int}(\widehat{U})$ with $c' \in (0, c_0)$ small enough that $\mathcal{H}^7_g(\partial E_{c'}) \le \mathcal{H}^7_g(\partial \widehat{U}) + \varepsilon$. Since $\overline{E_{c'}} \Subset \mathrm{int}(\widehat{U}) = \bigcup_{k=1}^\infty \mathrm{int}(U_k)$ is compact, for all sufficiently large $k$ we have $E_{c_0} \subset E_{c'} \Subset \mathrm{int}(U_k)$. Applying inward $\mathcal{F}_{c_k}$-minimality of $\Omega_\infty^{(c_k)} = \mathrm{int}(U_k)$ (Lemma~\ref{lem:forced-mcf}(3)) to the admissible competitor $E = E_{c'} \subset \mathrm{int}(U_k)$ yields
\[
\mathcal{H}^7_g(\Sigma^{(k)}) + c_k \operatorname{Vol}_g(U_k) \le \mathcal{H}^7_g(\partial E_{c'}) + c_k \operatorname{Vol}_g(E_{c'}) \le \mathcal{H}^7_g(\partial \widehat{U}) + \varepsilon + c_k \operatorname{Vol}_g(\widehat{U}).
\]
Letting $k \to \infty$ gives $\limsup_{k \to \infty} \mathcal{H}^7_g(\Sigma^{(k)}) \le \mathcal{H}^7_g(\partial \widehat{U}) + \varepsilon$. Since $\varepsilon > 0$ was arbitrary, $\lim_{k \to \infty} \mathcal{H}^7_g(\Sigma^{(k)}) = \mathcal{H}^7_g(\partial \widehat{U})$.
\end{proof}

\section{Exponential Conformal Collar Metric, Confined Min-Max in Dimension 8, and Geodesic-Distance Avoidance}\label{sec:collar}

Let $\widehat{U} \Subset (\widetilde{U}, g)$ be the Singular Good Core from Section~\ref{sec:core}, with non-empty boundary $\partial \widehat{U} = S_1 \sqcup \dots \sqcup S_q$, fixed smooth starting barrier $E_{c_0} \Subset \mathrm{int}(\widehat{U})$, and curvature bound $\Lambda_0 := \|\mathrm{Ric}_g\|_{L^\infty(\widehat{U})} + \|\mathrm{Rm}_g\|_{L^\infty(\widehat{U})}$. From Section~\ref{sec:mcf} (Theorem~\ref{thm:mcf-exhaustion}), we have a sequence of positive constants $c_k \downarrow 0$ ($0 < c_k < \min(c_0, 1)$) and smooth compact connected domains $U_k := \overline{\Omega_\infty^{(c_k)}} \Subset \mathrm{int}(\widehat{U})$ with smooth closed boundaries $\Sigma^{(k)} := \partial U_k$ satisfying:
\begin{enumerate}
\item[(E1)] \emph{Monotonic exhaustion:} $E_{c_0} \Subset \mathrm{int}(U_k)$, $U_k \subset \mathrm{int}(U_{k+1}) \Subset \mathrm{int}(\widehat{U})$ for all $k \ge 1$ (Theorem~\ref{thm:mcf-exhaustion}), and $\bigcup_{k=1}^\infty \mathrm{int}(U_k) = \mathrm{int}(\widehat{U})$.
\item[(E2)] \emph{Constant outward $g$-mean curvature:} $H_g^{\mathrm{out}}(\Sigma^{(k)}) \equiv c_k > 0$, with uniformly bounded area $\sup_k \mathcal{H}^7_g(\Sigma^{(k)}) < \infty$.
\item[(E3)] \emph{Jump-free forced MCF sweepout:} For each $k$, $\mathrm{int}(U_k) = \Omega_\infty^{(c_k)} = \bigcup_{t \ge 0} \Omega_t^{(c_k)}$, where $\Omega_t^{(c_k)} = \{x \in \widehat{M}^8 : u_{c_k}(x, t) > 0\} \Subset \mathrm{int}(\widehat{U})$ ($t \ge 0$) is the unique non-fattening open level-set viscosity solution of the outward forced mean-convex flow
\begin{equation}\label{eq:level-set}
\partial_t u = |\nabla_g u|_g \left(\operatorname{div}_g\!\left(\frac{\nabla_g u}{|\nabla_g u|_g}\right) - c_k\right), \qquad \Omega_0^{(c_k)} = E_{c_0},
\end{equation}
satisfying strict nesting $\overline{\Omega_{t_1}^{(c_k)}} \subset \Omega_{t_2}^{(c_k)} \subset \mathrm{int}(U_k)$ for all $0 \le t_1 < t_2 < \infty$.
\end{enumerate}

\subsection{Smooth Exponential Conformal Collar Metric \texorpdfstring{$\tilde g_k = \phi_k(t)^2 g$}{g\_k = phi\_k(t)\^{}2 g}}\label{subsec:conformal}

Fix $k \ge 1$. Throughout Section~\ref{sec:collar}, $|A_g|_g$ and $|\nabla_g^2 \phi|_g$ denote the Hilbert--Schmidt (Frobenius) norms of the second fundamental form and Hessian (so $|A_g|_g^2 = \operatorname{tr}(S_g^2)$ and $|\nabla_g^2 \phi|_g^2 = \operatorname{tr}((\nabla_g^2 \phi)^2)$). Let $C_k := \|A_g(\Sigma^{(k)})\|_{L^\infty(\Sigma^{(k)})}$, let $r_{\mathrm{inj}}^\perp(\Sigma^{(k)}) > 0$ be the normal injectivity radius of $\Sigma^{(k)}$ in $(U_k, g)$, and let
\[
\gamma_k : \Sigma^{(k)} \times [0, r_{\mathrm{inj}}^\perp(\Sigma^{(k)})) \hookrightarrow U_k, \qquad \gamma_k(x, t) := \exp_x^g(t \nu_{\mathrm{in}}(x)),
\]
be the inward Fermi coordinate chart, with parallel slices $\Sigma^{(k)}(t) := \gamma_k(\Sigma^{(k)} \times \{t\})$ and inward coordinate vector $\partial_t := (\gamma_k)_*(\frac{\partial}{\partial t}) = \nabla_g t$, where $t(y) := \operatorname{dist}_g(y, \Sigma^{(k)})$ on the collar.

Fix once and for all a smooth non-increasing cutoff function $\eta \in C^\infty([0, \infty))$ with $\eta \equiv 1$ on $[0, \frac{1}{2}]$ and $\eta \equiv 0$ on $[1, \infty)$, and define
\begin{equation}\label{eq:psi}
\psi(u) := (1 - u)\eta(u) \qquad (u \ge 0).
\end{equation}
Then $\psi \in C^\infty([0, \infty))$ satisfies $\psi(0) = 1$, $\psi(u) \equiv 0$ for all $u \ge 1$ (vanishing to infinite order at $u = 1$), $\psi'(u) = -\eta(u) + (1 - u)\eta'(u) \le 0$ for all $u \ge 0$, and $0 \le \psi(u) \le 1 - u$ for all $u \in [0, 1]$ (in particular, $\psi(u) < 1$ strictly for every $u > 0$).

Set $K_k := C_k + \sqrt{\Lambda_0} + 1$ and $M_k := 4 K_k^2 + \Lambda_0 + 1$, and choose the collar width
\begin{equation}\label{eq:tauk}
\tau_k := \min\!\left(\frac{1}{2} r_{\mathrm{inj}}^\perp(\Sigma^{(k)}),\; \frac{1}{8 K_k},\; \frac{c_k}{2 M_k},\; \frac{1}{2}\,\operatorname{dist}_g(\Sigma^{(k)}, \overline{E_{c_0}}),\; \frac{1}{k}\right) > 0.
\end{equation}
Define the smooth conformal factor $\phi_k \in C^\infty(U_k)$ and conformal metric $\tilde g_k \in C^\infty(U_k)$ by
\begin{equation}\label{eq:conformal-metric}
\phi_k(y) := \exp\!\left(-\frac{c_k}{7} \int_0^{t(y)} \psi\!\left(\frac{s}{\tau_k}\right) ds\right), \qquad \tilde g_k := \phi_k^2 g,
\end{equation}
where $\phi_k(y) \equiv \lambda_k := \exp\!\big(-\frac{c_k \tau_k}{7}\int_0^1 \psi(u)\, du\big)$ is constant on $U_k \setminus \gamma_k(\Sigma^{(k)} \times [0, \tau_k))$.

\begin{proposition}[Properties of the exponential conformal collar metric]\label{prop:conformal}
For every $k \ge 1$, the metric $\tilde g_k = \phi_k^2 g$ defined in~\eqref{eq:conformal-metric} satisfies:
\begin{enumerate}
\item \emph{Smoothness and interior constant scaling:} $\tilde g_k \in C^\infty(U_k)$ (and extends smoothly to an open neighborhood of $U_k$ in $\widetilde{U}$); on $U_k \setminus \gamma_k(\Sigma^{(k)} \times [0, \tau_k))$ (which contains $\overline{E_{c_0}}$ and, for large $k$, every fixed compact $K \Subset \mathrm{int}(\widehat{U})$), $\tilde g_k \equiv \lambda_k^2 g$ with
\[
1 - \frac{c_k \tau_k}{7} \le \exp\!\left(-\frac{c_k \tau_k}{7}\right) \le \lambda_k \le \phi_k \le 1.
\]
\item \emph{Exact minimal boundary:} $\Sigma^{(k)} = \partial U_k$ is a smooth closed minimal hypersurface in $(U_k, \tilde g_k)$, i.e., $H_{\tilde g_k}^{\mathrm{out}}(\Sigma^{(k)}) \equiv 0$.
\item \emph{Strictly contracting collar:} For every $t \in (0, \tau_k]$, the parallel slice $\Sigma^{(k)}(t)$ has strictly positive outward $\tilde g_k$-mean curvature (mean curvature vector pointing toward $\Sigma^{(k)}$):
\begin{equation}\label{eq:contracting}
H_{\tilde g_k}^{\mathrm{out}}(\Sigma^{(k)}(t)) \ge \frac{c_k}{2\tau_k} t > 0 \qquad \forall\, t \in (0, \tau_k].
\end{equation}
\item \emph{Uniform $C^1$ convergence to $g$ (independent of $C_k$ and $\tau_k$):} measuring $(0,2)$- and $(0,3)$-metric-tensor norms in the $g$-operator norm (as distinguished from the Hilbert--Schmidt norms used for $|A_g|_g$ and $|\nabla_g^2 \phi|_g$, so $\|g\|_{C^0(U_k, g)} = 1$ and $\|\nabla_g(\phi_k^2 g)\|_{C^0(U_k, g)} = \|\nabla_g(\phi_k^2)\|_{C^0(U_k, g)}$),
\begin{equation}\label{eq:c1-conv}
\|\tilde g_k - g\|_{C^0(U_k, g)} \le \frac{2}{7} c_k \tau_k, \qquad \|\nabla_g \tilde g_k\|_{C^0(U_k, g)} \le \frac{2}{7} c_k, \qquad \|\tilde g_k - g\|_{C^1(U_k, g)} \le c_k \xrightarrow{k\to\infty} 0.
\end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Since $\psi \equiv 0$ on $[1, \infty)$ to infinite order and $t \in C^\infty(\gamma_k(\Sigma^{(k)} \times [0, \tau_k]))$, $\phi_k$ is smooth on $U_k$ and identically equal to $\lambda_k$ outside $\gamma_k(\Sigma^{(k)} \times [0, \tau_k))$. The bounds on $\lambda_k$ and $\phi_k$ follow from $0 \le \int_0^1 \psi(u)\, du \le 1$ and $e^{-x} \ge 1 - x$.

(2)--(3) Let $S_t(v) := \nabla^g_v \partial_t$ be the shape operator of $\Sigma^{(k)}(t)$ with respect to $\partial_t = \nu_{\mathrm{in}}$. Along each unit-speed normal geodesic $\gamma(t) = \gamma_k(x, t)$, $S_t$ satisfies the Riccati equation $\nabla_{\partial_t} S_t + S_t^2 + R_g(\cdot, \partial_t)\partial_t = 0$. Measuring $|A_g(\Sigma^{(k)}(t))|_g := (\operatorname{tr}(S_t^2))^{1/2}$ in the Hilbert--Schmidt norm (so $\|S_t\|_{\mathrm{op}} \le |S_t|_{\mathrm{HS}} = y(t)$ and $|R_g(\cdot, \partial_t)\partial_t|_{\mathrm{HS}} \le \sqrt{7}\|\mathrm{Rm}_g\|_{L^\infty} \le \sqrt{7}\,\Lambda_0$), taking the Hilbert--Schmidt inner product with $S_t$ shows that $y(t) := |A_g(\Sigma^{(k)}(t))|_g$ obeys $y'(t) \le y(t)^2 + \sqrt{7}\,\Lambda_0$ with $y(0) \le C_k < K_k$. Comparing with the upper solution $y(t) \le 2 K_k$ (on which $y'(t) \le 4 K_k^2 + \sqrt{7}\,\Lambda_0 \le 7 K_k^2$, so $y(t) \le K_k + 7 K_k^2 \tau_k < 2 K_k$ since $\tau_k \le \frac{1}{8 K_k}$ by~\eqref{eq:tauk}) gives $|A_g(\Sigma^{(k)}(t))|_g \le 2 K_k$ for all $t \in [0, \tau_k]$. Taking the trace gives
\[
\frac{\partial}{\partial t} H_g^{\mathrm{out}}(\Sigma^{(k)}(t)) = -\operatorname{tr}(S_t^2) - \mathrm{Ric}_g(\partial_t, \partial_t) = -|A_g(\Sigma^{(k)}(t))|_g^2 - \mathrm{Ric}_g(\partial_t, \partial_t) \ge -4 K_k^2 - \Lambda_0 > -M_k,
\]
whence $H_g^{\mathrm{out}}(\Sigma^{(k)}(t)) \ge c_k - M_k t$ for all $t \in [0, \tau_k]$.

Under $\tilde g_k = \phi_k(t)^2 g$ in dimension $n + 1 = 8$ ($n = 7$), for any $g$-orthonormal tangent frame $\{e_1, \dots, e_7\}$ of $\Sigma^{(k)}(t)$, the vectors $\tilde e_i := \phi_k(t)^{-1} e_i$ and $\tilde\nu_{\mathrm{in}} := \phi_k(t)^{-1}\partial_t$ are $\tilde g_k$-orthonormal; by the Koszul formula for the conformal Levi-Civita connection $\tilde\nabla$ (recalled in Lemma~\ref{lem:g-first-var} below), $\tilde\nabla_{e_i}\partial_t = \nabla_{e_i}\partial_t + \partial_t(\ln\phi_k) e_i$ (as $e_i(\ln\phi_k) = 0$ and $g(e_i, \partial_t) = 0$), which yields the pointwise conformal mean curvature formula
\[
H_{\tilde g_k}^{\mathrm{out}}(\Sigma^{(k)}(t)) = \sum_{i=1}^7 \tilde g_k(\tilde\nabla_{\tilde e_i}\tilde\nu_{\mathrm{in}}, \tilde e_i) = \phi_k(t)^{-1}\!\left(H_g^{\mathrm{out}}(\Sigma^{(k)}(t)) + 7 \frac{\phi_k'(t)}{\phi_k(t)}\right).
\]
By~\eqref{eq:conformal-metric}, the logarithmic derivative is exact with no denominator drift:
\begin{equation}\label{eq:log-deriv}
7 \frac{\phi_k'(t)}{\phi_k(t)} = -c_k\, \psi\!\left(\frac{t}{\tau_k}\right) \qquad \forall\, t \ge 0.
\end{equation}
At $t = 0$, $\psi(0) = 1$ and $H_g^{\mathrm{out}}(\Sigma^{(k)}) \equiv c_k$, so $H_{\tilde g_k}^{\mathrm{out}}(\Sigma^{(k)}) \equiv 0$, proving (2). For $t \in (0, \tau_k]$, using $\psi(u) \le 1 - u$, $\phi_k(t) \in (0, 1]$, and $M_k \le \frac{c_k}{2\tau_k}$ from~\eqref{eq:tauk}:
\[
H_{\tilde g_k}^{\mathrm{out}}(\Sigma^{(k)}(t)) \ge \phi_k(t)^{-1}\!\left(c_k - M_k t - c_k\!\left(1 - \frac{t}{\tau_k}\right)\right) = \phi_k(t)^{-1}\!\left(\frac{c_k}{\tau_k} - M_k\right) t \ge \frac{c_k}{2\tau_k} t > 0,
\]
proving (3).

(4) Since $\tilde g_k - g = (\phi_k^2 - 1) g$ and $|\nabla_g t|_g = 1$ on the collar, we have $0 \le 1 - \phi_k^2 \le 1 - e^{-2c_k\tau_k/7} \le \frac{2}{7}c_k \tau_k$ and $|\nabla_g(\phi_k^2)|_g = 2\phi_k |\phi_k'| = \frac{2}{7} c_k \phi_k^2 \psi(t/\tau_k) \le \frac{2}{7} c_k$, which proves~\eqref{eq:c1-conv}.
\end{proof}

\begin{lemma}[Exact $g$-first variation identity and strict $g$-mean curvature bound]\label{lem:g-first-var}
Let $V$ be any nonzero (possibly singular) $7$-varifold in $(U_k, \tilde g_k)$ with compact support $\mathrm{spt}\|V\| \Subset \mathrm{int}(U_k)$ that is $\tilde g_k$-stationary in $\mathrm{int}(U_k)$, and let $W := \phi_k^{-7} V$ denote the associated $g$-varifold (with $dW^g(x, S) := \phi_k(x)^{-7} dV^{\tilde g_k}(x, S)$, extended by zero to $\widetilde{U}$). Then:
\begin{enumerate}
\item For every smooth vector field $Y \in C_c^\infty(\widetilde{U}; T\widetilde{U})$, the $g$-first variation of $W$ satisfies the exact identity
\begin{equation}\label{eq:g-first-var}
\delta_g W(Y) = -\int_{G_7(U_k)} g\!\left(\vec{H}_g(W)(x, S),\; Y(x)\right) dW^g(x, S),
\end{equation}
where
\begin{equation}\label{eq:g-mean-curv}
\vec{H}_g(W)(x, S) := 7\,(\nabla_g \ln \phi_k(x))^\perp = -c_k\, \psi\!\left(\frac{t(x)}{\tau_k}\right)(\partial_t)^\perp = +c_k\, \psi\!\left(\frac{t(x)}{\tau_k}\right)(\nu_{\mathrm{out}})^\perp
\end{equation}
(with $\nu_{\mathrm{out}} := -\partial_t$ on the collar $\gamma_k(\Sigma^{(k)} \times [0, \tau_k))$, $(\cdot)^\perp$ denoting $g$-orthogonal projection onto $S^\perp \subset T_x U_k$, and $\vec{H}_g(W) \equiv 0$ outside $\gamma_k(\Sigma^{(k)} \times [0, \tau_k))$; for a general varifold this is the $(x, S)$-dependent first-variation integrand, whose Grassmannian disintegration yields the generalized mean curvature vector, and for every integral $7$-varifold it coincides $W^g$-a.e.\ with the conventional generalized mean curvature vector $\vec{H}_g(W)(x)$).
\item Setting $t_{\min}(V) := \min_{x \in \mathrm{spt}\|V\|} \operatorname{dist}_g(x, \Sigma^{(k)}) > 0$ and
\begin{equation}\label{eq:etak}
\eta_k(V) := c_k \left(1 - \psi\!\left(\frac{t_{\min}(V)}{\tau_k}\right)\right) \ge c_k \min\!\left(\frac{t_{\min}(V)}{\tau_k},\; 1\right) > 0,
\end{equation}
we have the strict bound
\begin{equation}\label{eq:strict-H}
|\vec{H}_g(W)(x, S)|_g \le c_k - \eta_k(V) < c_k \qquad \text{for } W^g\text{-a.e. } (x, S),
\end{equation}
and consequently
\begin{equation}\label{eq:first-var-bound}
|\delta_g W(Y)| \le (c_k - \eta_k(V))\, \|Y\|_{L^\infty(\widetilde{U}, g)}\, \|W\|_g(\widetilde{U}) \qquad \forall\, Y \in C_c^\infty(\widetilde{U}; T\widetilde{U}).
\end{equation}
Moreover, at every regular point $x \in \mathrm{Reg}(V)$ (where $\mathrm{spt}\|V\|$ is locally a smooth $\tilde g_k$-minimal hypersurface $\Sigma_{\mathrm{loc}}$), its classical $g$-mean curvature vector $\vec{H}_g(\Sigma_{\mathrm{loc}})(x)$ equals~\eqref{eq:g-mean-curv} pointwise and satisfies $|\vec{H}_g(\Sigma_{\mathrm{loc}})(x)|_g \le c_k - \eta_k(V)$.
\end{enumerate}
\end{lemma}

\begin{proof}
For any $(x, S) \in G_7(U_k)$ and any $g$-orthonormal basis $\{e_1, \dots, e_7\}$ of $S$, the vectors $\tilde e_i := \phi_k(x)^{-1} e_i$ form a $\tilde g_k$-orthonormal basis of $S$. By the Koszul formula for the conformal Levi-Civita connection $\tilde\nabla$ of $\tilde g_k = \phi_k^2 g$,
\[
\tilde\nabla_{e_i} X = \nabla_{e_i} X + e_i(\ln \phi_k) X + X(\ln \phi_k) e_i - g(e_i, X)\nabla_g(\ln \phi_k),
\]
so for any $X \in C_c^\infty(\mathrm{int}(U_k); TU_k)$,
\[
\operatorname{div}_{S, \tilde g_k} X = \sum_{i=1}^7 \tilde g_k(\tilde\nabla_{\tilde e_i} X, \tilde e_i) = \sum_{i=1}^7 g(\tilde\nabla_{e_i} X, e_i) = \operatorname{div}_{S, g} X + 7\, g(\nabla_g \ln \phi_k, X),
\]
where the terms $\sum_{i=1}^7 [e_i(\ln\phi_k) g(X, e_i) - g(e_i, X) e_i(\ln\phi_k)]$ cancel identically.

Now let $Y \in C_c^\infty(\widetilde{U}; T\widetilde{U})$ be arbitrary. Since $\mathrm{spt}\|V\| \Subset \mathrm{int}(U_k)$ is compact, choose a smooth cutoff $\rho \in C_c^\infty(\mathrm{int}(U_k))$ with $\rho \equiv 1$ in a neighborhood of $\mathrm{spt}\|V\|$, and set $X := \phi_k^{-7} \rho Y \in C_c^\infty(\mathrm{int}(U_k); TU_k)$. On a neighborhood of $\mathrm{spt}\|V\|$ (where $\rho \equiv 1$), decomposing $\nabla_g \ln \phi_k = (\nabla_g \ln \phi_k)^S + (\nabla_g \ln \phi_k)^\perp$ gives
\begin{align*}
\phi_k^7\, \operatorname{div}_{S, \tilde g_k}(\phi_k^{-7} Y)
&= \phi_k^7 \left[\phi_k^{-7} \operatorname{div}_{S, g} Y - 7\phi_k^{-7} g\big((\nabla_g \ln\phi_k)^S, Y\big) + 7\phi_k^{-7} g(\nabla_g \ln\phi_k, Y)\right] \\
&= \operatorname{div}_{S, g} Y + 7\, g\big((\nabla_g \ln\phi_k)^\perp, Y\big).
\end{align*}
Since $dV^{\tilde g_k}(x, S) = \phi_k(x)^7\, dW^g(x, S)$ and $\delta_{\tilde g_k} V(X) = 0$ by $\tilde g_k$-stationarity of $V$ in $\mathrm{int}(U_k)$, integrating over $G_7(U_k)$ yields
\[
0 = \delta_{\tilde g_k} V(X) = \int_{G_7(U_k)} \left(\operatorname{div}_{S, g} Y + 7\, g\big((\nabla_g \ln\phi_k)^\perp, Y\big)\right) dW^g(x, S),
\]
which is precisely~\eqref{eq:g-first-var}--\eqref{eq:g-mean-curv} upon substituting $\nabla_g \ln\phi_k = -\frac{c_k}{7}\psi(t/\tau_k)\partial_t$ from~\eqref{eq:log-deriv}.

For (2), since $\mathrm{spt}\|V\| \Subset \mathrm{int}(U_k)$ is compact and disjoint from $\Sigma^{(k)}$, we have $t_{\min}(V) > 0$. Because $\psi$ is non-increasing with $\psi(u) \le (1 - u)_+$, every $x \in \mathrm{spt}\|V\|$ satisfies $\psi(t(x)/\tau_k) \le \psi(t_{\min}(V)/\tau_k) = 1 - \eta_k(V)/c_k$, and $|(\partial_t)^\perp|_g \le 1$, yielding~\eqref{eq:strict-H} and~\eqref{eq:first-var-bound}. The pointwise statement on $\mathrm{Reg}(V)$ follows immediately by testing~\eqref{eq:g-first-var} with compactly supported fields on $\mathrm{Reg}(V)$.
\end{proof}

\subsection{Confined Min-Max Minimal Hypersurfaces in Dimension 8}\label{subsec:confined-minmax}

For any compact smooth connected Riemannian $(n+1)$-manifold with boundary $(N^{n+1}, h)$ ($n \ge 2$), let $\mathcal{C}(N)$ denote the space of Caccioppoli sets in $N$, and let
\[
\mathcal{Z}_{n,\mathrm{rel}}^0(N, \partial N; \mathbb{Z}_2) := \big\{[\partial \Omega] \in \mathcal{Z}_{n,\mathrm{rel}}(N, \partial N; \mathbb{Z}_2) : \Omega \in \mathcal{C}(N)\big\}
\]
be the connected component of $0$ in the space of mod-$2$ relative $n$-cycles, equipped with the relative flat norm $\mathcal{F}_{\mathrm{rel}}$, the mass norm $\mathbf{M}$, and the varifold $\mathbf{F}$-metric~\cite[Section~2.2]{LMN18}, \cite[Section~2.3]{Son23}. As verified in Appendix~\ref{app:collar} (Lemma~\ref{lem:rel-selection}), every element $\tau \in \mathcal{Z}_{n,\mathrm{rel}}^0(N, \partial N; \mathbb{Z}_2)$ has a unique canonical representative $T = \partial \Omega \llcorner \mathrm{int}(N)$ with $\mathbf{M}(T) = \mathbf{M}(\tau)$ and $\|T\|(\partial N) = 0$, and the $p$-width $\omega_p(N, h)$ is defined over flat-continuous $p$-sweepouts $\Phi : X \to \mathcal{Z}_{n,\mathrm{rel}}^0(N, \partial N; \mathbb{Z}_2)$ with no concentration of mass satisfying $\Phi^*(\bar\lambda^p) \neq 0 \in H^p(X; \mathbb{Z}_2)$.

For each $k \ge 1$, let $(\mathcal{C}(U_k), h_k)$ be the complete non-compact manifold with cylindrical ends obtained by gluing $\Sigma^{(k)} \times [0, \infty)$ with product metric $(\tilde g_k)|_{\Sigma^{(k)}} \oplus ds^2 = g|_{\Sigma^{(k)}} \oplus ds^2$ onto $(U_k, \tilde g_k)$ along $\Sigma^{(k)}$, and set $\omega_p(\mathcal{C}(U_k), h_k) := \lim_{L \to \infty} \omega_p(\mathcal{C}_L(U_k), h_k)$ for the truncated cylinders $\mathcal{C}_L(U_k) := U_k \cup (\Sigma^{(k)} \times [0, L])$. Following Song~\cite[Section~3]{Son23}, we approximate $(\mathcal{C}(U_k), h_k)$ by compact smooth manifolds $(U_{k,\varepsilon}, h_{k,\varepsilon})$ ($\varepsilon \downarrow 0$) with strictly mean-convex outer boundaries and strictly contracting collars around $\Sigma^{(k)}$ (constructed explicitly in Appendix~\ref{app:collar}, proof of Theorem~\ref{thm:confined-minmax}).

To realize $\omega_p(\mathcal{C}(U_k), h_k)$ strictly inside $\mathrm{int}(U_k)$ in dimension~$8$ without invoking the $2 \le n \le 6$ free-boundary regularity theorem of Li--Zhou~\cite{LZ21}, we say that a stationary $7$-varifold $V$ in an open set $U$ satisfies \emph{Property~$(m)_{\mathrm{stab}}$} (resp.\ \emph{Property~$(m)_{\mathrm{AM}}$}) if for every point $x \in U$ and every admissible collection of $5^m$ concentric geodesic annuli in $U$ centered at $x$ with pairwise separated radii, $V$ is stable (resp.\ mod-$2$ $\mathcal{F}$-almost minimizing) in at least one annulus (see Appendices~\ref{app:core} and~\ref{app:collar} for the precise definitions). Combining relative mod-$2$ annular selection within $\mathcal{Z}_{n,\mathrm{rel}}^0$ (Lemma~\ref{lem:rel-selection}), local interior regularity and varying-metric compactness for mod-$2$ almost-minimizing stationary $7$-varifolds (Proposition~\ref{prop:local-am-reg} and Lemma~\ref{lem:stab-compactness}), and an all-dimension boundary elimination lemma (Lemma~\ref{lem:bdry-elim}) showing that any free-boundary almost-minimizing varifold vanishes on the strictly mean-convex outer boundary of $U_{k,\varepsilon}$ yields the following confined min-max realization.

\begin{theorem}[Confined min-max realization in dimension 8]\label{thm:confined-minmax}
For every $k \ge 1$ and $p \ge 1$, there exists a nontrivial $\tilde g_k$-stationary integral $7$-varifold $V_k^{(p)}$ in $(U_k, \tilde g_k)$ such that:
\begin{enumerate}
\item $\mathrm{spt}\|V_k^{(p)}\| \Subset \mathrm{int}(U_k)$ (strictly disjoint from $\Sigma^{(k)} = \partial U_k$);
\item $\|V_k^{(p)}\|_{\tilde g_k}(U_k) = \omega_p(\mathcal{C}(U_k), h_k)$;
\item $V_k^{(p)}$ has optimal regularity (in particular, $\mathrm{Sing}(V_k^{(p)})$ is finite) and satisfies Property $(2p+1)_{\mathrm{stab}}$ in $(\mathrm{int}(U_k), \tilde g_k)$;
\item $V_k^{(p)} = \lim_{m \to \infty} V_{k,\varepsilon_m}^{(p)}$ as varifolds in $(\mathrm{int}(U_k), \tilde g_k)$ along a sequence $\varepsilon_m \downarrow 0$ (where for every compact $K \Subset \mathrm{int}(U_k)$, $K \Subset \mathrm{int}(U_{k,\varepsilon_m})$ and $h_{k,\varepsilon_m} \equiv \tilde g_k$ on $K$ for all sufficiently large $m$), and each $V_{k,\varepsilon_m}^{(p)} \Subset \mathrm{int}(U_{k,\varepsilon_m})$ is an $h_{k,\varepsilon_m}$-stationary integral $7$-varifold satisfying Property $(2p+1)_{\mathrm{AM}}$ in $\mathrm{int}(U_{k,\varepsilon_m})$---that is, almost minimizing in the $\mathcal{F}_{\mathrm{rel}}$-sense within $\mathcal{Z}_{7,\mathrm{rel}}^0(U_{k,\varepsilon_m}, \partial U_{k,\varepsilon_m}; \mathbb{Z}_2)$ (with global varifold approximation on $U_{k,\varepsilon_m}$ by canonical representatives $T_i = \partial \Omega_i \llcorner \mathrm{int}(U_{k,\varepsilon_m})$) in at least one of any admissible $5^{2p+1}$-tuple of concentric interior geodesic annuli $\{A_{h_{k,\varepsilon_m}}(x, s_j, r_j)\}_{j=1}^{5^{2p+1}}$ ($0 < s_j < r_j$, $s_j > 40 r_{j+1}$, and $4 r_1 + \eta < \mathrm{inj}_{(\mathrm{int}(U_{k,\varepsilon_m}), h_{k,\varepsilon_m})}(x)$ with $\overline{B_{4 r_1 + \eta}^{(\mathrm{int}(U_{k,\varepsilon_m}), h_{k,\varepsilon_m})}(x)} \Subset \mathrm{int}(U_{k,\varepsilon_m})$ for some $\eta > 0$) around any $x \in \mathrm{int}(U_{k,\varepsilon_m})$.
\end{enumerate}
\end{theorem}

We prove Theorem~\ref{thm:confined-minmax} in Appendix~\ref{app:collar} via Lemmas~\ref{lem:rel-selection}, \ref{lem:stab-compactness}, and~\ref{lem:bdry-elim} together with Proposition~\ref{prop:local-am-reg}.

\subsection{Geodesic-Distance Avoidance and the Boundary-Free Exhaustion Limit}\label{subsec:avoidance}

For each $k \ge 1$ and fixed $p \ge 1$, let $V_k := V_k^{(p)} \Subset \mathrm{int}(U_k)$ be given by Theorem~\ref{thm:confined-minmax}, and set $W_k := \phi_k^{-7} V_k$. Because $\mathrm{spt}\|V_k\| \Subset \mathrm{int}(U_k)$ is compact and $V_k$ is an integral stationary varifold in $(U_k, \tilde g_k)$, the interior monotonicity formula implies that $\mathrm{spt}\|V_k\|$ has finitely many connected components $K_{k,1}, \dots, K_{k, N_k}$. Setting $V_{k,a} := V_k \llcorner K_{k,a}$ and $W_{k,a} := \phi_k^{-7} V_{k,a}$, we obtain a finite decomposition
\begin{equation}\label{eq:comp-decomp}
V_k = \sum_{a=1}^{N_k} V_{k,a}, \qquad W_k = \sum_{a=1}^{N_k} W_{k,a}, \qquad \mathrm{spt}\|W_{k,a}\| = K_{k,a} \Subset \mathrm{int}(U_k),
\end{equation}
where each $V_{k,a}$ is a $\tilde g_k$-stationary integral $7$-varifold with connected support $K_{k,a}$, optimal regularity, Property $(2p+1)_{\mathrm{stab}}$ in $\mathrm{int}(U_k)$, and strict $g$-mean curvature bound $|\vec{H}_g(W_{k,a})|_g \le c_k - \eta_k < c_k$ (Lemma~\ref{lem:g-first-var}, where $\eta_k := \eta_k(V_k) > 0$).

\begin{lemma}[Geodesic-distance avoidance]\label{lem:avoidance}
For every $k \ge 1$ and every connected component $K_{k,a}$ ($a = 1, \dots, N_k$) of $\mathrm{spt}\|V_k^{(p)}\|$,
\begin{equation}\label{eq:hit-Ec0}
K_{k,a} \cap \overline{E_{c_0}} \neq \emptyset.
\end{equation}
\end{lemma}

Conceptually, if a connected component $K_{k,a}$ of $\mathrm{spt}\|W_k^{(p)}\|$ were disjoint from $\overline{E_{c_0}}$, then at the first time $t_* > 0$ at which the outward $c_k$-forced mean curvature flow $\overline{\Omega_t^{(c_k)}}$ touches $K_{k,a}$, the viscosity maximum principle would force $|\vec{H}_g(W_{k,a})|_g \ge c_k$ at the contact point, contradicting the uniform strict bound $|\vec{H}_g(W_{k,a})|_g \le c_k - \eta_k < c_k$ of Lemma~\ref{lem:g-first-var}. We prove Lemma~\ref{lem:avoidance} rigorously in Appendix~\ref{app:collar} by applying the viscosity subsolution inequality to the signed distance function to $\overline{\Omega_t^{(c_k)}}$.

\begin{theorem}[Boundary-free exhaustion limit $V_\infty^{(p)} \Subset \mathrm{int}(\widehat{U})$]\label{thm:exhaust-limit}
Fix $p \ge 1$, and let $V_k^{(p)} \Subset \mathrm{int}(U_k)$ be the sequence of $\tilde g_k$-stationary integral $7$-varifolds from Theorem~\ref{thm:confined-minmax}, with associated $g$-varifolds $W_k^{(p)} := \phi_k^{-7} V_k^{(p)}$ extended by zero to $(\widetilde{U}, g)$. (By Lemma~\ref{lem:Amax-bounds} and Proposition~\ref{prop:unif-weyl} below---proved independently of Theorem~\ref{thm:exhaust-limit} using only the fixed ambient geometry of $(M^8, g, \widehat{U})$ with nonempty boundary $\partial \widehat{U}$ and uniform curvature control, the starting barrier $E_{c_0}$, inward $\mathcal{F}_{c_k}$-minimality and~\textup{(E2)} from Section~\ref{sec:mcf}, and $\tilde g_k \le g$---the widths $\omega_p(\mathcal{C}(U_k), h_k)$ are uniformly bounded above and away from zero independently of $k$.) Given any subsequence of $k \to \infty$ along which $\omega_p(\mathcal{C}(U_k), h_k)$ converges to a finite positive limit $\omega_p^\infty > 0$, passing to a further subsequence, $W_k^{(p)}$ converges in the varifold sense in $(\widetilde{U}, g)$ to a nontrivial $g$-stationary integral $7$-varifold $V_\infty^{(p)}$ such that:
\begin{enumerate}
\item \emph{Strict interior confinement (zero mass on $\partial \widehat{U}$):} $\mathrm{spt}\|V_\infty^{(p)}\| \Subset \mathrm{int}(\widehat{U})$, i.e., $\mathrm{spt}\|V_\infty^{(p)}\| \cap \partial \widehat{U} = \emptyset$;
\item \emph{Exact mass limit:} $\|V_\infty^{(p)}\|_g(\widehat{U}) = \omega_p^\infty$;
\item \emph{Optimal regularity and Property $(2p+1)_{\mathrm{stab}}$:} $V_\infty^{(p)}$ is locally stable with optimal regularity (in particular, $\mathrm{Sing}(V_\infty^{(p)})$ is finite) and satisfies Property $(2p+1)_{\mathrm{stab}}$ in $(\mathrm{int}(\widehat{U}), g)$.
\end{enumerate}
\end{theorem}

We prove Theorem~\ref{thm:exhaust-limit} in Appendix~\ref{app:collar}: Lemma~\ref{lem:avoidance} anchors every connected component of $W_k^{(p)}$ to $\overline{E_{c_0}}$, Allard monotonicity prevents vanishing mass near $\overline{E_{c_0}}$, and the Wickramasekera--Ilmanen strong maximum principle~\cite{Ilm96, Wic14} rules out boundary concentration on $\partial \widehat{U}$ as $k \to \infty$.

\subsection{Elementary Cylindrical \texorpdfstring{$1$}{1}-Width Lower Bound in All Dimensions}\label{subsec:cyl-width}

In Song's proof of the cylindrical Weyl law~\cite[Theorem~9]{Son23}, the lower bound $\omega_1(C \times [0, R], h_1 \oplus dt^2) = \mathcal{H}^n_{h_1}(C)$ for large $R$ (\cite[equation~(4)]{Son23}) appeals to Li--Zhou's $2 \le n \le 6$ free-boundary regularity theorem. The following elementary isoperimetric slicing lemma supplies the asymptotic lower bound unconditionally in every dimension $n \ge 2$ without any min-max regularity.

\begin{lemma}[Elementary cylindrical $1$-width lower bound in all dimensions]\label{lem:cyl-1width}
Let $(C^n, h_1)$ be a closed smooth connected Riemannian $n$-manifold ($n \ge 2$), and let $\omega_1(C \times [0, R], h_1 \oplus dt^2)$ denote the $1$-width defined using the relative boundary cycle space $\mathcal{Z}_{n,\mathrm{rel}}^0(C \times [0, R], \partial(C \times [0, R]); \mathbb{Z}_2)$. Then
\begin{equation}\label{eq:cyl-1width}
\lim_{R \to \infty} \omega_1(C \times [0, R], h_1 \oplus dt^2) = \mathcal{H}^n_{h_1}(C).
\end{equation}
\end{lemma}

We give the short isoperimetric slicing proof of Lemma~\ref{lem:cyl-1width} at the start of Appendix~\ref{app:weyl}, where it enters the cylindrical Weyl law.

\section{Uniform Cylindrical Weyl Law, Even Multiplicity, and Proof of Theorem~\texorpdfstring{\ref{thm:main}}{1.1}}\label{sec:contradiction}

Continuing under the contradiction hypothesis~\eqref{eq:star} that $\mathcal{M}_{\mathrm{fin}} = \mathcal{M}_{\mathrm{loc}}(M^8, g)$ is finite, let $\widehat{U} \Subset (\widetilde{U}, g)$ be the Singular Good Core from Proposition~\ref{prop:good-core}, with non-empty boundary $\partial \widehat{U} = S_1 \sqcup \dots \sqcup S_q$ (Proposition~\ref{prop:nonempty-bdry}), ordered so that $\mathcal{H}^7_g(S_1) = \max_{1 \le j \le q} \mathcal{H}^7_g(S_j) > 0$. Recall the finite (possibly empty) list $\{\Gamma_1, \dots, \Gamma_R\} \subset \mathcal{M}_{\mathrm{fin}}$ of all connected closed locally stable minimal hypersurfaces contained in $\mathrm{int}(\widehat{U})$, the parameters $\delta_0 > 0$ and $\varepsilon_0 > 0$ satisfying~\eqref{eq:gap}, the compact connected domain $K_0 \Subset \mathrm{int}(\widehat{U})$ containing $\widehat{U} \setminus N_{\delta_0/2}(\partial \widehat{U}) \supset \bigcup_{i=1}^R \Gamma_i$, and the fixed smooth starting barrier $E_{c_0} \Subset \mathrm{int}(\widehat{U})$ from Proposition~\ref{prop:pmc-barriers} with $c_0 \operatorname{Vol}_g(\widehat{U}) < \varepsilon_0$, $K_0 \Subset E_{c_0}$, and
\[
\mathcal{H}^7_g(\partial E_{c_0} \cap N_{\delta_0/2}(S_j)) \le \mathcal{H}^7_g(S_j) + \varepsilon_0 \qquad \forall\, j \in \{1, \dots, q\}.
\]

\subsection{Uniform Area Bounds and Uniform Cylindrical Weyl Law}\label{subsec:unif-weyl}

For each $k \ge 1$, let $U_k = \overline{\Omega_\infty^{(c_k)}} \Subset \mathrm{int}(\widehat{U})$ be the smooth exhausting domain with boundary $\Sigma^{(k)} = \partial U_k$ from Section~\ref{sec:mcf}, equipped with the conformal collar metric $\tilde g_k = \phi_k^2 g$ and cylindrical manifold $(\mathcal{C}(U_k), h_k)$ from Section~\ref{sec:collar}. Let
\[
A_{\max}(k) := \max_{C \in \pi_0(\Sigma^{(k)})} \mathcal{H}^7_{\tilde g_k}(C) = \max_{C \in \pi_0(\Sigma^{(k)})} \mathcal{H}^7_g(C)
\]
denote the maximum $7$-volume among the connected components of $\Sigma^{(k)}$.

\begin{lemma}[Uniform positive two-sided bounds on $A_{\max}(k)$]\label{lem:Amax-bounds}
There exists a constant $A_{\min} > 0$ independent of $k$ such that for all $k \ge 1$,
\[
0 < A_{\min} \le A_{\max}(k) \le \mathcal{H}^7_g(S_1) + \varepsilon_0, \qquad \text{and} \qquad \mathcal{H}^7_g(\Sigma^{(k)}) \le \mathcal{H}^7_g(\partial \widehat{U}) + q \varepsilon_0.
\]
\end{lemma}

\begin{proof}
Since $K_0 \Subset E_{c_0} \Subset U_k \Subset \mathrm{int}(\widehat{U})$, the boundary $\Sigma^{(k)}$ splits into $q$ disjoint pieces $\Sigma_j^{(k)} := \Sigma^{(k)} \cap N_{\delta_0/2}(S_j)$ ($j = 1, \dots, q$), which are pairwise separated by $\partial N_{\delta_0/2}(S_j) \cap \widehat{U} \subset K_0 \Subset \mathrm{int}(E_{c_0})$. Fix $j \in \{1, \dots, q\}$, and define the inward competitor
\[
E_j := \big(U_k \setminus N_{\delta_0/2}(S_j)\big) \cup \big(E_{c_0} \cap N_{\delta_0/2}(S_j)\big).
\]
Because $E_{c_0} \subset E_j \subset U_k$ and $E_j$ agrees with $U_k$ on a neighborhood of $\widehat{U} \setminus N_{\delta_0/2}(S_j)$, the inward $\mathcal{F}_{c_k}$-minimality of $U_k = \overline{\Omega_\infty^{(c_k)}}$ (Appendix~\ref{app:mcf}, Lemma~\ref{lem:forced-mcf}(3)), where $\mathcal{F}_{c_k}(F) := \mathrm{Per}_g(F) + c_k \operatorname{Vol}_g(F)$, yields $\mathcal{F}_{c_k}(U_k) \le \mathcal{F}_{c_k}(E_j)$, i.e.,
\[
\mathcal{H}^7_g(\Sigma_j^{(k)}) + c_k \operatorname{Vol}_g\big(U_k \cap N_{\delta_0/2}(S_j)\big) \le \mathcal{H}^7_g\big(\partial E_{c_0} \cap N_{\delta_0/2}(S_j)\big) + c_k \operatorname{Vol}_g\big(E_{c_0} \cap N_{\delta_0/2}(S_j)\big).
\]
Since $E_{c_0} \subset U_k$ and $c_k > 0$, rearranging and applying Proposition~\ref{prop:pmc-barriers} gives
\[
\mathcal{H}^7_g(\Sigma_j^{(k)}) \le \mathcal{H}^7_g(\Sigma_j^{(k)}) + c_k \operatorname{Vol}_g\big((U_k \setminus E_{c_0}) \cap N_{\delta_0/2}(S_j)\big) \le \mathcal{H}^7_g\big(\partial E_{c_0} \cap N_{\delta_0/2}(S_j)\big) \le \mathcal{H}^7_g(S_j) + \varepsilon_0.
\]
Summing over $j = 1, \dots, q$ gives $\mathcal{H}^7_g(\Sigma^{(k)}) \le \mathcal{H}^7_g(\partial \widehat{U}) + q \varepsilon_0$, and since every connected component $C \in \pi_0(\Sigma^{(k)})$ lies inside some $\Sigma_j^{(k)}$, we have
\[
A_{\max}(k) \le \max_{1 \le j \le q} \mathcal{H}^7_g(\Sigma_j^{(k)}) \le \mathcal{H}^7_g(S_1) + \varepsilon_0.
\]

For the lower bound, each connected component $C$ of $\Sigma_1^{(k)}$ is a closed smooth hypersurface in $(\widetilde{U}, g)$ (lying inside $\widehat{U}$) with constant mean curvature $c_k < c_0$. By Allard's monotonicity formula for varifolds with bounded mean curvature $|\vec{H}_g| \le c_0$ in $(\widetilde{U}, g)$, there exists a uniform constant $a_0 = a_0(\widetilde{U}, \widehat{U}, g, c_0) > 0$ such that $\mathcal{H}^7_g(C) \ge a_0$ for every $C \in \pi_0(\Sigma_1^{(k)})$. (Since $S_1$ is inward locally area-minimizing in $N_{\delta_0}(S_1) \cap \widehat{U}$, $\Sigma_1^{(k)}$ is non-empty with $\mathcal{H}^7_g(\Sigma_1^{(k)}) \ge \mathcal{H}^7_g(S_1) > 0$.) Thus $A_{\max}(k) \ge a_0 =: A_{\min} > 0$ for every $k \ge 1$.
\end{proof}

Crucially, even though $\|A_g(\Sigma^{(k)})\|_{L^\infty}$ and $\|\tilde g_k\|_{C^2}$ may blow up as $k \to \infty$, the sublinear error constant in the cylindrical Weyl law for $(\mathcal{C}(U_k), h_k)$ is completely independent of $k$.

\begin{proposition}[Uniform cylindrical Weyl law]\label{prop:unif-weyl}
There exists a constant $\widehat{C}_{\mathrm{unif}} = \widehat{C}_{\mathrm{unif}}(M^8, g, \widehat{U}, \varepsilon_0) > 0$, independent of $k$ and $p$, such that for every $k \ge 1$ and every $p \ge 1$:
\begin{enumerate}
\item $\omega_1(\mathcal{C}(U_k), h_k) \ge A_{\max}(k)$ and $\omega_{p+1}(\mathcal{C}(U_k), h_k) - \omega_p(\mathcal{C}(U_k), h_k) \ge A_{\max}(k)$;
\item $p A_{\max}(k) \le \omega_p(\mathcal{C}(U_k), h_k) \le p A_{\max}(k) + \widehat{C}_{\mathrm{unif}}\, p^{1/8}$.
\end{enumerate}
\end{proposition}

We prove Proposition~\ref{prop:unif-weyl} in Appendix~\ref{app:weyl}: the upper bound glues an ambient Gromov--Guth sweepout on $(M^8, g)$ to a polynomial sweepout on the cylindrical ends using $\tilde g_k \le g$ and Lemma~\ref{lem:Amax-bounds}, while the lower bound follows from Lemma~\ref{lem:cyl-1width} and the relative Lusternik--Schnirelmann inequality~\cite{LMN18}.

\subsection{Single-Component Realization and Even Multiplicity of One-Sided Components}\label{subsec:even-mult}

By Lemma~\ref{lem:Amax-bounds} and Proposition~\ref{prop:unif-weyl}, the sequence $\{A_{\max}(k)\}_{k \ge 1}$ lies in $[A_{\min}, \mathcal{H}^7_g(S_1) + \varepsilon_0]$, and for each fixed $p \ge 1$ the sequence $\{\omega_p(\mathcal{C}(U_k), h_k)\}_{k \ge 1}$ is bounded in $[p A_{\min},\; p(\mathcal{H}^7_g(S_1) + \varepsilon_0) + \widehat{C}_{\mathrm{unif}} p^{1/8}]$. Passing to a diagonal subsequence of $k \to \infty$ (still indexed by $k$), we obtain real numbers $A_*$ and $\{\omega_p^\infty\}_{p \ge 1}$ such that
\[
A_* := \lim_{k \to \infty} A_{\max}(k) \in \big[A_{\min},\; \mathcal{H}^7_g(S_1) + \varepsilon_0\big], \qquad \omega_p^\infty := \lim_{k \to \infty} \omega_p(\mathcal{C}(U_k), h_k) \qquad \forall\, p \ge 1.
\]
Passing to the limit $k \to \infty$ in Proposition~\ref{prop:unif-weyl} immediately gives, for all $p \ge 1$:
\begin{equation}\label{eq:lim-weyl}
\omega_1^\infty \ge A_*, \qquad \omega_{p+1}^\infty - \omega_p^\infty \ge A_*, \qquad p A_* \le \omega_p^\infty \le p A_* + \widehat{C}_{\mathrm{unif}}\, p^{1/8}.
\end{equation}

\begin{proposition}[Single-component realization and even multiplicity]\label{prop:even-mult}
For every $p \ge 1$, the limit varifold $V_\infty^{(p)}$ of Theorem~\ref{thm:exhaust-limit} (taken along a further subsequence of the diagonal sequence above) satisfies:
\begin{enumerate}
\item $R \ge 1$, and there exist $i_p \in \{1, \dots, R\}$ and $m_p \in \mathbb{Z}_{\ge 1}$ such that
\[
V_\infty^{(p)} = m_p |\Gamma_{i_p}|_g, \qquad \omega_p^\infty = m_p \mathcal{H}^7_g(\Gamma_{i_p});
\]
\item if $\Gamma_{i_p}$ is one-sided in $\widehat{U}$, then $m_p$ is even.
\end{enumerate}
\end{proposition}

\begin{proof}[Proof of Proposition~\ref{prop:even-mult}\textup{(1)} and overview of~\textup{(2)}]
Fix $p \ge 1$, and let $V_\infty^{(p)} = \lim_{k \to \infty} W_k^{(p)}$ (along a subsequence of our diagonal sequence) be the $g$-stationary integral $7$-varifold given by Theorem~\ref{thm:exhaust-limit}. By Theorem~\ref{thm:exhaust-limit}, $\|V_\infty^{(p)}\|_g(\widehat{U}) = \omega_p^\infty \ge p A_* > 0$, $\mathrm{spt}\|V_\infty^{(p)}\| \Subset \mathrm{int}(\widehat{U})$, and $V_\infty^{(p)}$ is locally stable with optimal regularity. By Proposition~\ref{prop:decomp}, the connected components of $\mathrm{spt}\|V_\infty^{(p)}\|$ are pairwise disjoint elements of $\{\Gamma_1, \dots, \Gamma_R\}$; by the Singular Frankel Property (Proposition~\ref{prop:good-core}(2)), there can be at most one such component. Therefore $R \ge 1$ and $\mathrm{spt}\|V_\infty^{(p)}\| = \Gamma_{i_p}$ for a unique $i_p \in \{1, \dots, R\}$, giving $V_\infty^{(p)} = m_p |\Gamma_{i_p}|_g$ and $\omega_p^\infty = m_p \mathcal{H}^7_g(\Gamma_{i_p})$ for some integer $m_p \in \mathbb{Z}_{\ge 1}$.

The proof of~(2) is given in Appendix~\ref{app:weyl}: choosing a single small geodesic ball $B$ around a regular point of $\Gamma_{i_p}$ inside a pigeonhole-selected almost-minimizing annulus, we perform Pitts's constrained mod-$2$ replacement on $\overline{B}$ inside a local minimal foliation and apply White's flat-chain convergence theorem~\cite{Whi09} to deduce that $m_p$ is even whenever $\Gamma_{i_p}$ is one-sided.
\end{proof}

\subsection{Completion of the Proof of Theorem~\texorpdfstring{\ref{thm:main}}{1.1}}\label{subsec:proof-main}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Assume for contradiction that $(M^8, g)$ contains only finitely many connected closed locally stable minimal hypersurfaces $\mathcal{M}_{\mathrm{fin}}$. By Propositions~\ref{prop:good-core}, \ref{prop:nonempty-bdry}, and~\ref{prop:even-mult}, we obtain a Singular Good Core $\widehat{U}$ with $\partial \widehat{U} = S_1 \sqcup \dots \sqcup S_q \neq \emptyset$, a finite nonempty collection $\{\Gamma_1, \dots, \Gamma_R\} \subset \mathcal{M}_{\mathrm{fin}}$ in $\mathrm{int}(\widehat{U})$, a limiting area constant $A_* \in [A_{\min}, \mathcal{H}^7_g(S_1) + \varepsilon_0]$, and a sequence of positive real numbers $\{\omega_p^\infty\}_{p \ge 1}$ satisfying~\eqref{eq:lim-weyl}.

Define normalized real numbers
\[
u_p := \frac{\omega_p^\infty}{A_*} \qquad (p \ge 1), \qquad \alpha_i := \begin{cases} \dfrac{\mathcal{H}^7_g(\Gamma_i)}{A_*} & \text{if } \Gamma_i \text{ is two-sided}, \\[10pt] \dfrac{2\mathcal{H}^7_g(\Gamma_i)}{A_*} & \text{if } \Gamma_i \text{ is one-sided} \end{cases} \qquad (1 \le i \le R).
\]
We verify all three hypotheses of Song's arithmetic lemma~\cite[Lemma~14]{Son23}:
\begin{enumerate}
\item \emph{Strict gap $\alpha_i > 1$:} By~\eqref{eq:gap} and $0 < A_* \le \mathcal{H}^7_g(S_1) + \varepsilon_0$, for every $i \in \{1, \dots, R\}$ we have
\[
\alpha_i \ge \frac{\mathcal{H}^7_g(S_1) + 4\varepsilon_0}{\mathcal{H}^7_g(S_1) + \varepsilon_0} > 1.
\]
\item \emph{Unit spacing:} By~\eqref{eq:lim-weyl}, $u_1 \ge 1$ and $u_{p+1} \ge u_p + 1$ for all $p \ge 1$.
\item \emph{Arithmetic lattice containment:} By Proposition~\ref{prop:even-mult}, for every $p \ge 1$ we have $\omega_p^\infty = m_p \mathcal{H}^7_g(\Gamma_{i_p})$ with $m_p \in \mathbb{Z}_{\ge 1}$, and $m_p = 2 n_p$ ($n_p \in \mathbb{Z}_{\ge 1}$) whenever $\Gamma_{i_p}$ is one-sided. Hence in all cases,
\[
u_p \in \{m \alpha_i : m \in \mathbb{Z}_{\ge 1},\; i \in \{1, \dots, R\}\} \qquad \forall\, p \ge 1.
\]
\end{enumerate}

By~\cite[Lemma~14]{Son23} (proved via Weyl's equidistribution theorem), there exists $\bar\varepsilon_0 = \bar\varepsilon_0(\alpha_1, \dots, \alpha_R) > 0$ such that for all sufficiently large $p$,
\[
u_p > (1 + \bar\varepsilon_0) p.
\]
On the other hand, the uniform cylindrical Weyl law upper bound in~\eqref{eq:lim-weyl} gives
\[
u_p \le p + \frac{\widehat{C}_{\mathrm{unif}}}{A_*}\, p^{1/8} \qquad \forall\, p \ge 1,
\]
whence $\limsup_{p \to \infty} p^{-1} u_p \le 1 < 1 + \bar\varepsilon_0$, a contradiction.

Therefore $\mathcal{M}_{\mathrm{loc}}(M^8, g)$ is infinite: every closed smooth Riemannian $8$-manifold $(M^8, g)$ contains infinitely many distinct connected closed locally stable minimal hypersurfaces, each of which has optimal regularity (smoothly embedded outside at most finitely many isolated singular points).
\end{proof}

\section{Discussion}\label{sec:discussion}

Theorem~\ref{thm:main} resolves Yau's conjecture for every smooth Riemannian metric across the first dimension in which minimal hypersurfaces can develop singularities. The proof also identifies precisely where the dimension-$8$ mechanisms meet their natural boundary.

Sections~\ref{sec:core}, \ref{sec:collar}, and~\ref{sec:contradiction}---specifically the pure BV construction of the Singular Good Core $\widehat{U}$, the all-dimension relative mod-$2$ annular selection (Lemma~\ref{lem:rel-selection}), the boundary elimination lemma (Lemma~\ref{lem:bdry-elim}), the elementary cylindrical $1$-width bound (Lemma~\ref{lem:cyl-1width}), and the single-ball even-multiplicity argument (Proposition~\ref{prop:even-mult})---extend with minimal changes to every ambient dimension $n + 1 \ge 8$ whenever $\mathrm{int}(\widehat{U})$ admits a smooth, jump-free exhaustion by constant-mean-curvature domains $U_k \uparrow \mathrm{int}(\widehat{U})$ (or a singular collar supporting geodesic-distance avoidance).

The sole step specific to dimension $n + 1 = 8$ is the co-countable smoothness of the forced mean-curvature-flow exhaustion boundaries $\Gamma^{(c)} = \partial \Omega_\infty^{(c)}$ in Section~\ref{sec:mcf} (and the accompanying isolated-singularity blow-up analysis in Section~\ref{sec:core}). In dimension~$8$, the singular set of a locally stable minimal hypersurface consists of isolated points, which have zero $W^{1,2}$-capacity and allow radial blow-up to a single regular hypercone in $\mathbb{R}^8$. For $n + 1 \ge 9$, optimal regularity allows singular sets of Hausdorff dimension up to $n - 7 \ge 1$, and cylindrical minimal cones of the form $\mathbb{R}^{n-7} \times C^7$ obstruct both isolated-point capacity cutoffs and the one-sided cone smoothness argument of Lemma~\ref{lem:one-sided-smooth}.

We note that for $C^\infty$-generic metrics in all dimensions $n + 1 \ge 8$, infinite existence was established by Li~\cite{Li23} (with smoothness, density, and multiplicity one in dimension~$8$ proved by Li and Wang~\cite{LW25}), while for arbitrary smooth metrics the higher-dimensional regime $n + 1 \ge 9$ remains open. This suggests the following conjectures and open questions.

\begin{conjecture}[Yau's conjecture in all higher dimensions]\label{conj:higher-dim}
Every closed smooth Riemannian $(n+1)$-manifold $(M^{n+1}, g)$ of dimension $n + 1 \ge 9$ contains infinitely many distinct connected closed locally stable minimal hypersurfaces, each smoothly embedded outside a closed singular set of Hausdorff dimension at most $n - 7$.
\end{conjecture}

A natural first test case for Conjecture~\ref{conj:higher-dim} is ambient dimension $n + 1 = 9$, where singular sets have Hausdorff dimension at most~$1$. In that setting, monotonicity and stratification suggest that singular curves along a monotone family of forced-MCF limits should still drop dimension generically in the forcing parameter $c$, or else admit conformal collars smoothed outside an $\varepsilon$-neighborhood of the $1$-dimensional singular set.

\begin{conjecture}[Co-countable singular-set control in dimension~$9$]\label{conj:dim9-mcf}
Let $\widehat{U} \subset (M^9, g)$ be a Singular Good Core in a closed smooth Riemannian $9$-manifold with finitely many locally stable minimal hypersurfaces, and let $\Omega_\infty^{(c)}$ ($0 < c < c_0$) be the asymptotic forced mean-convex mean curvature flow domains starting from an interior smooth prescribed-mean-curvature barrier $E_{c_0} \Subset \mathrm{int}(\widehat{U})$. Then for all but at most countably many $c \in (0, c_0)$, the boundary $\Gamma^{(c)} = \partial \Omega_\infty^{(c)}$ has at most finitely many isolated singularities (in particular, $\dim_{\mathcal{H}}(\mathrm{Sing}(\Gamma^{(c)})) = 0$), and $\mathrm{int}(\widehat{U})$ admits a family of smooth conformal collars outside $\varepsilon$-tubes of $\mathrm{Sing}(\Gamma^{(c)})$ supporting geodesic-distance avoidance.
\end{conjecture}

Returning to dimension~$8$, Theorem~\ref{thm:main} guarantees optimal regularity (at most finitely many isolated singularities) for every smooth metric, whereas Li and Wang~\cite{LW25} obtain complete smoothness for $C^\infty$-generic metrics. Whether isolated singularities are ever forced for an arbitrary smooth metric remains open.

\begin{openquestion}[Smoothness for arbitrary smooth metrics in dimension~$8$]\label{oq:smoothness}
Does every closed smooth Riemannian $8$-manifold $(M^8, g)$ contain infinitely many distinct closed \emph{smoothly embedded} minimal hypersurfaces, or does there exist a smooth metric on some closed $8$-manifold for which all but finitely many closed minimal hypersurfaces have nonempty singular sets?
\end{openquestion}

Finally, because Theorem~\ref{thm:main} is proved by contradiction under~\eqref{eq:star}, it does not directly construct minimal hypersurfaces of arbitrarily large area or controlled Morse index when $\mathcal{M}_{\mathrm{loc}}(M^8, g)$ is already infinite.

\begin{openquestion}[Unbounded area and Morse index in dimension~$8$]\label{oq:area-index}
Does every closed smooth Riemannian $8$-manifold $(M^8, g)$ contain closed locally stable minimal hypersurfaces of arbitrarily large $7$-dimensional area? Moreover, can one construct infinitely many such hypersurfaces whose regular parts have unbounded Morse index?
\end{openquestion}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\appendix

\section{Technical Proofs for the Singular Good Core and PMC Barriers}\label{app:core}

This appendix collects the proofs of the auxiliary measure-theoretic, cutting, and comparison results used in Section~\ref{sec:core}.

\begin{lemma}[Local two-sidedness and equivalence with scalar stability]\label{lem:local-twosided}
Let $V$ be a stationary integral $7$-varifold in a smooth Riemannian $8$-manifold $(N^8, g)$, and let $B = B_r(p) \subset N^8$ be a geodesic normal coordinate ball such that $\mathcal{H}^6(\mathrm{Sing}(V) \cap B) = 0$. Then $\mathrm{Reg}(V) \cap B$ is globally two-sided in $B$ (admits a global smooth unit normal vector field $\nu$ on all of $\mathrm{Reg}(V) \cap B$). Consequently, if $V$ is stable on $\mathrm{Reg}(V) \cap B$ under compactly supported normal-bundle sections, then $\mathrm{Reg}(V) \cap B$ satisfies the full scalar stability inequality
\[
\int_{\mathrm{Reg}(V) \cap B} \Big(|\nabla \varphi|_g^2 - \big(|A_g|^2 + \mathrm{Ric}_g(\nu, \nu)\big)\varphi^2\Big)\, d\mathcal{H}^7_g \ge 0 \qquad \forall\, \varphi \in C_c^1(\mathrm{Reg}(V) \cap B),
\]
and hence Wickramasekera's coordinate-ball stability condition (${\mathcal S^\star 2}$) of~\cite[Section~18]{Wic14}.
\end{lemma}

\begin{proof}
Identify $B$ with $B_r^{\mathbb{R}^8}(0)$ via $\exp_p^{-1}$, and set $\Sigma := \mathrm{Reg}(V) \cap B$ and $K := \mathrm{Sing}(V) \cap B$ (closed in $B$ with $\mathcal{H}^6(K) = 0$). Suppose for contradiction that the normal line bundle $N\Sigma$ is nontrivial over $\Sigma$. Then there exists a smooth embedded loop $\gamma \subset \Sigma$ along which $N\Sigma|_\gamma$ is nontrivial; taking a short normal segment crossing $\Sigma$ transversely at one point $q \in \gamma$ and joining its two endpoints along the connected boundary of a thin normal $\varepsilon$-strip over $\gamma$ in $B \setminus (K \cup \Sigma)$ produces a smooth closed loop $\beta : S^1 \to B \setminus K$ intersecting $\Sigma$ transversely at the single point $q$. Since $B \cong B_r^{\mathbb{R}^8}(0)$ is contractible, $\beta$ extends to a smooth map $F : D^2 \to B$ with $F|_{\partial D^2} = \beta$. Because $F(\partial D^2) \cap K = \emptyset$, the compact set $F^{-1}(K)$ lies in $\mathrm{int}(D^2)$; choose an open neighborhood $U_0 \Subset \mathrm{int}(D^2)$ of $F^{-1}(K)$ and a smooth cutoff $\rho \in C_c^\infty(\mathrm{int}(D^2); [0, 1])$ with $\rho \equiv 1$ on $\overline{U_0}$. Since $F(D^2 \setminus U_0)$ is compact and disjoint from the closed-in-$B$ set $K$, we may pick $\delta > 0$ with $\delta < \min\big(\operatorname{dist}(F(D^2), \partial B),\, \operatorname{dist}(F(D^2 \setminus U_0), K)\big)$, and for $v \in B_\delta^{\mathbb{R}^8}(0)$ define $F_v(z) := F(z) + \rho(z) v \in B$. For every $v \in B_\delta^{\mathbb{R}^8}(0)$ and $z \in D^2 \setminus U_0$, $|F_v(z) - F(z)| \le |v| < \delta < \operatorname{dist}(F(D^2 \setminus U_0), K)$, so $F_v(D^2 \setminus U_0) \cap K = \emptyset$ automatically. Hence $F_v(D^2) \cap K \neq \emptyset$ forces $F(z) + v = y$ for some $z \in \overline{U_0}$ and $y \in K' := K \cap \overline{B_{r'}^{\mathbb{R}^8}(0)}$ (where $r' := \max_{D^2} |F| + \delta < r$, so $K'$ is compact with $\mathcal{H}^6(K') = 0$). For any $\eta > 0$, cover $K'$ by balls $\{B_{r_i}(y_i)\}$ with $\sum_i r_i^6 < \eta$ and cover $\overline{U_0} \subset D^2$ by $O(r_i^{-2})$ balls of radius $r_i$ for each $i$; since $(z, y) \mapsto y - F(z)$ is smooth (hence $L$-Lipschitz) on $\overline{U_0} \times K'$, its image in $\mathbb{R}^8$ has $\mathcal{H}^8$-measure at most $C L^8 \sum_i r_i^{-2} r_i^8 = C L^8 \sum_i r_i^6 < C L^8 \eta \to 0$. Therefore $\{v \in B_\delta^{\mathbb{R}^8}(0) : F_v(D^2) \cap K \neq \emptyset\}$ has $\mathcal{H}^8$-measure zero. Choose $v \in B_\delta^{\mathbb{R}^8}(0)$ with $F_v(D^2) \cap K = \emptyset$, and perturb $F_v$ slightly on $\mathrm{int}(D^2)$ (fixing $\partial D^2$ and keeping $F_v(D^2)$ disjoint from the closed set $K$) so that $F_v$ is transverse to the closed smooth submanifold $\Sigma \subset B \setminus K$. Then $F_v^{-1}(\Sigma)$ is a compact smooth $1$-manifold with boundary in $D^2$ whose boundary is $F_v^{-1}(\Sigma) \cap \partial D^2 = \beta^{-1}(\Sigma) = \{t_q\}$ (where $\beta(t_q) = q$), contradicting that a compact $1$-manifold has an even number of boundary points. Thus $N\Sigma$ is trivial over $\Sigma$, so $\mathrm{Reg}(V) \cap B$ admits a global smooth unit normal $\nu$, and testing normal-bundle stability with $Y = \varphi \nu$ yields the scalar stability inequality for every $\varphi \in C_c^1(\mathrm{Reg}(V) \cap B)$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:decomp}]
Because $V$ has no classical singularities and is locally stable on $\mathrm{Reg}(V) \cap U_p$ under compactly supported normal-bundle sections (shrinking each $U_p$ to a geodesic normal coordinate ball $B_{r_p}(p)$ with $r_p < \frac{1}{4}\inf_{q \in \overline{B_{r_p}(p)}} \mathrm{inj}_g(q)$ so that every open geodesic ball $B \subset U_p$ is a geodesic normal coordinate ball, hence by Lemma~\ref{lem:local-twosided} satisfies the full scalar stability condition (${\mathcal S2}$)/(${\mathcal S^\star 2}$) whenever $\mathcal{H}^6(\mathrm{Sing}(V) \cap B) = 0$, which is precisely the conditional quantifier required in~\cite[Section~3, Hypothesis~(${\mathcal S2}$); Section~18, Step~2(i)/(viii)]{Wic14} with no circularity), Wickramasekera's Riemannian regularity theorem~\cite[Section~3, Section~18, and Theorem~18.1]{Wic14} applies directly and yields that $\mathrm{Sing}(V)$ is discrete inside the compact set $\mathrm{spt}\|V\|$, hence finite (in particular $\mathcal{H}^5(\mathrm{Sing}(V)) = 0$, after which Schoen--Simon~\cite[Theorem~4]{SS81} also applies locally). On the open manifold $N^8 \setminus \mathrm{Sing}(V)$, $\mathrm{Reg}(V)$ is a smoothly embedded minimal hypersurface. By the Constancy Theorem for stationary varifolds~\cite[Theorem~41.1]{Sim83}, the integer density $\Theta^7(\|V\|, x)$ is constant on each connected component $R_\alpha$ of $\mathrm{Reg}(V)$, equal to some integer $m_\alpha \in \mathbb{Z}_{\ge 1}$.

We claim that for every connected component $R_\alpha$ of $\mathrm{Reg}(V)$, the multiplicity-one integral $7$-varifold $V_\alpha := |R_\alpha|$ is stationary on all of $N^8$ (across $\mathrm{Sing}(V)$). Indeed, for any $p \in \mathrm{Sing}(V)$ and small $r > 0$, the monotonicity formula for $V$ gives
\[
\mathcal{H}^7_g(R_\alpha \cap B_r(p)) \le \|V\|_g(B_r(p)) \le C_0 r^7.
\]
Given any $X \in C_c^\infty(N^8; TN^8)$ and $\varepsilon > 0$, choose a smooth radial cutoff $\eta_\varepsilon \in C^\infty(N^8; [0, 1])$ such that $\eta_\varepsilon \equiv 0$ on $B_\varepsilon(\mathrm{Sing}(V))$, $\eta_\varepsilon \equiv 1$ outside $B_{2\varepsilon}(\mathrm{Sing}(V))$, and $|\nabla \eta_\varepsilon|_g \le 2/\varepsilon$. Since $R_\alpha$ is a smooth minimal hypersurface in $N^8 \setminus \mathrm{Sing}(V)$ and $\eta_\varepsilon X$ is compactly supported away from $\mathrm{Sing}(V)$, we have $\int_{R_\alpha} \operatorname{div}_{R_\alpha}(\eta_\varepsilon X)\, d\mathcal{H}^7_g = 0$. Therefore,
\[
\left|\int_{R_\alpha} \eta_\varepsilon \operatorname{div}_{R_\alpha}(X)\, d\mathcal{H}^7_g\right| = \left|\int_{R_\alpha} \langle \nabla_{R_\alpha} \eta_\varepsilon, X \rangle_g\, d\mathcal{H}^7_g\right| \le \frac{2}{\varepsilon}\|X\|_{L^\infty} \sum_{p \in \mathrm{Sing}(V)} C_0 (2\varepsilon)^7 = O(\varepsilon^6) \xrightarrow{\varepsilon \to 0} 0.
\]
By dominated convergence (since $\mathcal{H}^7_g(R_\alpha) \le \|V\|_g(N^8) < \infty$), $\delta_g V_\alpha(X) = 0$ for all $X \in C_c^\infty(N^8; TN^8)$, proving that $V_\alpha$ is stationary in $N^8$.

By the monotonicity formula at any point of $R_\alpha$, $\mathcal{H}^7_g(R_\alpha)$ is bounded below by a positive constant depending only on $(N^8, g)$ and the compact set $\mathrm{spt}\|V\|$, so there are only finitely many components $R_1, \dots, R_L$. For any $i \neq j$, $\Sigma_i \cap \Sigma_j = \overline{R_i} \cap \overline{R_j} \subset \mathrm{Sing}(V)$ is finite, so $\mathcal{H}^6(\mathrm{spt}\|V_i\| \cap \mathrm{spt}\|V_j\|) = 0$. Since $V_i$ and $V_j$ are stationary integral $7$-varifolds in $N^8$, Wickramasekera's strong maximum principle~\cite[Theorem~19.1(a)]{Wic14} (or Ilmanen~\cite[Theorem~A]{Ilm96}, since $\mathcal{H}^5(\Sigma_i \cap \Sigma_j) = 0$) implies $\Sigma_i \cap \Sigma_j = \emptyset$. Consequently, each $\Sigma_i$ coincides with $\mathrm{spt}\|V\|$ in a small neighborhood of $\Sigma_i$, so $\Sigma_i$ has no classical singularities and is locally stable in $N^8$, $\mathrm{Reg}(\Sigma_i) = R_i$, and $V = \sum_{i=1}^L m_i |\Sigma_i|$ since $\mathcal{H}^7_g(\mathrm{Sing}(V)) = 0$.
\end{proof}

\subsection{Cutting Along Singular Hypersurfaces and Smooth Collar Extensions}\label{subsec:cutting}

Let $\mathcal{F} = \{\Sigma_1, \dots, \Sigma_r\} \subset \mathcal{M}_{\mathrm{fin}}$ be a (possibly empty) pairwise disjoint collection of connected closed locally stable minimal hypersurfaces in $(M^8, g)$, and let $W$ be a connected component of $M^8 \setminus \bigcup_{i=1}^r \Sigma_i$. We construct the intrinsic completion $\widehat{W}$ of $W$ together with an explicit smooth Riemannian $8$-manifold collar extension $\widetilde{W} \supset \widehat{W}$.

\begin{lemma}[Local separation at isolated singularities and smooth collar extension]\label{lem:collar-ext}
Let $\mathcal{F} = \{\Sigma_1, \dots, \Sigma_r\} \subset \mathcal{M}_{\mathrm{fin}}$ be a (possibly empty) pairwise disjoint collection, and let $W$ be a connected component of $M^8 \setminus \bigcup_{i=1}^r \Sigma_i$. Then:
\begin{enumerate}
\item For each $\Sigma \in \mathcal{M}_{\mathrm{fin}}$ and every $p \in \mathrm{Sing}(\Sigma)$, the tangent cone $C_p \subset \mathbb{R}^8$ is unique, regular away from $0$, and has connected smooth minimal link $L_p := C_p \cap S^7 \subset S^7$. In particular, for sufficiently small $r > 0$, $B_r(p) \setminus \Sigma$ has exactly two connected components $B_r^+(p)$ and $B_r^-(p)$.
\item For each $\Sigma \in \mathcal{M}_{\mathrm{fin}}$ and sufficiently small $\delta > 0$, if $\Sigma$ is two-sided, then $N_\delta(\Sigma) \setminus \Sigma = N_\delta^+(\Sigma) \sqcup N_\delta^-(\Sigma)$ has exactly two connected components. If $\Sigma$ is one-sided, then $N_\delta(\Sigma) \setminus \Sigma$ is connected and $N_\delta(\Sigma)$ admits a smooth Riemannian double cover $\pi_\Sigma : \widetilde{N}_\delta(\Sigma) \to N_\delta(\Sigma)$ such that $\widetilde{\Sigma} := \pi_\Sigma^{-1}(\Sigma)$ is a connected two-sided LSMH whose complement $\widetilde{N}_\delta(\Sigma) \setminus \widetilde{\Sigma} = \widetilde{N}_\delta^+(\Sigma) \sqcup \widetilde{N}_\delta^-(\Sigma)$ has two connected components, each mapped by $\pi_\Sigma$ as a Riemannian isometry (preserving the Riemannian metric and intrinsic length metric) onto $N_\delta(\Sigma) \setminus \Sigma$.
\item Consequently, the intrinsic path-metric completion $\widehat{W}$ of $W$ (equipped with its intrinsic Riemannian length metric $d_{\widehat{W}}$) embeds as a compact domain inside a smooth Riemannian $8$-manifold $(\widetilde{W}, g)$ such that the induced Riemannian length metric on $\widehat{W} \subset (\widetilde{W}, g)$ coincides with $d_{\widehat{W}}$, and its boundary $\partial \widehat{W} = S_1 \sqcup \dots \sqcup S_q$ is a finite disjoint union of connected two-sided locally stable minimal hypersurfaces in $(\widetilde{W}, g)$. The canonical projection $\pi : \widehat{W} \to M^8$ is the restriction of a smooth local Riemannian isometry $\widetilde{\pi} : \widetilde{W} \to M^8$ defined on the collar extension $\widetilde{W}$ (restricting on $\mathrm{int}(\widehat{W}) = W$ to an exact Riemannian and intrinsic length-metric isometry onto $W$), and on each boundary component $S_j$ it is either a $1$-to-$1$ bijection onto some $\Sigma_i$ (if $\Sigma_i$ is two-sided) or a $2$-to-$1$ covering onto some $\Sigma_i$ (if $\Sigma_i$ is one-sided, in which case $\mathcal{H}^7_g(S_j) = 2\mathcal{H}^7_g(\Sigma_i)$).
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Since $\Sigma$ is locally stable with no classical singularities, every tangent cone $C$ of $|\Sigma|$ at $p \in \mathrm{Sing}(\Sigma)$ (along any sequence of scales $r_k \downarrow 0$) is a stable stationary integral $7$-cone in $\mathbb{R}^8$ with no classical singularities, hence $C = m_C |C^0|$ for an integer $m_C \ge 1$ and a regular (smooth away from $0$) stable minimal hypercone $C^0 \subset \mathbb{R}^8$ by~\cite{SS81, Wic14}. Its link $L_C := C^0 \cap S^7$ is a closed smoothly embedded minimal hypersurface in the round $7$-sphere $S^7$. Since $\mathrm{Ric}_{S^7} = 6 g_{S^7} > 0$, Frankel's theorem implies that any two connected components of $L_C$ must intersect; as $L_C$ is embedded, $L_C$ is connected.

We prove $m_C = 1$ without assuming uniqueness of the tangent cone. First, we claim there exists $r_0 > 0$ such that $\mathrm{Sing}(\Sigma) \cap B_{r_0}(p) = \{p\}$ and for every $r \in (0, r_0)$ the smooth hypersurface $\Sigma \cap (B_{r_0}(p) \setminus \{p\})$ intersects $\partial B_r(p)$ transversely (i.e., $\rho(x) := \operatorname{dist}_g(x, p)$ restricts to a smooth submersion on $\Sigma \cap (B_{r_0}(p) \setminus \{p\})$). Indeed, if there existed a sequence $x_k \in \Sigma \cap (B_{r_0}(p) \setminus \{p\})$ with $r_k := \operatorname{dist}_g(x_k, p) \downarrow 0$ at which $\Sigma$ was tangent to $\partial B_{r_k}(p)$, passing to a subsequence the rescaled varifolds $r_k^{-1}\exp_p^{-1}(|\Sigma|)$ would converge to some tangent cone $C = m_C |C^0|$ with $C^0$ smooth on $\mathbb{R}^8 \setminus \{0\}$. Applying Wickramasekera's sheeting theorem~\cite[Theorem~3.3]{Wic14} (and Schoen--Simon~\cite[Theorem~2]{SS81}, valid since $\mathrm{Sing}(C) \subset \{0\}$) on small balls covering the compact smooth two-sided hypersurface $C^0 \cap \overline{A_{1/4, 4}}$ (where $A_{a, b} := B_b(0) \setminus \overline{B_a(0)}$, and $C^0 \setminus \{0\}$ is two-sided since $S^7 \setminus L_C$ has two components by Alexander duality) expresses $r_k^{-1}\exp_p^{-1}(\Sigma) \cap A_{1/2, 2}$ for all sufficiently large $k$ as the restriction to $A_{1/2, 2}$ of $m_C$ smooth normal graphs over $C^0 \cap A_{1/3, 3}$ with $C^2$-norms tending to $0$, which are pairwise disjoint because $|\Sigma|$ has multiplicity~$1$ on $\mathrm{Reg}(\Sigma)$ and distinct minimal sheets cannot touch by the Hopf maximum principle. Because the radial cone $C^0$ meets $\partial B_1(0)$ orthogonally, every sheet meets $\partial B_1(0)$ transversely for all large $k$, contradicting tangency at $x_k$.

Since $\rho : \Sigma \cap (B_{r_0}(p) \setminus \{p\}) \to (0, r_0)$ is a proper smooth submersion, Ehresmann's fibration theorem implies that all fibers $\Sigma \cap \partial B_r(p)$ ($r \in (0, r_0)$) are diffeomorphic and have the same finite number $N \ge 1$ of connected components, and $\Sigma \cap (B_{r_0}(p) \setminus \{p\}) = R_1 \sqcup \dots \sqcup R_N$ decomposes into $N$ pairwise disjoint connected smooth components. Along any sequence $r_k \downarrow 0$ producing a tangent cone $C = m_C |C^0|$, radially reparametrizing the $m_C$ disjoint smooth normal graphs over $C^0 \cap A_{1/3, 3}$ onto the unit sphere $S^7$ shows that $\Sigma \cap \partial B_{r_k}(p)$ is diffeomorphic to $m_C$ disjoint copies of the connected link $L_C = C^0 \cap S^7$, whence $m_C = N$. If $N \ge 2$, then by the $O(\varepsilon^6)$ radial capacity cutoff of Proposition~\ref{prop:decomp}, the closures $V^{(1)} := |\overline{R_1}|$ and $V^{(2)} := |\overline{R_2}|$ are nonzero stationary integral $7$-varifolds in $B_{r_0}(p)$ whose supports intersect only at $\{p\}$, contradicting Wickramasekera~\cite[Theorem~19.1(a)]{Wic14} (or Ilmanen~\cite[Theorem~A]{Ilm96}). Hence $N = 1$, so every tangent cone of $|\Sigma|$ at $p$ has multiplicity~$1$ and is regular away from $0$.

Having established multiplicity~$1$, Simon's \L{}ojasiewicz uniqueness theorem~\cite{Sim83b} implies that the tangent cone $C_p = |C_p^0|$ is unique. By Alexander duality in $S^7$, $S^7 \setminus L_p$ has exactly two connected components $S^7_+$ and $S^7_-$. By Allard's regularity theorem~\cite{All72}, Simon's uniqueness of $C_p$, and the radial transversality established above, in normal polar coordinates $(s, \omega) \in (0, r) \times S^7$ via $\exp_p^{-1}$ centered at $p$ (for $r \in (0, r_0)$ sufficiently small), each spherical slice $\exp_p^{-1}(\Sigma) \cap \partial B_s^{\mathbb{R}^8}(0)$ is a single smooth normal graph $\{s \exp_q^{S^7}(h(s, q)\nu_{L_p}(q)) : q \in L_p\}$ over the scaled link $L_p \subset S^7$ with $|h(s, q)| + |\nabla_{L_p} h(s, q)| + s|\partial_s h(s, q)| \to 0$ uniformly as $s \downarrow 0$. Choose $\delta_0 > 0$ smaller than half the normal injectivity radius of $L_p$ in $S^7$, so that the spherical tubular neighborhood $N_{\delta_0}^{S^7}(L_p) \subset S^7$ is smoothly parametrized by signed normal Fermi coordinates $(q, a) \in L_p \times (-\delta_0, \delta_0) \mapsto \exp_q^{S^7}(a \nu_{L_p}(q))$, and fix a smooth cutoff $\eta \in C^\infty([0, \infty); [0, 1])$ with $\eta \equiv 1$ on $[0, 1/2]$ and $\eta \equiv 0$ on $[1, \infty)$. Defining the forward radial-preserving $C^1$ map $\Phi : B_r^{\mathbb{R}^8}(0) \setminus \{0\} \to B_r(p) \setminus \{p\}$ by $\Phi(s \exp_q^{S^7}(a \nu_{L_p}(q))) := \exp_p\big(s \exp_q^{S^7}((a + \eta(|a|/\delta_0) h(s, q))\nu_{L_p}(q))\big)$ on $(0, r) \times N_{\delta_0}^{S^7}(L_p)$ and $\Phi(s\omega) := \exp_p(s\omega)$ outside $(0, r) \times N_{\delta_0}^{S^7}(L_p)$, the differential $D\Phi$ differs from $D\exp_p$ by $O(|h| + |\nabla_{L_p} h| + s|\partial_s h|) \to 0$ uniformly as $r \downarrow 0$. Hence for small $r > 0$, $\Phi$ is a global radial-preserving $C^1$ diffeomorphism mapping $C_p \cap (B_r^{\mathbb{R}^8}(0) \setminus \{0\})$ onto $\Sigma \cap (B_r(p) \setminus \{p\})$, and its inverse $\Psi := \Phi^{-1} : B_r(p) \setminus \{p\} \to B_r^{\mathbb{R}^8}(0) \setminus \{0\}$ (extending continuously to $\Psi(p) = 0$) maps $\Sigma \cap B_r(p)$ onto $C_p \cap B_r^{\mathbb{R}^8}(0)$ with uniform global bi-Lipschitz constant $1 + o(1)$ as $r \downarrow 0$. In particular, $B_r(p) \setminus \Sigma = B_r^+(p) \sqcup B_r^-(p)$ has exactly two connected components (corresponding to $C_p^\pm := \mathbb{R}_{>0} \cdot S^7_\pm$), and since each cone sector $C_p^\pm \cap B_{2\rho}(0)$ is uniformly quasiconvex (combining radial segments inward to a smaller sphere with an arc in the connected smooth open domain $S^7_\pm$), any two interior points $x, y \in B_\rho^\pm(p)$ ($\rho \in (0, r/2]$) can be joined inside $B_{2\rho}^\pm(p)$ by a smooth curve of $g$-length at most $C\rho$ (uniformly in $\rho$ and in $x, y$; pulling back via $\Psi^{-1}$ a cone curve that leaves any boundary endpoint along the inward normal to $L_p$ in $S^7_\pm$ or radially from $0$, any $x, y \in \overline{B_\rho^\pm(p)}$ are joined by a rectifiable curve in $\overline{B_{2\rho}^\pm(p)}$ of length at most $C\rho$ whose open interior lies in $B_{2\rho}^\pm(p)$).

(2) Choose $r \in (0, r_0/2)$ so that the balls $B_{2r}(p)$ ($p \in \mathrm{Sing}(\Sigma)$) are pairwise disjoint and $B_s(p) \setminus \Sigma = B_s^+(p) \sqcup B_s^-(p)$ for all $s \in (0, 2r]$. Choose $\delta_1 \in (0, r/4)$ smaller than half the normal injectivity radius of the compact smooth manifold-with-boundary $\Sigma_{r/2} := \mathrm{Reg}(\Sigma) \setminus \bigcup_{p \in \mathrm{Sing}(\Sigma)} B_{r/2}(p)$ (so the open submanifold $\Sigma_{r/2}^{\circ} := \mathrm{Reg}(\Sigma) \setminus \bigcup_{p \in \mathrm{Sing}(\Sigma)} \overline{B_{r/2}(p)}$ admits an open normal $\delta_1$-tubular neighborhood $U_{\delta_1}^{\mathrm{reg}}(\Sigma_r) := \exp^\perp(\{v \in N\Sigma_{r/2}^{\circ} : |v|_g < \delta_1\}) \subset M^8$), and let $U_{\delta_1}(\Sigma) := U_{\delta_1}^{\mathrm{reg}}(\Sigma_r) \cup \bigcup_{p \in \mathrm{Sing}(\Sigma)} B_r(p)$ be their open union. Note that for each $p \in \mathrm{Sing}(\Sigma)$, the open overlap $O_p := U_{\delta_1}^{\mathrm{reg}}(\Sigma_r) \cap B_r(p)$ is a clipped open tubular neighborhood of the smooth annular portion $\Sigma \cap (B_r(p) \setminus \overline{B_{r/2}(p)})$ (strictly contained in $B_r(p) \setminus \overline{B_{r/4}(p)}$ since $\delta_1 < r/4$). Shrinking $\delta_1 > 0$ further if necessary, compactness of $\Sigma \cap (\overline{B_r(p)} \setminus B_{r/2}(p))$ and the radial transversality proved in~(1) ensure that along the smooth radial integral curves of $\nabla_\Sigma \rho$ on $\Sigma \cap (B_{3r/2}(p) \setminus \overline{B_{r/2}(p)})$ (parametrized as $(s, \omega) \in (r/2, 3r/2) \times L_p$), the distance function $\rho_t(s, \omega) := \operatorname{dist}_g(\exp_{(s, \omega)}(t\nu(s, \omega)), p)$ satisfies $\partial_s \rho_t > 0$ uniformly for all $|t| < \delta_1$ and exceeds $r$ near $s = 3r/2$ while remaining strictly below $r$ near $s = 3r/4$. Hence for each $t \in (-\delta_1, \delta_1) \setminus \{0\}$, the slice $\{(s, \omega) : \exp_{(s,\omega)}(t\nu(s,\omega)) \in B_r(p)\}$ is an open interval bundle $\{(s, \omega) : r/2 < s < s_*(t, \omega)\}$ over the connected link $L_p$, so $O_p \setminus \Sigma$ has exactly two connected components (corresponding to $t > 0$ and $t < 0$) contained respectively in $B_r^+(p)$ and $B_r^-(p)$. Because $\Sigma$ is connected and $\mathrm{Sing}(\Sigma)$ is finite with each $\Sigma \cap (B_r(p) \setminus \{p\})$ connected (by~(1)), $\mathrm{Reg}(\Sigma)$ is connected.
\begin{itemize}
\item If $\Sigma$ is two-sided, the global unit normal $\nu$ on $\mathrm{Reg}(\Sigma)$ splits $U_{\delta_1}^{\mathrm{reg}}(\Sigma_r) \setminus \Sigma$ into two connected sides matching $B_r^\pm(p)$ coherently on each open overlap $O_p \setminus \Sigma$, giving $U_{\delta_1}(\Sigma) \setminus \Sigma = U_{\delta_1}^+(\Sigma) \sqcup U_{\delta_1}^-(\Sigma)$. Choosing $\delta \in (0, \delta_1)$ small enough that $N_\delta(\Sigma) \subset U_{\delta_1}(\Sigma)$, we verify that the literal ambient metric neighborhood $N_\delta(\Sigma) \setminus \Sigma$ has exactly two connected components $N_\delta^\pm(\Sigma) := N_\delta(\Sigma) \cap U_{\delta_1}^\pm(\Sigma)$: for any $x \in N_\delta(\Sigma) \setminus \Sigma$, let $y \in \Sigma$ realize $\operatorname{dist}_g(x, y) = \operatorname{dist}_g(x, \Sigma) < \delta$. If $y \in \mathrm{Reg}(\Sigma)$, moving from $x$ along the minimizing geodesic toward $y$ stays in $N_\delta(\Sigma) \setminus \Sigma$ and enters an arbitrarily thin normal collar of the connected manifold $\mathrm{Reg}(\Sigma)$, connecting $x$ inside $N_\delta(\Sigma) \setminus \Sigma$ to a fixed basepoint on the same side of $\Sigma$; if $y = p \in \mathrm{Sing}(\Sigma)$, then $x \in B_\delta(p) \setminus \Sigma = B_\delta^+(p) \sqcup B_\delta^-(p) \subset N_\delta(\Sigma) \setminus \Sigma$, and moving inside the connected set $B_\delta^\pm(p)$ to a point of $B_\delta^\pm(p) \setminus B_{\delta/2}(p)$ whose nearest point on $\Sigma$ lies in $\mathrm{Reg}(\Sigma)$ (since $\Sigma$ is $C^1$-close to $C_p$ on $A_{\delta/2, \delta}$) reduces to the first case.
\item If $\Sigma$ is one-sided, taking the normal-bundle orientation double cover of the open tubular neighborhood $U_{\delta_1}^{\mathrm{reg}}(\Sigma_r)$ and gluing it to the trivial double cover $B_r(p) \times \{+, -\}$ over each $p \in \mathrm{Sing}(\Sigma)$ along the full open overlap $O_p = U_{\delta_1}^{\mathrm{reg}}(\Sigma_r) \cap B_r(p)$ (identifying the two sheets over $O_p$ coherently via the lifted unit normal matching $B_r^\pm(p) \cap O_p$) produces a smooth Riemannian double cover $\pi_\Sigma : \widetilde{U}_{\delta_1}(\Sigma) \to U_{\delta_1}(\Sigma)$; restricting to $\widetilde{N}_\delta(\Sigma) := \pi_\Sigma^{-1}(N_\delta(\Sigma))$ for $\delta \in (0, \delta_1)$ as above yields the claimed smooth Riemannian double cover over the ambient metric neighborhood $N_\delta(\Sigma)$ (preserving both the Riemannian metric and the intrinsic length metric on each sheet), with $\widetilde{N}_\delta(\Sigma) \setminus \widetilde{\Sigma} = \widetilde{N}_\delta^+(\Sigma) \sqcup \widetilde{N}_\delta^-(\Sigma)$ by the exact same nearest-point path argument applied to the two-sided lift $\widetilde{\Sigma}$.
\end{itemize}

(3) Choose $\delta > 0$ small enough that the closed metric neighborhoods $\overline{N_\delta(\Sigma_i)}$ ($1 \le i \le r$) are pairwise disjoint and satisfy~(2). For each boundary side of $W$ approaching a two-sided $\Sigma_i$ (one side if $W$ lies on only one side of $\Sigma_i$, two separate sides if $W$ lies on both sides of a non-separating $\Sigma_i$), glue a copy of $N_\delta(\Sigma_i)$ to $W$ along $N_\delta^\pm(\Sigma_i)$. For each one-sided $\Sigma_i$ adjacent to $W$, glue a copy of $\widetilde{N}_\delta(\Sigma_i)$ to $W$ along $\widetilde{N}_\delta^+(\Sigma_i) \cong N_\delta(\Sigma_i) \setminus \Sigma_i$. The resulting smooth Riemannian $8$-manifold $(\widetilde{W}, g)$ admits a smooth local Riemannian isometry $\widetilde{\pi} : \widetilde{W} \to M^8$ extending the inclusion $W \hookrightarrow M^8$, and contains the closure $\widehat{W}$ of $W$ as a compact domain with $\mathrm{int}(\widehat{W}) = W$ whose boundary components $S_j \subset \partial \widehat{W}$ are connected two-sided LSMHs in $(\widetilde{W}, g)$. Moreover, the induced Riemannian length metric on $\widehat{W} \subset (\widetilde{W}, g)$ coincides identically with the intrinsic path-metric completion $d_{\widehat{W}}$ of $(W, g)$: indeed, for any rectifiable path $\gamma : [0, 1] \to \widehat{W}$ and any $\varepsilon > 0$, choose $\rho > 0$ small enough that the closed balls $\overline{B_{2\rho}(p)} \subset \widetilde{W}$ ($p \in \mathrm{Sing}(\partial \widehat{W})$) are pairwise disjoint, each intersects only the single boundary component $S_j \subset \partial \widehat{W}$ containing $p$ (so $\widehat{W} \cap B_{2\rho}(p)$ consists of a single conical sector $\overline{B_{2\rho}^+(p)} \cap B_{2\rho}(p)$), and $C \rho \cdot \#\mathrm{Sing}(\partial \widehat{W}) < \varepsilon/2$. Iterating sequentially over the finitely many $p \in \mathrm{Sing}(\partial \widehat{W})$ visited by the current path $\gamma$, let $a_p := \inf\{t : \gamma(t) \in \overline{B_\rho(p)}\}$ and $b_p := \sup\{t : \gamma(t) \in \overline{B_\rho(p)}\}$ be the first entrance and last exit times (eliminating all intermediate excursions in $\overline{B_\rho(p)}$ at once). On the remaining finitely many subarcs of $\gamma$ outside $\bigcup_{p \in \mathrm{Sing}(\partial \widehat{W})} B_\rho(p)$, push $\gamma$ into $W$ by a sufficiently small inward normal displacement $\tau > 0$ along the smooth inward collar of $\mathrm{Reg}(\partial \widehat{W}) \setminus \bigcup_{p \in \mathrm{Sing}(\partial \widehat{W})} B_{\rho/2}(p)$ so that the displaced subarcs lie in $W$, increase total length by at most $\varepsilon/2$, and have their endpoints near $\gamma(a_p), \gamma(b_p)$ lying strictly inside $B_{2\rho}^+(p) \subset W$ (note that if $a_p = 0$ or $b_p = 1$, choose the displaced starting or ending point inside $B_{\rho}^+(p) \subset W$ arbitrarily close to $\gamma(0)$ or $\gamma(1)$). Then replace each excised segment $\gamma|_{[a_p, b_p]}$ by a smooth curve in $B_{2\rho}^+(p) \subset W$ of length at most $C\rho$ joining those exact inward-displaced endpoints (using the uniform bi-Lipschitz conical quasiconvexity of $B_{2\rho}^+(p)$ from~(1), with each replacement staying inside $B_{2\rho}(p)$ disjoint from all other $\overline{B_\rho(p')}$). This produces a continuous rectifiable path in $W$ of length $\le \operatorname{len}_g(\gamma) + \varepsilon$ with endpoints arbitrarily close to those of $\gamma$, showing that the infimum of lengths of paths in $\widehat{W}$ equals the infimum of lengths of paths in $W$ and that $\widehat{W}$ is complete under this length metric.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:bv-sep}]
\emph{Step 1: Unconstrained local area-minimality away from $\mathrm{Sing}(\partial \widehat{W})$.}
On $\mathrm{int}(\widehat{W})$, the constraint $B^+ \subset E \subset \widetilde{W} \setminus B^-$ is inactive, so $E_{\min}$ is unconstrained locally area-minimizing in $\mathrm{int}(\widehat{W})$.

Now let $x \in \mathrm{Reg}(S_j)$ for some component $S_j \subset \partial_+ \widehat{W}$. Since $S_j$ is a smoothly embedded minimal hypersurface near $x$, there exists a small geodesic ball $B_r(x) \Subset \widetilde{W} \setminus (\mathrm{Sing}(\partial \widehat{W}) \cup (\partial \widehat{W} \setminus S_j))$ in which $S_j \cap B_r(x)$ is calibrated by a smooth minimal foliation $\{S_t\}_{t \in [-\varepsilon, \varepsilon]}$ (shrinking $B_r(x)$ to lie inside the foliated region) (obtained by solving the Dirichlet problem for the minimal surface equation over $B'_r \subset T_x S_j$ with boundary values $u + t$, where the linearized operator $-\Delta_{S_j} - |A_{S_j}|^2 - \mathrm{Ric}_g(\nu, \nu)$ is strictly positive for small $r$). By the divergence theorem for Caccioppoli sets, $B^+ \cap B_r(x)$ minimizes perimeter in $B_r(x)$: for every Caccioppoli set $H \subset \widetilde{W}$ with $H \triangle B^+ \Subset B_r(x)$,
\[
\mathrm{Per}_g(H; B_r(x)) \ge \mathrm{Per}_g(B^+; B_r(x)).
\]
Now let $F \subset \widetilde{W}$ be any Caccioppoli set with $F \triangle E_{\min} \Subset B_r(x)$ (with no obstacle constraint on $F$). Because $E_{\min} \supset B^+$ and $F = E_{\min}$ outside $B_r(x)$, we have $(F \cap B^+) \triangle B^+ \Subset B_r(x)$, so $\mathrm{Per}_g(F \cap B^+; B_r(x)) \ge \mathrm{Per}_g(B^+; B_r(x))$. On the other hand, since $B_r(x) \cap B^- = \emptyset$, the union $F \cup B^+$ satisfies $B^+ \subset F \cup B^+ \subset \widetilde{W} \setminus B^-$, hence $F \cup B^+ \in \mathcal{E}(\widehat{W}; \partial_+ \widehat{W})$ and $\mathrm{Per}_g(F \cup B^+; B_r(x)) \ge \mathrm{Per}_g(E_{\min}; B_r(x))$. By the BV submodularity inequality,
\[
\mathrm{Per}_g(F \cup B^+; B_r(x)) + \mathrm{Per}_g(F \cap B^+; B_r(x)) \le \mathrm{Per}_g(F; B_r(x)) + \mathrm{Per}_g(B^+; B_r(x)),
\]
and subtracting $\mathrm{Per}_g(F \cap B^+; B_r(x)) \ge \mathrm{Per}_g(B^+; B_r(x))$ yields
\[
\mathrm{Per}_g(F; B_r(x)) \ge \mathrm{Per}_g(F \cup B^+; B_r(x)) \ge \mathrm{Per}_g(E_{\min}; B_r(x)).
\]
Thus $E_{\min}$ is unconstrained locally area-minimizing in $B_r(x)$. By exact symmetry (replacing $E_{\min}, F, B^+$ by their complements $\widetilde{W} \setminus E_{\min}, \widetilde{W} \setminus F, B^-$), $E_{\min}$ is also unconstrained locally area-minimizing in a small ball $B_r(x)$ around every $x \in \mathrm{Reg}(S_j)$ with $S_j \subset \partial_- \widehat{W}$.

Therefore, $E_{\min}$ is an unconstrained locally area-minimizing Caccioppoli set in the open manifold $\widetilde{W} \setminus \mathrm{Sing}(\partial \widehat{W})$. By De Giorgi--Federer--Simons interior regularity~\cite{Fed70, Sim83}, $V = |\partial^* E_{\min}|$ is a stationary, locally stable integral $7$-varifold in $\widetilde{W} \setminus \mathrm{Sing}(\partial \widehat{W})$ whose singular set in $\widetilde{W} \setminus \mathrm{Sing}(\partial \widehat{W})$ is discrete.

\emph{Step 2: Stationarity and local stability across $\mathrm{Sing}(\partial \widehat{W})$.}
Fix any $p \in \mathrm{Sing}(S_j) \subset \mathrm{Sing}(\partial \widehat{W})$ and any small $r > 0$ such that $B_{2r}(p) \Subset \widetilde{W}$ is disjoint from $\partial \widehat{W} \setminus S_j$. Consider the competitor $E' := E_{\min} \cup (B_r(p) \cap \widehat{W})$ (if $S_j \subset \partial_+ \widehat{W}$) or $E' := E_{\min} \setminus (B_r(p) \cap \widehat{W})$ (if $S_j \subset \partial_- \widehat{W}$). In either case $B^+ \subset E' \subset \widetilde{W} \setminus B^-$, so $E' \in \mathcal{E}(\widehat{W}; \partial_+ \widehat{W})$. Comparing $\mathrm{Per}_g(E_{\min}; \widetilde{W}) \le \mathrm{Per}_g(E'; \widetilde{W})$ gives, for a.e.\ $r$,
\[
\|V\|_g(B_r(p)) = \mathrm{Per}_g(E_{\min}; B_r(p)) \le \mathcal{H}^7_g(\partial B_r(p)) + \mathcal{H}^7_g(S_j \cap B_r(p)) \le C_1 r^7,
\]
where the last inequality uses the monotonicity formula for the stationary varifold $|S_j|$. Since $\mathrm{Sing}(\partial \widehat{W})$ is finite and $V$ is stationary in $\widetilde{W} \setminus \mathrm{Sing}(\partial \widehat{W})$, the exact same radial capacity cutoff $\eta_\varepsilon$ as in Proposition~\ref{prop:decomp} yields $|\delta_g V(X)| = O(\varepsilon^6) \to 0$ for every $X \in C_c^\infty(\widetilde{W}; T\widetilde{W})$, proving that $V$ is stationary in all of $\widetilde{W}$.

Furthermore, we verify that $V$ is stable on $B_r(p) \setminus \{p\}$ (shrinking $r > 0$ if needed so that $S_j$ is stable on $B_{2r}(p) \setminus \{p\}$ and $S_j \cap (B_{2r}(p) \setminus \{p\})$ is smooth and connected, using Lemma~\ref{lem:collar-ext}(1)). Since $\mathrm{spt}|\partial^* E_{\min}| \subset \widehat{W}$ lies on one side of the smooth minimal hypersurface $S_j \cap (B_{2r}(p) \setminus \{p\})$ inside $\widetilde{W}$ and $V$ is stationary in $B_{2r}(p) \setminus \{p\}$, the coincidence set $\mathrm{spt}\|V\| \cap S_j \cap (B_{2r}(p) \setminus \{p\})$ is closed in $S_j \cap (B_{2r}(p) \setminus \{p\})$ (since $\mathrm{spt}\|V\|$ is closed) and relatively open by the smooth-barrier strong maximum principle of Solomon--White~\cite{SW89} and White~\cite[Theorem~4(1)]{Whi10}; by connectedness of $S_j \cap (B_{2r}(p) \setminus \{p\})$, it is either empty or all of $S_j \cap (B_{2r}(p) \setminus \{p\})$:
\begin{itemize}
\item if it is empty, then $\mathrm{spt}\|V\| \cap (B_r(p) \setminus \{p\}) \subset \mathrm{int}(\widehat{W})$ is closed in $B_r(p) \setminus \{p\}$ and disjoint from $S_j$, so every smooth variation supported in a compact subset of $(B_r(p) \setminus \{p\}) \cap \mathrm{int}(\widehat{W})$ (in particular, every compactly supported variation of $\mathrm{Reg}(V) \cap (B_r(p) \setminus \{p\})$ extended to a thin tubular neighborhood disjoint from $S_j$) remains admissible in $\mathcal{E}(\widehat{W}; \partial_+ \widehat{W})$ for small parameter, giving stability of $V$ on $B_r(p) \setminus \{p\}$ directly from global minimality of $E_{\min}$;
\item if it equals all of $S_j \cap (B_{2r}(p) \setminus \{p\})$, then since $V = |\partial^* E_{\min}|$ has multiplicity~$1$ and is unconstrained locally area-minimizing near $S_j \cap (B_{2r}(p) \setminus \{p\})$, we have a disjoint decomposition $V \llcorner (B_r(p) \setminus \{p\}) = |S_j \cap (B_r(p) \setminus \{p\})| + V_{\mathrm{int}}$ with $\mathrm{spt}\|V_{\mathrm{int}}\| \subset \mathrm{int}(\widehat{W}) \cap (B_r(p) \setminus \{p\})$ disjoint from $S_j$. Here $|S_j|$ is stable on $B_r(p) \setminus \{p\}$ by local stability of $S_j$, and $V_{\mathrm{int}}$ is stable on $B_r(p) \setminus \{p\}$ since variations supported in a neighborhood of $\mathrm{spt}\|V_{\mathrm{int}}\|$ away from $S_j$ are admissible in $\mathcal{E}(\widehat{W}; \partial_+ \widehat{W})$; hence $V$ is stable on $B_r(p) \setminus \{p\}$.
\end{itemize}
Since a single point $\{p\}$ has $W^{1,2}$-capacity zero in dimension~$7$ (using radial cutoffs $\eta_\varepsilon$ with $\int_{B_{2\varepsilon}(p)} |\nabla \eta_\varepsilon|^2\, d\|V\|_g \le C \varepsilon^5 \to 0$), $V$ is stable on $\mathrm{Reg}(V) \cap B_r(p)$ (see also~\cite[Theorem~18.1]{Wic14} and~\cite[Proposition~3.1]{Li23}). Moreover, since $\mathrm{Sing}(V) \setminus \mathrm{Sing}(\partial \widehat{W})$ is discrete and $\mathrm{Sing}(\partial \widehat{W})$ is finite, $\mathrm{Sing}(V)$ is at most countable, so $\mathcal{H}^6(\mathrm{Sing}(V)) = 0$ and $V$ has no classical singularities. Thus $V$ is a stationary, locally stable integral $7$-varifold with no classical singularities in all of $\widetilde{W}$.

\emph{Step 3: Component separation.}
If $V = 0$ (which can occur when $\partial_+ \widehat{W} = \emptyset$ and $E_{\min} = \emptyset$, or when $\partial_- \widehat{W} = \emptyset$ and $E_{\min} = \widetilde{W}$), then $\mathrm{spt}\|V\| = \emptyset$ and the component conclusions hold vacuously. Assuming $V \neq 0$, Proposition~\ref{prop:decomp} decomposes $\mathrm{spt}\|V\|$ into finitely many pairwise disjoint connected closed LSMHs $\Sigma'_1, \dots, \Sigma'_L \subset \widehat{W}$, each with finite singular set. Fix any $\Sigma'_i$ and any boundary component $S_j \subset \partial \widehat{W}$. Because $\Sigma'_i \subset \widehat{W}$ lies on one side of $S_j$ inside $\widetilde{W}$ and $\mathrm{Sing}(\Sigma'_i) \cup \mathrm{Sing}(S_j)$ is finite (hence has $\mathcal{H}^5$-measure zero), Ilmanen's sharp stationary-varifold strong maximum principle~\cite[Theorem~A]{Ilm96} (and Wickramasekera~\cite[Theorem~19.1(b)]{Wic14}) rules out any nonempty intersection $\Sigma'_i \cap S_j$ confined to the finite singular set $\mathrm{Sing}(\Sigma'_i) \cup \mathrm{Sing}(S_j)$. Thus if $\Sigma'_i \cap S_j \neq \emptyset$, then $\Sigma'_i$ must intersect the connected smooth regular stratum $\mathrm{Reg}(S_j)$; applying the smooth-barrier strong maximum principle~\cite{SW89}, \cite[Theorem~4(1)]{Whi10} on $\mathrm{Reg}(S_j)$ forces $\mathrm{Reg}(S_j) \subset \Sigma'_i$, hence $S_j = \overline{\mathrm{Reg}(S_j)} \subset \Sigma'_i$. For the converse inclusion, since $\mathrm{Reg}(\Sigma'_i)$ is a connected smooth $7$-manifold (by Lemma~\ref{lem:collar-ext}(1)) and $\mathrm{Sing}(S_j)$ is finite, the punctured smooth hypersurface $R'_i := \mathrm{Reg}(\Sigma'_i) \setminus \mathrm{Sing}(S_j)$ is connected and meets $\mathrm{Reg}(S_j)$ (as $\mathrm{Reg}(S_j) \subset \Sigma'_i$ and $\mathrm{Sing}(\Sigma'_i)$ is finite); the subset $R'_i \cap S_j = R'_i \cap \mathrm{Reg}(S_j)$ is closed in $R'_i$ (since $S_j$ is closed) and relatively open in $R'_i$ (at any $x \in R'_i \cap \mathrm{Reg}(S_j)$, $\Sigma'_i$ and $S_j$ are smooth minimal hypersurfaces touching from one side, so the classical Hopf strong maximum principle forces them to agree on a neighborhood of $x$). By connectedness of $R'_i$, we obtain $R'_i \subset S_j$, and taking closures gives $\Sigma'_i = \overline{R'_i} \subset S_j$, so $\Sigma'_i = S_j$. Hence either $\Sigma'_i = S_j$ or $\Sigma'_i \cap S_j = \emptyset$.

Hence every component $\Sigma'_i$ is either equal to some $S_j \subset \partial \widehat{W}$ or strictly contained in $\mathrm{int}(\widehat{W})$ and disjoint from $\partial \widehat{W} \cup \bigcup_{\ell \neq i} \Sigma'_\ell$. In the latter case, taking $\delta > 0$ smaller than half the distance from $\Sigma'_i$ to $\partial \widehat{W} \cup \bigcup_{\ell \neq i} \Sigma'_\ell$, the neighborhood $N_\delta(\Sigma'_i) \Subset \mathrm{int}(\widehat{W})$ satisfies $\partial^* E_{\min} \cap N_\delta(\Sigma'_i) = \Sigma'_i$ (up to $\mathcal{H}^7$-null sets). Thus $\Sigma'_i$ is two-sided (its smooth unit normal points into $E_{\min}$ along $\mathrm{Reg}(\Sigma'_i)$) and $E_{\min} \cap N_\delta(\Sigma'_i)$ minimizes $\mathrm{Per}_g(\cdot; N_\delta(\Sigma'_i))$ among all Caccioppoli perturbations supported in $N_{\delta/2}(\Sigma'_i)$, i.e., $\Sigma'_i$ is locally area-minimizing on both sides.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:good-core}]
\emph{Proof of (1).} Suppose for contradiction that some $\Gamma \in \mathcal{M}_{\mathrm{fin}}$ lies in $\mathrm{int}(\widehat{U})$ and is locally area-minimizing on at least one side.
\begin{itemize}
\item If $\Gamma$ is one-sided in $\widehat{U}$, cutting $\widehat{U}$ along $\Gamma$ produces a connected domain $\widehat{U}' \in \mathcal{A}$ (the new boundary component $\widetilde{\Gamma}$ is inward locally area-minimizing by assumption, and the existing boundary components of $\partial \widehat{U}$ remain inward locally area-minimizing at scales smaller than $\operatorname{dist}_g(\Gamma, \partial \widehat{U})$) with $\operatorname{Vol}_g(\widehat{U}') = \operatorname{Vol}_g(\widehat{U})$ and $\#\pi_0(\partial \widehat{U}') = \#\pi_0(\partial \widehat{U}) + 1$, contradicting the choice of $\widehat{U}$.
\item If $\Gamma$ is two-sided and separating in $\widehat{U}$, cutting $\widehat{U}$ along $\Gamma$ yields two connected domains $\widehat{W}^+, \widehat{W}^-$, and keeping the component $\widehat{W}^+$ on the minimizing side gives $\widehat{W}^+ \in \mathcal{A}$ with $\operatorname{Vol}_g(\widehat{W}^+) < \operatorname{Vol}_g(\widehat{U})$, contradicting minimality of $\operatorname{Vol}_g(\widehat{U})$.
\item If $\Gamma$ is two-sided and non-separating in $\widehat{U}$, cutting $\widehat{U}$ along $\Gamma$ produces a connected compact domain $\widehat{U}' \Subset \widetilde{U}'$ with two new boundary components $\Gamma^+, \Gamma^-$ (both isometric to $\Gamma$), where $\Gamma^+$ is inward locally area-minimizing in $\widehat{U}'$. If $\Gamma^-$ is also inward locally area-minimizing, then $\widehat{U}' \in \mathcal{A}$ has the same volume and two more boundary components, a contradiction. Otherwise, $\Gamma^-$ is not inward locally area-minimizing in $\widehat{U}'$. Set $\partial_- \widehat{U}' := \Gamma^-$ and $\partial_+ \widehat{U}' := \partial \widehat{U}' \setminus \Gamma^- = \Gamma^+ \sqcup \partial \widehat{U}$, and let $E_{\min} \in \mathcal{E}(\widehat{U}'; \partial_+ \widehat{U}')$ minimize $\mathrm{Per}_g(E; \widetilde{U}')$. Because $\Gamma^-$ is not inward locally area-minimizing, there exists an admissible perturbation of $B^+ \cup \widehat{U}'$ near $\Gamma^-$ with perimeter strictly smaller than $\mathcal{H}^7_g(\Gamma^-)$, so $\mathrm{Per}_g(E_{\min}; \widetilde{U}') < \mathcal{H}^7_g(\Gamma^-)$. On the other hand, $E_{\min}$ cannot equal $B^+$ (modulo null sets), since $\mathrm{Per}_g(B^+; \widetilde{U}') = \mathcal{H}^7_g(\Gamma^+) + \mathcal{H}^7_g(\partial \widehat{U}) \ge \mathcal{H}^7_g(\Gamma^+) = \mathcal{H}^7_g(\Gamma^-)$, nor can $E_{\min}$ equal $B^+ \cup \widehat{U}'$, since $\mathrm{Per}_g(B^+ \cup \widehat{U}'; \widetilde{U}') = \mathcal{H}^7_g(\Gamma^-)$. By the Constancy Theorem on the connected open set $\mathrm{int}(\widehat{U}')$, $\partial^* E_{\min} \cap \mathrm{int}(\widehat{U}') \neq \emptyset$. By Lemma~\ref{lem:bv-sep}, $\mathrm{spt}(\partial^* E_{\min})$ contains a closed connected two-sided LSMH $\Sigma' \subset \mathrm{int}(\widehat{U}') \subset \mathrm{int}(\widehat{U})$ which is locally area-minimizing on both sides. Cutting $\widehat{U}$ along $\Sigma'$ (keeping one component if $\Sigma'$ separates, or the whole cut manifold if not) produces an element of $\mathcal{A}$ strictly improving $(\operatorname{Vol}_g, -\#\pi_0(\partial))$, a contradiction.
\end{itemize}

\emph{Proof of (2).} Suppose for contradiction that $\Gamma_1, \Gamma_2 \in \mathcal{M}_{\mathrm{fin}}$ are disjoint hypersurfaces in $\mathrm{int}(\widehat{U})$. Cut $\widehat{U}$ along $\Gamma_1 \cup \Gamma_2$ and select a connected component $\widehat{W}$ of the cut manifold whose boundary $\partial \widehat{W}$ contains at least one component $S'_1$ coming from $\Gamma_1$ and at least one component $S'_2$ coming from $\Gamma_2$. Such a component exists: choose any continuous curve $\gamma : [0, 1] \to \mathrm{int}(\widehat{U})$ with $\gamma(0) \in \Gamma_1$ and $\gamma(1) \in \Gamma_2$, set $t_2 := \inf\{t \in [0, 1] : \gamma(t) \in \Gamma_2\} > 0$ and $t_1 := \sup\{t \in [0, t_2] : \gamma(t) \in \Gamma_1\} < t_2$; then $\gamma((t_1, t_2))$ lies in a single connected component $W$ of $\mathrm{int}(\widehat{U}) \setminus (\Gamma_1 \cup \Gamma_2)$ whose closure meets $\Gamma_1$ at $\gamma(t_1)$ and $\Gamma_2$ at $\gamma(t_2)$. By (1), neither $S'_1$ nor $S'_2$ is inward locally area-minimizing in $\widehat{W}$. Set $\partial_- \widehat{W} := S'_1$ and $\partial_+ \widehat{W} := \partial \widehat{W} \setminus S'_1$ (which contains $S'_2$), and let $E_{\min} \in \mathcal{E}(\widehat{W}; \partial_+ \widehat{W})$ minimize $\mathrm{Per}_g(E; \widetilde{W})$.
\begin{itemize}
\item $E_{\min} \neq B^+ \cup \widehat{W}$, because $S'_1$ is not inward locally area-minimizing in $\widehat{W}$, so pushing $B^+ \cup \widehat{W}$ inward near $S'_1$ strictly decreases perimeter.
\item $E_{\min} \neq B^+$, because $S'_2 \subset \partial_+ \widehat{W}$ is not inward locally area-minimizing in $\widehat{W}$, so adding a small inward competitor $K \subset N_\delta(S'_2) \cap \widehat{W}$ to $B^+$ produces an admissible set $B^+ \cup K \in \mathcal{E}(\widehat{W}; \partial_+ \widehat{W})$ with $\mathrm{Per}_g(B^+ \cup K; \widetilde{W}) < \mathrm{Per}_g(B^+; \widetilde{W})$.
\end{itemize}
Hence $0 < \operatorname{Vol}_g(E_{\min} \cap \widehat{W}) < \operatorname{Vol}_g(\widehat{W})$, so by the Constancy Theorem $\partial^* E_{\min} \cap \mathrm{int}(\widehat{W}) \neq \emptyset$. By Lemma~\ref{lem:bv-sep}, $\mathrm{spt}(\partial^* E_{\min})$ contains a closed connected two-sided LSMH $\Sigma' \subset \mathrm{int}(\widehat{W}) \subset \mathrm{int}(\widehat{U})$ which is locally area-minimizing on both sides, contradicting (1).

\emph{Proof of (3).} Let $\Gamma \in \mathcal{M}_{\mathrm{fin}}$ lie in $\mathrm{int}(\widehat{U})$.
\begin{itemize}
\item If $\Gamma$ were two-sided and non-separating in $\widehat{U}$, cutting $\widehat{U}$ along $\Gamma$ yields a connected domain $\widehat{W}$ with boundary $\Gamma^+ \sqcup \Gamma^- \sqcup \partial \widehat{U}$. By (1), neither $\Gamma^-$ nor $\Gamma^+$ is inward locally area-minimizing in $\widehat{W}$. Minimizing $\mathrm{Per}_g$ in $\mathcal{E}(\widehat{W}; \Gamma^+ \sqcup \partial \widehat{U})$ as in (2) produces an interior component $\Sigma' \subset \mathrm{int}(\widehat{W}) = \mathrm{int}(\widehat{U}) \setminus \Gamma$, contradicting (2).
\item Suppose $\Gamma$ is two-sided and separating in $\widehat{U}$, so cutting along $\Gamma$ produces two connected domains $\widehat{W}_1, \widehat{W}_2$ with $\partial \widehat{W}_i = \Gamma^{(i)} \sqcup \partial_i$ ($i = 1, 2$), where $\Gamma^{(i)}$ is isometric to $\Gamma$ and $\partial_1 \sqcup \partial_2 = \partial \widehat{U}$. On $\widehat{W}_1$, let $E_{\min}$ minimize $\mathrm{Per}_g$ in $\mathcal{E}(\widehat{W}_1; \partial_1)$. Since $\Gamma^{(1)}$ is not inward locally area-minimizing by (1), $E_{\min} \neq B^+ \cup \widehat{W}_1$ and $\mathrm{Per}_g(E_{\min}; \widetilde{W}_1) < \mathcal{H}^7_g(\Gamma)$. If $\partial^* E_{\min} \cap \mathrm{int}(\widehat{W}_1) \neq \emptyset$, Lemma~\ref{lem:bv-sep} would produce an interior component in $\mathrm{int}(\widehat{U}) \setminus \Gamma$, contradicting (2). By the Constancy Theorem on connected $\mathrm{int}(\widehat{W}_1)$, we must have $E_{\min} = B^+$, so $\mathcal{H}^7_g(\partial_1) = \mathrm{Per}_g(B^+; \widetilde{W}_1) < \mathcal{H}^7_g(\Gamma)$. Symmetrically, $\mathcal{H}^7_g(\partial_2) < \mathcal{H}^7_g(\Gamma)$. Since every $S_j \subset \partial \widehat{U}$ lies in $\partial_1$ or $\partial_2$, $\mathcal{H}^7_g(\Gamma) > \max_{1 \le j \le q} \mathcal{H}^7_g(S_j)$.
\item Suppose $\Gamma$ is one-sided in $\widehat{U}$. Cutting $\widehat{U}$ along $\Gamma$ gives a connected domain $\widehat{W}$ with boundary $\widetilde{\Gamma} \sqcup \partial \widehat{U}$, where $\widetilde{\Gamma}$ is the two-sided double cover of $\Gamma$ ($\mathcal{H}^7_g(\widetilde{\Gamma}) = 2\mathcal{H}^7_g(\Gamma)$) and is not inward locally area-minimizing by (1). Minimizing $\mathrm{Per}_g$ in $\mathcal{E}(\widehat{W}; \partial \widehat{U})$ as above forces $E_{\min} = B^+$ and hence $2\mathcal{H}^7_g(\Gamma) = \mathcal{H}^7_g(\widetilde{\Gamma}) > \mathcal{H}^7_g(\partial \widehat{U}) \ge \max_{1 \le j \le q} \mathcal{H}^7_g(S_j)$. \qedhere
\end{itemize}
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:nonempty-bdry}]
Suppose for contradiction that $\partial \widehat{U} = \emptyset$, so $\widehat{U} = M^8$. By Proposition~\ref{prop:good-core}(2), any two elements of $\mathcal{M}_{\mathrm{fin}}$ intersect. Let $\omega_p := \omega_p(M^8, g)$ ($p \in \mathbb{Z}_{\ge 1}$) denote the Almgren--Pitts $p$-widths of $(M^8, g)$ with $\mathbb{Z}_2$ coefficients.

\emph{Step 1: Realization of $\omega_p$ by a single element of $\mathcal{M}_{\mathrm{fin}}$.}
Following~\cite[Lemma~3.1 and Lemma~3.2]{Li23} and matching Section~\ref{sec:collar}, for $x \in M^8$ and $m \in \mathbb{Z}_{\ge 1}$, call a collection of $5^m$ concentric open geodesic annuli $\{A(x, s_j, r_j)\}_{j=1}^{5^m}$ ($A(x, s_j, r_j) := B_{r_j}(x) \setminus \overline{B_{s_j}(x)}$) \emph{admissible} if $0 < s_j < r_j$ for all $j$, $s_j > 40 r_{j+1}$ for $1 \le j < 5^m$, and there exists $\eta > 0$ such that $4 r_1 + \eta < \mathrm{inj}_g(x)$ and $\overline{B_{4r_1 + \eta}^g(x)} \Subset M^8$ (with no upper bound on the aspect ratio $r_j / s_j$). We record the exact discrete annular selection and interior regularity theorem used both here (on the closed manifold $(M^8, g)$, i.e.\ $\partial N = \emptyset$) and in Section~\ref{sec:collar}: given any pulled-tight discrete minimizing sequence $\mathcal{S} = \{\varphi_i : (Z_i)_0 \to \mathcal{Z}_7(M^8; \mathbb{Z}_2)\}$ (where $\mathcal{Z}_7(M^8; \mathbb{Z}_2) := \mathcal{Z}_7^0(M^8; \mathbb{Z}_2)$ denotes the mod~$2$ boundary cycle space as in~\cite{MN17}) defined on a sequence of varying finite cubical subcomplexes $Z_i \subset I(m, k_i)$ of bounded dimension $m$ with fineness $\mathbf{f}_{\mathbf{M}}(\varphi_i) \to 0$ whose Almgren extensions $\Psi_i$ belong to a fixed $p$-sweepout class $\mathcal{P}$ with width $L(\mathcal{S}) > 0$ (and critical set $\mathbf{C}(\mathcal{S})$ consisting solely of stationary varifolds of mass $L(\mathcal{S})$), the self-contained greedy arbitrary-aspect-ratio annular covering and anchor-cycle discrete deformation proved in Lemma~\ref{lem:rel-selection} (applied to the pulled-tight discrete sequence $\mathcal{S}$ in the boundaryless case $\partial N = \emptyset$, whose proof uses no results from Sections~\ref{sec:core}--\ref{sec:mcf}) produces a stationary varifold $V \in \mathbf{C}(\mathcal{S})$ with $\|V\|_g(M^8) = L(\mathcal{S})$ which is $\mathbb{Z}_2$ almost minimizing in the $\mathcal{F}$-sense within $\mathcal{Z}_7^0(M^8; \mathbb{Z}_2)$ in at least one annulus of every admissible collection of $5^m$ concentric separated annuli around every $x \in M^8$. Moreover, this $5^m$-annulus almost-minimizing property immediately implies that for every $x \in M^8$ there exists $r_x \in (0, \mathrm{inj}_g(x)/4)$ such that $V$ is $\mathbb{Z}_2$ $\mathcal{F}$-almost minimizing in \emph{every} open geodesic annulus $A(x, s, r) \Subset B_{r_x}(x) \setminus \{x\}$ (otherwise one could inductively construct $5^m$ concentric separated annuli $\{A(x, s_j, r_j)\}_{j=1}^{5^m}$ with $s_j > 40 r_{j+1}$ in none of which $V$ is $\mathcal{F}$-almost minimizing, a contradiction). Applying the self-contained local mod-$2$ almost-minimizing optimal regularity theorem proved in Proposition~\ref{prop:local-am-reg} (with ambient manifold $(D, \hat h) = (M^8, g)$ and open set $U = M^8$; its proof uses only local constrained mod-$2$ minimization, Schoen--Simon--Wickramasekera regularity, and Lemma~\ref{lem:local-twosided}, with no other results from Sections~\ref{sec:core}--\ref{sec:mcf}), $V$ is a stationary integral $7$-varifold of optimal regularity ($\mathrm{Sing}(V)$ finite, no classical singularities). In addition, in every open annulus $A$ where $V$ is $\mathbb{Z}_2$ $\mathcal{F}$-almost minimizing, $V$ is directly $g$-stable on $\mathrm{Reg}(V) \cap A$: if some smooth ambient vector field $X \in C_c^\infty(A \setminus \mathrm{Sing}(V); TM^8)$ generating a $1$-parameter diffeomorphism group $\{\psi_t\}_{t \in [-t_0, t_0]}$ had strictly negative second variation $\delta^2_g V(X, X) = -2\alpha < 0$, then by continuity of the second variation in the varifold topology there exist $t_1 \in (0, t_0]$ and $\gamma_0 > 0$ such that $\frac{d^2}{dt^2}\|(\psi_t)_\# W\|_g(M^8) \le -\alpha$ for all $|t| \le t_1$ and all $W \in \mathcal{V}_7(M^8)$ with $\mathbf{F}(W, V) < \gamma_0$; for any sufficiently close almost-minimizing approximant $T_i$ ($\mathbf{F}(|T_i|, V) \le \varepsilon_i < \min(\gamma_0, \frac{1}{4}\alpha t_1^2)$), choosing the sign $\sigma_i \in \{+1, -1\}$ so that $\sigma_i \frac{d}{dt}\big|_{t=0}\|(\psi_t)_\# |T_i|\|_g \le 0$ makes $t \in [0, t_1] \mapsto \|(\psi_{\sigma_i t})_\# |T_i|\|_g$ strictly decreasing with terminal drop at least $\frac{1}{2}\alpha t_1^2 > \varepsilon_i$, so a fine $\delta_i$-$\mathcal{F}$-discretization of $t \mapsto (\psi_{\sigma_i t})_\# T_i$ contradicts $\mathcal{F}$-almost-minimality in $A$. Thus any stationary varifold $V$ satisfying the $5^m$-annulus almost-minimizing property---which we call \emph{Property $(m)_{\mathrm{AM}}$} (in at least one of every admissible collection of $5^m$ concentric separated annuli $\{A(x, s_j, r_j)\}_{j=1}^{5^m}$ around every $x \in M^8$, $V$ is $\mathbb{Z}_2$ $\mathcal{F}$-almost minimizing)---has optimal regularity, no classical singularities, and also satisfies the \emph{annular stability property}, which we call \emph{Property $(m)_{\mathrm{stab}}$}: in at least one of every admissible collection of $5^m$ concentric separated annuli $\{A(x, s_j, r_j)\}_{j=1}^{5^m}$ around every $x \in M^8$, $V$ is $g$-stable on $\mathrm{Reg}(V) \cap A(x, s_j, r_j)$.

By Yangyang Li~\cite[Proposition~3.2]{Li23} (parameter-dimension reduction to $m = 2p+1$ via the $p$-skeleton and cubical regular neighborhoods in $I^{2p+1}$), for every $p \ge 1$ we have $\omega_p = \omega_{p, 2p+1}(M^8, g)$, so the above selection and interior regularity theorem produces a stationary integral $7$-varifold $V_p$ with $\|V_p\|_g(M^8) = \omega_p$, optimal regularity, no classical singularities, Property $(2p+1)_{\mathrm{AM}}$, and hence Property $(2p+1)_{\mathrm{stab}}$. In particular, around every $x \in M^8$ there exists $r_x > 0$ such that $V_p$ is stable on $\mathrm{Reg}(V_p) \cap (B_{r_x}(x) \setminus \{x\})$: otherwise, since every compactly supported destabilizing normal variation on $\mathrm{Reg}(V_p) \cap (B_r(x) \setminus \{x\})$ is supported inside a single annulus $A(x, s, r') \Subset B_r(x) \setminus \{x\}$ for some $0 < s < r' < r$, one could inductively construct $5^{2p+1}$ nested admissible annuli $\{A(x, s_j, r_j)\}_{j=1}^{5^{2p+1}}$ with $s_j > 40 r_{j+1}$ on each of which $V_p$ is unstable, contradicting Property $(2p+1)_{\mathrm{stab}}$. By zero $W^{1,2}$-capacity of $\{x\}$ in dimension~$7$, $V_p$ is locally stable everywhere in $M^8$. By Proposition~\ref{prop:decomp} and the Singular Frankel Property (Proposition~\ref{prop:good-core}(2)), $\mathrm{spt}\|V_p\|$ must be a single connected hypersurface $\Sigma_p \in \mathcal{M}_{\mathrm{fin}}$, so
\[
\omega_p = m_p \mathcal{H}^7_g(\Sigma_p), \qquad \Sigma_p \in \mathcal{M}_{\mathrm{fin}}, \quad m_p \in \mathbb{Z}_{\ge 1}.
\]

\emph{Step 2: Strict monotonicity $\omega_p < \omega_{p+1}$ for all $p \ge 1$ (Singular Lusternik--Schnirelmann).}
We adapt Marques--Neves~\cite[Theorem~6.1]{MN17} to dimension~$8$ using~\cite[Lemma~3.2]{Li23}. Suppose for contradiction that $\omega_p = \omega_{p+1}$ for some $p \ge 1$. Let $\mathbf{S}$ be the set of all single-component stationary integral $7$-varifolds $V = m|\Sigma|$ ($\Sigma \in \mathcal{M}_{\mathrm{fin}}$, $m \in \mathbb{Z}_{\ge 1}$) with $\|V\|_g(M^8) \le \omega_{p+1}$ (by Proposition~\ref{prop:decomp} and Proposition~\ref{prop:good-core}(2), every nonzero locally stable stationary integral $7$-varifold with no classical singularities and mass $\le \omega_{p+1}$ in $(M^8, g)$ belongs to $\mathbf{S}$), and let $\mathbf{T}$ be the set of all mod~$2$ flat cycles $T \in \mathcal{Z}_7(M^8; \mathbb{Z}_2)$ with $\mathbf{M}(T) \le \omega_{p+1}$ such that either $T = 0$ or $\mathrm{spt}(T) \subset \Sigma$ for a single $\Sigma \in \mathcal{M}_{\mathrm{fin}}$.
\begin{itemize}
\item Since $\mathcal{M}_{\mathrm{fin}}$ is finite and $\delta := \min_{\Sigma \in \mathcal{M}_{\mathrm{fin}}} \mathcal{H}^7_g(\Sigma) > 0$, $\mathbf{S}$ is finite.
\item For any nonzero $T \in \mathbf{T}$ with $\mathrm{spt}(T) \subset \Sigma$ ($\Sigma \in \mathcal{M}_{\mathrm{fin}}$), on the open manifold $M^8 \setminus \mathrm{Sing}(\Sigma)$ the mod~$2$ Constancy Theorem for rectifiable mod~$2$ flat chains~\cite[Theorem~26.27 and Section~42]{Sim83} on the connected smooth hypersurface $\mathrm{Reg}(\Sigma)$ gives $T \llcorner \mathrm{Reg}(\Sigma) = c [[\mathrm{Reg}(\Sigma)]]$ with $c \in \{0, 1\}$. Since $\mathcal{H}^7_g(\mathrm{Sing}(\Sigma)) = 0$ and $T$ is rectifiable, $T = [[\Sigma]]$. Thus $\#\mathbf{T} \le 1 + \#\mathcal{M}_{\mathrm{fin}} < \infty$. Moreover, if $T_i \in \mathcal{Z}_7(M^8; \mathbb{Z}_2)$ has $\mathbf{F}(|T_i|, \mathbf{S}) \to 0$, then passing to a subsequence $|T_i| \rightharpoonup m|\Sigma| \in \mathbf{S}$ and $T_i \xrightarrow{\mathcal{F}} T_\infty \in \mathcal{Z}_7(M^8; \mathbb{Z}_2)$ with $\mathrm{spt}(T_\infty) \subset \Sigma$ (hence $T_\infty \in \mathbf{T}$); thus~\cite[Claim~6.2]{MN17} holds directly: for every $\varepsilon > 0$ there exists $\eta_1 > 0$ such that $\mathbf{F}(|T|, \mathbf{S}) \le 2\eta_1 \implies \mathcal{F}(T, \mathbf{T}) < \varepsilon$.
\end{itemize}

By~\cite[Proposition~3.6]{MN17} (since $\mathbf{T}$ is finite), choose $\varepsilon > 0$ such that every continuous loop $\gamma : S^1 \to \mathcal{Z}_7(M^8; \mathbb{Z}_2)$ inside $B_\varepsilon^{\mathcal{F}}(\mathbf{T})$ is homologically trivial, and choose the corresponding $\eta_1 > 0$. By~\cite[Proposition~3.2]{Li23}, $\omega_{p+1} = \omega_{p+1, 2p+3}(M^8, g)$. Take a minimizing sequence of flat-continuous $(p+1)$-sweepouts $\{\Phi_i^0\} \subset \mathcal{P}_{p+1, 2p+3}$ ($\mathrm{dmn}(\Phi_i^0) = X_i \subset I(2p+3, n_i)$, with no concentration of mass), first apply Almgren--Pitts discretization and interpolation~\cite[Theorems~3.9 and~3.10]{MN17} to obtain an $\mathbf{F}$-continuous minimizing sequence $\{\widehat{\Phi}_i^0\} \subset \mathcal{P}_{p+1, 2p+3}$ flat-homotopic to $\{\Phi_i^0\}$ with $\limsup_i \sup_{x \in X_i}\mathbf{M}(\widehat{\Phi}_i^0(x)) = \omega_{p+1}$, next apply the continuous pull-tight deformation~\cite[Proposition~2.7]{MN17} (flow of $\mathbf{F}$-continuous ambient vector fields preserving homotopy class and $\mathbf{F}$-continuity) to obtain a pulled-tight $\mathbf{F}$-continuous minimizing sequence $\{\widehat{\Phi}_i\} \subset \mathcal{P}_{p+1, 2p+3}$ whose critical set consists solely of stationary varifolds of mass $\omega_{p+1}$, and then, for each \emph{fixed} $i$, discretize the fixed $\mathbf{F}$-continuous map $\widehat{\Phi}_i$ on the fixed compact complex $X_i$ via the self-contained fixed-map refined-cell discretization of Lemma~\ref{lem:rel-selection}(d) (in the boundaryless case $\partial N = \emptyset$; cf.~\cite[Theorem~3.9]{MN17}), choosing subdivision integers $l_i \ge k_i \ge 1$ sufficiently large and $\delta_i \in (0, 1/i)$ sufficiently small that the discrete map $\varphi_i : X_i(l_i)_0 \to \mathcal{Z}_7(M^8; \mathbb{Z}_2)$ simultaneously satisfies $\mathbf{f}_{\mathbf{M}}(\varphi_i) < 1/i$, $\sup_{v \in X_i(l_i)_0} \mathcal{F}(\varphi_i(v) - \widehat{\Phi}_i(v)) < 1/i$, $\max_{v \in X_i(l_i)_0} \mathbf{M}(\varphi_i(v)) \le \sup_{x \in X_i} \mathbf{M}(\widehat{\Phi}_i(x)) + 1/i$, and the explicit diagonal cellwise varifold bound
\[
\sup_{\alpha \in X_i(l_i)}\, \sup_{y \in \alpha,\; v \in \alpha_0} \mathbf{F}\big(|\varphi_i(v)|, |\widehat{\Phi}_i(y)|\big) < \frac{1}{i}.
\]
Setting $\mathcal{S} := \{\varphi_i\}$, this explicit diagonal bound $\mathbf{F}(|\varphi_i(v_i)|, |\widehat{\Phi}_i(v_i)|) < 1/i \to 0$ directly implies $\mathbf{C}(\mathcal{S}) = \mathbf{C}(\{\widehat{\Phi}_i\})$ without inferring varifold convergence from flat closeness along a varying sequence; in particular, $\mathbf{C}(\mathcal{S})$ consists solely of stationary varifolds of mass $\omega_{p+1}$. Moreover, the $\mathbf{M}$-continuous Almgren extensions $\Psi_i : X_i \to \mathcal{Z}_7(M^8; \mathbb{Z}_2)$ of $\varphi_i$ on $X_i(l_i)$ are flat-homotopic to $\widehat{\Phi}_i$ (hence $\Psi_i \in \mathcal{P}_{p+1, 2p+3}$) with $\sup_{x \in X_i} \mathbf{F}(|\Psi_i(x)|, |\varphi_i(\alpha_0)|) \to 0$ uniformly over vertices $\alpha_0$ of every cell $\alpha \in X_i(l_i)$ containing $x$ (by~\cite[Theorem~3.10]{MN17} and $\mathbf{f}_{\mathbf{M}}(\varphi_i) \to 0$). Define $Y_i \subset X_i(l_i)$ to be the cubical subcomplex of cells all of whose vertices satisfy $\mathbf{F}(|\varphi_i(x)|, \mathbf{S}) \ge \eta_1$, and $Z_i := \overline{X_i \setminus Y_i}$. By uniform cell-wise $\mathbf{F}$-closeness of $\Psi_i$ to $\varphi_i$, every $y \in Y_i$ satisfies $\mathbf{F}(|\Psi_i(y)|, \mathbf{S}) \ge \eta_1 - o_i(1)$ and every $z \in Z_i$ satisfies $\mathbf{F}(|\Psi_i(z)|, \mathbf{S}) < 2\eta_1$ for all sufficiently large $i$. By the exact relative cup-product argument of~\cite[Claim~6.3]{MN17}, $(\Psi_i)|_{Y_i} \in \mathcal{P}_{p, 2p+3}$ for all sufficiently large $i$.

Now restrict the pulled-tight discrete maps $\varphi_i$ directly to the cubical subcomplexes $Y_i$: set $\tilde\varphi_i := \varphi_i|_{(Y_i)_0}$ and $\widetilde{\mathcal{S}} := \{\tilde\varphi_i\}$, and explicitly take the restriction $(\Psi_i)|_{Y_i} \in \mathcal{P}_{p, 2p+3}$ of the already-constructed $\mathbf{M}$-continuous extension $\Psi_i$ as the $\mathbf{M}$-continuous extension of $\tilde\varphi_i$ on $Y_i$ (retaining the uniform cellwise mass oscillation bound $\sup_{\alpha \in Y_i,\, y \in \alpha,\, u \in \alpha_0}\mathbf{M}_g(\Psi_i|_{Y_i}(y) - \tilde\varphi_i(u)) \le C_0(2p+3)\,\mathbf{f}_{\mathbf{M}}(\varphi_i) = o(1)$ as $i \to \infty$, which directly verifies the $o(1)$ cellwise mass oscillation hypothesis in the generalized assertion of Lemma~\ref{lem:rel-selection}). Then $L(\widetilde{\mathcal{S}}) := \limsup_{i \to \infty} \max_{y \in (Y_i)_0} \mathbf{M}(\tilde\varphi_i(y)) \in [\omega_p, \omega_{p+1}]$ forces $L(\widetilde{\mathcal{S}}) = \omega_p = \omega_{p+1}$. Because every vertex value $\tilde\varphi_i(y) = \varphi_i(y)$ ($y \in (Y_i)_0 \subset X_i(l_i)_0$) is literally a vertex value of $\varphi_i$, every critical sequence of $\widetilde{\mathcal{S}}$ is directly a critical sequence of $\mathcal{S}$, giving the exact inclusion $\mathbf{C}(\widetilde{\mathcal{S}}) \subset \mathbf{C}(\mathcal{S})$ without any approximation gap; in particular, $\mathbf{C}(\widetilde{\mathcal{S}})$ consists solely of stationary varifolds of mass $\omega_{p+1}$ satisfying $\mathbf{F}(V, \mathbf{S}) \ge \eta_1 > 0$. Applying the discrete annular selection and interior regularity theorem recorded in Step~1 (with parameter dimension $m = 2p+3$, applied directly to the pulled-tight discrete sequence $\widetilde{\mathcal{S}} = \{\tilde\varphi_i\}$ on the varying cubical subcomplexes $Y_i \subset I(2p+3, n_i + l_i)$, using the boundaryless case of Lemma~\ref{lem:rel-selection} Step~3) yields a stationary integral $7$-varifold $V \in \mathbf{C}(\widetilde{\mathcal{S}})$ with $\|V\|_g(M^8) = \omega_{p+1}$, optimal regularity, no classical singularities, Property $(2p+3)_{\mathrm{AM}}$, and hence Property $(2p+3)_{\mathrm{stab}}$, which is therefore locally stable everywhere in $M^8$. By Proposition~\ref{prop:decomp}, $V \in \mathbf{S}$, contradicting $\mathbf{F}(V, \mathbf{S}) \ge \eta_1 > 0$. Thus $\omega_p < \omega_{p+1}$ for all $p \ge 1$.

\emph{Step 3: Counting contradiction.}
By the Gromov--Guth sublinear upper bound~\cite[Theorem~5.1]{MN17}, there exists $C = C(M^8, g) > 0$ such that $\omega_p \le C p^{1/8}$ for all $p \ge 1$. Since $\omega_1 < \omega_2 < \dots < \omega_p$ are pairwise distinct and each $\omega_k = m_k \mathcal{H}^7_g(\Sigma_k)$ has $m_k \le \lfloor C p^{1/8} / \delta \rfloor$, we obtain
\[
p = \#\{\omega_1, \dots, \omega_p\} \le (\#\mathcal{M}_{\mathrm{fin}}) \cdot \frac{C}{\delta}\, p^{1/8},
\]
a contradiction for sufficiently large $p$. Therefore $\partial \widehat{U} \neq \emptyset$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:sing-smp}]
Suppose for contradiction that $p \in S_1 \cap S_2$.

\emph{Step 1: Exclusion of regular touching.}
If $p \in \mathrm{Reg}(S_1) \cap \mathrm{Reg}(S_2)$, the classical Hopf maximum principle implies $c_2 \le c_1$, contradicting $c_1 < c_2$. Suppose $p \in \mathrm{Reg}(S_1) \cap \mathrm{Sing}(S_2)$. By~(1), $V_2$ has bounded generalized mean curvature $|\vec{H}_g(V_2)|_g = |c_2|$ across $p$, so any varifold tangent cone $C_2$ of $V_2$ at $p$ is a stationary integral $7$-cone in $\mathbb{R}^8$. Because $S_2 = \partial \Omega_2 \subset \overline{\Omega_1}$, $\mathrm{spt}\|C_2\|$ lies inside the closed half-space $H^+ \subset \mathbb{R}^8$ bounded by $T_p S_1$, with $0 \in \mathrm{spt}\|C_2\| \cap \partial H^+$. By Solomon--White~\cite{SW89} / White~\cite[Theorem~4(2)]{Whi10}, $C_2 = m|\partial H^+|$ for some integer $m \ge 1$. By hypothesis~(3), $m = 1$, so $C_2 = 1|\partial H^+|$ is a multiplicity-one hyperplane. Applying Allard's regularity theorem for bounded mean curvature~\cite{All72} directly implies $p \in \mathrm{Reg}(S_2)$, a contradiction. Symmetrically, $p \in \mathrm{Sing}(S_1) \cap \mathrm{Reg}(S_2)$ is impossible. Hence $p \in \mathrm{Sing}(S_1) \cap \mathrm{Sing}(S_2)$ is an isolated touching point: $S_1 \cap S_2 \cap B_{r_0}(p) = \{p\}$ for small $r_0 > 0$.

\emph{Step 2: Simultaneous blow-up and uniform graphical separation (without tangent-cone uniqueness).}
Let $s_j \downarrow 0$ be any sequence of scales. By Allard's monotonicity formula (using $|\vec{H}_g(V_i)|_g = |c_i|$), passing to a subsequence, the rescaled varifolds $(s_j^{-1}\exp_p^{-1}(V_1),\, s_j^{-1}\exp_p^{-1}(V_2))$ converge simultaneously to a pair of tangent cones $(C_1, C_2)$ in $\mathbb{R}^8$. By hypothesis~(3) (and Allard's regularity theorem~\cite{All72}, since $p \in \mathrm{Sing}(S_i)$), $C_1 = |C_1^0|$ and $C_2 = |C_2^0|$ are multiplicity-one regular non-flat stable minimal hypercones whose links $L_1 := C_1^0 \cap S^7$ and $L_2 := C_2^0 \cap S^7$ are connected closed smooth minimal hypersurfaces in the round sphere $S^7$ ($\mathrm{Ric}_{S^7} = 6 g_{S^7} > 0$). By Frankel's theorem on $S^7$, $L_1 \cap L_2 \neq \emptyset$, so $C_1^0$ and $C_2^0$ touch at a regular point in $\mathbb{R}^8 \setminus \{0\}$ while ordered on one side (since $\Omega_2 \subset \Omega_1$); by the classical Hopf strong maximum principle on $S^7$ and connectedness of $L_1, L_2$, we obtain $L_1 = L_2$ and hence $C_1^0 = C_2^0 =: C$ is a single multiplicity-one regular stable minimal hypercone with connected smooth link $L_C := C \cap S^7$. Because both rescaled varifolds converge with multiplicity~$1$ and rescaled mean curvatures $s_j |c_i| \to 0$ to the smooth hypersurface $C \cap A_{1/8, 8}$, Allard's regularity theorem~\cite{All72} and interior Schauder estimates imply that for all sufficiently large $j$, both $s_j^{-1}\exp_p^{-1}(S_1) \cap A_{1/2, 2}$ and $s_j^{-1}\exp_p^{-1}(S_2) \cap A_{1/2, 2}$ are the restrictions to $A_{1/2, 2}$ of smooth normal graphs over $C \cap A_{1/4, 4}$ with $C^3$-norms tending to $0$; consequently, $s_j^{-1}\exp_p^{-1}(S_2) \cap A_{1/2, 2}$ is the restriction of a positive smooth normal graph over $s_j^{-1}\exp_p^{-1}(S_1) \cap A_{1/3, 3}$ with $C^3$-norm tending to $0$.

Since this holds along every sequence $s_j \downarrow 0$, a contradiction argument yields $r_0 > 0$ and a smooth positive function $u : S_1 \cap (B_{r_0}(p) \setminus \{p\}) \to (0, \infty)$ such that the normal graph $x \mapsto \exp_x(u(x)\nu_{\mathrm{in}, 1}(x))$ maps $S_1 \cap (B_{r_0}(p) \setminus \{p\})$ diffeomorphically into $S_2 \cap (B_{2r_0}(p) \setminus \{p\})$ covering $S_2 \cap (B_{r_0/2}(p) \setminus \{p\})$, with scale-invariant $C^3$-norm
\[
\|u\|_{C^3_*(A_{r/2, 2r})} := r^{-1}\|u\|_{L^\infty(A_{r/2, 2r})} + \|\nabla u\|_{L^\infty(A_{r/2, 2r})} + r\|\nabla^2 u\|_{L^\infty(A_{r/2, 2r})} + r^2\|\nabla^3 u\|_{L^\infty(A_{r/2, 2r})} \xrightarrow{r \downarrow 0} 0
\]
(in particular $u(x) = o(\operatorname{dist}_g(x, p))$), and $\sup_{A_{r/2, 2r} \cap S_1}(r|A_{S_1}| + r^2|\nabla A_{S_1}|) \le C_1$ uniformly for $r \in (0, r_0)$.

\emph{Step 3: Doubling scale selection and graphical pullback to an exact PDE on $C_p$.}
Let $M(r) := \sup_{\partial B_r(p) \cap S_1} u > 0$ and $\widetilde{M}(r) := \sup_{0 < s \le r} M(s)$. Since $u(x) = o(\operatorname{dist}_g(x, p))$, we have $\widetilde{M}(r) \to 0$ as $r \downarrow 0$. Consider two exhaustive cases:
\begin{itemize}
\item \emph{Case A:} $\widetilde{M}(2r) > 4 \widetilde{M}(r)$ for all sufficiently small $r \in (0, r_1]$. Iterating gives $\widetilde{M}(2^{-k} r_1) < 4^{-k} \widetilde{M}(r_1)$, so $M(r) \le C r^2$ for all $r \in (0, r_1]$. Choose any sequence $r_j \downarrow 0$ and set $D_j := r_j^2$ and $\beta_j := c_2 - c_1$.
\item \emph{Case B:} There exists a sequence $\rho_j \downarrow 0$ with $\widetilde{M}(2\rho_j) \le 4 \widetilde{M}(\rho_j)$. For each $j$, since $M(s) \to 0$ as $s \downarrow 0$, choose $r_j \in (0, \rho_j]$ attaining $M(r_j) = \widetilde{M}(\rho_j)$. If $2 r_j \le \rho_j$, then $\widetilde{M}(2r_j) \le \widetilde{M}(\rho_j) = M(r_j)$; if $2 r_j > \rho_j$, then $2 r_j \le 2\rho_j$, so $\widetilde{M}(2r_j) \le \widetilde{M}(2\rho_j) \le 4 \widetilde{M}(\rho_j) = 4 M(r_j)$. In either subcase, $M(s) \le 4 M(r_j)$ for all $s \in (0, 2 r_j]$. Set $D_j := M(r_j) + r_j^2$ and $\beta_j := \frac{r_j^2}{D_j}(c_2 - c_1) \in [0, c_2 - c_1]$.
\end{itemize}
Passing to a subsequence along the selected scales $r_j \downarrow 0$, the rescaled hypersurfaces $\widetilde{S}_{1, j} := r_j^{-1}\exp_p^{-1}(S_1)$ converge in $C^\infty_{\mathrm{loc}}(\mathbb{R}^8 \setminus \{0\})$ with multiplicity~$1$ to a single regular non-flat stable minimal hypercone $C_p \subset \mathbb{R}^8$ (with connected smooth link $L_p := C_p \cap S^7$). Consequently, on every compact subset $K \Subset (B_2(0) \setminus \{0\}) \cap C_p$, for all sufficiently large $j$ there is a smooth normal-graph embedding $\Psi_j : K \to \widetilde{S}_{1, j}$ (the restriction to $K$ of a smooth diffeomorphism from a neighborhood of $K$ in $C_p$ onto its image in $\widetilde{S}_{1, j}$) with $\Psi_j \to \mathrm{id}_K$ in $C^3(K)$ (in particular $|\Psi_j(y)| = |y|(1 + o_j(1))$ uniformly on $K$). Define the pulled-back normalized height function directly on $K$:
\[
v_j(y) := \frac{u\big(\exp_p(r_j \Psi_j(y))\big)}{D_j}, \qquad y \in K.
\]
For all sufficiently large $j$ (so that $|r_j \Psi_j(y)| < 2 r_j$ on $K$), we have $0 < v_j(y) \le C_*$ uniformly on $K$ (with $C_* = 4C$ in Case~A and $C_* = 4$ in Case~B). Because $H_g^{\mathrm{out}}(\mathrm{graph}_{S_1}(u \nu_{\mathrm{in}, 1})) - H_g^{\mathrm{out}}(S_1) = c_2 - c_1$ is a smooth quasilinear second-order elliptic operator whose linearization at $u = 0$ is $-L_{S_1} = -(\Delta_{S_1} + |A_{S_1}|^2 + \mathrm{Ric}_g(\nu, \nu))$, rescaling by $r_j^{-1}$ and applying the fundamental theorem of calculus to the difference of the two CMC equations yields an exact linear elliptic PDE on $K$:
\[
\mathcal{L}_j v_j := -a_j^{ab}(y) \nabla_a \nabla_b v_j - b_j^a(y) \nabla_a v_j - d_j(y) v_j = \beta_j \in [0, c_2 - c_1],
\]
whose coefficients are uniformly elliptic with uniform $C^1(K)$ bounds and converge in $C^1(K)$ as $j \to \infty$ to the coefficients of $-L_{C_p} = -\Delta_{C_p} - |A_{C_p}|^2$ (using $\|u\|_{C^3_*(A_{r/2, 2r})} \to 0$ and $\Psi_j \to \mathrm{id}_K$ in $C^3(K)$). By interior Schauder estimates~\cite{GT01}, a diagonal subsequence converges in $C^2_{\mathrm{loc}}((B_2(0) \setminus \{0\}) \cap C_p)$ to a smooth function $v_\infty \in C^\infty((B_2(0) \setminus \{0\}) \cap C_p)$ and a constant $\beta_\infty \in [0, c_2 - c_1]$ satisfying
\[
0 \le v_\infty \le C_* \quad \text{on } (B_2(0) \setminus \{0\}) \cap C_p, \qquad -L_{C_p} v_\infty = \beta_\infty \ge 0.
\]
Moreover, $v_\infty \not\equiv 0$: in Case~A, $\beta_\infty = c_2 - c_1 > 0$ forces $v_\infty \not\equiv 0$; in Case~B, picking $x_j \in \partial B_{r_j}(p) \cap S_1$ with $u(x_j) = M(r_j)$ and writing $r_j^{-1}\exp_p^{-1}(x_j) = \Psi_j(y_j)$ with $y_j \in C_p$ and $|y_j| \to 1$, passing to a subsequence $y_j \to y_\infty \in \partial B_1(0) \cap C_p$ and using uniform convergence $v_j \to v_\infty$ on $A_{3/4, 5/4} \cap C_p$ gives
\[
v_\infty(y_\infty) + \frac{\beta_\infty}{c_2 - c_1} = \lim_{j \to \infty}\left(v_j(y_j) + \frac{\beta_j}{c_2 - c_1}\right) = \lim_{j \to \infty} \frac{M(r_j) + r_j^2}{D_j} = 1,
\]
so either $v_\infty(y_\infty) > 0$ or $\beta_\infty > 0$. By the strong maximum principle on the connected smooth manifold $(B_2(0) \setminus \{0\}) \cap C_p$, $v_\infty > 0$ everywhere.

\emph{Step 4: Exact radial ODE contradiction.}
Let $\mu_1$ be the lowest eigenvalue of $-\Delta_{L_p} - |A_{L_p}|^2$ on $L_p \subset S^7$, with positive eigenfunction $\varphi_1 > 0$. Since $C_p$ is non-flat ($|A_{L_p}| \not\equiv 0$), testing the Rayleigh quotient with $\varphi \equiv 1$ gives $\mu_1 \le -\mathcal{H}^6(L_p)^{-1}\int_{L_p} |A_{L_p}|^2\, d\mathcal{H}^6 < 0$, while stability of $C_p$ in $\mathbb{R}^8$~\cite{Sim68} gives $\mu_1 \ge -\frac{25}{4}$:
\[
-\frac{25}{4} \le \mu_1 < 0.
\]
The larger indicial root $\gamma_+ := \frac{-5 + \sqrt{25 + 4\mu_1}}{2}$ of $\gamma(\gamma + 5) = \mu_1$ therefore satisfies
\[
-\frac{5}{2} \le \gamma_+ < 0, \qquad \text{and in particular} \qquad 6 + 2\gamma_+ = 1 + \sqrt{25 + 4\mu_1} \ge 1.
\]
Define $w(r) := \int_{L_p} v_\infty(r\omega) \varphi_1(\omega)\, d\mathcal{H}^6(\omega)$ for $r \in (0, 2)$. Then $0 < w(r) \le C_0$ is strictly positive and bounded on $(0, 1]$, and multiplying $-L_{C_p} v_\infty = \beta_\infty \ge 0$ by $\varphi_1$ and integrating over $L_p$ yields
\[
-w''(r) - \frac{6}{r} w'(r) + \frac{\mu_1}{r^2} w(r) \ge 0 \qquad \forall\, r \in (0, 1].
\]
Set $f(r) := r^{-\gamma_+} w(r) > 0$. Using $\gamma_+(\gamma_+ + 5) = \mu_1$, a direct computation gives
\[
-\frac{d}{dr}\!\left(r^{6 + 2\gamma_+} f'(r)\right) = r^{6 + \gamma_+}\!\left(-w''(r) - \frac{6}{r} w'(r) + \frac{\mu_1}{r^2} w(r)\right) \ge 0 \qquad \forall\, r \in (0, 1].
\]
Thus $h(r) := r^{6 + 2\gamma_+} f'(r)$ is non-increasing on $(0, 1]$, so $L_0 := \lim_{r \downarrow 0} h(r) \in (-\infty, +\infty]$ exists.
\begin{itemize}
\item If $L_0 > 0$, then for small $r > 0$ we have $f'(r) \ge c_* r^{-(6 + 2\gamma_+)}$ with $c_* = \frac{1}{2}\min(L_0, 1) > 0$. Since $6 + 2\gamma_+ \ge 1$, integrating from $r$ to $r_1$ yields $f(r_1) - f(r) \ge c_* \int_r^{r_1} s^{-(6 + 2\gamma_+)}\, ds \to +\infty$ as $r \downarrow 0$, contradicting $f(r) > 0$.
\item Hence $L_0 \le 0$. Since $h$ is non-increasing, $h(r) \le 0$ for all $r \in (0, 1]$, so $f'(r) \le 0$ on $(0, 1]$. Consequently $f(r) \ge f(1) > 0$ for all $r \in (0, 1]$, whence
\[
w(r) = r^{\gamma_+} f(r) \ge f(1)\, r^{\gamma_+} \xrightarrow{r \downarrow 0} +\infty \qquad (\text{since } \gamma_+ < 0),
\]
contradicting the bound $w(r) \le C_0$ on $(0, 1]$.
\end{itemize}
Thus $S_1 \cap S_2 = \emptyset$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:pmc-barriers}]
For each $c > 0$, the minimization of $\mathcal{F}_c(E)$ over $\{K_0 \subset E \subset \widehat{U}\}$ splits independently across the $q$ pairwise disjoint collars $N_{\delta_0/2}(S_j) \cap \widehat{U}$. By BV compactness and lower semicontinuity of perimeter, the set of $\mathcal{F}_c$-minimizers is nonempty and compact in $L^1(\widehat{U})$, so $\operatorname{Vol}_g(E)$ attains its minimum and maximum over all $\mathcal{F}_c$-minimizers. By standard BV submodularity (if $E_1, E_2$ minimize $\mathcal{F}_c$, so do $E_1 \cap E_2$ and $E_1 \cup E_2$), any two minimizers achieving the minimum volume must coincide a.e.\ (otherwise their intersection would be a minimizer of strictly smaller volume); this yields a unique (modulo null sets) minimal minimizer $E_c^-$ (contained a.e.\ in every minimizer) and symmetrically a unique maximal minimizer $E_c^+$ (containing every minimizer a.e.). Moreover, for $0 < c_1 < c_2$, comparing $\mathcal{F}_{c_1}(E_{c_1}^- \cup E_{c_2}^+) + \mathcal{F}_{c_2}(E_{c_1}^- \cap E_{c_2}^+) \le \mathcal{F}_{c_1}(E_{c_1}^-) + \mathcal{F}_{c_2}(E_{c_2}^+) - (c_2 - c_1)\operatorname{Vol}_g(E_{c_2}^+ \setminus E_{c_1}^-)$ forces
\[
E_{c_2}^+ \subset E_{c_1}^- \qquad \text{(up to null sets)} \qquad \forall\, 0 < c_1 < c_2.
\]

\emph{Step 1: Area bounds and $L^1$ convergence $E_c^- \to \widehat{U}$ as $c \downarrow 0$.}
Since $K_0 \supset \widehat{U} \setminus N_{\delta_0/2}(\partial \widehat{U})$, $\widehat{U}$ is admissible, and each $S_j$ is inward locally area-minimizing in the larger open collar $N_{\delta_0}(S_j) \cap \widehat{U}$ (which contains $\overline{N_{\delta_0/2}(S_j)} \cap \widehat{U}$ and hence captures any perimeter of $E_c^-$ lying on $\partial K_0$), we have on each $N_{\delta_0}(S_j)$:
\[
\begin{aligned}
\mathcal{H}^7_g(S_j) \le \mathrm{Per}_g(E_c^-; N_{\delta_0}(S_j)) &\le \mathcal{H}^7_g(S_j) + c \operatorname{Vol}_g\big((N_{\delta_0/2}(S_j) \cap \widehat{U}) \setminus E_c^-\big) \\
&\le \mathcal{H}^7_g(S_j) + c \operatorname{Vol}_g(N_{\delta_0/2}(S_j) \cap \widehat{U}).
\end{aligned}
\]
Let $E_0 := \lim_{c_i \downarrow 0} E_{c_i}^-$ in $L^1(\widehat{U})$ along any sequence $c_i \downarrow 0$. Then $K_0 \subset E_0 \subset \widehat{U}$ and $\mathrm{Per}_g(E_0; \widetilde{U}) \le \liminf \mathrm{Per}_g(E_{c_i}^-; \widetilde{U}) = \mathrm{Per}_g(\widehat{U}; \widetilde{U})$. Because each $S_j$ is inward locally area-minimizing on the larger collar $N_{\delta_0}(S_j) \cap \widehat{U}$, every Caccioppoli set $F$ satisfying $\widehat{U} \setminus N_{\delta_0}(\partial \widehat{U}) \subset F \subset \widehat{U}$ satisfies $\mathrm{Per}_g(F; \widetilde{U}) \ge \mathrm{Per}_g(\widehat{U}; \widetilde{U}) = \mathrm{Per}_g(E_0; \widetilde{U})$. Moreover, since $\widehat{U} \setminus N_{\delta_0/2}(\partial \widehat{U}) \subset K_0 \subset E_0$, we have $\mathrm{spt}(\partial^* E_0) \subset \overline{N_{\delta_0/2}(\partial \widehat{U})}$, which stays at distance $\ge \delta_0/2 > 0$ from $\partial(\widehat{U} \setminus N_{\delta_0}(\partial \widehat{U}))$. Thus the local unconstrained minimization and separation arguments of Lemma~\ref{lem:bv-sep} Steps~1--3 apply directly on the open neighborhood $\widetilde{U} \setminus (\widehat{U} \setminus N_{\delta_0}(\partial \widehat{U}))$ (whose only active obstacle boundary is the minimal boundary $\partial \widehat{U}$), showing that every component of $\mathrm{spt}|D\mathbf{1}_{E_0}|$ is either some $S_j \subset \partial \widehat{U}$ or a closed connected LSMH in $N_{\delta_0}(\partial \widehat{U}) \cap \mathrm{int}(\widehat{U})$. By choice of $\delta_0$, $N_{\delta_0}(\partial \widehat{U}) \cap \mathrm{int}(\widehat{U})$ contains no element of $\mathcal{M}_{\mathrm{fin}}$. Hence $\mathrm{spt}|D\mathbf{1}_{E_0}| \subset \partial \widehat{U}$, and since $K_0 \subset E_0$, the Constancy Theorem gives $E_0 = \widehat{U}$. Thus $\operatorname{Vol}_g(\widehat{U} \setminus E_c^-) \to 0$ as $c \downarrow 0$.

\emph{Step 2: Strict separation from $\partial K_0$ for small $c$.}
Take any $x \in \mathrm{spt}(\partial^* E_c^-)$ with $\operatorname{dist}_g(x, \partial \widehat{U}) \ge \eta_0/2$, and any $r \in (0, \eta_0/4)$ (so $B_r(x) \subset \mathrm{int}(\widehat{U})$). Since $E_c^- \cup B_r(x)$ still satisfies $K_0 \subset E_c^- \cup B_r(x) \subset \widehat{U}$, it is admissible even if $x \in \partial K_0$. Comparing $\mathcal{F}_c(E_c^-) \le \mathcal{F}_c(E_c^- \cup B_r(x))$ yields, for a.e.\ $r \in (0, \eta_0/4)$,
\[
\mathcal{H}^7_g(\partial^* E_c^- \cap B_r(x)) \le \mathcal{H}^7_g(\partial B_r(x) \setminus E_c^-) + c \operatorname{Vol}_g(B_r(x) \setminus E_c^-).
\]
Writing $W_r := B_r(x) \setminus E_c^-$ and adding $\mathcal{H}^7_g(\partial B_r(x) \setminus E_c^-)$ to both sides, the local isoperimetric inequality on $(\widetilde{U}, g)$ gives
\[
c_{\mathrm{iso}} |W_r|^{7/8} \le \mathrm{Per}_g(W_r) \le 2 \frac{d}{dr}|W_r| + c |W_r|.
\]
Using a uniform local Riemannian volume bound $|W_r| \le \operatorname{Vol}_g(B_r(x)) \le C_g r^8$ on $\widehat{U}$, for $c \le c_1$ small enough that $c (C_g (\eta_0/4)^8)^{1/8} \le \frac{1}{2} c_{\mathrm{iso}}$, we obtain $\frac{d}{dr}|W_r| \ge \frac{1}{4} c_{\mathrm{iso}} |W_r|^{7/8}$, hence $\frac{d}{dr}(|W_r|^{1/8}) \ge \frac{c_{\mathrm{iso}}}{32}$, whence $\operatorname{Vol}_g(\widehat{U} \setminus E_c^-) \ge |W_{\eta_0/4}| \ge (\frac{c_{\mathrm{iso}} \eta_0}{128})^8 > 0$. Since $\operatorname{Vol}_g(\widehat{U} \setminus E_c^-) \to 0$ as $c \downarrow 0$, there exists $c_{\max} \in (0, c_1]$ such that for all $c \in (0, c_{\max}]$, $\mathrm{spt}|\partial^* E_c^-| \subset N_{\eta_0/2}(\partial \widehat{U})$. In particular, replacing $E_c^-$ by its canonical density-$1$ representative $E_c^{\mathrm{open}} := (E_c^-)^{(1)}$ (the set of points of Lebesgue density~$1$), on the open neighborhood $\widehat{U} \setminus \overline{N_{\eta_0/2}(\partial \widehat{U})} \Supset K_0$ we have $|\partial^* E_c^-| = 0$ and $K_0 \subset_{\mathrm{ess}} E_c^-$, so by the Constancy Theorem $K_0 \Subset \mathrm{int}(E_c^{\mathrm{open}})$ (since $\operatorname{dist}_g(K_0, \partial \widehat{U}) = \eta_0$). Below we write $E_c^-$ for this canonical representative $(E_c^-)^{(1)}$ (so that $K_0 \Subset \mathrm{int}(E_c^-)$ holds pointwise, and once Step~3 establishes local density bounds on $\mathrm{spt}|\partial^* E_c^-|$, $E_c^-$ is open with $\partial E_c^- = \mathrm{spt}|\partial^* E_c^-|$). Because $\mathrm{spt}|\partial^* E_c^-| \subset N_{\eta_0/2}(\partial \widehat{U}) \Subset N_{\delta_0/2}(\partial \widehat{U})$, the Step~1 bound on $N_{\delta_0}(S_j)$ now holds identically on $N_{\delta_0/2}(S_j)$, establishing~(3).

\emph{Step 3: Strict separation from $\partial \widehat{U}$ and optimal regularity.}
Fix $c \in (0, c_{\max}]$. Since $K_0 \Subset \mathrm{int}(E_c^-)$, $E_c^-$ is a \emph{locally unconstrained} $\mathcal{F}_c$-minimizer on $\mathrm{int}(\widehat{U}) \setminus K_0$, meaning $\mathcal{F}_c(E_c^-) \le \mathcal{F}_c(F)$ for every Caccioppoli set $F \subset \widehat{U}$ with $F \triangle E_c^- \Subset \mathrm{int}(\widehat{U}) \setminus K_0$. We first exclude touching at any regular boundary point $p \in \mathrm{Reg}(S_j) \subset \partial \widehat{U}$ via a smooth PMC barrier cap. Choose a sufficiently small smooth geodesic disk $D_0 \subset \mathrm{Reg}(S_j)$ centered at $p$ (parametrized as a smooth normal graph over a small ball $B'_r \subset T_p S_j$ so that $B_{2r}(p) \cap K_0 = \emptyset$ and the Dirichlet Jacobi operator $-L_{S_j}$ on $D_0$ is strictly positive), and solve the Dirichlet prescribed-mean-curvature equation $H_g^{\mathrm{out}}(\mathrm{graph}_{D_0}(u \nu_{\mathrm{in}})) = \frac{c}{2}$ on $D_0$ with $u = 0$ on $\partial D_0$. Since $H_g^{\mathrm{out}}(S_j) = 0 < \frac{c}{2}$, the solution satisfies $u > 0$ on $\mathrm{int}(D_0)$, so the smooth barrier cap $S_{\mathrm{bar}} := \mathrm{graph}_{D_0}(u \nu_{\mathrm{in}})$ bows strictly into $\mathrm{int}(\widehat{U})$ and encloses an open cap $D := \{\exp_x(t \nu_{\mathrm{in}}(x)) : x \in \mathrm{int}(D_0),\; 0 < t < u(x)\} \subset \mathrm{int}(\widehat{U}) \setminus K_0$ with $p \in \mathrm{int}(D_0) = \mathrm{int}_{S_j}(\partial D \cap S_j)$. The leaves $S_\tau := \mathrm{graph}_{D_0}(\tau u \nu_{\mathrm{in}})$ ($\tau \in [0, 1]$) foliate $D$ smoothly away from the codimension-$2$ rim $\partial D_0$, with outward unit normal field $X$ (pointing toward $S_j$) satisfying $|X|_g \equiv 1$ and $\operatorname{div}_g(X) = -H_g^{\mathrm{out}}(S_\tau) \ge -\frac{3}{4} c$ on $D$ (shrinking $r$ if needed). Applying Gauss--Green on $D'_\varepsilon := (E_c^- \cap D) \setminus N_\varepsilon(\partial D_0)$ (where $X$ is smooth up to the boundary, the outward normal $\nu_{D'}$ satisfies $\nu_{D'} = -X$ on $\partial^* D' \cap S_{\mathrm{bar}}$ and $\langle X, \nu_{D'} \rangle \le 1$ on $\partial^* D' \cap \partial^* E_c^-$, and the flux across $\partial N_\varepsilon(\partial D_0) \cap D$ is $O(\varepsilon) \to 0$ as $\varepsilon \downarrow 0$ since $\partial D_0$ has codimension~$2$) and letting $\varepsilon \downarrow 0$ yields on $D' := E_c^- \cap D$:
\[
-\frac{3}{4} c \operatorname{Vol}_g(D') \le \int_{D'} \operatorname{div}_g(X)\, dV_g \le \mathcal{H}^7_g(\partial^* D' \cap \partial^* E_c^-) - \mathcal{H}^7_g(\partial^* D' \cap S_{\mathrm{bar}}).
\]
Hence replacing $E_c^-$ by the admissible set $E_c^- \setminus D$ ($K_0 \subset E_c^- \setminus D \subset \widehat{U}$) gives
\[
\mathcal{F}_c(E_c^- \setminus D) - \mathcal{F}_c(E_c^-) \le \mathcal{H}^7_g(\partial^* D' \cap S_{\mathrm{bar}}) - \mathcal{H}^7_g(\partial^* D' \cap \partial^* E_c^-) - c \operatorname{Vol}_g(D') \le -\frac{c}{4} \operatorname{Vol}_g(D').
\]
By $\mathcal{F}_c$-minimality of $E_c^-$, $\operatorname{Vol}_g(D') = 0$, so $E_c^- \cap D = \emptyset$ and hence $\mathrm{spt}(\partial^* E_c^-) \cap \mathrm{Reg}(\partial \widehat{U}) = \emptyset$.

Thus $\mathrm{spt}(\partial^* E_c^-) \cap \partial \widehat{U} \subset \mathrm{Sing}(\partial \widehat{U})$ is at most finite. On $\widetilde{U} \setminus (K_0 \cup \mathrm{Sing}(\partial \widehat{U}))$, $E_c^-$ is locally unconstrained $\mathcal{F}_c$-minimizing (every perturbation compactly supported in a sufficiently small ball $B_r(x) \Subset \mathrm{int}(\widehat{U}) \setminus K_0$ around any $x \in \mathrm{spt}(\partial^* E_c^-) \setminus \mathrm{Sing}(\partial \widehat{U})$ remains admissible), so by classical regularity for boundaries minimizing area plus volume~\cite{GMT83, Mas74, Mor03, Tam82}, $|\partial^* E_c^-|$ is a multiplicity-one locally stable PMC hypersurface ($H_g^{\mathrm{out}} \equiv c$) with discrete singularities in $\widetilde{U} \setminus \mathrm{Sing}(\partial \widehat{U})$, and at every singular point $q \in \mathrm{Sing}(\partial E_c^-) \setminus \mathrm{Sing}(\partial \widehat{U})$ every tangent cone is a multiplicity-one regular area-minimizing hypercone.

Now fix any $p \in \mathrm{Sing}(S_j) \cap \mathrm{spt}(\partial^* E_c^-)$. For any small $r > 0$ (with $B_{2r}(p) \cap K_0 = \emptyset$), comparing $E_c^-$ with the admissible set $E_c^- \setminus B_r(p)$ gives $\mathrm{Per}_g(E_c^-; B_r(p)) \le \mathcal{H}^7_g(\partial B_r(p)) + c\operatorname{Vol}_g(B_r(p)) \le C r^7$, so the radial capacity cutoff of Proposition~\ref{prop:decomp} shows that $V_c := |\partial^* E_c^-|$ has global generalized first variation $\delta_g V_c(X) = -c \int_{E_c^-} \operatorname{div}_g(X)\, dV_g$ across $\{p\}$ (i.e., $\vec{H}_g(V_c) = c\nu_{\mathrm{out}}$ globally on $\widetilde{U}$), and is locally stable on $B_r(p) \setminus \{p\}$ (since $\mathrm{spt}(\partial^* E_c^-) \cap \mathrm{Reg}(S_j) = \emptyset$, all compactly supported variations in $B_r(p) \setminus \{p\}$ remain admissible). Fix a geodesic normal coordinate ball $B_{r_*}(p) \Subset \widetilde{U} \setminus K_0$ with $r_* \in (0, \frac{1}{2}\mathrm{inj}_g(p))$ (on which $\exp_p^{-1}$ is a smooth diffeomorphism onto $B_{r_*}(0) \subset \mathbb{R}^8$). Let $V = \lim_{i \to \infty} r_i^{-1}\exp_p^{-1}(V_c \llcorner B_{r_*}(p))$ be any varifold tangent cone of $V_c$ at $p$ (passing to a subsequence so that $\widetilde{E}_i := r_i^{-1}\exp_p^{-1}(E_c^- \cap B_{r_*}(p))$, defined on the expanding Euclidean balls $B_{r_*/r_i}(0) \uparrow \mathbb{R}^8$, converges in $L^1_{\mathrm{loc}}(\mathbb{R}^8)$). Then $V$ is a nonzero stationary integral $7$-cone in $\mathbb{R}^8$ (since $r_i c \to 0$) supported in the closed $\widehat{U}$-side $\overline{E_+}$ of the unique multiplicity-one regular minimal tangent cone $C_p$ of $S_j$ at $p$ (Lemma~\ref{lem:collar-ext}(1)), with $0 \in \mathrm{spt}\|V\| \cap C_p$.
\begin{itemize}
\item Since $V$ and $|C_p|$ are stationary integral $7$-varifolds in $\mathbb{R}^8$ with $\mathrm{spt}\|V\| \subset \overline{E_+}$ and $0 \in \mathrm{spt}\|V\| \cap C_p$, the support intersection $\mathrm{spt}\|V\| \cap C_p$ cannot be confined to $\{0\}$ (otherwise $\mathrm{spt}\|V\| \cap C_p = \{0\}$ would have $\mathcal{H}^5$-measure zero, contradicting Ilmanen's strong maximum principle for stationary integral hypersurface varifolds~\cite[Theorem~A]{Ilm96}). Hence $\mathrm{spt}\|V\|$ intersects the connected smooth hypersurface $C_p \setminus \{0\}$, so the smooth one-sided maximum principle of Solomon--White~\cite{SW89} implies $C_p \subset \mathrm{spt}\|V\|$. Because $V$ is an integral $7$-varifold, at $\mathcal{H}^7$-a.e.\ $x \in C_p \setminus \{0\}$ the approximate tangent plane of $V$ equals $T_x C_p$ and the integer density $\Theta^7(\|V\|, x)$ is at least~$1$. Setting $m := \operatorname{ess\,inf}_{x \in C_p \setminus \{0\}} \Theta^7(\|V\|, x) \in \mathbb{Z}_{\ge 1}$ gives $m|C_p| \le V$, so $V_0 := V - m|C_p|$ is a nonnegative stationary integral $7$-cone supported in $\overline{E_+}$. By definition of $m$, the set $\{x \in C_p \setminus \{0\} : \Theta^7(\|V\|, x) = m\}$ has positive $\mathcal{H}^7$-measure, so picking any point $x_0$ in this set gives $\Theta^7(\|V_0\|, x_0) = 0$ and hence $x_0 \notin \mathrm{spt}\|V_0\|$ (since $\Theta^7(\|V_0\|, \cdot) \ge 1$ everywhere on $\mathrm{spt}\|V_0\|$ by monotonicity and integrality). By Solomon--White~\cite{SW89} / White~\cite[Theorem~4(1)]{Whi10} on the connected smooth hypersurface $C_p \setminus \{0\}$, $\mathrm{spt}\|V_0\| \cap (C_p \setminus \{0\}) = \emptyset$. If $V_0 \neq 0$, then since $V_0$ is a cone, $\mathrm{spt}\|V_0\| \cap C_p = \{0\}$ has $\mathcal{H}^5$-measure zero, contradicting~\cite[Theorem~A]{Ilm96}. Thus $V_0 = 0$ and $V = m|C_p|$.
\item To prove $m = 1$ using purely admissible inward competitors, fix any compact smooth disk $D \Subset \mathrm{Reg}(C_p) \cap A_{1/2, 1}$ with smooth boundary $\partial D$, a smaller disk $D_0 \Subset \mathrm{int}(D)$, and small $\delta > 0$ so that the closed one-sided tubular box $Q_\delta := \{y + t\nu_{C_p}^{\mathrm{in}}(y) : y \in D,\, 0 \le t \le \delta\} \subset \overline{E_+} \cap A_{1/4, 2}$ has top face $D_\delta := \{y + \delta\nu_{C_p}^{\mathrm{in}}(y) : y \in D\}$ of area $(1 + O(\delta))\mathcal{H}^7(D)$ and lateral wall $L_\delta := \{y + t\nu_{C_p}^{\mathrm{in}}(y) : y \in \partial D,\, 0 \le t \le \delta\}$ of area $O(\delta)$. For all sufficiently large $i$ (with $r_*/r_i > 4$), the rescaled boundary $S_j^{(i)} := r_i^{-1}\exp_p^{-1}(S_j \cap B_{r_*}(p))$ converges smoothly to $C_p$ on $A_{1/4, 2}$ as a normal graph $t = h_i(y)$ over $D$ with $\|h_i\|_{C^1(D)} \to 0$; setting $\widehat{U}^{(i)} := r_i^{-1}\exp_p^{-1}(\widehat{U} \cap B_{r_*}(p))$ and $Q_\delta^{(i)} := \{y + t\nu_{C_p}^{\mathrm{in}}(y) : y \in D,\, h_i(y) \le t \le \delta\} \subset \overline{\widehat{U}^{(i)}} \cap B_3(0)$, the competitor obtained by deleting $\exp_p(r_i Q_\delta^{(i)}) \Subset B_{r_*}(p) \subset \widetilde{U} \setminus K_0$ from $E_c^-$ (whose rescaling inside $B_{r_*/r_i}(0)$ is $\widetilde{E}_i' := \widetilde{E}_i \setminus Q_\delta^{(i)} \subset \widetilde{E}_i \subset \widehat{U}^{(i)}$) is admissible for the $\mathcal{F}_c$-minimization problem of $E_c^-$. Deleting $Q_\delta^{(i)}$ removes all perimeter of $\widetilde{E}_i$ inside $\mathrm{int}(Q_\delta^{(i)})$ without introducing any perimeter on the bottom obstacle face $S_j^{(i)} \cap \partial Q_\delta^{(i)}$ (since $\widetilde{E}_i' = \emptyset$ on both sides of $S_j^{(i)}$ there), decreases volume ($\operatorname{Vol}_{g_i}(\widetilde{E}_i') \le \operatorname{Vol}_{g_i}(\widetilde{E}_i)$), and adds at most $\mathcal{H}^7_{g_i}(D_\delta) + \mathcal{H}^7_{g_i}(L_\delta^{(i)})$ on the top and lateral faces (where $L_\delta^{(i)} := \{y + t\nu_{C_p}^{\mathrm{in}}(y) : y \in \partial D,\, h_i(y) \le t \le \delta\}$ has $\mathcal{H}^7_{g_i}(L_\delta^{(i)}) \to \mathcal{H}^7(L_\delta) = O(\delta)$). Since $\mathrm{spt}(\partial^* \widetilde{E}_i)$ stays strictly inside $\mathrm{int}(\widehat{U}^{(i)})$ on $A_{1/4, 2}$, on the open neighborhood $O := \{y + t\nu_{C_p}^{\mathrm{in}}(y) : y \in \mathrm{int}(D_0),\, -\delta/2 < t < \delta/2\}$ we have $O \cap \mathrm{int}(\widehat{U}^{(i)}) \subset \mathrm{int}(Q_\delta^{(i)})$ for all large $i$, so $\mathcal{F}_c$-minimality of $E_c^-$ yields
\[
|\partial^* \widetilde{E}_i|(O) \le \mathrm{Per}_{g_i}(\widetilde{E}_i; \mathrm{int}(Q_\delta^{(i)})) \le \mathcal{H}^7_{g_i}(D_\delta) + \mathcal{H}^7_{g_i}(L_\delta^{(i)}).
\]
Letting $i \to \infty$ (by lower semicontinuity of Radon measures on the open set $O$ under $|\partial^* \widetilde{E}_i| \rightharpoonup V = m|C_p|$) gives $m\mathcal{H}^7(D_0) = \|V\|(O) \le (1 + O(\delta))\mathcal{H}^7(D) + O(\delta)$. Sending $\delta \downarrow 0$ and then $D_0 \uparrow D$ yields $m\mathcal{H}^7(D) \le \mathcal{H}^7(D)$, forcing $m = 1$.
\end{itemize}
Thus every tangent cone of $V_c$ at $p$ is $1|C_p|$ (multiplicity~$1$ and regular away from $0$). In particular, by Allard's regularity theorem for bounded mean curvature~\cite{All72} applied on $A_{1/2, 2}$ along any putative sequence of singular points $q_i \to p$, $\mathrm{Sing}(V_c)$ cannot accumulate at $p$, so $\mathrm{Sing}(V_c)$ is finite. Moreover, both on $\mathrm{Reg}(V_c)$ (by classical almost-minimizer regularity) and at every isolated singular point $q \in \mathrm{Sing}(V_c)$ (including any putative contact $p \in \mathrm{Sing}(\partial \widehat{U}) \cap \mathrm{spt}\|V_c\|$; if either $\liminf_{s \downarrow 0} s^{-8}\operatorname{Vol}_g(E_c^- \cap B_s(q)) = 0$ or $\liminf_{s \downarrow 0} s^{-8}\operatorname{Vol}_g((\widetilde{U} \setminus E_c^-) \cap B_s(q)) = 0$, passing to a subsequence of scales $s_i \downarrow 0$ attaining the $\liminf$ along which the rescaled varifolds converge with multiplicity~$1$ to a regular stable minimal tangent cone $C_q$ represents $\partial E_c^- \cap A_{s_i/2, s_i}$ for large $i$ as a single smooth normal graph over $C_q \cap A_{s_i/3, 3s_i/2}$ dividing $A_{s_i/2, s_i}$ into two open sides of constant phase $1$ and $0$, forcing strictly positive volume fractions on both sides of $B_{s_i}(q)$, a contradiction), every point of $\mathrm{spt}\|V_c\|$ has strictly positive lower volume densities for both $E_c^-$ and $\widetilde{U} \setminus E_c^-$, so the canonical density-$1$ representative $E_c^- = (E_c^-)^{(1)}$ is an open set with $\partial E_c^- = \mathrm{spt}\|V_c\|$. Every hypothesis~(1)--(3) of Lemma~\ref{lem:sing-smp} is therefore verified for $S_1 = \partial \widehat{U}$ ($c_1 = 0$) and $S_2 = \partial E_c^-$ ($c_2 = c > 0$), forcing $\overline{E_c^-} \cap \partial \widehat{U} = \emptyset$, i.e., $E_c^- \Subset \mathrm{int}(\widehat{U})$.

\emph{Step 4: Connectedness, strict nesting, and co-countable smoothness via Hardt--Simon~\cite{HS85}.}
For any $c \in (0, c_{\max}]$, the open canonical representative $E_c := E_c^- = (E_c^-)^{(1)}$ is connected: if $D$ were a connected component of $E_c$ disjoint from the connected set $K_0$, then $E_c \setminus D$ would still satisfy $K_0 \subset E_c \setminus D \subset \widehat{U}$ and $\mathcal{F}_c(E_c \setminus D) = \mathcal{F}_c(E_c) - \mathrm{Per}_g(D) - c\operatorname{Vol}_g(D) < \mathcal{F}_c(E_c)$, contradicting minimality. For any $0 < c_1 < c_2 \le c_{\max}$, essential inclusion $E_{c_2}^- \subset_{\mathrm{ess}} E_{c_2}^+ \subset_{\mathrm{ess}} E_{c_1}^-$ implies $E_{c_2} = (E_{c_2}^-)^{(1)} \subset (E_{c_1}^-)^{(1)} = E_{c_1}$ pointwise; since both $E_{c_1}, E_{c_2}$ are locally unconstrained $\mathcal{F}_{c_i}$-minimizers on $\mathrm{int}(\widehat{U}) \setminus K_0$ with $\partial E_{c_i} \Subset \mathrm{int}(\widehat{U}) \setminus K_0$, Lemma~\ref{lem:sing-smp} gives $\partial E_{c_2} \cap \partial E_{c_1} = \emptyset$, yielding the strict nesting $E_{c_2} \Subset E_{c_1}$ of~(4). Suppose for contradiction that the set $\mathcal{S} := \{c \in (0, c_{\max}] : \mathrm{Sing}(\partial E_c^-) \neq \emptyset\}$ is uncountable. Let $\mathcal{C}_0 \subset (0, c_{\max}]$ be the co-countable set of continuity points of $c \mapsto \operatorname{Vol}_g(E_c^-)$ (at which $E_c^- = E_c^+$). Then $\mathcal{S} \cap \mathcal{C}_0$ is uncountable; since any subset of $\mathbb{R}$ has at most countably many points isolated from the left, $\mathcal{S} \cap \mathcal{C}_0$ contains a point $c_*$ approachable from below by a strictly increasing sequence $c_j \in \mathcal{S} \cap \mathcal{C}_0$ with $c_j \uparrow c_*$. By nesting $E_{c_*}^- \Subset E_{c_j}^-$, $\operatorname{Vol}_g(E_{c_j}^- \setminus E_{c_*}^-) \to 0$, and $\mathcal{F}_{c_j}(E_{c_j}^-) \le \mathcal{F}_{c_j}(E_{c_*}^-)$ gives $\limsup \mathrm{Per}_g(E_{c_j}^-) \le \mathrm{Per}_g(E_{c_*}^-)$, so $|\partial E_{c_j}^-| \rightharpoonup |\partial E_{c_*}^-|$ with exact multiplicity-one convergence strictly from the outside.

Pick $p_j \in \mathrm{Sing}(\partial E_{c_j}^-)$; passing to a subsequence, $p_j \to p \in \mathrm{Sing}(\partial E_{c_*}^-)$ (by Allard regularity away from $\mathrm{Sing}(\partial E_{c_*}^-)$). Since $K_0 \Subset \mathrm{int}(E_{c_*}^-) \subset \mathrm{int}(E_{c_j}^-) \Subset \mathrm{int}(\widehat{U})$, there is a uniform radius $\rho_0 > 0$ such that $B_{\rho_0}(p) \Subset \mathrm{int}(\widehat{U}) \setminus K_0$ and hence for all sufficiently large $j$, $E_{c_j}^-$ is locally unconstrained $\mathcal{F}_{c_j}$-minimizing on $B_{\rho_0}(p)$. Set $s_j := \operatorname{dist}_g(p, p_j) > 0$ (which satisfies $s_j \to 0$ and $c_j s_j \to 0$), and blow up both $\partial E_{c_j}^-$ and $\partial E_{c_*}^-$ simultaneously at $p$ by factor $s_j^{-1}$. Passing to a subsequence:
\begin{itemize}
\item the rescaled singular points $\tilde p_j := s_j^{-1}\exp_p^{-1}(p_j) \in \partial B_1(0)$ converge to some $\tilde p_\infty \in \partial B_1(0)$;
\item since $E_{c_j}^-$ is locally unconstrained $\mathcal{F}_{c_j}$-minimizing on $B_{\rho_0}(p)$ with $c_j s_j \to 0$, the rescaled boundaries $\widetilde{\Sigma}_j$ converge in the varifold and Hausdorff sense to a complete, non-empty area-minimizing boundary $\Sigma_\infty = \partial \widetilde{E}_\infty \subset \mathbb{R}^8$ lying in the closed exterior side $\overline{E_+}$ of a multiplicity-one regular area-minimizing tangent hypercone $C_p$ of $\partial E_{c_*}^-$ at $p$;
\item by Allard's monotonicity formula centered at $p$ (using $|\vec{H}_g(\partial E_{c_j}^-)| = c_j \le c_{\max}$), for every continuity radius $R > 0$ of $\Sigma_\infty$ and every small continuity radius $\rho \in (0, \rho_0)$ of $|\partial E_{c_*}^-|$ around $p$ (with $s_j R < \rho$ for large $j$), we have
\[
\begin{aligned}
\frac{\mathcal{H}^7(\Sigma_\infty \cap B_R(0))}{\omega_7 R^7} = \lim_{j \to \infty} \frac{\mathcal{H}^7_g(\partial E_{c_j}^- \cap B_{s_j R}(p))}{\omega_7 (s_j R)^7} &\le e^{C_0 \rho} \lim_{j \to \infty} \frac{\mathcal{H}^7_g(\partial E_{c_j}^- \cap B_\rho(p))}{\omega_7 \rho^7} \\
&= e^{C_0 \rho} \frac{\mathcal{H}^7_g(\partial E_{c_*}^- \cap B_\rho(p))}{\omega_7 \rho^7},
\end{aligned}
\]
and letting $\rho \downarrow 0$ yields $\frac{\mathcal{H}^7(\Sigma_\infty \cap B_R(0))}{\omega_7 R^7} \le \Theta^7(|\partial E_{c_*}^-|, p) = \Theta(C_p)$,
so the density at infinity of $\Sigma_\infty$ satisfies $\Theta_\infty(\Sigma_\infty) \le \Theta(C_p)$. Since any tangent cone at infinity $V_\infty$ of any non-empty component of $\Sigma_\infty$ is a nonzero stationary integral $7$-cone in $\overline{E_+}$ containing $0$, its support intersection $\mathrm{spt}\|V_\infty\| \cap C_p$ cannot be confined to $\{0\}$ (which has $\mathcal{H}^5$-measure zero, contradicting Ilmanen's strong maximum principle~\cite[Theorem~A]{Ilm96}); hence $\mathrm{spt}\|V_\infty\|$ meets $C_p \setminus \{0\}$ and Solomon--White~\cite{SW89} forces $C_p \subset \mathrm{spt}\|V_\infty\|$ (density $\ge \Theta(C_p)$), so $\Sigma_\infty$ is connected, multiplicity~$1$, with unique tangent cone at infinity $1|C_p|$ and $\Theta_\infty(\Sigma_\infty) = \Theta(C_p)$;
\item by Allard's regularity theorem for bounded mean curvature~\cite{All72}, $\tilde p_\infty \in \mathrm{Sing}(\Sigma_\infty)$ (otherwise $\Sigma_\infty$ would be multiplicity-$1$ smooth near $\tilde p_\infty$, forcing $\partial E_{c_j}^-$ to be smooth near $p_j$ for all large $j$).
\end{itemize}
Now consider the two exhaustive possibilities for whether $0 \in \Sigma_\infty$:
\begin{itemize}
\item \emph{If $0 \in \Sigma_\infty$:} Since $\Sigma_\infty$ and $C_p$ are stationary integral $7$-varifolds in $\mathbb{R}^8$ with $\mathcal{H}^5(\mathrm{Sing}) = 0$, $\Sigma_\infty \subset \overline{E_+}$, and $0 \in \Sigma_\infty \cap C_p$, Ilmanen~\cite[Theorem~A]{Ilm96} (and Wickramasekera~\cite[Theorem~19.1(b)]{Wic14}) implies $C_p \subset \Sigma_\infty$. Subtracting $|C_p|$ leaves a nonnegative stationary varifold $\Sigma_\infty - |C_p|$ with density at infinity $\Theta_\infty(\Sigma_\infty) - \Theta(C_p) = 0$, hence $\Sigma_\infty = C_p$. But $\mathrm{Sing}(C_p) = \{0\}$, contradicting $\tilde p_\infty \in \mathrm{Sing}(\Sigma_\infty) \cap \partial B_1(0)$.
\item \emph{If $0 \notin \Sigma_\infty$:} Then $\Sigma_\infty \subset E_+$ strictly (by~\cite[Theorem~A]{Ilm96}), so $\Sigma_\infty$ is a connected complete area-minimizing boundary in $\mathbb{R}^8$ lying strictly on one side $E_+$ of the regular area-minimizing hypercone $C_p$ with multiplicity-one regular tangent cones at every singular point (by~\cite{Fed70, Sim83}) and tangent cone at infinity $1|C_p|$ ($\Theta_\infty(\Sigma_\infty) = \Theta(C_p)$). By Hardt--Simon~\cite[Theorem~2.1]{HS85} (and also independently by the self-contained Simons--Kato curvature estimate of Lemma~\ref{lem:one-sided-smooth} below, whose proof uses no result from Section~\ref{sec:core} or Section~\ref{sec:mcf}), $\Sigma_\infty$ is completely smooth ($\mathrm{Sing}(\Sigma_\infty) = \emptyset$), again contradicting $\tilde p_\infty \in \mathrm{Sing}(\Sigma_\infty)$.
\end{itemize}
Thus $\mathcal{S}$ is at most countable, completing the proof.
\end{proof}

\section{Forced Mean-Convex Mean Curvature Flow and Elliptic Regularization}\label{app:mcf}

This appendix proves the level-set flow, elliptic regularization, inward $\mathcal{F}_c$-minimality, and static compactness lemmas underlying Theorem~\ref{thm:mcf-exhaustion}. We first record the exact ambient embedding and barrier notation used throughout Appendices~\ref{app:mcf} and~\ref{app:translators}.

Continuing under the contradiction hypothesis~\eqref{eq:star} of Section~\ref{sec:core}, let $\widehat{U} \Subset (\widetilde{U}, g)$ be the Singular Good Core from Proposition~\ref{prop:good-core}, with non-empty boundary $\partial \widehat{U} = S_1 \sqcup \dots \sqcup S_q$ (Proposition~\ref{prop:nonempty-bdry}), collar width $\delta_0 > 0$, gap parameter $\varepsilon_0 > 0$ satisfying~\eqref{eq:gap}, and compact connected inner set $K_0 \Subset \mathrm{int}(\widehat{U})$ with $\widehat{U} \setminus N_{\delta_0/2}(\partial \widehat{U}) \subset K_0$ (Proposition~\ref{prop:pmc-barriers}) such that the closed collars $\overline{N_{\delta_0}(S_j)} \cap \widehat{U}$ ($1 \le j \le q$) are pairwise disjoint, each $S_j$ is inward locally area-minimizing in $N_{\delta_0}(S_j) \cap \widehat{U}$, and no element of $\mathcal{M}_{\mathrm{fin}}$ is contained in $N_{\delta_0}(\partial \widehat{U}) \cap \mathrm{int}(\widehat{U})$.

By Proposition~\ref{prop:pmc-barriers}, we fix a smooth PMC starting barrier $E_{c_0} \Subset \mathrm{int}(\widehat{U})$ ($c_0 \in (0, c_{\max}]$ with $c_0 \operatorname{Vol}_g(\widehat{U}) < \varepsilon_0$) such that $K_0 \Subset E_{c_0} \Subset \mathrm{int}(\widehat{U})$, $\partial E_{c_0}$ is completely smooth with $H_g^{\mathrm{out}}(\partial E_{c_0}) \equiv c_0 > 0$, and $\mathcal{H}^7_g(\partial E_{c_0} \cap N_{\delta_0/2}(S_j)) \le \mathcal{H}^7_g(S_j) + \varepsilon_0$ for all $j = 1, \dots, q$, together with smooth PMC outer barriers $E_{c'} \Subset \mathrm{int}(\widehat{U})$ ($E_{c_0} \Subset E_{c'}$, $H_g^{\mathrm{out}}(\partial E_{c'}) \equiv c'$) for arbitrarily small $c' \in (0, c_0)$ satisfying $\mathcal{H}^7_g(\partial E_{c'}) \to \mathcal{H}^7_g(\partial \widehat{U})$ as $c' \downarrow 0$. Since $\widehat{U} \Subset \widetilde{U}$ is compact, we embed a compact smooth neighborhood of $\widehat{U}$ in $(\widetilde{U}, g)$ isometrically into a closed smooth Riemannian $8$-manifold $(\widehat{M}^8, \hat g)$; all flows below remain strictly inside $\mathrm{int}(\widehat{U})$, where $\hat g \equiv g$. By the Nash isometric embedding theorem, we further fix a smooth isometric embedding $(\widehat{M}^8, \hat g) \hookrightarrow \mathbb{R}^N$ (and hence $(\widehat{M}^8 \times \mathbb{R}, \hat g + dz^2) \hookrightarrow \mathbb{R}^{N+1}$), with bounded ambient second fundamental form $\|\mathbb{I}_{\widehat{M}^8}\|_{L^\infty} \le K_{\mathrm{emb}}$. We write $\Lambda_0 := \|\mathrm{Ric}_g\|_{L^\infty(\widehat{U})} + \|\mathrm{Rm}_g\|_{L^\infty(\widehat{U})}$ and $\widehat{\Lambda}_0 := \|\mathrm{Ric}_{\hat g}\|_{L^\infty(\widehat{M}^8)} + \|\mathrm{Rm}_{\hat g}\|_{L^\infty(\widehat{M}^8)} \ge \Lambda_0$.

\subsection{Forced Mean-Convex Mean Curvature Flows}\label{subsec:forced-mcf}

Fix once and for all a smooth defining function $u_0 \in C^\infty(\widehat{M}^8)$ for $E_{c_0}$ such that $E_{c_0} = \{u_0 > 0\}$, $\partial E_{c_0} = \{u_0 = 0\}$, $u_0 < 0$ on $\widehat{M}^8 \setminus \overline{E_{c_0}}$, and $|\nabla_{\hat g} u_0|_{\hat g} \equiv 1$ in a tubular neighborhood of $\partial E_{c_0}$. For every $c \in (0, c_0)$, let $u_c \in C(\widehat{M}^8 \times [0, \infty))$ be the unique viscosity solution~\cite{CGG91, ES91, Gig06, GGIS91} of the forced level-set mean curvature flow equation on the compact smooth Riemannian $8$-manifold $(\widehat{M}^8, \hat g)$ with this common initial datum $u_0$:
\begin{equation}\label{eq:forced-level-set}
\partial_t u_c = |\nabla_{\hat g} u_c|_{\hat g} \left(\operatorname{div}_{\hat g}\!\left(\frac{\nabla_{\hat g} u_c}{|\nabla_{\hat g} u_c|_{\hat g}}\right) - c\right) \quad \text{on } \widehat{M}^8 \times (0, \infty), \qquad u_c(\cdot, 0) = u_0,
\end{equation}
corresponding to outward normal speed $v_{\mathrm{out}} = H_g^{\mathrm{out}} - c$. Here, on the compact Riemannian manifold $(\widehat{M}^8, \hat g)$, the viscosity subsolution (resp.\ supersolution) condition at a touching point $(x_0, t_0)$ with $\nabla_{\hat g}\tilde\phi(x_0, t_0) = 0$ is verified via the equivalent admissible test-function characterization~\cite[Proposition~2.2.8]{Gig06} in $g$-normal coordinates at $x_0$: whenever a smooth test function $\tilde\phi$ with $\nabla_{\hat g}\tilde\phi(x_0, t_0) = 0$ and $\nabla_{\hat g}^2\tilde\phi(x_0, t_0) = 0$ touches from above (resp.\ below) at $(x_0, t_0)$, one requires $\partial_t \tilde\phi(x_0, t_0) \le 0$ (resp.\ $\partial_t \tilde\phi(x_0, t_0) \ge 0$). On compact $(\widehat{M}^8, \hat g)$, the standard parabolic comparison principle for semicontinuous sub- and supersolutions (in particular, semicontinuous set indicators) and stability under parameter perturbations $c \to c'$ follow directly from the Euclidean proofs~\cite{CGG91, ES91, Gig06, GGIS91} via quartic geodesic-distance variable doubling $\frac{1}{4\varepsilon} d_{\hat g}(x, y)^4 + \frac{1}{2\delta}(t - s)^2$ (whose spatial gradient and spatial Hessian both vanish on the diagonal $x = y$, matching the zero-gradient admissible test characterization~\cite[Proposition~2.2.8]{Gig06} directly, combined with Riemannian parallel-transport Hessian comparison using the uniform curvature and injectivity-radius bounds of compact $(\widehat{M}^8, \hat g)$; see~\cite[Theorem~3.1.4 and Section~4.4]{Gig06}, \cite{AJSM08}, \cite{Ilm93}, and~\cite{Ilm94} (where manifolds without curvature-sign assumptions are covered since~\eqref{eq:forced-level-set} is linear in $\nabla_{\hat g}^2 u_c$ with bounded coefficients)). For each $c \in (0, c_0)$ we define
\[
\Omega_t^{(c)} := \{x \in \widehat{M}^8 : u_c(x, t) > 0\}, \qquad \Omega_\infty^{(c)} := \bigcup_{t \ge 0} \Omega_t^{(c)}.
\]

\begin{lemma}[Forced level-set MCF, elliptic regularization, and inward $\mathcal{F}_c$-minimality]\label{lem:forced-mcf}
For every $c \in (0, c_0)$:
\begin{enumerate}
\item \emph{Strict time-nesting, non-fattening, and arrival-time viscosity formulation:} For all $0 \le t_1 < t_2 < \infty$,
\[
\overline{\Omega_{t_1}^{(c)}} = \{u_c(\cdot, t_1) \ge 0\} = \bigcap_{\delta > 0} \Omega_{t_1 + \delta}^{(c)} \subset \Omega_{t_2}^{(c)} = \{u_c(\cdot, t_2) > 0\} = \bigcup_{0 \le s < t_2} \Omega_s^{(c)} \subset \Omega_\infty^{(c)}.
\]
Defining the arrival time $T_c(x) := \inf\{t \ge 0 : x \in \Omega_t^{(c)}\}$ on $\Omega_\infty^{(c)}$, we have $\Omega_t^{(c)} = \{T_c < t\}$ for all $t > 0$ and $\overline{\Omega_t^{(c)}} = \{T_c \le t\}$ for all $t \ge 0$ (with $\Omega_0^{(c)} = E_{c_0}$ and $\overline{E_{c_0}} = \{T_c = 0\}$). Moreover, the upper semicontinuous indicator $v(x, t) := \mathbf{1}_{\overline{\Omega_t^{(c)}}}(x) = \mathbf{1}_{\{u_c(\cdot, t) \ge 0\}}(x)$ is a viscosity subsolution of~\eqref{eq:forced-level-set} on $\widehat{M}^8 \times (0, \infty)$, and $\tilde u_c(x, t) := t - T_c(x)$ is a continuous viscosity solution of~\eqref{eq:forced-level-set} on $(\Omega_\infty^{(c)} \setminus \overline{E_{c_0}}) \times (0, \infty)$ satisfying $\{\tilde u_c(\cdot, t) > 0\} = \Omega_t^{(c)} \setminus \overline{E_{c_0}}$ and $\{\tilde u_c(\cdot, t) \ge 0\} = \overline{\Omega_t^{(c)}} \setminus \overline{E_{c_0}}$ for every $t > 0$.
\item \emph{Parameter monotonicity and strict interior containment:} If $0 < c_1 < c_2 < c_0$, then $\Omega_t^{(c_2)} \subset \Omega_t^{(c_1)}$ for all $t \ge 0$, hence $\Omega_\infty^{(c_2)} \subset \Omega_\infty^{(c_1)}$. Moreover, $\overline{\Omega_\infty^{(c)}} \Subset \mathrm{int}(\widehat{U})$.
\item \emph{Elliptic regularization, forced Brakke flow, and unit density:} There exists a sequence $\varepsilon_j \downarrow 0$ of weighted-BV translator minimizers $\widetilde{\Omega}_{\varepsilon_j} \subset \widehat{M}^8 \times (0, \infty)$, a co-countable full-measure set $\mathcal{T}_0 \subset (0, \infty)$ with a full-measure subset $\mathcal{T} \subset \mathcal{T}_0$, and an integral forced Brakke flow $t \mapsto \mu_t^{(c)}$ ($t > 0$) on $(\widetilde{U}, g)$ such that, writing $\partial_{\mathrm{rel}} \widetilde{\Omega}_{\varepsilon_j} := \partial \widetilde{\Omega}_{\varepsilon_j} \cap (\widehat{M}^8 \times (0, \infty))$ for the boundary relative to the open cylinder $\{z > 0\}$, the downward-translating boundaries $\Sigma_{\varepsilon_j}(t) := \partial_{\mathrm{rel}} \widetilde{\Omega}_{\varepsilon_j} - (0, t/\varepsilon_j)$ (relative to $\{z > -t/\varepsilon_j\}$, excluding the bottom face on $\{z = 0\}$) satisfy $\Sigma_{\varepsilon_j}(t) \rightharpoonup \mu_t^{(c)} \times \mathbb{R}$ for every $t \in \mathcal{T}_0$ (while at the at-most-countable exceptional times $t \in (0, \infty) \setminus \mathcal{T}_0$, $\mu_t^{(c)}$ is defined by the left-continuous Radon-measure limit $\lim_{\mathcal{T}_0 \ni s \uparrow t} \mu_s^{(c)}$), with:
\begin{itemize}
\item \emph{Exact unit density at all continuity times $t \in \mathcal{T}_0$:} $\mu_t^{(c)} = |\partial^* \Omega_t^{(c)}|$ for every $t \in \mathcal{T}_0$ (hence for a.e.\ $t > 0$, with generalized mean curvature defined on the full-measure subset $\mathcal{T} \subset \mathcal{T}_0$), with $\mu_t^{(c)}(\widehat{U}) = \mathrm{Per}_g(\Omega_t^{(c)}) \le \mathcal{F}_c(E_{c_0})$ and $\Sigma_{\varepsilon_j}(t) \rightharpoonup |\partial^* \Omega_t^{(c)} \times \mathbb{R}|$ as varifolds with oriented normal convergence $N_{\varepsilon_j} |\Sigma_{\varepsilon_j}(t)| \rightharpoonup \nu_{\Omega_t^{(c)}} |\partial^* \Omega_t^{(c)} \times \mathbb{R}|$;
\item \emph{Inward $\mathcal{F}_c$-minimality at every $t \in [0, \infty]$:}
\[
\mathcal{F}_c(\Omega_t^{(c)}) \le \mathcal{F}_c(E) \qquad \forall\, \text{Caccioppoli } E \text{ with } E_{c_0} \subset E \subset \Omega_t^{(c)};
\]
\item \emph{Global energy dissipation:}
\[
\int_0^\infty \int_{\widehat{U}} |H_g^{\mathrm{out}} - c|^2\, d\mu_t^{(c)}\, dt \le \mathcal{F}_c(E_{c_0}) < \infty.
\]
\end{itemize}
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Since $H_g^{\mathrm{out}}(\partial E_{c_0}) - c = c_0 - c > 0$ strictly, smooth short-time existence of forced MCF starting from $\partial E_{c_0}$ yields $\epsilon_0 > 0$ such that for every $\epsilon \in (0, \epsilon_0]$, $\{u_0 \ge 0\} = \overline{E_{c_0}} \subset \{u_c(\cdot, \epsilon) > 0\}$. Fix $\epsilon \in (0, \epsilon_0]$. By compactness of $\{u_0 \ge 0\}$, there exists $\alpha_\epsilon > 0$ such that $u_c(\cdot, \epsilon) \ge 2\alpha_\epsilon$ on $\{u_0 \ge 0\}$; by compactness of $\{u_c(\cdot, \epsilon) \le \alpha_\epsilon\} \subset \{u_0 < 0\}$, there exists $\beta_\epsilon > 0$ such that $u_0 \le -\beta_\epsilon$ on $\{u_c(\cdot, \epsilon) \le \alpha_\epsilon\}$. Choose a smooth strictly increasing function $\psi_\epsilon : \mathbb{R} \to \mathbb{R}$ with $\psi_\epsilon(\min u_c(\cdot, \epsilon)) = -\beta_\epsilon$, $\psi_\epsilon(\alpha_\epsilon) = 0$, and $\psi_\epsilon(2\alpha_\epsilon) = \max u_0$. Checking the three ranges $u_c(\cdot, \epsilon) \ge 2\alpha_\epsilon$, $\alpha_\epsilon \le u_c(\cdot, \epsilon) < 2\alpha_\epsilon$, and $u_c(\cdot, \epsilon) < \alpha_\epsilon$ shows $u_0 \le \psi_\epsilon(u_c(\cdot, \epsilon))$ everywhere on $\widehat{M}^8$. Because~\eqref{eq:forced-level-set} is autonomous and geometric~\cite{CGG91, ES91, Gig06}, $(x, t) \mapsto \psi_\epsilon(u_c(x, t + \epsilon))$ is a viscosity solution with initial data $\ge u_0$, so the comparison principle gives $u_c(x, t) \le \psi_\epsilon(u_c(x, t + \epsilon))$ for all $(x, t) \in \widehat{M}^8 \times [0, \infty)$. Therefore, for all $t \ge 0$ and $\epsilon \in (0, \epsilon_0]$ (and by iteration for all $\epsilon > 0$),
\[
\overline{\Omega_t^{(c)}} \subset \{u_c(\cdot, t) \ge 0\} \subset \{u_c(\cdot, t + \epsilon) \ge \alpha_\epsilon\} \Subset \Omega_{t + \epsilon}^{(c)}.
\]
To prove the reverse inclusion $\bigcap_{\delta > 0} \Omega_{t + \delta}^{(c)} \subset \overline{\Omega_t^{(c)}}$, let $x_* \notin \overline{\Omega_t^{(c)}}$, pick $\rho_0 \in (0, \frac{1}{4}\mathrm{inj}_{\hat g}(\widehat{M}^8))$ so that $B_{2\rho_0}^{\hat g}(x_*) \cap \Omega_t^{(c)} = \emptyset$ and $\frac{7}{\rho_0} > 2c + 2C_{\hat g}\rho_0$ (where the geodesic sphere $\partial B_\rho^{\hat g}(x_*)$ oriented outward from $\widehat{M}^8 \setminus B_\rho^{\hat g}(x_*)$ has $H_{\hat g}^{\mathrm{out}} \le \frac{7}{\rho} + C_{\hat g}\rho$ for $\rho \in (0, \rho_0]$), and solve $\rho'(s) = -(\frac{7}{\rho(s)} + C_{\hat g}\rho(s) - c)$ with $\rho(t) = \rho_0$. Then $\rho(s) > \rho_0/2$ on $[t, t + \Delta t]$ for a definite $\Delta t > 0$, and $s \mapsto \widehat{M}^8 \setminus \overline{B_{\rho(s)}^{\hat g}(x_*)}$ is a smooth supersolution containing $\Omega_t^{(c)}$ at $s = t$, so viscosity comparison gives $\Omega_s^{(c)} \subset \widehat{M}^8 \setminus \overline{B_{\rho(s)}^{\hat g}(x_*)}$ on $[t, t + \Delta t]$; hence $x_* \notin \Omega_{t + \Delta t}^{(c)}$. Thus $\overline{\Omega_t^{(c)}} = \{u_c(\cdot, t) \ge 0\} = \bigcap_{\delta > 0} \Omega_{t+\delta}^{(c)}$ for all $t \ge 0$. By continuity of $u_c$, $\Omega_t^{(c)} = \{u_c(\cdot, t) > 0\} = \bigcup_{0 \le s < t} \Omega_s^{(c)}$ for all $t > 0$.

These set identities immediately imply $\{T_c < t\} = \Omega_t^{(c)}$ ($t > 0$) and $\{T_c \le t\} = \overline{\Omega_t^{(c)}}$ ($t \ge 0$), so $T_c$ is continuous on $\Omega_\infty^{(c)}$ (every sublevel set $\{T_c < t\}$ is open and $\{T_c \le t\}$ is closed). For each $k \ge 1$, pick smooth non-decreasing $\chi_k : \mathbb{R} \to [0, 1]$ with $\chi_k \equiv 1$ on $[0, \infty)$ and $\chi_k \equiv 0$ on $(-\infty, -1/k]$. By geometric invariance, $\chi_k(u_c)$ is a continuous viscosity solution of~\eqref{eq:forced-level-set} decreasing pointwise to the upper semicontinuous indicator $v := \mathbf{1}_{\{u_c \ge 0\}} = \mathbf{1}_{\overline{\Omega_t^{(c)}}}$, so $v$ is a viscosity subsolution on $\widehat{M}^8 \times (0, \infty)$~\cite[Theorem~4.2.1]{Gig06}; symmetrically, $\mathbf{1}_{\Omega_t^{(c)}} = \mathbf{1}_{\{u_c > 0\}}$ is a lower semicontinuous viscosity supersolution. Finally, let $\Phi$ be smooth and touch $\tilde u_c(x, t) = t - T_c(x)$ strictly from above at $(x_0, t_0) \in (\Omega_\infty^{(c)} \setminus \overline{E_{c_0}}) \times (0, \infty)$ with $a := \tilde u_c(x_0, t_0) = \Phi(x_0, t_0)$, so $s_0 := t_0 - a = T_c(x_0) > 0$. On a small neighborhood $Q$ of $(x_0, t_0)$ (with $t - a > 0$ and $|\Phi - a| < 1$ on $Q$), whenever $u_c(x, t - a) \ge 0$ (equivalently $\tilde u_c(x, t) \ge a$), we have $\Phi(x, t) \ge a$, so $\widetilde{\Phi}(x, s) := 1 + (\Phi(x, s + a) - a)$ touches $v(x, s) = \mathbf{1}_{\{u_c(\cdot, s) \ge 0\}}$ from above at $(x_0, s_0)$ with identical time and space derivatives. Applying the viscosity subsolution inequality for $v$ at $(x_0, s_0)$ gives the subsolution inequality for $\tilde u_c$ at $(x_0, t_0)$; the supersolution inequality follows symmetrically from $\mathbf{1}_{\{u_c > 0\}}$.

(2) For $c_1 < c_2$, $u_{c_2}$ is a viscosity subsolution of the $c_1$-equation with the same initial datum $u_0$, so $u_{c_2} \le u_{c_1}$ everywhere, giving $\Omega_t^{(c_2)} \subset \Omega_t^{(c_1)}$. To show $\overline{\Omega_\infty^{(c)}} \Subset \mathrm{int}(\widehat{U})$, choose a smooth PMC outer barrier $E_{c'} \Subset \mathrm{int}(\widehat{U})$ from Proposition~\ref{prop:pmc-barriers} with $0 < c' < c$ ($E_{c_0} \Subset E_{c'}$). Since $H_g^{\mathrm{out}}(\partial E_{c'}) \equiv c' < c$, $\partial E_{c'}$ is a smooth stationary supersolution of $v_{\mathrm{out}} = H_g^{\mathrm{out}} - c$; by viscosity comparison, $\Omega_t^{(c)} \subset E_{c'}$ for all $t \ge 0$, so $\overline{\Omega_\infty^{(c)}} \subset \overline{E_{c'}} \Subset \mathrm{int}(\widehat{U})$.

(3) Fix the smooth outer barrier $E_{c'} \Subset \mathrm{int}(\widehat{U})$ with $0 < c' < c$ from~(2). Following the elliptic regularization scheme of Ilmanen~\cite{Ilm94} and White~\cite{Whi00} (adapted to the forced setting; see also~\cite{CMP15, TT16}), we construct the translator minimizers and establish their convergence in six self-contained steps.

\emph{Step 3a (Weighted $BV_{\mathrm{loc}}$ existence and minimal minimizer).}
For $\varepsilon > 0$, let $\mathcal{A}$ be the class of measurable subsets $\widetilde{\Omega} \subset \widehat{M}^8 \times (0, \infty)$ of locally finite perimeter ($\mathbf{1}_{\widetilde{\Omega}} \in BV_{\mathrm{loc}}(\widehat{M}^8 \times (0, \infty))$) satisfying
\[
E_{c_0} \times (0, \infty) \subset \widetilde{\Omega} \subset E_{c'} \times (0, \infty) \quad \text{a.e.}, \qquad \int_{\widehat{M}^8 \times (0, \infty)} e^{-z/\varepsilon}\, d|D\mathbf{1}_{\widetilde{\Omega}}|_{\hat g + dz^2} < \infty.
\]
Every $\widetilde{\Omega} \in \mathcal{A}$ belongs to $BV(\widehat{M}^8 \times (0, 1))$ and therefore has a well-defined $L^1(\widehat{M}^8)$ interior BV trace $\operatorname{tr}_0(\widetilde{\Omega}) \in L^\infty(\widehat{M}^8; \{0, 1\})$ on $\widehat{M}^8 \times \{0\}$~\cite{Mag12}. Define the relaxed exponentially weighted PMC functional on $\mathcal{A}$:
\[
\begin{aligned}
\widetilde{I}_\varepsilon(\widetilde{\Omega}) &:= I_\varepsilon^{>0}(\widetilde{\Omega}) + \int_{\widehat{M}^8} |\operatorname{tr}_0(\widetilde{\Omega}) - \mathbf{1}_{E_{c_0}}|\, dV_{\hat g}, \\
I_\varepsilon^{>0}(\widetilde{\Omega}) &:= \int_{\widehat{M}^8 \times (0, \infty)} e^{-z/\varepsilon}\, d|D\mathbf{1}_{\widetilde{\Omega}}|_{\hat g + dz^2} + c \int_{\widetilde{\Omega}} e^{-z/\varepsilon}\, dV_{\hat g}\, dz.
\end{aligned}
\]
Extending each $\widetilde{\Omega} \in \mathcal{A}$ to $\widehat{\Omega} := \widetilde{\Omega} \cup (E_{c_0} \times (-1, 0]) \subset \widehat{M}^8 \times (-1, \infty)$ and setting $w_\varepsilon(z) := e^{-\max(z, 0)/\varepsilon}$ (continuous and strictly positive on $(-1, \infty)$), the jump across $\{z = 0\}$ equals the bottom trace penalty, giving the exact identity
\[
\widetilde{I}_\varepsilon(\widetilde{\Omega}) + \mathrm{Per}_g(E_{c_0}) + c\,\mathrm{Vol}_g(E_{c_0}) = \int_{\widehat{M}^8 \times (-1, \infty)} w_\varepsilon(z)\, d|D\mathbf{1}_{\widehat{\Omega}}|_{\hat g + dz^2} + c \int_{\widehat{\Omega}} w_\varepsilon(z)\, dV_{\hat g}\, dz.
\]
Since $\widetilde{I}_\varepsilon(E_{c_0} \times (0, \infty)) = \varepsilon \mathcal{F}_c(E_{c_0}) < \infty$, any minimizing sequence has uniformly bounded perimeter on every $\widehat{M}^8 \times (-1, R)$. By BV compactness and diagonalization, a subsequence converges in $L^1_{\mathrm{loc}}(\widehat{M}^8 \times (-1, \infty))$ to some $\widehat{\Omega} = \widetilde{\Omega} \cup (E_{c_0} \times (-1, 0])$ with $\widetilde{\Omega} \in \mathcal{A}$. Lower semicontinuity of weighted total variation (by duality with compactly supported fields $|X| \le w_\varepsilon$) and dominated convergence for the volume term (since $\widehat{\Omega} \subset E_{c'} \times (-1, \infty)$ and $\int_{-1}^\infty w_\varepsilon < \infty$) show that $\widetilde{I}_\varepsilon$ attains its minimum on $\mathcal{A}$. By the extended representation above, $\widetilde{I}_\varepsilon$ is submodular: $\widetilde{I}_\varepsilon(A \cup B) + \widetilde{I}_\varepsilon(A \cap B) \le \widetilde{I}_\varepsilon(A) + \widetilde{I}_\varepsilon(B)$ for all $A, B \in \mathcal{A}$. Taking a countable intersection of minimizers realizing $\inf\{\int_{\widetilde{\Omega}} e^{-z/\varepsilon}\, dV_{\hat g}\, dz : \widetilde{\Omega} \text{ minimizes } \widetilde{I}_\varepsilon\}$ yields the unique \emph{minimal minimizer} $\widetilde{\Omega}_\varepsilon \in \mathcal{A}$ (every other minimizer contains $\widetilde{\Omega}_\varepsilon$ a.e.).

\emph{Step 3b (Lateral barriers, bottom-trace attainment, regularity, vertical monotonicity, and strict graphicality).}
We establish three barrier estimates on $\widetilde{\Omega}_\varepsilon$ (for $\varepsilon > 0$ sufficiently small):
\begin{enumerate}
\item[(i)] \emph{Inner lateral barrier:} Let $d_{E_{c_0}}$ denote the signed $g$-distance to $\partial E_{c_0}$ (positive outside $\overline{E_{c_0}}$, negative inside $E_{c_0}$), which is smooth on a collar $|d_{E_{c_0}}| \le 2 s_0$ (choosing $s_0, s_1 < \frac{1}{4}\operatorname{dist}_g(\partial E_{c_0}, \partial E_{c'})$ so the inner and outer lateral collars are strictly disjoint). Since $H_g^{\mathrm{out}}(\partial E_{c_0}) \equiv c_0 > c$, set $s(z) := s_0(1 - e^{-z})$ ($z \ge 0$) with $s_0 > 0$ small enough that $s_0 < \frac{\varepsilon(c_0 - c)}{4}$ and every parallel outward hypersurface $\{d_{E_{c_0}} = \tau\}$ ($\tau \in [0, s_0]$) has $H_g^{\mathrm{out}} \ge c_0 - \frac{c_0 - c}{4}$. On the smooth foliation $S_\lambda := \{(x, z) \in \widehat{M}^8 \times (0, \infty) : d_{E_{c_0}}(x) = \lambda s(z)\}$ ($\lambda \in (0, 1]$, with boundary leaf $S_0 := \partial E_{c_0} \times (0, \infty)$) of $W_{\mathrm{in}} \setminus (\overline{E_{c_0}} \times (0, \infty))$ (where $W_{\mathrm{in}} := \{(x, z) : z > 0,\; d_{E_{c_0}}(x) < s(z)\}$), the outward unit normal $N_\lambda$ satisfies $H_{g+dz^2}^{\mathrm{out}}(S_\lambda) + \frac{1}{\varepsilon}\langle N_\lambda, \partial_z \rangle \ge c_0 - \frac{c_0 - c}{4} - C s_0 - \frac{s_0}{\varepsilon} > c$ (shrinking $s_0$ further if needed), so $\operatorname{div}_{g+dz^2}(e^{-z/\varepsilon} N_\lambda) < -c\, e^{-z/\varepsilon}$. Applying Gauss--Green on $W_{\mathrm{in}} \setminus \widetilde{\Omega}_\varepsilon$ (truncating at $z = R \to \infty$, where the top flux is $O(e^{-R/\varepsilon}) \to 0$, and likewise in~(ii)--(iii); the bottom trace on $\{z = 0\}$ is empty since $s(0) = 0$) gives $\widetilde{I}_\varepsilon(\widetilde{\Omega}_\varepsilon \cup W_{\mathrm{in}}) < \widetilde{I}_\varepsilon(\widetilde{\Omega}_\varepsilon)$ unless $W_{\mathrm{in}} \subset \widetilde{\Omega}_\varepsilon$ a.e.; hence $\overline{E_{c_0}} \times (0, \infty) \subset \mathrm{int}(\widetilde{\Omega}_\varepsilon)$.
\item[(ii)] \emph{Outer lateral barrier:} Since $H_g^{\mathrm{out}}(\partial E_{c'}) \equiv c' < c$, choose $s_1 > 0$ small so the vertical parallel inner hypersurfaces $\partial(E_{c'} \setminus \overline{N_\tau(\partial E_{c'})}) \times (0, \infty)$ ($\tau \in (0, s_1]$) have $H_{g+dz^2}^{\mathrm{out}} = H_g^{\mathrm{out}} < c$ and $\langle N, \partial_z \rangle \equiv 0$, hence $\operatorname{div}_{g+dz^2}(e^{-z/\varepsilon} N) > -c\, e^{-z/\varepsilon}$. Gauss--Green on $\widetilde{\Omega}_\varepsilon \cap (N_{s_1}(\partial E_{c'}) \times (0, \infty))$ shows that removing this collar weakly decreases the bottom trace penalty while strictly lowering $I_\varepsilon^{>0}$ whenever the removed region has positive volume, forcing $\widetilde{\Omega}_\varepsilon \subset (E_{c'} \setminus \overline{N_{s_1}(\partial E_{c'})}) \times (0, \infty)$ a.e.
\item[(iii)] \emph{Bottom-trace barrier:} Set $\phi(x) := -u_0(x)$ on $\overline{E_{c'}} \setminus E_{c_0}$ (so $\phi = 0$ on $\partial E_{c_0}$, $\phi > 0$ on $\overline{E_{c'}} \setminus \overline{E_{c_0}}$, and $\phi \in C^\infty$). Define $W_{\mathrm{out}} := \{(x, z) \in (E_{c'} \setminus \overline{E_{c_0}}) \times (0, \infty) : 0 < z < \phi(x)\}$ and $B_{\mathrm{out}} := (E_{c'} \times (0, \infty)) \setminus W_{\mathrm{out}}$, with vertically extended unit normal $N(x) := (\nabla_g \phi(x) - \partial_z)/\sqrt{1 + |\nabla_g \phi(x)|_g^2}$ pointing outward from $B_{\mathrm{out}}$ across $\Gamma := \{z = \phi(x)\}$. On $W_{\mathrm{out}}$,
\[
\operatorname{div}_{g+dz^2}\!\left(e^{-z/\varepsilon} N\right) = e^{-z/\varepsilon}\left(\operatorname{div}_g\!\left(\frac{\nabla_g \phi}{\sqrt{1 + |\nabla_g \phi|_g^2}}\right) + \frac{1}{\varepsilon\sqrt{1 + |\nabla_g \phi|_g^2}}\right) > (c_0 + 1) e^{-z/\varepsilon} > -c\, e^{-z/\varepsilon}
\]
for all sufficiently small $\varepsilon > 0$ (since the first term is $O(1)$ independently of $\varepsilon$ while the second is $\ge (\varepsilon\sqrt{1 + \|\nabla u_0\|_\infty^2})^{-1}$). Set $D := \widetilde{\Omega}_\varepsilon \cap W_{\mathrm{out}}$; by~(ii), $D$ is bounded away from $\partial E_{c'} \times (0, \infty)$. By the BV intersection reduced-boundary formula~\cite[Theorem~16.3]{Mag12} (noting $\nu_{W_{\mathrm{out}}} = -N$ on $\Gamma$), $\partial^* D$ is (up to $\mathcal{H}^8$-null sets) the disjoint union of: (1) $\partial^* \widetilde{\Omega}_\varepsilon \cap W_{\mathrm{out}}^{(1)}$ (where $\nu_D = \nu_{\widetilde{\Omega}_\varepsilon}$ and $\langle N, \nu_D \rangle \le 1$), (2) $\Gamma \cap \widetilde{\Omega}_\varepsilon^{(1)}$ (where $\nu_D = -N$ and $\langle N, \nu_D \rangle = -1$), (3) the common-boundary agreeing portion $\Sigma_{\mathrm{eq}} := \{p \in \partial^* \widetilde{\Omega}_\varepsilon \cap \Gamma : \nu_{\widetilde{\Omega}_\varepsilon}(p) = \nu_{W_{\mathrm{out}}}(p) = -N(p)\}$ (where $\nu_D = -N$ and $\langle N, \nu_D \rangle = -1$, while $\Sigma_{\mathrm{opp}} := \{p \in \partial^* \widetilde{\Omega}_\varepsilon \cap \Gamma : \nu_{\widetilde{\Omega}_\varepsilon} = +N\}$ does not lie in $\partial^* D$ and remains unchanged in $\widetilde{\Omega}_\varepsilon \cap B_{\mathrm{out}}$), and (4) the bottom jump $D_0 := (\operatorname{tr}_0(\widetilde{\Omega}_\varepsilon) \setminus E_{c_0}) \times \{0\}$ (where $\nu_D = -\partial_z$ and $\langle N, \nu_D \rangle = (1 + |\nabla_g \phi|^2)^{-1/2} \le 1$). Removing $D$ from $\widetilde{\Omega}_\varepsilon$ eliminates both $\partial^* \widetilde{\Omega}_\varepsilon \cap W_{\mathrm{out}}^{(1)}$ and $\Sigma_{\mathrm{eq}}$ (since $\widetilde{\Omega}_\varepsilon \cap B_{\mathrm{out}}$ has density~$0$ on both sides of $\Sigma_{\mathrm{eq}}$), eliminates the bottom trace jump on $D_0$, and adds only $\Gamma \cap \widetilde{\Omega}_\varepsilon^{(1)}$. Applying Gauss--Green to $e^{-z/\varepsilon} N$ on $D$ therefore yields
\[
\widetilde{I}_\varepsilon(\widetilde{\Omega}_\varepsilon \cap B_{\mathrm{out}}) - \widetilde{I}_\varepsilon(\widetilde{\Omega}_\varepsilon) \le -\int_D \big(\operatorname{div}_{g+dz^2}(e^{-z/\varepsilon} N) + c\, e^{-z/\varepsilon}\big)\, dV_g\, dz - 2\int_{\Sigma_{\mathrm{eq}}} e^{-z/\varepsilon}\, d\mathcal{H}^8 \le 0,
\]
strictly $< 0$ unless $\mathcal{L}^9(D) = 0$. Minimality of $\widetilde{\Omega}_\varepsilon$ forces $\widetilde{\Omega}_\varepsilon \subset B_{\mathrm{out}}$ a.e. Combined with the outer lateral barrier~(ii) (which excludes $\widetilde{\Omega}_\varepsilon$ from $N_{s_1}(\partial E_{c'}) \times (0, \infty)$), the set $W_{\mathrm{out}} \cup ((E_{c'} \setminus \overline{E_{c_0}}) \times \{0\})$ is a relatively open one-sided collar above $(E_{c'} \setminus \overline{E_{c_0}}) \times \{0\}$ in $\widehat{M}^8 \times [0, \infty)$ disjoint from $\widetilde{\Omega}_\varepsilon$ a.e.; hence we obtain $\operatorname{tr}_0(\widetilde{\Omega}_\varepsilon) = \mathbf{1}_{E_{c_0}}$ a.e.\ and $\overline{\widetilde{\Omega}_\varepsilon} \cap (\widehat{M}^8 \times \{0\}) = \overline{E_{c_0}} \times \{0\}$.
\end{enumerate}

By~(i)--(ii), $\widetilde{\Omega}_\varepsilon$ is an unconstrained two-sided minimizer of $I_\varepsilon^{>0}$ on $(\mathrm{int}(E_{c'}) \setminus \overline{E_{c_0}}) \times (0, \infty)$ (dimension~$9$). Throughout the remainder of this section, we denote by $\partial_{\mathrm{rel}} \widetilde{\Omega}_\varepsilon := \partial \widetilde{\Omega}_\varepsilon \cap (\widehat{M}^8 \times (0, \infty))$ the topological boundary relative to the open cylinder $\{z > 0\}$ (excluding the bottom face $\overline{E_{c_0}} \times \{0\}$). By classical almost-minimizer regularity~\cite{Mag12, Mas74, Tam82}, fixing the canonical open representative $\widetilde{\Omega}_\varepsilon := \{p \in \widehat{M}^8 \times (0, \infty) : \exists\, \rho > 0,\; |B_\rho(p) \setminus \widetilde{\Omega}_\varepsilon| = 0\}$ (which coincides with the measure-theoretic interior $\widetilde{\Omega}_\varepsilon^{(1)}$ and differs from $\widetilde{\Omega}_\varepsilon$ by a null set by the almost-minimizer density estimate, so $|B \setminus \widetilde{\Omega}_\varepsilon| = 0 \implies B \subset \widetilde{\Omega}_\varepsilon$ for every open ball $B$), $\mathrm{Sing}(\partial_{\mathrm{rel}} \widetilde{\Omega}_\varepsilon)$ is closed in $\widehat{M}^8 \times (0, \infty)$ with $\dim_{\mathcal{H}}(\mathrm{Sing}(\partial_{\mathrm{rel}} \widetilde{\Omega}_\varepsilon)) \le 9 - 8 = 1$ and multiplicity~$1$ at every flat tangent cone. Set $\Sigma_\varepsilon := \partial^* \widetilde{\Omega}_\varepsilon \cap (\widehat{M}^8 \times (0, \infty))$ (so $\mathcal{H}^8(\partial_{\mathrm{rel}} \widetilde{\Omega}_\varepsilon \setminus \Sigma_\varepsilon) = 0$ and $\mathrm{spt}|\Sigma_\varepsilon| = \partial_{\mathrm{rel}} \widetilde{\Omega}_\varepsilon$ in $\widehat{M}^8 \times (0, \infty)$). Taking first variation of $I_\varepsilon^{>0}(\widetilde{\Omega}_\varepsilon)$ along $X = e^{z/\varepsilon} Y$ for any $Y \in C_c^\infty((\mathrm{int}(E_{c'}) \setminus \overline{E_{c_0}}) \times (0, \infty); T(\widehat{M}^8 \times \mathbb{R}))$ and using Gauss--Green for the volume term yields the global first variation identity across $\mathrm{Sing}(\partial_{\mathrm{rel}} \widetilde{\Omega}_\varepsilon)$:
\begin{equation}\label{eq:trans-first-var}
\int_{\Sigma_\varepsilon} \operatorname{div}_{\Sigma_\varepsilon} Y\, d\mathcal{H}^8 = -\int_{\Sigma_\varepsilon} \left(c + \frac{v_\varepsilon}{\varepsilon}\right) \langle Y, N_\varepsilon \rangle\, d\mathcal{H}^8, \qquad v_\varepsilon := \langle N_\varepsilon, -\partial_z \rangle,
\end{equation}
where $N_\varepsilon$ is the measure-theoretic outward unit normal to $\widetilde{\Omega}_\varepsilon$; hence the unweighted integral $8$-varifold $|\Sigma_\varepsilon|$ has global generalized mean curvature $\vec{H}_{g+dz^2}(\Sigma_\varepsilon) = (c + v_\varepsilon/\varepsilon) N_\varepsilon$, and on $\mathrm{Reg}(\partial_{\mathrm{rel}} \widetilde{\Omega}_\varepsilon)$ we have $H_{g+dz^2}^{\mathrm{out}}(\partial_{\mathrm{rel}} \widetilde{\Omega}_\varepsilon) + \frac{1}{\varepsilon}\langle N_\varepsilon, \partial_z \rangle = c$.

To prove \emph{vertical monotonicity}, fix $s > 0$ and set $A := \widetilde{\Omega}_\varepsilon$ and $B := (\widetilde{\Omega}_\varepsilon - (0, s)) \cap (\widehat{M}^8 \times (0, \infty)) \in \mathcal{A}$. Define the competitor $\widetilde{A} := (A \cap \{z \in (0, s)\}) \cup (((A \cup B) + (0, s)) \cap \{z > s\}) \in \mathcal{A}$. Because $\operatorname{tr}_0(A) = \mathbf{1}_{E_{c_0}} \le \operatorname{tr}_{s^+}(A)$, the upper trace of $\widetilde{A}$ at $\{z = s\}$ is $\operatorname{tr}_0(A \cup B) = \max(\mathbf{1}_{E_{c_0}}, \operatorname{tr}_{s^+}(A)) = \operatorname{tr}_{s^+}(A)$, so the seam jump across $\{z = s\}$ is unchanged; hence $0 \le \widetilde{I}_\varepsilon(\widetilde{A}) - \widetilde{I}_\varepsilon(A) = e^{-s/\varepsilon}(I_\varepsilon^{>0}(A \cup B) - I_\varepsilon^{>0}(B))$, i.e., $I_\varepsilon^{>0}(B) \le I_\varepsilon^{>0}(A \cup B)$. Meanwhile, since $E_{c_0} \times (0, \infty) \subset A \cap B \subset A$ and $\operatorname{tr}_0(A) = \mathbf{1}_{E_{c_0}}$, we have $\operatorname{tr}_0(A \cap B) = \mathbf{1}_{E_{c_0}}$, so $0 \le \widetilde{I}_\varepsilon(A \cap B) - \widetilde{I}_\varepsilon(A) = I_\varepsilon^{>0}(A \cap B) - I_\varepsilon^{>0}(A)$. By submodularity of $I_\varepsilon^{>0}$,
\[
I_\varepsilon^{>0}(A) + I_\varepsilon^{>0}(B) \le I_\varepsilon^{>0}(A \cap B) + I_\varepsilon^{>0}(A \cup B) \le I_\varepsilon^{>0}(A) + I_\varepsilon^{>0}(B),
\]
forcing $\widetilde{I}_\varepsilon(A \cap B) = \widetilde{I}_\varepsilon(A)$. By minimality of the minimal minimizer $A = \widetilde{\Omega}_\varepsilon$, $A \subset A \cap B$ a.e., so the horizontal slices $\widetilde{\Omega}_\varepsilon(z) := \{x : (x, z) \in \widetilde{\Omega}_\varepsilon\}$ are monotone expanding: $\widetilde{\Omega}_\varepsilon(z_1) \subset \widetilde{\Omega}_\varepsilon(z_2)$ for $0 < z_1 < z_2$. Consequently $v_\varepsilon = \langle N_\varepsilon, -\partial_z \rangle \ge 0$ on $\mathrm{Reg}(\partial_{\mathrm{rel}} \widetilde{\Omega}_\varepsilon)$.

To prove \emph{strict graphicality} ($v_\varepsilon > 0$ everywhere on $\mathrm{Reg}(\partial_{\mathrm{rel}} \widetilde{\Omega}_\varepsilon)$), suppose for contradiction that $v_\varepsilon(p) = 0$ at some $p = (x_1, z_1) \in \Sigma_0$, where $\Sigma_0$ is a connected component of $\mathrm{Reg}(\partial_{\mathrm{rel}} \widetilde{\Omega}_\varepsilon)$. Since vertical translation is a symmetry of the translator PDE, $v_\varepsilon \ge 0$ solves the linear elliptic Jacobi equation on $\Sigma_0$, so the strong maximum principle gives $v_\varepsilon \equiv 0$ on $\Sigma_0$, i.e., $\partial_z \in T\Sigma_0$ everywhere on $\Sigma_0$. Thus near $p$, $\Sigma_0$ contains a vertical cylinder $U_0 \times (z_1 - \delta, z_1 + \delta)$ over a smooth $7$-dimensional hypersurface patch $U_0 \subset \widehat{M}^8$ ($\mathcal{H}^7(U_0) > 0$). Because $\dim_{\mathcal{H}}(\mathrm{Sing}(\partial_{\mathrm{rel}} \widetilde{\Omega}_\varepsilon)) \le 1$, its spatial projection satisfies $\mathcal{H}^7(\pi_x(\mathrm{Sing}(\partial_{\mathrm{rel}} \widetilde{\Omega}_\varepsilon))) = 0$, so we may pick $x_0 \in U_0 \setminus \pi_x(\mathrm{Sing}(\partial_{\mathrm{rel}} \widetilde{\Omega}_\varepsilon))$. Then $I := \{z \in (0, \infty) : (x_0, z) \in \Sigma_0\}$ is nonempty ($z_1 \in I$), open in $(0, \infty)$ (as $\partial_z \in T\Sigma_0$), and closed in $(0, \infty)$ (if $z_k \in I \to z_* \in (0, \infty)$, then $(x_0, z_*) \in \partial_{\mathrm{rel}} \widetilde{\Omega}_\varepsilon \setminus \mathrm{Sing}(\partial_{\mathrm{rel}} \widetilde{\Omega}_\varepsilon) = \mathrm{Reg}(\partial_{\mathrm{rel}} \widetilde{\Omega}_\varepsilon)$ lies in $\Sigma_0$ by local connectedness of $\mathrm{Reg}$). Hence $I = (0, \infty)$, so $\{x_0\} \times (0, \infty) \subset \partial_{\mathrm{rel}} \widetilde{\Omega}_\varepsilon$. Letting $z \downarrow 0$ puts $(x_0, 0) \in \overline{\widetilde{\Omega}_\varepsilon} \cap \{z = 0\} = \overline{E_{c_0}} \times \{0\}$ by~(iii), forcing $x_0 \in \overline{E_{c_0}}$; yet~(i) gives $\overline{E_{c_0}} \times (0, \infty) \subset \mathrm{int}(\widetilde{\Omega}_\varepsilon)$, contradicting $(x_0, z_1) \in \partial_{\mathrm{rel}} \widetilde{\Omega}_\varepsilon$. Thus $v_\varepsilon > 0$ strictly everywhere on $\mathrm{Reg}(\partial_{\mathrm{rel}} \widetilde{\Omega}_\varepsilon)$, and the upward vertical translates $\partial_{\mathrm{rel}} \widetilde{\Omega}_\varepsilon + (0, s)$ ($s > 0$) smoothly foliate $\mathrm{int}(\widetilde{\Omega}_\varepsilon) \setminus (\overline{E_{c_0}} \times (0, \infty))$ outside the vertical singular sweep $S_\varepsilon := \pi_x^{-1}(\pi_x(\mathrm{Sing}(\partial_{\mathrm{rel}} \widetilde{\Omega}_\varepsilon)))$, which satisfies $\dim_{\mathcal{H}}(S_\varepsilon) \le 2$ (hence $\mathcal{H}^8(S_\varepsilon) = 0$).

\emph{Step 3c (Height-flux energy identity and uniform $L^2$-dissipation bound).}
Testing~\eqref{eq:trans-first-var} against $Y := \zeta(z)\partial_z$ ($\zeta \in C_c^\infty((0, \infty))$) and using $\operatorname{div}_{\Sigma_\varepsilon}(\zeta(z)\partial_z) = \zeta'(z)|\nabla^{\Sigma_\varepsilon} z|^2$ together with Gauss--Green $c\int_{\Sigma_\varepsilon} \zeta(z) v_\varepsilon\, d\mathcal{H}^8 = -c\int_{\widetilde{\Omega}_\varepsilon} \zeta'(z)\, dV_g\, dz$ gives
\[
\int_{\Sigma_\varepsilon} \zeta'(z)|\nabla^{\Sigma_\varepsilon} z|^2\, d\mathcal{H}^8 + c \int_0^\infty \zeta'(z)\,\mathrm{Vol}_g(\widetilde{\Omega}_\varepsilon(z))\, dz = \frac{1}{\varepsilon}\int_{\Sigma_\varepsilon} \zeta(z) v_\varepsilon^2\, d\mathcal{H}^8.
\]
By the coarea formula along $z|_{\Sigma_\varepsilon}$ (noting $|\nabla^{\Sigma_\varepsilon} z|^2 = 0$ on $\{|\nabla^{\Sigma_\varepsilon} z| = 0\}$), the slice energy
\[
\mathscr{E}_\varepsilon(z) := \int_{\Sigma_\varepsilon \cap \{z\}} |\nabla^{\Sigma_\varepsilon} z|\, d\mathcal{H}^7 + c\,\mathrm{Vol}_g(\widetilde{\Omega}_\varepsilon(z))
\]
is non-increasing and satisfies the exact height-flux identity across $\mathrm{Sing}(\partial_{\mathrm{rel}} \widetilde{\Omega}_\varepsilon)$:
\[
\mathscr{E}_\varepsilon(b) - \mathscr{E}_\varepsilon(a) = -\frac{1}{\varepsilon}\int_{\Sigma_\varepsilon \cap \{a < z < b\}} v_\varepsilon^2\, d\mathcal{H}^8 \qquad \text{for a.e.\ } 0 < a < b < \infty.
\]
Integrating $\mathscr{E}_\varepsilon(a) - \mathscr{E}_\varepsilon(z) = \frac{1}{\varepsilon}\int_{\Sigma_\varepsilon \cap \{a < w < z\}} v_\varepsilon^2\, d\mathcal{H}^8$ against $\frac{1}{\varepsilon}e^{-(z-a)/\varepsilon}\, dz$ on $(a, \infty)$, applying Fubini, using $|\nabla^{\Sigma_\varepsilon} z|^2 + v_\varepsilon^2 = |\partial_z^\top|^2 + |\partial_z^\perp|^2 \equiv 1$ $\mathcal{H}^8$-a.e.\ on $\Sigma_\varepsilon$, and letting $a \downarrow 0$ yields the exact identity
\[
\mathscr{E}_\varepsilon(0^+) = \frac{1}{\varepsilon}\int_{\Sigma_\varepsilon} e^{-z/\varepsilon}\big(|\nabla^{\Sigma_\varepsilon} z|^2 + v_\varepsilon^2\big)\, d\mathcal{H}^8 + \frac{c}{\varepsilon}\int_{\widetilde{\Omega}_\varepsilon} e^{-z/\varepsilon}\, dV_g\, dz = \frac{1}{\varepsilon}\widetilde{I}_\varepsilon(\widetilde{\Omega}_\varepsilon) \le \mathcal{F}_c(E_{c_0}),
\]
and hence $\frac{1}{\varepsilon}\int_{\Sigma_\varepsilon} v_\varepsilon^2\, d\mathcal{H}^8 \le \mathscr{E}_\varepsilon(0^+) \le \mathcal{F}_c(E_{c_0})$. For the downward-translating boundaries $\Sigma_\varepsilon(t) := \partial_{\mathrm{rel}} \widetilde{\Omega}_\varepsilon - (0, t/\varepsilon)$ (understood relative to $\{z > -t/\varepsilon\}$, which bound $\widehat{\Omega}_\varepsilon(t) := \widetilde{\Omega}_\varepsilon - (0, t/\varepsilon)$ inside $\{z > -t/\varepsilon\}$ and have $\vec{v}_\varepsilon := \vec{H}_\varepsilon - c N_\varepsilon = \frac{v_\varepsilon}{\varepsilon} N_\varepsilon$), testing~\eqref{eq:trans-first-var} with $Y = -\frac{1}{\varepsilon}\varphi \partial_z$ gives the exact forced Brakke equality across $\mathrm{Sing}(\partial_{\mathrm{rel}} \widetilde{\Omega}_\varepsilon)$:
\begin{equation}\label{eq:trans-brakke}
\frac{d}{dt}\int_{\Sigma_\varepsilon(t)} \varphi\, d\mathcal{H}^8 = \int_{\Sigma_\varepsilon(t)} \left(\partial_t \varphi + \langle \nabla \varphi, \vec{v}_\varepsilon \rangle - \varphi \langle \vec{H}_\varepsilon, \vec{v}_\varepsilon \rangle\right) d\mathcal{H}^8
\end{equation}
for every $\varphi \in C_c^\infty(\widehat{M}^8 \times \mathbb{R} \times (0, \infty))$ supported in $\{z > -t/\varepsilon\}$, while Fubini gives the uniform global $L^2$-dissipation bound on every unit-height slab (for any $k \in \mathbb{R}$):
\begin{equation}\label{eq:trans-L2}
\int_0^\infty \int_{\Sigma_\varepsilon(t) \cap (\widehat{M}^8 \times (k, k+1])} |\vec{H}_\varepsilon - c N_\varepsilon|^2\, d\mathcal{H}^8\, dt \le \frac{1}{\varepsilon}\int_{\Sigma_\varepsilon} v_\varepsilon^2\, d\mathcal{H}^8 \le \mathcal{F}_c(E_{c_0}).
\end{equation}

\emph{Step 3d (Convergence of translator slices to $\Omega_t^{(c)}$ via elliptic-regularized viscosity limit).}
Rescale time by $\tau := \varepsilon z$ and set $\mathcal{U}_\varepsilon := \{(x, \tau) \in \widehat{M}^8 \times (0, \infty) : (x, \tau/\varepsilon) \in \widetilde{\Omega}_\varepsilon\}$. First, for any $x_0 \in \widehat{M}^8 \setminus \overline{E_{c_0}}$, pick $r_0 \in (0, \frac{1}{4}\mathrm{inj}_{\hat g}(\widehat{M}^8))$ small enough that $B_{2r_0}^{\hat g}(x_0) \cap \overline{E_{c_0}} = \emptyset$ and $C\widehat{\Lambda}_0 r_0^2 + c r_0 < 1$, and consider the compact paraboloids $P_\lambda := \{(x, z) \in \widehat{M}^8 \times [0, \infty) : \frac{1}{2}|x - x_0|_{\hat g}^2 + 10\varepsilon z \le \frac{1}{2}\lambda r_0^2\}$ ($\lambda \in (0, 1]$). By Step~3b(iii), $P_\lambda \cap \overline{\widetilde{\Omega}_\varepsilon} = \emptyset$ for small $\lambda > 0$. If $\lambda_* := \inf\{\lambda \in (0, 1] : P_\lambda \cap \overline{\widetilde{\Omega}_\varepsilon} \neq \emptyset\} < 1$, then any first contact point $(x_*, z_*) \in \partial P_{\lambda_*} \cap \partial \widetilde{\Omega}_\varepsilon$ has $z_* > 0$ and is touched from the exterior by the smooth hypersurface $\partial P_{\lambda_*}$, so $(x_*, z_*) \in \mathrm{Reg}(\partial \widetilde{\Omega}_\varepsilon)$~\cite{All72, Mas74}. Letting $f(x, z) := \frac{1}{2}|x - x_0|_{\hat g}^2 + 10\varepsilon z$ and $N := -\nabla f / |\nabla f|$ (outward from $(\widehat{M}^8 \times \mathbb{R}) \setminus P_{\lambda_*}$), in $\hat g$-normal coordinates at $x_0$ with $r = |x_* - x_0|_{\hat g} \le r_0$ we have
\[
H_{\hat g+dz^2}^{\mathrm{out}}\big((\widehat{M}^8 \times \mathbb{R}) \setminus P_{\lambda_*}\big) + \frac{1}{\varepsilon}\langle N, \partial_z \rangle = \operatorname{div}_{\hat g+dz^2}\!\left(\frac{\nabla f}{|\nabla f|}\right) - \frac{10}{\sqrt{r^2 + 100\varepsilon^2}} \le \frac{8 + C\widehat{\Lambda}_0 r^2 - 10}{\sqrt{r^2 + 100\varepsilon^2}} < 0 < c,
\]
contradicting $\widetilde{\Omega}_\varepsilon \subset (\widehat{M}^8 \times (0, \infty)) \setminus P_{\lambda_*}$ at $(x_*, z_*)$ where $H_{\hat g+dz^2}^{\mathrm{out}}(\partial \widetilde{\Omega}_\varepsilon) + \frac{1}{\varepsilon}\langle N, \partial_z \rangle = c$. Hence no contact occurs for any $\lambda \in (0, 1)$, so $\overline{\mathcal{U}_\varepsilon} \cap \{|x - x_0|_{\hat g}^2 + 20\tau < r_0^2\} = \emptyset$ for all small $\varepsilon > 0$.

Now define the Barles--Perthame half-relaxed limits through strictly positive times $s > 0$: $\bar v(x, \tau) := \limsup_{\varepsilon \downarrow 0,\; (y, s) \to (x, \tau),\; s > 0} \mathbf{1}_{\overline{\mathcal{U}_\varepsilon}}(y, s)$ and $\underline{v}(x, \tau) := \liminf_{\varepsilon \downarrow 0,\; (y, s) \to (x, \tau),\; s > 0} \mathbf{1}_{\mathcal{U}_\varepsilon}(y, s)$ on $\widehat{M}^8 \times [0, \infty)$. By the paraboloid barrier and $E_{c_0} \times (0, \infty) \subset \mathcal{U}_\varepsilon$, at $\tau = 0$ we have $\mathbf{1}_{E_{c_0}} \le \underline{v}(\cdot, 0) \le \bar v(\cdot, 0) \le \mathbf{1}_{\overline{E_{c_0}}}$. To verify that $\bar v$ is a viscosity subsolution of~\eqref{eq:forced-level-set} on $\widehat{M}^8 \times (0, \infty)$, let $\tilde\phi \in C^\infty(\widehat{M}^8 \times (0, \infty))$ touch $\bar v$ strictly from above at $(x_0, \tau_0)$ with $\tau_0 > 0$ (so $\bar v - \tilde\phi$ has a strict local maximum at $(x_0, \tau_0)$). If $\bar v(x_0, \tau_0) = 0$, then since $\bar v \ge 0$, $\tilde\phi$ has a local minimum at $(x_0, \tau_0)$, so $\nabla_g \tilde\phi = 0$, $\partial_\tau \tilde\phi = 0$, and $\nabla_g^2 \tilde\phi \ge 0$, satisfying the subsolution inequality trivially. Assume $\bar v(x_0, \tau_0) = 1$; by standard Barles--Perthame selection, there exist $\varepsilon_k \downarrow 0$ and local maxima $(x_k, \tau_k) \to (x_0, \tau_0)$ of $\mathbf{1}_{\overline{\mathcal{U}_{\varepsilon_k}}} - \tilde\phi$ with $(x_k, \tau_k) \in \overline{\mathcal{U}_{\varepsilon_k}}$. Set $\phi_k(x, z) := \tilde\phi(x, \varepsilon_k z)$ and
\[
q_k := \nabla_{g+dz^2}\phi_k(x_k, \tau_k/\varepsilon_k) = \nabla_g \tilde\phi(x_k, \tau_k) + \varepsilon_k \partial_\tau \tilde\phi(x_k, \tau_k)\,\partial_z \in T_{x_k}\widehat{M}^8 \oplus \mathbb{R}\partial_z.
\]
Whenever $q_k \neq 0$, $(x_k, \tau_k)$ cannot lie in the open set $\mathcal{U}_{\varepsilon_k}$ (otherwise $\nabla_g \tilde\phi = 0$ and $\partial_\tau \tilde\phi = 0$ there), so $(x_k, \tau_k) \in \partial \mathcal{U}_{\varepsilon_k}$; thus $\overline{\widetilde{\Omega}_{\varepsilon_k}} \subset \{\phi_k \ge \phi_k(x_k, \tau_k/\varepsilon_k)\}$ locally, meaning the smooth level set $\{\phi_k = \phi_k(x_k, \tau_k/\varepsilon_k)\}$ touches $\partial \widetilde{\Omega}_{\varepsilon_k}$ from the exterior at $(x_k, \tau_k/\varepsilon_k) \in \mathrm{Reg}(\partial \widetilde{\Omega}_{\varepsilon_k})$~\cite{All72, Mas74}, with common outward unit normal $N_{\varepsilon_k} = -q_k / |q_k|_{g+dz^2}$ and $\langle N_{\varepsilon_k}, \partial_z \rangle = -\varepsilon_k \partial_\tau \tilde\phi(x_k, \tau_k) / |q_k|_{g+dz^2}$. Comparing outward mean curvatures via $H_{g+dz^2}^{\mathrm{out}}(\partial \widetilde{\Omega}_{\varepsilon_k}) \le H_{g+dz^2}^{\mathrm{out}}(\{\phi_k \ge \phi_k(x_k, \tau_k/\varepsilon_k)\}) = |q_k|_{g+dz^2}^{-1}\operatorname{tr}_{q_k^\perp} \nabla^2_{g+dz^2}\phi_k$ and substituting $H_{g+dz^2}^{\mathrm{out}}(\partial \widetilde{\Omega}_{\varepsilon_k}) + \frac{1}{\varepsilon_k}\langle N_{\varepsilon_k}, \partial_z \rangle = c$ yields the exact invariant projected-Hessian inequality
\[
\partial_\tau \tilde\phi(x_k, \tau_k) \le \operatorname{tr}_{q_k^\perp}\!\left(\nabla^2_{g+dz^2}\phi_k\right)\Big|_{(x_k, \tau_k/\varepsilon_k)} - c |q_k|_{g+dz^2}.
\]
Choosing a $g$-orthonormal basis $\{e_1, \dots, e_8\}$ of $T_{x_k}\widehat{M}^8$ together with $\partial_z$ gives a $(g + dz^2)$-orthonormal frame at $(x_k, \tau_k/\varepsilon_k)$ in which the product Hessian $\nabla^2_{g+dz^2}\phi_k$ has block matrix
\[
\begin{pmatrix} (\nabla_g^2 \tilde\phi)(e_i, e_j) & \varepsilon_k\, e_i(\partial_\tau \tilde\phi) \\ \varepsilon_k\, e_j(\partial_\tau \tilde\phi) & \varepsilon_k^2\, \partial_\tau^2 \tilde\phi \end{pmatrix}\Bigg|_{(x_k, \tau_k)};
\]
since orthogonal projection onto $q_k^\perp$ has operator norm~$1$, the off-diagonal contributions are $O(\varepsilon_k |\nabla_g \partial_\tau \tilde\phi(x_k, \tau_k)|_g)$ and the vertical second-derivative contribution is $O(\varepsilon_k^2 |\partial_\tau^2 \tilde\phi(x_k, \tau_k)|)$, both vanishing uniformly as $k \to \infty$. Now consider the two cases of~\cite[Proposition~2.2.8]{Gig06}:
\begin{itemize}
\item If $\nabla_g \tilde\phi(x_0, \tau_0) \neq 0$: then $q_k \neq 0$ for all large $k$, $q_k/|q_k|_{g+dz^2} \to (\nabla_g \tilde\phi/|\nabla_g \tilde\phi|_g, 0)$, $|q_k|_{g+dz^2} \to |\nabla_g \tilde\phi(x_0, \tau_0)|_g$, and letting $k \to \infty$ gives $\partial_\tau \tilde\phi \le \operatorname{tr}_{(\nabla_g \tilde\phi)^\perp}(\nabla_g^2 \tilde\phi) - c|\nabla_g \tilde\phi|_g$ at $(x_0, \tau_0)$.
\item If $\nabla_g \tilde\phi(x_0, \tau_0) = 0$ and $\nabla_g^2 \tilde\phi(x_0, \tau_0) = 0$: suppose for contradiction that $\partial_\tau \tilde\phi(x_0, \tau_0) = 2\alpha > 0$. Then for all large $k$, $\partial_\tau \tilde\phi(x_k, \tau_k) \ge \alpha > 0$, forcing $|q_k|_{g+dz^2} \ge \varepsilon_k \alpha > 0$ automatically (so $q_k \neq 0$). Since $|\operatorname{tr}_{q_k^\perp} \nabla^2_{g+dz^2}\phi_k| \le C(\|\nabla_g^2 \tilde\phi(x_k, \tau_k)\|_g + \varepsilon_k|\nabla_g \partial_\tau \tilde\phi|_g + \varepsilon_k^2|\partial_\tau^2 \tilde\phi|) \to 0$ and $c|q_k|_{g+dz^2} \ge 0$, the invariant projected-Hessian inequality yields $\alpha \le \partial_\tau \tilde\phi(x_k, \tau_k) \to 0$, a contradiction; hence $\partial_\tau \tilde\phi(x_0, \tau_0) \le 0$.
\end{itemize}
Thus $\bar v$ is a viscosity subsolution of~\eqref{eq:forced-level-set} on $\widehat{M}^8 \times (0, \infty)$; symmetrically (reversing the signs at local minima of $\mathbf{1}_{\mathcal{U}_{\varepsilon_k}} - \tilde\phi$, where $q_k \neq 0$ forces contact from the interior of $\widetilde{\Omega}_{\varepsilon_k}$), $\underline{v}$ is a viscosity supersolution. Comparing with $\chi_\eta^\pm(u_c)$ (for smooth non-decreasing $\chi_\eta^\pm : \mathbb{R} \to [0, 1]$ approximating $\mathbf{1}_{[0, \infty)}$ from above and $\mathbf{1}_{(0, \infty)}$ from below) and letting $\eta \downarrow 0$ gives
\[
\mathbf{1}_{\Omega_\tau^{(c)}} = \mathbf{1}_{\{u_c(\cdot, \tau) > 0\}} \le \underline{v}(\cdot, \tau) \le \bar v(\cdot, \tau) \le \mathbf{1}_{\{u_c(\cdot, \tau) \ge 0\}} = \mathbf{1}_{\overline{\Omega_\tau^{(c)}}} \qquad \forall\, \tau > 0.
\]
In particular, for every compact $K \Subset \Omega_\tau^{(c)}$ (resp.\ $K \Subset \widehat{M}^8 \setminus \overline{\Omega_\tau^{(c)}}$), we have $K \subset \widetilde{\Omega}_\varepsilon(\tau/\varepsilon)$ (resp.\ $K \cap \overline{\widetilde{\Omega}_\varepsilon(\tau/\varepsilon)} = \emptyset$) for all small $\varepsilon > 0$. Hence at every continuity point $t > 0$ of $s \mapsto \operatorname{Vol}_g(\Omega_s^{(c)})$ (co-countably many $t$, where $\operatorname{Vol}_g(\partial \Omega_t^{(c)}) = 0$), $\widetilde{\Omega}_\varepsilon(t/\varepsilon) \to \Omega_t^{(c)}$ in $L^1(\widehat{M}^8)$ and $\widehat{\Omega}_\varepsilon(t) \to \Omega_t^{(c)} \times \mathbb{R}$ in $L^1_{\mathrm{loc}}(\widehat{M}^8 \times \mathbb{R})$ as $\varepsilon \downarrow 0$.

\emph{Step 3e (Translator calibration at all heights, inward $\mathcal{F}_c$-minimality, and uniform unit-height mass bound).}
Extending $N_\varepsilon$ vertically (independent of $z$) along the smooth foliation of Step~3b outside $S_\varepsilon$ yields a smooth unit vector field with $\nabla_{\partial_z} N_\varepsilon = 0$, $v_\varepsilon = \langle N_\varepsilon, -\partial_z \rangle > 0$, and
\[
\operatorname{div}_{g+dz^2}\!\left(e^{-z/\varepsilon} N_\varepsilon\right) = e^{-z/\varepsilon}\left(-H_{g+dz^2}^{\mathrm{out}}(\partial \widetilde{\Omega}_\varepsilon) - \frac{1}{\varepsilon}\langle N_\varepsilon, \partial_z \rangle\right) = -c\, e^{-z/\varepsilon}.
\]
Because $\mathcal{H}^8(S_\varepsilon) = 0$, on any compact subset of $\widehat{M}^8 \times (0, \infty)$ covering $S_\varepsilon$ by balls $\{B_{r_i}(y_i)\}$ with $\sum r_i^8 < \eta \to 0$ makes the boundary flux across $\partial(\bigcup B_{r_i})$ vanish as $O(\eta) \to 0$, so this divergence identity holds distributionally on $\mathrm{int}(\widetilde{\Omega}_\varepsilon) \setminus (\overline{E_{c_0}} \times (0, \infty))$. Let $b > 0$ first be a generic slicing height (valid for a.e.\ $b > 0$ by BV slicing~\cite{Mag12}, so the upper BV trace of $\widetilde{\Omega}_\varepsilon$ on $\{z = b\}$ agrees $\mathcal{H}^8$-a.e.\ with the canonical open slice $\widetilde{\Omega}_\varepsilon(b) := \{x : (x, b) \in \widetilde{\Omega}_\varepsilon\}$), and let $E \subset \widehat{M}^8$ be any Caccioppoli set with $E_{c_0} \subset E \subset \widetilde{\Omega}_\varepsilon(b)$. To justify the boundary flux cleanly away from $\partial E_{c_0} \times (b, \infty)$, for small $\eta \in (0, s(b)/2)$ (so $\overline{N_\eta(E_{c_0})} \subset \widetilde{\Omega}_\varepsilon(b)$ by Step~3b(i), chosen generically so $\mathcal{H}^7_g(\partial N_\eta(E_{c_0}) \cap \partial^* E) = 0$) and large $R > b$, set $E_\eta := E \cup \overline{N_\eta(E_{c_0})} \subset \widetilde{\Omega}_\varepsilon(b)$ and apply Gauss--Green to $e^{-z/\varepsilon} N_\varepsilon$ on the truncated domain $Q_{\varepsilon, b, \eta, R} := (\widetilde{\Omega}_\varepsilon \setminus (E_\eta \times (0, \infty))) \cap \{b < z < R\} \subset \widetilde{\Omega}_\varepsilon \setminus (\overline{N_\eta(E_{c_0})} \times (0, \infty))$ (whose closure is strictly disjoint from $\overline{E_{c_0}} \times [0, \infty)$, and across whose outer regular boundary $\mathrm{Reg}(\partial \widetilde{\Omega}_\varepsilon) \setminus S_\varepsilon$ the vertically invariant field $N_\varepsilon$ extends smoothly, covering $S_\varepsilon \cap \overline{Q_{\varepsilon, b, \eta, R}}$ by balls with $\sum r_i^8 < \delta \to 0$). Since $|N_\varepsilon| \le 1$, the top flux at $z = R$ is $O(e^{-R/\varepsilon}) \to 0$, the bottom flux at $z = b$ is $\int_{(\widetilde{\Omega}_\varepsilon(b) \setminus E_\eta) \times \{b\}} e^{-b/\varepsilon} v_\varepsilon\, dV_g \ge 0$, and the lateral flux along $\partial^* E_\eta \times (b, R)$ has absolute value at most $\varepsilon e^{-b/\varepsilon} \mathrm{Per}_g(E_\eta)$ (in particular $\operatorname{Flux}_{\mathrm{lat}} \ge -\varepsilon e^{-b/\varepsilon} \mathrm{Per}_g(E_\eta)$). Because $E_{c_0} \subset E$ and $\partial E_{c_0}$ is smooth, BV slicing along normal fibers $\{y\} \times (-\eta, \eta)$ ($y \in \partial E_{c_0}$) shows $\mathcal{H}^7_g(\partial N_\eta(E_{c_0}) \cap E^{(0)}) \le (1 + C\eta)\mathrm{Per}_g(E; \overline{N_\eta(E_{c_0})} \setminus E_{c_0})$, hence $\mathrm{Per}_g(E_\eta) \le (1 + C\eta)\mathrm{Per}_g(E) \to \mathrm{Per}_g(E)$ as $\eta \downarrow 0$. Letting $R \to \infty$ and then $\eta \downarrow 0$ yields, setting $A_\varepsilon := z_\#(\mathcal{H}^8 \llcorner \Sigma_\varepsilon)$ and $J_\varepsilon(b) := \frac{1}{\varepsilon}\int_{(b, \infty)} e^{-(z-b)/\varepsilon}\, dA_\varepsilon(z)$,
\begin{equation}\label{eq:calib-Jeps}
J_\varepsilon(b) \le \mathrm{Per}_g(E) - c \int_0^\infty e^{-s}\big(\mathrm{Vol}_g(\widetilde{\Omega}_\varepsilon(b + \varepsilon s)) - \mathrm{Vol}_g(E)\big)\, ds \le \mathrm{Per}_g(E),
\end{equation}
for a.e.\ $b > 0$ (where the second inequality uses $E \subset \widetilde{\Omega}_\varepsilon(b) \subset \widetilde{\Omega}_\varepsilon(b + \varepsilon s)$). For any \emph{prescribed} height $b \ge 0$ and any Caccioppoli $E$ with $E_{c_0} \subset E \subset \widetilde{\Omega}_\varepsilon(b)$ (interpreting $\widetilde{\Omega}_\varepsilon(0) := E_{c_0}$), choose a sequence of good slicing heights $b_i \downarrow b$. By vertical monotonicity, $E \subset \widetilde{\Omega}_\varepsilon(b) \subset \widetilde{\Omega}_\varepsilon(b_i)$ remains admissible at every $b_i$; passing $b_i \downarrow b$ in~\eqref{eq:calib-Jeps} using right-continuity of $b \mapsto J_\varepsilon(b) = \frac{1}{\varepsilon}\int_{(b, \infty)} e^{-(z-b)/\varepsilon}\, dA_\varepsilon(z)$ (by dominated convergence on the open tail $(b, \infty)$) and dominated convergence in the volume integral establishes~\eqref{eq:calib-Jeps} at \emph{every} prescribed height $b \ge 0$. Moreover, integrating $J_\varepsilon(s)$ over $s \in [b, b+1]$ and applying Fubini gives the exact identity
\begin{equation}\label{eq:Aeps-Jeps}
A_\varepsilon\big((b, b+1]\big) = \int_b^{b+1} J_\varepsilon(s)\, ds + \varepsilon\big(J_\varepsilon(b) - J_\varepsilon(b+1)\big) \le \int_b^{b+1} J_\varepsilon(s)\, ds + \varepsilon J_\varepsilon(b).
\end{equation}
Taking $E = E_{c_0}$ (admissible for every $b \ge 0$) immediately gives the uniform unit-height mass bound $\mathcal{H}^8(\Sigma_\varepsilon(t) \cap (\widehat{M}^8 \times (b', b'+1])) \le (1 + \varepsilon)\mathrm{Per}_g(E_{c_0})$ for all $t > 0$ and every real $b' \ge -t/\varepsilon$.

Now let $t \in (0, \infty)$ be any continuity point of $s \mapsto \operatorname{Vol}_g(\Omega_s^{(c)})$, let $E$ be any Caccioppoli set with $E_{c_0} \subset E \subset \Omega_t^{(c)}$, and choose $\delta > 0$ arbitrarily small such that $t + \delta$ is also a continuity point of $s \mapsto \operatorname{Vol}_g(\Omega_s^{(c)})$. By strict nesting $\overline{\Omega_t^{(c)}} \Subset \Omega_{t+\delta}^{(c)}$ and Step~3d, for all sufficiently small $\varepsilon > 0$ we have $E \subset \overline{\Omega_t^{(c)}} \subset \widetilde{\Omega}_\varepsilon(z_0)$ at $z_0 := (t+\delta)/\varepsilon$. By coarea along $z$, $J_\varepsilon(z_0) \ge \int_0^\infty e^{-s}\mathrm{Per}_g(\widetilde{\Omega}_\varepsilon(z_0 + \varepsilon s))\, ds$, so~\eqref{eq:calib-Jeps} at $b = z_0$ gives $\int_0^\infty e^{-s}\mathcal{F}_c(\widetilde{\Omega}_\varepsilon(z_0 + \varepsilon s))\, ds \le \mathcal{F}_c(E)$. Letting $\varepsilon \downarrow 0$ (Fatou's lemma + BV lower semicontinuity + Step~3d at the continuity time $t + \delta$) gives $\mathcal{F}_c(\Omega_{t+\delta}^{(c)}) \le \mathcal{F}_c(E)$, and letting $\delta \downarrow 0$ along continuity times yields $\mathcal{F}_c(\Omega_t^{(c)}) \le \mathcal{F}_c(E)$ for all co-countably many $t \in (0, \infty)$. For arbitrary $t \in (0, \infty]$ and $E_{c_0} \subset E \subset \Omega_t^{(c)}$, pick continuity points $t_j \uparrow t$ (so $\Omega_{t_j}^{(c)} \uparrow \Omega_t^{(c)}$ in $L^1$ by~(1)); submodularity of $\mathcal{F}_c$ combined with $\mathcal{F}_c(\Omega_{t_j}^{(c)}) \le \mathcal{F}_c(E \cap \Omega_{t_j}^{(c)})$ gives $\mathcal{F}_c(E \cup \Omega_{t_j}^{(c)}) \le \mathcal{F}_c(E)$, and letting $j \to \infty$ gives $\mathcal{F}_c(\Omega_t^{(c)}) \le \mathcal{F}_c(E)$.

\emph{Step 3f (Brakke limit, exact unit density, space-time first-variation convergence, and global $L^2$ dissipation).}
For any fixed $\psi \in C_c^2(\widehat{M}^8 \times \mathbb{R})$ and $\varphi := \psi^2 \ge 0$, since $\vec{H}_\varepsilon = \vec{v}_\varepsilon + c N_\varepsilon$ and $\vec{v}_\varepsilon = \frac{v_\varepsilon}{\varepsilon} N_\varepsilon$ with $v_\varepsilon \ge 0$, we have the exact estimate $-\varphi\langle \vec{H}_\varepsilon, \vec{v}_\varepsilon\rangle = -\varphi|\vec{v}_\varepsilon|^2 - c\varphi|\vec{v}_\varepsilon| \le -\varphi|\vec{v}_\varepsilon|^2$ and $\langle \nabla \varphi, \vec{v}_\varepsilon \rangle \le \frac{1}{2}\varphi|\vec{v}_\varepsilon|^2 + 2|\nabla \psi|^2$. Substituting into~\eqref{eq:trans-brakke} cancels the $|\vec{v}_\varepsilon|^2$ term and (by the uniform unit-height mass bound from Step~3e) shows that $t \mapsto \int_{\Sigma_\varepsilon(t)} \psi^2\, d\mathcal{H}^8 - C(\psi) t$ is non-increasing on $(t_0(\psi, \varepsilon), \infty)$. By Helly's selection theorem and diagonalization~\cite[Section~7]{Ilm94}, passing to a subsequence $\varepsilon_j \downarrow 0$, the Radon measures $\Sigma_{\varepsilon_j}(t)$ converge weakly for \emph{every} $t > 0$ to a Radon measure $\hat\mu_t$ on $\widehat{M}^8 \times \mathbb{R}$. Because shifting $z$ by $h$ shifts $t$ by $\varepsilon_j h \to 0$, at every continuity time $t > 0$ of $s \mapsto \hat\mu_s$ (co-countably many $t$), $\hat\mu_t$ is $\mathbb{R}$-translation invariant and hence splits as $\hat\mu_t = \mu_t^{(c)} \times \mathcal{L}^1$.

Let $\mathcal{T}_0 \subset (0, \infty)$ be the co-countable set of $t > 0$ at which $s \mapsto \operatorname{Vol}_g(\Omega_s^{(c)})$, $s \mapsto \mathcal{F}_c(\Omega_s^{(c)})$ (hence $s \mapsto \mathrm{Per}_g(\Omega_s^{(c)})$), and $s \mapsto \hat\mu_s$ are all continuous. For any $t \in \mathcal{T}_0$ and $\delta \in (0, t)$, apply~\eqref{eq:calib-Jeps}--\eqref{eq:Aeps-Jeps} with $E = \Omega_{t-\delta}^{(c)}$ (admissible for all $b \ge t/\varepsilon_j$ and all sufficiently small $\varepsilon_j$ by Step~3d) to obtain
\[
\mathcal{H}^8\big(\Sigma_{\varepsilon_j}(t) \cap (\widehat{M}^8 \times (0, 1])\big) = A_{\varepsilon_j}\big((t/\varepsilon_j, t/\varepsilon_j + 1]\big) \le (1 + \varepsilon_j)\mathrm{Per}_g(\Omega_{t-\delta}^{(c)}).
\]
Letting $j \to \infty$ (lower semicontinuity on $\widehat{M}^8 \times (0, 1)$) gives $\mu_t^{(c)}(\widehat{M}^8) \le \mathrm{Per}_g(\Omega_{t-\delta}^{(c)})$, and letting $\delta \downarrow 0$ yields $\mu_t^{(c)}(\widehat{M}^8) \le \mathrm{Per}_g(\Omega_t^{(c)})$. Conversely, since $\widehat{\Omega}_{\varepsilon_j}(t) \to \Omega_t^{(c)} \times \mathbb{R}$ in $L^1_{\mathrm{loc}}$ (Step~3d), BV lower semicontinuity gives $\mathrm{Per}_g(\Omega_t^{(c)}; U) \le \mu_t^{(c)}(U)$ for every open $U \subset \widehat{M}^8$. Combining both bounds forces exact equality $\mu_t^{(c)} = |\partial^* \Omega_t^{(c)}|$ for all $t \in \mathcal{T}_0$, with zero sheet cancellation: by Reshetnyak's continuity theorem~\cite{Mag12}, $\Sigma_{\varepsilon_j}(t) \rightharpoonup |\partial^* \Omega_t^{(c)} \times \mathbb{R}|$ as varifolds and $N_{\varepsilon_j} |\Sigma_{\varepsilon_j}(t)| \rightharpoonup \nu_{\Omega_t^{(c)}} |\partial^* \Omega_t^{(c)} \times \mathbb{R}|$ for every $t \in \mathcal{T}_0$.

To pass the first variation and forced Brakke inequality cleanly without pointwise subsequences, set $d\bar\mu_j := d|\Sigma_{\varepsilon_j}(t)|\, dt$ on $\widehat{M}^8 \times \mathbb{R} \times (0, \infty)$ and $d\bar\mu := d(\mu_t^{(c)} \times \mathcal{L}^1)\, dt$. Because $\mathcal{T}_0$ has full measure in $(0, \infty)$ and, setting $a := \max(-R - \frac{1}{2}, -t/\varepsilon_j)$, every point of $\Sigma_{\varepsilon_j}(t) \cap (\widehat{M}^8 \times [-R, R])$ lies in $\{z > -t/\varepsilon_j\} \cap (\widehat{M}^8 \times [-R, R]) \subset \widehat{M}^8 \times (a, a + \lceil 2R \rceil + 1]$ (a union of $\lceil 2R \rceil + 1$ half-open unit slabs with $b' \ge -t/\varepsilon_j$, immune to endpoint atoms when $2R \in \mathbb{Z}$), we have $\mathcal{H}^8(\Sigma_{\varepsilon_j}(t) \cap (\widehat{M}^8 \times [-R, R])) \le (\lceil 2R \rceil + 1)(1 + \varepsilon_j)\mathrm{Per}_g(E_{c_0})$ for every $R > 0$ and $t > 0$; dominated convergence in $t$ therefore gives weak convergence of space-time measures $d\bar\mu_j \rightharpoonup d\bar\mu$ and of the oriented-normal vector measures $\lambda_j^{(2)} := c N_{\varepsilon_j}\, d\bar\mu_j \rightharpoonup c \nu_{\Omega_t^{(c)}}\, d\bar\mu$. By~\eqref{eq:trans-L2} and $|\vec{H}_{\varepsilon_j}| \le |\vec{H}_{\varepsilon_j} - c N_{\varepsilon_j}| + c$, the space-time vector measures $\lambda_j^{(1)} := \vec{H}_{\varepsilon_j}\, d\bar\mu_j$ have uniformly bounded $L^2(d\bar\mu_j)$ norms on every compact $\widehat{M}^8 \times [-R, R] \times (0, T)$, so passing to a further subsequence $\lambda_j^{(1)} \rightharpoonup \vec{H}\, d\bar\mu$ for a Borel vector field $\vec{H} \in L^2_{\mathrm{loc}}(d\bar\mu)$. For any $Y \in C_c^\infty(\widehat{M}^8 \times \mathbb{R} \times (0, \infty); T(\widehat{M}^8 \times \mathbb{R}))$, integrating the spatial first variation of $\Sigma_{\varepsilon_j}(t)$ over $t$ and letting $j \to \infty$ (using varifold convergence $\Sigma_{\varepsilon_j}(t) \rightharpoonup |\partial^* \Omega_t^{(c)} \times \mathbb{R}|$ for a.e.\ $t$ and dominated convergence) gives
\[
\int_0^\infty \int_{\widehat{M}^8 \times \mathbb{R}} \operatorname{div}_{\partial^* \Omega_t^{(c)} \times \mathbb{R}} Y\, d(\mu_t^{(c)} \times \mathcal{L}^1)\, dt = -\int_0^\infty \int_{\widehat{M}^8 \times \mathbb{R}} \langle Y, \vec{H} \rangle\, d(\mu_t^{(c)} \times \mathcal{L}^1)\, dt.
\]
Testing with $Y(x, z, t) = \chi(t) Z(x, z)$ over a countable dense family of $Z$ shows that on a full-measure subset $\mathcal{T} \subset \mathcal{T}_0$, $\vec{H}(\cdot, t) = \vec{H}(\mu_t^{(c)} \times \mathbb{R})$ is the generalized mean curvature vector of $\mu_t^{(c)} \times \mathbb{R}$ (independent of $z$ and orthogonal to $\partial_z$). Completing the square $-\varphi \langle \vec{H}_\varepsilon, \vec{v}_\varepsilon \rangle = -\varphi |\vec{H}_\varepsilon - \frac{c}{2} N_\varepsilon|^2 + \frac{c^2}{4}\varphi$ in the time-integrated form of~\eqref{eq:trans-brakke} between any $0 < t_1 < t_2$ in $\mathcal{T}_0$ (with $\varphi(x, z, t) = \phi(x, t)\eta(z) \ge 0$, $\int \eta = 1$) and applying lower semicontinuity of the convex quadratic functional $\int \varphi |d\lambda/d\bar\mu|^2\, d\bar\mu$ to both $\lambda_j^{(1)} - \frac{1}{2}\lambda_j^{(2)}$ and $\lambda_j^{(1)} - \lambda_j^{(2)}$ yields the integral forced Brakke inequality for $t \mapsto \mu_t^{(c)}$ between all $t_1 < t_2$ in $\mathcal{T}_0$ and the global dissipation bound $\int_0^\infty \int_{\widehat{U}} |H_g^{\mathrm{out}} - c|^2\, d\mu_t^{(c)}\, dt \le \mathcal{F}_c(E_{c_0})$. At the at-most-countable exceptional times $t \in (0, \infty) \setminus \mathcal{T}_0$, since $s \mapsto \mu_s^{(c)}(\phi) - C(\phi, c)s$ is non-increasing on $\mathcal{T}_0$ for every $\phi \in C_c^2(\widetilde{U}; [0, \infty))$, defining $\mu_t^{(c)} := \lim_{\mathcal{T}_0 \ni s \uparrow t} \mu_s^{(c)}$ (the left-continuous Radon-measure limit) extends $t \mapsto \mu_t^{(c)}$ to a Radon-measure family forming an integral forced Brakke flow on $(0, \infty)$ (integral for a.e.\ $t > 0$, and in fact for every $t \in \mathcal{T}_0$).
\end{proof}

\subsection{Static Compactness, Joint Translator Compactness, and Two-Sheet Separation}\label{subsec:mcf-reg}

We now establish three modular regularity ingredients that yield optimal regularity, multiplicity~$1$, and zero slits for $\Gamma^{(c)} = \partial \Omega_\infty^{(c)}$: static compactness for inward $\mathcal{F}_{c_j}$-minimizers (Lemma~\ref{lem:inward-compact}), forced clearing-out and joint compactness of translator pairs (Lemma~\ref{lem:translator-compact}), and White's Key Lemma together with uniform quantitative two-sheet separation in $\mathbb{R}^9$ (Lemma~\ref{lem:two-sheet}).

\begin{lemma}[Static compactness and Wickramasekera regularity for inward $\mathcal{F}_{c_j}$-minimizers]\label{lem:inward-compact}
Let $d \in \{7, 8\}$, let $U_j \subset \mathbb{R}^{d+1}$ be open sets exhausting an open set $U \subset \mathbb{R}^{d+1}$ (meaning every open $W \Subset U$ satisfies $W \Subset U_j$ for all sufficiently large $j$), let $g_j$ be smooth Riemannian metrics on $U_j$ with $g_j \to g_{\mathrm{Euc}}$ in $C^\infty_{\mathrm{loc}}(U)$, and let $c_j \ge 0$ with $c_j \to 0$. Suppose $\Omega_j \subset U_j$ are open Caccioppoli sets satisfying:
\begin{enumerate}
\item[(a)] \emph{Inward $\mathcal{F}_{c_j}$-minimality:} for every open $W \Subset U$, all sufficiently large $j$ (with $W \Subset U_j$), and every Caccioppoli $E \subset \Omega_j$ with $\Omega_j \setminus E \Subset W$,
\[
\mathrm{Per}_{g_j}(\Omega_j; W) + c_j \mathrm{Vol}_{g_j}(\Omega_j \cap W) \le \mathrm{Per}_{g_j}(E; W) + c_j \mathrm{Vol}_{g_j}(E \cap W);
\]
\item[(b)] \emph{Varifold and phase convergence:} $|\partial^* \Omega_j| \rightharpoonup V$ as varifolds in $U$ (on every $W \Subset U$ for large $j$) to a stationary integral $d$-varifold $V$ in $(U, g_{\mathrm{Euc}})$, and $\mathbf{1}_{\Omega_j} \to \mathbf{1}_\Omega$ in $L^1_{\mathrm{loc}}(U)$;
\item[(c)] \emph{Unit-density phase jump:} at every regular point $x \in \mathrm{Reg}(V)$ of multiplicity~$1$, $\mathbf{1}_\Omega$ is not identically~$1$ a.e.\ in a neighborhood of $x$ (so $\mathbf{1}_\Omega$ jumps from $1$ to $0$ across every multiplicity-$1$ regular sheet).
\end{enumerate}
Then:
\begin{enumerate}
\item Every regular point $x \in \mathrm{Reg}(V)$ has multiplicity $m \in \{1, 2\}$; if $\mathbf{1}_\Omega$ jumps across $\mathrm{Reg}(V)$ near $x$ then $m = 1$, and if $\mathbf{1}_\Omega \equiv 1$ a.e.\ on both sides near $x$ then $m = 2$ (and $\mathbf{1}_\Omega \equiv 0$ on both sides cannot occur).
\item $\mathrm{Reg}(V)$ is globally stable (for all compactly supported normal-bundle variations on $\mathrm{Reg}(V)$).
\item $V$ has no classical singularities (Wickramasekera's $\alpha$-structural hypothesis holds).
\item Consequently, by Wickramasekera~\cite[Theorem~3.1]{Wic14}, $\dim_{\mathcal{H}}(\mathrm{Sing}(V)) \le d - 7$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Let $x_0 \in \mathrm{Reg}(V)$ have multiplicity $m \in \mathbb{Z}_{\ge 1}$ and tangent hyperplane $P$ with unit normal $\nu_P$. Choose a small radius $r > 0$ and height $h := \varepsilon r$ ($\varepsilon \in (0, 1/10)$) so that $V$ is a smooth minimal graph $m|S|$ ($S = \{x' + f(x')\nu_P : x' \in B_r^d(x_0)\}$, $|f| < h/4$, $|\nabla f| < \varepsilon$) inside the graph-adapted cylinder
\[
C_{r, h} := \big\{x' + (f(x') + t)\nu_P : x' \in B_r^d(x_0),\; |t| < h\big\} \Subset U.
\]
Since $|\partial^* \Omega_j|(C_{r, h} \setminus \{|t| < h/2\}) \to 0$, the relative isoperimetric inequality forces $\mathbf{1}_\Omega$ to be constant ($0$ or $1$) a.e.\ on $C^+ := \{h/2 < t < h\} \cap C_{r, h}$ and on $C^- := \{-h < t < -h/2\} \cap C_{r, h}$.
\begin{itemize}
\item If $(\mathbf{1}_\Omega|_{C^+}, \mathbf{1}_\Omega|_{C^-}) = (0, 0)$: then $\mathbf{1}_{\Omega_j} \to 0$ in $L^1(C_{r, h})$. By Fubini/coarea, choose $r' \in (r/2, r)$ and $h' \in (h/2, h)$ (depending on $j$) with $|\partial^* \Omega_j|(\partial C_{r', h'}) = 0$ and $\mathcal{H}^d(\Omega_j \cap \partial C_{r', h'}) \to 0$. Testing~(a) with $E_j := \Omega_j \setminus C_{r', h'} \subset \Omega_j$ gives $\mathrm{Per}_{g_j}(\Omega_j; C_{r', h'}) \le \mathcal{H}^d(\Omega_j \cap \partial C_{r', h'}) + c_j \mathrm{Vol}_{g_j}(C_{r', h'}) \to 0$, contradicting $m \ge 1$.
\item If $(\mathbf{1}_\Omega|_{C^+}, \mathbf{1}_\Omega|_{C^-}) = (1, 0)$ or $(0, 1)$ (say $(1, 0)$): choose $r' \in (r/2, r)$ and $h' \in (h/2, h)$ by Fubini/coarea so $|\partial^* \Omega_j|(\partial C_{r', h'}) = 0$ and $\mathcal{H}^d_{g_j}(\Omega_j \cap \{t = -h'\}) \to 0$. Deleting $C_{r', h'}$ from $\Omega_j$ adds at most $(1 + o_j(1))(1 + C\varepsilon)\mathcal{H}^d(S \cap C_{r', h'})$ on $\{t = h'\}$, $o_j(1)$ on $\{t = -h'\}$, and $(1 + o_j(1)) C\varepsilon (r')^d$ on the lateral rim; letting $j \to \infty$ and $\varepsilon \downarrow 0$ yields $m \le 1$, so $m = 1$.
\item If $(\mathbf{1}_\Omega|_{C^+}, \mathbf{1}_\Omega|_{C^-}) = (1, 1)$: the same deletion creates at most $(1 + o_j(1))\big(2(1 + C\varepsilon)\mathcal{H}^d(S \cap C_{r', h'}) + C\varepsilon (r')^d\big)$, giving $m \le 2$; hypothesis~(c) excludes $m = 1$, so $m = 2$.
\end{itemize}

(2) Let $\Sigma_0$ be any connected component of $\mathrm{Reg}(V)$ (constant multiplicity $m \in \{1, 2\}$ by~(1)) and let $\varphi \in C_c^\infty(\Sigma_0)$ be any compactly supported smooth function with $\varphi \ge 0$ (arbitrary support size inside $\Sigma_0$). Choose a compact smooth domain $W \Subset \Sigma_0$ with $\mathrm{supp}(\varphi) \Subset \mathrm{int}(W)$ and $\sigma > 0$ small enough that the normal exponential map embeds the open normal disk bundle $N_\sigma(W) := \exp^\perp(\{v \in NW : |v| < \sigma\}) \Subset U$ diffeomorphically onto a tubular neighborhood of $W$ meeting $\mathrm{spt}\|V\|$ only along $W$, perturbing $\partial W$ slightly inside a smooth exhaustion of $\Sigma_0$ by coarea so that $|\partial^* \Omega_j|(\exp^\perp(\{v \in N\Sigma_0|_{\partial W} : |v| < \sigma\})) = 0$ for all $j$.
\begin{itemize}
\item If $m = 1$: by~(1), $\mathbf{1}_\Omega$ jumps across $\Sigma_0$, which globally orients $\Sigma_0$ by its outward-from-$\Omega$ unit normal $\nu$ ($\mathbf{1}_\Omega = 1$ on $\{-\sigma < t < 0\}$, $\mathbf{1}_\Omega = 0$ on $\{0 < t < \sigma\}$ in normal coordinates $\exp_x(t\nu(x))$). For fixed small $s > 0$ and $\delta \in (0, \sigma/4)$, choose $\delta_j \in (\delta/2, \delta)$ by Fubini/coarea so $\mathcal{H}^d(\Omega_j \cap \{t = +\delta_j\}) \to 0$ and $|\partial^* \Omega_j|(\partial T_{s, \delta_j}) = 0$, where $T_{s, \delta_j} := \{\exp_x(t\nu(x)) : x \in W,\; -\delta_j - s\varphi(x) < t < \delta_j\}$. Applying~(a) to $E_j := \Omega_j \setminus T_{s, \delta_j} \subset \Omega_j$ (note $\varphi \equiv 0$ on $\partial W$, so the lateral rim $\partial W \times (-\delta_j, \delta_j)$ has area $\le C(W)\delta$) and letting $j \to \infty$, then $\delta \downarrow 0$, gives $\mathrm{Area}(W) \le \mathrm{Area}(\mathrm{graph}_W(-s\varphi)) = \mathrm{Area}(W) + \frac{s^2}{2} Q_{\Sigma_0}(\varphi, \varphi) + O(s^3)$, hence $Q_{\Sigma_0}(\varphi, \varphi) \ge 0$.
\item If $m = 2$: by~(1), $\mathbf{1}_\Omega \equiv 1$ a.e.\ on both sides of $W$. Even if $\Sigma_0$ is one-sided, the symmetric normal-distance tube $T_{s, \delta} := \{\exp_x(v) \in N_\sigma(W) : x \in W,\; |v| < \delta + s\varphi(x)\}$ is well-defined and smooth on its two boundary sheets (which locally form $\mathrm{graph}_W(\pm(\delta + s\varphi))$). Testing~(a) with $E_j := \Omega_j \setminus T_{s, \delta_j}$ (selecting $\delta_j \in (\delta/2, \delta)$ with $|\partial^* \Omega_j|(\partial T_{s, \delta_j}) = 0$) and letting $j \to \infty$, then $\delta \downarrow 0$, gives $2\mathrm{Area}(W) \le \mathrm{Area}(\mathrm{graph}_W(s\varphi)) + \mathrm{Area}(\mathrm{graph}_W(-s\varphi)) = 2\mathrm{Area}(W) + s^2 Q_{\Sigma_0}(\varphi, \varphi) + O(s^3)$, hence $Q_{\Sigma_0}(\varphi, \varphi) \ge 0$.
\end{itemize}
For any compactly supported smooth section $\psi \in \Gamma_c^\infty(N\Sigma_0)$ of the normal bundle of $\Sigma_0$ (even if $\Sigma_0$ is one-sided), $|\psi| \in W_0^{1,2}(\Sigma_0)$ is a nonnegative scalar function with $|\nabla|\psi|| = |\nabla^\perp \psi|$ a.e., so approximating $|\psi|$ by nonnegative $\varphi_k \in C_c^\infty(\Sigma_0)$ gives $Q_{\Sigma_0}(\psi, \psi) = Q_{\Sigma_0}(|\psi|, |\psi|) \ge 0$. Thus $\mathrm{Reg}(V)$ is globally stable.

(3) By~\cite[Section~3, Remark~(3)]{Wic14}, Wickramasekera's $\alpha$-structural hypothesis~(S3) holds automatically provided no tangent cone to $V$ at a singular point is supported by the union of $N \ge 3$ distinct $d$-dimensional half-hyperplanes meeting along a common $(d-1)$-dimensional subspace. Suppose for contradiction that $V$ admits such a tangent cone $V_0 = \lim_{k \to \infty} \lambda_k(V - x_0) = \mathbb{R}^{d-1} \times \sum_{i=1}^N m_i |R_i|$ in $\mathbb{R}^{d+1}$ ($\lambda_k \to \infty$) at some $x_0 \in \mathrm{Sing}(V)$, where $R_1, \dots, R_N \subset \mathbb{R}^2$ ($N \ge 3$) are \emph{distinct} rays from $0$ in cyclic order with unit directions $e_i$ (not all contained in a single line, as $N \ge 3$) and integer multiplicities $m_i \ge 1$ satisfying the balancing condition $\sum_{i=1}^N m_i e_i = 0$.

Passing to a diagonal blow-up of $(\Omega_j, g_j, c_j)$ around $x_0$ preserves~(a)--(b) and yields a limiting phase $\Omega_0 \subset \mathbb{R}^{d+1}$. Moreover, hypothesis~(c) inherits automatically from $V$ to $V_0$: at any multiplicity-$1$ regular point $y \in \mathrm{Reg}(V_0)$, Allard's regularity theorem~\cite{All72} (since $V$ is stationary) gives smooth multiplicity-$1$ graphical convergence $\lambda_k(V - x_0) \to V_0$ near $y$; by~(c) on $V$, $\mathbf{1}_{\lambda_k(\Omega - x_0)}$ jumps from $1$ to $0$ across $\lambda_k(\mathrm{Reg}(V) - x_0)$ near $y$ for all large $k$, and passing $k \to \infty$ gives that $\mathbf{1}_{\Omega_0}$ jumps across $V_0$ near $y$. Applying~(1) to the regular part $\mathbb{R}^{d-1} \times (R_i \setminus \{0\})$ of each ray $R_i$ shows that on the $N$ open sectors $W_1, \dots, W_N \subset \mathbb{R}^2$ between consecutive rays $R_i, R_{i+1}$ (indices mod $N$), $\mathbf{1}_{\Omega_0}$ is constant a.e.\ with value $\sigma_i \in \{0, 1\}$, no ray separates $(0, 0)$, and each ray $R_i$ has $m_i = 1$ if $\sigma_{i-1} \neq \sigma_i$ and $m_i = 2$ if $\sigma_{i-1} = \sigma_i = 1$.

Because $N \ge 3$, the rays $R_1, \dots, R_N$ are not all collinear, and $\sum_{k=1}^N m_k e_k = 0$ ($m_k \ge 1$), every sector angle $\theta_k$ satisfies $0 < \theta_k < \pi$ strictly (if some $\theta_k \ge \pi$, choosing a unit vector $u$ orthogonal to $e_k$ pointing into $W_k$ would give $e_\ell \cdot u \le 0$ for all $\ell$ with strict inequality for at least one ray, contradicting $\sum_\ell m_\ell (e_\ell \cdot u) = 0$); in particular $\sin\theta_k > 0$ for all $k$. Moreover, since no ray separates $(0, 0)$, at least one sector $W_i$ has $\sigma_i = 1$ (and angle $\theta_i \in (0, \pi)$), bounded by $R_i$ and $R_{i+1}$. Let $T \subset W_i$ be the open isosceles triangle with vertices $0, e_i, e_{i+1}$ (legs of length $1$ and base chord $[e_i, e_{i+1}]$ of length $2\sin(\theta_i/2) < 2$). Choose $C = C(V_0) > \max(2/\sin(\theta_i/2),\, 2/\sin\theta_{i-1},\, 2/\sin\theta_{i+1})$ (well-defined since all three sines are strictly positive) so that for small $\delta > 0$, the disk $B_{C\delta}^2(0)$ contains the intersection of the two lines parallel to $R_i, R_{i+1}$ shifted outward by distance $\delta$ into $W_{i-1}, W_{i+1}$, and outside $B_{C\delta}^2(0)$ those two shifted segments stay strictly inside $W_{i-1}$ and $W_{i+1}$ away from all other rays $R_k$. Let $D_{\delta, \eta} \subset \mathbb{R}^2$ be the open polygon bounded by the chord $[e_i, e_{i+1}]$ shifted slightly by a small offset $\eta \in (0, \delta)$ along its normal, those two shifted segments, and $\partial B_{C\delta}^2(0)$. Consider the inward competitor $E_j := \Omega_j \setminus (B_R^{d-1} \times D_{\delta, \eta}) \subset \Omega_j$ for large $R > 1$, passing first to a subsequence of $j \to \infty$ (using $\mathbf{1}_{\Omega_j} \to \mathbf{1}_{\Omega_0}$ in $L^1_{\mathrm{loc}}$ and Fubini/coarea so that the boundary traces converge in $L^1$ for a.e.\ parameter triple) and choosing a single generic triple $(\delta, \eta, R) \in (\delta_0/2, \delta_0) \times (0, \delta_0/4) \times (R_0/2, R_0)$ for which $|\partial^* \Omega_j|(\partial(B_R^{d-1} \times D_{\delta, \eta})) = 0$ for all $j$ and the BV traces of $\Omega_j$ on the shifted segments in $W_{i-1}, W_{i+1}$ converge in $L^1$ to $\sigma_{i-1}, \sigma_{i+1}$ (using $g_j \to g_{\mathrm{Euc}}$ in $C^\infty_{\mathrm{loc}}$ so all $g_j$-areas carry a $(1 + o_j(1))$ conversion factor, with the shifted chord trace contributing $g_j$-area at most $(1 + o_j(1))(2\sin(\theta_i/2) + C\delta)\omega_{d-1} R^{d-1}$). Deleting $B_R^{d-1} \times D_{\delta, \eta}$ removes all sheets of $V_0$ along $B_R^{d-1} \times (([0, e_i] \cup [0, e_{i+1}]) \setminus B_{C\delta}^2(0))$ (saving at least $(1 - o_j(1))(m_i + m_{i+1})(1 - C\delta)\omega_{d-1} R^{d-1}$ in $g_j$-area), and creates new $g_j$-boundary:
\begin{itemize}
\item along the offset segment in $W_{i-1}$ (of length $1 + O(\delta)$): area $(\sigma_{i-1} + o_j(1))(1 + C\delta)\omega_{d-1} R^{d-1} = (m_i - 1 + o_j(1))(1 + C\delta)\omega_{d-1} R^{d-1}$;
\item along the offset segment in $W_{i+1}$ (of length $1 + O(\delta)$): area $(m_{i+1} - 1 + o_j(1))(1 + C\delta)\omega_{d-1} R^{d-1}$;
\item along the chord $[e_i, e_{i+1}]$: area at most $(2\sin(\theta_i/2) + C\delta)\omega_{d-1} R^{d-1}$;
\item along $\partial B_{C\delta}^2(0)$ and the vertex corners: area at most $C\delta\,\omega_{d-1} R^{d-1}$;
\item along the prism caps $\partial B_R^{d-1} \times D_{\delta, \eta}$: area at most $C R^{d-2}$.
\end{itemize}
Applying~(a) and letting $j \to \infty$ (with $c_j \to 0$) yields
\[
(m_i + m_{i+1})(1 - C\delta)\omega_{d-1} R^{d-1} \le \big((m_i - 1) + (m_{i+1} - 1) + 2\sin(\theta_i/2) + C'\delta\big)\omega_{d-1} R^{d-1} + C R^{d-2},
\]
so $2 \le 2\sin(\theta_i/2) + C''\delta + C R^{-1}$, a contradiction for $\delta$ small and $R$ large.

(4) Follows immediately from (2), (3), and Wickramasekera~\cite[Theorem~3.1]{Wic14}.
\end{proof}

\section{Nine-Dimensional Translator Compactness, Two-Sheet Separation, and Co-Countable Smoothness}\label{app:translators}

This appendix completes the proof of the intermediate lemmas for Theorem~\ref{thm:mcf-exhaustion}: localized forced Huisken monotonicity and joint translator compactness, White's Key Lemma and two-sheet separation in $\mathbb{R}^9$, multiplicity-one and zero-slit regularity, and co-countable smoothness of $\Gamma^{(c)}$.

\begin{lemma}[Localized forced Huisken monotonicity, quantitative clearing-out, joint translator compactness, and parabolic regularity]\label{lem:translator-compact}
The following hold for the forced Brakke flows $\mu_t^{(c)}$ on $(\widehat{M}^8, \hat g) \hookrightarrow \mathbb{R}^N$, the $9$-dimensional translator flows $\Sigma_\varepsilon(t) = \partial_{\mathrm{rel}} \widetilde{\Omega}_\varepsilon - (0, t/\varepsilon)$ on $(\widehat{M}^8 \times \mathbb{R}, \hat g + dz^2) \hookrightarrow \mathbb{R}^{N+1}$ (relative to $\{z > -t/\varepsilon\}$, with their canonical open representatives $\widehat{\Omega}_\varepsilon(t) := \widetilde{\Omega}_\varepsilon - (0, t/\varepsilon)$ from Lemma~\ref{lem:forced-mcf} Step~3b), and all their parabolic rescalings embedded via rescalings of the fixed Nash embedding $\iota$:
\begin{enumerate}
\item \emph{Global and localized forced Huisken monotonicity:}
\begin{itemize}
\item[(1a)] \emph{Global monotonicity (boundary-free flows) and density at infinity:} Let $\{\mu_s\}$ be any boundary-free $d$-dimensional integral forced Brakke flow in $(\widehat{M}^8, \hat g) \hookrightarrow \mathbb{R}^N$ ($d = 7$, intrinsic normal velocity $\vec{v} = \vec{H}_g + \vec{f}$ with $\vec{f} \perp T\Sigma$, $|\vec{f}| \le c$, and ambient second fundamental form $|\vec{H}_{\mathrm{amb}}| \le K_0 := 7 K_{\mathrm{emb}}$) or any eternal unforced integral Brakke flow in $\mathbb{R}^9 \times \mathbb{R}$ ($d = 8$, $c = K_0 = 0$) with uniform polynomial mass growth $\sup_{s \in \mathbb{R}} \mu_s(B_R(0)) \le C_0 R^8$ for all $R \ge 1$ (which holds automatically with $C_0 = 20\omega_9$ for every translator limit flow by~\eqref{eq:unif-ball-del}). Setting $\rho_{(y, s_0)}(x, s) := (4\pi(s_0 - s))^{-d/2} \exp(-|x - y|_{\mathbb{R}^{N_d}}^2 / (4(s_0 - s)))$ ($N_7 = N$, $N_8 = 9$), for every $(y, s_0) \in \mathbb{R}^{N_d} \times \mathbb{R}$ and all $s_1 < s_2 < s_0$ in the time domain of $\{\mu_s\}$ we have the integrated monotonicity inequality
\[
\begin{aligned}
&e^{-\frac{1}{2}(c + K_0)^2 s_2}\int \rho_{(y, s_0)}(x, s_2)\, d\mu_{s_2}(x) - e^{-\frac{1}{2}(c + K_0)^2 s_1}\int \rho_{(y, s_0)}(x, s_1)\, d\mu_{s_1}(x) \\
&\quad \le -\frac{1}{2}\int_{s_1}^{s_2} e^{-\frac{1}{2}(c + K_0)^2 s}\int \left|\vec{H}_{\mathbb{R}^{N_d}} - \frac{(\nabla^{\mathbb{R}^{N_d}}\rho)^\perp}{\rho}\right|^2 \rho\, d\mu_s\, ds \le 0
\end{aligned}
\]
(and the corresponding differential inequality holds for a.e.\ $s < s_0$, where $\vec{H}_{\mathbb{R}^{N_d}}$ is defined). Consequently, at every $(y, s_0) \in \mathrm{spt}(\mu)$, $\Theta(\mu, (y, s_0), \tau) := \int \rho_{(y, s_0)}(x, s_0 - \tau)\, d\mu_{s_0 - \tau}(x) \ge e^{-\frac{1}{2}(c + K_0)^2 \tau}$ for every $\tau > 0$ such that $s_0 - \tau$ lies in the time domain of $\{\mu_s\}$ (i.e., $\tau \in (0, s_0)$ for flows on $(0, \infty)$, and all $\tau > 0$ for eternal flows). Moreover, for any eternal unforced integral Brakke flow $\mu$ in $\mathbb{R}^9 \times \mathbb{R}$ with $\sup_{s \in \mathbb{R}} \mu_s(B_R(0)) \le C_0 R^8$, the \emph{Gaussian density at infinity} $\Theta_\infty(\mu) := \lim_{\tau \to +\infty} \Theta(\mu, (y, s_0), \tau) \in [0, \infty)$ exists by monotonicity and is independent of the center $(y, s_0) \in \mathbb{R}^9 \times \mathbb{R}$. \emph{Equality-case rigidity:} if in addition $\Theta(\mu, (y, s_0), \tau_1) = \Theta(\mu, (y, s_0), \tau_2)$ for some $0 < \tau_1 < \tau_2$ (in particular if $\Theta(\mu, (y, s_0), \tau)$ is constant for all $\tau > 0$), then $\mu$ is exact backward self-similar about $(y, s_0)$ at \emph{every} time in $[s_0 - \tau_2, s_0 - \tau_1]$ (resp.\ on $(-\infty, s_0)$): there exists an integral $8$-varifold $\Sigma$ satisfying $\vec{H}_\Sigma + \frac{x^\perp}{2} = 0$ $\Sigma$-a.e.\ such that the Radon measure $\mu_{s_0 - \lambda^2}$ equals the weight measure of the $8$-varifold pushforward $(T_y \circ D_\lambda)_\# \Sigma$ (explicitly, $\mu_{s_0 - \lambda^2} = \lambda^8 (T_y \circ D_\lambda)_\#^{\mathrm{meas}} \|\Sigma\|$, incorporating the $8$-dimensional dilation Jacobian $\lambda^8$, and $\mu_{s_0 - \lambda^2} = (T_y \circ D_\lambda)_\# \Sigma$ as $8$-varifolds at every integral slice) for every $\lambda \in [\sqrt{\tau_1}, \sqrt{\tau_2}]$ (resp.\ every $\lambda > 0$), where $T_y(x) := x + y$ and $D_\lambda(x) := \lambda x$.
\item[(1b)] \emph{Localized Riemannian monotonicity (translators and local flows):} Fix a smooth radial cutoff $\chi \in C_c^\infty([0, 1); [0, 1])$ with $\chi \equiv 1$ on $[0, 1/2]$ and $\chi \equiv 0$ on $[3/4, \infty)$. Let $\mathcal{M}$ be an integral forced Brakke flow on $(B_R(x_0), g_0) \times [s_1, s_0]$ ($d \in \{7, 8\}$; for any rescaled translator flow, $B_R(x_0) \times [s_1, s_0]$ is disjoint from the moving bottom boundary $\{z = -t/\varepsilon\}$ and from $\overline{E_{c_0}} \times \mathbb{R}$) with forcing bound $c_0 \ge 0$, $R < \mathrm{inj}_{g_0}(x_0)$, sectional curvature bound $|\mathrm{Rm}_{g_0}| \le \Lambda_g$ on $B_R(x_0)$ with $\Lambda_g R^2 \le 1$, and local mass ratio $\sup_{s \in [s_1, s_0]} R^{-d}\mathcal{M}(s)(B_R(x_0)) \le M_R$. In $g_0$-normal coordinates centered at $x_0$ with $r(x) := d_{g_0}(x, x_0)$ and $\rho_0(r, u) := (4\pi u)^{-d/2} e^{-r^2/(4u)}$, set $\Theta_{\mathrm{loc}}(\mathcal{M}, (x_0, s_0), u; R) := \int \chi(r/R)\rho_0(r, u)\, d\mathcal{M}(s_0 - u)$. Then for all $0 < u_1 < u_2 \le \min(R^2, s_0 - s_1)$,
\[
\begin{aligned}
\Theta_{\mathrm{loc}}(\mathcal{M}, (x_0, s_0), u_1; R) \le{}& e^{\frac{1}{2} c_0^2(u_2 - u_1) + 2 C_d \Lambda_g R\sqrt{u_2}} \bigg(\Theta_{\mathrm{loc}}(\mathcal{M}, (x_0, s_0), u_2; R) + C_d \Lambda_g M_R u_2 \\
&+ C_\chi M_R(1 + c_0 R + \Lambda_g R^2)\!\int_{u_1/R^2}^{u_2/R^2}\! v^{-d/2} e^{-1/(16v)}\, dv\bigg).
\end{aligned}
\]
In particular, at every $(x_0, s_0) \in \mathrm{spt}(\mathcal{M})$ and every $u \in (0, \min(R^2, s_0 - s_1)]$,
\[
\begin{aligned}
\Theta_{\mathrm{loc}}(\mathcal{M}, (x_0, s_0), u; R) \ge{}& e^{-\frac{1}{2} c_0^2 u - 2 C_d \Lambda_g R\sqrt{u}} - C_d \Lambda_g M_R u \\
&- C_\chi M_R(1 + c_0 R + \Lambda_g R^2)\!\int_0^{u/R^2}\! v^{-d/2} e^{-1/(16v)}\, dv.
\end{aligned}
\]
\end{itemize}
\item \emph{Quantitative local forced clearing-out:} For each $d \in \{7, 8\}$ and local mass ratio bound $M_1 \ge 1$, there exist constants $\eta_{\mathrm{cl}} = \eta_{\mathrm{cl}}(d, M_1) > 0$ and $\gamma_d > 0$ such that if $\mu$ is any integral forced Brakke flow on $(B_{2r}(x_0), g_0) \times [0, r^2/48]$ (for translators, disjoint from the moving bottom boundary $\{z = -t/\varepsilon\}$ and $\overline{E_{c_0}} \times \mathbb{R}$) with $2r < \mathrm{inj}_{g_0}(x_0)$, $c_0 r + \Lambda_g r^2 \le \gamma_d$, and $\sup_{s \in [0, r^2/48]} r^{-d}\mu(s)(B_{2r}(x_0)) \le M_1$, and if $\mu(0)(B_r(x_0)) < \eta_{\mathrm{cl}} r^d$, then
\[
\mu(s)(B_{r/4}(x_0)) = 0 \qquad \text{for a.e.\ } s \in \big[r^2/96,\, r^2/48\big].
\]
Moreover, if $\mu(s) = |\partial^* \Omega(s)|$ for a.e.\ $s \in [0, r^2/48]$ for either a forced level-set flow $\Omega_{t_0 + s}^{(c)}$ ($d = 7$, which obeys strict time-nesting $\overline{\Omega(s_1)} \subset \Omega(s_2)$) or a parabolically rescaled translator flow $\widehat{\Omega}(s)$ ($d = 8$, with its canonical open representative), then either $B_{r/8}(x_0) \cap \overline{\Omega(s)} = \emptyset$ or $B_{r/4}(x_0) \subset \Omega(s)$ pointwise on the entire open interval $s \in (r^2/96,\, r^2/48)$, so $\partial \Omega(s) \cap B_{r/8}(x_0) = \emptyset$ there.
\item \emph{Unweighted $9$-dimensional inward $\mathcal{F}_c$-minimality and universal local area-ratio bound for translators:} For any bounded precompact open set $U \Subset (\widehat{M}^8 \setminus \overline{E_{c_0}}) \times (0, \infty)$ and any locally finite-perimeter set $E \in BV_{\mathrm{loc}}(\widehat{M}^8 \times (0, \infty))$ with $E \subset \widetilde{\Omega}_\varepsilon$ and $\widetilde{\Omega}_\varepsilon \setminus E \Subset U$,
\[
\mathrm{Per}_{g+dz^2}(\widetilde{\Omega}_\varepsilon; U) + c\,\mathrm{Vol}_{g+dz^2}(\widetilde{\Omega}_\varepsilon \cap U) \le \mathrm{Per}_{g+dz^2}(E; U) + c\,\mathrm{Vol}_{g+dz^2}(E \cap U),
\]
valid at all scales independently of $\varepsilon$. In particular, for every parabolically rescaled translator flow $\mathcal{M}$ on $(B_{2R}(x_0), g_0) \times [s_1, s_2]$ separated from $\{z = -t/\varepsilon\}$ and $\overline{E_{c_0}} \times \mathbb{R}$ with $\|g_0 - g_{\mathrm{Euc}}\|_{C^1(B_{2R}(x_0))} \le \frac{1}{10}$ (and hence for every locally selected subflow $\Sigma' \le \mathcal{M}$ and every translator limit flow $\widetilde{\mathcal{M}}$), deleting any coordinate ball $B_r(x)$ in the nearly Euclidean rescaled chart from $\widehat{\Omega}(s)$ gives the universal scale-invariant local area-ratio bound
\begin{equation}\label{eq:unif-ball-del}
\mathcal{M}(s)(B_r(x)) \le \mathcal{H}^8_{g_0}(\partial B_r(x)) \le 20\omega_9 r^8 \qquad \forall\, \text{coordinate balls } B_r(x) \Subset B_{2R}(x_0),\; \forall\, s \in [s_1, s_2].
\end{equation}
\item \emph{Joint compactness, varifold convergence, and phase-support compatibility for translator pairs:} Let $(\mathcal{M}_j, \widehat{\Omega}_j, \widehat{K}_j)$ be any sequence of parabolically rescaled translator flows in $U_j \times (a_j, b_j) \subset \mathbb{R}^9 \times \mathbb{R}$ ($U_j \uparrow U$, $(a_j, b_j) \uparrow (a, b)$) obtained from our fixed product manifold $(\widehat{M}^8 \times \mathbb{R}, \hat g + dz^2)$ (compact base $\widehat{M}^8$, uniform bounded geometry) by rescaling factors $\lambda_j \to \infty$ (with aligned rescaled Nash embeddings $\iota_{\lambda_j}$ composed with ambient rigid motions sending the basepoint to $0$ and its tangent $9$-plane to $\mathbb{R}^9 \times \{0\} \subset \mathbb{R}^{N+1}$), each compactly separated from the moving bottom boundary $\{z = -t/\varepsilon_j\}$ and $\overline{E_{c_0}} \times \mathbb{R}$ on every compact subset of $U \times (a, b)$, with rescaled metrics $g_j \to g_{\mathrm{Euc}}$ in $C^\infty_{\mathrm{loc}}(U)$, rescaled Nash ambient second fundamental form $K_{\mathrm{emb}, j} := K_{\mathrm{emb}}/\lambda_j \to 0$, and forcing $c_j := c/\lambda_j \to 0$ (automatic uniform local mass ratios $\le 20\omega_9$ on every compact subset by~\eqref{eq:unif-ball-del}), where $\mathcal{O}_j := \{(x, s) : x \in \widehat{\Omega}_j(s)\}$ is open (canonical representative), $\mathcal{K}_j := (U_j \times (a_j, b_j)) \setminus \mathcal{O}_j$ is closed, and $\mathcal{M}_j(s) = |\partial^* \widehat{\Omega}_j(s)|$. Passing to a subsequence, we have simultaneously:
\begin{itemize}
\item[(J1)] $\mathcal{M}_j \rightharpoonup \widetilde{\mathcal{M}} = \{\widetilde{\mu}_s\}_{s \in (a, b)}$ as an unforced integral Brakke flow in $U \times (a, b)$ with Radon measure convergence $\mathcal{M}_j(s) \rightharpoonup \widetilde{\mu}_s$ for every $s \in (a, b)$ and $L^1$-in-time varifold convergence $\int_{s_1}^{s_2} \mathbf{F}_\phi(\mathcal{M}_j(s), \widetilde{\mu}_s)\, ds \to 0$ for every compactly supported smooth cutoff $\phi \in C_c^\infty(U; [0, 1])$ and $[s_1, s_2] \subset (a, b)$, together with full varifold convergence $\mathcal{M}_j(s) \rightharpoonup \widetilde{\mu}_s$ for a.e.\ $s \in (a, b)$ along the selected subsequence; $\mathcal{K}_j \to \mathcal{K}$ in the Kuratowski topology on $U \times (a, b)$, with monotone decreasing closed slices $\widetilde{K}_s := \{x \in U : (x, s) \in \mathcal{K}\}$ and open complements $\widetilde{\Omega}_s := U \setminus \widetilde{K}_s$; and $\mathbf{1}_{\widehat{\Omega}_j(s)} \to f(\cdot, s)$ in $L^1_{\mathrm{loc}}(U)$ for all co-countably many $s \in (a, b)$ (monotone non-decreasing in $s$). Furthermore, $\mathrm{spt}(\widetilde{\mathcal{M}}) \subset \mathcal{K}$ and $f(\cdot, s) = 1$ a.e.\ on $\widetilde{\Omega}_s$.
\item[(J2)] \emph{Quantitative clearing-out transfer and zero-mass compatibility dichotomy:} Let $M_1$ bound $\sup_{s \in [s_0, s_0 + r^2/48]} r^{-8}\mathcal{M}_j(s)(B_{2r}(x_0))$ uniformly on $B_{2r}(x_0) \Subset U$ ($[s_0, s_0 + r^2/48] \subset (a, b)$; in particular $M_1 = 2^8 \cdot 20\omega_9$ always holds by~\eqref{eq:unif-ball-del}). If $\widetilde{\mu}_{s_0}(B_r(x_0)) < \eta_{\mathrm{cl}}(8, 2 M_1)(\frac{15}{16} r)^8$ (in particular if $\widetilde{\mu}_{s_0}(B_r(x_0)) = 0$), then for all large $j$, either $B_{r/9}(x_0) \subset \widehat{\Omega}_j(s)$ on $(s_0 + r^2/96, s_0 + r^2/56)$ or $B_{r/9}(x_0) \subset \widehat{K}_j(s)$ for all $s \le s_0 + r^2/56$; hence in the limit either $B_{r/9}(x_0) \subset \widetilde{\Omega}_s$ for all $s \in (s_0 + r^2/96, s_0 + r^2/56)$, or $B_{r/9}(x_0) \subset \widetilde{K}_s$ for all $s \le s_0 + r^2/56$. Consequently, if $(x_0, s_0) \notin \mathrm{spt}(\widetilde{\mathcal{M}})$, there exists an open neighborhood $Q_0 = B_\rho(x_0) \times (s_0 - \rho^2, s_0 + \rho^2) \Subset U \times (a, b)$ on which either ($Q_0 \subset (U \times (a, b)) \setminus \mathcal{K}$ and $f \equiv 1$ a.e.\ on $Q_0$) or ($Q_0 \subset \mathcal{K}$ and $f \equiv 0$ a.e.\ on $Q_0$); in particular $\partial \mathcal{K} \subset \mathrm{spt}(\widetilde{\mathcal{M}})$, and on every connected open space-time region disjoint from $\mathrm{spt}(\widetilde{\mathcal{M}})$, $f \equiv 1$ a.e.\ implies containment in $(U \times (a, b)) \setminus \mathcal{K}$.
\item[(J3)] \emph{Strict smooth barrier comparison:} If $\{B(\tau)\}_{\tau \in [0, \tau_1]}$ is a smooth compact family of open sets in $U$ moving as a strict subsolution of unforced MCF ($v_{\mathrm{out}} < H^{\mathrm{out}}$ strictly everywhere on $\partial B(\tau)$) with $\overline{B(0)} \Subset \widetilde{\Omega}_{s_0}$ ($[s_0, s_0 + \tau_1] \subset (a, b)$), then $B(\tau) \subset \widetilde{\Omega}_{s_0 + \tau}$ for all $\tau \in [0, \tau_1]$.
\item[(J4)] \emph{Iterated limits and stationary regularity via~\cite{Whi09}:} Every further parabolic rescaling or time-shift limit of $(\widetilde{\mathcal{M}}, \mathcal{K})$ is itself a direct limit of a diagonal subsequence of rescaled translator pairs and inherits~(J1)--(J3). If $\widetilde{V} = \widetilde{\mu}_{s_0}$ is a stationary integral $8$-varifold arising at a time $s_0$ along which a subsequence satisfies $\sup_k \int_W |\vec{H}_{j_k}(s_0)|\, d\mathcal{M}_{j_k}(s_0) < \infty$ for every $W \Subset U$, then along a further subsequence $\mathcal{M}_{j_k}(s_0) \rightharpoonup \widetilde{V}$ as varifolds and $\mathbf{1}_{\widehat{\Omega}_{j_k}(s_0)} \to \mathbf{1}_{\Omega_{s_0}}$ in $L^1_{\mathrm{loc}}(U)$, and $\widetilde{V}$ satisfies all hypotheses of Lemma~\ref{lem:inward-compact} ($d = 8$), so $\mathrm{Reg}(\widetilde{V})$ is globally stable, $\widetilde{V}$ has no classical singularities, and $\dim_{\mathcal{H}}(\mathrm{Sing}(\widetilde{V})) \le 1$; in particular, if $U = \mathbb{R}^9$ and $\widetilde{V}$ has tangent cone at infinity $2|Q|$, then $\widetilde{V}$ is either a translated double plane $2|Q + a|$ ($a \in \mathbb{R}^9$) or two distinct parallel planes $|Q_1| + |Q_2|$.
\end{itemize}
\item \emph{Scale-invariant parabolic regularity and smooth bootstrap criterion for translators and locally selected subflows:} There exists a universal constant $\varepsilon_{\mathrm{reg}} > 0$ such that if $\mathcal{M}$ is any parabolically rescaled translator flow $\mathcal{M}(s) = |\partial^* \widehat{\Omega}(s)|$ or any locally selected subflow $\mathcal{M}(s) = |\partial^* \Omega'(s) \cap B_{2\rho}(y_0)|$ of an open subset $\Omega'(s) \subset \widehat{\Omega}(s) \cap B_{2\rho}(y_0)$ (for instance, the restriction to $B_{2\rho}(y_0)$ of a union of open connected components of $\widehat{\Omega}(s) \cap U'$ for some ambient domain $U' \supset B_{2\rho}(y_0)$) satisfying $\mathcal{M}(s) \le |\partial^* \widehat{\Omega}(s)|$, $\partial \Omega'(s) \cap B_{2\rho}(y_0) \subset \partial \widehat{\Omega}(s) \cap B_{2\rho}(y_0)$, and the exact rescaled spatial first-variation equality~\eqref{eq:trans-first-var} and integrated forced Brakke equality~\eqref{eq:trans-brakke} for \emph{all} pairs of times $s_1 \le s_2$ in the \emph{closed} interval $[t_0 - 2\rho^2, t_0 + 2\rho^2]$ (in particular, this holds automatically whenever~\eqref{eq:trans-first-var}--\eqref{eq:trans-brakke} hold on an open time interval strictly containing $[t_0 - 2\rho^2, t_0 + 2\rho^2]$) on $(B_{2\rho}(y_0), g_0) \times [t_0 - 2\rho^2, t_0 + 2\rho^2]$ (obtained from $(\widehat{M}^8 \times \mathbb{R}, \hat g + dz^2)$ by rescaling factor $\lambda > 0$ and embedded via the aligned rescaled Nash embedding $\iota_\lambda$, with rescaled forcing $\tilde c = c/\lambda$, rescaled ambient second fundamental form $K_{\mathrm{emb}, 0} = K_{\mathrm{emb}}/\lambda$, and rescaled metric $g_0^{(\rho)}$ on $B_2(0)$ after scaling $(B_{2\rho}(y_0), g_0) \times [t_0 - 2\rho^2, t_0 + 2\rho^2]$ to $B_2(0) \times [-2, 2]$, separated from the moving bottom boundary $\{z = -t/\varepsilon\}$ and $\overline{E_{c_0}} \times \mathbb{R}$) satisfying for an $8$-plane $P$ through $y_0$:
\begin{itemize}
\item[(R1)] $L^2$-height excess $\rho^{-12}\int_{t_0 - 2\rho^2}^{t_0 + 2\rho^2} \int_{B_{2\rho}(y_0)} \operatorname{dist}(x, P)^2\, d\mathcal{M}(s)\, ds < \varepsilon_{\mathrm{reg}}$;
\item[(R2)] start-time mass upper bound $\mathcal{M}(t_0 - 2\rho^2)(B_{2\rho}(y_0)) < \frac{3}{2}\omega_8 (2\rho)^8$;
\item[(R3)] \emph{end-time mass lower bound} $\mathcal{M}(t_0 + 2\rho^2)(B_\rho(y_0)) > \frac{1}{2}\omega_8 \rho^8$ (excluding premature disappearance);
\item[(R4)] scale-invariant forcing, Nash embedding, and metric bound $\tilde c \rho + K_{\mathrm{emb}, 0}\rho + \|g_0^{(\rho)} - g_{\mathrm{Euc}}\|_{C^4(B_2(0))} < \varepsilon_{\mathrm{reg}}$;
\end{itemize}
then on $B_{\rho/2}(y_0) \times [t_0 - \rho^2/4, t_0 + \rho^2/4]$, $\mathcal{M}$ is a single multiplicity-$1$ smooth graph $x_8 = u(x', s)$ over $P$ solving the smooth forced MCF graph equation, every point of $\mathrm{graph}\, u(\cdot, s)$ is a smooth regular point of the \emph{full} translator boundary $\partial \widehat{\Omega}(s)$ (strictly disjoint from all other components of $\partial \widehat{\Omega}(s)$), and whenever the left-hand sides of~(R1) and~(R4) are both $< \eta$ for a parameter $\eta \in (0, \varepsilon_{\mathrm{reg}}]$, $u$ obeys uniform scale-invariant parabolic $C^{2,\alpha}$ bounds $\rho^{-1}\|u\|_{C^0} + \|Du\|_{C^0} + \rho\|D^2 u\|_{C^0} + \rho^{1+\alpha}[D^2 u]_{C^{0,\alpha}} + \rho\|\partial_s u\|_{C^0} + \rho^{1+\alpha}[\partial_s u]_{C^{0,\alpha}} \le \Psi(\eta)$, where $\Psi(\eta) \to 0$ as $\eta \downarrow 0$ (uniformly in $\varepsilon$). Consequently, if $\widetilde{\mathcal{M}} = \lim_{j \to \infty} \mathcal{M}_j$ is a translator limit flow as in~(4) whose approximating translators $\mathcal{M}_j$ satisfy~(R1)--(R4) on $B_{2\rho}(y_0) \times [t_0 - 2\rho^2, t_0 + 2\rho^2]$ for all sufficiently large $j$, then passing the resulting smooth graphs $u_j \to u$ via Arzel\`a--Ascoli represents $\widetilde{\mathcal{M}}$ on $B_{\rho/2}(y_0) \times [t_0 - \rho^2/4, t_0 + \rho^2/4]$ as a single multiplicity-$1$ smooth classical MCF graph $x_8 = u(x', s)$ over $P$ with the same scale-invariant parabolic $C^{2,\alpha}$ bounds.
\end{enumerate}
\end{lemma}

\begin{proof}
(1a) Because $\vec{v} = \vec{H}_g + \vec{f}$ is tangent to $\widehat{M}^8$ and $\vec{H}_{\mathrm{amb}} \perp T\widehat{M}^8$, we have $\vec{v} = \vec{H}_{\mathbb{R}^{N_d}} + \vec{u}$ with $\vec{u} := \vec{f} - \vec{H}_{\mathrm{amb}} \perp T\Sigma$ satisfying $|\vec{u}| \le c + K_0$, $\langle \nabla_g \varphi, \vec{v} \rangle = \langle \nabla^{\mathbb{R}^{N_d}}\varphi, \vec{v} \rangle$, and $\langle \vec{H}_g, \vec{v} \rangle = \langle \vec{H}_{\mathbb{R}^{N_d}}, \vec{v} \rangle$ for every $\varphi \in C_c^2(\mathbb{R}^{N_d})$. Hence the intrinsic forced Brakke inequality coincides identically with the extrinsic Euclidean forced Brakke inequality in $\mathbb{R}^{N_d}$. For arbitrary $s_1 < s_2 < s_0$ in the time domain of $\{\mu_s\}$, testing the \emph{integrated} forced Brakke inequality on $[s_1, s_2]$ directly against compactly supported smooth approximations of the time-dependent test function $\psi(x, s) := e^{-\frac{1}{2}(c + K_0)^2 s}\rho_{(y, s_0)}(x, s)$ (valid globally for the boundary-free flows $\mu_t^{(c)}$ on compact $\widehat{M}^8$ and eternal limits $\widetilde{\mathcal{M}}$ with polynomial mass growth $\mu_s(B_R(0)) \le C_0 R^8$, without differentiating across exceptional times) and using $\partial_s \rho + \operatorname{div}_\Sigma(\nabla^{\mathbb{R}^{N_d}}\rho) + \frac{|(\nabla^{\mathbb{R}^{N_d}}\rho)^\perp|^2}{\rho} = 0$, $\int \operatorname{div}_\Sigma(\nabla^{\mathbb{R}^{N_d}}\rho)\, d\mu_s = -\int \langle \vec{H}_{\mathbb{R}^{N_d}}, \nabla^{\mathbb{R}^{N_d}}\rho \rangle\, d\mu_s$, and $\langle \vec{u}, \nabla^{\mathbb{R}^{N_d}}\rho \rangle = \langle \vec{u}, (\nabla^{\mathbb{R}^{N_d}}\rho)^\perp \rangle$ at a.e.\ $s \in [s_1, s_2]$ gives
\begin{align*}
&e^{-\frac{1}{2}(c + K_0)^2 s_2}\int \rho\, d\mu_{s_2} - e^{-\frac{1}{2}(c + K_0)^2 s_1}\int \rho\, d\mu_{s_1} \\
&\quad \le \int_{s_1}^{s_2} e^{-\frac{1}{2}(c + K_0)^2 s}\int \Bigg(-\left|\vec{H}_{\mathbb{R}^{N_d}} - \frac{(\nabla^{\mathbb{R}^{N_d}}\rho)^\perp}{\rho}\right|^2 \\
&\quad \phantom{{}\le \int_{s_1}^{s_2}} + \left\langle \vec{u},\, \frac{(\nabla^{\mathbb{R}^{N_d}}\rho)^\perp}{\rho} - \vec{H}_{\mathbb{R}^{N_d}} \right\rangle - \frac{1}{2}(c + K_0)^2\Bigg)\rho\, d\mu_s\, ds \\
&\quad \le -\frac{1}{2}\int_{s_1}^{s_2} e^{-\frac{1}{2}(c + K_0)^2 s}\int \left|\vec{H}_{\mathbb{R}^{N_d}} - \frac{(\nabla^{\mathbb{R}^{N_d}}\rho)^\perp}{\rho}\right|^2 \rho\, d\mu_s\, ds \le 0,
\end{align*}
yielding the stated integrated monotonicity inequality for all $s_1 < s_2 < s_0$ (and the corresponding differential inequality at a.e.\ $s < s_0$). For the density lower bound, fix $(y, s_0) \in \mathrm{spt}(\mu)$ and $\tau' > 0$. Pick a dense sequence $(x_k, s_k) \to (y, s_0)$ with $|s_k - s_0| < \tau'/2$ where $\mu_{s_k}$ is an integral $d$-varifold and $\Theta^d(\mu_{s_k}, x_k) \ge 1$. Applying monotonicity between the fixed time $s_0 - \tau'$ and $s_k$ with center $(x_k, s_k + \tau)$ ($\tau > 0$) gives
\[
\int \rho_{(x_k, s_k + \tau)}(z, s_k)\, d\mu_{s_k}(z) \le e^{\frac{1}{2}(c + K_0)^2 (s_k - s_0 + \tau')} \int \rho_{(x_k, s_k + \tau)}(z, s_0 - \tau')\, d\mu_{s_0 - \tau'}(z).
\]
Letting $\tau \downarrow 0$ sends the left-hand side to $\Theta^d(\mu_{s_k}, x_k) \ge 1$ and the right-hand side to $e^{\frac{1}{2}(c+K_0)^2(s_k - s_0 + \tau')}\int \rho_{(x_k, s_k)}(z, s_0 - \tau')\, d\mu_{s_0 - \tau'}(z)$; then letting $k \to \infty$ by dominated convergence against the single fixed measure $d\mu_{s_0 - \tau'}$ yields $\Theta(\mu, (y, s_0), \tau') \ge e^{-\frac{1}{2}(c + K_0)^2 \tau'}$. Finally, for an eternal unforced flow $\mu$ in $\mathbb{R}^9 \times \mathbb{R}$ with $\sup_{s \in \mathbb{R}} \mu_s(B_R(0)) \le C_0 R^8$, fix any $(y, s_0) \in \mathbb{R}^9 \times \mathbb{R}$ and write $s = -\tau \to -\infty$; splitting $\mathbb{R}^9$ into $|x| \le \tau^{3/4}$ (where $|\rho_{(y, s_0)}(x, s)/\rho_{(0, 0)}(x, s) - 1| = O(\tau^{-1/4})$ uniformly) and dyadic shells $|x| \sim 2^k \tau^{3/4}$ (whose Gaussian tail against $\mu_s(B_R(0)) \le C_0 R^8$ is $O(e^{-c\sqrt{\tau}})$) yields $\int |\rho_{(y, s_0)}(x, s) - \rho_{(0, 0)}(x, s)|\, d\mu_s(x) \to 0$ as $s \to -\infty$, showing that $\Theta_\infty(\mu) = \lim_{\tau \to +\infty} \Theta(\mu, (y, s_0), \tau) < \infty$ is finite and independent of $(y, s_0)$.

For the \emph{equality-case rigidity}, assume $\Theta(\mu, (y, s_0), \tau_1) = \Theta(\mu, (y, s_0), \tau_2)$ for $0 < \tau_1 < \tau_2$, and set $s_1 := s_0 - \tau_2 < s_2 := s_0 - \tau_1 < s_0$. For any subinterval $[a, b] \subset [s_1, s_2]$ and any $\psi \in C_c^2(\mathbb{R}^9 \times [a, b])$, define the Brakke defect functional
\[
\mathcal{D}_{a, b}(\psi) := \int \psi(\cdot, a)\, d\mu_a - \int \psi(\cdot, b)\, d\mu_b + \int_a^b \int \Big(\partial_s \psi + \langle \nabla \psi, \vec{H} \rangle - \psi|\vec{H}|^2\Big)\, d\mu_s\, ds,
\]
which is linear in $\psi$, additive in time ($\mathcal{D}_{a, c} = \mathcal{D}_{a, b} + \mathcal{D}_{b, c}$), and nonnegative whenever $\psi \ge 0$ by the integrated unforced Brakke inequality. Fix a smooth radially nonincreasing cutoff $\chi \in C_c^\infty(B_2(0); [0, 1])$ with $\chi \equiv 1$ on $B_1(0)$ (so $\chi_R(x) := \chi(x/R)$ increases pointwise to $1$ as $R \uparrow \infty$), set $\psi_R(x, s) := \chi_R(x)\rho_{(y, s_0)}(x, s) \ge 0$, and add the spatial first variation identity $0 = \int \operatorname{div}_{\mu_s}(\chi_R \nabla \rho - \rho \nabla \chi_R)\, d\mu_s + \int \langle \vec{H}, \chi_R \nabla \rho - \rho \nabla \chi_R \rangle\, d\mu_s$ (which cancels the cross term $\langle \nabla^\top \chi_R, \nabla^\top \rho \rangle$ and the curvature-cutoff term $\rho \langle \nabla \chi_R, \vec{H} \rangle$ identically at a.e.\ $s \in [s_1, s_2]$) to obtain
\[
\begin{aligned}
&\mathcal{D}_{s_1, s_2}(\psi_R) + \int_{s_1}^{s_2}\int \chi_R \left|\vec{H} + \frac{(x - y)^\perp}{2(s_0 - s)}\right|^2 \rho\, d\mu_s\, ds \\
&\quad = \int \psi_R(\cdot, s_1)\, d\mu_{s_1} - \int \psi_R(\cdot, s_2)\, d\mu_{s_2} - \int_{s_1}^{s_2}\int \rho \operatorname{div}_{\mu_s}(\nabla \chi_R)\, d\mu_s\, ds.
\end{aligned}
\]
Using $\sup_s \mu_s(B_r(0)) \le C_0 r^8$, for $R > 4|y|$ the cutoff error is bounded by $C(\tau_1, \tau_2) R^{-2} \cdot C_0 (2R)^8 e^{-R^2/(16\tau_2)} \to 0$ as $R \to \infty$, while $\int \psi_R(\cdot, s_i)\, d\mu_{s_i} \to \int \rho(\cdot, s_i)\, d\mu_{s_i}$ by dominated convergence. Letting $R \to \infty$ (using monotone convergence---or Fatou's lemma---on the nonnegative shrinker integral) yields
\[
0 = \Theta(\mu, (y, s_0), \tau_2) - \Theta(\mu, (y, s_0), \tau_1) = \lim_{R \to \infty}\mathcal{D}_{s_1, s_2}(\psi_R) + \int_{s_1}^{s_2}\int \left|\vec{H} + \frac{(x - y)^\perp}{2(s_0 - s)}\right|^2 \rho\, d\mu_s\, ds.
\]
Since both terms are nonnegative, we deduce both that $\vec{H} + \frac{(x - y)^\perp}{2(s_0 - s)} = 0$ for $\mu_s$-a.e.\ $x$ and a.e.\ $s \in [s_1, s_2]$ and that $\lim_{R \to \infty}\mathcal{D}_{s_1, s_2}(\psi_R) = 0$. For any nonnegative $\eta \in C_c^2(\mathbb{R}^9 \times [s_1, s_2]; [0, \infty))$, choose $R$ large enough that $\operatorname{supp}(\eta) \subset B_R(0) \times [s_1, s_2]$; since $c_\eta := \inf_{\operatorname{supp}(\eta)} \rho_{(y, s_0)} > 0$, we have $0 \le \eta \le c_\eta^{-1}\|\eta\|_\infty \psi_R$, whence $0 \le \mathcal{D}_{s_1, s_2}(\eta) \le c_\eta^{-1}\|\eta\|_\infty \mathcal{D}_{s_1, s_2}(\psi_R) \to 0$, forcing $\mathcal{D}_{s_1, s_2}(\eta) = 0$. By additivity and nonnegativity of $\mathcal{D}$ on nonnegative tests, $\mathcal{D}_{a, b}(\eta) = 0$ for every subinterval $[a, b] \subset [s_1, s_2]$ and every nonnegative $\eta \in C_c^2(\mathbb{R}^9 \times [a, b])$, and hence for every signed $\eta \in C_c^2(\mathbb{R}^9 \times [a, b])$ by writing $\eta = (\eta + M\zeta) - M\zeta$ for a nonnegative spatial cutoff $\zeta \in C_c^2(\mathbb{R}^9)$ equal to $1$ on the spatial projection of $\operatorname{supp}(\eta)$ with $M := \|\eta\|_\infty$. Now fix any $\phi \in C_c^2(\mathbb{R}^9)$ and set $\eta(x, s) := (s_0 - s)^{-4}\phi\big(\frac{x - y}{\sqrt{s_0 - s}}\big) \in C_c^2(\mathbb{R}^9 \times [s_1, s_2])$, which satisfies $\partial_s \eta = \frac{4\eta}{s_0 - s} + \frac{\langle \nabla \eta, x - y \rangle}{2(s_0 - s)}$. At a.e.\ $s \in [s_1, s_2]$, substituting $\vec{H} = -\frac{(x - y)^\perp}{2(s_0 - s)}$ $\mu_s$-a.e.\ gives $\frac{\langle \nabla \eta, x - y \rangle}{2(s_0 - s)} + \langle \nabla \eta, \vec{H} \rangle = \frac{\langle \nabla^\top \eta, x - y \rangle}{2(s_0 - s)}$ $\mu_s$-a.e., and the spatial first variation identity $\int \operatorname{div}_{\mu_s}\!\big(\eta\frac{x - y}{2(s_0 - s)}\big)\, d\mu_s = -\int \eta\langle \vec{H}, \frac{x - y}{2(s_0 - s)} \rangle\, d\mu_s = \int \eta|\vec{H}|^2\, d\mu_s$ yields $\int (\partial_s \eta + \langle \nabla \eta, \vec{H} \rangle - \eta|\vec{H}|^2)\, d\mu_s = 0$. Therefore $\mathcal{D}_{a, b}(\eta) = 0$ gives
\[
(s_0 - b)^{-4}\int \phi\!\left(\frac{x - y}{\sqrt{s_0 - b}}\right) d\mu_b(x) = (s_0 - a)^{-4}\int \phi\!\left(\frac{x - y}{\sqrt{s_0 - a}}\right) d\mu_a(x)
\]
for \emph{every} $s_1 \le a < b \le s_2$ (including any exceptional times) and every $\phi \in C_c^2(\mathbb{R}^9)$. Writing $F_\#^{\mathrm{meas}}$ for the ordinary Radon-measure pushforward and $F_\#$ for the $8$-varifold pushforward (which incorporates the $8$-dimensional dilation Jacobian), the dilation-normalized Radon measure $(s_0 - s)^{-4}(D_{1/\sqrt{s_0 - s}} \circ T_{-y})_\#^{\mathrm{meas}} \mu_s$ (which equals the weight measure $\|(D_{1/\sqrt{s_0 - s}} \circ T_{-y})_\# \mu_s\|$ at every integral $8$-varifold slice) is identically constant on $[s_1, s_2]$. Picking one good integral $8$-varifold slice $s_* \in [s_1, s_2]$ satisfying $\vec{H} + \frac{(x - y)^\perp}{2(s_0 - s_*)} = 0$ $\mu_{s_*}$-a.e.\ and setting $\Sigma := (D_{1/\sqrt{s_0 - s_*}} \circ T_{-y})_\# \mu_{s_*}$ (an integral $8$-varifold with weight measure $\|\Sigma\| = (s_0 - s_*)^{-4}(D_{1/\sqrt{s_0 - s_*}} \circ T_{-y})_\#^{\mathrm{meas}} \mu_{s_*}$) gives $\mu_{s_0 - \lambda^2} = \lambda^8 (T_y \circ D_\lambda)_\#^{\mathrm{meas}} \|\Sigma\| = \|(T_y \circ D_\lambda)_\# \Sigma\|$ for \emph{every} $\lambda \in [\sqrt{\tau_1}, \sqrt{\tau_2}]$ (and hence $\mu_{s_0 - \lambda^2} = (T_y \circ D_\lambda)_\# \Sigma$ as $8$-varifolds at every integral slice, and for every $\lambda > 0$ when $\Theta(\mu, (y, s_0), \tau)$ is constant on $(0, \infty)$).

(1b) By parabolic rescaling we may set $R = 1$ (replacing $c_0 \mapsto c_0 R$, $\Lambda_g \mapsto \Lambda_g R^2$, $u \mapsto u/R^2$, leaving $M_R$ invariant). Set $\phi(x) := \chi(r(x))$ and $w(s) := \exp(-\frac{1}{2} c_0^2 s + 2 C_d \Lambda_g \sqrt{s_0 - s})$, and test the \emph{integrated} forced Brakke inequality directly on $[s_0 - u_2, s_0 - u_1]$ against the smooth space-time test function $\psi(x, s) := w(s)\phi(x)\rho_0(r(x), s_0 - s) \in C_c^\infty(B_1(x_0) \times [s_0 - u_2, s_0 - u_1])$ (supported in $\overline{B_{3/4}(x_0)} \Subset B_1(x_0)$, strictly disjoint from any moving bottom boundary, and handling arbitrary endpoints $s_0 - u_2 < s_0 - u_1 < s_0$ without differentiating across exceptional times). Applying the spatial first variation identity $\int \operatorname{div}_{\Sigma, g_0}(\phi\nabla\rho_0 - \rho_0\nabla\phi)\, d\mathcal{M}(s) = -\int \langle \vec{H}_{g_0}, \phi\nabla\rho_0 - \rho_0\nabla\phi \rangle\, d\mathcal{M}(s)$ at a.e.\ $s \in [s_0 - u_2, s_0 - u_1]$ eliminates the cross term $\langle \nabla^\top \phi, \nabla^\top \rho_0 \rangle$ identically (cf.~\cite[Sections~3 and~9]{Whi05}) and gives (writing $F(s) := \int \phi\rho_0(r, s_0 - s)\, d\mathcal{M}(s)$ and $u := s_0 - s$, so $w'(s) = (-\frac{1}{2} c_0^2 - C_d \Lambda_g u^{-1/2})w(s)$):
\begin{align*}
&w(s_0 - u_1) F(s_0 - u_1) - w(s_0 - u_2) F(s_0 - u_2) \\
&\quad \le \int_{s_0 - u_2}^{s_0 - u_1} w(s)\Bigg[\int \phi\left(-\frac{1}{2}\left|\vec{H}_{g_0} - \frac{(\nabla\rho_0)^\perp}{\rho_0}\right|^2 - C_d \Lambda_g u^{-1/2}\right)\rho_0\, d\mathcal{M}(s) \\
&\quad + \int \phi\left(\partial_s\rho_0 + \operatorname{div}_{\Sigma, g_0}(\nabla\rho_0) + \frac{|(\nabla\rho_0)^\perp|^2}{\rho_0}\right) d\mathcal{M}(s) \\
&\quad + \int \big(-\operatorname{div}_{\Sigma, g_0}(\nabla\phi) + \langle \nabla\phi, \vec{f} \rangle\big)\rho_0\, d\mathcal{M}(s)\Bigg]\, ds.
\end{align*}
In $g_0$-normal coordinates at $x_0$, Gauss's lemma gives $|\nabla^{g_0} r|_{g_0} \equiv 1$ and Jacobi-field comparison gives $|\operatorname{div}_{\Sigma, g_0}(r\nabla^{g_0} r) - d| \le C_d \Lambda_g r^2$, so all $r^2/(4u^2)$ terms cancel identically in the middle integrand, leaving $\phi \frac{d - \operatorname{div}_{\Sigma, g_0}(r\nabla^{g_0} r)}{2u}\rho_0 \le C_d \Lambda_g \frac{r^2}{u}\phi\rho_0$. Splitting $r \le u^{1/4}$ vs.\ $r > u^{1/4}$ (where $\frac{r^2}{u}(4\pi u)^{-d/2} e^{-r^2/(4u)} \le 8 e^{-1}(4\pi u)^{-d/2} e^{-1/(8\sqrt{u})} \le C_d'$ uniformly for all $u > 0$) gives $\frac{r^2}{u}\rho_0 \le u^{-1/2}\rho_0 + C_d'$ everywhere on $B_1(x_0) \times (0, 2]$, canceling the $-C_d \Lambda_g u^{-1/2}\phi\rho_0$ term. On $\mathrm{supp}(\nabla\phi) \subset \{1/2 \le r \le 3/4\}$, $\rho_0(r, u) \le (4\pi u)^{-d/2} e^{-1/(16u)}$ and $|-\operatorname{div}_{\Sigma, g_0}(\nabla\phi) + \langle\nabla\phi, \vec{f}\rangle| \le C_\chi(1 + c_0 + \Lambda_g)$. Combining these bounds with $\mathcal{M}(s)(B_1(x_0)) \le M_1$, dividing by $w(s_0 - u_1)$ (using $w(s)/w(s_0 - u_1) \le e^{\frac{1}{2} c_0^2(u_2 - u_1) + 2 C_d \Lambda_g\sqrt{u_2}}$ for $s \in [s_0 - u_2, s_0 - u_1]$), and scaling back by $R$ yields the stated localized upper bound (in fact for all $0 < u_1 < u_2 \le \min(2 R^2, s_0 - s_1)$). For any $(x_0, s_0) \in \mathrm{spt}(\mathcal{M})$ and any $u \in (0, \min(R^2, s_0 - s_1)]$, set $t_* := s_0 - u \in [s_1, s_0)$ and approach $(x_0, s_0)$ by dense integral points $(x_k, s_k) \to (x_0, s_0)$ with $s_k > t_*$ and $\Theta^d(\mathcal{M}(s_k), x_k) \ge 1$. For any fixed $R' \in (R/\sqrt{2}, R)$ and all $k$ large enough that $R' + d_{g_0}(x_k, x_0) < R$ (so $B_{R'}(x_k) \subset B_R(x_0)$ with local mass ratio $\le (R/R')^d M_R$) and $s_k - t_* < 2(R')^2$ (since $s_k - t_* \to u \le R^2 < 2(R')^2$), apply the localized upper bound centered at $(x_k, s_k + u_1)$ on the time interval $[t_*, s_k] \subset [s_1, s_0]$ with localization radius $R'$ (recentering $\chi(d_{g_0}(\cdot, x_k)/R')$ at $x_k$) and upper time offset $u_2 := s_k + u_1 - t_* \in (u_1, 2(R')^2)$ (so $(s_k + u_1) - u_2 = t_*$ is fixed), and let $u_1 \downarrow 0$ (giving $\liminf_{u_1 \downarrow 0} \Theta_{\mathrm{loc}}(\mathcal{M}, (x_k, s_k + u_1), u_1; R') \ge \Theta^d(\mathcal{M}(s_k), x_k) \ge 1$ and $u_2 \to s_k - t_*$); then let $k \to \infty$ by dominated convergence against the single fixed slice $d\mathcal{M}(t_*)$ (with $s_k - t_* \to u$) and finally send $R' \uparrow R$ to obtain the stated localized lower bound for every $u \in (0, \min(R^2, s_0 - s_1)]$.

(2) In $g_0$-normal coordinates at $x_0$, set $\psi(x, s) := r^2 - |x - x_0|^2 - 24 s$ and $\varphi(x, s) := \psi(x, s)_+^4$ for $s \in [0, r^2/48]$. On $\{\psi > 0\}$, $\partial_s \varphi = -96\psi_+^3$, $|\nabla \varphi| \le 8r\psi_+^3$, and $-\operatorname{tr}_S(\nabla^2 \varphi) \le (8d + C\Lambda_g r^2)\psi_+^3$ for every $d$-plane $S$. For $\gamma_d > 0$ small enough that $8 c_0 r + \frac{1}{4} c_0^2 r^2 + C\Lambda_g r^2 < 10$ and $c_0 r + \Lambda_g r^2 \le 1$, the forced Brakke inequality (using $-|\vec{H}|^2\varphi + c_0|\vec{H}|\varphi \le \frac{1}{4}c_0^2 r^2 \psi_+^3$) gives
\[
\frac{d}{ds}\int \varphi(\cdot, s)\, d\mu(s) \le \int \Big(-96 + 8d + 8 c_0 r + \frac{1}{4} c_0^2 r^2 + C\Lambda_g r^2\Big)\psi_+^3\, d\mu(s) \le 0,
\]
since $-96 + 8d \le -32$ for $d \in \{7, 8\}$. As $\psi \ge r^2/4$ on $B_{r/2}(x_0) \times [0, r^2/48]$, we obtain $\sup_{s \in [0, r^2/48]} \mu(s)(B_{r/2}(x_0)) \le 256\,\mu(0)(B_r(x_0)) < 256\,\eta_{\mathrm{cl}} r^d$. Now choose a small universal ratio $\delta = \delta(d, M_1) \in (0, 1/12)$ so that for $R := r/4$ and $u := \delta R^2 < r^2/192$, the right-hand side of the localized lower bound in~(1b) is at least $\frac{1}{2}$ (note $B_R(y) \subset B_{r/2}(x_0) \subset B_{2r}(x_0)$ for every $y \in B_{r/4}(x_0)$, with mass ratio $\le 4^d M_1$), and set $\eta_{\mathrm{cl}} := \frac{1}{1024}(4\pi\delta / 16)^{d/2}$. If $(y, s_0) \in \mathrm{spt}(\mu) \cap (B_{r/4}(x_0) \times [r^2/96,\, r^2/48])$, then~(1b) gives
\[
\frac{1}{2} \le \Theta_{\mathrm{loc}}(\mu, (y, s_0), \delta R^2; R) \le (4\pi \delta R^2)^{-d/2} \mu(s_0 - \delta R^2)(B_{r/2}(x_0)) < (4\pi\delta/16)^{-d/2}\cdot 256\,\eta_{\mathrm{cl}} = \frac{1}{4},
\]
a contradiction. Thus $\mu(s)(B_{r/4}(x_0)) = 0$ for a.e.\ $s \in [r^2/96,\, r^2/48]$.

When $\mu(s) = |\partial^* \Omega(s)|$ for a.e.\ $s \in [0, r^2/48]$, $\mathrm{Per}(\Omega(s); B_{r/4}(x_0)) = 0$ forces either $|B_{r/4}(x_0) \cap \Omega(s)| = 0$ or $|B_{r/4}(x_0) \setminus \Omega(s)| = 0$ for a.e.\ $s$ in the interval. No switch from empty to full can occur inside the open interval: if $s_*$ were the switching time, shrinking-sphere supersolution comparison starting from a.e.-empty slices $s \uparrow s_*$ (for the level-set flow by Lemma~\ref{lem:forced-mcf}(1), and for rescaled translator flows $\widehat{\Omega}(s)$ because any first contact of a smooth shrinking sphere with $\partial \widehat{\Omega}(s)$ is a smooth exterior contact, hence a regular point of the unconstrained $9$-dimensional almost-minimizer $\partial \widetilde{\Omega}_\varepsilon$~\cite{All72, Mas74}, yielding the classical mean-curvature contradiction as in Lemma~\ref{lem:forced-mcf} Step~3d) keeps $B_{r/8}(x_0) \cap \Omega(s) = \emptyset$ on $[s_*, s_* + \Delta]$ ($\Delta > 0$), contradiction. Hence across the entire open interval $(r^2/96,\, r^2/48)$, either $B_{r/8}(x_0) \cap \overline{\Omega(s)} = \emptyset$, or $|B_{r/4}(x_0) \setminus \Omega(s)| = 0$ for a.e.\ $s$. In the latter case: for a forced level-set flow $\Omega_{t_0 + s}^{(c)}$, density of $\Omega(s_1)$ in $B_{r/4}(x_0)$ and strict time-nesting $\overline{\Omega(s_1)} \subset \Omega(s_2)$ (Lemma~\ref{lem:forced-mcf}(1)) give $B_{r/4}(x_0) \subset \Omega(s)$ pointwise for every $s$ in the open interval; for a rescaled translator flow $\widehat{\Omega}(s)$, the canonical open representative property $|B \setminus \widetilde{\Omega}_\varepsilon| = 0 \implies B \subset \widetilde{\Omega}_\varepsilon$ (Lemma~\ref{lem:forced-mcf} Step~3b) gives $B_{r/4}(x_0) \subset \widehat{\Omega}(s)$ for a.e.\ $s$, and hence for every $s$ in the open interval by vertical monotonicity $\widehat{\Omega}(s_1) \subset \widehat{\Omega}(s_2)$.

(3) On $\mathrm{int}(\widetilde{\Omega}_\varepsilon) \setminus (\overline{E_{c_0}} \times (0, \infty))$, the vertically extended unit normal $N_\varepsilon$ from Lemma~\ref{lem:forced-mcf} Step~3e ($\nabla_{\partial_z} N_\varepsilon = 0$, $v_\varepsilon = \langle N_\varepsilon, -\partial_z \rangle > 0$) satisfies
\[
\operatorname{div}_{g+dz^2}(N_\varepsilon) = -H_{g+dz^2}^{\mathrm{out}}(\partial \widetilde{\Omega}_\varepsilon) = -c - \frac{v_\varepsilon}{\varepsilon} \le -c
\]
distributionally across the codimension-$7$ set $S_\varepsilon$ ($\mathcal{H}^8(S_\varepsilon) = 0$). Since $D := \widetilde{\Omega}_\varepsilon \setminus E \Subset U \Subset (\widehat{M}^8 \setminus \overline{E_{c_0}}) \times (0, \infty)$ is strictly disjoint from $\overline{E_{c_0}} \times (0, \infty)$, integrating $\operatorname{div}_{g+dz^2}(N_\varepsilon) \le -c$ over $D$ gives the unweighted inward $\mathcal{F}_c$-minimality inequality. Taking $E := \widehat{\Omega}(s) \setminus B_r(x)$ for a.e.\ $r$ (with $B_r(x) \Subset B_{2R}(x_0)$ and $\|g_0 - g_{\mathrm{Euc}}\|_{C^1} \le 1/10$) removes all perimeter inside $B_r(x)$ and adds at most $\mathcal{H}^8_{g_0}(\partial B_r(x)) \le (11/10)^4 \cdot 9\omega_9 r^8 < 20\omega_9 r^8$ while decreasing volume, yielding~\eqref{eq:unif-ball-del} for a.e.\ $r$, and hence for all $r$ by inner regularity of Radon measures.

(4) Fix nested compact exhaustions $W_N \Subset W'_N \Subset U$ ($W_N \uparrow U$) and $[a_N, b_N] \uparrow (a, b)$. For every $N \ge 1$, by~\eqref{eq:unif-ball-del} the flows $\mathcal{M}_j$ satisfy the uniform scale-invariant local mass-ratio bound $\mathcal{M}_j(s)(B_r(x)) \le 20\omega_9 r^8$ on $W'_N \times [a_N, b_N]$ for all sufficiently large $j$ (with $W'_N \Subset U_j$ and $[a_N, b_N] \subset (a_j, b_j)$). Under the aligned rescaled Nash embeddings $\iota_{\lambda_j} : (\widehat{M}^8 \times \mathbb{R}, \lambda_j^2(\hat g + dz^2)) \hookrightarrow \mathbb{R}^{N+1}$ (whose ambient second fundamental forms satisfy $\|\mathbb{I}_j\|_{L^\infty} \le K_{\mathrm{emb}}/\lambda_j \to 0$, with basepoint mapped to $0$ and tangent $9$-plane mapped to $\mathbb{R}^9 \times \{0\}$), $\iota_{\lambda_j}(W'_N)$ converges in $C^\infty$ as graphs over $\mathbb{R}^9 \times \{0\}$ to $W'_N \times \{0\} \subset \mathbb{R}^{N+1}$; hence for each fixed $N \ge 1$ we choose a bounded Euclidean open neighborhood $U_{\mathrm{Euc}, N} \subset \mathbb{R}^{N+1}$ of $\overline{W_N} \times \{0\}$ such that for all sufficiently large $j \ge j_0(N)$, the intersection $U_{\mathrm{Euc}, N} \cap \iota_{\lambda_j}(U_j)$ lies strictly inside $\iota_{\lambda_j}(W'_N)$ (so no artificial boundary of $\iota_{\lambda_j}(U_j)$ enters $\overline{U_{\mathrm{Euc}, N}}$). Testing the forced Brakke equality~\eqref{eq:trans-brakke} of $\mathcal{M}_j$ (valid on $W'_N \times [a_N, b_N]$ for $j \ge j_0(N)$) against $\varphi = \psi^2$ ($\psi \in C_c^2(W'_N)$, $\psi \equiv 1$ on $W_N$) and using the uniform mass bound~\eqref{eq:unif-ball-del} gives a uniform local space-time curvature bound $\int_{a_N}^{b_N} \int_{W_N} |\vec{H}_j|^2\, d\mathcal{M}_j(s)\, ds \le C_N$ and uniform semi-decrease of $s \mapsto \int \psi^2\, d\mathcal{M}_j(s) - C(\psi)s$. Viewed locally inside each $U_{\mathrm{Euc}, N} \subset \mathbb{R}^{N+1}$ ($j \ge j_0(N)$), the embedded flows $\iota_{\lambda_j}(\mathcal{M}_j)$ are boundary-free integral forced Brakke flows in Euclidean $\mathbb{R}^{N+1}$ with uniform mass ratios $\le 20\omega_9$, uniformly bounded space-time $L^2$ Euclidean mean curvature $\int_{a_N}^{b_N} \int_{W_N} |\vec{H}_{\mathbb{R}^{N+1}, j}(s)|^2\, d\mathcal{M}_j(s)\, ds \le C_N$, and vanishing $L^\infty$ ambient forcing $|\vec{u}_j| \le c_j + 8 K_{\mathrm{emb}, j} \to 0$. We establish compactness to an unforced integral Brakke flow directly on each $U_{\mathrm{Euc}, N} \times [a_N, b_N]$ and diagonalize over $N \ge 1$ (without quoting an unforced Brakke compactness black box):
\begin{enumerate}
\item[(i)] \emph{All-time Radon convergence via Helly selection:} For each $N \ge 1$, testing~\eqref{eq:trans-brakke} against $\varphi = \psi^2$ over a countable dense family $\{\psi_{N, k}\} \subset C_c^2(U_{\mathrm{Euc}, N})$ gives uniform semi-decrease of $s \mapsto \int \psi_{N, k}^2\, d(\iota_{\lambda_j}(\mathcal{M}_j)(s)) - C(\psi_{N, k}) s$ on $[a_N, b_N]$ (for $j \ge j_0(N)$); Helly's selection theorem and diagonalization over $(N, k)$ yield a subsequence with Radon measure convergence $\iota_{\lambda_j}(\mathcal{M}_j(s)) \rightharpoonup \widetilde{\mu}_s$ locally on each $U_{\mathrm{Euc}, N}$ for \emph{every} $s \in (a, b)$ (supported in $U \times \{0\} \subset \mathbb{R}^9 \times \{0\}$ since $\iota_{\lambda_j}(W'_N) \to W'_N \times \{0\}$ in $C^\infty$).
\item[(ii)] \emph{Integrality at a.e.\ time via weighted-sum Fatou and Allard compactness:} Choose integers $N(j) \uparrow \infty$ growing slowly enough that for every $1 \le N \le N(j)$, $j \ge j_0(N)$, $W'_N \times [a_N, b_N] \Subset U_j \times (a_j, b_j)$ is strictly separated from the moving bottom boundary $\{z = -t/\varepsilon_j\}$ and $\overline{E_{c_0}} \times \mathbb{R}$, $U_{\mathrm{Euc}, N} \cap \iota_{\lambda_j}(U_j) \subset \iota_{\lambda_j}(W'_N)$ with uniform mass ratios $\le 20\omega_9$, and $\int_{a_N}^{b_N} \int_{W_N} |\vec{H}_{\mathbb{R}^{N+1}, j}(s)|^2\, d\mathcal{M}_j(s)\, ds \le C_N$. Consider the single finite positive weighted sum $F_j(s) := \sum_{N=1}^{N(j)} 2^{-N}(1 + C_N)^{-1}\mathbf{1}_{(a_N, b_N)}(s)\int_{W_N} |\vec{H}_{\mathbb{R}^{N+1}, j}(s)|^2\, d\mathcal{M}_j(s)$, which is well-defined and satisfies $\int_a^b F_j(s)\, ds \le \sum_{N=1}^{N(j)} 2^{-N} \le 1$ uniformly in $j$. By Fatou's lemma, $\liminf_{j \to \infty} F_j(s) < \infty$ for a.e.\ $s \in (a, b)$. At every such time $s \in (a, b)$, pick $N_0(s) \ge 1$ large enough that $s \in (a_N, b_N)$ (so $\mathbf{1}_{(a_N, b_N)}(s) = 1$) for all $N \ge N_0(s)$. Extracting an $s$-dependent subsequence $\{j_k\}$ with $\sup_k F_{j_k}(s) < \infty$ then gives $\sup_{k : N(j_k) \ge N} \int_{W_N} |\vec{H}_{\mathbb{R}^{N+1}, j_k}(s)|^2\, d\mathcal{M}_{j_k}(s) \le 2^N(1 + C_N)\sup_k F_{j_k}(s) < \infty$ simultaneously for every $N \ge N_0(s)$ (covering every compact subset of $U$ since $W_N \uparrow U$, and giving uniformly bounded boundary-free Euclidean first variation and mass on every compact subset of $U_{\mathrm{Euc}, N}$ for every $N \ge N_0(s)$), so Allard's integral varifold compactness theorem~\cite[Theorem~6.4]{All72} applied on each $U_{\mathrm{Euc}, N}$ ($N \ge N_0(s)$) implies that $\widetilde{\mu}_s$ is an integral $8$-varifold in $U \times \{0\}$ (with all approximate tangent $8$-planes in $\mathbb{R}^9 \times \{0\}$) for a.e.\ $s \in (a, b)$.
\item[(iii)] \emph{Space-time varifold convergence and $L^1$-in-time varifold limit:} Viewing the space-time varifold measures $dV_{j, s}\, ds$ on $G_8(U) \times (a, b)$ and the bounded scalar measures $g_j(s)\, ds := (\int_{W_N} |\vec{H}_j(s)|^2\, d\mathcal{M}_j(s))\, ds$ on $[s_1, s_2] \subset [a_N, b_N]$, a further subsequence (diagonalized over $N$) converges weakly to $d\bar V_s\, ds$ (with $\|\bar V_s\| = \widetilde{\mu}_s$ for a.e.\ $s$) and to a finite Radon measure $d\nu(s) = h(s)\, ds + d\nu^{\mathrm{sing}}(s)$ ($h \in L^1([s_1, s_2])$). Testing $\int_{s_1}^{s_2} \chi(s)\,\delta V_{j, s}(Z)\, ds = -\int_{s_1}^{s_2} \chi(s)\int_{W_N} \langle Z, \vec{H}_j(s) \rangle\, d\mathcal{M}_j(s)\, ds$ ($\chi \in C_c^\infty((s_1, s_2); [0, \infty))$, $Z \in C_c^\infty(W_N; TW_N)$), applying Cauchy--Schwarz, letting $j \to \infty$, and differentiating at Lebesgue points of $s \mapsto \delta \bar V_s(Z)$ and $d\nu$ over a countable dense family of $Z$ yields $|\delta \bar V_s(Z)| \le \sqrt{\widetilde{\mu}_s(W_N) h(s)}\,\|Z\|_{L^\infty}$, hence $\|\delta \bar V_s\|(W_N) < \infty$ for a.e.\ $s$; since $\|\bar V_s\| = \widetilde{\mu}_s$ is integral by~(ii) ($\Theta^8(\|\bar V_s\|, x) \ge 1$ a.e.), Allard's rectifiability theorem~\cite[Theorem~5.5(1)]{All72} forces $\bar V_s = V(\widetilde{\mu}_s)$ uniquely for a.e.\ $s$. Given any cutoff $\phi \in C_c^\infty(W_N; [0, 1])$ and $\epsilon > 0$, partition $G(9, 8) = \bigsqcup_{m=1}^K E_m$ into finitely many Borel pieces of diameter $< \epsilon$ with center planes $S_m \in E_m$, let $A_m := \{(x, s) \in W_N \times (s_1, s_2) : T_x \widetilde{\mu}_s \in E_m\}$, pick pairwise disjoint compact subsets $K_m \subset A_m$ with $\int_{s_1}^{s_2} \widetilde{\mu}_s(W_N \setminus \bigcup_{m=1}^K K_m)\, ds < \epsilon$, and choose pairwise disjointly supported cutoffs $\eta_m \in C_c^\infty(W_N \times (s_1, s_2); [0, 1])$ with $\eta_m \equiv 1$ on $K_m$ and $\int_{s_1}^{s_2}\widetilde{\mu}_s(\mathrm{supp}(\eta_m) \setminus K_m)\, ds < \epsilon/K$. Writing any $\psi \in C^1(G_8(U))$ ($\|\psi\|_{C^1} \le 1$) as
\[
\begin{aligned}
\phi(x)\psi(x, S) ={}& \sum_{m=1}^K \eta_m(x, s)\phi(x)\psi(x, S_m) + \sum_{m=1}^K \eta_m(x, s)\phi(x)\big(\psi(x, S) - \psi(x, S_m)\big) \\
&+ \Big(1 - \sum_{m=1}^K \eta_m(x, s)\Big)\phi(x)\psi(x, S),
\end{aligned}
\]
the first sum integrates to $o_j(1)$ uniformly in $\psi$ for each fixed $s$ (by Arzel\`a--Ascoli compactness of $\{x \mapsto \eta_m(x, s)\phi(x)\psi(x, S_m)\}$ in $C_c^0(W_N)$ and $\mathcal{M}_j(s) \rightharpoonup \widetilde{\mu}_s$) and hence in $L^1([s_1, s_2])$ by dominated convergence; the second sum is bounded in $L^1([s_1, s_2])$ by $\sum_{m=1}^K \int_{s_1}^{s_2}\int \eta_m(x, s)\phi(x)|S - S_m|\, d(V_{j, s} + V(\widetilde{\mu}_s))\, ds$, whose limit as $j \to \infty$ (via $dV_{j, s}\, ds \rightharpoonup dV(\widetilde{\mu}_s)\, ds$) is at most $C\epsilon$; and the third term is bounded in $L^1([s_1, s_2])$ by $\int_{s_1}^{s_2}\int (1 - \sum_{m=1}^K \eta_m)\phi\, d(\mathcal{M}_j(s) + \widetilde{\mu}_s)\, ds \to 2\int_{s_1}^{s_2}\int (1 - \sum_{m=1}^K \eta_m)\phi\, d\widetilde{\mu}_s\, ds \le 2\epsilon$. Letting $j \to \infty$ and $\epsilon \downarrow 0$ yields $\int_{s_1}^{s_2} \mathbf{F}_\phi(\mathcal{M}_j(s), \widetilde{\mu}_s)\, ds \to 0$. Finally, fixing the countable exhaustion of compact time intervals $[a_N, b_N] \uparrow (a, b)$ and smooth spatial cutoffs $\phi_N \in C_c^\infty(U; [0, 1])$ equal to $1$ on $W_N$ ($W_N \uparrow U$), we pass to a single summable diagonal subsequence $\{j_r\}$ satisfying $\int_{a_N}^{b_N} \mathbf{F}_{\phi_N}(\mathcal{M}_{j_r}(s), \widetilde{\mu}_s)\, ds \le 2^{-r}$ for all $1 \le N \le r$; by monotone convergence, $\sum_{r=N}^\infty \mathbf{F}_{\phi_N}(\mathcal{M}_{j_r}(s), \widetilde{\mu}_s) < \infty$ for a.e.\ $s \in [a_N, b_N]$ for every $N \ge 1$, and intersecting these countably many full-measure sets yields full varifold convergence $\mathcal{M}_{j_r}(s) \rightharpoonup \widetilde{\mu}_s$ on $U$ for a.e.\ $s \in (a, b)$ along the selected subsequence itself.
\item[(iv)] \emph{Passage of the integrated Brakke inequality as $\|\vec{u}_j\|_{L^\infty} \to 0$:} For any $\varphi \in C_c^2(U; [0, \infty))$ and any $[s_1, s_2] \subset (a, b)$, choose $N$ so $\operatorname{supp}(\varphi) \subset W_N$ and $[s_1, s_2] \subset [a_N, b_N]$, extend $\varphi$ to a test function $\tilde\varphi \in C_c^2(U_{\mathrm{Euc}, N}; [0, \infty))$ constant in the normal $\mathbb{R}^{N-8}$ directions near $\overline{W_N} \times \{0\}$, and integrate the Euclidean forced Brakke equality~\eqref{eq:trans-brakke} of $\iota_{\lambda_j}(\mathcal{M}_j)$ (with $\vec{v}_j = \vec{H}_{\mathbb{R}^{N+1}, j} + \vec{u}_j$, valid without boundary terms in $U_{\mathrm{Euc}, N}$ for $j \ge j_0(N)$):
\[
\begin{aligned}
&\int \tilde\varphi\, d\iota_{\lambda_j}(\mathcal{M}_j(s_2)) - \int \tilde\varphi\, d\iota_{\lambda_j}(\mathcal{M}_j(s_1)) \\
&\quad = \int_{s_1}^{s_2}\int \Big(-\tilde\varphi|\vec{H}_{\mathbb{R}^{N+1}, j}|^2 + \langle \nabla\tilde\varphi, \vec{H}_{\mathbb{R}^{N+1}, j} \rangle + \langle \vec{u}_j, \nabla\tilde\varphi - \tilde\varphi\vec{H}_{\mathbb{R}^{N+1}, j} \rangle\Big)\, d\iota_{\lambda_j}(\mathcal{M}_j(s))\, ds.
\end{aligned}
\]
By Cauchy--Schwarz, the uniform $L^2$ curvature bound, and $\|\vec{u}_j\|_{L^\infty} \to 0$, the forcing integral vanishes as $j \to \infty$. Writing $\int \langle \nabla\tilde\varphi, \vec{H}_{\mathbb{R}^{N+1}, j} \rangle = -\int \operatorname{div}_S(\nabla\tilde\varphi)\, dV_{j, s}$, space-time varifold convergence~(iii) passes the middle term to $-\int_{s_1}^{s_2}\int \operatorname{div}_S(\nabla\tilde\varphi)\, dV(\widetilde{\mu}_s)\, ds = \int_{s_1}^{s_2}\int \langle \nabla\varphi, \vec{H}(\widetilde{\mu}_s) \rangle\, d\widetilde{\mu}_s\, ds$ (and identifies the weak limit of the vector measures $\vec{H}_{\mathbb{R}^{N+1}, j}\, d\mathcal{M}_j(s)\, ds$ as $\vec{H}(\widetilde{\mu}_s)\, d\widetilde{\mu}_s\, ds$). Weak-$L^2$ lower semicontinuity of $\int_{s_1}^{s_2}\int \varphi|\vec{H}|^2\, d\widetilde{\mu}_s\, ds$ then gives the exact integrated unforced Brakke inequality for $\{\widetilde{\mu}_s\}_{s \in (a, b)}$ between arbitrary $s_1 < s_2$ in $(a, b)$. (Notice that Steps~(i)--(iv) use only the uniform mass-ratio bound~\eqref{eq:unif-ball-del},~\eqref{eq:trans-first-var}--\eqref{eq:trans-brakke}, and $\|\vec{u}_j\|_{L^\infty} \to 0$, so they apply verbatim to any sequence of locally selected subflows $\mathcal{M}'_j \le \mathcal{M}_j$ as in~(5) as well.)
\end{enumerate}
Blaschke--Kuratowski compactness for $\mathcal{K}_j \to \mathcal{K}$ and BV compactness diagonalized over $q \in (a, b) \cap \mathbb{Q}$ for $\mathbf{1}_{\widehat{\Omega}_j(s)} \to f(\cdot, s)$ prove the remainder of~(J1) as before (if $(x, s) \notin \mathcal{K}$, a small open cylinder around $(x, s)$ lies in $\mathcal{O}_j$ for all large $j$, giving $\mathrm{spt}(\widetilde{\mathcal{M}}) \subset \mathcal{K}$ and $f(\cdot, s) = 1$ a.e.\ on $\widetilde{\Omega}_s$).

For~(J2), set $r' := \frac{15}{16} r$; since $\overline{B_{r'}(x_0)} \subset B_r(x_0)$ and $(r')^{-8}\mathcal{M}_j(s)(B_{2r'}(x_0)) \le (16/15)^8 M_1 < 2 M_1$, weak convergence $\mathcal{M}_j(s_0) \rightharpoonup \widetilde{\mu}_{s_0}$ yields $\limsup_{j \to \infty} \mathcal{M}_j(s_0)(B_{r'}(x_0)) \le \widetilde{\mu}_{s_0}(\overline{B_{r'}(x_0)}) < \eta_{\mathrm{cl}}(8, 2 M_1)(r')^8$. Applying quantitative local clearing-out~(2) ($d = 8$) directly to $\mathcal{M}_j$ at radius $r'$ shows that for each large $j$, either $B_{r'/8}(x_0) \subset \widehat{\Omega}_j(s)$ or $B_{r'/8}(x_0) \subset \widehat{K}_j(s)$ for all $s \in (s_0 + (r')^2/96,\, s_0 + (r')^2/48)$. Since $r'/8 = \frac{15}{128} r > \frac{1}{9} r$ and $(r')^2/48 = \frac{225}{12288} r^2 > \frac{1}{56} r^2$, passing to the Kuratowski limit gives either $B_{r/9}(x_0) \subset \widetilde{\Omega}_s$ on $(s_0 + r^2/96, s_0 + r^2/56)$, or $B_{r/9}(x_0) \subset \widetilde{K}_s$ for all $s \le s_0 + r^2/56$. Now suppose $(x_0, s_0) \notin \mathrm{spt}(\widetilde{\mathcal{M}})$, and pick $r > 0$ so $B_{2r}(x_0) \times [s_0 - r^2/48, s_0 + r^2/48] \Subset (U \times (a, b)) \setminus \mathrm{spt}(\widetilde{\mathcal{M}})$. Applying the first assertion at $s_* := s_0 - r^2/64$ (where $[s_*, s_* + r^2/48] \subset [s_0 - r^2/48, s_0 + r^2/48]$ and $\widetilde{\mu}_{s_*}(B_r(x_0)) = 0$) yields an open cylinder $Q_0 := B_{r/9}(x_0) \times (s_* + r^2/96,\, s_* + r^2/56) \ni (x_0, s_0)$ on which each large $j$ satisfies either $Q_0 \subset \mathcal{O}_j$ or $Q_0 \subset \mathcal{K}_j$. Passing to the limit along a subsequence with constant alternative gives either ($Q_0 \subset (U \times (a, b)) \setminus \mathcal{K}$ and $f \equiv 1$ a.e.\ on $Q_0$) or ($Q_0 \subset \mathcal{K}$ and $f \equiv 0$ a.e.\ on $Q_0$). In particular, no point of $\partial \mathcal{K}$ can lie outside $\mathrm{spt}(\widetilde{\mathcal{M}})$, so $\partial \mathcal{K} \subset \mathrm{spt}(\widetilde{\mathcal{M}})$; and on any connected open space-time region disjoint from $\mathrm{spt}(\widetilde{\mathcal{M}})$, the set of points with $f \equiv 1$ locally coincides with the complement of $\mathcal{K}$.

For~(J3), since $\overline{B(0)} \times \{s_0\}$ is a compact subset of the open set $(U \times (a, b)) \setminus \mathcal{K}$, Kuratowski convergence $\mathcal{K}_j \to \mathcal{K}$ forces $\overline{B(0)} \Subset \widehat{\Omega}_j(s_0)$ for all sufficiently large $j$. Because $v_{\mathrm{out}}(\partial B(\tau)) < H^{\mathrm{out}}(\partial B(\tau)) - \delta_B$ strictly ($\delta_B > 0$) and $g_j \to g_{\mathrm{Euc}}$ in $C^\infty_{\mathrm{loc}}$, $c_j \to 0$, for all large $j$ we have $v_{\mathrm{out}}(\partial B(\tau)) < H_{g_j}^{\mathrm{out}}(\partial B(\tau)) - c_j$ on $[0, \tau_1]$. If $B(\tau)$ ever touched $\partial \widehat{\Omega}_j(s_0 + \tau)$ at a first time $\tau_* \in (0, \tau_1]$ and point $x_*$, then the smooth hypersurface $\partial B(\tau_*)$ touches $\partial \widehat{\Omega}_j(s_0 + \tau_*)$ from inside $\widehat{\Omega}_j(s_0 + \tau_*)$, so $x_* \in \mathrm{Reg}(\partial \widehat{\Omega}_j(s_0 + \tau_*))$~\cite{All72, Mas74}, and comparison gives $v_{\mathrm{out}}(\partial B) \ge v_{\mathrm{out}}(\partial \widehat{\Omega}_j) = H_{g_j}^{\mathrm{out}}(\partial \widehat{\Omega}_j) - c_j \ge H_{g_j}^{\mathrm{out}}(\partial B) - c_j > v_{\mathrm{out}}(\partial B)$, a contradiction. Hence $B(\tau) \subset \widehat{\Omega}_j(s_0 + \tau)$ for all large $j$ and all $\tau \in [0, \tau_1]$. To pass to the Kuratowski limit (including at the terminal time $\tau = \tau_1$), fix any $x \in B(\tau)$ ($\tau \in [0, \tau_1]$) and pick $\delta > 0$ so $B_{2\delta}(x) \subset B(\tau)$. By continuity of $\tau' \mapsto B(\tau')$ at $\tau$, there exists $\eta > 0$ such that $B_\delta(x) \subset B(\tau') \subset \widehat{\Omega}_j(s_0 + \tau')$ for all $\tau' \in [\max(0, \tau - \eta), \tau]$ and all large $j$, and then time monotonicity $\widehat{\Omega}_j(s_0 + \tau) \subset \widehat{\Omega}_j(s)$ propagates $B_\delta(x) \subset \widehat{\Omega}_j(s)$ forward to all $s \ge s_0 + \tau$ (including past the terminal time $s_0 + \tau_1$; when $\tau = 0$, $\overline{B(0)} \times \{s_0\} \subset (U \times (a, b)) \setminus \mathcal{K}$ already provides an open space-time neighborhood contained in $\mathcal{O}_j$ for all large $j$). Thus $(x, s_0 + \tau)$ admits a space-time neighborhood disjoint from $\mathcal{K}_j$ for all large $j$, so $(x, s_0 + \tau) \notin \mathcal{K}$, i.e., $B(\tau) \subset \widetilde{\Omega}_{s_0 + \tau}$ for all $\tau \in [0, \tau_1]$.

For~(J4), let $\Phi_m(x, s) = (x_m + \rho_m x, s_m + \rho_m^2 s)$ be any sequence of parabolic rescalings or time shifts whose domains $\Phi_m^{-1}(U \times (a, b))$ exhaust an open space-time domain $U' \times (a', b')$ such that $\Phi_m^*(\widetilde{\mathcal{M}}, \mathcal{K}, f) \to (\widehat{\mathcal{M}}, \widehat{\mathcal{K}}, \hat f)$ on $U' \times (a', b')$ (with $\Phi_m^*\widetilde{\mathcal{M}}$ converging as a Brakke flow, $\Phi_m^*\mathcal{K} \to \widehat{\mathcal{K}}$ in the relative Kuratowski topology on $U' \times (a', b')$, and $\Phi_m^* f \to \hat f$ in $L^1_{\mathrm{loc}}(U')$ at co-countably many times). Fix buffered compact exhaustions $K_m \subset \mathrm{int}(K_{m+1}) \uparrow U'$ and $[a_m, b_m] \subset (a_{m+1}, b_{m+1}) \uparrow (a', b')$, a countable dense family of test functions $\{\varphi_\ell\} \subset C_c^2(U'; [0, \infty))$, a countable dense family of spatial cutoffs $\{\phi_r\} \subset C_c^\infty(U'; [0, 1])$, a countable dense subset $\{p_\nu\}_{\nu \ge 1} \subset \widehat{\mathcal{K}}$ (empty if $\widehat{\mathcal{K}} = \emptyset$), and a countable collection $\{\overline{B_q}\}_{q \ge 1}$ of closed Euclidean space-time balls compactly contained in $(U' \times (a', b')) \setminus \widehat{\mathcal{K}}$ whose open interiors cover $(U' \times (a', b')) \setminus \widehat{\mathcal{K}}$. Also let $D = \{d_1, d_2, \dots\} \subset (a', b')$ be a countable dense time set containing all jump times (at most countable) of the semi-decreasing scalar mass functions $s \mapsto \int \varphi_\ell\, d\widehat{\mu}_s$ (together with any prescribed countable set of target times), and let $T_* = \{t_1, t_2, \dots\} \subset (a', b')$ be a countable dense subset of the co-countable intersection
\[
\begin{aligned}
\mathcal{G} := \big\{s \in (a', b') :{}& \hat f \text{ is } L^1_{\mathrm{loc}}\text{-continuous at } s,\; \Phi_m^* f(\cdot, s) \to \hat f(\cdot, s) \text{ in } L^1_{\mathrm{loc}}(U'),\text{ and} \\
& \forall\, m \text{ with } s_m + \rho_m^2 s \in (a, b),\; s_m + \rho_m^2 s \text{ is a continuity time of } \mathbf{1}_{\widehat{\Omega}_j} \to f\big\}
\end{aligned}
\]
(a countable intersection of co-countable subsets of $(a', b')$, hence co-countable and dense). First pass to a subsequence of the rescaling indices (still indexed by $m$) so that for every $m \ge 1$:
\begin{enumerate}
\item[(a)] the domain $\Phi_m^{-1}(U \times (a, b))$ contains $K_{m+1} \times [a_{m+1}, b_{m+1}]$, all $\mathrm{supp}(\varphi_\ell) \times \{d_i\}$ ($\ell, i \le m$), all $\mathrm{supp}(\phi_r) \times [a_m, b_m]$ ($r \le m$), all $K_m \times \{t_i\}$ ($i \le m$), and all $\overline{B_q}$ ($q \le m$);
\item[(b)] $\operatorname{dist}(p_\nu, \Phi_m^*\mathcal{K}) < \frac{1}{2m}$ for all $\nu \le m$, and $\overline{B_q} \cap \Phi_m^*\mathcal{K} = \emptyset$ for all $q \le m$ (both holding for all sufficiently large $m$ directly by relative Kuratowski convergence $\Phi_m^*\mathcal{K} \to \widehat{\mathcal{K}}$ on $U' \times (a', b')$).
\end{enumerate}
Now, for each fixed $m \ge 1$, because $(\mathcal{M}_j, \widehat{\Omega}_j, \widehat{K}_j) \to (\widetilde{\mathcal{M}}, \mathcal{K}, f)$ satisfies~(J1) on $U \times (a, b)$ (Radon measure convergence at \emph{every} time, $L^1$-in-time varifold convergence, relative Kuratowski convergence $\mathcal{K}_j \to \mathcal{K}$ on $U \times (a, b)$, and $L^1_{\mathrm{loc}}(U)$ phase convergence at every $s_m + \rho_m^2 t_i$ for $i \le m$), we choose $j_m \ge m$ large enough (using aligned rescaled Nash embeddings) that the diagonal rescaled translator pair $\mathcal{N}_m := \Phi_m^*(\mathcal{M}_{j_m}, \widehat{\Omega}_{j_m}, \widehat{K}_{j_m})$ satisfies simultaneously: (i) $|\int \varphi_\ell\, d\mathcal{N}_m(s) - \int \varphi_\ell\, d(\Phi_m^*\widetilde{\mathcal{M}})(s)| < 1/m$ for all $\ell \le m$ and $s \in \{d_1, \dots, d_m\}$; (ii) $\int_{a_m}^{b_m} \mathbf{F}_{\phi_r}(\mathcal{N}_m(s), (\Phi_m^*\widetilde{\mathcal{M}})(s))\, ds < 1/m$ for all $r \le m$; (iii) $\operatorname{dist}(p_\nu, \Phi_m^*\mathcal{K}_{j_m}) < 1/m$ for all $\nu \le m$ and $\overline{B_q} \cap \Phi_m^*\mathcal{K}_{j_m} = \emptyset$ for all $q \le m$; (iv) $\|\mathbf{1}_{\Phi_m^*\widehat{\Omega}_{j_m}(t_i)} - \Phi_m^* f(\cdot, t_i)\|_{L^1(K_m)} < 1/m$ for all $i \le m$; and (v) effective physical rescaling factor $\lambda_{j_m}/\rho_m \ge m$ with rescaled metric $\|g_{j_m}^{(\rho_m)} - g_{\mathrm{Euc}}\|_{C^4(K_{m+1})} < 1/m$, rescaled forcing $c_{j_m}\rho_m + K_{\mathrm{emb}, j_m}\rho_m < 1/m$, and compact separation from $\{z = -t/\varepsilon_{j_m}\}$ and $\overline{E_{c_0}} \times \mathbb{R}$ on $K_{m+1} \times [a_{m+1}, b_{m+1}]$. Applying~(J1)--(J3) to the diagonal translator sequence $\{\mathcal{N}_m\}$ yields (along a further subsequence) a direct translator limit $(\widehat{\mathcal{M}}', \widehat{\mathcal{K}}', \hat f')$ on $U' \times (a', b')$ inheriting~(J1)--(J3): by~(iii), $\widehat{\mathcal{K}}'$ contains every $p_\nu$ (hence $\widehat{\mathcal{K}} \subset \widehat{\mathcal{K}}'$ by closedness) and is disjoint from every $\mathrm{int}(B_q)$ (hence $\widehat{\mathcal{K}}' \subset \widehat{\mathcal{K}}$), giving $\widehat{\mathcal{K}}' = \widehat{\mathcal{K}}$ exactly on $U' \times (a', b')$; by~(i)--(ii), $\widehat{\mu}'_s = \widehat{\mu}_s$ for every $s \in D$ and hence for \emph{every} $s \in (a', b')$ (by semi-decrease at continuity times and inclusion of all jump times of $\int \varphi_\ell\, d\widehat{\mu}_s$ in $D$); and by~(iv), $\hat f'(\cdot, t_i) = \hat f(\cdot, t_i)$ for every $t_i \in T_*$, hence $\hat f'(\cdot, s) = \hat f(\cdot, s)$ at all co-countably many continuity times of $\hat f$ by monotonicity in $s$ and density of $T_*$. For the stationary slice $\widetilde{V} = \widetilde{\mu}_{s_0}$ with $\sup_k \int_W |\vec{H}_{j_k}(s_0)|\, d\mathcal{M}_{j_k}(s_0) < \infty$ on every $W \Subset U$, localize to each pair $W_N \Subset W'_N \Subset U$ of a compact exhaustion ($W_N \uparrow U$) and choose a bounded Euclidean open neighborhood $U_{\mathrm{Euc}, N} \subset \mathbb{R}^{N+1}$ of $\overline{W_N} \times \{0\}$ whose intersection with $\iota_{\lambda_{j_k}}(U_{j_k})$ lies strictly inside $\iota_{\lambda_{j_k}}(W'_N)$ for all sufficiently large $k$ (so all artificial boundaries of $\iota_{\lambda_{j_k}}(U_{j_k})$ lie outside $\overline{U_{\mathrm{Euc}, N}}$). Inside each $U_{\mathrm{Euc}, N}$, the embedded varifolds $\iota_{\lambda_{j_k}}(\mathcal{M}_{j_k}(s_0))$ and mod-$2$ boundary $8$-chains $T_k := \partial [\![\iota_{\lambda_{j_k}}(\widehat{\Omega}_{j_k}(s_0))]\!]_{\mathrm{mod\,2}}$ satisfy $\partial T_k = 0$ with zero artificial-boundary first variation. Because the ambient second fundamental form of $\iota_{\lambda_{j_k}}(\widehat{M}^8 \times \mathbb{R}) \subset \mathbb{R}^{N+1}$ is bounded by $K_{\mathrm{emb}}/\lambda_{j_k} \to 0$, the Euclidean mean curvature vector in $\mathbb{R}^{N+1}$ satisfies $|\vec{H}_{\mathbb{R}^{N+1}}(|T_k|)| \le |\vec{H}_{g_{j_k}}(|T_k|)| + 8 K_{\mathrm{emb}}/\lambda_{j_k}$, so the boundary-free Euclidean first variations $\|\delta_{\mathbb{R}^{N+1}} |T_k|\|(W')$ and masses $\|T_k\|(W')$ (by~\eqref{eq:unif-ball-del}) are uniformly bounded on every $W' \Subset U_{\mathrm{Euc}, N}$. Even if $s_0$ lies outside the co-countable set of~(J1), applying Allard's integral varifold compactness theorem~\cite[Theorem~6.4]{All72} in each $U_{\mathrm{Euc}, N}$ and BV compactness on $W_N$ and diagonalizing over $N \ge 1$ yields simultaneously genuine varifold convergence $|T_k| \rightharpoonup \widetilde{V}$ (identifying $\widetilde{V}$ with its pushforward to $U \times \{0\}$, since $\mathcal{M}_{j_k}(s_0) \rightharpoonup \widetilde{\mu}_{s_0} = \widetilde{V}$ as Radon measures) and $L^1_{\mathrm{loc}}(U)$ phase convergence $\mathbf{1}_{\widehat{\Omega}_{j_k}(s_0)} \to \mathbf{1}_{\Omega_{s_0}}$, verifying hypotheses~(a) and~(b) of Lemma~\ref{lem:inward-compact} on the exhausting domains $U_{j_k} \uparrow U$. To verify hypothesis~(c), if $\mathbf{1}_{\widehat{\Omega}_{j_k}(s_0)} \to 1$ in $L^1(B_\rho(x))$ near a regular point $x \in \mathrm{Reg}(\widetilde{V})$, choose $N$ with $B_\rho(x) \Subset W_N$ and a small Euclidean ball $B_{\rho'}^{\mathbb{R}^{N+1}}((x, 0)) \Subset U_{\mathrm{Euc}, N}$ whose intersection with $\iota_{\lambda_{j_k}}(U_{j_k})$ lies inside $\iota_{\lambda_{j_k}}(B_\rho(x))$ for all large $k$ (so $\partial T_k = 0$ and zero artificial boundary enters $B_{\rho'}^{\mathbb{R}^{N+1}}((x, 0))$); then $T_k \to \partial[\![B_\rho(x) \times \{0\}]\!]_{\mathrm{mod\,2}} = 0$ in flat norm on $B_{\rho'/2}^{\mathbb{R}^{N+1}}((x, 0))$. By White's mod-$2$ flat-chain theorem~\cite[Theorem~1.1]{Whi09} applied locally inside $B_{\rho'/2}^{\mathbb{R}^{N+1}}((x, 0)) \subset \mathbb{R}^{N+1}$, $\Theta^8(\|\widetilde{V}\|, y) \equiv 0 \pmod 2$ for $\mathcal{H}^8$-a.e.\ $y \in \mathrm{Reg}(\widetilde{V}) \cap B_{\rho'/2}(x)$, so $x$ cannot have multiplicity~$1$. Thus Lemma~\ref{lem:inward-compact} applies directly to $\widetilde{V}$. Finally, if $U = \mathbb{R}^9$ and $\widetilde{V}$ has tangent cone at infinity $2|Q|$, applying Wickramasekera's Sheeting Theorem~\cite[Theorem~3.3]{Wic14} to $R^{-1}\widetilde{V} \to 2|Q|$ on $B_2(0)$ as $R \to \infty$ expresses $\widetilde{V} = |\mathrm{graph}_Q(u_1)| + |\mathrm{graph}_Q(u_2)|$ globally over $Q$ with $\|Du_i\|_{L^\infty} + [Du_i]_{C^{0,\beta}} \to 0$, forcing $u_1, u_2$ to be constants, i.e., $\widetilde{V} = 2|Q + a|$ ($a \in \mathbb{R}^9$) or $|Q_1| + |Q_2|$.

(5) By parabolic rescaling to $\rho = 1$, we argue by contradiction over a sequence $\mathcal{M}_j$ of rescaled translator flows $\mathcal{M}_j(s) = |\partial^* \widehat{\Omega}_j(s)|$ or locally selected subflows $\mathcal{M}_j(s) = |\partial^* \Omega'_j(s) \cap B_2(0)|$ ($\Omega'_j(s) \subset \widehat{\Omega}_j(s) \cap B_2(0)$ open with $\mathcal{M}_j(s) \le |\partial^* \widehat{\Omega}_j(s)|$, $\partial \Omega'_j(s) \cap B_2(0) \subset \partial \widehat{\Omega}_j(s) \cap B_2(0)$, and exact~\eqref{eq:trans-first-var}--\eqref{eq:trans-brakke} for all pairs $s_1 \le s_2$ in the closed interval $[-2, 2]$) on $(B_2(0), g_j) \times [-2, 2]$ satisfying~(R1)--(R4) with $\varepsilon_j \downarrow 0$ (where the left-hand sides of~(R1) and~(R4) are $< \varepsilon_j$). Because each $\mathcal{M}_j$ satisfies $\mathcal{M}_j(s) \le |\partial^* \widehat{\Omega}_j(s)|$ and is separated from $\{z = -t/\varepsilon_j\}$ and $\overline{E_{c_0}} \times \mathbb{R}$ with $\|g_j - g_{\mathrm{Euc}}\|_{C^4(B_2(0))} < \varepsilon_j < \frac{1}{10}$, the universal ball-deletion estimate~\eqref{eq:unif-ball-del} immediately gives the uniform scale-invariant local mass-ratio bound
\[
\mathcal{M}_j(s)(B_r(x)) \le 20\omega_9 r^8 \qquad \forall\, \text{coordinate balls } B_r(x) \Subset B_2(0),\; \forall\, s \in [-2, 2],
\]
independently of $j$ and without inferring mass control from~(R2). Under the aligned rescaled Nash embeddings $\iota_{\lambda_j}$ into Euclidean $\mathbb{R}^{N+1}$ (as in~(4), with $\iota_{\lambda_j}(B_2(0)) \to B_2(0) \times \{0\}$ in $C^\infty$), each $\iota_{\lambda_j}(\mathcal{M}_j)$ is a \emph{unit-density} integral forced Brakke flow in $\mathbb{R}^{N+1}$ (since $\mathcal{M}_j(s) \le |\partial^* \widehat{\Omega}_j(s)|$ has $\Theta^8 = 1$ $\mathcal{H}^8$-a.e.\ by $9$-dimensional almost-minimizer regularity~\cite{All72, Mas74}) with uniform local mass ratios $\le 20\omega_9$ and vanishing $L^\infty$ ambient forcing $|\vec{u}_j| \le c_j + 8 K_{\mathrm{emb}, j} \to 0$. Applying the forced Brakke compactness proof of~(4) Steps~(i)--(iv) directly to $\iota_{\lambda_j}(\mathcal{M}_j)$, passing to a subsequence $\mathcal{M}_j \rightharpoonup \mathcal{M}_\infty$ on $B_2(0) \times (-2, 2)$ as an unforced integral Brakke flow in $\mathbb{R}^9 \times \{0\}$ with Radon measure convergence $\mathcal{M}_j(s) \rightharpoonup \mathcal{M}_\infty(s)$ for all $s \in (-2, 2)$. By~(R1), $\mathrm{spt}(\mathcal{M}_\infty) \subset P \times (-2, 2)$. On the full-measure subset $\mathcal{G} \subset (-2, 2)$ where $\mathcal{M}_\infty(s)$ is an integral $8$-varifold with locally $L^2$ generalized mean curvature, Brakke's perpendicularity theorem (see~\cite{Ilm94, KT14}) gives $\vec{H}(\mathcal{M}_\infty(s)) \perp P$, and testing the spatial first variation against compactly supported vector fields tangent to $P$ yields $\mathcal{M}_\infty(s) = m(s)|P| \llcorner B_2(0)$ with $m(s) \in \mathbb{Z}_{\ge 0}$ spatially constant on $P \cap B_2(0)$ and $\vec{H}(\mathcal{M}_\infty(s)) \equiv 0$; by the integrated Brakke inequality against any nonnegative $\varphi \in C_c^2(B_2(0); [0, \infty))$ (as $\int_P \Delta_P \varphi\, d\mathcal{H}^8 = 0$), $s \mapsto m(s)$ is non-increasing on $\mathcal{G}$. Using the exact integrated forced Brakke equality~\eqref{eq:trans-brakke} across the closed interval $[-2, 2]$ (including the endpoints $s = -2$ and $s = 2$) together with the uniform mass bound~\eqref{eq:unif-ball-del} to control the error term in forced Brakke semi-decrease on $[-2, s_1]$ ($s_1 \in \mathcal{G}$) against $\psi^2 \in C_c^2(B_2(0); [0, 1])$ equal to $1$ on $B_{1.95}(0)$ and letting $j \to \infty$ then $\mathcal{G} \ni s_1 \downarrow -2$ gives $m(-2^+)\omega_8 (1.95)^8 \le \frac{3}{2}\omega_8 2^8$, so $m(-2^+) \le \frac{3}{2}(40/39)^8 < 1.84 < 2$, hence $m(s) \le 1$ for all $s \in \mathcal{G}$; symmetrically, integrating on $[s_2, 2]$ ($s_2 \in \mathcal{G}$) against $\psi^2 \in C_c^2(B_{1.05}(0); [0, 1])$ equal to $1$ on $B_1(0)$ and using~(R3) and letting $\mathcal{G} \ni s_2 \uparrow 2$ gives $m(2^-)\omega_8(1.05)^8 \ge \frac{1}{2}\omega_8$, so $m(2^-) \ge \frac{1}{2}(1.05)^{-8} > 0.33 > 0$, hence $m(s) \ge 1$ for all $s \in \mathcal{G}$. Thus $m(s) \equiv 1$ for all $s \in \mathcal{G}$ (i.e., a.e.\ $s \in (-2, 2)$). Now, for \emph{every} (possibly exceptional) $s_0 \in (-2, 2)$, pick good times $s_- \in \mathcal{G} \cap (-2, s_0)$ and $s_+ \in \mathcal{G} \cap (s_0, 2)$; for every nonnegative $\varphi \in C_c^2(B_2(0); [0, \infty))$, the integrated unforced Brakke inequality on $[s_-, s_0]$ and $[s_0, s_+]$ (using $\vec{H} \equiv 0$ and $\int_P \Delta_P \varphi = 0$ on $\mathcal{G}$) yields $\int_P \varphi\, d\mathcal{H}^8 = \int \varphi\, d\mathcal{M}_\infty(s_+) \le \int \varphi\, d\mathcal{M}_\infty(s_0) \le \int \varphi\, d\mathcal{M}_\infty(s_-) = \int_P \varphi\, d\mathcal{H}^8$, forcing $\mathcal{M}_\infty(s_0) = 1|P| \llcorner B_2(0)$ at \emph{every} $s_0 \in (-2, 2)$. Thus $\mathcal{M}_j(s) \rightharpoonup 1|P|$ for every $s \in (-2, 2)$, and by forced Brakke semi-decrease the Radon measure convergence $\mathcal{M}_j(s) \rightharpoonup 1|P|$ holds uniformly over $s \in [-3/2, 3/2]$ on $B_{3/2}(0)$.

We now invoke the Kasai--Tonegawa quantitative parabolic $\varepsilon$-regularity theorem~\cite[Theorem~8.7]{KT14} (see also~\cite[Section~8]{TT16} in codimension~$1$) with its exact theorem-dependent cylinder constants fixed \emph{first}. Specifically, for hypersurface dimension $k = 8$, ambient dimension $N + 1$, uniform Euclidean density-ratio bound $E_1 := 10^4 \omega_9 / \omega_8$ (chosen with generous margin to transfer~\eqref{eq:unif-ball-del} from coordinate balls to ambient Euclidean balls under the $(1 + o_j(1))$-bi-Lipschitz aligned rescaled Nash embeddings $\iota_{\lambda_j}$ below), mixed Lebesgue exponents $p = q = 20 \in (2, \infty)$ (so $\varsigma := 1 - \frac{8}{p} - \frac{2}{q} = \frac{1}{2} \in (0, 1)$), and non-degeneracy parameter $\nu := \frac{1}{4}$, \cite[Theorem~8.7]{KT14} supplies universal constants $\Lambda_3 > 2$, $\varepsilon_{\mathrm{KT}} > 0$, $\sigma_{\mathrm{KT}} \in (0, 1/2]$, and a radial spatial cutoff $\phi_{P, R}(x) := \phi_{P, 1}(x/R)$ (with $c_{\mathrm{KT}} := \int_P \phi_{P, 1}^2\, d\mathcal{H}^8 > 0$) such that any unit-density integral forced Brakke flow $\{\widetilde{\mathcal{M}}_t\}$ in Euclidean $\mathbb{R}^{N+1}$ on the cylinder $C(P, 3R) \times (-\Lambda_3 R^2, \Lambda_3 R^2)$ (where $C(P, 3R) := \{x \in \mathbb{R}^{N+1} : |P(x)| < 3R\}$) with Euclidean ball mass ratios $\le \omega_8 r^8 E_1$ satisfying: (a) normalized $L^2$-height excess $\big(R^{-12}\int_{-\Lambda_3 R^2}^{\Lambda_3 R^2} \int_{C(P, 3R)} |P^\perp(x)|^2\, d\widetilde{\mathcal{M}}_t(x)\, dt\big)^{1/2} < \varepsilon_{\mathrm{KT}}$; (b) normalized forcing norm $R^{1/2}\|\vec{u}\|_{L^{20}_t L^{20}_x(\widetilde{\mathcal{M}} \llcorner (C(P, 3R) \times (-\Lambda_3 R^2, \Lambda_3 R^2)))} < \varepsilon_{\mathrm{KT}}$; and (c) cutoff-mass bounds $R^{-8}\int \phi_{P, R}^2\, d\widetilde{\mathcal{M}}_{t_1} < (2 - \nu) c_{\mathrm{KT}}$ for some $t_1 \in [(-\Lambda_3 + 3/2)R^2,\, (-\Lambda_3 + 2)R^2]$ and $R^{-8}\int \phi_{P, R}^2\, d\widetilde{\mathcal{M}}_{t_2} > \nu c_{\mathrm{KT}}$ for some $t_2 \in [(\Lambda_3 - 2)R^2,\, (\Lambda_3 - 3/2)R^2]$, is represented on $C(P, \sigma_{\mathrm{KT}} R) \times (-R^2/4, R^2/4)$ as a single multiplicity-$1$ $C^{1, 1/2}_{\mathrm{par}}$ graph $F : (P \cap B_{\sigma_{\mathrm{KT}} R}(0)) \times (-R^2/4, R^2/4) \to P^\perp \subset \mathbb{R}^{N+1}$ whose scale-invariant parabolic $C^{1, 1/2}_{\mathrm{par}}$-norm tends to $0$ as the left-hand sides of~(a) and~(b) tend to~$0$.

Having fixed these universal constants, choose the single covering scale
\[
R_0 := \min\!\left(\frac{1}{24},\; \frac{1}{4\sqrt{\Lambda_3}}\right) > 0,
\]
so that $3 R_0 \le \frac{1}{8}$ and $\Lambda_3 R_0^2 \le \frac{1}{16}$. First, cover the compact clearance collar $K_{\mathrm{out}} := \overline{B_{9/10}^P(0)} \times \{x_8 \in \mathbb{R} : R_0/2 \le |x_8| \le 1/2\}$ (every point $z \in K_{\mathrm{out}}$ satisfies $|z| \le \sqrt{0.81 + 0.25} < 1.03$) by finitely many cleared balls $B_{r/4}(z_\ell)$ with clearing-out radius $r := R_0/4 \le \frac{1}{96}$. For every $\ell$, the enlarged domain ball $B_{2r}(z_\ell)$ satisfies $|x| < 1.03 + \frac{1}{48} < \frac{3}{2}$ (so $B_{2r}(z_\ell) \Subset B_{3/2}(0)$), while the initial-mass ball $\overline{B_r(z_\ell)}$ satisfies $|x_8| \ge R_0/2 - R_0/4 = R_0/4 > 0$ (so $\sup_{s \in [-3/2, 3/2]} \mathcal{M}_j(s)(B_r(z_\ell)) \to 0$). Covering $[-5/8, 5/8]$ by finitely many shifted time windows $(s_a + r^2/96,\, s_a + r^2/48)$ with $[s_a, s_a + r^2/48] \subset [-3/4, 3/4]$ and applying quantitative clearing-out Lemma~\ref{lem:translator-compact}(2) on each $B_{2r}(z_\ell) \times [s_a, s_a + r^2/48]$ (with uniform mass ratio $M_1 = 2^8 \cdot 20\omega_9$ from~\eqref{eq:unif-ball-del}) yields, for all sufficiently large $j$,
\[
\mathrm{spt}(\mathcal{M}_j) \cap \big(B_{9/10}^P(0) \times \{R_0/2 \le |x_8| \le 1/2\} \times [-5/8, 5/8]\big) = \emptyset.
\]
Next, cover $\overline{B_{5/8}^P(0)} \times [-5/16, 5/16]$ by finitely many shrunken output cylinders $B_{\frac{1}{2}\sigma_{\mathrm{KT}} R_0}^P(x_\beta) \times [s_\beta - R_0^2/8, s_\beta + R_0^2/8]$ centered at $(x_\beta, s_\beta) \in \overline{B_{5/8}^P(0)} \times [-5/16, 5/16]$. For each $\beta$, translating $(x_\beta, 0, s_\beta)$ to the origin places the corresponding~\cite[Theorem~8.7]{KT14} input cylinder $C(P, 3 R_0) \times (-\Lambda_3 R_0^2, \Lambda_3 R_0^2)$ strictly inside our controlled region: $B_{3 R_0}^P(x_\beta) \subset B_{3/4}^P(0) \Subset B_{9/10}^P(0)$ and $[s_\beta - \Lambda_3 R_0^2, s_\beta + \Lambda_3 R_0^2] \subset [-3/8, 3/8] \Subset [-5/8, 5/8]$. Moreover, because the aligned rescaled Nash embedding $\iota_{\lambda_j}$ on $(B_2(0), g_j)$ has coordinate form
\[
\iota_{\lambda_j}(x', x_8) = \big(x' + \xi_j(x', x_8),\; x_8 + \eta_j(x', x_8),\; \zeta_j(x', x_8)\big) \in P \times \mathbb{R} \times \mathbb{R}^{N - 8}
\]
with $\|\xi_j\|_{C^4(B_2(0))} + \|\eta_j\|_{C^4(B_2(0))} + \|\zeta_j\|_{C^4(B_2(0))} = O(K_{\mathrm{emb}, j} + \|g_j - g_{\mathrm{Euc}}\|_{C^4(B_2(0))}) \to 0$, inside $B_{3 R_0}^P(x_\beta) \times B_{1/3}^{P^\perp}(0)$ the cleared collar above (with $3 R_0 \le 1/8 < 1/3$) confines $\mathrm{spt}(\iota_{\lambda_j}(\mathcal{M}_j))$ to $\{|x_8| < R_0/2\}$ and hence to $\{|P^\perp(x)| < R_0\} \Subset B_{3 R_0}^{P^\perp}(0)$ for all large $j$; redefining $\iota_{\lambda_j}(\mathcal{M}_j)$ to vanish on $C(P, 3 R_0) \setminus \{|P^\perp(x)| < 3 R_0\}$ (as in the proof of~\cite[Proposition~9.1]{KT14}) therefore produces a valid unit-density integral forced Brakke flow on the entire cylinder $C(P, 3 R_0) \times (-\Lambda_3 R_0^2, \Lambda_3 R_0^2)$ with zero boundary terms. Moreover, its ambient Euclidean ball mass ratios satisfy the uniform bound $\le \omega_8 r^8 E_1$ for all $y \in \mathbb{R}^{N+1}$ and all $r > 0$: for $r < 3 R_0 \le 1/8$, any Euclidean ball $B_r^{\mathbb{R}^{N+1}}(y)$ meeting the support at $\iota_{\lambda_j}(x_*)$ ($x_* \in B_{4/5}(0)$, since $|x'| < 3/4$, $|x_8| < R_0/2 \le 1/48$, and the Nash embedding perturbation is $o_j(1)$) has preimage inside $B_{2.1 r}(x_*) \Subset B_{3/2}(0)$ (as $4/5 + 2.1/8 < 1.1 < 3/2$) by $(1 + o_j(1))$-bi-Lipschitzness of $\iota_{\lambda_j}$, giving mass $\le 20\omega_9 (2.1 r)^8 < 10^4\omega_9 r^8 = \omega_8 r^8 E_1$ by~\eqref{eq:unif-ball-del}; for $r \ge 3 R_0$, the entire truncated support lies inside $\iota_{\lambda_j}(B_{4 R_0}(x_\beta, 0))$, giving total mass $\le 20\omega_9(4 R_0)^8 \le 20\omega_9(\frac{4}{3} r)^8 < 10^4\omega_9 r^8 = \omega_8 r^8 E_1$. By uniform Radon convergence $\iota_{\lambda_j}(\mathcal{M}_j(s)) \rightharpoonup 1|P|$ on $B_{3/2}(0) \times [-3/2, 3/2]$, as $j \to \infty$: the normalized height excess~(a) on $C(P, 3 R_0) \times (-\Lambda_3 R_0^2, \Lambda_3 R_0^2)$ vanishes; the forcing norm~(b) satisfies $R_0^{1/2}\|\vec{u}_j\|_{L^{20}_t L^{20}_x} \le C(R_0, \Lambda_3)(c_j + 8 K_{\mathrm{emb}, j}) \to 0$; and for any $t_1 \in [s_\beta + (-\Lambda_3 + 3/2)R_0^2,\, s_\beta + (-\Lambda_3 + 2)R_0^2]$ and $t_2 \in [s_\beta + (\Lambda_3 - 2)R_0^2,\, s_\beta + (\Lambda_3 - 3/2)R_0^2]$, $R_0^{-8}\int \phi_{P, R_0}^2\, d\iota_{\lambda_j}(\mathcal{M}_j(t_i)) \to c_{\mathrm{KT}} \in (\frac{1}{4} c_{\mathrm{KT}},\, \frac{7}{4} c_{\mathrm{KT}})$, verifying~(c) strictly for all large $j$. Applying~\cite[Theorem~8.7]{KT14} at scale $R_0$ for each $\beta$ therefore represents $\iota_{\lambda_j}(\mathcal{M}_j)$ on $(B_{\sigma_{\mathrm{KT}} R_0}^P(x_\beta) \times B_{R_0}^{P^\perp}(0)) \times [s_\beta - R_0^2/8, s_\beta + R_0^2/8]$ as a single multiplicity-$1$ $C^{1, 1/2}_{\mathrm{par}}$ graph $F_{j, \beta} : B_{\sigma_{\mathrm{KT}} R_0}^P(x_\beta) \times [s_\beta - R_0^2/8, s_\beta + R_0^2/8] \to P^\perp \subset \mathbb{R}^{N+1}$ with $\|F_{j, \beta}\|_{C^{1, 1/2}_{\mathrm{par}}} \to 0$. Pulling $\mathrm{graph}(F_{j, \beta}) \subset \iota_{\lambda_j}(B_{3/2}(0))$ back through $\iota_{\lambda_j}^{-1}$ (whose $P$-coordinate map $(x', s) \mapsto \pi_P(\iota_{\lambda_j}^{-1}(x', F_{j, \beta}(x', s)))$ differs from the identity in $C^{1, 1/2}_{\mathrm{par}}$ by $o_j(1)$ and is therefore a $C^{1, 1/2}_{\mathrm{par}}$ diffeomorphism onto a neighborhood of $B_{\frac{1}{2}\sigma_{\mathrm{KT}} R_0}^P(x_\beta)$ by the inverse function theorem for all large $j$) represents $\mathcal{M}_j$ in the intrinsic coordinates $(x', x_8)$ over $B_{\frac{1}{2}\sigma_{\mathrm{KT}} R_0}^P(x_\beta) \times [s_\beta - R_0^2/8, s_\beta + R_0^2/8]$ as a single multiplicity-$1$ $C^{1, 1/2}_{\mathrm{par}}$ graph $x_8 = u_{j, \beta}(x', s)$ with $\|u_{j, \beta}\|_{C^{1, 1/2}_{\mathrm{par}}} \to 0$. By uniqueness of multiplicity-$1$ graphs on overlaps, these assemble into a single global multiplicity-$1$ $C^{1, 1/2}_{\mathrm{par}}$ graph $x_8 = u_j(x', s)$ on $\overline{B_{5/8}^P(0)} \times [-5/16, 5/16]$ with $\|u_j\|_{C^{1, 1/2}_{\mathrm{par}}} \to 0$ (here $\alpha := 1/2$).

We now deduce that every point $p = (x'_0, u_j(x'_0, s_0)) \in \mathrm{graph}\, u_j(\cdot, s_0)$ on $\overline{B_{5/8}^P(0)} \times [-5/16, 5/16]$ is a smooth regular point of the \emph{full} translator boundary $\partial \widehat{\Omega}_j(s_0)$, even when $\mathcal{M}_j(s_0) = |\partial^* \Omega'_j(s_0) \cap B_2(0)|$ is a locally selected subflow. Indeed, by hypothesis $\Omega'_j(s_0) \subset \widehat{\Omega}_j(s_0) \cap B_2(0)$ and $p \in \partial \Omega'_j(s_0) \cap B_2(0) \subset \partial \widehat{\Omega}_j(s_0)$ (note that connectedness of $\Omega'_j(s_0) \cap B_2(0)$ is never needed). In a small ball $B_\delta(p)$, the $C^{1,\alpha}$ graph $\mathrm{graph}\, u_j(\cdot, s_0)$ divides $B_\delta(p)$ into two connected open sides $B_\delta^\pm(p)$; because $|\partial^* \Omega'_j(s_0)| \llcorner B_\delta(p) = |\mathrm{graph}\, u_j(\cdot, s_0) \cap B_\delta(p)|$ has multiplicity~$1$, we have $\mathrm{Per}(\Omega'_j(s_0); B_\delta^\pm(p)) = 0$, so by the Constancy Theorem $\mathbf{1}_{\Omega'_j(s_0)} = 1$ a.e.\ on one side (and $0$ a.e.\ on the other), placing that entire open side inside the canonical open representative $\widehat{\Omega}_j(s_0)$. Let $E_0 \subset \mathbb{R}^9$ be any blow-up limit of $\widehat{\Omega}_j(s_0)$ at $p$. Then $E_0$ is a perimeter-minimizing Caccioppoli cone in $\mathbb{R}^9$ containing the entire open half-space $H^+$ bounded by the tangent plane $\partial H^+ = T_p(\mathrm{graph}\, u_j(\cdot, s_0))$. Meanwhile, because $\widehat{\Omega}_j(s_0)$ is the canonical open representative of an unconstrained almost-minimizing boundary in dimension~$9$~\cite{Mas74, Tam82}, its complement $\widehat{K}_j(s_0)$ satisfies a uniform positive lower volume density bound at every boundary point $p \in \partial \widehat{\Omega}_j(s_0)$, forcing $\operatorname{Vol}((\mathbb{R}^9 \setminus E_0) \cap B_1(0)) \ge c_0 > 0$. Consequently, $|\partial^* E_0|$ is a \emph{nonzero} stationary multiplicity-$1$ integral $8$-cone supported in the closed half-space $\overline{H^-} = \mathbb{R}^9 \setminus H^+$ with $0 \in \mathrm{spt}|\partial^* E_0| \cap \partial H^+$. By Solomon--White~\cite{SW89} / White's strong maximum principle~\cite[Theorem~4(2)]{Whi10}, $\partial H^+ \subset \mathrm{spt}|\partial^* E_0|$. Because $|\partial^* E_0|$ has multiplicity~$1$ $\mathcal{H}^8$-a.e., the difference $W := |\partial^* E_0| - 1|\partial H^+|$ is a nonnegative stationary integral $8$-cone supported in $\overline{H^-}$ with $\Theta^8(\|W\|, \cdot) = 0$ $\mathcal{H}^8$-a.e.\ on $\partial H^+$; if $W \neq 0$, then $0 \in \mathrm{spt}\|W\| \cap \partial H^+$ would again force $\partial H^+ \subset \mathrm{spt}\|W\|$ by~\cite[Theorem~4(2)]{Whi10}, a contradiction. Hence $W = 0$, i.e., $|\partial^* E_0| = 1|\partial H^+|$ (a multiplicity-$1$ hyperplane). By Allard / almost-minimizer regularity~\cite{All72, Mas74, Tam82}, $p \in \mathrm{Reg}(\partial \widehat{\Omega}_j(s_0))$ is a smooth regular point of the full translator $\partial \widehat{\Omega}_j(s_0)$, so near $p$ the full boundary $\partial \widehat{\Omega}_j(s_0)$ coincides with the single smooth embedded hypersurface $\mathrm{graph}\, u_j(\cdot, s_0)$ and is strictly disjoint from all other components of $\partial \widehat{\Omega}_j(s_0)$.

In particular, $u_j$ is $C^\infty$ smooth with constant normal orientation $\sigma := \operatorname{sgn}\langle \partial_{x_8}, N_j \rangle_{g_j} \in \{+1, -1\}$ determined by the outward unit normal $N_j$ of $\widehat{\Omega}_j$ pointing into $\widehat{K}_j$ ($\sigma = +1$ when $\widehat{\Omega}_j$ lies below $\mathrm{graph}\, u_j$, and $\sigma = -1$ when $\widehat{\Omega}_j$ lies above $\mathrm{graph}\, u_j$). Expressing the normal velocity $\vec{v}_j = (\partial_s u_j)\langle \partial_{x_8}, N_j \rangle_{g_j} N_j = \vec{H}_{g_j} - c_j N_j$ in local coordinates and dividing by $\langle \partial_{x_8}, N_j \rangle_{g_j} = \sigma |\langle \partial_{x_8}, N_j \rangle_{g_j}|$ yields the exact general-Riemannian quasilinear uniformly parabolic graph PDE
\[
\partial_s u_j = a^{ab}(x', u_j, Du_j; g_j)\partial_{ab} u_j + b(x', u_j, Du_j; g_j) - \sigma c_j \psi(x', u_j, Du_j; g_j),
\]
where $\psi := |\langle \partial_{x_8}, N_j \rangle_{g_j}|^{-1} > 0$, whose smooth coefficients have uniform $C^{0,\alpha}$ bounds from $\|u_j\|_{C^{1,\alpha}} \to 0$ and $\|g_j - g_{\mathrm{Euc}}\|_{C^4(B_2(0))} \to 0$. Standard linear interior parabolic Schauder estimates~\cite[Theorem~4.9]{Lie96} therefore bootstrap $\|u_j\|_{C^{1,\alpha}_{\mathrm{par}}} \to 0$ to uniform $\|u_j\|_{C^{2,\alpha}_{\mathrm{par}}(B_{1/2}(0) \times [-1/4, 1/4])} \to 0$, contradicting the negation of~(5). The final limit-flow corollary follows immediately by applying this estimate to $\mathcal{M}_j$ for large $j$ and passing $u_j \to u$ in $C^{2,\alpha/2}_{\mathrm{par}}(B_{\rho/2}(y_0) \times [t_0 - \rho^2/4, t_0 + \rho^2/4])$ via Arzel\`a--Ascoli.
\end{proof}

\begin{lemma}[White's Key Lemma in $\mathbb{R}^9$ and uniform two-sheet separation near $2|P_0|$]\label{lem:two-sheet}
Let $\zeta \in C_c^\infty(B_4(0); [0, 1])$ be a fixed smooth radial cutoff with $\zeta \equiv 1$ on $B_{7/2}(0)$, and define the time-integrated varifold distance $\mathbf{F}(\mathcal{M}_1, \mathcal{M}_2) := \int_{-4}^4 \mathbf{F}_\zeta(\mu_{1, s}, \mu_{2, s})\, ds$ (where $\mathbf{F}_\zeta(V, W) := \sup\{|\int \zeta \phi\, dV - \int \zeta \phi\, dW| : \|\phi\|_{C^1(G_8(\mathbb{R}^9))} \le 1\}$). Then:
\begin{enumerate}
\item \emph{(White's Key Lemma in $\mathbb{R}^9$)} There exists a small universal constant $\eta_0 > 0$ such that if $(\widetilde{\mathcal{M}}, \mathcal{K})$ is any eternal translator blow-up limit in $\mathbb{R}^9 \times \mathbb{R}$ (as in Lemma~\ref{lem:translator-compact}(4)) with Gaussian density at infinity $\Theta_\infty(\widetilde{\mathcal{M}}) \le 2$ and $\inf_{Q \in G(9, 8)} \mathbf{F}(D_{1/R}\widetilde{\mathcal{M}},\, 2|Q|) \le \eta_0$ for every scale $R \ge 1$, then $\widetilde{\mathcal{M}}$ is either a static affine multiplicity-$2$ plane $2|Q|$ ($Q = Q_0 + a$, $Q_0 \in G(9, 8)$, $a \in \mathbb{R}^9$) or two distinct parallel static affine planes $|Q_1| + |Q_2|$.
\item \emph{(Uniform quantitative two-sheet separation and graphical sheeting)} There exist a universal constant $\delta_* > 0$ (depending only on $(\widehat{M}^8, \hat g)$ and $c_0$) and a modulus $\Psi : (0, \delta_*] \to (0, \infty)$ with $\lim_{\delta \downarrow 0} \Psi(\delta) = 0$ such that for every $\delta \in (0, \delta_*]$, if $(\mathcal{M}, \widehat{\Omega}, \widehat{K})$ is any parabolically rescaled translator flow of our fixed product manifold $(\widehat{M}^8 \times \mathbb{R}, \hat g + dz^2)$ (compact base $\widehat{M}^8$, uniform bounded geometry) on $(B_4(0), g_0) \times [-16, 16]$ with rescaling factor $\lambda > \delta^{-1}$ (separated from the moving bottom boundary $\{z = -t/\varepsilon\}$ and $\overline{E_{c_0}} \times \mathbb{R}$, embedded via the aligned rescaled Nash embedding $\iota_\lambda$ with rescaled forcing $\tilde c = c/\lambda < c_0 \delta$, $K_{\mathrm{emb}, 0} = K_{\mathrm{emb}}/\lambda < K_{\mathrm{emb}}\delta$, and $\|g_0 - g_{\mathrm{Euc}}\|_{C^m(B_4(0))} \le C_m \delta^2$ for every $m \ge 1$) and $8$-plane $P_0 = \{x_8 = 0\}$ satisfying
\[
\int_{-16}^{16} \mathbf{F}_\zeta\big(\mathcal{M}(s),\, 2|P_0|\big)\, ds < \delta,
\]
then:
\begin{itemize}
\item for every $s \in [-1, 1]$, $\widehat{\Omega}(s) \cap B_{1/2}(0)$ has no connected components intersecting $B_{3/8}(0)$ other than the strictly disjoint top-cap and bottom-cap components $\Omega^+(s)$ and $\Omega^-(s)$;
\item on $B_{3/8}(0) \times (-1/2, 1/2)$, the space-time regions $\mathcal{O}^\pm := \{(x, s) \in B_{3/8}(0) \times (-1/2, 1/2) : x \in \Omega^\pm(s)\}$ are open and disjoint with $\mathcal{O}^+ \sqcup \mathcal{O}^- = \mathcal{O} \cap (B_{3/8}(0) \times (-1/2, 1/2))$, so their boundaries $\Sigma^\pm(s) := \mathcal{M}(s) \llcorner (\partial \Omega^\pm(s) \cap B_{3/8}(0))$ separately satisfy the exact spatial first variation~\eqref{eq:trans-first-var} and exact time-dependent forced Brakke equality~\eqref{eq:trans-brakke} with zero boundary terms and zero mergers;
\item on $B_{1/4}(0) \times [-1/16, 1/16]$, $\Sigma^-(s) \cap B_{1/4}(0)$ and $\Sigma^+(s) \cap B_{1/4}(0)$ are the restrictions to $B_{1/4}(0)$ of two smooth ordered graphs $x_8 = u^-(x', s) < u^+(x', s)$ defined over the projected disk $P_0 \cap B_{9/32}(0)$ with uniform parabolic $C^{2,\alpha}$ norm $\|u^\pm\|_{C^{2,\alpha}_{\mathrm{par}}((P_0 \cap B_{9/32}(0)) \times [-1/16, 1/16])} := \|u^\pm\|_{C^0} + \|Du^\pm\|_{C^0} + \|D^2 u^\pm\|_{C^0} + [D^2 u^\pm]_{C^{0,\alpha}} + \|\partial_s u^\pm\|_{C^0} + [\partial_s u^\pm]_{C^{0,\alpha}} \le \Psi(\delta)$.
\end{itemize}
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Let $\varepsilon_{\mathrm{Wic}} > 0$ be the dimensional excess threshold in Wickramasekera's Sheeting Theorem~\cite[Theorem~3.3]{Wic14} in $\mathbb{R}^9$, and fix the universal slab half-width $\bar\delta_0 := \min(10^{-7},\, c_{\mathrm{Wic}} \varepsilon_{\mathrm{Wic}}) > 0$ (small enough that any stationary $8$-varifold in $B_8(0)$ with mass $\le 2\omega_8 8^8$ supported in $\{|\langle x, n \rangle| \le \bar\delta_0\}$ satisfies the height-excess hypothesis of~\cite[Theorem~3.3]{Wic14} on $B_2(0)$). We first establish the uniform slab bound: choosing $\eta_0 = \eta_0(\bar\delta_0) > 0$ sufficiently small, for every scale $R \ge 1$ there exists an $8$-plane $Q(R)$ through $0$ such that
\begin{equation}\label{eq:unif-slab}
D_{1/R}\widetilde{K}_s \cap B_8(0) \subset \{x \in B_8(0) : \operatorname{dist}(x, Q(R)) \le \bar\delta_0\} \qquad \forall\, s \ge 0.
\end{equation}
Indeed, $\mathbf{F}(D_{1/(4R)}\widetilde{\mathcal{M}},\, 2|Q(R)|) \le \eta_0$ rescales on $D_{1/R}\widetilde{\mathcal{M}}$ to $\int_{-64}^{64} \mathbf{F}_{\zeta(\cdot/4)}((D_{1/R}\widetilde{\mathcal{M}})(s), 2|Q(R)|)\, ds \le C\eta_0$ (with $\zeta(\cdot/4) \equiv 1$ on $B_{14}(0)$). Directly by the universal ball-deletion bound~\eqref{eq:unif-ball-del} of Lemma~\ref{lem:translator-compact}(3), the approximating translators $D_{1/R}\mathcal{M}_j$ satisfy the uniform scale-invariant local mass-ratio bound $r^{-8}(D_{1/R}\mathcal{M}_j)(s)(B_{2r}(z)) \le M_1 := 2^8 \cdot 20\omega_9$ at every ball $B_{2r}(z) \subset B_{14}(0)$ and every $s \in [-64, 64]$ for all large $j$ (without transferring bounds from the limit). Fix an inner smooth radial cutoff $\chi_0 \in C_c^\infty(B_8(0); [0, 1])$ equal to $1$ on $B_{7.8}(0)$ (noting $2(7.8/8)^8 > 1.6$). Covering $\overline{B_8(0)} \setminus \{\operatorname{dist}(\cdot, Q(R)) < \bar\delta_0\}$ by finitely many balls $B_{\bar\delta_0/18}(z_\ell)$ (whose enlarged balls $B_{\bar\delta_0/2}(z_\ell) \subset B_{12}(0) \setminus \{\operatorname{dist}(\cdot, Q(R)) < \bar\delta_0/2\}$), Chebyshev selects a time $s_1 \in (-2, -1)$ at which $\mathbf{F}_{\zeta(\cdot/4)}((D_{1/R}\widetilde{\mathcal{M}})(s_1), 2|Q(R)|) \le C\eta_0$ (so testing against $\chi_0$ gives $(D_{1/R}\widetilde{\mathcal{M}})(s_1)(B_8(0)) \ge \int \chi_0\, d(D_{1/R}\widetilde{\mathcal{M}})(s_1) \ge 2\omega_8(7.8)^8 - C'\eta_0 > 1.5\,\omega_8 8^8$) and a preceding time $s_* \in (s_1 - (\bar\delta_0/2)^2/56,\, s_1 - (\bar\delta_0/2)^2/96)$ at which $(D_{1/R}\widetilde{\mathcal{M}})(s_*)(B_{\bar\delta_0/2}(z_\ell)) \le C(\bar\delta_0)\eta_0 < \eta_{\mathrm{cl}}(8, 2 M_1)(\frac{15}{32}\bar\delta_0)^8$ for all $\ell$ (choosing $\eta_0 = \eta_0(\bar\delta_0) > 0$ small enough). By the quantitative clearing-out transfer Lemma~\ref{lem:translator-compact}(4)(J2) (applied to the approximating translators $D_{1/R}\widehat{\Omega}_j$ on each $B_{\bar\delta_0/2}(z_\ell)$), $\partial(D_{1/R}\widehat{K}_j(s_1))$ and $\partial(D_{1/R}\widetilde{K}_{s_1})$ are cleared from $B_8(0) \setminus \{\operatorname{dist}(\cdot, Q(R)) \le \bar\delta_0\}$, so by connectedness of the open caps $B_8^\pm := B_8(0) \cap \{\pm \langle x, n_{Q(R)} \rangle > \bar\delta_0\}$, for each large $j$ each cap $B_8^\pm$ lies wholly inside $D_{1/R}\widehat{\Omega}_j(s_1)$ or wholly inside $D_{1/R}\widehat{K}_j(s_1)$ (and likewise in the limit $D_{1/R}\widetilde{\Omega}_{s_1}$ or $D_{1/R}\widetilde{K}_{s_1}$). If one or both caps lay in $D_{1/R}\widetilde{K}_{s_1}$ (hence in $D_{1/R}\widehat{K}_j(s_1)$ along a subsequence), unweighted inward minimality at $s_1$ (Lemma~\ref{lem:translator-compact}(3), deleting $D_{1/R}\widehat{\Omega}_j(s_1) \cap \{\operatorname{dist}(\cdot, Q(R)) \le \bar\delta_0\} \cap B_8(0)$, which creates zero new boundary on any cap contained in $D_{1/R}\widehat{K}_j(s_1)$) would bound $(D_{1/R}\widetilde{\mathcal{M}})(s_1)(B_8(0)) \le (1 + C\bar\delta_0)\omega_8 8^8$, contradicting $(D_{1/R}\widetilde{\mathcal{M}})(s_1)(B_8(0)) > 1.5\,\omega_8 8^8$ at the same time slice $s_1$. Hence $D_{1/R}\widetilde{K}_{s_1} \cap B_8(0) \subset \{\operatorname{dist}(\cdot, Q(R)) \le \bar\delta_0\}$, and monotonicity $\widetilde{K}_s \subset \widetilde{K}_{s_1}$ for all $s \ge s_1$ (in particular all $s \ge 0$) gives~\eqref{eq:unif-slab}.

We first record the elementary \emph{density-one eternal plane rigidity}: if $\mathcal{N}$ is any eternal unforced integral Brakke flow in $\mathbb{R}^9 \times \mathbb{R}$ with $\Theta_\infty(\mathcal{N}) \le 1$ that does not vanish at any finite time, then $\mathcal{N} \equiv 1|P|$ for a static $8$-plane $P \subset \mathbb{R}^9$. Indeed, for any arbitrarily large $t_1 \to +\infty$, pick $(y_1, t_1) \in \mathrm{spt}(\mathcal{N})$; Huisken monotonicity and its equality-case rigidity (Lemma~\ref{lem:translator-compact}(1a)) give $1 \le \Theta(\mathcal{N}, (y_1, t_1), 0^+) \le \Theta(\mathcal{N}, (y_1, t_1), \tau) \le \Theta_\infty(\mathcal{N}) \le 1$ for all $\tau > 0$, forcing exact all-time backward self-similarity $\mathcal{N}_{t_1 - \lambda^2} = (T_{y_1} \circ D_\lambda)_\# \Sigma$ for every $\lambda > 0$, where $\Sigma$ is an integral $8$-varifold shrinker. Picking any point $x_0 \in \mathrm{spt}(\Sigma)$ with density $\ge 1$ (so $(y_1 + x_0, t_1 - 1) \in \mathrm{spt}(\mathcal{N})$), equality-case rigidity centered at $(y_1 + x_0, t_1 - 1)$ likewise forces exact backward self-similarity about $(y_1 + x_0, t_1 - 1)$ on $(-\infty, t_1 - 1)$. Consequently, for a.e.\ $\tau > 0$, both shrinker equations hold $\mathcal{N}_{t_1 - 1 - \tau}$-a.e.; pulling back via $z = y_1 + \sqrt{1 + \tau}\, x$ to the common rectifiable slice $\Sigma$ yields $\vec{H}_\Sigma(x) = -\frac{1}{2} x^\perp$ and $-\frac{x^\perp}{2\sqrt{1 + \tau}} = -\frac{(\sqrt{1 + \tau}\, x - x_0)^\perp}{2\tau}$, whence $x^\perp = \sqrt{1 + \tau}\, x_0^\perp$ for $\Sigma$-a.e.\ $x$ and a.e.\ $\tau > 0$. Evaluating at two distinct good values $0 < \tau_a < \tau_b$ yields $(\sqrt{1 + \tau_b} - \sqrt{1 + \tau_a}) x_0^\perp = 0$ and hence $x_0^\perp = 0$ and $x^\perp = 0$ for $\Sigma$-a.e.\ $x$, so $\vec{H}_\Sigma = 0$ $\Sigma$-a.e.\ and $\Sigma$ is a stationary integral $8$-cone with $\Theta^8(\Sigma, 0) = 1$, i.e., a flat multiplicity-$1$ plane $1|P|$ by Allard monotonicity. Letting $t_1 \to +\infty$ yields $\mathcal{N} \equiv 1|P|$ on $\mathbb{R}^9 \times \mathbb{R}$.

Now consider the two cases for $\widetilde{K}_\infty := \bigcap_{s \in \mathbb{R}} \widetilde{K}_s$:
\begin{itemize}
\item \emph{Case (a) ($\widetilde{K}_\infty \neq \emptyset$):} By~\eqref{eq:unif-slab}, $\widetilde{K}_\infty \neq \mathbb{R}^9$, so pick $y_0 \in \partial \widetilde{K}_\infty$. On each approximating rescaled translator flow $\mathcal{M}_j$ with rescaled regularization parameter $\tilde\varepsilon_j := \lambda_j \varepsilon_j$ (so $H_j^{\mathrm{out}} - c_j = v_j / \tilde\varepsilon_j \ge 0$), coarea gives for every ball $B_R(y_0)$ and $0 \le a < b$:
\[
\int_a^b \int_{B_R(y_0)} (H_j^{\mathrm{out}} - c_j)\, d\mathcal{M}_j(s)\, ds = \mathrm{Vol}_{g_j}\big(\widehat{\Omega}_j(b) \cap B_R(y_0)\big) - \mathrm{Vol}_{g_j}\big(\widehat{\Omega}_j(a) \cap B_R(y_0)\big) \le \mathrm{Vol}_{g_j}(B_R(y_0)).
\]
Passing to the limit ($c_j \to 0$) via lower semicontinuity of total variation gives $\int_0^\infty \int_{B_R(y_0)} |\vec{H}|\, d\widetilde{\mu}_s\, ds \le \mathrm{Vol}(B_R(y_0)) < \infty$ for every $R > 0$. Choose $\tau_i \to +\infty$ with $\int_{\tau_i - 1}^{\tau_i + 1} \int_{B_i(y_0)} |\vec{H}|\, d\widetilde{\mu}_s\, ds \to 0$. Applying the compactness argument of Lemma~\ref{lem:translator-compact}(4) first to the shifted \emph{limiting} flows $\widetilde{\mathcal{M}}(\tau_i + \cdot)$ yields (along a subsequence) a limit unforced integral Brakke flow $\widehat{\mathcal{M}}$ on $\mathbb{R}^9 \times (-1, 1)$ with $L^1$-in-time varifold convergence $\widetilde{\mathcal{M}}(\tau_i + s) \rightharpoonup \widehat{\mathcal{M}}(s)$ on $(-1, 1)$. For every $Z \in C_c^\infty(\mathbb{R}^9; \mathbb{R}^9)$ and $\chi \in C_c^\infty((-1, 1))$, passing the spatial first variation via $L^1$-in-time varifold convergence of the shifted limiting flow gives
\[
\begin{aligned}
\left|\int_{-1}^1 \chi(s)\,\delta\widehat{\mathcal{M}}(s)(Z)\, ds\right| &= \lim_{i \to \infty}\left|\int_{-1}^1 \chi(s)\,\delta\widetilde{\mathcal{M}}(\tau_i + s)(Z)\, ds\right| \\
&\le \|\chi\|_\infty \|Z\|_\infty \lim_{i \to \infty}\int_{\tau_i - 1}^{\tau_i + 1}\int_{\mathrm{supp}(Z)} |\vec{H}|\, d\widetilde{\mu}_s\, ds = 0,
\end{aligned}
\]
so $\widehat{\mathcal{M}}(s)$ is stationary ($\vec{H}(\widehat{\mathcal{M}}(s)) \equiv 0$) for a.e.\ $s \in (-1, 1)$. By Lemma~\ref{lem:translator-compact}(4)(J4), we now represent $(\widehat{\mathcal{M}}, \widehat{\mathcal{K}})$ as a direct diagonal limit of shifted approximating translators $\mathcal{M}_{j_i}(\tau_i + \cdot) \rightharpoonup \widehat{\mathcal{M}}$ on $\mathbb{R}^9 \times (-1, 1)$. Pick radii $R_i \uparrow \infty$ growing slowly enough that $B_{2 R_i}(y_0) \Subset U_{j_i}$, $\|g_{j_i} - g_{\mathrm{Euc}}\|_{C^1(B_{2 R_i}(y_0))} \le \frac{1}{10}$, and $40\omega_9 c_{j_i} R_i^8 \le 1$ (so by~\eqref{eq:unif-ball-del} and the coarea bound, $\int_{-1}^1 \int_{B_R(y_0)} |\vec{H}_{j_i}(\tau_i + s)|\, d\mathcal{M}_{j_i}(\tau_i + s)\, ds \le \mathrm{Vol}_{g_{j_i}}(B_R(y_0)) + 40\omega_9 c_{j_i} R^8 \le 2(1 + \mathrm{Vol}(B_R(y_0)))$ for every $1 \le R \le R_i$), and consider the single positive summable weighted integral
\[
G_i(s) := \sum_{R=1}^{R_i} 2^{-R}\big(1 + \mathrm{Vol}(B_R(y_0))\big)^{-1} \int_{B_R(y_0)} |\vec{H}_{j_i}(\tau_i + s)|\, d\mathcal{M}_{j_i}(\tau_i + s),
\]
which satisfies $\int_{-1}^1 G_i(s)\, ds \le \sum_{R=1}^{R_i} 2 \cdot 2^{-R} \le 2$ uniformly in $i$. Applying Fatou's lemma to the single sequence $\{G_i\}$ yields a time $s_0 \in (-1/2, 1/2)$ with $\delta\widehat{\mathcal{M}}(s_0) = 0$ and $\liminf_{i \to \infty} G_i(s_0) < \infty$, hence a \emph{single} subsequence $i_k \to \infty$ along which $\sup_{k : R_{i_k} \ge R} \int_{B_R(y_0)} |\vec{H}_{j_{i_k}}(\tau_{i_k} + s_0)|\, d\mathcal{M}_{j_{i_k}}(\tau_{i_k} + s_0) < \infty$ simultaneously for \emph{every} $R \in \mathbb{Z}_{\ge 1}$. Fix such a time $s_0$ and set $\widetilde{V} := \widehat{\mathcal{M}}(s_0)$, which satisfies all hypotheses of Lemma~\ref{lem:translator-compact}(4)(J4).

We verify $y_0 \in \mathrm{spt}\|\widetilde{V}\| \subset \widetilde{K}_\infty$: if $x \notin \widetilde{K}_\infty$, then $x \in \widetilde{\Omega}_{s'}$ for some $s'$, so $B_\rho(x) \subset \widetilde{\Omega}_s$ for all $s \ge s'$, whence $\widetilde{\mu}_s(B_\rho(x)) = 0$ for $s \ge s'$ by~(J1) and thus $\widetilde{V}(B_\rho(x)) = 0$; conversely, if $\widetilde{V}(B_r(y_0)) = 0$, then on the smaller closed ball $\overline{B_{r/2}(y_0)} \subset B_r(y_0)$, upper semicontinuity of Radon measures on compact sets gives $\widetilde{\mu}_{\tau_i + s_0}(B_{r/2}(y_0)) \le \widetilde{\mu}_{\tau_i + s_0}(\overline{B_{r/2}(y_0)}) \to 0$, so~(J2) applied directly to the \emph{original} approximating translator sequence $(\mathcal{M}_j, \widehat{\Omega}_j, \widehat{K}_j) \to (\widetilde{\mathcal{M}}, \mathcal{K})$ at radius $r/2$ and each fixed sufficiently large time $\tau_i + s_0$ yields either $B_{r/18}(y_0) \subset \widetilde{\Omega}_{\tau_i + s_0 + r^2/256}$ or $B_{r/18}(y_0) \subset \widetilde{K}_{\tau_i + s_0 + r^2/256}$ (since $(r/2)^2/96 < r^2/256 < (r/2)^2/56$); since $y_0 \in \widetilde{K}_\infty \subset \widetilde{K}_{\tau_i + s_0 + r^2/256}$, this forces $B_{r/18}(y_0) \subset \widetilde{K}_{\tau_i + s_0 + r^2/256}$ for all large $i$, hence $B_{r/18}(y_0) \subset \bigcap_i \widetilde{K}_{\tau_i + s_0 + r^2/256} = \widetilde{K}_\infty$, contradicting $y_0 \in \partial \widetilde{K}_\infty$.

Let $V_\infty = \lim_{m \to \infty} R_m^{-1}\widetilde{V}$ ($R_m \to \infty$) be any tangent cone at infinity of $\widetilde{V}$, with $Q(R_m) \to Q_\infty$. Applying Fatou's lemma to $\Theta(\widetilde{\mathcal{M}}, (0, \tau_i + s_0 + R^2), R^2) \le \Theta_\infty(\widetilde{\mathcal{M}}) \le 2$ as $i \to \infty$, rescaling by $R_m^{-1}$, and letting $m \to \infty$ gives $\Theta_\infty(\widetilde{V}) = \Theta^8(\|V_\infty\|, 0) \le 2$. By~\eqref{eq:unif-slab} and $\mathrm{spt}\|\widetilde{V}\| \subset \widetilde{K}_\infty \subset \widetilde{K}_0$, $\mathrm{spt}\|V_\infty\| \cap B_8(0) \subset \{\operatorname{dist}(\cdot, Q_\infty) \le \bar\delta_0\}$. Because $\widetilde{V}$ is globally stable on $\mathrm{Reg}(\widetilde{V})$ with no classical singularities by Lemma~\ref{lem:translator-compact}(4)(J4), every rescaling $R_m^{-1}\widetilde{V}$ inherits the exact same stability and structural properties, so by Wickramasekera compactness~\cite[Theorem~3.1]{Wic14} and Sheeting~\cite[Theorem~3.3]{Wic14} (with $\bar\delta_0 \le c_{\mathrm{Wic}}\varepsilon_{\mathrm{Wic}}$), $V_\infty \llcorner B_2(0)$ consists of $m \in \{1, 2\}$ $C^{1,\beta}$ minimal graphs over $Q_\infty$; being a cone, $V_\infty = m|Q'|$ for an $8$-plane $Q' \in G(9, 8)$. If $m = 1$, then $\Theta_\infty(\widetilde{V}) = 1$, so Euclidean stationary monotonicity centered at $y_0 \in \mathrm{spt}\|\widetilde{V}\|$ gives $1 \le \Theta^8(\|\widetilde{V}\|, y_0) \le \Theta_\infty(\widetilde{V}) = 1$, forcing equality at every radius and hence $\widetilde{V} = 1|Q_1|$ for an affine hyperplane $Q_1 = y_0 + Q'$. Applying the stationary-slice phase-jump conclusion of Lemma~\ref{lem:translator-compact}(4)(J4) (Lemma~\ref{lem:inward-compact}(1)) directly to $\widetilde{V} = 1|Q_1|$ forces the shifted limiting phase $\Omega_{s_0}$ to take opposite constant values ($1$ on one half-space, $0$ on the other) across $Q_1$; however, choosing $R \ge 1$ large enough that $|y_0| < R$,~\eqref{eq:unif-slab} and phase monotonicity ($\widetilde{\Omega}_0 \subset \widetilde{\Omega}_{\tau_{i_k} + s_0}$) place both remote outer caps $B_{4R}(0) \cap \{\pm (x - y_0)\cdot n_{Q_1} > 3\bar\delta_0 R\}$ inside $\widetilde{\Omega}_{\tau_{i_k} + s_0}$ (where $\mathbf{1}_{\Omega_{s_0}} \equiv 1$ a.e.), a contradiction. Hence $m = 2$, so $V_\infty = 2|Q'|$, and applying Wickramasekera's Sheeting Theorem~\cite[Theorem~3.3]{Wic14} directly to $R_m^{-1}\widetilde{V} \rightharpoonup 2|Q'|$ (as in Lemma~\ref{lem:translator-compact}(4)(J4)) yields that $\widetilde{V}$ is either $|Q_1| + |Q_2|$ ($Q_1 \parallel Q_2$, $Q_1 \neq Q_2$) or $2|Q_1|$.
\begin{itemize}
\item \emph{Subcase (a1): $\widetilde{V} = |Q_1| + |Q_2|$ with $d := \operatorname{dist}(Q_1, Q_2) > 0$.} By Lemma~\ref{lem:inward-compact}(1) applied to the diagonal shifted subsequence $\widehat{\Omega}_{j_{i_k}}(\tau_{i_k} + s_0) \to \Omega_{s_0}$ from~(J4), $\mathbf{1}_{\Omega_{s_0}}$ jumps across both $Q_1$ and $Q_2$; as $\widetilde{K}_\infty$ lies in a narrow slab at infinity (while $\widetilde{\Omega}_0 \subset \widetilde{\Omega}_{\tau_{i_k} + s_0}$ contains both outer caps), $\mathbf{1}_{\Omega_{s_0}} = 0$ a.e.\ on the open slab $S_{12}$ between $Q_1$ and $Q_2$. Fix any ball $B_\rho(x) \Subset S_{12}$ and any finite time $s \in \mathbb{R}$. Because $\{\mathcal{M}_{j_{i_k}}\}$ is a subsequence of the original approximating translators $\mathcal{M}_j \rightharpoonup \widetilde{\mathcal{M}}$ and $\tau_{i_k} + s_0 > s$ for all large $k$, time monotonicity of the \emph{same} translator $\widehat{\Omega}_{j_{i_k}}(s) \subset \widehat{\Omega}_{j_{i_k}}(\tau_{i_k} + s_0)$ gives directly
\[
\mathrm{Vol}_{g_{j_{i_k}}}\!\big(\widehat{\Omega}_{j_{i_k}}(s) \cap B_\rho(x)\big) \le \mathrm{Vol}_{g_{j_{i_k}}}\!\big(\widehat{\Omega}_{j_{i_k}}(\tau_{i_k} + s_0) \cap B_\rho(x)\big) \xrightarrow{k \to \infty} 0.
\]
By Fubini/coarea on $(\rho/2, \rho)$, select $r_k \in (\rho/2, \rho)$ with $\mathcal{H}^8_{g_{j_{i_k}}}(\widehat{\Omega}_{j_{i_k}}(s) \cap \partial B_{r_k}(x)) \to 0$; unweighted inward $\mathcal{F}_{c_{j_{i_k}}}$-minimality deletion on $B_{r_k}(x)$ (Lemma~\ref{lem:translator-compact}(3)) then yields $\mathcal{M}_{j_{i_k}}(s)(B_{\rho/2}(x)) \to 0$, hence $\widetilde{\mu}_s(B_{\rho/2}(x)) = 0$ for every $s \in \mathbb{R}$, so $\mathrm{spt}(\widetilde{\mathcal{M}}) \cap (S_{12} \times \mathbb{R}) = \emptyset$. Thus the midplane $Q_{\mathrm{mid}} \subset S_{12}$ stays at distance $\ge d/2 > 0$ from $\mathrm{spt}(\widetilde{\mathcal{M}})$, splitting $\widetilde{\mathcal{M}} = \widetilde{\mathcal{M}}^+ + \widetilde{\mathcal{M}}^-$ cleanly into two eternal Brakke flows. Because $\widetilde{\mu}_{\tau_i + s_0} \rightharpoonup |Q_1| + |Q_2|$ with $Q_1, Q_2$ on opposite sides of $Q_{\mathrm{mid}}$ as $\tau_i \to +\infty$, neither $\widetilde{\mathcal{M}}^+$ nor $\widetilde{\mathcal{M}}^-$ vanishes at any finite time, so $\Theta_\infty^\pm \ge 1$ and $\Theta_\infty^+ + \Theta_\infty^- \le 2$ force $\Theta_\infty^\pm = 1$; density-one eternal plane rigidity therefore forces $\widetilde{\mathcal{M}} \equiv |Q_1| + |Q_2|$.
\item \emph{Subcase (a2): $\widetilde{V} = 2|Q_1|$.} Since $Q_1 = \mathrm{spt}\|\widetilde{V}\| \subset \widetilde{K}_\infty \subset \widetilde{K}_s$ for all $s \in \mathbb{R}$, if $\mathrm{spt}(\widetilde{\mathcal{M}}) \cap (Q_1 \times \mathbb{R}) = \emptyset$, then $\widetilde{\mathcal{M}} = \widetilde{\mathcal{M}}^+ + \widetilde{\mathcal{M}}^-$ splits across $Q_1$ with zero boundary terms. Moreover, choosing $R \ge 1$ large enough that $\operatorname{dist}(0, Q_1) < R$ and picking $x_1 \in Q_1 \cap B_R(0)$, since $Q_1 \subset \widetilde{K}_0$,~\eqref{eq:unif-slab} at scale $R$ places $B_{4R}(0) \cap \{\pm(x - x_1)\cdot n_{Q_1} > 3\bar\delta_0 R\} \subset \widetilde{\Omega}_s$ for every $s \ge 0$, while $(x_1, s) \notin \mathrm{spt}(\widetilde{\mathcal{M}}) \supset \partial \mathcal{K}$ (by~(J2)) places $(x_1, s) \in \mathrm{int}(\mathcal{K})$; hence the normal segments from $x_1$ into both half-spaces $\{\pm(x - x_1)\cdot n_{Q_1} > 0\}$ meet $\partial \widetilde{K}_s \cap \{\pm(x - x_1)\cdot n_{Q_1} > 0\} \subset \mathrm{spt}(\widetilde{\mathcal{M}}^\pm)$ at every $s \ge 0$, so neither $\widetilde{\mathcal{M}}^+$ nor $\widetilde{\mathcal{M}}^-$ vanishes in finite time. Thus $\Theta_\infty^\pm = 1$, so density-one eternal plane rigidity forces $\widetilde{\mathcal{M}}^\pm$ to be static planes $|Q_1^\pm|$, and $\widetilde{\mu}_{\tau_i + s_0} \rightharpoonup 2|Q_1|$ forces $Q_1^+ = Q_1^- = Q_1$, contradicting $\mathrm{spt}(\widetilde{\mathcal{M}}) \cap (Q_1 \times \mathbb{R}) = \emptyset$. Assume $\mathrm{spt}(\widetilde{\mathcal{M}}) \cap (Q_1 \times \mathbb{R}) \neq \emptyset$, and choose coordinates with $Q_1 = \{x_8 = 0\}$.

We first prove the \emph{low-density splitting claim}: if $(y_0, t_0) \in \mathrm{spt}(\widetilde{\mathcal{M}}) \cap (Q_1 \times \mathbb{R})$ satisfies $\Theta(\widetilde{\mathcal{M}}, (y_0, t_0), 0^+) < 2$, then $\widetilde{\mu}_s = |Q_1| + \widetilde{\nu}_s$ on $(-\infty, t_0]$, where $\widetilde{\nu}$ is a Brakke flow strictly disjoint from $Q_1 \times (-\infty, t_0]$. Indeed:
\begin{enumerate}
\item[(i)] Let $(\widehat{\mathcal{M}}, \widehat{\mathcal{K}})$ be any parabolic tangent flow of $(\widetilde{\mathcal{M}}, \mathcal{K})$ at $(y_0, t_0)$ (a direct translator limit by~(J4)), with shrinker slice $\widehat{\Sigma} := \widehat{\mu}_{-1}$ satisfying $\Theta(\widehat{\Sigma}) = \Theta(\widetilde{\mathcal{M}}, (y_0, t_0), 0^+) \in [1, 2)$ and $Q_1 \times (-\infty, 0) \subset \widehat{\mathcal{K}}$ (inherited from $Q_1 \times \mathbb{R} \subset \mathcal{K}$ since $y_0 \in Q_1$, giving in particular $Q_1 \subset \widehat{K}_{-1}$). If $\mathrm{spt}(\widehat{\Sigma}) \cap Q_1 = \emptyset$, then $\widehat{\Sigma} = \widehat{\Sigma}^+ + \widehat{\Sigma}^-$ splits into two disjoint shrinkers in $\{x_8 > 0\}$ and $\{x_8 < 0\}$; testing the shrinker first variation of $\widehat{\Sigma}^\pm$ against $e_8$ gives $0 = -\frac{1}{2}\int_{\widehat{\Sigma}^\pm} x_8 e^{-|x|^2/4}\, d\mathcal{H}^8$, impossible unless $\widehat{\Sigma}^\pm = 0$. Hence there exists $x_0 \in \mathrm{spt}(\widehat{\Sigma}) \cap Q_1$.
\item[(ii)] Let $\widehat{C}$ be any spatial tangent cone of $\widehat{\Sigma}$ at $x_0 \in Q_1$. Because $\widehat{\mu}_{-1 - r^2} = \sqrt{1 + r^2}\,\widehat{\Sigma}$, parabolic rescaling around $(x_0, -1)$ shifts $x_0$ by $O(r) \to 0$, so the parabolic tangent flow of $\widehat{\mathcal{M}}$ at $(x_0, -1)$ is the static flow of $\widehat{C}$, giving $\Theta^8(\|\widehat{C}\|, 0) = \Theta(\widehat{\mathcal{M}}, (x_0, -1), 0^+) \le \Theta(\widehat{\Sigma}) < 2$. By the same coarea + Fatou selection on $(-1, 1)$, Lemma~\ref{lem:translator-compact}(4)(J4) applies to $\widehat{C}$, giving $\dim_{\mathcal{H}}(\mathrm{Sing}(\widehat{C})) \le 1 < 7$, hence $\mathcal{H}^7(\mathrm{Sing}(\widehat{C})) = 0$. If $\mathrm{spt}\|\widehat{C}\| \cap Q_1 \subset \mathrm{Sing}(\widehat{C})$, covering $\mathrm{spt}(X) \cap \mathrm{spt}\|\widehat{C}\| \cap Q_1$ by balls $\{B_{r_\ell}\}$ with $\sum r_\ell^7 < \eta \to 0$ and multiplying $X$ by cutoffs shows that $\widehat{C}_\pm := \widehat{C} \llcorner \{\pm x_8 > 0\}$ are stationary integral $8$-varifolds in $\mathbb{R}^9$; since $0 \in \mathrm{spt}\|\widehat{C}_+\| \cup \mathrm{spt}\|\widehat{C}_-\|$ and each lies on one side of $Q_1$, White's strong maximum principle~\cite[Theorem~4]{Whi10} forces $Q_1 \subset \mathrm{spt}\|\widehat{C}\|$, contradicting $\mathcal{H}^7(\mathrm{spt}\|\widehat{C}\| \cap Q_1) = 0$. Hence $\mathrm{Reg}(\widehat{C}) \cap Q_1 \neq \emptyset$. At any $y \in \mathrm{Reg}(\widehat{C}) \cap Q_1$, $\Theta(\widehat{C}, y) \le \Theta(\widehat{C}, 0) < 2$, so $y$ has multiplicity~$1$ and the phase $f$ jumps from $1$ to $0$ across $\mathrm{Reg}(\widehat{C})$ near $y$. On the open side of $\mathrm{Reg}(\widehat{C})$ near $y$ where $f \equiv 1$ a.e.\ (disjoint from $\mathrm{spt}\|\widehat{C}\|$), the zero-mass compatibility dichotomy~(J2) places that entire side inside $\mathbb{R}^9 \setminus \widehat{K}_{\widehat{C}}$; since $Q_1 \subset \widehat{K}_{\widehat{C}}$, $\mathrm{Reg}(\widehat{C})$ cannot cross into that side and thus lies locally on one side of $Q_1$ near $y$, so the classical Hopf maximum principle gives $\widehat{C} = 1|Q_1|$ near $y$. Moreover, the coincidence set $C_0 := \{z \in Q_1 \setminus \mathrm{Sing}(\widehat{C}) : \widehat{C} = 1|Q_1| \text{ near } z\}$ is nonempty, open, and closed in $Q_1 \setminus \mathrm{Sing}(\widehat{C})$ (at any limit point in $Q_1 \setminus \mathrm{Sing}(\widehat{C})$, the same multiplicity-$1$ phase-jump and Hopf argument applies); because $\dim_{\mathcal{H}}(\mathrm{Sing}(\widehat{C})) \le 1$ while $\dim(Q_1) = 8$, $Q_1 \setminus \mathrm{Sing}(\widehat{C})$ is connected, whence $C_0 = Q_1 \setminus \mathrm{Sing}(\widehat{C})$ and taking closures yields $Q_1 \subset \mathrm{spt}\|\widehat{C}\|$. Since $\Theta(\widehat{C} - |Q_1|, 0) = \Theta(\widehat{C}, 0) - 1 < 1$, we get $\widehat{C} = 1|Q_1|$.
\item[(iii)] By Allard regularity~\cite{All72}, there exists $\rho > 0$ such that $\widehat{\Sigma} \cap B_\rho(x_0)$ is a smooth multiplicity-$1$ shrinker graph $x_8 = u(x')$ over $Q_1 \cap B_\rho(x_0)$ ($|u| < \rho/4$). We prove that $u$ does not change sign (local one-sidedness relative to $Q_1$). By backward self-similarity $\widehat{\mu}_s = \sqrt{-s}\,\widehat{\Sigma}$, for sufficiently small $\delta > 0$, $\mathrm{spt}(\widehat{\mathcal{M}}) \cap Q_*$ on $Q_* := B_{\rho/2}(x_0) \times (-1 - \delta, -1 + \delta)$ is the smooth embedded multiplicity-$1$ space-time hypersurface $\{x_8 = \sqrt{-s}\, u(x'/\sqrt{-s})\}$, dividing $Q_* \setminus \mathrm{spt}(\widehat{\mathcal{M}})$ into two connected open space-time regions $Q_*^+ := \{x_8 > \sqrt{-s}\, u(x'/\sqrt{-s})\}$ and $Q_*^- := \{x_8 < \sqrt{-s}\, u(x'/\sqrt{-s})\}$. By the zero-mass compatibility dichotomy~(J2), on each connected side $Q_*^\pm$ either ($Q_*^\pm \subset (\mathbb{R}^9 \times (-\infty, 0)) \setminus \widehat{\mathcal{K}}$ and $f \equiv 1$ a.e.) or ($Q_*^\pm \subset \widehat{\mathcal{K}}$ and $f \equiv 0$ a.e.). By the space-time $L^2$ curvature bound on $B_\rho(x_0) \times (-1 - \delta, -1 + \delta)$ and Fatou's lemma along the approximating translator sequence $\mathcal{M}_j \rightharpoonup \widehat{\mathcal{M}}$ (from~(J4)), select a time $s_1 \in (-1 - \delta, -1 + \delta)$ and a subsequence $\{j_k\}$ with $\sup_k \int_{B_\rho(x_0)} |\vec{H}_{j_k}(s_1)|\, d\mathcal{M}_{j_k}(s_1) < \infty$. As in~(J4), choosing a bounded Euclidean open neighborhood $U_{\mathrm{Euc}} \subset \mathbb{R}^{N+1}$ of $\overline{B_{\rho/2}(x_0)} \times \{0\}$ whose intersection with $\iota_{\lambda_{j_k}}(U_{j_k})$ lies strictly inside $\iota_{\lambda_{j_k}}(B_\rho(x_0))$ for all large $k$ (so zero artificial boundary enters $U_{\mathrm{Euc}}$ and the curvature bound on $B_\rho(x_0)$ uniformly controls the Euclidean first variation on all of $U_{\mathrm{Euc}}$), passing to a further subsequence gives genuine varifold convergence $\mathcal{M}_{j_k}(s_1) \rightharpoonup \widehat{\mu}_{s_1}$ in $U_{\mathrm{Euc}}$ and $L^1(B_{\rho/2}(x_0))$ phase convergence $\mathbf{1}_{\widehat{\Omega}_{j_k}(s_1)} \to \hat f(\cdot, s_1)$ (which coincides with $f(\cdot, s_1)$ on $Q_*^\pm(s_1)$ by~(J2)). Neither $(0, 0)$ (excluded by unweighted inward deletion on $B_{\rho/2}(x_0)$) nor $(1, 1)$ (excluded by White's mod-$2$ flat-chain theorem~\cite[Theorem~1.1]{Whi09} applied locally inside a small Euclidean ball $B_{\rho'}^{\mathbb{R}^{N+1}}((x_0, 0)) \Subset U_{\mathrm{Euc}}$, since $\Theta^8(\widehat{\mu}_{s_1}) = 1$ is odd) can occur on $(Q_*^+, Q_*^-)$. Thus $f$ jumps across the graph: say $f \equiv 1$ on $Q_*^+$, whence $Q_*^+ \subset (\mathbb{R}^9 \times (-\infty, 0)) \setminus \widehat{\mathcal{K}}$. Since $Q_1 \times (-\infty, 0) \subset \widehat{\mathcal{K}}$, no point $(x', 0, -1)$ of $(Q_1 \cap B_{\rho/2}(x_0)) \times \{-1\}$ can lie in $Q_*^+$, forcing $u(x') \ge 0$ on $Q_1 \cap B_{\rho/2}(x_0)$. The elliptic Hopf strong maximum principle now forces $u \equiv 0$, i.e., $\widehat{\Sigma} = 1|Q_1|$ near $x_0$. (\emph{Local plane-coincidence property:} note that Step~(ii) and the preceding Allard--Hopf argument in~(iii) up to the conclusion $\widehat{\Sigma} = 1|Q_1|$ near $x_0$ use only backward self-similarity of the measure flow $\widehat{\mathcal{M}}$ on $(-\infty, 0)$, the space-time closed-phase inclusion $Q_1 \times (-\infty, 0) \subset \widehat{\mathcal{K}}$ inherited directly from $Q_1 \times \mathbb{R} \subset \mathcal{K}$ before taking the parabolic tangent or translation, and the \emph{local} density bound $\Theta^8(\widehat{\Sigma}, x_0) = \Theta(\widehat{\mathcal{M}}, (x_0, -1), 0^+) < 2$, without assuming self-similarity of $\widehat{\mathcal{K}}$ or requiring $\Theta(\widehat{\Sigma}) < 2$ globally; the global bound $\Theta(\widehat{\Sigma}) < 2$ is used only in the residual-shrinker exclusion below.) The set $A := \{x \in Q_1 : \widehat{\Sigma} = 1|Q_1| \text{ near } x\}$ is nonempty, open, and closed in $Q_1$ (by the local plane-coincidence property at any $x_* \in \overline{A}$, since $\Theta^8(\widehat{\Sigma}, x_*) \le \Theta(\widehat{\Sigma}) < 2$), so $A = Q_1$. If the residual shrinker $\widehat{\Sigma}' := \widehat{\Sigma} - |Q_1|$ were nonzero, its associated backward self-similar integral Brakke flow $\widehat{\mathcal{M}}'_s := \sqrt{-s}\,\widehat{\Sigma}'$ ($s < 0$) would have a regular support point $(z, -1)$ with $\Theta^8(\widehat{\Sigma}', z) \ge 1$, so Huisken monotonicity (Lemma~\ref{lem:translator-compact}(1a)) centered at $(z, -1)$ would give $1 \le \Theta(\widehat{\mathcal{M}}', (z, -1), \tau) \to \Theta_\infty(\widehat{\mathcal{M}}') = \Theta(\widehat{\Sigma}') < 1$, a contradiction; hence $\widehat{\Sigma} = 1|Q_1|$ and $\Theta(\widetilde{\mathcal{M}}, (y_0, t_0), 0^+) = 1$.
\item[(iv)] For any $\rho > 0$, define the spatial recentering map $D_{y_0, \rho}(x) := \frac{x - y_0}{\rho}$ (noting $D_{y_0, \rho}(Q_1) = Q_1$ since $y_0 \in Q_1 = \{x_8 = 0\}$), the parabolically rescaled flow $\mathcal{M}_\rho(\sigma) := (D_{y_0, \rho})_\# \widetilde{\mu}_{t_0 + \rho^2 \sigma}$, the rescaled closed phase $\mathcal{K}_\rho := \{(X, \sigma) : (y_0 + \rho X, t_0 + \rho^2 \sigma) \in \mathcal{K}\}$, and the rescaled phase indicator $f_\rho(X, \sigma) := f(y_0 + \rho X, t_0 + \rho^2 \sigma)$ on $\mathbb{R}^9 \times (-\infty, 0)$. By Huisken monotonicity ($\Theta_\infty(\widetilde{\mathcal{M}}) \le 2$) centered at $(y_0, s + 4\rho^2)$, every time slice satisfies $\widetilde{\mu}_s(B_{9\rho/4}(y_0)) \le C_8' \rho^8$ where $C_8' := 2 e^{81/256}(16\pi)^4$. Fix $\varepsilon \in (0, 1/20)$ small enough that $72 C_8' \varepsilon^2 < \varepsilon_{\mathrm{reg}}$, and set $M := 64/\varepsilon$. Let $\mathcal{E} \subset \mathbb{R}$ be the at-most-countable set of exceptional times where $\mathbf{1}_{\widehat{\Omega}_j(s)} \to f(\cdot, s)$ in $L^1_{\mathrm{loc}}(\mathbb{R}^9)$ fails (from~(J1)), and choose a sequence $\rho_i \downarrow 0$ such that every physical time $t_0 - 2\rho_i^2$ avoids $\mathcal{E}$. Since every parabolic tangent flow of $\widetilde{\mathcal{M}}$ at $(y_0, t_0)$ equals $1|Q_1|$, passing to a subsequence via~(J4) yields joint convergence $(\mathcal{M}_{\rho_i}, \mathcal{K}_{\rho_i}, f_{\rho_i}) \to (1|Q_1|, \mathcal{K}_0, f_0)$ on $\mathbb{R}^9 \times (-\infty, 0)$. By~(J4) and Lemma~\ref{lem:inward-compact}(1) applied to the multiplicity-$1$ static limit $1|Q_1|$, the limiting phase $f_0$ jumps across $Q_1$, and since the two complementary half-spaces $\{X_8 > 0\} \times (-\infty, 0)$ and $\{X_8 < 0\} \times (-\infty, 0)$ are connected and disjoint from $Q_1 \times (-\infty, 0)$, the zero-mass compatibility dichotomy~(J2) shows that $f_0$ is independent of $\sigma < 0$ (say $f_0(\cdot, \sigma) \equiv \mathbf{1}_{\{X_8 > 0\}}$ a.e.\ for all $\sigma < 0$, with $\{X_8 > 0\} \times (-\infty, 0) \subset (\mathbb{R}^9 \times (-\infty, 0)) \setminus \mathcal{K}_0$ and $\{X_8 < 0\} \times (-\infty, 0) \subset \mathcal{K}_0$). By~(J1) applied to the convergent subsequence, $f_{\rho_i}(\cdot, \sigma) \to \mathbf{1}_{\{X_8 > 0\}}$ in $L^1(B_{2M + 6}(0))$ for co-countably many $\sigma \in (-\infty, 0)$. Picking two such good times $\sigma_- \in (-3, -2)$ and $\sigma_+ \in (-2, -1)$, time-monotonicity of $f$ gives $f_{\rho_i}(\cdot, \sigma_-) \le f_{\rho_i}(\cdot, -2) \le f_{\rho_i}(\cdot, \sigma_+)$ a.e.\ on $B_{2M + 6}(0)$, so sandwiching yields exact-slice convergence $f_{\rho_i}(\cdot, -2) \to \mathbf{1}_{\{X_8 > 0\}}$ in $L^1(B_{2M + 6}(0))$ as $i \to \infty$. Set the rescaled clearing-out time $\sigma_* := -2 - (\varepsilon/2)^2/64 = -2 - \varepsilon^2/256$ (so $-2 \in (\sigma_* + (\varepsilon/2)^2/96,\, \sigma_* + (\varepsilon/2)^2/56)$), and cover $B_{2M + 4}(0) \setminus \{|X_8| \le \varepsilon\}$ by finitely many balls $B_{\varepsilon/18}(Z_\ell)$ whose enlarged closed balls $\overline{B_{\varepsilon/2}(Z_\ell)}$ lie in $B_{2M + 6}(0) \setminus \{|X_8| < \varepsilon/2\}$ (disjoint from $Q_1$). By all-time Radon measure convergence $\mathcal{M}_{\rho_i}(\sigma) \rightharpoonup 1|Q_1|$ at $\sigma = -2$ and $\sigma = \sigma_*$, we have $\limsup_{i \to \infty} \mathcal{M}_{\rho_i}(-2)(\overline{B_2(0)}) \le |Q_1|(\overline{B_2(0)}) = \omega_8 2^8 < \frac{3}{2}\omega_8 2^8$ and $\limsup_{i \to \infty} \mathcal{M}_{\rho_i}(\sigma_*)(\overline{B_{\varepsilon/2}(Z_\ell)}) = 0$ for every $\ell$. Fixing one sufficiently large $i$, setting $\rho_0 := \rho_i$, $s_1 := t_0 - 2\rho_0^2 \notin \mathcal{E}$, and $s_* := t_0 + \rho_0^2 \sigma_* = s_1 - (\varepsilon\rho_0/2)^2/64$, and transferring back to physical coordinates gives simultaneously: (a) $\widetilde{\mu}_{s_1}(\overline{B_{2\rho_0}(y_0)}) < \frac{3}{2}\omega_8 (2\rho_0)^8$; (b) $\|f(\cdot, s_1) - \mathbf{1}_{\{x_8 > 0\}}\|_{L^1(B_{(2M + 6)\rho_0}(y_0))}$ is strictly less than half the volume of either cap $B_{(2M + 4)\rho_0}(y_0) \cap \{\pm x_8 > \varepsilon\rho_0\}$; and (c) $\widetilde{\mu}_{s_*}(B_{\varepsilon\rho_0/2}(y_0 + \rho_0 Z_\ell)) < \eta_{\mathrm{cl}}(8, 2 M_1)(\frac{15}{32}\varepsilon\rho_0)^8$ for every $\ell$. Applying quantitative clearing-out~(J2) at the physical time $s_*$ on each physical ball $B_{\varepsilon\rho_0/2}(y_0 + \rho_0 Z_\ell)$ clears $\mathrm{spt}(\widetilde{\mu}_{s_1})$ and $\partial \widehat{\Omega}_j(s_1)$ from $B_{(2M + 4)\rho_0}(y_0) \setminus \{|x_8| \le \varepsilon\rho_0\}$; combining this with $L^1$-convergence $\mathbf{1}_{\widehat{\Omega}_j(s_1)} \to f(\cdot, s_1)$ at the good time $s_1 \notin \mathcal{E}$ and connectedness of the two caps places (for all large $j$ in the approximating translators $(\mathcal{M}_j, \widehat{\Omega}_j, \widehat{K}_j)$)
\[
B_{(2M + 4)\rho_0}(y_0) \cap \{x_8 \ge \varepsilon\rho_0\} \subset \widehat{\Omega}_j(s_1) \qquad \text{and} \qquad B_{(2M + 4)\rho_0}(y_0) \cap \{x_8 \le -\varepsilon\rho_0\} \subset \widehat{K}_j(s_1).
\]
For every $z_0 = (z_0', z_{0,8}) \in B_{5\rho_0/2}(y_0)$ with $|z_{0,8}| \ge 3\varepsilon\rho_0$, set $R := M\rho_0$ and $z_1 := (z_0', \operatorname{sgn}(z_{0,8})(R + 2\varepsilon\rho_0))$; since $y_0 \in Q_1 = \{x_8 = 0\}$ and $\varepsilon < 1/20$, every $x \in B_R(z_1)$ satisfies $|x - y_0| < R + \sqrt{(5\rho_0/2)^2 + (R + 2\varepsilon\rho_0)^2} < (2M + 4)\rho_0$, so $B_R(z_1) \subset B_{(2M + 4)\rho_0}(y_0) \setminus \{|x_8| \le \varepsilon\rho_0\}$ has $\widetilde{\mu}_{s_1}(B_R(z_1)) = 0$. Testing the unforced Brakke inequality for $\widetilde{\mathcal{M}}$ against $\varphi(x, s) := (R^2 - |x - z_1|^2 - 16(s - s_1))_+^4$ (which satisfies $\partial_s \varphi - \operatorname{tr}_S(\nabla^2\varphi) = -48\psi_+^2|(x - z_1)^\top|^2 \le 0$ for every $8$-plane $S$) gives $\widetilde{\mu}_s(B_{\sqrt{R^2 - 16(s - s_1)}}(z_1)) = 0$ for all $s \in [s_1, t_0 + 2\rho_0^2]$. Since $R - \sqrt{R^2 - 64\rho_0^2} \le \frac{64}{M}\rho_0 = \varepsilon\rho_0$, we obtain $\mathrm{spt}(\widetilde{\mu}_s) \cap B_{5\rho_0/2}(y_0) \subset \{|x_8| \le 3\varepsilon\rho_0\}$ for all $s \in [t_0 - 2\rho_0^2, t_0 + 2\rho_0^2]$. Choosing a smooth radial cutoff $\chi \in C_c^\infty(B_{9\rho_0/4}(y_0); [0, 1])$ equal to $1$ on $\overline{B_{2\rho_0}(y_0)}$, Radon measure convergence $\mathcal{M}_j(s) \rightharpoonup \widetilde{\mu}_s$ gives $\lim_{j \to \infty} \int \chi(x)|x_8|^2\, d\mathcal{M}_j(s) = \int \chi(x)|x_8|^2\, d\widetilde{\mu}_s \le 9\varepsilon^2\rho_0^2 \cdot C_8'\rho_0^8$ for every $s \in [t_0 - 2\rho_0^2, t_0 + 2\rho_0^2]$. By the uniform ball-deletion mass bound~\eqref{eq:unif-ball-del} and dominated convergence in $s$, we obtain $\limsup_{j \to \infty} \rho_0^{-12}\int_{s_1}^{s_2}\int_{B_{2\rho_0}(y_0)} |x_8|^2\, d\mathcal{M}_j(s)\, ds \le \lim_{j \to \infty} \rho_0^{-12}\int_{s_1}^{s_2}\int \chi(x)|x_8|^2\, d\mathcal{M}_j(s)\, ds \le 36 C_8'\varepsilon^2 < \frac{1}{2}\varepsilon_{\mathrm{reg}}$, so the approximating translators $\mathcal{M}_j$ directly satisfy~(R1) and~(R2) ($\mathcal{M}_j(s_1)(B_{2\rho_0}(y_0)) \le \mathcal{M}_j(s_1)(\overline{B_{2\rho_0}(y_0)}) < \frac{3}{2}\omega_8(2\rho_0)^8$) on $B_{2\rho_0}(y_0) \times [t_0 - 2\rho_0^2, t_0 + 2\rho_0^2]$ for all sufficiently large $j$. To verify the \emph{end-time mass lower bound}~(R3) at $s_2 := t_0 + 2\rho_0^2$ directly on $\mathcal{M}_j$: on the top side, monotonicity $\widehat{\Omega}_j(s_1) \subset \widehat{\Omega}_j(s_2)$ keeps $B_{2\rho_0}(y_0) \cap \{x_8 \ge 3\varepsilon\rho_0\} \subset \widehat{\Omega}_j(s_2)$ for all large $j$; on the bottom side, for every $z_0' \in Q_1 \cap B_{19\rho_0/20}(y_0)$, the ball $B_R(z_1) \subset \widehat{K}_j(s_1)$ with $z_1 = (z_0', -(R + 2\varepsilon\rho_0))$ evolves as a shrinking-sphere supersolution of the approximating forced MCF (since $g_j \to g_{\mathrm{Euc}}$ and $c_j \to 0$, with $R - \sqrt{R^2 - 65\rho_0^2} < \frac{2}{3}\varepsilon\rho_0 < \varepsilon\rho_0$), keeping $(z_0', -3\varepsilon\rho_0) \in \widehat{K}_j(s_2)$ for all large $j$. Hence at $s_2 = t_0 + 2\rho_0^2$, for $\mathcal{H}^8$-a.e.\ $z_0' \in Q_1 \cap B_{19\rho_0/20}(y_0)$ (by BV slicing, or since $\mathcal{H}^8(\mathrm{Sing}(\partial \widehat{\Omega}_j(s_2))) = 0$), the vertical segment $\{z_0'\} \times [-3\varepsilon\rho_0, 3\varepsilon\rho_0] \subset B_{39\rho_0/40}(y_0) \Subset B_{\rho_0}(y_0)$ joins $\widehat{K}_j(s_2)$ to $\widehat{\Omega}_j(s_2)$ and meets $\partial^* \widehat{\Omega}_j(s_2)$. Orthogonal projection onto $Q_1$ gives $\mathcal{M}_j(s_2)(B_{\rho_0}(y_0)) \ge \mathcal{M}_j(s_2)(B_{39\rho_0/40}(y_0)) \ge (1 - o_j(1))\omega_8(19\rho_0/20)^8 > 0.65\,\omega_8 \rho_0^8 > \frac{1}{2}\omega_8 \rho_0^8$, verifying~(R3) directly on $\mathcal{M}_j$ for all large $j$, while~(R4) holds since $c_j \rho_0 + K_{\mathrm{emb}, j}\rho_0 + \|g_j^{(\rho_0)} - g_{\mathrm{Euc}}\|_{C^4} \to 0$. Thus all four hypotheses~(R1)--(R4) of Lemma~\ref{lem:translator-compact}(5) (with exact~\eqref{eq:trans-first-var}--\eqref{eq:trans-brakke} across the closed interval $[t_0 - 2\rho_0^2, t_0 + 2\rho_0^2]$ inside the full translator domain) hold directly on the approximating translators $\mathcal{M}_j$ for all large $j$, so by the limit-flow corollary of Lemma~\ref{lem:translator-compact}(5), $\widetilde{\mathcal{M}}$ is a single smooth multiplicity-$1$ classical MCF graph $x_8 = u(x', s)$ on $B_{\rho_0/2}(y_0) \times [t_0 - \rho_0^2/4, t_0 + \rho_0^2/4]$ (with $|u| \le 3\varepsilon\rho_0$) touching $Q_1$ at $(y_0, t_0)$. Moreover, $u \ge 0$ (so the graph lies on one side of $Q_1$): the open upper region $W^+ := \{(x', x_8, s) \in B_{\rho_0/2}(y_0) \times (t_0 - \rho_0^2/4, t_0 + \rho_0^2/4) : x_8 > u(x', s)\}$ is connected, disjoint from $\mathrm{spt}(\widetilde{\mathcal{M}})$, and contains the nonempty subset $\{x_8 > 3\varepsilon\rho_0\} \cap B_{\rho_0/2}(y_0) \times (t_0 - \rho_0^2/4, t_0 + \rho_0^2/4)$ on which $f \equiv 1$ a.e.\ (as $B_{2\rho_0}(y_0) \cap \{x_8 \ge 3\varepsilon\rho_0\} \subset \widehat{\Omega}_j(s)$ for all $s \ge s_1$); hence the zero-mass compatibility dichotomy~(J2) places all of $W^+$ inside $(\mathbb{R}^9 \times \mathbb{R}) \setminus \mathcal{K}$, and since $Q_1 = \{x_8 = 0\} \subset \widetilde{K}_\infty \subset \widetilde{K}_s$, no point $(x', 0, s)$ of $Q_1$ can lie in $W^+$, forcing $u(x', s) \ge 0$ everywhere. The classical parabolic Hopf strong maximum principle therefore forces $u \equiv 0$, i.e., $\widetilde{\mathcal{M}} = 1|Q_1|$ on $B_{\rho_0/2}(y_0) \times (t_0 - \rho_0^2/4, t_0]$.

Define $E(s) := \{y \in Q_1 : \widetilde{\mathcal{M}} = 1|Q_1| \text{ on } B_\rho(y) \times (s - \rho^2, s] \text{ for some } \rho > 0\}$. We claim that for every $s \in \mathbb{R}$, $E(s) \neq \emptyset \implies E(s) = Q_1$. Indeed, $E(s)$ is open in $Q_1$; to see it is closed, let $y_k \in E(s) \to y_* \in Q_1$. If $\Theta(\widetilde{\mathcal{M}}, (y_*, s), 0^+) < 2$, then~(i)--(iv) give $y_* \in E(s)$. If instead $\Theta(\widetilde{\mathcal{M}}, (y_*, s), 0^+) = 2 = \Theta_\infty(\widetilde{\mathcal{M}})$, then equality-case rigidity (Lemma~\ref{lem:translator-compact}(1a)) forces exact all-time backward self-similarity about $(y_*, s)$ on $(-\infty, s)$: $\widetilde{\mu}_{s - \lambda^2} = (T_{y_*} \circ D_\lambda)_\# \Sigma_*$ for every $\lambda > 0$. Since $y_k \in E(s)$, $A_* := \{w \in Q_1 : \Sigma_* = 1|Q_1| \text{ near } w\}$ contains an open ray in $Q_1$ and is nonempty. If $w_1 \in \partial A_* \subset Q_1$ had $\Theta(\widetilde{\mathcal{M}}, (y_* + w_1, s - 1), 0^+) = 2$, simultaneous backward self-similarity about $(y_*, s)$ and $(y_* + w_1, s - 1)$ yields $\vec{H}(y) = -\frac{(y - y_*)^\perp}{2(1+\tau)} = -\frac{(y - y_* - w_1)^\perp}{2\tau}$ $\widetilde{\mu}_{s - 1 - \tau}$-a.e.\ for a.e.\ $\tau > 0$; pulling back via $y = y_* + \sqrt{1+\tau}\, x$ to $\Sigma_*$ gives $x^\perp = \sqrt{1+\tau}\, w_1^\perp$ for $\Sigma_*$-a.e.\ $x$ and a.e.\ $\tau > 0$. Evaluating at two distinct good values $0 < \tau_a < \tau_b$ yields $w_1^\perp = 0$ and $x^\perp = 0$ $\Sigma_*$-a.e., hence $\vec{H}_{\Sigma_*} = 0$ $\Sigma_*$-a.e.\ and $\Sigma_*$ is a stationary integral $8$-cone with $\Theta(\Sigma_*, 0) = 2$ and static flow $\widetilde{\mu}_{s - \lambda^2} = (T_{y_*})_\# \Sigma_*$ on $(-\infty, s)$. Letting $R \to \infty$ (with $Q(R) \to Q'$) in $\inf_Q \mathbf{F}(D_{1/R}\widetilde{\mathcal{M}}, 2|Q|) \le \eta_0$ yields $\mathbf{F}_\zeta(\Sigma_*, 2|Q'|) \le \eta_0/4$, so Lemma~\ref{lem:translator-compact}(4)(J4) and Wickramasekera's sheeting theorem~\cite[Theorem~3.3]{Wic14} represent the stationary integral $8$-cone $\Sigma_*$ near $0$ as two ordered $C^1$-small smooth minimal graphs $u_1 \le u_2$ over $Q'$ passing through $0$; by the Hopf strong maximum principle $u_1 \equiv u_2$, and since a smooth minimal cone is a hyperplane, $\Sigma_* = 2|P|$ for some hyperplane $P \in G(9, 8)$ (possibly tilted slightly relative to $Q'$), contradicting $A_* \neq \emptyset$ (as $\Sigma_*$ has density~$1$ near every point of $A_*$). Hence every $w_1 \in \partial A_*$ satisfies the local density bound $\Theta^8(\Sigma_*, w_1) = \Theta(\widetilde{\mathcal{M}}, (y_* + w_1, s - 1), 0^+) < 2$; applying the \emph{local plane-coincidence property} of~(ii)--(iii) (which uses only $\Theta^8(\Sigma_*, w_1) < 2$ and does not import the global residual-shrinker exclusion) to the translated backward self-similar flow about $(y_*, s)$ gives $w_1 \in A_*$. Thus $A_* = Q_1$, making $\Sigma_* - |Q_1|$ a nonempty shrinker ($\Theta = 1$) completely disjoint from $Q_1$, contradicting the shrinker first-variation test against $e_8$ in~(i). Hence $E(s)$ is open and closed in $Q_1$, so $E(s) = Q_1$.

In particular, since $y_0 \in E(t_0)$ gives $y_0 \in E(\tau)$ (hence $E(\tau) = Q_1$) for all $\tau \in (t_0 - \rho_0^2/4, t_0]$, the connected interval infimum
\[
s_* := \inf\big\{s \le t_0 : E(\tau) = Q_1 \text{ for all } \tau \in [s, t_0]\big\}
\]
satisfies $s_* < t_0$. If $s_* > -\infty$, then $Q_1 \times \{s_*\} \subset \mathrm{spt}(\widetilde{\mathcal{M}})$ by closedness of $\mathrm{spt}(\widetilde{\mathcal{M}})$. If some $y' \in Q_1$ had $\Theta(\widetilde{\mathcal{M}}, (y', s_*), 0^+) < 2$, then $y' \in E(s_*)$ yields $y' \in E(\tau)$ (hence $E(\tau) = Q_1$) for all $\tau \in (s_* - \rho^2, s_*]$, contradicting the definition of $s_*$. If instead every $y \in Q_1$ had $\Theta(\widetilde{\mathcal{M}}, (y, s_*), 0^+) = 2$, equality-case rigidity (Lemma~\ref{lem:translator-compact}(1a)) gives exact all-time backward self-similarity $\widetilde{\mu}_{s_* - \lambda^2} = (T_y \circ D_\lambda)_\# \Sigma_y$ for every $y \in Q_1$ and every $\lambda > 0$. Comparing any $y_1, y_2 \in Q_1$ at $\lambda = 1$ yields $\Sigma_{y_2} = (T_{y_1 - y_2})_\# \Sigma_{y_1}$, and substituting back at any $\lambda \neq 1$ yields $(T_{(1 - \lambda)(y_2 - y_1)})_\# \widetilde{\mu}_{s_* - \lambda^2} = \widetilde{\mu}_{s_* - \lambda^2}$, showing that $\widetilde{\mu}_s$ is invariant under all translations along $Q_1$ for every $s < s_*$. At a.e.\ $s < s_*$, integrality forces $\widetilde{\mu}_s = \sum_k m_k |Q_1 + a_k e_8|$ with $\vec{H} \equiv 0$, and the shrinker equation $\vec{H} + \frac{(x - y_0)^\perp}{2(s_* - s)} = 0$ $\widetilde{\mu}_s$-a.e.\ forces $a_k = 0$ for all $k$; thus $\widetilde{\mu}_s = m|Q_1|$ with $m = \Theta(\widetilde{\mathcal{M}}, (y_0, s_*), 0^+) = 2$, and exact self-similarity gives $\widetilde{\mu}_s \equiv 2|Q_1|$ for \emph{every} $s < s_*$. Picking a slice $s_1 \in (s_* - 2, s_* - 1)$ with bounded spatial first variation via the weighted Fatou selection above, Lemma~\ref{lem:inward-compact}(1) (via~(J4)) applied to the static multiplicity-$2$ plane $\widetilde{\mu}_{s_1} = 2|Q_1|$ forces the limiting phase $f(\cdot, s_1) \equiv 1$ a.e.\ on both open half-spaces $\mathbb{R}^9 \setminus Q_1$; the zero-mass compatibility dichotomy~(J2) therefore places all of $\mathbb{R}^9 \setminus Q_1$ inside $\widetilde{\Omega}_{s_1}$ (i.e., $\widetilde{K}_{s_1} \subset Q_1$), and monotonicity gives $\widetilde{K}_s \subset Q_1$ and hence $\mathrm{spt}(\widetilde{\mu}_s) \subset Q_1$ for all $s \ge s_* - 1$. On the full-measure subset $\mathcal{G} \subset [s_* - 1, \infty)$ where $\widetilde{\mu}_s$ is an integral $8$-varifold with locally $L^2$ generalized mean curvature, $\widetilde{\mu}_s = \theta(\cdot, s)|Q_1|$ ($\theta \in \mathbb{Z}_{\ge 0}$) has $\vec{H} \perp Q_1$ (Brakke's perpendicularity theorem; see~\cite{Ilm94, KT14}); testing the first variation against any $X \in C_c^\infty(\mathbb{R}^9; Q_1)$ tangent to $Q_1$ gives $\int_{Q_1} (\operatorname{div}_{Q_1} X)\theta\, d\mathcal{H}^8 = 0$, so $\theta(\cdot, s) \equiv m(s) \in \mathbb{Z}_{\ge 0}$ is spatially constant on $Q_1$ with $\vec{H} \equiv 0$. By the integrated Brakke inequality against any nonnegative $\varphi \in C_c^2(\mathbb{R}^9; [0, \infty))$ (as $\int_{Q_1} \Delta_{Q_1}\varphi = 0$), $s \mapsto m(s)$ is non-increasing on $\mathcal{G}$; since $m(s) = 2$ for all $s \in \mathcal{G} \cap [s_* - 1, s_*)$ and $\widetilde{\mu}_{\tau_i + s_0} \rightharpoonup \widetilde{V} = 2|Q_1|$ (giving $\liminf_{\mathcal{G} \ni s \to \infty} m(s) \ge 2$ via the integrated Brakke inequality against $\varphi$ from good times $s < \tau_i + s_0$), we obtain $m(s) \equiv 2$ for all $s \in \mathcal{G}$. For \emph{every} (possibly exceptional) $s \ge s_* - 1$, bracketing $s$ between good times $s_- < s < s_+$ in $\mathcal{G}$ in the integrated Brakke inequality against any nonnegative $\varphi \in C_c^2(\mathbb{R}^9; [0, \infty))$ forces $\widetilde{\mu}_s = 2|Q_1|$ at every $s \ge s_* - 1$, hence $\widetilde{\mathcal{M}} \equiv 2|Q_1|$ for all $s \in \mathbb{R}$, contradicting $\Theta(\widetilde{\mathcal{M}}, (y_0, t_0), 0^+) < 2$. Hence $s_* = -\infty$, proving the claim.
\end{enumerate}

We now conclude Subcase~(a2) by dichotomy:
\begin{itemize}
\item If there exists a sequence $(y_k, t_k) \in \mathrm{spt}(\widetilde{\mathcal{M}}) \cap (Q_1 \times \mathbb{R})$ with $t_k \to +\infty$ and $\Theta(\widetilde{\mathcal{M}}, (y_k, t_k), 0^+) < 2$, letting $t_k \to +\infty$ in the claim yields an eternal integral Brakke flow $\widetilde{\nu} := \widetilde{\mathcal{M}} - |Q_1|$ strictly disjoint from $Q_1 \times \mathbb{R}$ with $\Theta_\infty(\widetilde{\nu}) \le 1$; since $\widetilde{\nu}_{\tau_i + s_0} \rightharpoonup \widetilde{V} - |Q_1| = |Q_1| \neq 0$ as $\tau_i \to +\infty$, $\widetilde{\nu}$ cannot vanish in finite time, so density-one eternal plane rigidity forces $\widetilde{\nu} \equiv |Q_2|$ ($Q_2 \neq Q_1$), contradicting $\widetilde{\nu}_{\tau_i + s_0} \rightharpoonup |Q_1|$.
\item Otherwise, there exists $T_0 \in \mathbb{R}$ such that every $(y, s) \in \mathrm{spt}(\widetilde{\mathcal{M}}) \cap (Q_1 \times [T_0, \infty))$ has $\Theta(\widetilde{\mathcal{M}}, (y, s), 0^+) = 2$. Pick $(y_0, s_0) \in \mathrm{spt}(\widetilde{\mathcal{M}}) \cap (Q_1 \times \mathbb{R})$. For every $s_1 \ge s_0$, we must have $(y_0, s_1) \in \mathrm{spt}(\widetilde{\mathcal{M}})$: otherwise~(J2) and $y_0 \in Q_1 \subset \widetilde{K}_{s_1}$ give $B_{r/9}(y_0) \subset \widetilde{K}_s$ for all $s \le s_1$, so Fubini/coarea + unweighted inward $\mathcal{F}_{c_j}$-minimality deletion gives $\widetilde{\mu}_s(B_{r/18}(y_0)) = 0$ for all $s \le s_1$, contradicting $(y_0, s_0) \in \mathrm{spt}(\widetilde{\mathcal{M}})$. Picking any two times $T_0 < t_1 < t_0$ with $t_1 \ge s_0$, equality-case rigidity (Lemma~\ref{lem:translator-compact}(1a)) gives simultaneous exact backward self-similarity about $(y_0, t_0)$ and $(y_0, t_1)$, so for a.e.\ $s < t_1$, $\vec{H} = -\frac{(x - y_0)^\perp}{2(t_0 - s)} = -\frac{(x - y_0)^\perp}{2(t_1 - s)}$ $\widetilde{\mu}_s$-a.e.; since $t_0 \neq t_1$, this forces $(x - y_0)^\perp = 0$ and $\vec{H} = 0$ $\widetilde{\mu}_s$-a.e.\ for a.e.\ $s < t_1$. Thus the shrinker profile $\Sigma$ is a stationary integral $8$-cone (invariant under $D_\lambda$), making $\widetilde{\mu}_s = (T_{y_0})_\# \Sigma$ static on $(-\infty, t_1)$ for every $t_1 > \max(s_0, T_0)$, and hence static on all of $\mathbb{R}$; thus $\widetilde{\mathcal{M}} \equiv \widetilde{V} = 2|Q_1|$.
\end{itemize}
\end{itemize}

\item \emph{Case (b) ($\widetilde{K}_\infty = \emptyset$):} If $\widetilde{K}_{s_1} = \emptyset$ for some $s_1 \in \mathbb{R}$, then $D_{1/R}\widetilde{\mathcal{M}}$ vanishes on $B_1(0) \times [s_1/R^2, 4]$ for $R > \sqrt{|s_1| + 1}$, immediately contradicting $\inf_Q \mathbf{F}(D_{1/R}\widetilde{\mathcal{M}}, 2|Q|) \le \eta_0$. Thus we may assume $\widetilde{K}_s \neq \emptyset$ for all $s \in \mathbb{R}$, so $R(s) := \operatorname{dist}(0, \widetilde{K}_s) \in [0, \infty)$ satisfies $R(s) \to +\infty$ as $s \to +\infty$. Pick $s_0 > 0$ with $R_0 := R(s_0) \ge 1$, and fix the numerical barrier half-width $\bar\delta := 10^{-7} \ge \bar\delta_0$. Given $s_k \ge s_0$ with $R_k := R(s_k) \ge R_0$, work in rotated coordinates $(x', z) \in \mathbb{R}^8 \times \mathbb{R}$ ($r := |x'|$) where $Q(R_k) = \{z = 0\}$. By~\eqref{eq:unif-slab} (since $\bar\delta_0 \le \bar\delta$) and $R_k = \operatorname{dist}(0, \widetilde{K}_{s_k})$, $D_{1/R_k}\widetilde{\Omega}_{s_k}$ contains both $B_1(0)$ and $B_8(0) \cap \{|z| > \bar\delta\}$. For $\tau \in [0, 100\bar\delta]$ ($100\bar\delta = 10^{-5}$), define the compact open barrier $B(\tau) := D(\bar\rho(\tau)) \cup U_+(\tau) \cup U_-(\tau) \Subset B_5(0)$, where:
\begin{itemize}
\item $D(\bar\rho(\tau)) := \{(x', z) : |z| < 2\bar\delta,\; r < \bar\rho(\tau) - \sqrt{(2\bar\delta)^2 - z^2}\}$ with $\bar\rho(\tau) := 28\bar\delta + \frac{\tau}{32\bar\delta}$ ($\bar\rho(0) = 28\bar\delta < 1$, $\bar\rho(100\bar\delta) = 3.125 + 28\bar\delta \in (3.12, 3.2)$); on its smooth lateral waist $|z| < 2\bar\delta$, $H^{\mathrm{out}} \ge \frac{1}{2\bar\delta} - \frac{7}{26\bar\delta} = \frac{6}{26\bar\delta} > \frac{1}{5\bar\delta} > \frac{1}{32\bar\delta} = \bar\rho'(\tau) \ge v_{\mathrm{out}}$;
\item $U_+(\tau) := \{(x', z) \in \mathbb{R}^8 \times (0, \infty) : \Phi(r, z, \tau) < 0\}$ and $U_-(\tau) := \{(x', -z) : (x', z) \in U_+(\tau)\}$ are smooth compact caps defined by
\[
\Phi(r, z, \tau) := (z - 1.5\bar\delta)\big(z - (2 - 20\tau)\big) + g(r, \tau), \qquad g(r, \tau) := \exp\!\big(10(r^2 - 12.25) + 9220\tau\big).
\]
\end{itemize}
Direct computation shows: (i) on $U_+(\tau)$, $1.5\bar\delta < z < 2$ and $r < 3.5$, so $\overline{B(0)} \Subset D_{1/R_k}\widetilde{\Omega}_{s_k}$ (hence $\overline{B(0)} \Subset D_{1/R_k}\widehat{\Omega}_j(s_k)$ for all large $j$ by Kuratowski convergence); (ii) for $r \le 3.2$, $|z| \in [1.8\bar\delta, 2\bar\delta]$, $\tau \in [0, 10^{-5}]$, $g(r, \tau) \le \exp(-20.1 + 0.0922) < 0.03\bar\delta$, so $\Phi(r, |z|, \tau) < -0.5\bar\delta < 0$, placing the horizontal lids $\{|z| = 2\bar\delta\} \cap \overline{D(\bar\rho(\tau))}$ strictly inside the open caps $U_+(\tau) \cup U_-(\tau)$; (iii) on $\partial U_+(\tau) = \{\Phi = 0\}$, $\nabla \Phi \neq 0$, $\nabla^2 \Phi > 0$, $\partial_\tau \Phi = 20(z - 1.5\bar\delta) + 9220g$, and $\Delta \Phi - \frac{\nabla^2 \Phi(\nabla \Phi, \nabla \Phi)}{|\nabla \Phi|^2} \le 2\frac{\Phi_r^2}{\Phi_r^2 + \Phi_z^2} + 5060g < \partial_\tau \Phi$ (checking $z \ge 1.5\bar\delta + 0.1$ and $z < 1.5\bar\delta + 0.1$ separately), so $v_{\mathrm{out}} < H^{\mathrm{out}} - \delta_B$ strictly ($\delta_B > 0$) everywhere on both $\partial U_\pm(\tau)$ and the smooth lateral waist $\partial_{\mathrm{lat}} D(\bar\rho(\tau)) := \partial D(\bar\rho(\tau)) \cap \{|z| < 2\bar\delta\}$. By~(ii), every point of $\partial B(\tau)$ lies in $\partial_{\mathrm{lat}} D(\bar\rho(\tau))$ or $\partial U_+(\tau)$ or $\partial U_-(\tau)$ (or in an overlap of two such smooth pieces). Hence at the approximating-translator level (for $j$ large enough that $g_j \to g_{\mathrm{Euc}}$ and $c_j \to 0$ preserve $v_{\mathrm{out}} < H_{g_j}^{\mathrm{out}} - c_j$ on all three smooth pieces), if $B(\tau)$ ever failed to remain inside $D_{1/R_k}\widehat{\Omega}_j(s_k + \tau R_k^2)$ on $[0, 100\bar\delta]$, at a first contact time $\tau_* \in (0, 100\bar\delta]$ and contact point $x_* \in \partial B(\tau_*) \cap \partial(D_{1/R_k}\widehat{\Omega}_j(s_k + \tau_* R_k^2))$, whichever of the three smooth strict-subsolution hypersurfaces ($\partial_{\mathrm{lat}} D$, $\partial U_+$, or $\partial U_-$) contains $x_*$ lies inside $\overline{B(\tau)} \subset \overline{D_{1/R_k}\widehat{\Omega}_j(s_k + \tau R_k^2)}$ for $\tau \le \tau_*$ and touches $\partial(D_{1/R_k}\widehat{\Omega}_j)$ from the inside at $x_*$ (hence at a regular point~\cite{All72, Mas74}), contradicting $v_{\mathrm{out}} < H_{g_j}^{\mathrm{out}} - c_j$. Passing $j \to \infty$ gives $B(\tau) \subset D_{1/R_k}\widetilde{\Omega}_{s_k + \tau R_k^2}$ for all $\tau \in [0, 100\bar\delta]$. At $\tau = 100\bar\delta$, $B(100\bar\delta) \cup (B_8(0) \cap \{|z| > \bar\delta\}) \supset B_{3.1}(0)$, so $R(s_k + 100\bar\delta R_k^2) \ge 3.1 R_k > 3 R_k$. Setting $s_{k+1} := s_k + 100\bar\delta R_k^2$ yields $R_k \ge 3^k R_0$ and $s_m \le s_0 + \frac{10^{-5}}{8} R_m^2$, so $s_m / R_m^2 \le 10^{-4}$ for large $m$. Thus $B_1(0) \subset D_{1/R_m}\widetilde{\Omega}_{s_m}$ implies $D_{1/R_m}\widetilde{\mathcal{M}}$ vanishes on $B_1(0) \times [10^{-4}, 4]$ by~(J1), contradicting $\inf_Q \mathbf{F}(D_{1/R_m}\widetilde{\mathcal{M}}, 2|Q|) \le \eta_0$. This proves~(1).
\end{itemize}

(2) We argue by contradiction over a sequence of parabolically rescaled translator flows $(\mathcal{M}_j, \widehat{\Omega}_j, \widehat{K}_j)$ of $(\widehat{M}^8 \times \mathbb{R}, \hat g + dz^2)$ on $(B_4(0), g_j) \times [-16, 16]$ (separated from $\{z = -t/\varepsilon_j\}$ and $\overline{E_{c_0}} \times \mathbb{R}$) with rescaling factors $\lambda_j \to \infty$ (hence $c_j = c/\lambda_j \to 0$, $K_{\mathrm{emb}, j} = K_{\mathrm{emb}}/\lambda_j \to 0$, and $g_j \to g_{\mathrm{Euc}}$ in $C^\infty_{\mathrm{loc}}(B_4(0))$) and $\int_{-16}^{16} \mathbf{F}_\zeta(\mathcal{M}_j(s), 2|P_0|)\, ds \to 0$. Directly by the universal ball-deletion estimate~\eqref{eq:unif-ball-del} of Lemma~\ref{lem:translator-compact}(3) (for all large $j$ with $\|g_j - g_{\mathrm{Euc}}\|_{C^1(B_4(0))} \le \frac{1}{10}$), we have the uniform scale-invariant local mass-ratio bound
\begin{equation}\label{eq:b-ball-del}
\mathcal{M}_j(s)(B_r(x)) \le 20\omega_9 r^8 \qquad \forall\, B_r(x) \Subset B_4(0),\; \forall\, s \in [-16, 16],
\end{equation}
holding prior to any further rescaling. As in the proof of~\eqref{eq:unif-slab} (selecting $s_1 \in (-3, -2)$ by Chebyshev and applying quantitative clearing-out Lemma~\ref{lem:translator-compact}(2) using~\eqref{eq:b-ball-del} and monotonicity), there exist $\tau_j \downarrow 0$ such that
\[
\widehat{K}_j(s) \cap B_2(0) \subset \{|x_8| \le \tau_j\} \qquad \forall\, s \in [-2, 2].
\]
We verify the three conclusions in four steps.

\emph{Step B1 (Strict disjointness of top and bottom cap components in $B_1(0)$ for all $s \in [-1, 1]$).}
Suppose for contradiction that for some $s_j \in [-1, 1]$, the top cap $\{x_8 > \tau_j\} \cap B_1(0)$ and bottom cap $\{x_8 < -\tau_j\} \cap B_1(0)$ lie in the same connected component $\Omega_j^{\mathrm{out}}$ of $\widehat{\Omega}_j(s_j) \cap B_1(0)$. Shift time so $s_j = 0$ (now on $B_4(0) \times [-15, 15]$). For every $X \in \mathrm{spt}(\mathcal{M}_j) \cap (B_{4/3}(0) \times [-1, 1])$, define the rotating-plane breakaway scale
\[
r_j(X) := \inf\Big\{r \in (0, 1/2] : \forall\, \rho \in [r, 1/2],\; \inf_Q \mathbf{F}\big(D_{1/\rho}(\mathcal{M}_j - X),\, 2|Q|\big) \le \eta_0\Big\},
\]
where $\eta_0$ is the universal constant from~(1) (shrunk if needed so $\eta_0 < \frac{1}{2}\inf\{\mathbf{F}(|C|, 2|Q|) : C \text{ a minimizing boundary cone in } \mathbb{R}^9,\; Q \in G(9, 8)\}$, which is strictly positive by BV compactness of minimizing boundary cones since no minimizing boundary has multiplicity~$2$). Because each fixed $\Sigma_{\varepsilon_j}$ is an unconstrained almost-minimizer in dimension~$9$ whose tangent cones are multiplicity-$1$ minimal boundary cones and whose translation speed scales to $0$, we have $r_j(X) > 0$ for every $X$ and $\sup_X r_j(X) \to 0$ as $j \to \infty$. Moreover, since $\zeta \in C_c^\infty(B_4(0))$ is smooth and $\mathcal{M}_j$ has uniform local mass bounds~\eqref{eq:b-ball-del}, $(\rho, Q) \mapsto \mathbf{F}(D_{1/\rho}(\mathcal{M}_j - X), 2|Q|)$ is continuous on $(0, 1/2] \times G(9, 8)$ (by dominated convergence in $s$ and continuity of spatial scaling on compactly supported $C^1$ test functions), so $\rho \mapsto \inf_Q \mathbf{F}(D_{1/\rho}(\mathcal{M}_j - X), 2|Q|)$ is continuous and attains $\inf_Q \mathbf{F}(D_{1/r_j(X)}(\mathcal{M}_j - X), 2|Q|) = \eta_0$ for all large $j$.

Let $X_j = (x_j, s_j) \in \mathrm{spt}(\mathcal{M}_j) \cap (B_{4/3}(0) \times [-1, 1])$ be any moving centers. Because~\eqref{eq:b-ball-del} holds before rescaling, the rescaled translator pairs $(\widetilde{\mathcal{M}}_j, \widetilde{\Omega}_j, \widetilde{K}_j) := D_{1/r_j(X_j)}(\mathcal{M}_j - X_j,\, \widehat{\Omega}_j - X_j,\, \widehat{K}_j - X_j)$ (with rescaling factors $\lambda_j / r_j(X_j) \to \infty$, hence $g_j \to g_{\mathrm{Euc}}$ in $C^\infty_{\mathrm{loc}}(\mathbb{R}^9)$) automatically satisfy the uniform local mass-ratio bound $\widetilde{\mathcal{M}}_j(t)(B_r(y)) \le 20\omega_9 r^8$ on every compact space-time cylinder. Thus Lemma~\ref{lem:translator-compact}(4) applies immediately: passing to a subsequence, $\widetilde{\mathcal{M}}_j \rightharpoonup \widetilde{\mathcal{M}}$ on $\mathbb{R}^9 \times \mathbb{R}$ with Radon measure convergence $\widetilde{\mathcal{M}}_j(t) \rightharpoonup \widetilde{\mu}_t$ for every $t$ and $L^1$-in-time varifold convergence on every compact cylinder by~(J1). To prove $\Theta_\infty(\widetilde{\mathcal{M}}) \le 2$ purely locally inside $B_{7/2}(0)$ (independently of all mass outside $B_4(0)$), fix $\tau \in (0, 1)$ and $R > 0$, set $\Lambda_j := \|\mathrm{Rm}_{g_j}\|_{L^\infty(B_4(0))} \to 0$, and note that $B_2(x_j) \subset B_{10/3}(0) \subset B_{7/2}(0)$ where $\zeta \equiv 1$ and $\sup_{s \in [-2, 1]} 2^{-8}\mathcal{M}_j(s)(B_2(x_j)) \le M_{\mathrm{loc}} := 20\omega_9$ directly by~\eqref{eq:b-ball-del}. By Chebyshev on $\int_{-15}^{15} \mathbf{F}_\zeta(\mathcal{M}_j(s), 2|P_0|)\, ds \to 0$, select $\tau_j \in [\tau/2, \tau]$ with $\mathbf{F}_\zeta(\mathcal{M}_j(s_j - \tau_j), 2|P_0|) \to 0$ (passing to a subsequence with $\tau_j \to \tau_\infty \in [\tau/2, \tau]$ and $x_j \to x_\infty$). Applying the localized Riemannian monotonicity formula Lemma~\ref{lem:translator-compact}(1b) on $B_2(x_j)$ between $u_1 = R^2 r_j(X_j)^2$ and $u_2 = \tau_j$ yields
\[
\begin{aligned}
&\Theta_{\mathrm{loc}}\big(\mathcal{M}_j, X_j, R^2 r_j(X_j)^2; 2\big) \\
&\quad \le e^{C(c_j^2 \tau + \Lambda_j \sqrt{\tau})} \left(\Theta_{\mathrm{loc}}\big(\mathcal{M}_j, X_j, \tau_j; 2\big) + C\Lambda_j M_{\mathrm{loc}}\tau + C_\chi M_{\mathrm{loc}}\int_0^{\tau/4} v^{-4} e^{-1/(16v)}\, dv\right).
\end{aligned}
\]
Letting $j \to \infty$ (using $\mathcal{M}_j(s_j - \tau_j) \rightharpoonup 2|P_0|$ on $B_{7/2}(0)$, $\int_{P_0} \rho_{(x_\infty, 0)}(x, -\tau_\infty)\, d\mathcal{H}^8(x) = e^{-x_{\infty, 8}^2/(4\tau_\infty)} \le 1$, $R r_j(X_j) \to 0$, and $c_j + \Lambda_j \to 0$) yields $\Theta(\widetilde{\mathcal{M}}, (0, 0), R^2) \le 2 + C_\chi M_{\mathrm{loc}}\int_0^{\tau/4} v^{-4} e^{-1/(16v)}\, dv$; sending $\tau \downarrow 0$ gives $\Theta(\widetilde{\mathcal{M}}, (0, 0), R^2) \le 2$ for every $R > 0$, hence $\Theta_\infty(\widetilde{\mathcal{M}}) \le 2$. Symmetrically, to prove $(0, 0) \in \mathrm{spt}(\widetilde{\mathcal{M}})$ purely locally, fix any $R > 0$ and large $L \ge 10 R$ and set $R_j := L r_j(X_j) \to 0$. By~\eqref{eq:b-ball-del}, $R_j^{-8}\mathcal{M}_j(s)(B_{R_j}(x_j)) \le M_0 := 20\omega_9$ uniformly on $[s_j - R^2 r_j(X_j)^2, s_j]$ independently of $L, R, j$. Applying the localized lower bound Lemma~\ref{lem:translator-compact}(1b) at $X_j \in \mathrm{spt}(\mathcal{M}_j)$ with localization radius $R_j$ and backward time $u = R^2 r_j(X_j)^2$ (where $u / R_j^2 = R^2 / L^2$ and $c_j R_j + \Lambda_j R_j^2 \to 0$): letting $j \to \infty$ gives $\int_{B_{3L/4}(0)} (4\pi R^2)^{-4} e^{-|y|^2/(4R^2)}\, d\widetilde{\mu}_{-R^2}(y) \ge 1 - C M_0 \int_0^{R^2/L^2} v^{-4} e^{-1/(16v)}\, dv$, and letting $L \to \infty$ gives $\Theta(\widetilde{\mathcal{M}}, (0, 0), R^2) \ge 1$ for every $R > 0$, whence $(0, 0) \in \mathrm{spt}(\widetilde{\mathcal{M}})$.

By the $L^1$-in-time varifold convergence from Lemma~\ref{lem:translator-compact}(4)(J1), $\mathbf{F}(D_{1/R}\widetilde{\mathcal{M}}_j, 2|Q|) \to \mathbf{F}(D_{1/R}\widetilde{\mathcal{M}}, 2|Q|)$ uniformly over compact $Q \in G(9, 8)$ for every $R \ge 1$, giving $\inf_Q \mathbf{F}(D_{1/R}\widetilde{\mathcal{M}}, 2|Q|) \le \eta_0$ for all $R \ge 1$ and $\inf_Q \mathbf{F}(\widetilde{\mathcal{M}}, 2|Q|) = \eta_0 > 0$. By~(1), $\widetilde{\mathcal{M}} \equiv |Q_1| + |Q_2|$ for two distinct parallel static affine planes: since $(0, 0) \in \mathrm{spt}(\widetilde{\mathcal{M}})$, any static affine double plane $2|Q + a|$ would pass through $0$ (i.e., $Q + a \in G(9, 8)$), which is excluded by $\inf_{Q \in G(9, 8)} \mathbf{F}(\widetilde{\mathcal{M}}, 2|Q|) = \eta_0 > 0$. Because $\widetilde{\mathcal{M}}$ is static and $(0, 0) \in \mathrm{spt}(\widetilde{\mathcal{M}}) = (Q_1 \cup Q_2) \times \mathbb{R}$, we have $0 \in Q_1 \cup Q_2$; relabeling if needed, we take $0 \in Q_1$ and let $Q_2$ be the parallel plane at distance $d > 0$. Compactness over pairs with $0 \in Q_1 \parallel Q_2$ and $\inf_Q \mathbf{F}(|Q_1| + |Q_2|, 2|Q|) = \eta_0$ gives universal constants $0 < d_1(\eta_0) \le d_2(\eta_0) \le 1/4$ (shrinking $\eta_0 > 0$ once if needed so $d_2(\eta_0) \le 1/4$) such that uniformly over all $X \in \mathrm{spt}(\mathcal{M}_j) \cap (B_{4/3}(0) \times [-1, 1])$, $\widetilde{\mathcal{M}}_{j, X} := D_{1/r_j(X)}(\mathcal{M}_j - X)$ is arbitrarily close on $B_4(0) \times [-4, 4]$ to $|Q_1| + |Q_2|$ with separation $d \in [d_1(\eta_0), d_2(\eta_0)]$. Furthermore, the limiting phase $f$ of $\widetilde{\mathcal{M}} = |Q_1| + |Q_2|$ equals $0$ a.e.\ on the open middle slab $S_{12}$ between $Q_1$ and $Q_2$ and $1$ a.e.\ on both exterior half-spaces $H_1, H_2$: indeed, Lemma~\ref{lem:inward-compact}(1) (via~(J4)) forces $f$ to jump across both multiplicity-$1$ planes $Q_1$ and $Q_2$, so the only competing alternative is $f \equiv 1$ on $S_{12}$ and $f \equiv 0$ on $H_1 \cup H_2$. To rule out that alternative, fix $L > 2^{10} d$ and pick a continuity time $s_0 \in (-1, 0)$ (from~(J1)) at which $\mathbf{1}_{\widetilde{\Omega}_j(s_0)} \to \mathbf{1}_{S_{12}}$ in $L^1(B_{2L}(0))$, so $\mathrm{Vol}_{g_j}(\widetilde{\Omega}_j(s_0) \cap B_{2L}(0)) \to \mathrm{Vol}(S_{12} \cap B_{2L}(0)) \le \omega_8 (2L)^8 d$. By Fubini/coarea on $r \in [L, 2L]$ (with $|\nabla_{g_j} r_{\mathrm{Euc}}|_{g_j} = 1 + o_j(1)$), for each large $j$ choose a radius $R_j \in [L, 2L]$ with $\mathcal{H}^8_{g_j}(\widetilde{\Omega}_j(s_0) \cap \partial B_{R_j}(0)) \le (1 + o_j(1))\frac{1}{L}\mathrm{Vol}_{g_j}(\widetilde{\Omega}_j(s_0) \cap B_{2L}(0)) \le 2^9 \omega_8 d L^7$. Deleting the \emph{entire} occupied phase inside $B_{R_j}(0)$ via unweighted inward $\mathcal{F}_{c_j}$-minimality (Lemma~\ref{lem:translator-compact}(3), $E_j := \widetilde{\Omega}_j(s_0) \setminus B_{R_j}(0)$) yields $\widetilde{\mathcal{M}}_j(s_0)(B_L(0)) \le \widetilde{\mathcal{M}}_j(s_0)(B_{R_j}(0)) \le \mathcal{H}^8_{g_j}(\widetilde{\Omega}_j(s_0) \cap \partial B_{R_j}(0)) \le 2^9 \omega_8 d L^7$; on the other hand, Radon measure convergence $\widetilde{\mathcal{M}}_j(s_0) \rightharpoonup |Q_1| + |Q_2|$ gives $\liminf_{j \to \infty} \widetilde{\mathcal{M}}_j(s_0)(B_L(0)) \ge (|Q_1| + |Q_2|)(B_L(0)) \ge \frac{3}{2}\omega_8 L^8$ (as $L > 10 d$), yielding $\frac{3}{2}\omega_8 L^8 \le 2^9 \omega_8 d L^7 < \frac{1}{2}\omega_8 L^8$, a contradiction. Thus $f \equiv 0$ on $S_{12}$ and $f \equiv 1$ on $H_1 \cup H_2$. Set the universal buffer margin $\beta_0 := d_1(\eta_0)/16 > 0$ and define the three closed buffered regions staying at distance $\ge \beta_0$ from $Q_1 \cup Q_2$: $S_{12}^{\mathrm{buf}} := \{y \in S_{12} : \operatorname{dist}(y, Q_1 \cup Q_2) \ge \beta_0\}$ and $H_i^{\mathrm{buf}} := \{y \in H_i : \operatorname{dist}(y, Q_i) \ge \beta_0\}$ ($i = 1, 2$). We establish uniform graphical separation and phase identification in six ordered steps (for all large $j$, uniformly over all moving centers $X = (x, 0) \in \partial \widehat{K}_j(0) \cap B_{4/3}(0)$ by a contradiction argument extracting a convergent subsequence of moving centers $X_j$, since all limiting separations lie in the compact interval $[d_1(\eta_0), d_2(\eta_0)]$):
\begin{enumerate}
\item[(S1)] \emph{Buffered phase identification (exterior via Kuratowski convergence; interior via~(J2) first):} Applying~(J2) on the three connected open space-time regions $S_{12} \times \mathbb{R}$, $H_1 \times \mathbb{R}$, and $H_2 \times \mathbb{R}$ disjoint from $\mathrm{spt}(\widetilde{\mathcal{M}}) = (Q_1 \cup Q_2) \times \mathbb{R}$ gives $S_{12} \times \mathbb{R} \subset \mathrm{int}(\mathcal{K})$ and $(H_1 \cup H_2) \times \mathbb{R} \subset (\mathbb{R}^9 \times \mathbb{R}) \setminus \mathcal{K}$ (so $\mathcal{K} = \overline{S_{12}} \times \mathbb{R}$). For the \emph{exterior} inclusions, because $((H_1^{\mathrm{buf}} \cup H_2^{\mathrm{buf}}) \cap \overline{B_{7/2}(0)}) \times [-3, 3]$ is a compact subset of the open complement $(\mathbb{R}^9 \times \mathbb{R}) \setminus \mathcal{K}$, closed-set Kuratowski convergence $\widetilde{\mathcal{K}}_j \to \mathcal{K}$ directly yields $(H_1^{\mathrm{buf}} \cup H_2^{\mathrm{buf}}) \cap B_{7/2}(0) \subset \widetilde{\Omega}_j(s)$ for all $s \in [-3, 3]$ and all large $j$. For the \emph{interior} inclusion (which does not follow from Kuratowski convergence alone), set $r := \beta_0/4 = d_1(\eta_0)/64 > 0$; for every $(z, s)$ in the compact buffered middle region $K_{\mathrm{mid}} := (S_{12}^{\mathrm{buf}} \cap \overline{B_{7/2}(0)}) \times [-3, 3]$, the enlarged closed ball $\overline{B_{2r}(z)}$ lies in $S_{12}$ at distance $\ge \beta_0/2 > 0$ from $Q_1 \cup Q_2$, so at the initial time $s_* := s - r^2/64$ we have $\widetilde{\mu}_{s_*}(B_r(z)) = 0$. Since $1/96 < 1/64 < 1/56$, the open space-time cylinders $Q(z, s) := B_{r/9}(z) \times (s_* + r^2/96,\, s_* + r^2/56)$ contain $(z, s)$ and cover $K_{\mathrm{mid}}$; extract a finite subcover $\{Q(z_\alpha, s_\alpha)\}_{\alpha=1}^M$. Applying quantitative clearing-out~(J2) on each $Q(z_\alpha, s_\alpha)$ yields, for all sufficiently large $j$, either $Q(z_\alpha, s_\alpha) \subset \widetilde{\mathcal{O}}_j$ or $Q(z_\alpha, s_\alpha) \subset \widetilde{\mathcal{K}}_j$. The first alternative $Q(z_\alpha, s_\alpha) \subset \widetilde{\mathcal{O}}_j$ is impossible along any subsequence, because $(z_\alpha, s_\alpha) \in S_{12} \times \mathbb{R} \subset \mathcal{K}$ and lower Kuratowski convergence $\widetilde{\mathcal{K}}_j \to \mathcal{K}$ requires $\widetilde{\mathcal{K}}_j \cap Q(z_\alpha, s_\alpha) \neq \emptyset$ for all sufficiently large $j$. Hence $Q(z_\alpha, s_\alpha) \subset \widetilde{\mathcal{K}}_j$ for every $\alpha = 1, \dots, M$ and all large $j$, so $K_{\mathrm{mid}} \subset \bigcup_{\alpha=1}^M Q(z_\alpha, s_\alpha) \subset \mathrm{int}(\widetilde{\mathcal{K}}_j)$, giving $S_{12}^{\mathrm{buf}} \cap B_{7/2}(0) \subset \mathrm{int}(\widetilde{K}_j(s))$ for all $s \in [-3, 3]$. By contradiction and extraction of a convergent subsequence of moving centers $X_j$, both inclusions $(H_1^{\mathrm{buf}} \cup H_2^{\mathrm{buf}}) \cap B_{7/2}(0) \subset \widetilde{\Omega}_{j, X}(s)$ and $S_{12}^{\mathrm{buf}} \cap B_{7/2}(0) \subset \mathrm{int}(\widetilde{K}_{j, X}(s))$ hold uniformly for all $s \in [-3, 3]$, all $X$, and all sufficiently large $j$.
\item[(S2)] \emph{Empty buffered middle slab:} Directly from the interior inclusion $S_{12}^{\mathrm{buf}} \cap B_{7/2}(0) \subset \mathrm{int}(\widetilde{K}_{j, X}(s))$ in~(S1), $\widetilde{\mathcal{M}}_{j, X}(s)$ vanishes identically on the buffered middle slab $S_{12}^{\mathrm{buf}} \cap B_3(0)$ for all $s \in [-2, 2]$.
\item[(S3)] \emph{Splitting into two locally selected subflows:} Since the midplane $Q_{\mathrm{mid}} \subset S_{12}^{\mathrm{buf}}$ stays at distance $\ge d/2 - \beta_0 \ge \frac{7}{16} d_1(\eta_0) > 0$ from $Q_1 \cup Q_2$ and lies strictly inside the empty buffered slab $S_{12}^{\mathrm{buf}}$, splitting $\widetilde{\Omega}_{j, X}(s) \cap B_3(0)$ across $Q_{\mathrm{mid}}$ yields two strictly disjoint open sub-regions whose boundaries form two genuine locally selected forced Brakke subflows $\widetilde{\mathcal{M}}_{j, X}^{(1)}, \widetilde{\mathcal{M}}_{j, X}^{(2)}$ converging to $1|Q_1|$ and $1|Q_2|$ on $B_3(0) \times [-2, 2]$ (with zero boundary terms and zero mergers across $Q_{\mathrm{mid}}$).
\item[(S4)] \emph{Exclusive per-subflow finite-covering parabolic regularity over a buffered projected disk:} Set $\rho := d_1(\eta_0)/5$, so $2\rho = \frac{2}{5} d_1(\eta_0) < \frac{1}{2} d_1(\eta_0) \le d/2$ and $\rho/2 = d_1(\eta_0)/10 > \beta_0$. To guarantee coverage of the entire common projected disk $Q_1 \cap B_2(0)$ together with all covering balls around it despite the parallel offset $d \le d_2(\eta_0) \le 1/4$ of $Q_2$, define for each $i \in \{1, 2\}$ the buffered lifted disk $D_i := \{y \in Q_i : |\pi_{Q_1}(y)| \le 9/4\}$ over $Q_1 \cap \overline{B_{9/4}(0)}$. Every $y \in D_i$ satisfies $|y| \le \sqrt{(9/4)^2 + d^2} \le \sqrt{82}/4 < 2.27$, so $|y| + 2\rho < 2.27 + 0.1 < 3$, keeping every doubled ball $B_{2\rho}(y)$ strictly inside $B_3(0)$ and strictly on the $Q_i$-side of $Q_{\mathrm{mid}}$. For each $i \in \{1, 2\}$, cover $D_i \times \{0\}$ by finitely many balls $B_{\rho/2}(y_{i, \gamma})$ centered at points $y_{i, \gamma} \in D_i$ with spacing $\le d_1(\eta_0)/40$ (so every $z \in B_2(0)$ with $\operatorname{dist}(z, Q_i) < \beta_0$ has $|\pi_{Q_1}(z)| < 2$ and lies in $B_{\rho/2}(y_{i, \gamma})$ for some center with $|\pi_{Q_1}(y_{i, \gamma})| \le 2$, as $\sqrt{(1/16)^2 + (1/40)^2} < 1/10$, and every point $w \in B_{\rho/2}(y_{i, \gamma})$ for such a center satisfies $|\pi_{Q_1}(w)| < 2 + \rho/2 \le 2 + 1/40 < 9/4$). On each doubled cylinder $B_{2\rho}(y_{i, \gamma}) \times [-2\rho^2, 2\rho^2] \Subset B_3(0) \times (-2, 2)$ indexed by $(i, \gamma)$, the opposite subflow $\widetilde{\mathcal{M}}_{j, X}^{(3 - i)}$ is absent from $B_{2\rho}(y_{i, \gamma})$ (since $B_{2\rho}(y_{i, \gamma})$ lies strictly on the $Q_i$-side of $Q_{\mathrm{mid}}$), and we apply Lemma~\ref{lem:translator-compact}(5) \emph{exclusively} to the corresponding selected subflow $\widetilde{\mathcal{M}}_{j, X}^{(i)}$. Because $\widetilde{\mathcal{M}}_{j, X}^{(i)} \rightharpoonup 1|Q_i|$ on $B_3(0) \times [-2, 2]$ with all-time Radon convergence at the prescribed endpoints $s = \pm 2\rho^2$, $\widetilde{\mathcal{M}}_{j, X}^{(i)}$ satisfies all four hypotheses~(R1)--(R4) of Lemma~\ref{lem:translator-compact}(5) uniformly for all large $j$ (including start-time mass $< \frac{3}{2}\omega_8(2\rho)^8$ at $-2\rho^2$, end-time mass $> \frac{1}{2}\omega_8\rho^8$ at $+2\rho^2$, and $c_j r_j(X) + K_{\mathrm{emb}, j} r_j(X) \to 0$). Shrinking each output graphical disk slightly to $Q_i \cap B_{2\rho/5}(y_{i, \gamma})$ (which still covers $D_i$ since $2\rho/5 = \frac{2}{25} d_1(\eta_0) > d_1(\eta_0)/40$ and $\sqrt{(2\rho/5)^2 + (\rho/10)^2} < \rho/2$) and gluing on overlaps over the entire buffered projected disk $Q_1 \cap \overline{B_{9/4}(0)}$ produces two smooth small-slope buffered graphs $\widetilde{S}_{1, X}^{\mathrm{buf}}, \widetilde{S}_{2, X}^{\mathrm{buf}}$ over $Q_1 \cap \overline{B_{9/4}(0)}$ with separation $(1 + o(1)) d$, $\|\nabla u_i\|_{C^0} = o(1)$, $|A_{\widetilde{S}_{i, X}^{\mathrm{buf}}}| = o(1)$, and height within $o(1) d_1(\eta_0) < \beta_0/2$ of $Q_1, Q_2$ respectively.
\item[(S5)] \emph{Exclusion of all remaining boundary in $B_2(0)$ and final restriction:} Every point $z \in B_2(0)$ either satisfies $\operatorname{dist}(z, Q_1 \cup Q_2) \ge \beta_0$ (in which case $z$ lies in the cleared buffered regions $S_{12}^{\mathrm{buf}} \cup H_1^{\mathrm{buf}} \cup H_2^{\mathrm{buf}}$, disjoint from $\partial \widetilde{K}_{j, X}(0)$ by~(S1)--(S2)) or satisfies $\operatorname{dist}(z, Q_i) < \beta_0$ for some $i \in \{1, 2\}$ (in which case $z \in B_{\rho/2}(y_{i, \gamma})$ for some covering center with $|\pi_{Q_1}(y_{i, \gamma})| \le 2$, whose entire ball $B_{\rho/2}(y_{i, \gamma})$ projects into $Q_1 \cap B_{9/4}(0)$, so Lemma~\ref{lem:translator-compact}(5) yields $\partial \widetilde{K}_{j, X}(0) \cap B_{\rho/2}(y_{i, \gamma}) = \widetilde{S}_{i, X}^{\mathrm{buf}} \cap B_{\rho/2}(y_{i, \gamma})$ with zero stray boundary). Hence $\partial \widetilde{K}_{j, X}(0) \cap B_2(0) = (\widetilde{S}_{1, X}^{\mathrm{buf}} \cup \widetilde{S}_{2, X}^{\mathrm{buf}}) \cap B_2(0)$. Restricting the buffered graphs $\widetilde{S}_{i, X}^{\mathrm{buf}}$ to the common projected disk $Q_1 \cap B_2(0)$ only at this conclusion yields the smooth graphs $\widetilde{S}_{1, X}, \widetilde{S}_{2, X}$ over $Q_1 \cap B_2(0)$ satisfying $\partial \widetilde{K}_{j, X}(0) \cap B_2(0) = (\widetilde{S}_{1, X} \cup \widetilde{S}_{2, X}) \cap B_2(0)$ (since $B_2(0) \subset \{|\pi_{Q_1}(\cdot)| < 2\}$).
\item[(S6)] \emph{Full phase recovery by connectedness:} By~(S5), the two smooth graphs $\widetilde{S}_{1, X}, \widetilde{S}_{2, X}$ divide $B_2(0) \setminus (\widetilde{S}_{1, X} \cup \widetilde{S}_{2, X})$ into three connected open regions: the intervening slab $\widetilde{W}_X$ strictly between $\widetilde{S}_{1, X}$ and $\widetilde{S}_{2, X}$ (which contains the nonempty buffered region $S_{12}^{\mathrm{buf}} \cap B_2(0) \subset \mathrm{int}(\widetilde{K}_{j, X}(0))$ from~(S1)) and two outer regions (which contain $H_i^{\mathrm{buf}} \cap B_2(0) \subset \widetilde{\Omega}_{j, X}(0)$ from~(S1)). By connectedness, $\widetilde{W}_X \subset \mathrm{int}(\widetilde{K}_{j, X}(0))$ and both outer regions lie wholly inside $\widetilde{\Omega}_{j, X}(0)$.
\end{enumerate}
Scaling back by $r_j(X)$ yields uniformly over all $X = (x, 0) \in \partial \widehat{K}_j(0) \cap B_{4/3}(0)$ that $\partial \widehat{K}_j(0) \cap B_{2 r_j(X)}(X)$ is the disjoint union of two smooth graphs $S_{1, X}, S_{2, X}$ over $Q_1$ with separation $(1 + o(1)) d\, r_j(X)$, $\|\nabla u_i\|_{C^0} = o(1)$, and $r_j(X)|A_{S_{i, X}}| = o(1)$, enclosing the intervening slab $W_X \subset \mathrm{int}(\widehat{K}_j(0)) \cap B_{3 r_j(X)/2}(X)$ between them with both exterior regions in $\widehat{\Omega}_j(0)$.

We now assemble the medial hypersurface and involution globally on $B_{5/4}(0)$:
\begin{itemize}
\item \emph{Existence, uniqueness, and exclusion of a third nearest point:} For every $x \in \partial \widehat{K}_j(0) \cap B_{4/3}(0)$ (so $x \in S_{1, x}$), because each $S_{i, x}$ is a single smooth small-slope graph ($\|\nabla u_i\|_{C^0} = o(1)$, $r_j(x)|A_{S_{i, x}}| = o(1)$) over a disk of radius $2 r_j(x)$ in $Q_1$ and the separation between $S_{1, x}$ and $S_{2, x}$ is $(1 + o(1)) d\, r_j(x)$ with $d \in [d_1(\eta_0), d_2(\eta_0)] \ll 1$, the Euclidean normal exponential map of each $S_{i, x}$ over the smaller subdisk $B_{7 r_j(x)/4}(x)$ is a global diffeomorphism up to normal distance $r_j(x)$ (well beyond $d_2 r_j(x)$), so on $W_x \subset \mathrm{int}(\widehat{K}_j(0)) \cap B_{3 r_j(x)/2}(x)$ the Euclidean distance functions $d_1, d_2$ to $S_{1, x}, S_{2, x}$ are smooth with $|\nabla(d_1 - d_2)| = 2 + o(1)$, making $M_{j, x} := \{y \in W_x : d_1(y) = d_2(y)\}$ a smooth embedded hypersurface. Along the inward Euclidean normal ray $\gamma_x(t) := x + t\nu_{S_{1, x}}^{\mathrm{in}}(x)$ entering $W_x$ ($t \in [0, \frac{3}{4} d\, r_j(x)]$), we have $d_1(\gamma_x(t)) = t$ (with unique nearest point $x \in S_{1, x}$) while $t \mapsto d_2(\gamma_x(t))$ starts at $(1 + o(1)) d\, r_j(x)$ and decreases strictly with derivative $-1 + o(1) < -1/2$, crossing $t$ at a unique $t_*(x) = (\frac{1}{2} + o(1)) d\, r_j(x) \le \frac{2}{3} d_2 r_j(x) \ll \frac{1}{2} r_j(x) \le \operatorname{dist}(\gamma_x(t_*(x)), \partial B_{2 r_j(x)}(x))$. Thus $B_{t_*(x)}(\gamma_x(t_*(x))) \Subset B_{2 r_j(x)}(x)$, so no remote sheet of $\partial \widehat{K}_j(0) \setminus B_{2 r_j(x)}(x)$ can compete, and $m(x) := \gamma_x(t_*(x)) \in M_{j, x}$ is the \emph{unique} point in $\mathrm{int}(\widehat{K}_j(0))$ having $x$ as one of its nearest points on $\partial \widehat{K}_j(0)$ together with a second distinct nearest point, namely the unique point $\iota(x) := \pi_2(m(x)) \in S_{2, x}$.
\item \emph{Global cut-locus agreement and closedness in $B_{5/4}(0)$:} Take any $y \in \mathrm{int}(\widehat{K}_j(0)) \cap B_{5/4}(0)$ and let $x \in \partial \widehat{K}_j(0)$ realize $\operatorname{dist}(y, \partial \widehat{K}_j(0))$. Since $\widehat{K}_j(0) \cap B_2(0) \subset \{|x_8| \le \tau_j\}$, we have $|y - x| \le 2\tau_j$ and $x \in B_{4/3}(0)$, so $y$ lies on the inward normal ray $\gamma_x(t)$ with $t \le t_*(x)$ (since $\gamma_x$ hits $S_{2, x}$ beyond $t_*(x)$), with equality $t = t_*(x)$ if and only if $y$ has a second nearest point on $\partial \widehat{K}_j(0)$ (namely $\iota(x)$). Consequently, every local patch $M_{j, x} \cap B_{5/4}(0)$ coincides identically with the intrinsic global two-nearest-point locus $M_j := \{y \in \mathrm{int}(\widehat{K}_j(0)) \cap B_{5/4}(0) : y \text{ has at least two nearest points on } \partial \widehat{K}_j(0)\}$ intersected with $B_{3 r_j(x)/2}(x)$, overlapping patches agree identically even when $r_j(x) \neq r_j(x')$, and $M_j$ is a smooth embedded hypersurface closed as a subset of $B_{5/4}(0)$: if $y_k \in M_j \to y_* \in B_{5/4}(0)$ and $x_* \in \partial \widehat{K}_j(0) \cap B_{4/3}(0)$ is a nearest point of $y_*$, then $|y_* - x_*| \le t_*(x_*) \ll \frac{3}{2} r_j(x_*)$, so $y_k \in M_{j, x_*}$ for all large $k$ gives $d_1(y_*) = d_2(y_*) > 0$ and places $y_* \in M_{j, x_*} \subset M_j$.
\item \emph{Exact domain-preserving involution and Weingarten Jacobian:} Set $\sigma_j := 2 d_2(\eta_0)\sup_x r_j(x) \to 0$ and define $U_j := \{x \in \partial \widehat{K}_j(0) \cap B_{5/4}(0) : m(x) \in M_j \cap B_{1.22}(0)\}$. For every $x \in U_j$, since $|\iota(x) - m(x)| = t_*(x) \le \sigma_j/2 \to 0$, we have $|\iota(x)| \le 1.22 + \sigma_j/2 < 5/4$ (for large $j$) and $m(\iota(x)) = m(x) \in M_j \cap B_{1.22}(0)$, so $\iota(x) \in U_j$ and $\iota : U_j \to U_j$ is an exact fixed-point-free involution ($\iota \circ \iota = \mathrm{id}_{U_j}$). On each patch $M_{j, X}$, letting $t_i(y) := d_i(y) = (\frac{1}{2} + o(1)) d\, r_j(X)$ and $n_i(y) := \nabla d_i(y)$ (unit vector from $\pi_i(y)$ to $y$, with local shape-operator sign convention $A_{S_{i, X}} := -Dn_i$ on $T S_{i, X}$), the exact differential of the nearest-point projection $\pi_i : M_{j, X} \to S_{i, X}$ is
\[
D\pi_i(y)\big|_{T_y M_j} = \big(I - t_i(y) A_{S_{i, X}}(\pi_i(y))\big)^{-1} \circ P_{T_{\pi_i(y)} S_{i, X}}\big|_{T_y M_j}.
\]
Because the unit normal $\nu_{M_j}(y) = \frac{n_1(y) - n_2(y)}{|n_1(y) - n_2(y)|}$ of the equidistant locus $\{d_1 = d_2\}$ bisects $n_1(y)$ and $-n_2(y)$, the two tangent-projection angle factors are identically equal: $|\det(P_{T_{\pi_1(y)} S_{1, X}}|_{T_y M_j})| = |\langle n_1(y), \nu_{M_j}(y) \rangle| = |\langle -n_2(y), \nu_{M_j}(y) \rangle| = |\det(P_{T_{\pi_2(y)} S_{2, X}}|_{T_y M_j})| = 1 + o(1)$, while $t_i(y)|A_{S_{i, X}}| = o(1)$. Thus the projection-angle factors cancel identically in $J\iota = (J\pi_2)(J\pi_1)^{-1} = 1 + o(1)$ uniformly on $U_j$. Finally, the two-segment arc $\gamma_x := [x, m(x)] \cup [m(x), \iota(x)] \subset \widehat{K}_j(0)$ has length $\le \sigma_j \to 0$ and crosses $M_j$ transversely at the single point $m(x)$.
\end{itemize}

Choose $\rho_j \in (1.04, 1.06)$ by Sard's theorem so $\partial B_{\rho_j}(0)$ meets both $\partial \widehat{K}_j(0)$ and $M_j$ transversely, and pass to a subsequence with $\rho_j \to \rho_0 \in [1.04, 1.06]$. Let $\Omega_j^{\mathrm{out}, \rho_j}$ be the connected component of $\widehat{\Omega}_j(0) \cap B_{\rho_j}(0)$ containing $\Omega_j^{\mathrm{out}}$; because $\widehat{K}_j(0) \cap B_2(0) \subset \{|x_8| \le \tau_j\}$, $\Omega_j^{\mathrm{out}, \rho_j}$ contains both caps $\{x_8 > \tau_j\} \cap B_{\rho_j}(0)$ and $\{x_8 < -\tau_j\} \cap B_{\rho_j}(0)$. Moreover, setting $\delta_j := (\int_{-15}^{15} \mathbf{F}_\zeta(\mathcal{M}_j(s), 2|P_0|)\, ds)^{1/2} \to 0$, Chebyshev selects $s_j^- \in (-\delta_j, 0)$ and $s_j^+ \in (0, \delta_j)$ with $\mathbf{F}_\zeta(\mathcal{M}_j(s_j^\pm), 2|P_0|) \le \delta_j \to 0$; testing the forced Brakke inequality with $\varphi = \psi^2$ ($\psi \in C_c^2(B_{7/2}(0))$) and using the uniform mass bound~\eqref{eq:b-ball-del} gives $\frac{d}{ds}\int \psi^2\, d\mathcal{M}_j(s) \le C(\psi)$ and hence $\mathcal{M}_j(0) \rightharpoonup 2|P_0|$ as Radon measures on $B_{7/2}(0)$ (so $\mathcal{H}^8_{g_j}(\partial \widehat{K}_j(0) \cap B_{\rho_j}(0)) \to 2\omega_8 \rho_0^8$ and, since $2|P_0|(\partial B_{\rho_0}(0)) = 0$ and $\sigma_j \to 0$, $\mathcal{H}^8_{g_j}(\partial \widehat{K}_j(0) \cap (B_{\rho_j}(0) \setminus B_{\rho_j - \sigma_j}(0))) \to 0$).

Now $M_j \cap B_{\rho_j}(0) = M_j^1 \sqcup \dots \sqcup M_j^L$ is a finite disjoint union of properly embedded connected smooth hypersurfaces in $B_{\rho_j}(0)$, each separating $B_{\rho_j}(0)$ into two open sides $U_+^\alpha \sqcup U_-^\alpha$. For every $x \in \partial \Omega_j^{\mathrm{out}, \rho_j} \cap B_{\rho_j - \sigma_j}(0) \subset \partial \widehat{K}_j(0) \cap B_{\rho_j - \sigma_j}(0) \subset U_j$, $\gamma_x \subset B_{\rho_j}(0)$ crosses a unique $M_j^\alpha$ once at $m(x)$, placing $x$ and $\iota(x)$ in opposite open sides of $M_j^\alpha$; since $\Omega_j^{\mathrm{out}, \rho_j} \subset B_{\rho_j}(0) \setminus M_j^\alpha$ is connected, $\iota(x) \notin \partial \Omega_j^{\mathrm{out}, \rho_j}$. Hence $\partial \Omega_j^{\mathrm{out}, \rho_j} \cap B_{\rho_j - \sigma_j}(0)$ and $\iota(\partial \Omega_j^{\mathrm{out}, \rho_j} \cap B_{\rho_j - \sigma_j}(0))$ are disjoint subsets of $\partial \widehat{K}_j(0) \cap B_{\rho_j}(0)$, giving $\mathcal{H}^8_{g_j}(\partial \Omega_j^{\mathrm{out}, \rho_j} \cap B_{\rho_j - \sigma_j}(0)) \le (\frac{1}{2} + o(1))\mathcal{H}^8_{g_j}(\partial \widehat{K}_j(0) \cap B_{\rho_j}(0))$. Testing unweighted inward $\mathcal{F}_{c_j}$-minimality (Lemma~\ref{lem:translator-compact}(3)) on $B_{1.1}(0)$ with $E_j := (\widehat{\Omega}_j(0) \setminus B_{\rho_j}(0)) \cup \Omega_j^{\mathrm{out}, \rho_j} \subset \widehat{\Omega}_j(0)$ (whose only boundary on $\partial B_{\rho_j}(0)$ lies in $\{|x_8| \le \tau_j\}$ with area $O(\tau_j) \to 0$, and whose interior boundary in $B_{\rho_j}(0)$ differs from $\partial \Omega_j^{\mathrm{out}, \rho_j} \cap B_{\rho_j - \sigma_j}(0)$ by at most $\mathcal{H}^8_{g_j}(\partial \widehat{K}_j(0) \cap (B_{\rho_j}(0) \setminus B_{\rho_j - \sigma_j}(0))) \to 0$) and letting $j \to \infty$ gives $2\omega_8 \rho_0^8 \le \omega_8 \rho_0^8$, a contradiction.

\emph{Step B2 (Exclusion of stray phase components of $\widehat{\Omega}_j(s) \cap B_{1/2}(0)$ reaching $B_{3/8}(0)$).}
For any $s \in [-1, 1]$, let $W$ be any connected component of $\widehat{\Omega}_j(s) \cap B_{1/2}(0)$ disjoint from both outer caps $\{x_8 > \tau_j\} \cap B_{1/2}(0)$ and $\{x_8 < -\tau_j\} \cap B_{1/2}(0)$. Then $W \subset B_{1/2}(0) \cap \{|x_8| \le \tau_j\}$, so $\operatorname{Vol}_{g_j}(W) \le (1 + o_j(1))\, 2\tau_j \omega_8 (1/2)^8 \to 0$. Suppose for contradiction there exists $y_0 \in W \cap B_{3/8}(0)$, and set $V(r) := \operatorname{Vol}_{g_j}(W \cap B_r(y_0)) > 0$ for $r \in (0, 1/16)$ (so $B_r(y_0) \Subset B_{1/2}(0)$). Because $\mathrm{Sing}(\partial \widehat{\Omega}_j(s))$ has $\dim_{\mathcal{H}} \le 1$ (hence $\mathcal{H}^8 = 0$) and $\mathrm{Reg}(\partial \widehat{\Omega}_j(s))$ locally separates $\widehat{\Omega}_j(s)$ from $\mathrm{int}(\widehat{K}_j(s))$, $\partial^* W \cap B_r(y_0)$ is disjoint from $\partial^*(\widehat{\Omega}_j(s) \setminus W) \cap B_r(y_0)$ up to $\mathcal{H}^8$-null sets. Applying unweighted inward $\mathcal{F}_{c_j}$-minimality (Lemma~\ref{lem:translator-compact}(3)) to $E := \widehat{\Omega}_j(s) \setminus (W \cap B_r(y_0)) \subset \widehat{\Omega}_j(s)$ gives $\mathrm{Per}_{g_j}(W; B_r(y_0)) \le \mathcal{H}^8_{g_j}(W \cap \partial B_r(y_0)) + c_j V(r)$ for a.e.\ $r \in (0, 1/16)$. Since $|\nabla^{g_j} r|_{g_j} = 1 + o_j(1)$ uniformly on $B_{1/2}(0)$ (for coordinate radius $r(x) = |x - y_0|$), the Riemannian coarea formula gives $V'(r) = \int_{W \cap \partial B_r(y_0)} |\nabla^{g_j} r|_{g_j}^{-1}\, d\mathcal{H}^8_{g_j} = (1 + o_j(1))\mathcal{H}^8_{g_j}(W \cap \partial B_r(y_0))$; adding $\mathcal{H}^8_{g_j}(W \cap \partial B_r(y_0))$ to both sides and applying the $g_j$-isoperimetric inequality in $B_{1/2}(0)$ yields, for all sufficiently large $j$,
\[
c_{\mathrm{iso}} V(r)^{8/9} \le \mathrm{Per}_{g_j}(W \cap B_r(y_0)) \le 2(1 + o_j(1)) V'(r) + c_j V(r) \le 3 V'(r) + c_j V(r).
\]
For large $j$ ($c_j \omega_9^{1/9} < \frac{1}{2} c_{\mathrm{iso}}$), this gives $V'(r) \ge \frac{c_{\mathrm{iso}}}{6} V(r)^{8/9}$ a.e., hence $\frac{d}{dr}(V(r)^{1/9}) \ge \frac{c_{\mathrm{iso}}}{54}$ and $V(1/16) \ge (c_{\mathrm{iso}}/864)^9 > 0$, contradicting $V(1/16) \le \operatorname{Vol}_{g_j}(W) \le (1 + o_j(1))\, 2\tau_j \omega_8 (1/2)^8 \to 0$. Combined with Step~B1 (which keeps the top-cap and bottom-cap components $\Omega_j^+(s)$ and $\Omega_j^-(s)$ of $\widehat{\Omega}_j(s) \cap B_{1/2}(0)$ strictly disjoint inside $B_{1/2}(0) \subset B_1(0)$), every point of $\widehat{\Omega}_j(s) \cap B_{3/8}(0)$ lies in $\Omega_j^+(s) \sqcup \Omega_j^-(s)$ for all $s \in [-1, 1]$.

\emph{Step B3 (Open space-time splitting and exact Brakke subflows with zero mergers).}
On $Q := B_{3/8}(0) \times (-1/2, 1/2)$, define $\mathcal{O}_j^\pm := \{(x, s) \in Q : x \in \Omega_j^\pm(s)\}$. By Steps~B1--B2, $\mathcal{O}_j^+ \cap \mathcal{O}_j^- = \emptyset$ and $\mathcal{O}_j^+ \sqcup \mathcal{O}_j^- = \mathcal{O}_j \cap Q$. Moreover, both $\mathcal{O}_j^+$ and $\mathcal{O}_j^-$ are \emph{open} in $Q$: if $(x_0, s_0) \in \mathcal{O}_j^+$, pick $B_\rho(x_0) \times (s_0 - \rho^2, s_0 + \rho^2) \Subset \mathcal{O}_j \cap Q$; for $s \ge s_0$, monotonicity gives $B_\rho(x_0) \subset \Omega_j^+(s_0) \subset \Omega_j^+(s)$, while for $s < s_0$, connectedness of $B_\rho(x_0) \subset (\Omega_j^+(s) \sqcup \Omega_j^-(s))$ forces $B_\rho(x_0) \subset \Omega_j^+(s)$ (since $B_\rho(x_0) \subset \Omega_j^-(s) \subset \Omega_j^-(s_0)$ would contradict $x_0 \in \Omega_j^+(s_0)$). Consequently, on the smooth space-time regular hypersurface $\mathrm{Reg}(\partial \mathcal{O}_j) \cap Q$ (which locally separates $\mathcal{O}_j$ from $\mathcal{K}_j$), the label $+$ or $-$ is locally constant in space and time: $\mathrm{Reg}(\partial \mathcal{O}_j) \cap Q = \mathcal{R}_j^+ \sqcup \mathcal{R}_j^-$ splits into two disjoint open-and-closed space-time regular hypersurfaces, with $\partial \mathcal{O}_j^+ \cap \partial \mathcal{O}_j^- \cap Q \subset \mathrm{Sing}(\partial \mathcal{O}_j)$. Working in product coordinates $(x, z)$ on $\widehat{M}^8 \times \mathbb{R}$ (in which the downward translation trajectories $s \mapsto (x, z - s/\tilde\varepsilon_j)$ of $\partial \widetilde{\Omega}_{\varepsilon_j}$ are straight vertical lines) and using convexity of $B_{3/8}(0)$ in the rescaled chart, each vertical translation trajectory intersects $Q = B_{3/8}(0) \times (-1/2, 1/2)$ in at most one connected time interval, so the $+$ and $-$ labels are uniquely well-defined on the open subset $W_j \subset \mathrm{Reg}(\partial \widetilde{\Omega}_{\varepsilon_j})$ swept through $Q$, splitting $W_j = W_j^+ \sqcup W_j^-$ into two disjoint open-and-closed subsets of $W_j$ whose relative boundaries inside the swept open region of $\partial \widetilde{\Omega}_{\varepsilon_j}$ lie in $\mathrm{Sing}(\partial \widetilde{\Omega}_{\varepsilon_j})$ ($\dim_{\mathcal{H}} \le 1$, so $\mathcal{H}^7(\mathrm{Sing}) = 0$). For any compactly supported smooth field $Y \in C_c^\infty(B_{3/8}(0); T B_{3/8}(0))$ (so artificial spatial boundary contributions vanish identically), cover the compact set $\mathrm{Sing}(\partial \widehat{\Omega}_j(s)) \cap \mathrm{supp}(Y)$ by finitely many balls $\{B_{r_\ell}\}$ with $\sum r_\ell^7 < \eta \to 0$ and multiply $Y$ by radial cutoffs $\chi_\eta$ equal to $0$ on $\bigcup B_{r_\ell}$ and $1$ outside $\bigcup B_{2 r_\ell}$ ($|\nabla \chi_\eta| \le 2/r_\ell$); by the uniform ball-deletion growth bound~\eqref{eq:b-ball-del}, the cutoff error in~\eqref{eq:trans-first-var} is at most $C\|Y\|_{L^\infty}\sum r_\ell^{-1}\cdot 20\omega_9 (2r_\ell)^8 \le C'\|Y\|_{L^\infty}\sum r_\ell^7 < C'\|Y\|_{L^\infty}\eta \to 0$. Restricting to the $+$ (resp.\ $-$) piece via a partition of unity on $W_j^+ \sqcup W_j^-$ away from $\bigcup B_{r_\ell}$ and letting $\eta \downarrow 0$ proves that $\Sigma_j^+(s)$ and $\Sigma_j^-(s)$ separately satisfy the exact spatial first variation~\eqref{eq:trans-first-var} on $B_{3/8}(0)$ and (testing with $Y = -\frac{1}{\tilde\varepsilon_j}\varphi \partial_z$ using the rescaled regularization parameter $\tilde\varepsilon_j := \lambda_j \varepsilon_j$, $\operatorname{supp}(\varphi) \Subset Q$) the exact time-dependent forced Brakke equality~\eqref{eq:trans-brakke} on $Q$ with zero boundary terms and zero mergers, with $\Sigma_j^+(s) + \Sigma_j^-(s) = \mathcal{M}_j(s) \llcorner B_{3/8}(0)$ and $\Sigma_j^\pm(s) \le \mathcal{M}_j(s)$.

\emph{Step B4 (Uniform parabolic $C^{2,\alpha}$ graphical sheeting on $B_{1/4}(0) \times [-1/16, 1/16]$).}
Using the uniform local mass-ratio bound~\eqref{eq:b-ball-del} ($\Sigma_j^\pm(s)(B_r(x)) \le 20\omega_9 r^8$) and aligned rescaled Nash embeddings as in Lemma~\ref{lem:translator-compact}(4), passing to a subsequence $\Sigma_j^\pm \rightharpoonup \mathcal{M}_\infty^\pm$ on $Q = B_{3/8}(0) \times (-1/2, 1/2)$ as unforced integral Brakke flows in $\mathbb{R}^9 \times \{0\}$ with Radon measure convergence $\Sigma_j^\pm(s) \rightharpoonup \mathcal{M}_\infty^\pm(s)$ for every $s \in (-1/2, 1/2)$, and $\mathcal{M}_\infty^+(s) + \mathcal{M}_\infty^-(s) = 2|P_0| \llcorner B_{3/8}(0)$ for a.e.\ $s \in (-1/2, 1/2)$---hence for \emph{every} $s \in (-1/2, 1/2)$ by bracketing any exceptional time $s$ between good times $s_- < s < s_+$ in the integrated Brakke inequality against nonnegative $\varphi \in C_c^2(B_{3/8}(0); [0, \infty))$ (as in Lemma~\ref{lem:translator-compact}(5)). Fix any ball $B_r(x_0) \subset B_{3/8}(0)$ centered on $P_0$ ($r > 0$) and any $s \in (-1/2, 1/2)$, and pick any smaller concentric radius $r' \in (0, r)$. For all sufficiently large $j$ (so $2\tau_j < r'$), every vertical segment $\{x'\} \times [-2\tau_j, 2\tau_j]$ ($x' \in P_0 \cap B_{r' - 2\tau_j}(x_0)$) stays inside $B_{r'}(x_0)$, joins $\Omega_j^-(s)$ to $\Omega_j^+(s)$, and thus meets both $\partial \Omega_j^-(s)$ and $\partial \Omega_j^+(s)$; orthogonal projection onto $P_0$ yields $\Sigma_j^\pm(s)(\overline{B_{r'}(x_0)}) \ge \Sigma_j^\pm(s)(B_{r'}(x_0)) \ge (1 - o_j(1))\omega_8(r' - 2\tau_j)_+^8 \to \omega_8 (r')^8$. By upper semicontinuity of weak Radon convergence on the compact ball $\overline{B_{r'}(x_0)} \subset B_r(x_0)$, $\mathcal{M}_\infty^\pm(s)(B_r(x_0)) \ge \mathcal{M}_\infty^\pm(s)(\overline{B_{r'}(x_0)}) \ge \limsup_{j \to \infty} \Sigma_j^\pm(s)(\overline{B_{r'}(x_0)}) \ge \omega_8 (r')^8$; letting $r' \uparrow r$ yields $\mathcal{M}_\infty^\pm(s)(B_r(x_0)) \ge \omega_8 r^8$ for every such ball and every $s \in (-1/2, 1/2)$, which combined with $\mathcal{M}_\infty^+(s) + \mathcal{M}_\infty^-(s) = 2|P_0| \llcorner B_{3/8}(0)$ forces $\mathcal{M}_\infty^+(s) = \mathcal{M}_\infty^-(s) = 1|P_0| \llcorner B_{3/8}(0)$ at \emph{every} $s \in (-1/2, 1/2)$ (in particular at every prescribed endpoint time $t_\alpha \pm 2\rho^2$ below). Set $\rho := 1/32$ and cover the compact cylinder $(P_0 \cap \overline{B_{9/32}(0)}) \times [-1/16, 1/16]$ by finitely many smaller open parabolic cylinders $(P_0 \cap B_{3\rho/8}(y_\alpha)) \times (t_\alpha - \rho^2/4, t_\alpha + \rho^2/4)$ centered at $(y_\alpha, t_\alpha) \in (P_0 \cap \overline{B_{9/32}(0)}) \times [-1/16, 1/16]$. For each $\alpha$, the closed doubled cylinder $\overline{B_{2\rho}(y_\alpha)} \times [t_\alpha - 2\rho^2, t_\alpha + 2\rho^2] = \overline{B_{1/16}(y_\alpha)} \times [t_\alpha - 1/512, t_\alpha + 1/512]$ lies strictly inside the open cylinder $Q = B_{3/8}(0) \times (-1/2, 1/2)$ (since $9/32 + 1/16 = 11/32 < 3/8$ and $1/16 + 1/512 < 1/2$), so $\Sigma_j^\pm$ satisfy~\eqref{eq:trans-first-var}--\eqref{eq:trans-brakke} across the entire closed interval $[t_\alpha - 2\rho^2, t_\alpha + 2\rho^2]$. Since $\Sigma_j^\pm \rightharpoonup 1|P_0|$ on $Q$, for all sufficiently large $j$ both locally selected subflows $\Sigma_j^+$ and $\Sigma_j^-$ (restrictions of the open connected components $\Omega_j^\pm(s)$ of $\widehat{\Omega}_j(s) \cap B_{1/2}(0)$ to $B_{2\rho}(y_\alpha)$, directly admissible in Lemma~\ref{lem:translator-compact}(5)) satisfy all four hypotheses~(R1)--(R4) of Lemma~\ref{lem:translator-compact}(5) on every doubled cylinder $B_{2\rho}(y_\alpha) \times [t_\alpha - 2\rho^2, t_\alpha + 2\rho^2]$ (with start-time mass $< \frac{3}{2}\omega_8(2\rho)^8$ at $t_\alpha - 2\rho^2$ and end-time mass $> \frac{1}{2}\omega_8\rho^8$ at $t_\alpha + 2\rho^2$), yielding smooth graphs over $P_0$ on $B_{\rho/2}(y_\alpha) \times [t_\alpha - \rho^2/4, t_\alpha + \rho^2/4]$. Because $\Sigma_j^\pm(s) \cap B_{11/32}(0) \subset \{|x_8| \le \tau_j\}$ with $\tau_j < \rho/4$ for large $j$, over each covering disk $P_0 \cap B_{3\rho/8}(y_\alpha)$ the entire graph image lies inside $B_{\rho/2}(y_\alpha)$ (since $\sqrt{(3/8)^2 + (1/4)^2} < 1/2$); restricting each local graph to the covering cylinder $(P_0 \cap B_{3\rho/8}(y_\alpha)) \times (t_\alpha - \rho^2/4, t_\alpha + \rho^2/4)$ and gluing on overlaps over the buffered projected disk $P_0 \cap B_{9/32}(0)$ assembles two smooth ordered graphs $x_8 = u_j^-(x', s) < u_j^+(x', s)$ over $P_0 \cap B_{9/32}(0)$ (whose restrictions to $B_{1/4}(0) \subset \{|\pi_{P_0}(\cdot)| < 1/4 < 9/32\}$ at the conclusion coincide identically with $\Sigma_j^\pm(s) \cap B_{1/4}(0)$, with strict inequality $u_j^- < u_j^+$ everywhere because Lemma~\ref{lem:translator-compact}(5) guarantees that every point of $\mathrm{graph}\, u_j^\pm(\cdot, s)$ is a smooth regular point of the full translator $\partial \widehat{\Omega}_j(s)$, strictly disjoint from all other components of $\partial \widehat{\Omega}_j(s)$) satisfying $\|u_j^\pm\|_{C^{2,\alpha}_{\mathrm{par}}((P_0 \cap B_{9/32}(0)) \times [-1/16, 1/16])} \to 0$. This contradicts the negation of~(2) and completes the proof.
\end{proof}

\begin{lemma}[Optimal regularity, multiplicity one, and zero slits]\label{lem:mcf-reg}
For every $c \in (0, c_0)$, let $\Gamma^{(c)} := \partial \Omega_\infty^{(c)}$. Then:
\begin{enumerate}
\item $\Gamma^{(c)}$ is a closed, strongly stable (i.e., stable for $\mathcal{F}_c$ on $\mathrm{Reg}(\Gamma^{(c)})$ without volume constraint), multiplicity-$1$, optimal-regularity CMC hypersurface in $\mathrm{int}(\widehat{U}) \setminus \overline{E_{c_0}}$ with constant outward $g$-mean curvature $H_g^{\mathrm{out}}(\Gamma^{(c)}) \equiv c$ on $\mathrm{Reg}(\Gamma^{(c)})$, finitely many isolated singular points, and multiplicity-$1$ regular tangent cones at every singular point;
\item \emph{Zero slits:} $\Omega_\infty^{(c)} = \mathrm{int}(\overline{\Omega_\infty^{(c)}})$.
\end{enumerate}
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:forced-mcf}(3), the full-measure set $\mathcal{T} \subset (0, \infty)$ satisfies $\mu_t^{(c)} = |\partial^* \Omega_t^{(c)}|$ and $\mu_t^{(c)}(\widehat{U}) = \mathrm{Per}_g(\Omega_t^{(c)}) \le \mathcal{F}_c(E_{c_0})$ for all $t \in \mathcal{T}$, with $\int_0^\infty \int_{\widehat{U}} |H_g^{\mathrm{out}} - c|^2\, d\mu_t^{(c)}\, dt \le \mathcal{F}_c(E_{c_0}) < \infty$. Covering $[1, \infty)$ by the bounded-overlap intervals $[3n - 2, 3n + 2]$ and applying Chebyshev's inequality on $[3n - 1, 3n + 1]$, we select a sequence $t_n \to \infty$ with $t_n \in \mathcal{T}$ such that (passing to a further subsequence for summability)
\[
\sum_{n=1}^\infty \int_{t_n - 1}^{t_n + 1} \int_{\widehat{U}} |H_g^{\mathrm{out}} - c|^2\, d\mu_t^{(c)}\, dt < \infty \qquad \text{and} \qquad \int_{\widehat{U}} |H_g^{\mathrm{out}} - c|^2\, d\mu_{t_n}^{(c)} \xrightarrow{n \to \infty} 0.
\]
By Allard's integral varifold compactness theorem~\cite{All72}, passing to a subsequence, $\mu_{t_n}^{(c)} \rightharpoonup V_\infty^{(c)}$ where $V_\infty^{(c)}$ is an integral $7$-varifold supported in $\overline{\Omega_\infty^{(c)}} \setminus \Omega_1^{(c)} \subset \mathrm{int}(\widehat{U}) \setminus \overline{E_{c_0}}$ (since $\overline{E_{c_0}} \Subset \Omega_1^{(c)} \subset \Omega_{t_n}^{(c)}$ by Lemma~\ref{lem:forced-mcf}(1)). Using unit density $\mu_{t_n}^{(c)} = |\partial^* \Omega_{t_n}^{(c)}|$ and Cauchy--Schwarz at $t_n$, for every $X \in C_c^\infty(\widetilde{U}; T\widetilde{U})$,
\[
\delta_g V_\infty^{(c)}(X) = \lim_{n \to \infty} \delta_g \mu_{t_n}^{(c)}(X) = -\lim_{n \to \infty} \int_{\widehat{U}} c \langle X, \nu_{\Omega_{t_n}^{(c)}} \rangle\, d\mu_{t_n}^{(c)} = -c \int_{\Omega_\infty^{(c)}} \operatorname{div}_g X\, dV_g,
\]
so $|\vec{H}_g(V_\infty^{(c)})|_g \le c$ globally (as $|\partial^* \Omega_\infty^{(c)}| \le \|V_\infty^{(c)}\|$). Furthermore, by inward $\mathcal{F}_c$-minimality of $\Omega_t^{(c)}$ and monotonicity of $\operatorname{Vol}_g(\Omega_t^{(c)}) \uparrow \operatorname{Vol}_g(\Omega_\infty^{(c)})$, the function $t \mapsto \mathrm{Per}_g(\Omega_t^{(c)}) = \mathcal{F}_c(\Omega_t^{(c)}) - c\operatorname{Vol}_g(\Omega_t^{(c)})$ is non-increasing on $(0, \infty)$ and converges to $P_\infty := \lim_{t \to \infty}\mathcal{F}_c(\Omega_t^{(c)}) - c\operatorname{Vol}_g(\Omega_\infty^{(c)}) = \|V_\infty^{(c)}\|(\widehat{U})$ as $t \to \infty$. Because $\mu_\tau^{(c)}(\widehat{U}) = \mathrm{Per}_g(\Omega_\tau^{(c)})$ at all continuity times $\tau \in \mathcal{T}_0$ and $\mu_t^{(c)} = \lim_{\mathcal{T}_0 \ni \tau \uparrow t} \mu_\tau^{(c)}$ at every exceptional time $t \notin \mathcal{T}_0$, the total masses $\mu_{t_n + s}^{(c)}(\widehat{U})$ are squeezed between nearby good-time values $\mathrm{Per}_g(\Omega_{t_n - 2}^{(c)})$ and $\mathrm{Per}_g(\Omega_{t_n + 2}^{(c)})$ and therefore converge to $\|V_\infty^{(c)}\|(\widehat{U})$ uniformly for \emph{every} $s \in [-1, 1]$. To establish $L^1$-in-time varifold convergence directly at fixed $c > 0$ and fixed metric $g$ (without invoking Lemma~\ref{lem:translator-compact}(4)(J1)): for any $\phi \in C_c^2(\widetilde{U}; [0, \infty))$ and every $s \in [-1, 1]$, integrating the forced Brakke inequality between $t_n$ and $t_n + s$ (using $\vec{v} = \vec{H}_g - c\nu$ and Cauchy--Schwarz against the uniform mass bound $\mathcal{F}_c(E_{c_0})$) bounds $\int \phi\, d\mu_{t_n + s}^{(c)} - \int \phi\, d\mu_{t_n}^{(c)}$ above (for $s > 0$) and below (for $s < 0$) by $C(\phi)\big(\int_{t_n-1}^{t_n+1}\int |H_g^{\mathrm{out}} - c|^2\, d\mu_t^{(c)}\, dt\big)^{1/2} \to 0$; combining this with total mass convergence $\mu_{t_n + s}^{(c)}(\widehat{U}) \to \|V_\infty^{(c)}\|(\widehat{U})$ (applying the same bound to $\|\phi\|_\infty - \phi$ on $\widehat{U}$) yields Radon measure convergence $\mu_{t_n + s}^{(c)} \rightharpoonup V_\infty^{(c)}$ for \emph{every} $s \in [-1, 1]$. By summability of $\int_{-1}^1 \int_{\widehat{U}} |H_g^{\mathrm{out}} - c|^2\, d\mu_{t_n + s}^{(c)}\, ds$ and Borel--Cantelli, for a.e.\ $s \in [-1, 1]$ we have $\int_{\widehat{U}} |H_g^{\mathrm{out}} - c|^2\, d\mu_{t_n + s}^{(c)} \to 0$ (hence uniform $L^1$ first-variation bounds in $(\widetilde{U}, g)$), so Allard's varifold compactness theorem gives full varifold convergence $\mu_{t_n + s}^{(c)} \rightharpoonup V_\infty^{(c)}$ for a.e.\ $s \in [-1, 1]$, and dominated convergence yields $\int_{-1}^1 \mathbf{F}_\phi(\mu_{t_n + s}^{(c)} \times \mathbb{R},\, V_\infty^{(c)} \times \mathbb{R})\, ds \to 0$ for every $\phi \in C_c^\infty(\widehat{M}^8 \times \mathbb{R}; [0, 1])$. Finally, for each fixed $n$, Lemma~\ref{lem:forced-mcf}(3) Step~3f gives varifold convergence $\Sigma_{\varepsilon_j}(t_n + s) \rightharpoonup \mu_{t_n + s}^{(c)} \times \mathbb{R}$ for a.e.\ $s \in [-1, 1]$ as $\varepsilon_j \downarrow 0$ with uniform unit-height mass bound, so dominated convergence yields $\int_{-1}^1 \mathbf{F}_\phi(\Sigma_{\varepsilon_j}(t_n + s),\, \mu_{t_n + s}^{(c)} \times \mathbb{R})\, ds \to 0$; choosing $\varepsilon_n = \varepsilon_{j(n)} \downarrow 0$ diagonally produces $9$-dimensional translator flows $\mathcal{M}_n(s) := \Sigma_{\varepsilon_n}(t_n + s)$ satisfying $\int_{-1}^1 \mathbf{F}_\phi(\mathcal{M}_n(s),\, V_\infty^{(c)} \times \mathbb{R})\, ds \to 0$ for every compactly supported smooth cutoff $\phi$ (diagonalizing over a countable exhaustion of compactly supported cutoffs). Write $K_t := \widehat{M}^8 \setminus \Omega_t^{(c)}$ and $K_\infty := \widehat{M}^8 \setminus \Omega_\infty^{(c)}$.

\emph{Step 0: Support identification ($\partial \Omega_\infty^{(c)} = \mathrm{spt}\|V_\infty^{(c)}\|$).}
If $x_0 \notin \partial \Omega_\infty^{(c)}$, then either $B_r(x_0) \Subset \Omega_\infty^{(c)}$ (so by compactness $B_r(x_0) \subset \Omega_{t_n}^{(c)}$ for all large $n$, giving $\mu_{t_n}^{(c)}(B_r(x_0)) = 0$) or $B_r(x_0) \cap \overline{\Omega_\infty^{(c)}} = \emptyset$ (so $\mu_{t_n}^{(c)}(B_r(x_0)) = 0$ for all $n$); hence $\mathrm{spt}\|V_\infty^{(c)}\| \subset \partial \Omega_\infty^{(c)}$. Conversely, suppose $x_0 \in \partial \Omega_\infty^{(c)} \setminus \mathrm{spt}\|V_\infty^{(c)}\|$ and pick $r > 0$ small enough that $B_{2r}(x_0) \Subset \mathrm{int}(\widehat{U}) \setminus (\overline{E_{c_0}} \cup \mathrm{spt}\|V_\infty^{(c)}\|)$ and Lemma~\ref{lem:translator-compact}(2) ($d = 7$) applies. Since $\overline{B_r(x_0)} \subset B_{2r}(x_0)$, weak convergence gives $\mu_{t_n}^{(c)}(B_r(x_0)) \le \mu_{t_n}^{(c)}(\overline{B_r(x_0)}) \to 0$, so quantitative clearing-out Lemma~\ref{lem:translator-compact}(2) gives $\partial \Omega_{t_n + r^2/72}^{(c)} \cap B_{r/8}(x_0) = \emptyset$ for all large $n$. Since $x_0 \in \partial \Omega_\infty^{(c)}$, $B_{r/8}(x_0)$ contains a point $y \in \Omega_\infty^{(c)} = \bigcup_t \Omega_t^{(c)}$, hence $y \in \Omega_{t_n + r^2/72}^{(c)}$ for large $n$. Connectedness of $B_{r/8}(x_0)$ forces $B_{r/8}(x_0) \subset \Omega_{t_n + r^2/72}^{(c)} \subset \Omega_\infty^{(c)}$, contradicting $x_0 \in \partial \Omega_\infty^{(c)}$. Thus $\partial \Omega_\infty^{(c)} = \mathrm{spt}\|V_\infty^{(c)}\|$.

\emph{Step 1: Tangent-scale phase classification and multiplicity at flat tangents.}
Let $r_{\mathrm{inj}}(\widehat{U}, \widetilde{U}, g) > 0$ denote the uniform ambient injectivity radius of $(\widetilde{U}, g)$ on a fixed compact smooth neighborhood of $\widehat{U}$ in $\widetilde{U}$. Let $x_0 \in \mathrm{spt}\|V_\infty^{(c)}\|$ be any point admitting a hyperplane tangent cone $m|P|$ ($m \in \mathbb{Z}_{\ge 1}$) along a sequence of scales $r_k \downarrow 0$. Fix the normal coordinate radius $\rho_0 := \frac{1}{4}\min\!\big\{1,\; r_{\mathrm{inj}}(\widehat{U}, \widetilde{U}, g),\; \operatorname{dist}_g(x_0, \overline{E_{c_0}} \cup \partial \widehat{U})\big\} > 0$, so that $B_{2\rho_0}^g(x_0) \Subset \mathrm{int}(\widehat{U}) \setminus \overline{E_{c_0}}$ admits a global single-valued diffeomorphism $\exp_{x_0}^{-1} : B_{2\rho_0}^g(x_0) \xrightarrow{\sim} B_{2\rho_0}(0) \subset T_{x_0}\widehat{M}^8 \cong \mathbb{R}^8$. Pass to a strictly decreasing subsequence of scales $r_k \downarrow 0$ satisfying $r_k < \frac{\rho_0}{2 k^2}$ (so $2k r_k < \rho_0 / k \le \rho_0$ and $k r_k \to 0$), write $\Psi_k := r_k^{-1}\exp_{x_0}^{-1} : B_{\rho_0}^g(x_0) \xrightarrow{\sim} B_{\rho_0/r_k}(0)$, and work on the monotone increasing exhaustion $U_k := B_{2k}(0) \Subset B_{\rho_0/r_k}(0)$ ($U_k \uparrow \mathbb{R}^8$). For each $k \ge 1$, choose a smooth radial cutoff $\chi_k \in C_c^\infty(B_{2k}(0); [0, 1])$ equal to $1$ on $B_k(0)$, and denote the associated smooth cutoff varifold metric by $\mathbf{F}_{\chi_k}(V, W) := \sup\{|\int \chi_k \phi\, dV - \int \chi_k \phi\, dW| : \|\phi\|_{C^1(G_7(\mathbb{R}^8))} \le 1\}$. Set $V_k^\infty := (\Psi_k)_\#(V_\infty^{(c)} \llcorner B_{\rho_0}^g(x_0)) \llcorner U_k$ and $\Omega_k^\infty := \Psi_k(\Omega_\infty^{(c)} \cap B_{\rho_0}^g(x_0)) \cap U_k$. Because $\mu_{t_n}^{(c)} \rightharpoonup V_\infty^{(c)}$ weakly as varifolds (so $\mathbf{F}_{\chi_k}((\Psi_k)_\#(\mu_{t_n}^{(c)} \llcorner B_{\rho_0}^g(x_0)),\, V_k^\infty) \to 0$ as $n \to \infty$ for every fixed $k$, by Arzel\`a--Ascoli precompactness of $\{\chi_k \phi : \|\phi\|_{C^1} \le 1\}$ in $C_c^0(G_7(U_k))$ without any boundary-sphere mass obstruction), $\mathbf{1}_{\Omega_{t_n}^{(c)}} \to \mathbf{1}_{\Omega_\infty^{(c)}}$ in $L^1(\widehat{U})$, and $\int_{\widehat{U}} |H_g^{\mathrm{out}} - c|^2\, d\mu_{t_n}^{(c)} \to 0$, for each fixed $k$ we choose $n_k \to \infty$ sufficiently large that the rescaled good slices $\widetilde{\Omega}_k := \Psi_k(\Omega_{t_{n_k}}^{(c)} \cap B_{\rho_0}^g(x_0)) \cap U_k$ and $\widetilde{\mu}_k := (\Psi_k)_\#(\mu_{t_{n_k}}^{(c)} \llcorner B_{\rho_0}^g(x_0)) \llcorner U_k = |\partial^* \widetilde{\Omega}_k \cap U_k|$ satisfy simultaneously: (i) $(\int_{\widehat{U}} |H_g^{\mathrm{out}} - c|^2\, d\mu_{t_{n_k}}^{(c)})^{1/2} \le r_k^{10}$; (ii) $\mathbf{F}_{\chi_k}(\widetilde{\mu}_k,\, V_k^\infty) < 1/k$; and (iii) $\|\mathbf{1}_{\widetilde{\Omega}_k} - \mathbf{1}_{\Omega_k^\infty}\|_{L^1(B_k(0))} < 1/k$. Since $\chi_k \equiv 1$ on $B_k(0) \uparrow \mathbb{R}^8$, we obtain genuine weak varifold convergence $\widetilde{\mu}_k \rightharpoonup m|P|$ in $\mathbb{R}^8$ and $\mathbf{1}_{\widetilde{\Omega}_k}$ has the same $L^1_{\mathrm{loc}}(\mathbb{R}^8)$ subsequential limit $\mathbf{1}_{\widetilde{\Omega}_0}$ as $\mathbf{1}_{\Omega_k^\infty}$. Viewing $\widetilde{\Omega}_k$ via the aligned rescaled Nash embedding $\iota_{r_k^{-1}} : (\widehat{M}^8, \hat g) \hookrightarrow \mathbb{R}^N$ (whose ambient second fundamental form is $\le K_{\mathrm{emb}} r_k \to 0$), for any fixed $B_\rho(x) \Subset B_{2\rho}(x) \Subset \mathbb{R}^8$ we choose a bounded Euclidean open neighborhood $U_{\mathrm{Euc}} \subset \mathbb{R}^N$ of $\overline{B_\rho(x)} \times \{0\}$ whose intersection with $\iota_{r_k^{-1}}(U_k)$ lies strictly inside $\iota_{r_k^{-1}}(B_{2\rho}(x))$ for all sufficiently large $k$ (so zero artificial boundary enters $U_{\mathrm{Euc}}$ and the boundary-free Euclidean first variation in $U_{\mathrm{Euc}}$ is uniformly bounded and vanishes in the limit). Passing to a subsequence gives $\mathbf{1}_{\widetilde{\Omega}_k} \to \mathbf{1}_{\widetilde{\Omega}_0}$ in $L^1_{\mathrm{loc}}(\mathbb{R}^8)$, and applying White's mod-$2$ flat-chain theorem~\cite[Theorem~1.1]{Whi09} locally inside $U_{\mathrm{Euc}} \subset \mathbb{R}^N$ verifies hypothesis~(c) of Lemma~\ref{lem:inward-compact} ($d = 7$, on the exhausting domains $U_k \uparrow \mathbb{R}^8$) directly at the tangent scale for $V = m|P|$. By Lemma~\ref{lem:inward-compact}(1), $m \in \{1, 2\}$, the $(0, 0)$ outer-phase configuration cannot occur, and:
\begin{itemize}
\item if $m = 1$, then $\Theta^7(\|V_\infty^{(c)}\|, x_0) = 1$, so Allard's regularity theorem~\cite{All72} (with $|\vec{H}_g(V_\infty^{(c)})|_g \le c$) represents $\mathrm{spt}\|V_\infty^{(c)}\|$ near $x_0$ as a single multiplicity-$1$ $C^{1,\alpha}$ graph over $P$; moreover, by Lemma~\ref{lem:inward-compact}(1) the limiting phase $\mathbf{1}_{\widetilde{\Omega}_0}$ (and hence $\mathbf{1}_{\Omega_\infty^{(c)}}$, which is constant on each of the two connected local sides of the $C^{1,\alpha}$ graph by Step~0) jumps from $1$ to $0$ across this graph, so the graph weakly solves the smooth prescribed-mean-curvature equation $H_g^{\mathrm{out}} = c$ and is therefore $C^\infty$ smooth by standard elliptic regularity~\cite{GT01}, placing $x_0 \in \mathrm{Reg}(V_\infty^{(c)})$;
\item if $m = 2$, then Lemma~\ref{lem:inward-compact}(1) forces $\mathbf{1}_{\widetilde{\Omega}_0} \equiv 1$ a.e.\ on both open half-spaces of $\mathbb{R}^8 \setminus P$.
\end{itemize}

\emph{Step 2: Ruling out $2|P|$ hyperplane tangent cones via Lemma~\ref{lem:two-sheet}(2).}
Suppose for contradiction that $m = 2$ occurs at $x_0 \in \mathrm{spt}\|V_\infty^{(c)}\|$ with tangent cone $2|P|$ ($P = \{x_8 = 0\}$ in normal coordinates; for any basepoint $q \in \widetilde{U}$ we write $D_{1/r}(\mathcal{M}_n - (q, 0))$ for parabolic rescaling by $r^{-1}$ in $g$-normal coordinates via $\exp_q^{-1}$ on $\widetilde{U}$ combined with $r^{-1}$-rescaling of the vertical $\mathbb{R}$-coordinate and $r^{-2}$-rescaling of time). Choose $\delta_1 \in (0, \delta_*]$ small enough that $\Psi(\delta_1) < 1/32$ (where $\delta_* > 0$ and $\Psi$ are the universal constant and modulus of Lemma~\ref{lem:two-sheet}(2)), and choose one fixed small scale $r_1 \in \big(0,\, \min(\delta_1/2,\, \frac{1}{5}\min(1,\, r_{\mathrm{inj}}(\widehat{U}, \widetilde{U}, g),\, \operatorname{dist}_g(x_0, \overline{E_{c_0}} \cup \partial \widehat{U})))\big)$ (so $r_1^{-1} > \delta_1^{-1}$, $B_{4 r_1}(x_0) \Subset \mathrm{int}(\widehat{U}) \setminus \overline{E_{c_0}}$, and $[-16 r_1^2, 16 r_1^2] \subset [-1, 1]$) so that $\int_{-16}^{16} \mathbf{F}_\zeta(D_{1/r_1}(V_\infty^{(c)} \times \mathbb{R} - (x_0, 0)),\, 2|P \times \mathbb{R}|)\, ds < \delta_1/2$. By the $L^1$-in-time varifold convergence $\mathcal{M}_n \rightharpoonup V_\infty^{(c)} \times \mathbb{R}$ established above, for all sufficiently large $n$ the rescaled translator flow $D_{1/r_1}(\mathcal{M}_n - (x_0, 0))$ satisfies all hypotheses of Lemma~\ref{lem:two-sheet}(2) with parameter $\delta = \delta_1$ (separated from $\{z = -t/\varepsilon_n\}$ since $t_n \to \infty$ and $\varepsilon_n \downarrow 0$). Hence on $B_{r_1/4}(x_0, 0) \times [-r_1^2/16, r_1^2/16]$, $\mathcal{M}_n \cap B_{r_1/4}(x_0, 0)$ is the restriction of the disjoint union of two smooth ordered graphs $\Sigma_n^-, \Sigma_n^+$ given by $x_8 = u_n^-(x', z, s) < u_n^+(x', z, s)$ over $(P \times \mathbb{R}) \cap B_{9 r_1/32}(x_0, 0)$ with uniform parabolic $C^{2,\alpha}$ bounds $\|u_n^\pm\|_{C^{2,\alpha}_{\mathrm{par}}} \le C(r_1)$ independent of $n$ (from Lemma~\ref{lem:translator-compact}(5) via Step~B4 of Lemma~\ref{lem:two-sheet}(2)) and $|u_n^\pm| \le \Psi(\delta_1) r_1 < r_1/32$.

Restrict to the compact product cylinder $K_1 := \overline{B_{\rho_1}^7(0)} \times [-z_1, z_1] \times [-s_1, s_1]$ with $\rho_1 := z_1 := r_1/16$ and $s_1 := r_1^2/32$; since $|(x', z, u_n^\pm(x', z, s))| < \sqrt{(r_1/16)^2 + (r_1/16)^2 + (r_1/32)^2} < r_1/8$, both graph images over $K_1$ remain strictly inside the ambient ball $B_{r_1/8}(x_0, 0)$ and (for $(x', z) \in B_{\rho_1}^7(0) \times (-z_1, z_1)$) strictly inside the open spatial product cylinder $K_1^{\mathrm{amb}} := B_{\rho_1}^7(0) \times (-z_1, z_1) \times (-r_1/16, r_1/16)$ (since $|u_n^\pm| < r_1/32 < r_1/16$). By the uniform parabolic $C^{2,\alpha}_{\mathrm{par}}$ bounds and Arzel\`a--Ascoli, passing to a subsequence $u_n^\pm \to u_\infty^\pm$ strongly in $C^{2,\beta}_{\mathrm{par}}(K_1)$ for every $\beta \in (0, \alpha)$ (in particular strongly in $C^{2,\alpha/2}_x(K_1)$ and $C^{1,\beta}_{x,s}(K_1)$ for every $\beta \in (0, \alpha/2)$, so $u_n^\pm$, $Du_n^\pm$, $D^2 u_n^\pm$, and $\partial_s u_n^\pm$ converge uniformly on $K_1$) with $u_\infty^- \le u_\infty^+$ and $\partial_s u_n^\pm \rightharpoonup^* \partial_s u_\infty^\pm$ in $L^\infty(K_1)$. Since $|\mathrm{graph}(u_\infty^-)| + |\mathrm{graph}(u_\infty^+)| = (V_\infty^{(c)} \times \mathbb{R}) \llcorner K_1^{\mathrm{amb}}$ is static and $z$-independent over every fiber $(x', z, s) \in B_{\rho_1}^7(0) \times (-z_1, z_1) \times (-s_1, s_1)$, the ordered minimum and maximum $u_\infty^- \le u_\infty^+$ of each fiber are independent of $z$ and $s$, so $\partial_z u_\infty^\pm \equiv 0$ and $\partial_s u_\infty^\pm \equiv 0$ on $K_1$. On each separated smooth graph $\Sigma_n^\pm(s)$, the exact Riemannian normal velocity identity $\vec{v}_n^\pm = (\partial_s u_n^\pm)\langle \partial_{x_8}, N_n^\pm \rangle_{g+dz^2} N_n^\pm = \vec{H}_{g+dz^2}(\Sigma_n^\pm) - c N_n^\pm$ substitutes directly into the space-time first-variation equation of $\Sigma_n^\pm$ against any compactly supported vector field $Y \in C_c^\infty(K_1^{\mathrm{amb}} \times (-s_1, s_1); T(\widehat{M}^8 \times \mathbb{R}))$:
\[
\int_{-s_1}^{s_1} \int_{\Sigma_n^\pm(s)} \operatorname{div}_{\Sigma_n^\pm, g+dz^2} Y\, d\mathcal{H}^8\, ds = -\int_{-s_1}^{s_1} \int_{\Sigma_n^\pm(s)} \Big(c + (\partial_s u_n^\pm)\langle \partial_{x_8}, N_n^\pm \rangle_{g+dz^2}\Big) \langle Y, N_n^\pm \rangle_{g+dz^2}\, d\mathcal{H}^8\, ds.
\]
Pulling back to $B_{\rho_1}^7(0) \times (-z_1, z_1) \times (-s_1, s_1)$ and passing $n \to \infty$ (using uniform convergence of the spatial graphical quantities---tangent planes, area elements, and unit normals $N_n^\pm \to N_\infty^\pm$, where $N_\infty^-$ points upward into $\{x_8 > u_\infty^-\}$ and $N_\infty^+$ points downward into $\{x_8 < u_\infty^+\}$---together with weak-$*$ convergence $\partial_s u_n^\pm \rightharpoonup^* 0$ in $L^\infty$) shows that $u_\infty^\pm$ are weak---hence smooth by elliptic Schauder theory~\cite{GT01}---solutions of $H_g(u_\infty^-; +\partial_{x_8}) \equiv +c$ and $H_g(u_\infty^+; +\partial_{x_8}) \equiv -c$ on $B_{\rho_1}^7(0)$. Because $\Theta^7(\|V_\infty^{(c)}\|, x_0) = 2$, both graphs pass through $x_0$: $u_\infty^-(0) = u_\infty^+(0) = 0$, contradicting the classical Hopf strong maximum principle at $0$ since $c > 0$. Thus every hyperplane tangent cone of $V_\infty^{(c)}$ has multiplicity~$1$, and every point with a hyperplane tangent cone lies in $\mathrm{Reg}(V_\infty^{(c)})$.

\emph{Step 3: Strong stability, multiplicity-$1$ regular tangent cones, and finite $\mathrm{Sing}(V_\infty^{(c)})$.}
At every $x \in \mathrm{Reg}(V_\infty^{(c)})$, Steps~1--2 show that $V_\infty^{(c)}$ has multiplicity~$1$ and bounds $\Omega_\infty^{(c)}$ on one side, so $H_g^{\mathrm{out}}(\mathrm{Reg}(V_\infty^{(c)})) \equiv c$ (smooth by elliptic regularity). By inward $\mathcal{F}_c$-minimality of $\Omega_\infty^{(c)}$ (Lemma~\ref{lem:forced-mcf}(3)) and testing with $|\psi| \ge 0$, $\mathrm{Reg}(V_\infty^{(c)})$ is strongly stable for $\mathcal{F}_c$.

Now let $x_0 \in \mathrm{Sing}(V_\infty^{(c)})$, and let $V_C$ be any tangent cone of $V_\infty^{(c)}$ at $x_0$ along scales $r_k \downarrow 0$. As in Step~1, fix the normal coordinate radius $\rho_0 := \frac{1}{4}\min\!\big\{1,\; r_{\mathrm{inj}}(\widehat{U}, \widetilde{U}, g),\; \operatorname{dist}_g(x_0, \overline{E_{c_0}} \cup \partial \widehat{U})\big\} > 0$, pass to a strictly decreasing subsequence $r_k < \frac{\rho_0}{2 k^2}$ (so $2k r_k < \rho_0$ and $k r_k \to 0$), set $\Psi_k := r_k^{-1}\exp_{x_0}^{-1} : B_{\rho_0}^g(x_0) \xrightarrow{\sim} B_{\rho_0/r_k}(0)$, work on the monotone exhaustion $U_k := B_{2k}(0) \Subset B_{\rho_0/r_k}(0)$ ($U_k \uparrow \mathbb{R}^8$), fix smooth cutoffs $\chi_k \in C_c^\infty(B_{2k}(0); [0, 1])$ equal to $1$ on $B_k(0)$, and put $V_k^\infty := (\Psi_k)_\#(V_\infty^{(c)} \llcorner B_{\rho_0}^g(x_0)) \llcorner U_k$ and $\Omega_k^\infty := \Psi_k(\Omega_\infty^{(c)} \cap B_{\rho_0}^g(x_0)) \cap U_k$. For each $k$, choose $n_k \to \infty$ sufficiently large that the rescaled good slices $\Omega_k := \Psi_k(\Omega_{t_{n_k}}^{(c)} \cap B_{\rho_0}^g(x_0)) \cap U_k$ and $\mu_k := (\Psi_k)_\#(\mu_{t_{n_k}}^{(c)} \llcorner B_{\rho_0}^g(x_0)) \llcorner U_k$ satisfy simultaneously: (i) $(\int_{\widehat{U}} |H_g^{\mathrm{out}} - c|^2\, d\mu_{t_{n_k}}^{(c)})^{1/2} \le r_k^{10}$; (ii) $\mathbf{F}_{\chi_k}(\mu_k,\, V_k^\infty) < 1/k$; and (iii) $\|\mathbf{1}_{\Omega_k} - \mathbf{1}_{\Omega_k^\infty}\|_{L^1(B_k(0))} < 1/k$ (so $\mu_k \rightharpoonup V_C$ weakly as varifolds in $\mathbb{R}^8$ and $\mathbf{1}_{\Omega_k}$ converges to the corresponding tangent phase of $\Omega_\infty^{(c)}$). Viewing $\Omega_k$ via the aligned rescaled Nash embedding $\iota_{r_k^{-1}} : (\widehat{M}^8, \hat g) \hookrightarrow \mathbb{R}^N$ (whose ambient mean curvature is $\le 7 K_{\mathrm{emb}} r_k \to 0$) and localizing to a bounded Euclidean open neighborhood $U_{\mathrm{Euc}} \subset \mathbb{R}^N$ of $\overline{B_\rho(x)} \times \{0\}$ whose intersection with $\iota_{r_k^{-1}}(U_k)$ lies inside $\iota_{r_k^{-1}}(B_{2\rho}(x))$ for all large $k$ (zero artificial boundary in $U_{\mathrm{Euc}}$, as in Step~1), White's mod-$2$ flat-chain theorem~\cite[Theorem~1.1]{Whi09} applied locally inside $U_{\mathrm{Euc}} \subset \mathbb{R}^N$ verifies Lemma~\ref{lem:inward-compact}(c). Hence Lemma~\ref{lem:inward-compact} ($d = 7$, on the exhausting domains $U_k \uparrow \mathbb{R}^8$) yields global stability of $\mathrm{Reg}(V_C)$ with multiplicity $m \in \{1, 2\}$, absence of classical singularities, and $\dim_{\mathcal{H}}(\mathrm{Sing}(V_C)) \le 0$; being a cone, $\mathrm{Sing}(V_C) \subset \{0\}$. By Frankel's theorem on $S^7$, $V_C \cap S^7$ is connected, so $V_C = m|C'|$ for a single regular non-flat stable minimal hypercone $C' \subset \mathbb{R}^8$ and $m \in \{1, 2\}$. In particular, White's stratification theorem~\cite[Theorem~3]{Whi97} gives $\dim_{\mathcal{H}}(\mathrm{Sing}(V_\infty^{(c)})) \le 0$.

To prove that $\mathrm{Sing}(V_\infty^{(c)})$ is isolated (hence finite) and $m = 1$, let $s_j \downarrow 0$ ($s_j < \rho_0/5$) be any sequence of scales with rescaled blow-ups $V_{s_j} := (s_j^{-1}\exp_{x_0}^{-1})_\#(V_\infty^{(c)} \llcorner B_{\rho_0}^g(x_0)) \rightharpoonup m''|C''|$ ($m'' \in \{1, 2\}$, $C''$ regular) and $\Omega_{s_j} := s_j^{-1}\exp_{x_0}^{-1}(\Omega_\infty^{(c)} \cap B_{\rho_0}^g(x_0))$ on the expanding normal balls $B_{\rho_0/s_j}(0) \uparrow \mathbb{R}^8$ (writing $K_{s_j} := B_{\rho_0/s_j}(0) \setminus \Omega_{s_j}$, and working on the slightly enlarged compact annulus $\overline{A_{3/8, 5/4}} \Subset B_{\rho_0/s_j}(0)$ before restricting to $A_{1/2, 1}$ so that normal graph images cover $A_{1/2, 1}$ cleanly).
\begin{itemize}
\item If $m'' = 1$: every $y \in C'' \cap \overline{A_{3/8, 5/4}}$ has density~$1$, so Allard's regularity theorem~\cite{All72} (with $|\vec{H}(V_{s_j})| \le c s_j \to 0$) on a finite cover of $C'' \cap \overline{A_{3/8, 5/4}}$ shows that $V_{s_j} \cap A_{1/2, 1}$ is the restriction to $A_{1/2, 1}$ of a single smooth $C^1$-small normal graph over $C'' \cap A_{3/8, 5/4}$ for all large $j$.
\item If $m'' = 2$: by Alexander duality in $S^7$, the connected smooth minimal link $C'' \cap S^7$ is two-sided, so we fix a continuous global unit normal field $+\nu_{C''}$ along $C'' \setminus \{0\}$. Pick a small radius $\rho_1 = \rho_1(C'') > 0$ so that $\int_{-16}^{16} \mathbf{F}_\zeta(D_{1/\rho_1}(2|C'' \times \mathbb{R}| - (y, 0)),\, 2|T_y C'' \times \mathbb{R}|)\, ds < \delta_*/3$ for every $y \in C'' \cap \overline{A_{3/8, 5/4}}$, where $\delta_*$ is the universal constant of Lemma~\ref{lem:two-sheet}(2). For all sufficiently large $j$ (so that $s_j \rho_1 < \delta_* / 2$, $5 s_j \rho_1 < \min(1,\, r_{\mathrm{inj}}(\widehat{U}, \widetilde{U}, g),\, \operatorname{dist}_g(\exp_{x_0}(s_j y), \overline{E_{c_0}} \cup \partial \widehat{U}))$, and $V_{s_j} \times \mathbb{R}$ is within $\delta_*/3$ of $2|C'' \times \mathbb{R}|$ at scale $\rho_1$ around every $y \in C'' \cap \overline{A_{3/8, 5/4}}$), Lemma~\ref{lem:two-sheet}(2) applies directly to $D_{1/(s_j \rho_1)}(\mathcal{M}_n - (\exp_{x_0}(s_j y), 0))$ for all sufficiently large $n = n(j)$ (by $L^1$-in-time varifold convergence $\mathcal{M}_n \rightharpoonup V_\infty^{(c)} \times \mathbb{R}$). Passing $n \to \infty$ by the exact Arzel\`a--Ascoli and geometric first-variation limit of Step~2 represents $V_{s_j} \llcorner B_{\rho_1/8}(y)$ as two smooth ordered CMC-$(c s_j)$ graphs $u_1^{(j)} \le u_2^{(j)}$ over $T_y C'' \cap B_{\rho_1/8}(y)$ (measured along the upward normal $+\nu := +\nu_{C''}(y)$) solving $H_{g_j}(u_1^{(j)}; +\nu) \equiv +c s_j$ and $H_{g_j}(u_2^{(j)}; +\nu) \equiv -c s_j$. First, because $c s_j > 0$ at every finite $j$, the classical elliptic Hopf strong maximum principle immediately forces strict separation $u_1^{(j)} < u_2^{(j)}$ everywhere on $T_y C'' \cap B_{\rho_1/8}(y)$ (with no appeal to tangent-scale phase classification). Second, since $\Gamma_1^{(j)} := \mathrm{graph}(u_1^{(j)})$ and $\Gamma_2^{(j)} := \mathrm{graph}(u_2^{(j)})$ are strictly disjoint multiplicity-$1$ regular sheets of $V_{s_j}$, they divide a small cylindrical neighborhood $C_y \subset B_{\rho_1/8}(y)$ of $y$ into three connected open regions disjoint from $\mathrm{spt}\|V_{s_j}\| = \partial \Omega_{s_j}$ (Step~0): the lower side $\{x_8 < u_1^{(j)}\}$, the intervening strip $\{u_1^{(j)} < x_8 < u_2^{(j)}\}$, and the upper side $\{x_8 > u_2^{(j)}\}$. By Step~0, $\mathbf{1}_{\Omega_{s_j}}$ takes constant values $\alpha_-, \alpha_{\mathrm{mid}}, \alpha_+ \in \{0, 1\}$ on these three regions, respectively. Testing the rescaled global first-variation identity $\delta_{g_j} V_{s_j}(X) = -c s_j \int_{\Omega_{s_j}} \operatorname{div}_{g_j} X\, dV_{g_j}$ against smooth vector fields $X$ supported in a small ball inside $C_y$ meeting $\Gamma_1^{(j)}$ away from $\Gamma_2^{(j)}$, Gauss--Green gives $\delta_{g_j}|\Gamma_1^{(j)}|(X) = -c s_j (\alpha_- - \alpha_{\mathrm{mid}})\int_{\Gamma_1^{(j)}} \langle \nu_{\Gamma_1^{(j)}}^{\mathrm{up}}, X \rangle\, d\mathcal{H}^7_{g_j}$, whereas $H_{g_j}(u_1^{(j)}; +\nu) \equiv +c s_j$ gives $\delta_{g_j}|\Gamma_1^{(j)}|(X) = -c s_j \int_{\Gamma_1^{(j)}} \langle \nu_{\Gamma_1^{(j)}}^{\mathrm{up}}, X \rangle\, d\mathcal{H}^7_{g_j}$; since $c s_j > 0$, this forces $\alpha_- - \alpha_{\mathrm{mid}} = +1$, uniquely determining $\alpha_- = 1$ and $\alpha_{\mathrm{mid}} = 0$. Symmetrically, testing on a small ball meeting $\Gamma_2^{(j)}$ away from $\Gamma_1^{(j)}$ where $H_{g_j}(u_2^{(j)}; +\nu) \equiv -c s_j$ forces $\alpha_{\mathrm{mid}} - \alpha_+ = -1$, uniquely determining $\alpha_+ = 1$ and $\alpha_{\mathrm{mid}} = 0$. Because $\mathbf{1}_{\Omega_{s_j}}$ is an intrinsic global function on $A_{3/8, 5/4} \setminus \mathrm{spt}\|V_{s_j}\|$, these unique local phase assignments agree identically on every overlap of a finite cover of $C'' \cap \overline{A_{3/8, 5/4}}$ by such balls. Thus for all large $j$, $V_{s_j} \cap A_{1/2, 1}$ is completely smooth and equals the restriction to $A_{1/2, 1}$ of two strictly disjoint $C^1$-small normal graphs over $C'' \cap A_{3/8, 5/4}$ bounding the unoccupied open strip $\mathrm{int}(K_{s_j}) \cap A_{1/2, 1}$ between them, with $\Omega_{s_j}$ occupying both outer components and $H_{g_j}^{\mathrm{out}}(\Omega_{s_j}) \equiv +c s_j$ on both sheets.
\end{itemize}
Because this holds along every sequence $s_j \downarrow 0$, there exists $r_0 \in (0, \rho_0)$ such that $\mathrm{Sing}(V_\infty^{(c)}) \cap (B_{r_0}(x_0) \setminus \{x_0\}) = \emptyset$ (hence $\mathrm{Sing}(V_\infty^{(c)})$ is finite) and $V_\infty^{(c)}$ intersects $\partial B_s(x_0)$ smoothly and transversely for every $s \in (0, r_0)$. By Ehresmann's fibration theorem for the proper submersion $r : V_\infty^{(c)} \cap (B_{r_0}(x_0) \setminus \{x_0\}) \to (0, r_0)$, the number of connected components of $V_\infty^{(c)} \cap (B_{r_0}(x_0) \setminus \{x_0\})$ is constant in $s \in (0, r_0)$ and equals $m \in \{1, 2\}$.

If $m = 2$, then by Ehresmann's fibration theorem and the two-sidedness of the connected smooth link $C' \cap S^7$ (by Alexander duality in $S^7$), $\partial \Omega_\infty^{(c)} \cap (B_{r_0}(x_0) \setminus \{x_0\}) = S_1 \sqcup S_2$ splits into two disjoint connected smooth strongly stable CMC-$c$ hypersurfaces dividing $B_{r_0}(x_0) \setminus \{x_0\}$ into three connected open regions (each fibering smoothly over $(0, r_0)$ with connected fibers): two outer open regions $\Omega_1', \Omega_2$ and an intervening middle region $U_{\mathrm{mid}}$. By Step~0 ($\partial \Omega_\infty^{(c)} = \mathrm{spt}\|V_\infty^{(c)}\|$), $\mathbf{1}_{\Omega_\infty^{(c)}}$ is constant on each of these three connected open regions; evaluating on any rescaled annulus $\exp_{x_0}(s_j A_{1/2, 1}) \subset B_{r_0}(x_0) \setminus \{x_0\}$ (for large $j$, using the phase identification just proved) uniquely identifies $\Omega_1', \Omega_2 \subset \Omega_\infty^{(c)} \cap B_{r_0}(x_0)$ (bounded in $B_{r_0}(x_0)$ by $\overline{S_1}$ and $\overline{S_2}$ respectively, each with $H_g^{\mathrm{out}} \equiv +c$) and $U_{\mathrm{mid}} = \mathrm{int}(K_\infty) \cap (B_{r_0}(x_0) \setminus \{x_0\}) = (K_\infty \setminus (S_1 \cup S_2)) \cap (B_{r_0}(x_0) \setminus \{x_0\})$. Setting $\Omega_1 := B_{r_0}(x_0) \setminus \overline{\Omega_1'}$, we obtain nested open domains $\Omega_2 \subset \Omega_1$ in $B_{r_0}(x_0)$ whose boundaries $\overline{S_1} = \partial \Omega_1$ (with $H_g^{\mathrm{out}}(\Omega_1) \equiv -c$) and $\overline{S_2} = \partial \Omega_2$ (with $H_g^{\mathrm{out}}(\Omega_2) \equiv +c$) satisfy $\overline{S_1} \cap \overline{S_2} = \{x_0\}$, have multiplicity-$1$ regular tangent cones at $x_0$, have generalized first variation $\pm c\nu_{\mathrm{out}}$ across $\{x_0\}$, and are locally stable across $\{x_0\}$ by zero $W^{1,2}$-capacity in dimension~$7$. Applying Lemma~\ref{lem:sing-smp} to $\overline{S_1}$ and $\overline{S_2}$ with $c_1 = -c < +c = c_2$ yields $\overline{S_1} \cap \overline{S_2} = \emptyset$, contradicting $x_0 \in \overline{S_1} \cap \overline{S_2}$. Thus $m = 1$: every tangent cone of $V_\infty^{(c)}$ at any $x_0 \in \mathrm{Sing}(V_\infty^{(c)})$ is a multiplicity-$1$ regular non-flat stable minimal hypercone $1|C'|$, and $\mathrm{Sing}(V_\infty^{(c)})$ is finite.

\emph{Step 4: Zero slits ($\Omega_\infty^{(c)} = \mathrm{int}(\overline{\Omega_\infty^{(c)}})$).}
Set $W := \mathrm{int}(\overline{\Omega_\infty^{(c)}})$, and suppose for contradiction that $W \setminus \Omega_\infty^{(c)} \neq \emptyset$. At every $p \in \mathrm{Reg}(V_\infty^{(c)})$, Steps~1--2 show that $V_\infty^{(c)}$ is a multiplicity-$1$ smooth hypersurface dividing a small ball $B_\rho(p)$ into $B_\rho^+ \sqcup B_\rho^-$ with $B_\rho^+ \subset \Omega_\infty^{(c)}$ and $B_\rho^- \subset K_\infty = \widehat{M}^8 \setminus \Omega_\infty^{(c)}$; since $B_\rho^-$ is open and disjoint from $\Omega_\infty^{(c)}$, $B_\rho^- \cap \overline{\Omega_\infty^{(c)}} = \emptyset$, so $p \notin W$. By Step~0 ($\partial \Omega_\infty^{(c)} = \mathrm{spt}\|V_\infty^{(c)}\|$), $W \cap \partial \Omega_\infty^{(c)} = W \cap \mathrm{spt}\|V_\infty^{(c)}\| \subset \mathrm{Sing}(V_\infty^{(c)})$. On the other hand, since $W$ is open, $W \cap \Omega_\infty^{(c)}$ is dense in $W$, and $W \setminus \Omega_\infty^{(c)} \neq \emptyset$, there exists $x_0 \in W \cap \partial \Omega_\infty^{(c)} \subset \mathrm{Sing}(V_\infty^{(c)})$. Because $\mathrm{Sing}(V_\infty^{(c)})$ is finite while $\mathrm{spt}\|V_\infty^{(c)}\|$ has no isolated points (positive $7$-dimensional density $\ge 1$ everywhere), $W$ must intersect $\mathrm{Reg}(V_\infty^{(c)})$, a contradiction. Therefore $\Omega_\infty^{(c)} = \mathrm{int}(\overline{\Omega_\infty^{(c)}})$.
\end{proof}

\subsection{Smoothness on One Side of a Cone in \texorpdfstring{$\mathbb{R}^8$}{R8} and Co-Countable Smoothness of \texorpdfstring{$\Gamma^{(c)}$}{Gamma\^{}(c)}}\label{subsec:generic-smooth}

To prove co-countable smoothness of $\Gamma^{(c)}$ in a completely self-contained manner, we establish the following curvature estimate for stable minimal hypersurfaces lying in a single closed side of a regular minimal hypercone in $\mathbb{R}^8$ using Simons's identity~\cite{Sim68} and the refined Kato inequality of Schoen--Simon--Yau~\cite{SSY75}.

\begin{lemma}[Smoothness of stable minimal hypersurfaces on one side of a cone in $\mathbb{R}^8$]\label{lem:one-sided-smooth}
Let $C \subset \mathbb{R}^8$ be a regular (smooth away from $0$), non-flat, stable minimal hypercone with density $\Theta(C) := \mathcal{H}^7(C \cap B_1(0))/\omega_7$, dividing $\mathbb{R}^8 \setminus C$ into two open components $E_+ \sqcup E_-$. Let $V = |\Sigma|$ be a connected, properly embedded (closed in $\mathbb{R}^8$), multiplicity-$1$, stationary integral $7$-varifold in $\mathbb{R}^8$ whose regular part $\mathrm{Reg}(\Sigma)$ is stable, with discrete singular set $\mathrm{Sing}(\Sigma)$ (finite in every compact ball) having multiplicity-$1$ regular tangent cones at every $p \in \mathrm{Sing}(\Sigma)$, and density at infinity $\Theta_\infty(\Sigma) := \lim_{R \to \infty} \mathcal{H}^7(\Sigma \cap B_R(0))/(\omega_7 R^7) = \Theta(C) < \infty$, such that $\Sigma \subset \overline{E_+}$ and $\Sigma \neq C$. Then $\mathrm{Sing}(\Sigma) = \emptyset$.
\end{lemma}

\begin{proof}
\emph{Step 1: Connectedness, two-sidedness, and asymptotics at infinity.}
Near each isolated singular point $p \in \mathrm{Sing}(\Sigma)$, the multiplicity-$1$ regular minimal tangent cone $C_p$ has connected link $L_p = C_p \cap S^7$ (by Frankel's theorem on $S^7$), so $\Sigma \cap (B_r(p) \setminus \{p\})$ is connected for small $r > 0$; hence $\mathrm{Reg}(\Sigma) = \Sigma \setminus \mathrm{Sing}(\Sigma)$ is connected. Since $\mathrm{Sing}(\Sigma)$ is discrete in $\mathbb{R}^8$, $\mathbb{R}^8 \setminus \mathrm{Sing}(\Sigma)$ is simply connected, so the properly embedded connected smooth hypersurface $\mathrm{Reg}(\Sigma) \subset \mathbb{R}^8 \setminus \mathrm{Sing}(\Sigma)$ is two-sided and admits a globally defined smooth unit normal $\nu_\Sigma$.

By Ilmanen's strong maximum principle~\cite[Theorem~A]{Ilm96}, $\Sigma \subset E_+$ strictly. Since $\Theta_\infty(\Sigma) = \Theta(C) < \infty$, by Allard compactness~\cite{All72} and Wickramasekera~\cite[Theorem~3.1]{Wic14} (or~\cite{SS81}), any tangent cone $V_\infty$ of $\Sigma$ at infinity is a stable minimal hypercone in $\overline{E_+}$, hence $\mathrm{spt}\|V_\infty\| = C$ by Solomon--White~\cite{SW89} and~\cite{Ilm96}; since $\Theta_\infty(\Sigma) = \Theta(C)$, $V_\infty = |C|$ (multiplicity~$1$). By Allard's regularity theorem~\cite{All72} and elliptic Schauder estimates on the annulus $A_{1/4, 4}$ at all sufficiently large scales $R \ge R_0$, $\Sigma$ is represented outside a compact subset as a smooth normal graph over $C \setminus \overline{B_{R_0/2}}$; restricting to the open exterior $C \setminus \overline{B_{R_0}}$ yields a compact core $K_1 \subset \Sigma$ (contained in $B_{2 R_0}(0)$) such that $\Sigma \setminus K_1 = \operatorname{graph}_C(h) := \{y + h(y)\nu_C(y) : y \in C \setminus \overline{B_{R_0}}\}$ for a smooth function $h > 0$ on $C \setminus \overline{B_{R_0}}$ satisfying $r^{-1}|h| + |\nabla_C h| + r|\nabla_C^2 h| \to 0$ as $r \to \infty$. Orient $\nu_\Sigma$ so that it agrees at infinity with the unit normal $\nu_C$ of $C$ pointing into $E_+$.

\emph{Step 2: Positivity of the dilation Jacobi field $\psi := 2 x \cdot \nu_\Sigma$.}
Because $x \mapsto \lambda x$ is a family of minimal dilations in $\mathbb{R}^8$, $\psi := 2 x \cdot \nu_\Sigma$ is a smooth Jacobi field on $\mathrm{Reg}(\Sigma)$: $L_\Sigma \psi = \Delta_\Sigma \psi + |A_\Sigma|^2 \psi = 0$. On $\Sigma \setminus K_1 = \operatorname{graph}_C(h)$, write $x = r\omega + h(r\omega)\nu_C(\omega)$ ($r = |y|$, $\omega \in L := C \cap S^7$). Because $\nu_C$ is homogeneous of degree~$0$, the radial tangent vector $\partial_r x = \omega + (\partial_r h)\nu_C(\omega)$ is orthogonal to $\nu_\Sigma$, so $\omega \cdot \nu_\Sigma = -(\partial_r h)(\nu_C \cdot \nu_\Sigma)$, yielding the exact identity
\[
\psi(x) = 2\big(r\omega + h\nu_C\big) \cdot \nu_\Sigma = 2\big(h - r\partial_r h\big)\big(\nu_C \cdot \nu_\Sigma\big).
\]
Since $\nu_C \cdot \nu_\Sigma = 1 + o(1) > 0$ as $r \to \infty$, we claim $h - r\partial_r h > 0$ outside a large ball $B_{R_1}$. Suppose for contradiction that there exists $y_k = r_k \omega_k \in C \setminus B_{R_0}$ with $r_k \to \infty$ and $(h - r\partial_r h)(r_k \omega_k) \le 0$. Fixing $\omega_0 \in L$, define the normalized rescaled functions $w_k(r, \omega) := h(r_k r, \omega)/h(r_k, \omega_0) > 0$ on $C \setminus B_{R_0/r_k}$. Since $h$ solves the minimal-graph PDE over $C$ and $r^{-1}|h| + |\nabla_C h| + r|\nabla_C^2 h| \to 0$, $w_k$ solves a uniformly elliptic linear PDE $L_k w_k = 0$ whose smooth coefficients converge in $C^\infty_{\mathrm{loc}}(C \setminus \{0\})$ to the Jacobi operator $L_C = \partial_r^2 + \frac{6}{r}\partial_r + \frac{1}{r^2}(\Delta_L + |A_L|^2)$ of $C$. By the Harnack inequality and elliptic Schauder estimates (with $w_k(1, \omega_0) = 1$), passing to a subsequence gives $w_k \to w$ in $C^\infty_{\mathrm{loc}}(C \setminus \{0\})$ to a positive Jacobi field $w > 0$ on all of $C \setminus \{0\}$ ($L_C w = 0$), with $\omega_k \to \omega_* \in L$ and $(w - r\partial_r w)(1, \omega_*) \le 0$.

Let $\lambda_1 < \lambda_2 \le \dots$ be the eigenvalues of $-(\Delta_L + |A_L|^2)$ on the compact connected link $L$ with $L^2(L)$-orthonormal eigenfunctions $\{\phi_m\}_{m \ge 1}$ ($\phi_1 > 0$). By stability and non-flatness of $C$~\cite{Sim68}, $-\frac{25}{4} \le \lambda_1 < 0$. Each Fourier mode $a_m(r) := \int_L w(r, \omega)\phi_m(\omega)\, d\mathcal{H}^6$ solves $a_m'' + \frac{6}{r}a_m' - \frac{\lambda_m}{r^2} a_m = 0$ on $(0, \infty)$, with characteristic roots $\gamma_m^\pm = \frac{-5 \pm \sqrt{25 + 4\lambda_m}}{2}$. For $m = 1$, $-5 < \gamma_1^- \le -\frac{5}{2} \le \gamma_1^+ < 0$; positivity $a_1(r) > 0$ on all of $(0, \infty)$ forces $a_1(r) = c_+ r^{\gamma_1^+} + c_- r^{\gamma_1^-}$ with $c_\pm \ge 0$ (not both zero, and zero logarithmic term when $\lambda_1 = -25/4$ since $c_1 + c_2 \log r$ changes sign on $(0, \infty)$ unless $c_2 = 0$). For every $m \ge 2$, $\lambda_m > \lambda_1$ gives $\gamma_m^- < \gamma_1^- \le \gamma_1^+ < \gamma_m^+$, while positivity of $w$ and $\phi_1$ yields $|a_m(r)| \le (\|\phi_m\|_\infty / \min_L \phi_1)\, a_1(r)$ on $(0, \infty)$, forcing both coefficients of $a_m(r) = b_m^+ r^{\gamma_m^+} + b_m^- r^{\gamma_m^-}$ to vanish ($r \to \infty$ kills $b_m^+$, $r \downarrow 0$ kills $b_m^-$). Hence $w(r, \omega) \equiv (c_+ r^{\gamma_1^+} + c_- r^{\gamma_1^-})\phi_1(\omega)$, so $(w - r\partial_r w)(1, \omega_*) = (c_+(1 - \gamma_1^+) + c_-(1 - \gamma_1^-))\phi_1(\omega_*) > 0$, contradicting $(w - r\partial_r w)(1, \omega_*) \le 0$. Thus $\psi > 0$ strictly outside a large ball $B_{R_1}$.

For each $p \in \mathrm{Sing}(\Sigma)$, by Simon~\cite{Sim83b} $\Sigma$ has a unique regular minimal tangent cone $C_p$ at $p$, so $|A_\Sigma(x)| = O(|x - p|^{-1})$ near $p$. Hence $|\nabla_\Sigma \psi| = |2 A_\Sigma(x^\top)| \lesssim |x - p|^{-1} \in L^2_{\mathrm{loc}}(\Sigma)$ (since $\int_0^1 r^{-2} r^6 dr < \infty$ in dimension~$7$), so $\psi \in W^{1,2}_{\mathrm{loc}}(\Sigma)$. Testing $L_\Sigma \psi = 0$ against $\eta_\rho^2 \psi_-$, where $\psi_- := \max(-\psi, 0) \in W_0^{1,2}(\Sigma \cap B_{R_1})$ and $\eta_\rho$ is a radial cutoff vanishing on $B_\rho(\mathrm{Sing}(\Sigma))$ and equal to $1$ outside $B_{2\rho}(\mathrm{Sing}(\Sigma))$, the cutoff flux on $A_{\rho, 2\rho}(p)$ is $O(\rho^{-1}\cdot \rho^{-1} \cdot \rho^7) = O(\rho^5) \to 0$ as $\rho \downarrow 0$, yielding $Q_\Sigma(\psi_-, \psi_-) = 0$. By stability of $\mathrm{Reg}(\Sigma)$, for any $\zeta \in C_c^\infty(\mathrm{Reg}(\Sigma))$ and $t \in \mathbb{R}$, $0 \le Q_\Sigma(\psi_- + t\zeta, \psi_- + t\zeta) = 2t Q_\Sigma(\psi_-, \zeta) + t^2 Q_\Sigma(\zeta, \zeta)$, so polarization gives $Q_\Sigma(\psi_-, \zeta) = 0$ for all $\zeta \in C_c^\infty(\mathrm{Reg}(\Sigma))$. Thus $\psi_- \ge 0$ is a weak (hence smooth) nonnegative Jacobi field on the connected manifold $\mathrm{Reg}(\Sigma)$ vanishing outside $B_{R_1}$; by the strong maximum principle, $\psi_- \equiv 0$, so $\psi \ge 0$ and hence $\psi > 0$ everywhere on $\mathrm{Reg}(\Sigma)$.

\emph{Step 3: Eliminating $\mathrm{Sing}(\Sigma)$ via Simons's identity and the refined Kato inequality.}
Suppose for contradiction that $p \in \mathrm{Sing}(\Sigma)$, and pick a small open neighborhood $U' \Subset \Sigma$ of $p$ in $\Sigma$ (disjoint from $\mathrm{Sing}(\Sigma) \setminus \{p\}$) whose boundary $\partial U' \subset \mathrm{Reg}(\Sigma)$ is a smooth $6$-submanifold. Set $s := \frac{2}{7}$ and $\alpha := \frac{1 - s}{2} = \frac{5}{14}$, and define $B(x) := (1 + |A_\Sigma(x)|^2)^{\alpha}$.
\begin{itemize}
\item Near the isolated singularity $p \in U'$, Simon~\cite{Sim83b} gives $|A_\Sigma| = O(r^{-1})$ and $|\nabla A_\Sigma| = O(r^{-2})$. Since $\alpha - \frac{1}{2} = -\frac{1}{7} < 0$, $(1 + |A_\Sigma|^2)^{\alpha - 1/2} \le 1$ on $\mathrm{Reg}(\Sigma)$, so $|\nabla B| = 2\alpha(1 + |A_\Sigma|^2)^{\alpha - 1} |A_\Sigma|\,|\nabla|A_\Sigma|| \le 2\alpha |\nabla A_\Sigma| \lesssim r^{-2} \in L^2(U')$ (since $\int_0^1 r^{-4} r^6 dr < \infty$), hence $B \in W^{1,2}(U')$.
\item Setting $u := |A_\Sigma|^2$, Simons's identity~\cite{Sim68} gives $\Delta_\Sigma u = 2|\nabla A_\Sigma|^2 - 2u^2$, and the refined Kato inequality of Schoen--Simon--Yau~\cite{SSY75} gives $|\nabla |A_\Sigma||^2 \le \frac{7}{9} |\nabla A_\Sigma|^2$. Since $2(1 - \alpha) = 1 + s = \frac{9}{7}$, a direct calculation for $L_\Sigma^s := \Delta_\Sigma + (1 - s)|A_\Sigma|^2$ yields
\[
L_\Sigma^s B = \alpha(1 + u)^{\alpha - 2}\!\left[2|\nabla A_\Sigma|^2 + 2u\!\left(|\nabla A_\Sigma|^2 - \frac{9}{7}|\nabla|A_\Sigma||^2\right) + 2u(1 + u)\right] \ge 0 \quad \text{on } \mathrm{Reg}(\Sigma) \cap U'.
\]
\item Meanwhile $L_\Sigma^s \psi = L_\Sigma \psi - s|A_\Sigma|^2 \psi = -s|A_\Sigma|^2 \psi \le 0$ on $U'$. Choose $\epsilon > 0$ small so $\epsilon B < \psi$ on $\partial U'$, and set $\varphi := (\epsilon B - \psi)_+ \in W_0^{1,2}(U')$. Testing $L_\Sigma^s(\epsilon B - \psi) \ge 0$ against $\eta_\rho^2 \varphi$ (with cutoff flux on $A_{\rho, 2\rho}(p)$ bounded by $\int_{A_{\rho, 2\rho}} |\nabla(\epsilon B - \psi)|\,|\varphi|\,|\nabla \eta_\rho| \lesssim \rho^{-2} \cdot \rho^{-5/7} \cdot \rho^{-1} \cdot \rho^7 = O(\rho^{23/7}) \to 0$ as $\rho \downarrow 0$) yields $Q_\Sigma^s(\varphi, \varphi) \le 0$. By stability ($Q_\Sigma(\varphi, \varphi) \ge 0$),
\[
s\int_{U'} |\nabla \varphi|^2 \le (1 - s) Q_\Sigma(\varphi, \varphi) + s\int_{U'} |\nabla \varphi|^2 = Q_\Sigma^s(\varphi, \varphi) \le 0,
\]
forcing $\nabla \varphi \equiv 0$ on $U'$ and hence $\varphi \equiv 0$ (as $\varphi \in W_0^{1,2}(U')$ vanishes on $\partial U'$). Thus
\[
\epsilon |A_\Sigma(x)|^{5/7} \le \epsilon B(x) \le \psi(x) \le 2 \sup_{U'} |x| < \infty \qquad \forall\, x \in \mathrm{Reg}(\Sigma) \cap U'.
\]
\end{itemize}
This uniform curvature bound $\sup_{U'} |A_\Sigma| < \infty$ forces every tangent cone of $\Sigma$ at $p$ to be a flat hyperplane (hence multiplicity~$1$, as $V = |\Sigma|$ has multiplicity-$1$ tangent cones), so $\Sigma$ is smooth at $p$ by Allard regularity~\cite{All72}, contradicting $p \in \mathrm{Sing}(\Sigma)$. Thus $\mathrm{Sing}(\Sigma) = \emptyset$.
\end{proof}

\begin{lemma}[Strict disjointness, co-countable smoothness of $\Gamma^{(c)}$, and exhaustion]\label{lem:generic-smooth}
The family $\{\Gamma^{(c)}\}_{c \in (0, c_0)}$ satisfies:
\begin{enumerate}
\item For any $0 < c_1 < c_2 < c_0$, $\Gamma^{(c_1)} \cap \Gamma^{(c_2)} = \emptyset$ (hence $\overline{\Omega_\infty^{(c_2)}} \subset \Omega_\infty^{(c_1)}$).
\item The set $\mathcal{S} := \{c \in (0, c_0) : \mathrm{Sing}(\Gamma^{(c)}) \neq \emptyset\}$ is at most countable.
\item \emph{Exhaustion:} $\bigcup_{c \in (0, c_0)} \Omega_\infty^{(c)} = \mathrm{int}(\widehat{U})$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Since $\Omega_\infty^{(c_2)} \subset \Omega_\infty^{(c_1)}$ (Lemma~\ref{lem:forced-mcf}(2)) and both $\Gamma^{(c_1)}, \Gamma^{(c_2)}$ are locally stable, optimal-regularity CMC hypersurfaces with $0 < c_1 < c_2$, generalized first variation $c_i \nu_{\mathrm{out}}$ across $\mathrm{Sing}$, and multiplicity-$1$ regular tangent cones (Lemma~\ref{lem:mcf-reg}(1)), Lemma~\ref{lem:sing-smp} immediately yields $\Gamma^{(c_1)} \cap \Gamma^{(c_2)} = \emptyset$, hence $\overline{\Omega_\infty^{(c_2)}} \subset \Omega_\infty^{(c_1)}$.

(2) Let $\mathcal{C} \subset (0, c_0)$ be the co-countable set of continuity points of $c \mapsto \operatorname{Vol}_g(\Omega_\infty^{(c)})$. Suppose for contradiction that $\mathcal{S} \cap \mathcal{C}$ is uncountable. Then $\mathcal{S} \cap \mathcal{C}$ contains a two-sided condensation point $c_* \in \mathcal{S} \cap \mathcal{C}$, so there exists a strictly increasing sequence $c_j \in \mathcal{S} \cap \mathcal{C}$ with $c_j \uparrow c_*$.

Since $\Omega_\infty^{(c_*)} \subset \Omega_\infty^{(c_j)}$, inward $\mathcal{F}_{c_j}$-minimality of $\Omega_\infty^{(c_j)}$ (Lemma~\ref{lem:forced-mcf}(3)) gives
\[
\mathrm{Per}_g(\Omega_\infty^{(c_j)}) + c_j \operatorname{Vol}_g(\Omega_\infty^{(c_j)}) \le \mathrm{Per}_g(\Omega_\infty^{(c_*)}) + c_j \operatorname{Vol}_g(\Omega_\infty^{(c_*)}).
\]
Since $c_* \in \mathcal{C}$, $\operatorname{Vol}_g(\Omega_\infty^{(c_j)}) \to \operatorname{Vol}_g(\Omega_\infty^{(c_*)})$, so $\limsup_{j \to \infty} \mathcal{H}^7_g(\Gamma^{(c_j)}) \le \mathcal{H}^7_g(\Gamma^{(c_*)})$. Combined with lower semicontinuity of perimeter, $\mathcal{H}^7_g(\Gamma^{(c_j)}) \to \mathcal{H}^7_g(\Gamma^{(c_*)})$, and $|\Gamma^{(c_j)}| \rightharpoonup |\Gamma^{(c_*)}|$ as varifolds with multiplicity~$1$ strictly from the outside.

Pick $q_j \in \mathrm{Sing}(\Gamma^{(c_j)})$. By Allard regularity~\cite{All72} away from the finite set $\mathrm{Sing}(\Gamma^{(c_*)})$, passing to a subsequence $q_j \to p \in \mathrm{Sing}(\Gamma^{(c_*)})$. Fix a normal coordinate ball $B_{2\rho_0}^g(p) \Subset \mathrm{int}(\widehat{U}) \setminus \overline{E_{c_0}}$ with $\rho_0 := \frac{1}{4}\min\{1,\, r_{\mathrm{inj}}(\widehat{U}, \widetilde{U}, g),\, \operatorname{dist}_g(p, \overline{E_{c_0}} \cup \partial \widehat{U})\} > 0$ (so $\exp_p^{-1} : B_{2\rho_0}^g(p) \xrightarrow{\sim} B_{2\rho_0}(0) \subset \mathbb{R}^8$ is a global single-valued diffeomorphism). Let $r_j := \operatorname{dist}_g(q_j, p) > 0$ (strictly positive by~(1)), and pass to a strictly decreasing subsequence with $r_j < \rho_0/(2j)$ (so $U_j := B_{2j}(0) \Subset r_j^{-1}\exp_p^{-1}(B_{\rho_0}^g(p))$ is a monotone exhaustion $U_j \uparrow \mathbb{R}^8$). Rescale $(B_{\rho_0}^g(p), g)$ around $p$ by $r_j^{-1}$ via $\exp_p^{-1}$ and restrict to $U_j$, obtaining metrics $g_j \to g_{\mathrm{Euc}}$ in $C^\infty_{\mathrm{loc}}(\mathbb{R}^8)$, inward $\mathcal{F}_{r_j c_j}$-minimizing sets $\widehat{\Omega}_j := r_j^{-1}\exp_p^{-1}(\Omega_\infty^{(c_j)} \cap B_{\rho_0}^g(p)) \cap U_j$, boundaries $\widehat{\Gamma}_j := r_j^{-1}\exp_p^{-1}(\Gamma^{(c_j)} \cap B_{\rho_0}^g(p)) \cap U_j$ with $|\vec{H}_{g_j}(\widehat{\Gamma}_j)|_{g_j} \equiv r_j c_j \to 0$, and singular points $\hat q_j := r_j^{-1}\exp_p^{-1}(q_j) \in \partial B_1(0) \cap \mathrm{Sing}(\widehat{\Gamma}_j)$. For any fixed $R > 0$ and any small fixed continuity radius $\rho > 0$ of $|\Gamma^{(c_*)}|$ around $p$ (so $|\Gamma^{(c_*)}|(\partial B_\rho(p)) = 0$), Allard's monotonicity formula~\cite{All72} gives for all $j$ large enough that $R r_j < \rho$:
\[
e^{c_0 R r_j}\frac{\mathcal{H}^7_g(\Gamma^{(c_j)} \cap B_{R r_j}(p))}{\omega_7 (R r_j)^7} \le e^{C\Lambda_0 \rho^2 + c_0 \rho}\frac{\mathcal{H}^7_g(\Gamma^{(c_j)} \cap B_\rho(p))}{\omega_7 \rho^7} \xrightarrow{j \to \infty} e^{C\Lambda_0 \rho^2 + c_0 \rho}\frac{\mathcal{H}^7_g(\Gamma^{(c_*)} \cap B_\rho(p))}{\omega_7 \rho^7}.
\]
Letting $\rho \downarrow 0$ yields $\limsup_{j \to \infty} \mathcal{H}^7_{g_j}(\widehat{\Gamma}_j \cap B_R(0))/(\omega_7 R^7) \le \Theta^7(|\Gamma^{(c_*)}|, p) = \Theta(C_p)$, where (passing to a subsequence along the same scales $r_j \downarrow 0$) $C_p$ is a multiplicity-$1$ regular non-flat stable minimal tangent cone of $\Gamma^{(c_*)}$ at $p$ (Lemma~\ref{lem:mcf-reg}(1)), dividing $\mathbb{R}^8 \setminus C_p$ into $E_+ \sqcup E_-$ so that simultaneous blow-up of $\Omega_\infty^{(c_*)} \subset \Omega_\infty^{(c_j)}$ gives $\mathrm{spt}\|V_\infty\| \subset \overline{E_+}$ directly.

By Allard's integral varifold compactness theorem~\cite{All72}, passing to a subsequence $\hat q_j \to \hat q_\infty \in \partial B_1(0)$, $\mathbf{1}_{\widehat{\Omega}_j} \to \mathbf{1}_{\widehat{\Omega}_\infty}$ in $L^1_{\mathrm{loc}}(\mathbb{R}^8)$, and $|\widehat{\Gamma}_j| \rightharpoonup V_\infty$ as stationary integral $7$-varifolds in $\mathbb{R}^8$ supported in $\overline{E_+}$, with $\Theta_\infty(V_\infty) \le \Theta(C_p)$ and $\hat q_\infty \in \mathrm{spt}\|V_\infty\|$ (by Allard's lower density bound on $\widehat{\Gamma}_j$). At any regular point $x \in \mathrm{Reg}(V_\infty)$ of multiplicity~$1$, Allard's regularity theorem~\cite{All72} (since $|\vec{H}_{g_j}(\widehat{\Gamma}_j)|_{g_j} = r_j c_j \to 0$) implies smooth single-sheet graphical convergence $\widehat{\Gamma}_j \to \mathrm{Reg}(V_\infty)$ near $x$, so $\mathbf{1}_{\widehat{\Omega}_j}$ (and hence $\mathbf{1}_{\widehat{\Omega}_\infty}$) jumps from $1$ to $0$ across $\mathrm{Reg}(V_\infty)$ near $x$. Thus Lemma~\ref{lem:inward-compact} ($d = 7$) applies to $V_\infty$, yielding global stability of $\mathrm{Reg}(V_\infty)$, absence of classical singularities, and $\dim_{\mathcal{H}}(\mathrm{Sing}(V_\infty)) \le 0$ (hence $\mathcal{H}^6(\mathrm{Sing}(V_\infty)) = 0$).

For any connected component $U_a$ of $\mathrm{Reg}(V_\infty)$, since $\overline{U_a} \setminus U_a \subset \mathrm{Sing}(V_\infty)$ has $\mathcal{H}^6$-measure~$0$, the $\mathcal{H}^6$-capacity cutoff argument shows that $V_a := V_\infty \llcorner \overline{U_a}$ is a stationary integral $7$-varifold in $\mathbb{R}^8$ supported in $\overline{E_+}$. By the convex hull property, $V_a$ is unbounded, and any tangent cone of $V_a$ at infinity lies in $\overline{E_+}$, hence has support $C_p$ by Solomon--White~\cite{SW89} and Ilmanen~\cite{Ilm96}, giving $\Theta_\infty(V_a) \ge \Theta(C_p)$. Since $\sum_a \Theta_\infty(V_a) = \Theta_\infty(V_\infty) \le \Theta(C_p)$, $\mathrm{Reg}(V_\infty)$ has a single connected component, $\Theta_\infty(V_\infty) = \Theta(C_p)$, and the tangent cone at infinity of $V_\infty$ is $1|C_p|$ (multiplicity~$1$). Hence $V_\infty = 1|\widehat{\Sigma}_\infty|$ has multiplicity~$1$ everywhere on $\mathrm{Reg}(\widehat{\Sigma}_\infty)$. Moreover, at every $x \in \mathrm{Sing}(\widehat{\Sigma}_\infty)$ and any tangent cone $C_x = \lim_{k \to \infty} s_k^{-1}(V_\infty - x)$ ($s_k \downarrow 0$), fixing smooth radial cutoffs $\chi_k \in C_c^\infty(B_{2k}(0); [0, 1])$ equal to $1$ on $B_k(0)$ and choosing a diagonal subsequence $j_k \to \infty$ (with $2 j_k > |x| + 2 k s_k$ and $\mathbf{F}_{\chi_k}(s_k^{-1}(|\widehat{\Gamma}_{j_k}| - x),\, s_k^{-1}(V_\infty - x)) < 1/k$) yields rescaled inward $\mathcal{F}_{s_k r_{j_k} c_{j_k}}$-minimizing sets $\widetilde{\Omega}_k := s_k^{-1}(\widehat{\Omega}_{j_k} - x) \cap B_{2k}(0)$ on the monotone exhausting domains $B_{2k}(0) \uparrow \mathbb{R}^8$ with $|\partial^* \widetilde{\Omega}_k| \rightharpoonup C_x$ and inherited phase-jump hypothesis~(c) at every multiplicity-$1$ regular point of $C_x$ via Allard regularity on $V_\infty$ (exactly as in the proof of Lemma~\ref{lem:inward-compact}(3)); applying Lemma~\ref{lem:inward-compact} ($d = 7$) to $C_x$ together with Frankel's theorem on $S^7$ gives $C_x = m_x|C_x'|$ ($m_x \in \{1, 2\}$, $C_x'$ regular), and $\mathrm{Sing}(\widehat{\Sigma}_\infty)$ is discrete: if $x_k \in \mathrm{Sing}(\widehat{\Sigma}_\infty)$ accumulated at $x \in \mathrm{Sing}(\widehat{\Sigma}_\infty)$, then rescaling by $s_k^{-1}$ with $s_k := \frac{4}{3}|x_k - x| \downarrow 0$ converges to a tangent cone $m_x|C_x'|$, and Wickramasekera's Sheeting Theorem~\cite[Theorem~3.3]{Wic14} on balls covering $C_x' \cap \overline{A_{1/2, 1}}$ shows that $s_k^{-1}(\widehat{\Sigma}_\infty - x) \cap A_{1/2, 1}$ is smooth for large $k$, contradicting $s_k^{-1}(x_k - x) \in \mathrm{Sing} \cap A_{1/2, 1}$. If $m_x = 2$ along some sequence of scales, then as in Lemma~\ref{lem:collar-ext}(1), subsequential blow-up compactness and Wickramasekera's Sheeting Theorem~\cite[Theorem~3.3]{Wic14} on annuli away from $0$ (without assuming uniqueness of the tangent cone) yield $r > 0$ such that $\widehat{\Sigma}_\infty \cap (B_r(x) \setminus \{x\})$ is smooth and meets $\partial B_s(x)$ transversely for every $s \in (0, r)$, with fiber $\widehat{\Sigma}_\infty \cap \partial B_s(x)$ consisting of two disjoint connected smooth manifolds (matching the two sheets over the connected link $C_x' \cap S^7$ along the blow-up sequence); by Ehresmann's fibration theorem on $r : \widehat{\Sigma}_\infty \cap (B_r(x) \setminus \{x\}) \to (0, r)$, $\widehat{\Sigma}_\infty \cap (B_r(x) \setminus \{x\})$ splits into two disjoint connected multiplicity-$1$ smooth minimal sheets whose closures $\overline{S_1}, \overline{S_2}$ in $B_r(x)$ are stationary across $\{x\}$ (by zero $W^{1,2}$-capacity in dimension~$7$) and touch at $x$ from one side, contradicting Ilmanen's strong maximum principle~\cite[Theorem~A]{Ilm96}. Thus, whenever $\widehat{\Sigma}_\infty \neq C_p$, $V_\infty = |\widehat{\Sigma}_\infty|$ satisfies all hypotheses of Lemma~\ref{lem:one-sided-smooth}.
\begin{itemize}
\item \emph{Case 1 ($\widehat{\Sigma}_\infty = C_p$):} Since $C_p$ is regular away from $0$, $C_p \cap \partial B_1(0)$ is smooth with multiplicity~$1$; by Allard's regularity theorem~\cite{All72}, $\widehat{\Gamma}_j$ is smooth in a neighborhood of $\hat q_\infty \in \partial B_1(0) \cap C_p$ for all large $j$, contradicting $\hat q_j \in \partial B_1(0) \cap \mathrm{Sing}(\widehat{\Gamma}_j)$.
\item \emph{Case 2 ($\widehat{\Sigma}_\infty \neq C_p$):} By Lemma~\ref{lem:one-sided-smooth}, $\mathrm{Sing}(\widehat{\Sigma}_\infty) = \emptyset$; again by Allard's regularity theorem~\cite{All72}, $\widehat{\Gamma}_j$ is smooth near $\hat q_\infty \in \partial B_1(0)$ for all large $j$, contradicting $\hat q_j \in \partial B_1(0) \cap \mathrm{Sing}(\widehat{\Gamma}_j)$.
\end{itemize}
Both cases yield a contradiction, so $\mathcal{S}$ is at most countable.

(3) Using~(2), choose any strictly decreasing sequence $c_j \downarrow 0$ in $(0, \min(c_0, 1)) \setminus \mathcal{S}$, so every $\Gamma^{(c_j)} = \partial \Omega_\infty^{(c_j)}$ is a completely smooth closed CMC hypersurface in $\mathrm{int}(\widehat{U}) \setminus \overline{E_{c_0}}$ with $H_g^{\mathrm{out}}(\Gamma^{(c_j)}) \equiv c_j$. By Lemma~\ref{lem:forced-mcf}(2) and~(1), $E_{c_0} \Subset \Omega_\infty^{(c_1)} \Subset \Omega_\infty^{(c_2)} \Subset \dots \Subset \mathrm{int}(\widehat{U})$, so $\Omega_* := \bigcup_{c \in (0, c_0)} \Omega_\infty^{(c)} = \bigcup_{j=1}^\infty \Omega_\infty^{(c_j)} \subset \mathrm{int}(\widehat{U})$ is open, contains $E_{c_0} \Supset K_0 \supset \widehat{U} \setminus N_{\delta_0/2}(\partial \widehat{U})$, and satisfies $\mathbf{1}_{\Omega_\infty^{(c_j)}} \to \mathbf{1}_{\Omega_*}$ in $L^1(\widehat{U})$. Each $V_{c_j} := |\Gamma^{(c_j)}| = |\partial^* \Omega_\infty^{(c_j)}|$ is a multiplicity-$1$ integral $7$-varifold supported in $\overline{N_{\delta_0/2}(\partial \widehat{U})} \cap \mathrm{int}(\widehat{U})$ with $|\vec{H}_g(V_{c_j})|_g \equiv c_j \to 0$ and uniform mass bound $\|V_{c_j}\|_g(\widehat{U}) = \mathrm{Per}_g(\Omega_\infty^{(c_j)}) \le \mathcal{F}_{c_j}(\Omega_\infty^{(c_j)}) \le \mathcal{F}_{c_j}(E_{c_0}) \le \mathcal{F}_{c_0}(E_{c_0})$ (by inward $\mathcal{F}_{c_j}$-minimality of $\Omega_\infty^{(c_j)}$ against $E_{c_0} \subset \Omega_\infty^{(c_j)}$, Lemma~\ref{lem:forced-mcf}(3)). By Allard's integral varifold compactness theorem~\cite[Theorem~6.4]{All72}, passing to a subsequence $V_{c_j} \rightharpoonup V_0$ in $(\widetilde{U}, g)$, where $V_0$ is a $g$-stationary integral $7$-varifold in $(\widetilde{U}, g)$ supported in $\overline{N_{\delta_0/2}(\partial \widehat{U})} \cap \widehat{U}$ (strictly disjoint from $\overline{E_{c_0}}$).

We verify that $V_0$ has no classical singularities and is locally $g$-stable on $\mathrm{Reg}(V_0)$ everywhere in $(\widetilde{U}, g)$:
\begin{itemize}
\item \emph{Absence of classical singularities:} At any $x_0 \in \mathrm{spt}\|V_0\| \subset \widetilde{U} \setminus \overline{E_{c_0}}$ and any varifold tangent cone $C = \lim_{k \to \infty} (r_k^{-1}\exp_{x_0}^{-1})_\#(V_0 \llcorner B_{\rho_0}^g(x_0))$ in $\mathbb{R}^8$ (fixing a normal coordinate ball $B_{2\rho_0}^g(x_0) \Subset \widetilde{U} \setminus \overline{E_{c_0}}$ with $\rho_0 := \frac{1}{4}\min\{1,\, r_{\mathrm{inj}}(\widehat{U}, \widetilde{U}, g),\, \operatorname{dist}_g(x_0, \overline{E_{c_0}} \cup \partial \widetilde{U})\} > 0$, passing to a strictly decreasing subsequence $r_k < \rho_0/(2k)$, putting $\Psi_k := r_k^{-1}\exp_{x_0}^{-1} : B_{\rho_0}^g(x_0) \xrightarrow{\sim} B_{\rho_0/r_k}(0)$, working on the monotone exhaustion $U_k := B_{2k}(0) \Subset B_{\rho_0/r_k}(0)$ with smooth radial cutoffs $\chi_k \in C_c^\infty(B_{2k}(0); [0, 1])$ equal to $1$ on $B_k(0)$), choosing a diagonal subsequence $j_k \to \infty$ with $\mathbf{F}_{\chi_k}((\Psi_k)_\#(V_{c_{j_k}} \llcorner B_{\rho_0}^g(x_0)),\, (\Psi_k)_\#(V_0 \llcorner B_{\rho_0}^g(x_0))) < 1/k$ gives $\widetilde{V}_k := (\Psi_k)_\#(V_{c_{j_k}} \llcorner B_{\rho_0}^g(x_0)) \llcorner U_k \rightharpoonup C$ under rescaled metrics $g_k \to g_{\mathrm{Euc}}$ in $C^\infty_{\mathrm{loc}}(\mathbb{R}^8)$ with inward $\mathcal{F}_{r_k c_{j_k}}$-minimizing sets $\widetilde{\Omega}_k := \Psi_k(\Omega_\infty^{(c_{j_k})} \cap B_{\rho_0}^g(x_0)) \cap U_k$ converging in $L^1_{\mathrm{loc}}(\mathbb{R}^8)$ to a limiting phase $\widetilde{\Omega}_0$ and rescaled mean curvatures $r_k c_{j_k} \to 0$. At every multiplicity-$1$ regular point $y \in \mathrm{Reg}(C)$, Allard's regularity theorem~\cite{All72} (since $|\vec{H}_{g_k}| = r_k c_{j_k} \to 0$) yields smooth multiplicity-$1$ graphical convergence $\Psi_k(\Gamma^{(c_{j_k})} \cap B_{\rho_0}^g(x_0)) \cap U_k \to \mathrm{Reg}(C)$ near $y$, so $\mathbf{1}_{\widetilde{\Omega}_k}$ (and hence $\mathbf{1}_{\widetilde{\Omega}_0}$) jumps from $1$ to $0$ across $\mathrm{Reg}(C)$ near $y$, verifying hypothesis~(c) of Lemma~\ref{lem:inward-compact} on the exhausting domains $U_k \uparrow \mathbb{R}^8$. By Lemma~\ref{lem:inward-compact}(3) ($d = 7$), no tangent cone $C$ of $V_0$ is supported on a union of three or more half-hyperplanes meeting along a $6$-plane; hence $V_0$ has no classical singularities~\cite[Section~3, Remark~(3)]{Wic14}.
\item \emph{Local $g$-stability of $\mathrm{Reg}(V_0)$:} At every regular point $x \in \mathrm{Reg}(V_0)$ of multiplicity~$1$, Allard's regularity theorem~\cite{All72} (since $|\vec{H}_g(V_{c_j})|_g = c_j \to 0$) implies smooth single-sheet graphical convergence $\Gamma^{(c_j)} \to \mathrm{Reg}(V_0)$ near $x$, so $\mathbf{1}_{\Omega_*}$ jumps from $1$ to $0$ across $\mathrm{Reg}(V_0)$ near $x$. On $\widetilde{U} \setminus \overline{E_{c_0}}$, every $\Omega_\infty^{(c_j)}$ is inward $\mathcal{F}_{c_j}$-minimizing (with $c_j > 0$ helping every inward deletion $E_j = \Omega_\infty^{(c_j)} \setminus T \subset \Omega_\infty^{(c_j)}$ since $\mathrm{Per}_g(\Omega_\infty^{(c_j)}; T) \le \mathrm{Per}_g(\Omega_\infty^{(c_j)}; T) + c_j \mathrm{Vol}_g(\Omega_\infty^{(c_j)} \cap T) \le \mathcal{H}^7_g(\partial T \cap \Omega_\infty^{(c_j)})$). Repeating the exact normal-cylinder and normal-tube deletion arguments of Lemma~\ref{lem:inward-compact}(1)--(2) directly in $(\widetilde{U} \setminus \overline{E_{c_0}}, g)$ shows that every connected component $\Sigma_0$ of $\mathrm{Reg}(V_0)$ has constant multiplicity $m \in \{1, 2\}$ (with phase jump $(1, 0)$ if $m = 1$ and phase $(1, 1)$ if $m = 2$) and satisfies $Q_{\Sigma_0, g}(\varphi, \varphi) \ge 0$ for every nonnegative $\varphi \in C_c^\infty(\Sigma_0)$, hence $Q_{\Sigma_0, g}(\psi, \psi) = Q_{\Sigma_0, g}(|\psi|, |\psi|) \ge 0$ for every compactly supported smooth normal section $\psi \in \Gamma_c^\infty(N\Sigma_0)$. Thus $V_0$ is globally $g$-stable on $\mathrm{Reg}(V_0)$.
\end{itemize}
We claim $\mathrm{spt}\|V_0\| \subset \partial \widehat{U}$. This holds trivially if $V_0 = 0$. If $V_0 \neq 0$, then Proposition~\ref{prop:decomp} decomposes $\mathrm{spt}\|V_0\|$ into finitely many pairwise disjoint connected closed LSMHs $\Sigma'_1, \dots, \Sigma'_L \subset \overline{N_{\delta_0/2}(\partial \widehat{U})} \cap \widehat{U}$ in $(\widetilde{U}, g)$. Since each $\Sigma'_a \subset \widehat{U}$ lies on one side of every boundary component $S_i \subset \partial \widehat{U}$ in $(\widetilde{U}, g)$ and both have finite singular sets, Wickramasekera's strong maximum principle~\cite[Theorem~19.1(b)]{Wic14} (or Ilmanen~\cite[Theorem~A]{Ilm96}) implies either $\Sigma'_a = S_i$ or $\Sigma'_a \cap S_i = \emptyset$. If some $\Sigma'_a$ were disjoint from $\partial \widehat{U}$, then $\Sigma'_a \subset \overline{N_{\delta_0/2}(\partial \widehat{U})} \cap \mathrm{int}(\widehat{U}) \subset N_{\delta_0}(\partial \widehat{U}) \cap \mathrm{int}(\widehat{U})$ would define an element of $\mathcal{M}_{\mathrm{fin}}$ contained in $N_{\delta_0}(\partial \widehat{U}) \cap \mathrm{int}(\widehat{U})$, contradicting our choice of $\delta_0$. Hence every $\Sigma'_a$ equals some $S_i \subset \partial \widehat{U}$, proving $\mathrm{spt}\|V_0\| \subset \partial \widehat{U}$.

Finally, suppose for contradiction that there exists $x_0 \in \partial \Omega_* \cap \mathrm{int}(\widehat{U})$. Choose $r \in (0, \frac{1}{4}\mathrm{inj}_g(\widehat{U}, \widetilde{U}))$ small enough that $\overline{B_r^g(x_0)} \Subset \mathrm{int}(\widehat{U}) \setminus \overline{E_{c_0}}$ (disjoint from $\partial \widehat{U} \supset \mathrm{spt}\|V_0\|$). By upper semicontinuity of Radon measures on compact sets under $V_{c_j} \rightharpoonup V_0$, $\|V_{c_j}\|_g(B_r^g(x_0)) \le \|V_{c_j}\|_g(\overline{B_r^g(x_0)}) \to 0$. On the other hand, since $x_0 \in \partial \Omega_*$, $B_{r/2}^g(x_0)$ contains both a point $y_1 \in \Omega_* = \bigcup_j \Omega_\infty^{(c_j)}$ (hence $y_1 \in \Omega_\infty^{(c_j)}$ for all sufficiently large $j$) and a point $y_2 \in \mathrm{int}(\widehat{U}) \setminus \Omega_* \subset \mathrm{int}(\widehat{U}) \setminus \Omega_\infty^{(c_j)}$ (for all $j$). By connectedness of $B_{r/2}^g(x_0)$, for every sufficiently large $j$ there exists $z_j \in B_{r/2}^g(x_0) \cap \partial \Omega_\infty^{(c_j)} = B_{r/2}^g(x_0) \cap \Gamma^{(c_j)}$. Since $B_{r/2}^g(z_j) \subset B_r^g(x_0)$ and $|\vec{H}_g(V_{c_j})|_g \equiv c_j \le c_0$, Allard's monotonicity formula gives $\|V_{c_j}\|_g(B_r^g(x_0)) \ge \|V_{c_j}\|_g(B_{r/2}^g(z_j)) \ge \alpha_0 (r/2)^7 > 0$ uniformly in $j$, contradicting $\|V_{c_j}\|_g(B_r^g(x_0)) \to 0$. Thus $\partial \Omega_* \cap \mathrm{int}(\widehat{U}) = \emptyset$; since $\Omega_* \supset E_{c_0}$ is a nonempty open subset of the connected open set $\mathrm{int}(\widehat{U})$, we conclude $\Omega_* = \mathrm{int}(\widehat{U})$.
\end{proof}

\section{All-Dimension Confined Min-Max Theory, Boundary Elimination, and Geodesic-Distance Avoidance}\label{app:collar}

This appendix provides the relative mod-$2$ annular selection, interior regularity, varying-metric compactness, boundary elimination, and geodesic-distance avoidance proofs used in Section~\ref{sec:collar}.

We first record the exact space of relative cycles used throughout Sections~\ref{sec:collar}--\ref{sec:contradiction}. For any compact smooth connected Riemannian $(n+1)$-manifold with boundary $(N^{n+1}, h)$ ($n \ge 2$), let $\mathcal{C}(N)$ denote the space of Caccioppoli sets (sets of finite perimeter) in $N$, and define the \emph{relative boundary cycle space}
\[
\mathcal{Z}_{n,\mathrm{rel}}^0(N, \partial N; \mathbb{Z}_2) := \big\{[\partial \Omega] \in \mathcal{Z}_{n,\mathrm{rel}}(N, \partial N; \mathbb{Z}_2) : \Omega \in \mathcal{C}(N)\big\},
\]
the connected component of $0$ in the space of mod-$2$ relative $n$-cycles (equivalence classes modulo mod-$2$ flat $n$-chains supported in $\partial N$), equipped with the relative flat norm $\mathcal{F}_{\mathrm{rel}}$, the mass norm $\mathbf{M}$, and the varifold $\mathbf{F}$-metric~\cite[Section~2.2]{LMN18}, \cite[Section~2.3]{Son23} (cf.\ the integral-current formulation~\cite[Section~3]{LZ21}). As established natively in $\mathcal{Z}_{n,\mathrm{rel}}^0(N, \partial N; \mathbb{Z}_2)$ by Lemma~\ref{lem:rel-selection}(a)--(b) below (the $\mathbb{Z}_2$-counterpart of~\cite[Definition~3.2, Lemma~3.3, and Lemma~3.15]{LZ21}), every element $\tau \in \mathcal{Z}_{n,\mathrm{rel}}^0(N, \partial N; \mathbb{Z}_2)$ has a unique canonical representative $T \in \tau$ with $\mathbf{M}(T) = \mathbf{M}(\tau)$ and $\|T\|(\partial N) = 0$, given explicitly by the mod-$2$ rectifiable $n$-chain $T = \partial \Omega \llcorner \mathrm{int}(N)$ for a Caccioppoli set $\Omega \in \mathcal{C}(N)$ (unique up to $\Omega \mapsto N \setminus \Omega$); here $T$ is a locally integral mod-$2$ $n$-cycle in $\mathrm{int}(N)$ (we do not require $T$ to have finite boundary mass along $\partial N$ as an integral current on all of $N$, whereas the global Caccioppoli boundary $\partial[[\Omega]]$ on $N$ includes the boundary trace on $\partial N$), and on every open subset $N' \Subset \mathrm{int}(N)$, $T \llcorner N' = \partial(\Omega \cap N') \llcorner N'$ is a mod-$2$ boundary in $N'$. Because distinct relative homology classes in $H_n(N, \partial N; \mathbb{Z}_2)$ have positive mutual $\mathcal{F}_{\mathrm{rel}}$-separation (by Lemma~\ref{lem:rel-selection}(b): whenever $\mathcal{F}_{\mathrm{rel}}(\tau_1 - \tau_2) < \varepsilon_{\mathrm{hom}}$ there exists $Q \in \mathbf{I}_{n+1}(N; \mathbb{Z}_2)$ with $\tau_1 - \tau_2 = [\partial Q]$), all sufficiently $\mathcal{F}_{\mathrm{rel}}$-fine deformation steps, Almgren--Pitts discretizations, interpolations, and isotopy tightenings preserve $\mathcal{Z}_{n,\mathrm{rel}}^0(N, \partial N; \mathbb{Z}_2)$. As in~\cite[Section~2.3]{Son23} and~\cite[Section~2.2]{LMN18}, $\mathcal{Z}_{n,\mathrm{rel}}^0(N, \partial N; \mathbb{Z}_2)$ is weakly homotopy equivalent to $\mathbb{RP}^\infty$ (the double cover $\Omega \mapsto [\partial \Omega]$ from $\mathcal{C}(N)$ has deck transformation $\Omega \mapsto N \setminus \Omega$), and the $p$-width $\omega_p(N, h)$ is defined over flat-continuous $p$-sweepouts $\Phi : X \to \mathcal{Z}_{n,\mathrm{rel}}^0(N, \partial N; \mathbb{Z}_2)$ with no concentration of mass satisfying $\Phi^*(\bar\lambda^p) \neq 0 \in H^p(X; \mathbb{Z}_2)$.

In direct mod-$2$ analogy with~\cite[Definition~3.18]{LZ21}, for any relatively open subset $U \subset N$ and $\varepsilon, \delta > 0$, we write $\mathcal{A}_n(U; \varepsilon, \delta; \mathcal{F}_{\mathrm{rel}})$ for the set of all $\tau \in \mathcal{Z}_{n,\mathrm{rel}}^0(N, \partial N; \mathbb{Z}_2)$ such that every sequence $\tau = \tau_0, \tau_1, \dots, \tau_m \in \mathcal{Z}_{n,\mathrm{rel}}^0(N, \partial N; \mathbb{Z}_2)$ with $\operatorname{spt}(\tau_i - \tau) \subset U$, $\mathcal{F}_{\mathrm{rel}}(\tau_i - \tau_{i-1}) \le \delta$, and $\mathbf{M}(\tau_i) \le \mathbf{M}(\tau) + \delta$ ($1 \le i \le m$) satisfies $\mathbf{M}(\tau_m) \ge \mathbf{M}(\tau) - \varepsilon$. A varifold $V \in \mathcal{V}_n(N)$ is \emph{almost minimizing in $U$ with free boundary (in the $\mathcal{F}_{\mathrm{rel}}$-sense within $\mathcal{Z}_{n,\mathrm{rel}}^0$)} if there exist sequences $\varepsilon_i \to 0$, $\delta_i \to 0$, and $\tau_i \in \mathcal{A}_n(U; \varepsilon_i, \delta_i; \mathcal{F}_{\mathrm{rel}})$ whose canonical representatives $T_i \in \tau_i$ satisfy the \emph{global} varifold approximation $\mathbf{F}_N(|T_i|, V) \le \varepsilon_i$.

Now fix $k \ge 1$ and $p \ge 1$. On the strictly contracting collar $\gamma_k(\Sigma^{(k)} \times [0, \tau_k])$ of Proposition~\ref{prop:conformal}, introduce the $\tilde g_k$-arclength inward Fermi coordinate
\[
r(y) := \operatorname{dist}_{\tilde g_k}(y, \Sigma^{(k)}) = \int_0^{t(y)} \phi_k(s)\, ds \in [0, \tilde\tau_k], \qquad \tilde\tau_k := \int_0^{\tau_k} \phi_k(s)\, ds \in [\lambda_k \tau_k, \tau_k],
\]
so that $\tilde g_k = \tilde g_r \oplus dr^2$ on $\Phi_k(\Sigma^{(k)} \times [0, \tilde\tau_k]) := \gamma_k(\Sigma^{(k)} \times [0, \tau_k])$, $\Phi_k(\Sigma^{(k)} \times \{0\}) = \Sigma^{(k)}$ is $\tilde g_k$-minimal, and every slice $\Phi_k(\Sigma^{(k)} \times \{r\})$ ($r \in (0, \tilde\tau_k]$) has $H_{\tilde g_k}^{\mathrm{out}}(\Phi_k(\Sigma^{(k)} \times \{r\})) \ge \frac{c_k}{2\tau_k} t(r) \ge \frac{c_k}{2\tau_k} r > 0$ (using $\phi_k \le 1 \implies t(r) \ge r$). Song's cylindrical manifold construction~\cite[Section~2.2]{Son23} therefore applies directly in dimension~$8$ using the $\tilde g_k$-arclength parametrization:
\begin{itemize}
\item Let $(\mathcal{C}(U_k), h_k)$ be the complete non-compact manifold with cylindrical ends obtained by gluing $(\Sigma^{(k)} \times [0, \infty), (\tilde g_k)|_{\Sigma^{(k)}} \oplus ds^2)$ along $\Sigma^{(k)}$, where $h_k$ is Lipschitz across $\Sigma^{(k)}$ and smooth on $\mathcal{C}(U_k) \setminus \Sigma^{(k)}$.
\item For each $\varepsilon \in (0, \tilde\tau_k/2)$, let $(U_{k,\varepsilon}, h_{k,\varepsilon})$ be Song's exact smooth compact approximation~\cite[Section~2.2, Lemmas~4--7 and Remark~5]{Son23}: define $\widetilde U_{k,\varepsilon} := U_k \setminus \Phi_k(\Sigma^{(k)} \times [0, \varepsilon))$, choose $\delta_\varepsilon \in (0, \varepsilon/2)$ (with $\delta_\varepsilon \to 0$) so that the inward $\tilde g_k$-Fermi collar $\tilde\gamma_\varepsilon : \partial \widetilde U_{k,\varepsilon} \times [-\delta_\varepsilon, 0] \to U_k$ lies inside $\Phi_k(\Sigma^{(k)} \times [\varepsilon/2, \varepsilon])$ and every slice has strictly positive outward $\tilde g_k$-mean curvature, and set $U_{k,\varepsilon} := \widetilde U_{k,\varepsilon} \cup \tilde\gamma_\varepsilon(\partial \widetilde U_{k,\varepsilon} \times [-\delta_\varepsilon, 0])$. In the inward $\tilde g_k$-Fermi chart $\gamma_{k,\varepsilon} : \partial U_{k,\varepsilon} \times [0, \hat d] \to U_{k,\varepsilon}$ ($\tilde g_k = g_{\varepsilon, \rho} \oplus d\rho^2$, where $\rho = 0$ is $\partial U_{k,\varepsilon}$ and $\rho = \delta_\varepsilon$ is $\partial \widetilde U_{k,\varepsilon}$), choose $z_\varepsilon \in (0, \delta_\varepsilon)$ and a smooth non-increasing function $\vartheta_\varepsilon : [0, \delta_\varepsilon] \to [1, \infty)$ such that $\vartheta_\varepsilon \equiv \Theta_\varepsilon$ is \emph{constant} on $[0, z_\varepsilon]$, $\vartheta_\varepsilon \equiv 1$ near $\delta_\varepsilon$, the constant-stretch cylindrical length $L_{\mathrm{const},\varepsilon} := \Theta_\varepsilon z_\varepsilon \to \infty$, and the transition length $\int_{z_\varepsilon}^{\delta_\varepsilon} \vartheta_\varepsilon(\rho)\, d\rho \to 0$ as $\varepsilon \to 0$. Define $h_{k,\varepsilon} := g_{\varepsilon, \rho} \oplus (\vartheta_\varepsilon(\rho)\, d\rho)^2$ on $\gamma_{k,\varepsilon}(\partial U_{k,\varepsilon} \times [0, \delta_\varepsilon])$ and $h_{k,\varepsilon} := \tilde g_k$ on $U_{k,\varepsilon} \setminus \gamma_{k,\varepsilon}(\partial U_{k,\varepsilon} \times [0, \delta_\varepsilon])$.
\item By~\cite[Lemma~4(1) and Remark~5]{Son23} (since $\partial U_{k,\varepsilon} \subset \Phi_k(\Sigma^{(k)} \times [\varepsilon/2, \varepsilon])$ and $\rho$ is the $\tilde g_k$-arclength coordinate), the boundary $\partial U_{k,\varepsilon}$ already has \emph{strictly positive outward $h_{k,\varepsilon}$-mean curvature}
\[
H_{h_{k,\varepsilon}}^{\mathrm{out}}(\partial U_{k,\varepsilon}) = \Theta_\varepsilon^{-1} H_{\tilde g_k}^{\mathrm{out}}(\partial U_{k,\varepsilon}) > 0
\]
everywhere on $\partial U_{k,\varepsilon}$, and the collar region $C_{k,\varepsilon}$ between $\partial U_{k,\varepsilon}$ and $\Sigma^{(k)}(\tau_k) = \Phi_k(\Sigma^{(k)} \times \{\tilde\tau_k\})$ is continuously foliated by smooth closed hypersurfaces whose $h_{k,\varepsilon}$-mean curvature vectors are everywhere non-zero and point strictly toward $\partial U_{k,\varepsilon}$.
\end{itemize}
Let $\omega_p(\mathcal{C}(U_k), h_k) := \lim_{L \to \infty} \omega_p(\mathcal{C}_L(U_k), h_k)$ be the $p$-width of $(\mathcal{C}(U_k), h_k)$ computed in $\mathcal{Z}_{7,\mathrm{rel}}^0$~\cite[Definition~8]{Son23}, where $\mathcal{C}_L(U_k) := U_k \cup (\Sigma^{(k)} \times [0, L])$ (note that $L \mapsto \omega_p(\mathcal{C}_L(U_k), h_k)$ is non-decreasing by domain monotonicity~\cite[Lemma~2.15(1)]{LMN18}). To establish $\lim_{\varepsilon \to 0} \omega_p(U_{k,\varepsilon}, h_{k,\varepsilon}) = \omega_p(\mathcal{C}(U_k), h_k)$ directly in dimension~$8$ (cf.~\cite[Lemma~5 and Section~2.4]{Son23}), set $L_\varepsilon := \int_0^{\delta_\varepsilon} \vartheta_\varepsilon(\rho)\, d\rho \to \infty$ as $\varepsilon \to 0$. Because $\partial \widetilde U_{k,\varepsilon} = \Phi_k(\Sigma^{(k)} \times \{\varepsilon\})$ and $r$ is the $\tilde g_k$-arclength inward Fermi coordinate, Gauss's lemma identifies $\gamma_{k,\varepsilon}(x, \rho) = \Phi_k(x, \varepsilon - \delta_\varepsilon + \rho)$ for $\rho \in [0, \delta_\varepsilon]$. Define the global homeomorphism $F_\varepsilon : U_{k,\varepsilon} \to \mathcal{C}_{L_\varepsilon}(U_k)$ (smooth away from the two slices $r = \varepsilon$ and $r = \tilde\tau_k$, mapping $\partial U_{k,\varepsilon}$ onto $\partial \mathcal{C}_{L_\varepsilon}(U_k) = \Sigma^{(k)} \times \{L_\varepsilon\}$) by
\[
F_\varepsilon(y) := \begin{cases}
\big(x,\; \int_\rho^{\delta_\varepsilon} \vartheta_\varepsilon(u)\, du\big) \in \Sigma^{(k)} \times [0, L_\varepsilon], & y = \gamma_{k,\varepsilon}(x, \rho),\; \rho \in [0, \delta_\varepsilon], \\[4pt]
\Phi_k\!\left(x,\; \frac{\tilde\tau_k}{\tilde\tau_k - \varepsilon}(r - \varepsilon)\right), & y = \Phi_k(x, r),\; r \in [\varepsilon, \tilde\tau_k], \\[4pt]
y, & y \in U_k \setminus \Phi_k(\Sigma^{(k)} \times [0, \tilde\tau_k]).
\end{cases}
\]
On the stretched collar $\rho \in [0, \delta_\varepsilon]$, the normal factor $(\vartheta_\varepsilon(\rho)\, d\rho)^2 = ds^2$ matches identically while $\tilde g_{\varepsilon - \delta_\varepsilon + \rho}$ differs from $(\tilde g_k)|_{\Sigma^{(k)}}$ by $1 + O_k(\varepsilon)$; on $r \in [\varepsilon, \tilde\tau_k]$, the linear radial rescaling has derivative $\frac{\tilde\tau_k}{\tilde\tau_k - \varepsilon} = 1 + O_k(\varepsilon)$ and displacement $\le \varepsilon$; and on the core $F_\varepsilon = \mathrm{Id}$ is an isometry. Hence $F_\varepsilon : (U_{k,\varepsilon}, h_{k,\varepsilon}) \to (\mathcal{C}_{L_\varepsilon}(U_k), h_k)$ is globally $(1 + \kappa_\varepsilon)$-bi-Lipschitz with $\kappa_\varepsilon = O_k(\varepsilon) \to 0$. Pushing forward and pulling back relative $p$-sweepouts in $\mathcal{Z}_{7,\mathrm{rel}}^0$ therefore gives $(1 + \kappa_\varepsilon)^{-7}\,\omega_p(\mathcal{C}_{L_\varepsilon}(U_k), h_k) \le \omega_p(U_{k,\varepsilon}, h_{k,\varepsilon}) \le (1 + \kappa_\varepsilon)^7\,\omega_p(\mathcal{C}_{L_\varepsilon}(U_k), h_k)$, and letting $\varepsilon \to 0$ (so $\kappa_\varepsilon \to 0$ and $L_\varepsilon \to \infty$) yields
\[
\omega_p(\mathcal{C}(U_k), h_k) = \lim_{\varepsilon \to 0} \omega_p(U_{k,\varepsilon}, h_{k,\varepsilon}).
\]

In dimensions $3 \le n + 1 \le 7$, Song~\cite[Theorem~10]{Son23} invokes the free-boundary regularity theorem of Li--Zhou~\cite[Theorem~5.2]{LZ21} and Sharp's bounded-index compactness theorem~\cite{Sha17}, both proved only for $2 \le n \le 6$. In dimension~$8$ ($n = 7$), we bypass both obstructions completely: Lemma~\ref{lem:rel-selection} below establishes the all-dimension relative mod-$2$ annular selection theorem within $\mathcal{Z}_{n,\mathrm{rel}}^0$, and Lemma~\ref{lem:bdry-elim} eliminates boundary support directly from $\mathcal{F}_{\mathrm{rel}}$-almost-minimality without invoking free-boundary boundary regularity.

Matching Section~\ref{subsec:nonempty-bdry} and Yangyang Li~\cite[Lemma~3.1 and Lemma~3.2]{Li23} (see also~\cite[Definition~4.19]{LZ21}), we distinguish two annular properties for an interior stationary $7$-varifold $V$ in an open $8$-manifold $(N, h)$ and an integer $m \ge 1$. A collection of $I_m := 5^m$ concentric open geodesic annuli $\{A_h(x, s_j, r_j)\}_{j=1}^{5^m}$ centered at $x \in N$ is called \emph{admissible in $(N, h)$} if $0 < s_j < r_j$ ($1 \le j \le 5^m$), $s_j > 40 r_{j+1}$ ($1 \le j < 5^m$), and there exists a compact margin $\eta > 0$ such that
\[
4 r_1 + \eta < \mathrm{inj}_{(N, h)}(x) \qquad \text{and} \qquad \overline{B_{4 r_1 + \eta}^{(N, h)}(x)} \Subset N.
\]
(Note that this local outer-radius condition admits arbitrarily small admissible tuples at every point of every smooth open Riemannian manifold, including noncompact manifolds with $\mathrm{inj}_h(x) = \infty$. Moreover, admissibility transfers cleanly in both directions between $(N, h)$ and any open subset $O \subset N$ containing the compact margin: if $R := 4 r_1 + \eta < \mathrm{inj}_{(O, h)}(x)$ and $\overline{B_R^{(O, h)}(x)} \Subset O$, then any curve in $N$ from $x$ exiting $O$ must cross $\partial O$ outside $\overline{B_R^{(O, h)}(x)}$ and therefore already has $h$-length $> R$ before its first exit from $O$, so $B_\rho^{(N, h)}(x) = B_\rho^{(O, h)}(x)$ for all $\rho \le R$, $\mathrm{inj}_{(N, h)}(x) \ge R > 4 r_1 + \eta/2$, and $\overline{B_{4 r_1 + \eta/2}^{(N, h)}(x)} \Subset O \subset N$; conversely, if $R := 4 r_1 + \eta < \mathrm{inj}_{(N, h)}(x)$ and $\overline{B_R^{(N, h)}(x)} \Subset O$, then every minimizing $N$-geodesic from $x$ of length $< R$ stays in $O$, yielding $B_\rho^{(O, h)}(x) = B_\rho^{(N, h)}(x)$ for all $\rho \le R$, $\mathrm{inj}_{(O, h)}(x) \ge R > 4 r_1 + \eta/2$, and $\overline{B_{4 r_1 + \eta/2}^{(O, h)}(x)} \Subset O$.)
\begin{itemize}
\item $V$ has \emph{Property $(m)_{\mathrm{AM}}$} (the annular mod-$2$ almost-minimizing property, relative to a closed ambient manifold or compact domain containing $N$) if for every $x \in N$ and every admissible $5^m$-tuple of concentric annuli around $x$ in $(N, h)$, $V$ is mod-$2$ $\mathcal{F}$-almost minimizing (or $\mathcal{F}_{\mathrm{rel}}$-almost minimizing in $\mathcal{Z}_{7,\mathrm{rel}}^0$) in at least one of these annuli;
\item $V$ has \emph{Property $(m)_{\mathrm{stab}}$} (the annular stability property) if $V$ is integral and for every $x \in N$ and every admissible $5^m$-tuple of concentric annuli around $x$ in $(N, h)$, $V$ is $h$-stable on $\mathrm{Reg}(V) \cap A_h(x, s_j, r_j)$ in at least one of these annuli.
\end{itemize}
By Proposition~\ref{prop:local-am-reg} below, Property $(m)_{\mathrm{AM}}$ implies optimal regularity and Property $(m)_{\mathrm{stab}}$; conversely, under uniform local mass bounds, varying-metric stationarity, smooth local convergence of the metrics, and optimal interior regularity (no classical singularities and discrete singular set) of the approximants, Property $(m)_{\mathrm{stab}}$ and optimal regularity pass to varifold limits by Lemma~\ref{lem:stab-compactness} below (applied in Theorems~\ref{thm:confined-minmax} and~\ref{thm:exhaust-limit}), whereas Property $(2p+1)_{\mathrm{AM}}$ is retained on the approximating manifolds $(U_{k,\varepsilon}, h_{k,\varepsilon})$ for the parity argument of Proposition~\ref{prop:even-mult}.

\begin{lemma}[All-dimension relative mod-$2$ annular selection in $\mathcal{Z}_{n,\mathrm{rel}}^0$]\label{lem:rel-selection}
Let $(N^{n+1}, h)$ ($n \ge 2$) be a compact smooth connected Riemannian manifold with (possibly empty) smooth boundary $\partial N$, and let $p \ge 1$. When $\partial N \neq \emptyset$, let $r_{\mathrm{Fermi}} > 0$ be smaller than both the normal injectivity radius of $\partial N$ in $(N, h)$ and $\frac{1}{2}\mathrm{inj}(\partial N, h|_{\partial N})$, and small enough that the two-point Fermi product metric $d_{\mathrm{Fermi}}((y_1, \tau_1), (y_2, \tau_2)) := \sqrt{d_{\partial N}(y_1, y_2)^2 + (\tau_1 - \tau_2)^2}$ is $(5/4)$-bi-Lipschitz to $d_h$ on $B_{\mathrm{Fermi}}(x, r_{\mathrm{Fermi}})$, where $B_{\mathrm{Fermi}}(x, r) := \{(y, \tau) \in \partial N \times [0, r_{\mathrm{Fermi}}) : d_{\partial N}(x, y)^2 + \tau^2 < r^2\}$ and $A_{\mathrm{Fermi}}(x, s, r) := B_{\mathrm{Fermi}}(x, r) \setminus \overline{B_{\mathrm{Fermi}}(x, s)}$ for $x \in \partial N$ and $0 < s < r < r_{\mathrm{Fermi}}/2$~\cite[Section~2.2]{LZ21}. (When $\partial N = \emptyset$, $\mathcal{Z}_{n,\mathrm{rel}}^0(N, \emptyset; \mathbb{Z}_2) = \mathcal{Z}_n^0(N; \mathbb{Z}_2)$ and only interior geodesic annuli occur.) Suppose $\omega_p(N, h) > 0$. Then there exists a varifold $V \in \mathcal{V}_n(N)$ such that:
\begin{enumerate}
\item $\|V\|_h(N) = \omega_p(N, h)$ and $V$ is stationary in $(N, h)$ with free boundary~\cite[Definition~2.1]{LZ21};
\item for every $x \in N$ and every collection of $I_{2p+1} = 5^{2p+1}$ concentric separated admissible annuli $\{A_j\}_{j=1}^{I_{2p+1}}$ centered at $x$---meaning interior geodesic annuli $A_h(x, s_j, r_j)$ with $4 r_1 + \eta < \mathrm{inj}_{(\mathrm{int}(N), h)}(x)$ and $\overline{B_{4 r_1 + \eta}^{(\mathrm{int}(N), h)}(x)} \Subset \mathrm{int}(N)$ for some $\eta > 0$ when $x \in \mathrm{int}(N)$, or Fermi boundary annuli $A_{\mathrm{Fermi}}(x, s_j, r_j) \subset B_{\mathrm{Fermi}}(x, r_{\mathrm{Fermi}}/4)$ when $x \in \partial N$, satisfying $0 < s_j < r_j$ ($1 \le j \le I_{2p+1}$) and $s_j > 40 r_{j+1}$ ($1 \le j < I_{2p+1}$)---$V$ is almost minimizing with free boundary in the $\mathcal{F}_{\mathrm{rel}}$-sense within $\mathcal{Z}_{n,\mathrm{rel}}^0(N, \partial N; \mathbb{Z}_2)$ in at least one $A_j$: there exist sequences $\varepsilon_i \downarrow 0$, $\delta_i \downarrow 0$, and $\tau_i \in \mathcal{A}_n(A_j; \varepsilon_i, \delta_i; \mathcal{F}_{\mathrm{rel}}) \subset \mathcal{Z}_{n,\mathrm{rel}}^0(N, \partial N; \mathbb{Z}_2)$ whose canonical representatives $T_i = \partial \Omega_i \llcorner \mathrm{int}(N) \in \tau_i$ ($\Omega_i \in \mathcal{C}(N)$) satisfy the global varifold approximation $\mathbf{F}_N(|T_i|, V) \le \varepsilon_i$.
\end{enumerate}
More generally, let $\widetilde{\Pi}$ be any collection of flat-continuous maps (with no concentration of mass) into $\mathcal{Z}_{n,\mathrm{rel}}^0(N, \partial N; \mathbb{Z}_2)$ that is closed under flat-continuous homotopies with no concentration of mass and satisfies $\mathbf{L}(\widetilde{\Pi}) := \inf_{\Psi \in \widetilde{\Pi}} \sup \mathbf{M} \circ \Psi > 0$. If $\mathcal{S} = \{\varphi_i : (Y_i)_0 \to \mathcal{Z}_{n,\mathrm{rel}}^0(N, \partial N; \mathbb{Z}_2)\}$ is any pulled-tight discrete sequence defined on finite cubical subcomplexes $Y_i \subset I(m, q_i)$ of uniformly bounded dimension $m \ge 1$ with $\mathbf{f}_{\mathbf{M}}(\varphi_i) \to 0$, $\limsup_{i \to \infty}\max_{v \in (Y_i)_0}\mathbf{M}(\varphi_i(v)) = \mathbf{L}(\widetilde{\Pi})$, critical set $\mathbf{C}(\mathcal{S})$ consisting solely of free-boundary stationary varifolds of mass $\mathbf{L}(\widetilde{\Pi})$, and continuous extensions $\widetilde{\Psi}_i : Y_i \to \mathcal{Z}_{n,\mathrm{rel}}^0(N, \partial N; \mathbb{Z}_2)$ in $\widetilde{\Pi}$ with $\widetilde{\Psi}_i|_{(Y_i)_0} = \varphi_i$ satisfying the vanishing cellwise mass oscillation condition
\[
\omega_i := \sup_{\gamma \in Y_i,\, y \in \gamma,\, u \in \gamma_0}\mathbf{M}_h\big(\widetilde{\Psi}_i(y) - \varphi_i(u)\big) \xrightarrow{i \to \infty} 0
\]
(for instance, the $\mathbf{M}$-continuous Almgren extensions of $\varphi_i$, where $\omega_i \le C_0(m)\mathbf{f}_{\mathbf{M}}(\varphi_i) \to 0$, or the restrictions to $Y_i$ of $\mathbf{M}$-continuous Almgren extensions of discrete maps on larger $m$-dimensional subcomplexes whose full mass fineness tends to $0$), then there exists $V \in \mathbf{C}(\mathcal{S})$ satisfying~(1) and~(2) with $\mathbf{L}(\widetilde{\Pi})$ in place of $\omega_p(N, h)$ and $m$ in place of $2p+1$.
\end{lemma}

\begin{proof}
We first verify individually each relative-cycle ingredient in the space $\mathcal{Z}_{n,\mathrm{rel}}^0(N, \partial N; \mathbb{Z}_2)$ for arbitrary dimension $n \ge 2$ (cf.~\cite[Sections~3--4 and Appendix~B]{LZ21}, \cite[Section~2.3]{Son23}):
\begin{enumerate}
\item[(a)] \emph{Canonical representatives and $\mathcal{F}_{\mathrm{rel}}$-compactness:} Every $\tau \in \mathcal{Z}_{n,\mathrm{rel}}^0(N, \partial N; \mathbb{Z}_2)$ equals $[\partial \Omega]$ for a Caccioppoli set $\Omega \in \mathcal{C}(N)$ (unique up to $\Omega \mapsto N \setminus \Omega$), with unique canonical representative $T = \partial \Omega \llcorner \mathrm{int}(N)$ satisfying $\|T\|(\partial N) = 0$ and $\mathbf{M}(T) = \operatorname{Per}_h(\Omega; \mathrm{int}(N)) = \mathbf{M}(\tau)$. Relative flat compactness follows directly from BV compactness of $\mathcal{C}(N)$ in $L^1(N)$: if $\mathbf{M}(\tau_j) \le L$, then along a subsequence $\mathbf{1}_{\Omega_j} \to \mathbf{1}_\Omega$ in $L^1(N)$, giving $\mathcal{F}_{\mathrm{rel}}(\tau_j - [\partial \Omega]) \le \operatorname{Vol}_h(\Omega_j \triangle \Omega) \to 0$.
\item[(b)] \emph{Relative flat norm, exact $\mathcal{F}_{\mathrm{rel}}$-isoperimetric equality, and $\mathbf{M}$-isoperimetric boundary-trace bound:} For $\tau \in \mathcal{Z}_{n,\mathrm{rel}}(N, \partial N; \mathbb{Z}_2)$ with representative $T \in \tau$, the relative mod-$2$ flat norm is
\[
\mathcal{F}_{\mathrm{rel}}(\tau) := \inf\Big\{\mathbf{M}(R) + \mathbf{M}(Q) : R \in \mathbf{I}_n(N; \mathbb{Z}_2),\; Q \in \mathbf{I}_{n+1}(N; \mathbb{Z}_2),\; \mathrm{spt}(T - R - \partial Q) \subset \partial N\Big\}
\]
(independent of the representative $T$). First, there exists a mod-$2$ homology-separation threshold $\varepsilon_{\mathrm{hom}} = \varepsilon_{\mathrm{hom}}(N, h) > 0$ such that every $\tau \in \mathcal{Z}_{n,\mathrm{rel}}(N, \partial N; \mathbb{Z}_2)$ with $\mathcal{F}_{\mathrm{rel}}(\tau) < \varepsilon_{\mathrm{hom}}$ is a relative boundary $\tau = [\partial Q]$ for some $Q \in \mathbf{I}_{n+1}(N; \mathbb{Z}_2)$, i.e., $\tau \in \mathcal{Z}_{n,\mathrm{rel}}^0(N, \partial N; \mathbb{Z}_2)$ (the $\mathbb{Z}_2$-counterpart of~\cite[Lemma~3.15]{LZ21}; directly, letting $(D(N), \hat h)$ be a smooth closed double of $(N, h)$ with smooth reflection involution $\sigma : D(N) \to D(N)$ fixing $\partial N$ pointwise and $\hat h|_N = h$, fix a smooth Nash isometric embedding $\iota : (D(N), \hat h) \hookrightarrow \mathbb{R}^N$ and a tubular neighborhood $U_{\rho_0}(\iota(D(N))) \subset \mathbb{R}^N$ admitting a $2$-Lipschitz nearest-point retraction $\pi_{D(N)} : U_{\rho_0}(\iota(D(N))) \to D(N)$. Any decomposition $T - R - \partial Q = B$ with $R \in \mathbf{I}_n(N; \mathbb{Z}_2)$, $Q \in \mathbf{I}_{n+1}(N; \mathbb{Z}_2)$, $\mathrm{spt}(B) \subset \partial N$, and $\mathbf{M}_h(R) + \mathbf{M}_h(Q) < \varepsilon$ has $\mathrm{spt}(\partial R) \subset \partial N$, so $\widehat{R} := R + \sigma_\# R \in \mathcal{Z}_n(D(N); \mathbb{Z}_2)$ is a closed mod-$2$ $n$-cycle with $\mathbf{M}_{\hat h}(\widehat{R}) \le (1 + \operatorname{Lip}(\sigma)^n)\varepsilon$ and $\widehat{R} \llcorner \mathrm{int}(N) = R \llcorner \mathrm{int}(N)$. By the Euclidean mod-$2$ isoperimetric theorem (mod-$2$ counterpart of~\cite[Theorem~30.1]{Sim83}; see also~\cite{Whi09}) and compactness for mod-$2$ flat chains, $\iota_\# \widehat{R}$ bounds a mass-minimizing mod-$2$ $(n+1)$-chain $\widetilde{W}$ in $\mathbb{R}^N$ with $\mathbf{M}(\widetilde{W}) \le c_{n+1}\mathbf{M}(\widehat{R})^{(n+1)/n}$. Since $\widetilde{W}$ is mass-minimizing (hence stationary) away from $\mathrm{spt}(\partial \widetilde{W}) \subset \iota(D(N))$, Euclidean interior monotonicity implies that any point $p \in \mathrm{spt}(\widetilde{W})$ at distance $\ge \rho_0$ from $\iota(D(N))$ would force $\mathbf{M}(\widetilde{W}) \ge \mathbf{M}(\widetilde{W} \llcorner B_{\rho_0}(p)) \ge \omega_{n+1}\rho_0^{n+1}$; thus for $\varepsilon < \varepsilon_{\mathrm{hom}}$ chosen small enough that $c_{n+1}((1 + \operatorname{Lip}(\sigma)^n)\varepsilon_{\mathrm{hom}})^{(n+1)/n} < \omega_{n+1}\rho_0^{n+1}$, we have $\mathrm{spt}(\widetilde{W}) \subset U_{\rho_0}(\iota(D(N)))$ automatically, and pushing forward $\widehat{W} := (\pi_{D(N)})_\# \widetilde{W} = [[E_{\widehat{W}}]] \in \mathbf{I}_{n+1}(D(N); \mathbb{Z}_2)$ gives $\partial \widehat{W} = \widehat{R}$. Restricting $W := [[E_{\widehat{W}} \cap N]] \in \mathbf{I}_{n+1}(N; \mathbb{Z}_2)$ yields $(\partial W) \llcorner \mathrm{int}(N) = R \llcorner \mathrm{int}(N)$ and hence $\tau = [\partial(Q + W)] \in \mathcal{Z}_{n,\mathrm{rel}}^0(N, \partial N; \mathbb{Z}_2)$). Equivalently, $\mathcal{Z}_{n,\mathrm{rel}}^0(N, \partial N; \mathbb{Z}_2)$ is separated from all other connected components of $\mathcal{Z}_{n,\mathrm{rel}}(N, \partial N; \mathbb{Z}_2)$ by $\mathcal{F}_{\mathrm{rel}} \ge \varepsilon_{\mathrm{hom}}$. Next, let $C_{\mathrm{iso}} > 0$ be the relative isoperimetric constant of the compact connected smooth manifold $(N, h)$: $\min(\operatorname{Vol}_h(E), \operatorname{Vol}_h(N \setminus E)) \le C_{\mathrm{iso}}\operatorname{Per}_h(E; \mathrm{int}(N))^{(n+1)/n}$ for every $E \in \mathcal{C}(N)$. Set $\varepsilon_N := \min\big(\frac{1}{4}\operatorname{Vol}_h(N),\; (2 C_{\mathrm{iso}})^{-n},\; \varepsilon_{\mathrm{hom}}\big)$ and $\varepsilon'_N := \min\big(\varepsilon_N,\; (\varepsilon_N / C_{\mathrm{iso}})^{n/(n+1)}\big)$. Let $\tau_1 = [\partial \Omega_1], \tau_2 = [\partial \Omega_2] \in \mathcal{Z}_{n,\mathrm{rel}}^0(N, \partial N; \mathbb{Z}_2)$ with canonical representatives $T_\ell = \partial \Omega_\ell \llcorner \mathrm{int}(N)$, set $\Omega_0 := \Omega_1 \triangle \Omega_2$, and let $Q_{\min} \in \{\Omega_0, N \setminus \Omega_0\}$ be the smaller-volume choice ($\operatorname{Vol}_h(Q_{\min}) \le \frac{1}{2}\operatorname{Vol}_h(N)$). Then $\tau_1 - \tau_2 = [\partial Q_{\min}]$, so $\mathcal{F}_{\mathrm{rel}}(\tau_1 - \tau_2) \le \operatorname{Vol}_h(Q_{\min}) \le C_{\mathrm{iso}}\mathbf{M}(\tau_1 - \tau_2)^{(n+1)/n}$. Conversely, whenever $\mathcal{F}_{\mathrm{rel}}(\tau_1 - \tau_2) < \varepsilon_N$ (in particular whenever $\mathbf{M}(\tau_1 - \tau_2) < \varepsilon'_N$), consider any admissible decomposition $(R, Q)$ with $\mathbf{M}(R) + \mathbf{M}(Q) < \varepsilon_N$, and write $Q = [[E_Q]]$ ($E_Q \subset N$ measurable). Since $\partial \Omega_0 - \partial Q - R$ is supported in $\partial N$, in $\mathrm{int}(N)$ we have $R \llcorner \mathrm{int}(N) = \partial [[\Omega_0 \triangle E_Q]] \llcorner \mathrm{int}(N)$ mod~$2$, so $E := \Omega_0 \triangle E_Q \in \mathcal{C}(N)$ satisfies $\operatorname{Per}_h(E; \mathrm{int}(N)) = \mathbf{M}(R \llcorner \mathrm{int}(N)) \le \mathbf{M}(R) < (2 C_{\mathrm{iso}})^{-n}$. Letting $E^* \in \{E, N \setminus E\}$ satisfy $\operatorname{Vol}_h(E^*) \le \frac{1}{2}\operatorname{Vol}_h(N)$, the relative isoperimetric inequality yields $\operatorname{Vol}_h(E^*) \le C_{\mathrm{iso}}\mathbf{M}(R)^{(n+1)/n} \le \frac{1}{2}\mathbf{M}(R)$. Because either $\Omega_0 = E^* \triangle E_Q$ or $N \setminus \Omega_0 = E^* \triangle E_Q$, we obtain
\[
\operatorname{Vol}_h(Q_{\min}) \le \operatorname{Vol}_h(E^* \triangle E_Q) \le \operatorname{Vol}_h(E^*) + \operatorname{Vol}_h(E_Q) \le \tfrac{1}{2}\mathbf{M}(R) + \mathbf{M}(Q) \le \mathbf{M}(R) + \mathbf{M}(Q).
\]
Taking the infimum over $(R, Q)$ proves the exact identity $\operatorname{Vol}_h(Q_{\min}) = \mathcal{F}_{\mathrm{rel}}(\tau_1 - \tau_2) \le C_{\mathrm{iso}}\mathbf{M}(\tau_1 - \tau_2)^{(n+1)/n}$. Furthermore, extending the smooth outward unit normal $\nu_{\mathrm{out}}$ of $\partial N$ to a smooth vector field $X \in C^\infty(N; TN)$ with $|X|_h \le 1$ and $|\operatorname{div}_h X| \le C_X$ on $N$, the Gauss--Green theorem applied to $Q_{\min}$ controls the boundary trace $R_{\min} := \partial [[Q_{\min}]] \llcorner \partial N$ (which satisfies $T_1 - T_2 = \partial [[Q_{\min}]] + R_{\min}$ mod~$2$ in $N$):
\[
\begin{aligned}
\mathbf{M}(R_{\min}) &= \int_{\partial N} \mathbf{1}_{\gamma_{\partial N}(Q_{\min})}\langle X, \nu_{\mathrm{out}}\rangle_h\, d\mathcal{H}^n_h \\
&= \int_{Q_{\min}} \operatorname{div}_h(X)\, dV_h - \int_{\partial^* Q_{\min} \cap \mathrm{int}(N)} \langle X, \nu_{\mathrm{out}}^{Q_{\min}}\rangle_h\, d\mathcal{H}^n_h \\
&\le C_X\operatorname{Vol}_h(Q_{\min}) + \mathbf{M}(\tau_1 - \tau_2),
\end{aligned}
\]
so $\mathbf{M}(Q_{\min}) + \mathbf{M}(R_{\min}) \le \big(1 + (C_X + 1)C_{\mathrm{iso}}(\varepsilon'_N)^{1/n}\big)\mathbf{M}(\tau_1 - \tau_2) =: C_{\mathbf{M}}\mathbf{M}(\tau_1 - \tau_2)$ whenever $\mathbf{M}(\tau_1 - \tau_2) < \varepsilon'_N$ (establishing the $\mathbb{Z}_2$-counterparts of~\cite[Lemmas~3.15 and~3.17]{LZ21} directly in $\mathcal{Z}_{n,\mathrm{rel}}^0$).
\item[(c)] \emph{Self-contained flat-to-mass interpolation preserving endpoints and support (including mass concentration):} Given $L > 0$, $\delta > 0$, nested open admissible annuli $A \Subset \widehat{A} \subset N$, and a fixed $\tau \in \mathcal{Z}_{n,\mathrm{rel}}^0(N, \partial N; \mathbb{Z}_2)$, there exists $\eta_* = \eta_*(L, \delta, A, \widehat{A}, \tau) > 0$ such that any $\sigma_1, \sigma_2 \in \mathcal{Z}_{n,\mathrm{rel}}^0(N, \partial N; \mathbb{Z}_2)$ with $\mathrm{spt}(\sigma_\ell - \tau) \subset A$, $\mathbf{M}(\sigma_\ell) \le L$ ($\ell = 1, 2$), and $\mathcal{F}_{\mathrm{rel}}(\sigma_1 - \sigma_2) \le \eta_*$ can be joined by a finite sequence $\sigma_1 = \tilde\sigma_0, \tilde\sigma_1, \dots, \tilde\sigma_J = \sigma_2$ in $\mathcal{Z}_{n,\mathrm{rel}}^0(N, \partial N; \mathbb{Z}_2)$ satisfying $\mathrm{spt}(\tilde\sigma_r - \tau) \subset \widehat{A}$, $\mathbf{M}(\tilde\sigma_r) \le \max(\mathbf{M}(\sigma_1), \mathbf{M}(\sigma_2)) + \delta$, and $\mathbf{M}(\tilde\sigma_r - \tilde\sigma_{r-1}) \le \delta$.

Indeed, argue by contradiction against sequences $\sigma_{1, j}, \sigma_{2, j} \in \mathcal{Z}_{n,\mathrm{rel}}^0$ with $\mathrm{spt}(\sigma_{\ell, j} - \tau) \subset A$, $\mathbf{M}(\sigma_{\ell, j}) \le L$, and $\mathcal{F}_{\mathrm{rel}}(\sigma_{1, j} - \sigma_{2, j}) \to 0$. By~(a), pass to a subsequence so that $\sigma_{1, j}, \sigma_{2, j} \xrightarrow{\mathcal{F}_{\mathrm{rel}}} \sigma_0 = [\partial \Omega_0]$ (with $\mathrm{spt}(\sigma_0 - \tau) \subset \overline{A}$ and $\mathbf{M}(\sigma_0) \le \liminf_j \mathbf{M}(\sigma_{\ell, j})$) and $|S_{\ell, j}| \rightharpoonup V_\ell$ (where $S_{\ell, j}, S_0$ are the canonical representatives). By lower semicontinuity, $\mathbf{M}(\sigma_0) \le \min(\mathbf{M}(\sigma_{1, j}), \mathbf{M}(\sigma_{2, j})) + \frac{\delta}{4}$ for all large $j$; hence, concatenating a path from $\sigma_{1, j}$ to $\sigma_0$ with the reverse of a path from $\sigma_{2, j}$ to $\sigma_0$, it suffices to show that for a single sequence $\sigma_j = [\partial \Omega_j] \xrightarrow{\mathcal{F}_{\mathrm{rel}}} \sigma_0 = [\partial \Omega_0]$ with $|S_j| \rightharpoonup V$ and $\mathrm{spt}(\sigma_j - \tau) \subset A$, all sufficiently large $j$ admit a $\delta$-$\mathbf{M}$-fine sequence in $\mathcal{Z}_{n,\mathrm{rel}}^0$ from $\sigma_j$ to $\sigma_0$ supported in $\overline{A} \Subset \widehat{A}$ with maximal mass at most $\max(\mathbf{M}(\sigma_j), \mathbf{M}(\sigma_0)) + \frac{\delta}{2}$.

For large $j$, by~(b) (replacing $\Omega_j$ by $N \setminus \Omega_j$ if needed) the Caccioppoli filling $Q_j := \Omega_j \triangle \Omega_0 \in \mathcal{C}(N)$ satisfies $\operatorname{Vol}_h(Q_j) = \mathcal{F}_{\mathrm{rel}}(\sigma_j - \sigma_0) \to 0$. Because $\mathrm{spt}(\partial Q_j \llcorner \mathrm{int}(N)) \subset \overline{A}$ and $\mathrm{int}(N) \setminus \overline{A}$ has at most two connected components (each of positive volume), the mod-$2$ Constancy Theorem (mod-$2$ counterpart of~\cite[Theorem~26.27]{Sim83}) forces $Q_j \subset \overline{A}$ (up to null sets) for all large $j$. Set $\alpha := \delta / 10$, and let $\{q_1, \dots, q_I\} := \{q \in \overline{A} : \|V\|(\{q\}) \ge \alpha\}$ (finite, with $I \le L / \alpha$).
\begin{itemize}
\item \emph{Phase~1 (Atom removal by generic hyperplane slicing in tiny balls/Fermi half-balls):} For each $i \in \{1, \dots, I\}$, fix a smooth chart $\Phi_i$ around $q_i$ (geodesic normal coordinates if $q_i \in \mathrm{int}(N)$, or Fermi coordinates into $\mathbb{R}^{n+1}_+ := \{x_{n+1} \ge 0\}$ if $q_i \in \partial N$) with $2$-bi-Lipschitz distortion on $B_i := \Phi_i^{-1}(B_{r_i}(0))$ (resp.\ $\Phi_i^{-1}(B_{r_i}^+(0))$), choosing $r_i > 0$ so small that the closures $\overline{B_1}, \dots, \overline{B_I} \Subset \widehat{A}$ are pairwise disjoint, $2^n \omega_n r_i^n < \frac{\delta}{100(I + 1)}$ (where $\omega_n$ is the $n$-volume of the unit $n$-ball), and $\mathbf{M}(S_0 \llcorner B_i) < \frac{\delta}{100(I + 1)}$ (since $\|S_0\|(\{q_i\}) = 0$). Writing $B_{i, r} := \Phi_i^{-1}(B_r(0))$ (or $\Phi_i^{-1}(B_r^+(0))$) and $\partial_{\mathrm{int}} B_{i, r} := \partial B_{i, r} \cap \mathrm{int}(N)$, for all large $j$ coarea on $(r_i/2, r_i)$ (avoiding the countable set of radii charged by $\|S_j\| + \|S_0\|$) selects $s_{i, j} \in (r_i/2, r_i)$ with $\mathcal{H}^n_h(Q_j \cap \partial_{\mathrm{int}} B_{i, s_{i, j}}) < \frac{\delta}{100(I + 1)}$ and $\|S_j + S_0\|(\partial_{\mathrm{int}} B_{i, s_{i, j}}) = 0$. Because the rectifiable set $M_{i, j} := \Phi_i((\partial^*\Omega_j \cup \partial^*\Omega_0) \cap B_{i, s_{i, j}})$ has finite $\mathcal{H}^n$-measure, the pushforward of $\mathcal{H}^n \llcorner M_{i, j}$ by its approximate unit normal onto $S^n$ has at most countably many atoms; picking $v_{i, j} \in S^n$ so that neither $+v_{i, j}$ nor $-v_{i, j}$ is an atom ensures $\mathcal{H}^n(M_{i, j} \cap \{x \cdot v_{i, j} = t\}) = 0$ for \emph{every} $t \in \mathbb{R}$. Hence the nondecreasing function
\[
f_{i, j}(t) := \mathbf{M}\big(S_j \llcorner (B_{i, s_{i, j}} \cap \{x \cdot v_{i, j} < t\})\big) + \mathbf{M}\big(S_0 \llcorner (B_{i, s_{i, j}} \cap \{x \cdot v_{i, j} < t\})\big)
\]
is continuous on $[-s_{i, j}, s_{i, j}]$. Choose a finite partition $-s_{i, j} = t_0 < t_1 < \dots < t_K = s_{i, j}$ with $f_{i, j}(t_a) - f_{i, j}(t_{a-1}) < \frac{\delta}{10}$ ($1 \le a \le K$). Starting from $\Omega_j^{(0)} := \Omega_j$, update sequentially over $i = 1, \dots, I$ via the Caccioppoli sets
\[
E_{i, a} := \Omega_j^{(i-1)} \triangle \big(Q_j \cap B_{i, s_{i, j}} \cap \{x \cdot v_{i, j} < t_a\}\big) \in \mathcal{C}(N) \qquad (0 \le a \le K),
\]
setting $\Omega_j^{(i)} := E_{i, K} = \Omega_j^{(i-1)} \triangle (Q_j \cap B_{i, s_{i, j}})$. Because every slice $B_{i, s_{i, j}} \cap \{x \cdot v_{i, j} = t_a\} \cap \mathrm{int}(N)$ has $\mathcal{H}^n_h$-area at most $2^n \omega_n r_i^n < \frac{\delta}{100(I + 1)}$ (using \emph{no} radial contraction), each step satisfies
\[
\mathbf{M}([\partial E_{i, a}] - [\partial E_{i, a-1}]) \le \big(f_{i, j}(t_a) - f_{i, j}(t_{a-1})\big) + \frac{2\delta}{100(I + 1)} + \frac{\delta}{100(I + 1)} < \frac{\delta}{10} + \frac{3\delta}{100} < \delta,
\]
every intermediate slice satisfies $\mathbf{M}([\partial E_{i, a}]) \le \mathbf{M}([\partial \Omega_j^{(i-1)}]) + \mathbf{M}(S_0 \llcorner B_{i, s_{i, j}}) + \mathcal{H}^n_h(Q_j \cap \partial_{\mathrm{int}} B_{i, s_{i, j}}) + 2^n \omega_n r_i^n \le \mathbf{M}([\partial \Omega_j^{(i-1)}]) + \frac{3\delta}{100(I + 1)}$, and at $a = K$ (since $\|V\|(\{q_i\}) \ge \delta/10$ and $B_{i, s_{i, j}} \supset B_{i, r_i/2}$) we have $\mathbf{M}(S_j \llcorner B_{i, s_{i, j}}) \ge \frac{9\delta}{100} > \mathbf{M}(S_0 \llcorner B_{i, s_{i, j}}) + \mathcal{H}^n_h(Q_j \cap \partial_{\mathrm{int}} B_{i, s_{i, j}})$ for all large $j$, whence $\mathbf{M}([\partial \Omega_j^{(i)}]) \le \mathbf{M}([\partial \Omega_j^{(i-1)}])$. Thus every step of Phase~1 stays in $\mathcal{Z}_{n,\mathrm{rel}}^0$ (supported in $\overline{A}$) with mass $\le \mathbf{M}(\sigma_j) + \frac{3\delta}{100}$, and $\Omega_j^{(I)} \triangle \Omega_0 = Q_j' := Q_j \setminus \bigcup_{i=1}^I B_{i, s_{i, j}} \subset W := \overline{A} \setminus \bigcup_{i=1}^I B_{i, r_i/2}$.
\item \emph{Phase~2 (Sorted non-concentrated partition on $W$):} On the compact set $W$, $\|V\|(\{x\}) < \frac{\delta}{10}$ and $\|S_0\|(\{x\}) = 0$ everywhere. For each $x \in W$, choose a radius $r_x > 0$---taking $r_x < r_{\mathrm{Fermi}}/4$ and $B_r(x) := B_{\mathrm{Fermi}}(x, r)$ if $x \in W \cap \partial N$, or $r_x < \frac{1}{4}\min(\mathrm{inj}_h(x), \operatorname{dist}_h(x, \partial N))$ (simply $r_x < \frac{1}{4}\mathrm{inj}_h(x)$ when $\partial N = \emptyset$) and $B_r(x) := B_r^h(x) \Subset \mathrm{int}(N)$ if $x \in W \cap \mathrm{int}(N)$---small enough that $\|V\|(\overline{B_{r_x}(x)}) < \frac{\delta}{8}$ and $\mathbf{M}(S_0 \llcorner \overline{B_{r_x}(x)}) < \frac{\delta}{8}$. By compactness of $W$, finitely many relatively open half-radius balls/half-balls $B_{r_1/2}(x_1), \dots, B_{r_M/2}(x_M)$ ($x_l \in W$, $r_l := r_{x_l}$) cover $W$. For all large $j$, coarea on $(r_l/2, r_l)$ (using the upper gradient bound $|\nabla d_{\mathrm{Fermi}}|_h \le 5/4$ from the $(5/4)$-bi-Lipschitz equivalence of $d_{\mathrm{Fermi}}$ to $d_h$ on Fermi half-balls, $|\nabla d_h|_h = 1$ on interior balls, and avoiding radii charged by $\|S_j\| + \|S_0\|$) selects $s_l \in (r_l/2, r_l)$ with $\mathcal{H}^n_h(Q_j' \cap \partial_{\mathrm{int}} B_{s_l}(x_l)) < \frac{\delta}{100 M}$ and $\|S_j + S_0\|(\partial_{\mathrm{int}} B_{s_l}(x_l)) = 0$ ($1 \le l \le M$). Form the pairwise disjoint covering pieces $U_1 := B_{s_1}(x_1)$, $U_l := B_{s_l}(x_l) \setminus \bigcup_{k < l} B_{s_k}(x_k)$ ($2 \le l \le M$), set $W_j := N \setminus \bigcup_{i=1}^I B_{i, s_{i, j}}$, and let $\Delta_l := \mathbf{M}(S_0 \llcorner (U_l \cap W_j)) - \mathbf{M}(S_j \llcorner (U_l \cap W_j))$. Choose a permutation $\pi$ of $\{1, \dots, M\}$ listing all $l$ with $\Delta_l \le 0$ first and all $l$ with $\Delta_l > 0$ second, and set $F_m := \Omega_j^{(I)} \triangle (Q_j' \cap \bigcup_{a=1}^m U_{\pi(a)}) \in \mathcal{C}(N)$ ($0 \le m \le M$), so $F_0 = \Omega_j^{(I)}$ and $F_M = \Omega_0$. For every $1 \le m \le M$ (with $\mathbf{M}(S_j \llcorner U_{\pi(m)}) \le \mathbf{M}(S_j \llcorner \overline{B_{r_{\pi(m)}}(x_{\pi(m)})}) < \frac{\delta}{8}$ for all large $j$ by upper semicontinuity of Radon measures on compact sets),
\[
\mathbf{M}([\partial F_m] - [\partial F_{m-1}]) \le \mathbf{M}(S_j \llcorner U_{\pi(m)}) + \mathbf{M}(S_0 \llcorner U_{\pi(m)}) + \frac{\delta}{100} + \frac{\delta}{100} < \frac{\delta}{4} + \frac{2\delta}{100} < \delta,
\]
and because $\sum_{a=1}^m \Delta_{\pi(a)} \le \max\big(0,\, \mathbf{M}(S_0 \llcorner W_j) - \mathbf{M}(S_j \llcorner W_j)\big)$ for every $m$ while $\mathbf{M}(S_0 \llcorner (N \setminus W_j)) \le \mathbf{M}(S_j \llcorner (N \setminus W_j))$ (strict when $I \ge 1$ and $0 = 0$ when $I = 0$), every intermediate step satisfies $\mathbf{M}([\partial F_m]) \le \max(\mathbf{M}(\sigma_j), \mathbf{M}(\sigma_0)) + \frac{2\delta}{100} < \max(\mathbf{M}(\sigma_j), \mathbf{M}(\sigma_0)) + \frac{\delta}{2}$, completing the contradiction proof.
\end{itemize}
Consequently, if $\tau \notin \mathcal{A}_n(A; \zeta, \eta; \mathcal{F}_{\mathrm{rel}})$ for $\eta := \min(\eta_*(\mathbf{M}(\tau) + \delta/2, \delta/2, A, \widehat{A}, \tau), \delta/2)$, interpolating each consecutive step of an $\eta$-$\mathcal{F}_{\mathrm{rel}}$-fine mass-decreasing sequence $\tau = \sigma_0, \dots, \sigma_q$ in $A$ produces a $\delta$-$\mathbf{M}$-fine sequence $\tau = \tau_0, \tau_1, \dots, \tau_M = \sigma_q$ in $\mathcal{Z}_{n,\mathrm{rel}}^0(N, \partial N; \mathbb{Z}_2)$ supported in $\widehat{A}$ with the \emph{exact same starting cycle $\tau_0 = \tau$}, $\mathbf{M}(\tau_r) \le \mathbf{M}(\tau) + \delta$, and $\mathbf{M}(\tau_M) = \mathbf{M}(\sigma_q) < \mathbf{M}(\tau) - \zeta$ (the $\mathbb{Z}_2$-counterpart of~\cite[Theorem~3.20]{LZ21} and~\cite[Theorem~3.9]{Pit81}).
\item[(d)] \emph{Relative mod-$2$ no-concentration discretization, $\mathbf{M}$-continuous Almgren interpolation, and continuous free-boundary pull-tight on finite cubical subcomplexes:} All three multiparameter tools hold natively in $\mathcal{Z}_{n,\mathrm{rel}}^0(N, \partial N; \mathbb{Z}_2)$ for every dimension $n \ge 2$ and every finite cubical subcomplex $Y \subset I(m, q)$:
\begin{itemize}
\item \emph{Relative mod-$2$ Almgren interpolation:} By Liokumovich--Marques--Neves~\cite[Theorem~2.11]{LMN18} (and also directly by reflection doubling to closed-manifold mod-$2$ interpolation~\cite[Theorem~3.10]{MN17}: letting $(D(N), \hat h)$ be a smooth closed double of $(N, h)$ with smooth reflection involution $R : D(N) \to D(N)$ fixing $\partial N$ pointwise and $\hat h|_N = h$, the reflection map $\mathcal{D}([\partial \Omega]) := \partial[[\Omega \cup R(\Omega)]] = T + R_\# T \in \mathcal{Z}_n^0(D(N); \mathbb{Z}_2)$ has zero boundary trace on $\partial N$ by BV gluing~\cite[Theorem~16.16]{Mag12} and satisfies $\mathbf{f}_{\mathbf{M}}(\mathcal{D} \circ \varphi) \le (1 + C_R)\mathbf{f}_{\mathbf{M}}(\varphi)$ (with $C_R := \operatorname{Lip}(R)^n$); applying~\cite[Theorem~3.10]{MN17} to $\mathcal{D} \circ \varphi$ yields an $\mathbf{M}$-continuous cellwise extension $\widehat{\Psi} : Y \to \mathcal{Z}_n^0(D(N); \mathbf{M}; \mathbb{Z}_2)$ with $\widehat{\Psi}(y) = \partial[[E_y]]$, and restricting $\widetilde{\Psi}(y) := [\partial(E_y \cap N)] \in \mathcal{Z}_{n,\mathrm{rel}}^0(N, \partial N; \mathbf{M}; \mathbb{Z}_2)$ satisfies $\widetilde{\Psi}|_{Y_0} = \varphi$ and $\mathbf{M}_h(\widetilde{\Psi}(x) - \widetilde{\Psi}(y)) = \mathbf{M}_h((\widehat{\Psi}(x) - \widehat{\Psi}(y)) \llcorner \mathrm{int}(N)) \le \mathbf{M}_{\hat h}(\widehat{\Psi}(x) - \widehat{\Psi}(y))$), there exist $\delta_0(m), C_0(m) > 0$ depending only on $(m, N, h)$ such that every discrete map $\varphi : Y_0 \to \mathcal{Z}_{n,\mathrm{rel}}^0(N, \partial N; \mathbb{Z}_2)$ with $\mathbf{f}_{\mathbf{M}}(\varphi) < \delta_0(m)$ extends to an $\mathbf{M}$-continuous (hence $\mathbf{F}$-continuous and no-concentration) map $\widetilde{\Psi} : Y \to \mathcal{Z}_{n,\mathrm{rel}}^0(N, \partial N; \mathbf{M}; \mathbb{Z}_2)$ with $\widetilde{\Psi}|_{Y_0} = \varphi$ satisfying on every cell $\alpha \in Y$:
\[
\sup_{x, y \in \alpha}\mathbf{M}_h\big(\widetilde{\Psi}(x) - \widetilde{\Psi}(y)\big) \le C_0(m)\,\mathbf{f}_{\mathbf{M}}(\varphi),
\]
which in particular yields $\mathbf{F}_N(|\widetilde{\Psi}(x)|, |\varphi(v)|) \le \mathbf{M}_h(\widetilde{\Psi}(x) - \varphi(v)) \le C_0(m)\mathbf{f}_{\mathbf{M}}(\varphi)$, $\mathcal{F}_{\mathrm{rel}}(\widetilde{\Psi}(x) - \varphi(v)) \le C_{\mathrm{iso}}(C_0(m)\mathbf{f}_{\mathbf{M}}(\varphi))^{(n+1)/n}$, and $\sup_{x \in \alpha}\mathbf{M}_h(\widetilde{\Psi}(x)) \le \max_{v \in \alpha_0}\mathbf{M}_h(\varphi(v)) + C_0(m)\mathbf{f}_{\mathbf{M}}(\varphi)$. (By construction via $\widetilde{\Psi}(y) = [\partial(E_y \cap N)]$, $\widetilde{\Psi}$ takes values directly in $\mathcal{Z}_{n,\mathrm{rel}}^0(N, \partial N; \mathbb{Z}_2)$, and restricting $\widetilde{\Psi}$ to any cubical subcomplex $Y' \subset Y$ preserves $\widetilde{\Psi}|_{Y'_0} = \varphi|_{Y'_0}$ and the same cellwise oscillation bound $\le C_0(m)\mathbf{f}_{\mathbf{M}}(\varphi)$.)
\item \emph{Relative mod-$2$ no-concentration discretization and self-contained $\mathbf{F}$-continuous local refined-cell discretization (covering both $\partial N \neq \emptyset$ and $\partial N = \emptyset$):} First, for any $\mathcal{F}_{\mathrm{rel}}$-continuous map $\Psi : Y \to \mathcal{Z}_{n,\mathrm{rel}}^0(N, \partial N; \mathbb{Z}_2)$ with no concentration of mass on a finite cubical subcomplex $Y \subset I(m, q)$, the general discretization theorem~\cite[Theorem~2.10, Proposition~2.12, and Corollary~2.13]{LMN18} (and~\cite[Theorem~3.9]{MN17} when $\partial N = \emptyset$) supplies a sequence of discrete maps $\varphi_j : (Y(l_j))_0 \to \mathcal{Z}_{n,\mathrm{rel}}^0(N, \partial N; \mathbb{Z}_2)$ (staying in $\mathcal{Z}_{n,\mathrm{rel}}^0$ once $\delta_j < \varepsilon_{\mathrm{hom}}$) with $l_j \to \infty$, $\mathbf{f}_{\mathbf{M}}(\varphi_j) < \delta_j \to 0$, $\sup_{v \in (Y(l_j))_0} \mathcal{F}_{\mathrm{rel}}(\varphi_j(v) - \Psi(v)) \le \delta_j$, and global mass bound $\max_{v \in (Y(l_j))_0}\mathbf{M}_h(\varphi_j(v)) \le \sup_{y \in Y}\mathbf{M}_h(\Psi(y)) + \delta_j$, whose $\mathbf{M}$-continuous Almgren extensions are flat-homotopic to $\Psi$ (used below solely to pass from flat-continuous $\Psi_i$ to $\mathbf{M}$-continuous $\widehat{\Psi}_i^0$).

Second, whenever $\Psi : Y \to \mathcal{Z}_{n,\mathrm{rel}}^0(N, \partial N; \mathbf{F}; \mathbb{Z}_2)$ is \emph{$\mathbf{F}$-continuous} (i.e., continuous with respect to $\mathbf{F}(\tau_1, \tau_2) := \mathcal{F}_{\mathrm{rel}}(\tau_1 - \tau_2) + \mathbf{F}_N(|T_1|, |T_2|)$, including the closed-manifold case $\partial N = \emptyset$ used in Proposition~\ref{prop:nonempty-bdry}), we establish directly via an inductive skeleton construction in $\mathbb{Z}_2$ coefficients on $Y(k_j) \subset I(m, q + k_j)$ (cf.~\cite[Theorem~3.9]{MN17} and~\cite[Appendix~A, Lemma~A.1(iii)]{LMN18} in $\mathbb{Z}_2$ coefficients, and the analogous integral-current free-boundary result~\cite[Theorem~4.12(ii)]{LZ21}) that for every $\delta > 0$ and every $k_0 \ge 1$ there exist integers $l \ge k \ge k_0$ and a discrete map $\varphi : (Y(l))_0 \to \mathcal{Z}_{n,\mathrm{rel}}^0(N, \partial N; \mathbb{Z}_2)$ with $\mathbf{f}_{\mathbf{M}}(\varphi) < \delta$, $\sup_{v \in (Y(l))_0}\mathcal{F}_{\mathrm{rel}}(\varphi(v) - \Psi(v)) < \delta$, the \emph{local refined-cell mass bound}
\[
\mathbf{M}_h(\varphi(v)) \le \sup\big\{\mathbf{M}_h(\Psi(y)) : \beta \in Y(k),\; v, y \in \beta\big\} + \delta \qquad \forall\, v \in (Y(l))_0,
\]
and whose $\mathbf{M}$-continuous Almgren extension $\widetilde{\Psi}$ is flat-homotopic to $\Psi$ with no concentration of mass in $\mathcal{Z}_{n,\mathrm{rel}}^0(N, \partial N; \mathbb{Z}_2)$.

To prove this local discretization estimate directly, set $\eta_m := \min\big(\frac{\delta}{4},\, \frac{1}{4}\delta_0(m),\, \frac{\varepsilon'_N}{4(C_0(m) + 1)}\big) \allowbreak> 0$, and choose tolerances backwards for $d = m, m-1, \dots, 1$ as follows. Given $\eta_d > 0$, for each $y \in Y$ (with canonical representative $T_y \in \Psi(y)$ satisfying $\|T_y\|(\{x\}) = 0$ everywhere), cover compact $N$ by finitely many open balls/Fermi half-balls $\{B_{r_{b, y}/2}(x_{b, y})\}_{b=1}^{M_y}$ (with geodesic balls $B_{2 r_{b, y}}(x_{b, y}) \Subset \mathrm{int}(N)$ for $x_{b, y} \in \mathrm{int}(N)$ and Fermi half-balls $B_{\mathrm{Fermi}}(x_{b, y}, 2 r_{b, y})$ with $2 r_{b, y} < r_{\mathrm{Fermi}}/2$ for $x_{b, y} \in \partial N$) such that $\|T_y\|(\overline{B_{2 r_{b, y}}(x_{b, y})}) < \frac{\eta_d}{20}$ for all $b$. Choose $s_{b, y}^0 \in (\frac{5}{8} r_{b, y}, \frac{7}{8} r_{b, y})$ avoiding the countable set of radii charged by $\|T_y\|$, so $\|T_y\|(Z^{(y)}) = 0$ where $Z^{(y)} := \bigcup_{b=1}^{M_y} \partial_{\mathrm{int}} B_{s_{b, y}^0}(x_{b, y})$. By outer regularity of $\|T_y\|$, pick $\varepsilon_y \in (0, \frac{1}{8}\min_b r_{b, y})$ with $\|T_y\|(N_{2\varepsilon_y}(Z^{(y)})) < \frac{\eta_d}{20}$, set $\tau_y := \frac{\eta_d}{20(1 + 5/\varepsilon_y)}$, and let $O_y := \{z \in Y : \mathbf{F}_N(|\Psi(z)|, |T_y|) < \tau_y / 2\}$ (open by $\mathbf{F}$-continuity of $\Psi$). Extracting a finite subcover $\{O_{y_q}\}_{q=1}^{Q_d}$ of compact $Y$, set $M_d := \max_q M_{y_q}$, $\varepsilon_d := \min_q \varepsilon_{y_q} > 0$, $\tau_d := \min_q \tau_{y_q} > 0$, and fix an integer $s_d \ge 2$ with $3^{s_d} > 4 M_d$. Next, by compactness of $Y$, $\mathbf{F}$-continuity of $\Psi$, and Reshetnyak / varifold continuity under flat convergence with mass convergence~\cite[2.1(18)(f)]{Pit81}, \cite[Section~20.3]{Mag12} (for Caccioppoli boundaries $\partial^*\Omega_j$, $L^1$-convergence $\mathbf{1}_{\Omega_j} \to \mathbf{1}_{\Omega_*}$ with $\operatorname{Per}_h(\Omega_j; \mathrm{int}(N)) \to \operatorname{Per}_h(\Omega_*; \mathrm{int}(N))$ forces $|D\mathbf{1}_{\Omega_j}| \rightharpoonup |D\mathbf{1}_{\Omega_*}|$ and varifold convergence $|\partial^*\Omega_j \cap \mathrm{int}(N)| \rightharpoonup |\partial^*\Omega_* \cap \mathrm{int}(N)|$), there exists $\sigma_{d-1} > 0$ such that for every $y \in Y$ and every $S \in \mathcal{Z}_{n,\mathrm{rel}}^0(N, \partial N; \mathbb{Z}_2)$, $\mathcal{F}_{\mathrm{rel}}(S - \Psi(y)) < \sigma_{d-1}$ and $\mathbf{M}_h(S) \le \mathbf{M}_h(\Psi(y)) + \sigma_{d-1}$ imply $\mathbf{F}_N(|S|, |\Psi(y)|) < \tau_d / 2$; if $d \ge 2$, set $\eta_{d-1} := \frac{1}{10 m}\min(\eta_d, \sigma_{d-1})$.

Now set $r_0 := 0$, $r_d := s_1 + \dots + s_d$ ($1 \le d \le m$), and $N_d := 2d(3^{r_{d-1}} + 1)^{d-1}$ (which depends solely on $M_1, \dots, M_m$, never on $k$). Choose $k \ge k_0$ so large that every cell $\beta \in Y(k)$ lies in some $O_{y_q}^{(d)}$ for each $d = 1, \dots, m$, and $\omega_{\mathbf{F}}(k) := \sup_{\beta \in Y(k),\, x, y \in \beta} \mathbf{F}(\Psi(x), \Psi(y))$ satisfies
\[
\omega_{\mathbf{F}}(k) < \min\!\left(\frac{\varepsilon_N}{2(m+1)},\; \frac{\delta}{4(m+1)},\; \min_{1 \le d \le m}\frac{\sigma_{d-1}}{4(m+1)},\; \min_{1 \le d \le m}\frac{\varepsilon_d \eta_d}{500\, m\, M_d N_d}\right).
\]
We construct $\varphi_d : (Y(k)^{(d)}(r_d))_0 \to \mathcal{Z}_{n,\mathrm{rel}}^0(N, \partial N; \mathbb{Z}_2)$ inductively for $d = 0, 1, \dots, m$ (setting $\eta_0 := 0$) satisfying $\mathbf{f}_{\mathbf{M}}(\varphi_d) \le 2\eta_d$ (with $\mathbf{f}_{\mathbf{M}}(\varphi_0) = 0$) and, on every cell $\beta \in Y(k)^{(d)}$ with center $c_\beta$ and every $v \in (\beta(r_d))_0$,
\[
\mathcal{F}_{\mathrm{rel}}(\varphi_d(v) - \Psi(c_\beta)) \le d\,\omega_{\mathbf{F}}(k), \qquad \mathbf{M}_h(\varphi_d(v)) \le \sup_{y \in \beta}\mathbf{M}_h(\Psi(y)) + \sum_{j=1}^d \eta_j.
\]
For $d = 0$, set $\varphi_0(v) := \Psi(v)$. Given $\varphi_{d-1}$ ($1 \le d \le m$), let $P_{r_{d-1}} : I^m \to I(m, q + k + r_{d-1})_0$ be global coordinatewise nearest-grid-point rounding $u_i \mapsto 3^{-(q+k+r_{d-1})}\lfloor 3^{q+k+r_{d-1}} u_i + \frac{1}{2}\rfloor$ (which preserves every face of $Y(k)$ and maps every edge of $Y(k)(r_d)$ to a vertex or single edge of $Y(k)(r_{d-1})$). On every cell $\gamma \in Y(k)^{(d-1)}$, set $\varphi_d(v) := \varphi_{d-1}(P_{r_{d-1}}(v))$. On each $d$-cell $\beta \in Y(k)$ with side length $h_k := 3^{-(q+k)}$ and center $c_\beta \in O_{y_q}^{(d)}$, every $x \in (\partial\beta)(r_{d-1})_0$ satisfies $\mathcal{F}_{\mathrm{rel}}(\varphi_{d-1}(x) - \Psi(c_\beta)) \le d\,\omega_{\mathbf{F}}(k) < \min(\varepsilon_N, \sigma_{d-1})$ and $\mathbf{M}_h(\varphi_{d-1}(x)) \le \mathbf{M}_h(\Psi(c_\beta)) + \omega_{\mathbf{F}}(k) + 2\eta_{d-1} < \mathbf{M}_h(\Psi(c_\beta)) + \sigma_{d-1}$, hence $\mathbf{F}_N(|\varphi_{d-1}(x)|, |\Psi(c_\beta)|) < \tau_d / 2 \le \tau_{y_q} / 2$ and therefore $\mathbf{F}_N(|\varphi_{d-1}(x)|, |T_{y_q}|) < \tau_{y_q} / 2 + \tau_{y_q} / 2 = \tau_{y_q}$. Fixing a Caccioppoli lift $\Omega_\beta \in \mathcal{C}(N)$ of $\Psi(c_\beta)$, part~(b) gives unique lifts $\Omega_x \in \mathcal{C}(N)$ of $\varphi_{d-1}(x)$ with $\operatorname{Vol}_h(\Omega_x \triangle \Omega_\beta) = \mathcal{F}_{\mathrm{rel}}(\varphi_{d-1}(x) - \Psi(c_\beta)) \le d\,\omega_{\mathbf{F}}(k)$. Since $\#(\partial\beta)(r_{d-1})_0 \le N_d$ and $\varepsilon_d \le \varepsilon_{y_q}$, coarea on $(s_{b, y_q}^0 - \varepsilon_d/4,\, s_{b, y_q}^0 + \varepsilon_d/4) \subset (s_{b, y_q}^0 - \varepsilon_{y_q}/4,\, s_{b, y_q}^0 + \varepsilon_{y_q}/4)$ (using $|\nabla d_{\mathrm{Fermi}}|_h \le 5/4$ and $|\nabla d_h|_h = 1$, avoiding radii charged by $\|\Psi(c_\beta)\| + \sum_x \|\varphi_{d-1}(x)\|$) selects $s_b$ with $\sum_{x \in (\partial\beta)(r_{d-1})_0} \mathcal{H}^n_h((\Omega_x \triangle \Omega_\beta) \cap \partial_{\mathrm{int}} B_{s_b}(x_{b, y_q})) \le \frac{5 N_d d}{2\varepsilon_d}\omega_{\mathbf{F}}(k) < \frac{\eta_d}{100 M_d}$ ($1 \le b \le M_{y_q}$). Setting $\widetilde{V}_0 := \emptyset$, $\widetilde{V}_a := \bigcup_{b=1}^a B_{s_b}(x_{b, y_q})$ ($\widetilde{V}_{M_{y_q}} = N$), $E_a(x) := (\Omega_\beta \cap \widetilde{V}_a) \cup (\Omega_x \setminus \widetilde{V}_a)$, and $S_a(x) := [\partial E_a(x)] \in \mathcal{Z}_{n,\mathrm{rel}}^0(N, \partial N; \mathbb{Z}_2)$, we obtain for every $x, x' \in (\partial\beta)(r_{d-1})_0$ and $0 \le a \le M_{y_q}$:
\begin{enumerate}
\item[(i)] $\mathcal{F}_{\mathrm{rel}}(S_a(x) - \Psi(c_\beta)) \le \operatorname{Vol}_h((\Omega_x \triangle \Omega_\beta) \setminus \widetilde{V}_a) \le d\,\omega_{\mathbf{F}}(k)$;
\item[(ii)] sandwiching $\psi_a \le \mathbf{1}_{\widetilde{V}_a} \le \chi_a$ by $(4/\varepsilon_{y_q})$-Lipschitz cutoffs with $0 \le \chi_a - \psi_a \le \mathbf{1}_{N_{\varepsilon_{y_q}}(Z^{(y_q)})}$ gives
\begin{align*}
&\|\Psi(c_\beta)\|(\widetilde{V}_a) - \|\varphi_{d-1}(x)\|(\widetilde{V}_a) \\
&\quad \le \int_N (\chi_a - \psi_a)\, d\|T_{y_q}\| + \int_N \chi_a\, d\big(\|\Psi(c_\beta)\| - \|T_{y_q}\|\big) + \int_N \psi_a\, d\big(\|T_{y_q}\| - \|\varphi_{d-1}(x)\|\big) \\
&\quad \le \|T_{y_q}\|\big(N_{\varepsilon_{y_q}}(Z^{(y_q)})\big) + (1 + 4/\varepsilon_{y_q})\big(\tfrac{1}{2}\tau_{y_q} + \tau_{y_q}\big) < \frac{\eta_d}{20} + \frac{3\eta_d}{40} = \frac{\eta_d}{8},
\end{align*}
so $\mathbf{M}_h(S_a(x)) \le \mathbf{M}_h(\varphi_{d-1}(x)) + \frac{\eta_d}{8} + \frac{\eta_d}{100} < \mathbf{M}_h(\varphi_{d-1}(x)) + \eta_d$;
\item[(iii)] for $a \ge 1$, testing $\widetilde{U}_a := \widetilde{V}_a \setminus \widetilde{V}_{a-1} \subset B_{s_{a, y_q}^0 + \varepsilon_{y_q}/4}(x_{a, y_q})$ against a $(5/\varepsilon_{y_q})$-Lipschitz cutoff equal to $1$ on $B_{s_{a, y_q}^0 + \varepsilon_{y_q}/4}(x_{a, y_q})$ and supported in $B_{2 r_{a, y_q}}(x_{a, y_q})$ gives $\|W\|(\widetilde{U}_a) < \frac{\eta_d}{20} + (1 + 5/\varepsilon_{y_q})\tau_{y_q} = \frac{\eta_d}{10}$ for $W \in \{|\Psi(c_\beta)|, |\varphi_{d-1}(x)|\}$, hence $\mathbf{M}_h(S_a(x) - S_{a-1}(x)) < \frac{\eta_d}{4}$;
\item[(iv)] since $E_a(x) \triangle E_a(x') = (\Omega_x \triangle \Omega_{x'}) \setminus \widetilde{V}_a$, $\mathbf{M}_h(S_a(x) - S_a(x')) \le \mathbf{M}_h(\varphi_{d-1}(x) - \varphi_{d-1}(x')) + \frac{\eta_d}{50}$.
\end{enumerate}
Writing each vertex $v \in (\beta(r_d))_0$ as $v = c_\beta + \frac{h_k}{2}\tilde v$ ($\tilde v \in [-1, 1]^d$, fixed coordinates unchanged), define $a(v) := \min(M_{y_q}, \lfloor 2 M_{y_q}(1 - \|\tilde v\|_\infty)\rfloor)$ and set $\varphi_d(v) := \Psi(c_\beta)$ if $\|\tilde v\|_\infty \le \frac{1}{2}$ (where $a(v) = M_{y_q}$) and $\varphi_d(v) := S_{a(v)}(P_{r_{d-1}}(\pi_{\partial\beta}(v)))$ if $\|\tilde v\|_\infty > \frac{1}{2}$, where $\pi_{\partial\beta}(v) := c_\beta + \frac{h_k}{2}\frac{\tilde v}{\|\tilde v\|_\infty} \in \partial\beta$. On $\partial\beta$ ($\|\tilde v\|_\infty = 1$, $a(v) = 0$), this agrees identically with $\varphi_{d-1}(P_{r_{d-1}}(v))$. Across any adjacent vertices $v, w \in (\beta(r_d))_0$, $3^{r_d} \ge 3^{s_d} > 4 M_d$ gives $|a(v) - a(w)| \le 1$; if $\|\tilde v\|_\infty, \|\tilde w\|_\infty \le \frac{1}{2}$ then $\varphi_d(v) = \varphi_d(w) = \Psi(c_\beta)$, and if $\|\tilde v\|_\infty > \frac{1}{2} \ge \|\tilde w\|_\infty$ then $a(v) \in \{M_{y_q} - 1, M_{y_q}\}$ and $\varphi_d(w) = \Psi(c_\beta) = S_{M_{y_q}}(P_{r_{d-1}}(\pi_{\partial\beta}(v)))$, giving $\mathbf{M}_h(\varphi_d(v) - \varphi_d(w)) < \frac{\eta_d}{4}$ by~(iii). When both $\|\tilde v\|_\infty, \|\tilde w\|_\infty > \frac{1}{2}$, we have $\|\pi_{\partial\beta}(v) - \pi_{\partial\beta}(w)\|_\infty \le 4 h_k 3^{-r_d} < h_k 3^{-r_{d-1}}$ (as $3^{s_d} \ge 9 > 4$), so $x := P_{r_{d-1}}(\pi_{\partial\beta}(v))$ and $x' := P_{r_{d-1}}(\pi_{\partial\beta}(w))$ differ by at most one grid step in each coordinate and (for $d \ge 2$; for $d = 1$, $x = x'$) are joined in $(\partial\beta)(r_{d-1})$ by at most $d$ edges (first moving a coordinate where $x' \in \partial\beta$ while fixing a boundary coordinate of $x$, then moving the remaining coordinates while fixing that boundary coordinate of $x'$). Combining~(iii)--(iv) yields $\mathbf{M}_h(\varphi_d(v) - \varphi_d(w)) \le d\,\mathbf{f}_{\mathbf{M}}(\varphi_{d-1}) + \frac{\eta_d}{50} + \frac{\eta_d}{4} \le 2 d\,\eta_{d-1} + \frac{\eta_d}{2} < 2\eta_d$, closing the induction. Setting $l := k + r_m$ and $\varphi := \varphi_m$ yields $\mathbf{f}_{\mathbf{M}}(\varphi) \le 2\eta_m < \delta$, $\sup_{v \in (Y(l))_0}\mathcal{F}_{\mathrm{rel}}(\varphi(v) - \Psi(v)) \le (m+1)\omega_{\mathbf{F}}(k) < \delta$, and the local refined-cell mass bound $\mathbf{M}_h(\varphi(v)) \le \sup_{\beta \in Y(k),\, v, y \in \beta}\mathbf{M}_h(\Psi(y)) + 2\eta_m < \sup_{\beta \in Y(k),\, v, y \in \beta}\mathbf{M}_h(\Psi(y)) + \delta$. Moreover, its Almgren extension $\widetilde{\Psi}$ satisfies $\sup_{y \in Y}\mathcal{F}_{\mathrm{rel}}(\widetilde{\Psi}(y) - \Psi(y)) \le C_{\mathrm{iso}}(C_0(m)\mathbf{f}_{\mathbf{M}}(\varphi))^{(n+1)/n} + (m+1)\omega_{\mathbf{F}}(k) < \varepsilon_N \le \frac{1}{4}\operatorname{Vol}_h(N)$, so the explicit Morse-function homotopy constructed in Step~3(4) below joins $\Psi$ to $\widetilde{\Psi}$ by a continuous flat homotopy with no concentration of mass in $\mathcal{Z}_{n,\mathrm{rel}}^0(N, \partial N; \mathbb{Z}_2)$.

Consequently, for any \emph{fixed} $\mathbf{F}$-continuous map $\Psi : Y \to \mathcal{Z}_{n,\mathrm{rel}}^0(N, \partial N; \mathbf{F}; \mathbb{Z}_2)$ on a fixed finite cubical subcomplex $Y \subset I(m, q)$, applying this local discretization with $\delta_j \downarrow 0$ and $k_j \to \infty$ ($l_j \ge k_j$) yields $\sup_{\alpha \in Y(l_j),\, y \in \alpha,\, v \in \alpha_0}\mathbf{F}_N(|\varphi_j(v)|, |\Psi(y)|) \to 0$ as $j \to \infty$: indeed, along any sequence of refined cells $\alpha_j \in Y(l_j)$, points $y_j \in \alpha_j$, and vertices $v_j \in (\alpha_j)_0$ passing to a convergent subsequence $y_j \to y_* \in Y$, we have $v_j \to y_*$ and every intermediate cell $\beta_j \in Y(k_j)$ containing $v_j$ has diameter $O(3^{-k_j}) \to 0$, hence $\limsup_{j \to \infty}\mathbf{M}_h(\varphi_j(v_j)) \le \mathbf{M}_h(\Psi(y_*))$ while $\mathcal{F}_{\mathrm{rel}}(\varphi_j(v_j) - \Psi(y_*)) \to 0$; by Reshetnyak continuity / lower semicontinuity of mass under flat convergence~\cite[2.1(18)(f)]{Pit81}, \cite[Section~20.3]{Mag12}, $\mathbf{F}_N(|\varphi_j(v_j)|, |\Psi(y_*)|) \to 0$ and therefore $\mathbf{F}_N(|\varphi_j(v_j)|, |\Psi(y_j)|) \to 0$. In particular, for any fixed $\Psi$ and any $\varepsilon > 0$, there exist $l \ge k \ge k_0$ and $\varphi : (Y(l))_0 \to \mathcal{Z}_{n,\mathrm{rel}}^0(N, \partial N; \mathbb{Z}_2)$ satisfying simultaneously $\mathbf{f}_{\mathbf{M}}(\varphi) < \varepsilon$, $\sup_{v \in (Y(l))_0}\mathcal{F}_{\mathrm{rel}}(\varphi(v) - \Psi(v)) < \varepsilon$, $\max_{v \in (Y(l))_0}\mathbf{M}_h(\varphi(v)) \le \sup_{y \in Y}\mathbf{M}_h(\Psi(y)) + \varepsilon$, and the uniform cellwise varifold bound
\[
\sup_{\alpha \in Y(l)}\sup_{y \in \alpha,\, v \in \alpha_0} \mathbf{F}_N\big(|\varphi(v)|,\, |\Psi(y)|\big) < \varepsilon;
\]
for a \emph{varying} sequence of $\mathbf{F}$-continuous maps $\Psi_i : Y_i \to \mathcal{Z}_{n,\mathrm{rel}}^0(N, \partial N; \mathbf{F}; \mathbb{Z}_2)$, choosing this fixed-map discretization diagonally with $\varepsilon = 1/i$ for each fixed $i$ directly enforces $\sup_{\alpha \in Y_i(l_i),\, y \in \alpha,\, v \in \alpha_0}\mathbf{F}_N(|\varphi_i(v)|, |\Psi_i(y)|) < 1/i \to 0$.
\item \emph{Continuous $\mathbf{F}$-level free-boundary pull-tight with controlled flow time:} In direct mod-$2$ analogy with~\cite[Proposition~4.17]{LZ21} (cf.~\cite[Proposition~2.7]{MN17}, \cite[Theorem~4.3]{Pit81}), let $\mathcal{B} := \{V \in \mathcal{V}_n(N) : \|V\|_h(N) \le 2\omega_p + 2\}$ ($\mathbf{F}_N$-compact) and let $\mathcal{V}_{\mathrm{stat}} \subset \mathcal{B}$ be its closed subset of free-boundary stationary varifolds. For each $V \in \mathcal{B} \setminus \mathcal{V}_{\mathrm{stat}}$, choose a smooth tangential vector field $X_V^0 \in \mathfrak{X}_{\tan}(N)$ normalized uniformly in $C^2$ to $\|X_V^0\|_{C^2(N)} \le 1$ with $\delta_h V(X_V^0) < 0$ (which persists on an $\mathbf{F}_N$-open neighborhood $U_V$ of $V$). Taking a locally finite continuous partition of unity $\{\rho_\alpha\}$ subordinate to $\{U_V\}$ on $\mathcal{B} \setminus \mathcal{V}_{\mathrm{stat}}$ and setting $X_V := \min(1, \mathbf{F}_N(V, \mathcal{V}_{\mathrm{stat}}))\sum_\alpha \rho_\alpha(V) X_{V_\alpha}^0$ (with $X_V \equiv 0$ on $\mathcal{V}_{\mathrm{stat}}$) assigns to each $V \in \mathcal{B}$ a smooth tangential vector field $X_V \in \mathfrak{X}_{\tan}(N)$ (continuous from $\mathbf{F}_N$ to $C^2(N; TN)$ with uniform bound $\|X_V\|_{C^2(N)} \le 1$, vanishing identically on $\mathcal{V}_{\mathrm{stat}}$, and satisfying $\delta_h V(X_V) < 0$ for all $V \in \mathcal{B} \setminus \mathcal{V}_{\mathrm{stat}}$); let $\phi_t^{X_V} : N \to N$ be its tangential flow. For each $r > 0$, on the compact subset $K_r := \{V \in \mathcal{B} : \mathbf{F}_N(V, \mathcal{V}_{\mathrm{stat}}) \ge r\}$, continuity of $(V, t) \mapsto \frac{d}{dt}\|(\phi_t^{X_V})_\# V\|_h(N) = \delta_h((\phi_t^{X_V})_\# V)(X_V)$ provides constants $\alpha_r > 0$ and $\tau_r \in (0, 1]$ (non-decreasing in $r$) such that $\frac{d}{dt}\|(\phi_t^{X_V})_\# V\|_h(N) \le -\alpha_r$ for all $V \in K_r$ and all $t \in [0, \tau_r]$. Fix a continuous non-decreasing function $\tau : [0, \infty) \to [0, 1]$ with $\tau(0) = 0$ and $0 < \tau(\rho) \le \tau_\rho$ for every $\rho > 0$, and set $T(V) := \tau(\mathbf{F}_N(V, \mathcal{V}_{\mathrm{stat}})) \in [0, 1]$ (equivalently rescaling $X_V \mapsto T(V) X_V$). Then for every $V \in \mathcal{B}$, $t \in [0, 1] \mapsto \|(\phi_{t T(V)}^{X_V})_\# V\|_h(N)$ is non-increasing, and every $V \in K_r$ enjoys the explicit quantitative mass drop $\|(\phi_{T(V)}^{X_V})_\# V\|_h(N) \le \|V\|_h(N) - \alpha_r \tau(r) < \|V\|_h(N)$. Applied at the continuous level to any $\mathbf{M}$-continuous (hence $\mathbf{F}$-continuous) sweepout $\widehat{\Psi}_i^0 : Y_i \to \mathcal{Z}_{n,\mathrm{rel}}^0(N, \partial N; \mathbf{M}; \mathbb{Z}_2)$ with $\sup \mathbf{M}(\widehat{\Psi}_i^0) \le 2\omega_p + 2$, the map $y \mapsto [(\phi_{T(|\widehat{\Psi}_i^0(y)|)}^{X_{|\widehat{\Psi}_i^0(y)|}})_\# \widehat{\Psi}_i^0(y)]$ preserves $\mathcal{Z}_{n,\mathrm{rel}}^0$ (as $\phi_t^{X_V}(\partial N) = \partial N$), is $\mathbf{F}$-continuous (hence has no concentration of mass), is flat-homotopic to $\widehat{\Psi}_i^0$ with no concentration of mass via $t \in [0, 1]$, decreases mass quantitatively by at least $\alpha_r \tau(r)$ whenever $\mathbf{F}_N(|\widehat{\Psi}_i^0(y)|, \mathcal{V}_{\mathrm{stat}}) \ge r$, and can then be discretized cleanly by the self-contained $\mathbf{F}$-continuous local discretization above with uniform cellwise $\mathbf{F}_N$-closeness and zero distortion of discrete mass fineness.
\end{itemize}
\end{enumerate}

\emph{Step 1: Reduction to $(2p+1)$-dimensional cubical complexes.}
Set $m := 2p + 1$. Let $\{\Phi_i\}_{i \ge 1} \subset \mathcal{P}_p(N, h)$ be a minimizing sequence of flat-continuous $p$-sweepouts $\Phi_i : X_i \to \mathcal{Z}_{n,\mathrm{rel}}^0(N, \partial N; \mathbb{Z}_2)$ (with no concentration of mass, $\Phi_i^*(\bar\lambda^p) \neq 0 \in H^p(X_i; \mathbb{Z}_2)$, and $\limsup_{i \to \infty} \sup_{x \in X_i} \mathbf{M}(\Phi_i(x)) = \omega_p(N, h)$). Following~\cite[Proposition~3.2]{Li23}, restrict each $\Phi_i$ to the $p$-skeleton $X_i^{(p)}$; by cellular cohomology, the inclusion $X_i^{(p)} \hookrightarrow X_i$ induces an injection $H^p(X_i; \mathbb{Z}_2) \hookrightarrow H^p(X_i^{(p)}; \mathbb{Z}_2)$, so $(\Phi_i|_{X_i^{(p)}})^*(\bar\lambda^p) \neq 0$. By general position, $X_i^{(p)}$ PL-embeds into $I^m$; choosing a fine cubical regular neighborhood $Y_i \subset I(m, n_i)$ admitting a deformation retraction $r_i : Y_i \to X_i^{(p)}$, the compositions $\Psi_i := \Phi_i \circ r_i : Y_i \to \mathcal{Z}_{n,\mathrm{rel}}^0(N, \partial N; \mathbb{Z}_2)$ satisfy $\sup_{y \in Y_i} \mathbf{M}(\Psi_i(y)) = \sup_{x \in X_i^{(p)}} \mathbf{M}(\Phi_i(x)) \le \sup_{x \in X_i} \mathbf{M}(\Phi_i(x))$, have no concentration of mass, and satisfy $\Psi_i \in \mathcal{P}_p(N, h)$, hence form a minimizing sequence on finite cubical subcomplexes $Y_i \subset I(m, n_i)$ of dimension at most $m$ with $\limsup_{i \to \infty} \sup_{y \in Y_i} \mathbf{M}(\Psi_i(y)) = \omega_p(N, h)$.

\emph{Step 2: Continuous $\mathbf{F}$-level pull-tight followed by mass-fine relative discretization.}
First apply no-concentration discretization and Almgren interpolation~(d) (\cite[Corollary~2.13]{LMN18}) to each $\Psi_i$ on $Y_i \subset I(m, n_i)$ to obtain an $\mathbf{M}$-continuous (hence $\mathbf{F}$-continuous) minimizing sequence $\widehat{\Psi}_i^0 : Y_i \to \mathcal{Z}_{n,\mathrm{rel}}^0(N, \partial N; \mathbf{M}; \mathbb{Z}_2)$ flat-homotopic to $\Psi_i$ in $\mathcal{Z}_{n,\mathrm{rel}}^0$ (hence $\widehat{\Psi}_i^0 \in \mathcal{P}_p(N, h)$) with $\limsup_{i \to \infty}\sup_{y \in Y_i}\mathbf{M}(\widehat{\Psi}_i^0(y)) = \omega_p(N, h)$. Next apply the continuous tangential pull-tight isotopy~(d) at the continuous level: set $\widehat{\Psi}_i(y) := [(\phi_{T(|\widehat{\Psi}_i^0(y)|)}^{X_{|\widehat{\Psi}_i^0(y)|}})_\# \widehat{\Psi}_i^0(y)] \in \mathcal{Z}_{n,\mathrm{rel}}^0(N, \partial N; \mathbb{Z}_2)$ (for all large $i$ with $\sup \mathbf{M}(\widehat{\Psi}_i^0) \le 2\omega_p + 2$). Because $y \mapsto |\widehat{\Psi}_i^0(y)|$ is $\mathbf{F}_N$-continuous, $y \mapsto (T(|\widehat{\Psi}_i^0(y)|), X_{|\widehat{\Psi}_i^0(y)|})$ is continuous into $[0, 1] \times C^2(N; TN)$, so $\widehat{\Psi}_i$ is $\mathbf{F}$-continuous (hence automatically has no concentration of mass), flat-homotopic to $\widehat{\Psi}_i^0$ in $\mathcal{Z}_{n,\mathrm{rel}}^0$ via $t \in [0, 1]$ (hence $\widehat{\Psi}_i \in \mathcal{P}_p(N, h)$), and satisfies $\mathbf{M}(\widehat{\Psi}_i(y)) \le \mathbf{M}(\widehat{\Psi}_i^0(y)) - \alpha_r \tau(r)$ whenever $\mathbf{F}_N(|\widehat{\Psi}_i^0(y)|, \mathcal{V}_{\mathrm{stat}}) \ge r > 0$. Consequently, any sequence $y_i \in Y_i$ with $\mathbf{M}(\widehat{\Psi}_i(y_i)) \to \omega_p(N, h)$ satisfies $\mathbf{F}_N(|\widehat{\Psi}_i^0(y_i)|, \mathcal{V}_{\mathrm{stat}}) \to 0$, hence $T(|\widehat{\Psi}_i^0(y_i)|) \to 0$ and $\mathbf{F}_N(|\widehat{\Psi}_i(y_i)|, |\widehat{\Psi}_i^0(y_i)|) \to 0$, proving $\mathbf{C}(\{\widehat{\Psi}_i\}) \subset \mathcal{V}_{\mathrm{stat}}$. Finally, for each fixed $i$, apply the fixed-map $\mathbf{F}$-continuous local discretization~(d) with tolerance $\varepsilon = 1/i$ to the $\mathbf{F}$-continuous pulled-tight map $\widehat{\Psi}_i$ on $Y_i \subset I(m, n_i)$ to obtain a discrete sequence $\mathcal{S} = \{\varphi_i : (Y_i(k_i))_0 \to \mathcal{Z}_{n,\mathrm{rel}}^0(N, \partial N; \mathbb{Z}_2)\}$ (on the $k_i$-th cubical subdivision $Y_i(k_i) \subset I(m, q_i)$, where $q_i := n_i + k_i$) satisfying simultaneously $\mathbf{f}_{\mathbf{M}}(\varphi_i) < 1/i \to 0$, $\max_{v \in (Y_i(k_i))_0}\mathbf{M}(\varphi_i(v)) \le \sup_{y \in Y_i}\mathbf{M}(\widehat{\Psi}_i(y)) + 1/i \to \omega_p(N, h)$, and $\sup_{\alpha \in Y_i(k_i),\, y \in \alpha,\, v \in \alpha_0}\mathbf{F}_N(|\varphi_i(v)|, |\widehat{\Psi}_i(y)|) < 1/i \to 0$, whose $\mathbf{M}$-continuous Almgren extensions $\widetilde{\Psi}_i$ are flat-homotopic to $\widehat{\Psi}_i$ in $\mathcal{Z}_{n,\mathrm{rel}}^0$ (hence $\widetilde{\Psi}_i \in \mathcal{P}_p(N, h)$). By this explicit diagonal cellwise $\mathbf{F}_N$-closeness to $\widehat{\Psi}_i$, the discrete critical set $\mathbf{C}(\mathcal{S}) = \mathbf{C}(\{\widehat{\Psi}_i\}) \subset \mathcal{V}_n(N)$ is nonempty, $\mathbf{F}_N$-compact, and consists solely of free-boundary stationary varifolds of mass $\omega_p(N, h) > 0$.

\emph{Step 3: Explicit anchor-cycle cubical deformation with disjoint thickened annuli.}
Suppose for contradiction that no $V \in \mathbf{C}(\mathcal{S})$ satisfies~(2). Then each $V \in \mathbf{C}(\mathcal{S})$ admits a center $x_V \in N$ and an admissible $5^m$-tuple $\mathcal{A}_V = \{A_{V, 1}, \dots, A_{V, 5^m}\}$ ($A_{V, j} = A_h(x_V, s_{V, j}, r_{V, j})$ with $4 r_{V, 1} + \eta_V < \mathrm{inj}_{(\mathrm{int}(N), h)}(x_V)$ and $\overline{B_{4 r_{V, 1} + \eta_V}^{(\mathrm{int}(N), h)}(x_V)} \Subset \mathrm{int}(N)$ for some $\eta_V > 0$, or $A_{\mathrm{Fermi}}(x_V, s_{V, j}, r_{V, j}) \subset B_{\mathrm{Fermi}}(x_V, r_{\mathrm{Fermi}}/4)$, satisfying $0 < s_{V, j} < r_{V, j}$ and $s_{V, j} > 40 r_{V, j+1}$) such that $V$ is not $\mathcal{F}_{\mathrm{rel}}$-almost minimizing (with global $\mathbf{F}_N$-approximation in $\mathcal{Z}_{n,\mathrm{rel}}^0$) in any $A_{V, j}$. For each $V \in \mathbf{C}(\mathcal{S})$ and $j \in \{1, \dots, 5^m\}$, thicken $A_{V, j}$ to the buffered open annulus $\widehat{A}_{V, j}$ with inner radius $\hat s_{V, j} := \frac{9}{10} s_{V, j}$ and outer radius $\hat r_{V, j} := \frac{11}{10} r_{V, j}$ (which stays strictly inside $B_{2 r_{V, 1}}^{(\mathrm{int}(N), h)}(x_V) \Subset B_{4 r_{V, 1} + \eta_V}^{(\mathrm{int}(N), h)}(x_V) \Subset \mathrm{int}(N)$ or $B_{\mathrm{Fermi}}(x_V, r_{\mathrm{Fermi}}/3)$, since $\frac{11}{10} < 2$ and $\frac{11}{40} < \frac{1}{3}$), so $A_{V, j} \Subset \widehat{A}_{V, j}$ and $\hat s_{V, j} > \frac{360}{11}\hat r_{V, j+1} > 32\,\hat r_{V, j+1}$. By~(c), there exists $\varepsilon_V > 0$ such that for every $\tau \in \mathcal{Z}_{n,\mathrm{rel}}^0(N, \partial N; \mathbb{Z}_2)$ whose canonical representative $T \in \tau$ satisfies $\mathbf{F}_N(|T|, V) < \varepsilon_V$, every $j \in \{1, \dots, 5^m\}$, and every $\delta > 0$, there exists a finite $\delta$-$\mathbf{M}$-fine sequence $\tau = \tau_0, \tau_1, \dots, \tau_M \in \mathcal{Z}_{n,\mathrm{rel}}^0(N, \partial N; \mathbb{Z}_2)$ with $\mathrm{spt}(\tau_r - \tau) \subset \widehat{A}_{V, j}$, $\mathbf{M}(\tau_r - \tau_{r-1}) \le \delta$, $\mathbf{M}(\tau_r) \le \mathbf{M}(\tau) + \delta$ ($1 \le r \le M$), and $\mathbf{M}(\tau_M) < \mathbf{M}(\tau) - \varepsilon_V$.

By $\mathbf{F}_N$-compactness of $\mathbf{C}(\mathcal{S})$, finitely many balls $\{B^{\mathbf{F}_N}(V_\alpha, \varepsilon_\alpha/4)\}_{\alpha=1}^K$ cover $\mathbf{C}(\mathcal{S})$. Set $\varepsilon_* := \min_\alpha \varepsilon_\alpha > 0$. By pull-tightness and $\mathbf{f}_{\mathbf{M}}(\varphi_i) \to 0$, fix $\eta_0 \in (0, \varepsilon_*/4)$ small enough that for all sufficiently large $i$, every vertex $v \in (Y_i(k_i))_0$ with $\mathbf{M}(\varphi_i(v)) \ge \omega_p(N, h) - 2\eta_0$ satisfies $|\varphi_i(v)| \in \bigcup_{\alpha=1}^K B^{\mathbf{F}_N}(V_\alpha, \varepsilon_\alpha/4)$. Define $Z_i \subset Y_i(k_i)$ to be the \emph{cubical subcomplex generated by} all cells $\gamma$ of $Y_i(k_i)$ having at least one vertex $u \in \gamma_0$ with $\mathbf{M}(\varphi_i(u)) \ge \omega_p(N, h) - \eta_0$ (i.e., the union of all such cells together with all their faces), and let $\widetilde{Z}_i := \operatorname{St}(Z_i) \subset Y_i(k_i)$ be the closed star of $Z_i$ in $Y_i(k_i)$ (the subcomplex generated by all cells sharing at least one vertex with $Z_i$). For large $i$ with $2m\,\mathbf{f}_{\mathbf{M}}(\varphi_i) < \eta_0$, every vertex $w \in (\widetilde{Z}_i)_0$ is connected by at most $2m$ edges to a vertex of mass $\ge \omega_p(N, h) - \eta_0$, so $\mathbf{M}(\varphi_i(w)) > \omega_p(N, h) - 2\eta_0$ and hence $|\varphi_i(w)| \in B^{\mathbf{F}_N}(V_{\alpha(w)}, \varepsilon_{\alpha(w)}/4)$ for some $\alpha(w) \in \{1, \dots, K\}$; conversely, every cell $\gamma \in Y_i(k_i) \setminus Z_i$ (in particular every transition cell $\gamma \in \widetilde{Z}_i \setminus Z_i$) has \emph{all} vertices $u \in \gamma_0$ satisfying $\mathbf{M}(\varphi_i(u)) < \omega_p(N, h) - \eta_0$.

For each cell $\sigma$ of $\widetilde{Z}_i$, fix an anchor vertex $a(\sigma) \in \sigma_0$ and set $\alpha(\sigma) := \alpha(a(\sigma))$. On the $m$-dimensional closed star $\widetilde{Z}_i$, the greedy $5^m$-annulus assignment~\cite[Lemma~3.1]{Li23} assigns to every cell $\sigma$ of $\widetilde{Z}_i$ a thickened annulus $\widehat{A}(\sigma) \in \{\widehat{A}_{V_{\alpha(\sigma)}, j}\}_{j=1}^{5^m}$ such that $\overline{\widehat{A}(\sigma)} \cap \overline{\widehat{A}(\tau)} = \emptyset$ whenever $\sigma \neq \tau$ are faces of a common cell of $\widetilde{Z}_i$: repeatedly select an unassigned cell $\sigma_0$ of $\widetilde{Z}_i$ minimizing the smallest available thickened outer radius $\hat r$ and assign it that annulus $\widehat{A}(\sigma_0)$; since $\sigma_0$ shares a cell of $\widetilde{Z}_i$ with at most $5^m - 1$ other cells $\tau$, and every remaining annulus of any such conflicting cell $\tau$ has outer radius $\ge \hat r$, the $(5/4)$-bi-Lipschitz equivalence of $d_{\mathrm{Fermi}}$ to $d_h$ and $\hat s_{V, j} > 32\,\hat r_{V, j+1}$ yield $\operatorname{diam}_{d_h}(\overline{\widehat{A}(\sigma_0)}) \le \frac{5}{2}\hat r$ whereas any two distinct remaining annuli $\overline{\widehat{A}_{V, j}}, \overline{\widehat{A}_{V, j'}}$ ($j < j'$) of $\tau$ have mutual $d_h$-separation at least $\frac{4}{5}\hat s_{V, j} - \frac{5}{4}\hat r_{V, j'} > 24\hat r > \frac{5}{2}\hat r$, so at most one remaining annulus of each conflicting cell $\tau$ meets $\overline{\widehat{A}(\sigma_0)}$, leaving every cell with an admissible disjoint annulus.

Now set $\bar C_0 := \max(C_0(m), C_0(m+1))$ and $\eta_1 := \frac{1}{2}\min(\eta_0, \varepsilon_*) > 0$, write $\omega_i := \sup_{\gamma \in Y_i(k_i),\, y \in \gamma,\, u \in \gamma_0}\mathbf{M}_h(\widetilde{\Psi}_i(y) - \varphi_i(u)) \to 0$ (which satisfies $\omega_i \le C_0(m)\mathbf{f}_{\mathbf{M}}(\varphi_i) \to 0$ when $\widetilde{\Psi}_i$ is the Almgren extension of $\varphi_i$), and fix a large index $i$ satisfying $\max_{u \in (Y_i(k_i))_0} \mathbf{M}(\varphi_i(u)) \le \omega_p(N, h) + \frac{1}{8}\eta_1$, $\omega_i < \frac{1}{4}\varepsilon'_N$, and
\[
\mathbf{f}_{\mathbf{M}}(\varphi_i) < \min\!\left(\frac{1}{2}\delta_0(m+1),\; \frac{\varepsilon'_N}{4(\bar C_0 + 1)},\; \frac{\eta_1}{16(2m\cdot 3^m + \bar C_0 + 1)}\right),
\]
and then fix $\delta_i > 0$ so small that
\[
2\cdot 3^m\,\delta_i < \min\!\left(\frac{1}{2}\delta_0(m+1),\; \frac{\varepsilon'_N}{8(\bar C_0 + 1)},\; \frac{\eta_1}{16(\bar C_0 + 1)}\right).
\]
For every cell $\sigma \in Z_i$, since $|\varphi_i(a(\sigma))| \in B^{\mathbf{F}_N}(V_{\alpha(\sigma)}, \varepsilon_{\alpha(\sigma)}/4)$, apply~(c) to the anchor cycle $\tau_{\sigma, 0} := \varphi_i(a(\sigma))$ to obtain a $\delta_i$-$\mathbf{M}$-fine sequence $\tau_{\sigma, 0}, \tau_{\sigma, 1}, \dots, \tau_{\sigma, M_\sigma} \in \mathcal{Z}_{n,\mathrm{rel}}^0(N, \partial N; \mathbb{Z}_2)$ supported in $\widehat{A}(\sigma)$ with $\mathbf{M}(\tau_{\sigma, r} - \tau_{\sigma, r-1}) \le \delta_i$, $\mathbf{M}(\tau_{\sigma, r}) \le \mathbf{M}(\tau_{\sigma, 0}) + \delta_i$, and $\mathbf{M}(\tau_{\sigma, M_\sigma}) < \mathbf{M}(\tau_{\sigma, 0}) - \varepsilon_*$. Set $M := \max_{\sigma \in Z_i} M_\sigma$, pad each sequence constantly for $M_\sigma \le r \le M$, and define the mod-$2$ deformation differences $D_{\sigma, r} := \tau_{\sigma, r} - \tau_{\sigma, 0} \in \mathcal{Z}_{n,\mathrm{rel}}^0(N, \partial N; \mathbb{Z}_2)$ ($0 \le r \le M$), so $D_{\sigma, 0} = 0$, $\mathrm{spt}(D_{\sigma, r}) \subset \widehat{A}(\sigma)$, and $\mathbf{M}(D_{\sigma, r} - D_{\sigma, r-1}) \le \delta_i$.

To combine these anchored deformations across all cells with simultaneous control of active faces, mass fineness, and maximal mass, recall that $Y_i(k_i) \subset I(m, q_i)$ with total subdivision level $q_i := n_i + k_i$, so every $1$-cell of $Y_i(k_i)$ has $\ell^\infty$-length $3^{-q_i}$ in $I^m$. Rescale the ambient cube coordinates of $I(m, q_i)$ by $3^{q_i} = 3^{n_i + k_i}$ so that every $1$-cell of $Y_i(k_i)$ has exact unit $\ell^\infty$-length $1$ (with coarse vertices in $\mathbb{Z}^m$), and let $d_\infty$ be the $\ell^\infty$ distance in these rescaled coordinates. Set $a_d := 10^{-(d+1)}$ ($0 \le d \le m$) and $b_d := 10^{-d}$ ($1 \le d \le m$, so $b_d = a_{d-1}$ and $2 a_d = \frac{1}{5} b_d < \frac{1}{2} b_d$). For each cell $\sigma \in Z_i$ of dimension $d = \dim \sigma$, define the nested closed neighborhoods
\[
\begin{aligned}
U_\sigma &:= \big\{x \in Y_i : d_\infty(x, \sigma) \le a_d,\; d_\infty(x, \partial\sigma) \ge b_d\big\}, \\
K_\sigma &:= \big\{x \in Y_i : d_\infty(x, \sigma) \le 2 a_d,\; d_\infty(x, \partial\sigma) \ge \tfrac{1}{2} b_d\big\}
\end{aligned}
\]
(omitting the $\partial\sigma$ inequality when $d = 0$, where $\partial\sigma = \emptyset$), and define the $L_m$-Lipschitz activation function $\lambda_\sigma : Y_i \to [0, 1]$ ($L_m := 10^{m+1}$) by
\[
\lambda_\sigma(x) := \min\!\left(\operatorname{clip}\!\left(\frac{2 a_d - d_\infty(x, \sigma)}{a_d}\right),\; \operatorname{clip}\!\left(\frac{d_\infty(x, \partial\sigma) - \tfrac{1}{2} b_d}{\tfrac{1}{2} b_d}\right)\right), \qquad \operatorname{clip}(t) := \max(0, \min(1, t))
\]
(omitting the second factor when $d = 0$). Then $\lambda_\sigma \equiv 1$ on $U_\sigma$ and $\mathrm{supp}(\lambda_\sigma) \subset K_\sigma$, and the family $\{U_\sigma, K_\sigma\}_{\sigma \in Z_i}$ satisfies:
\begin{itemize}
\item \emph{Open-star containment ($K_\sigma \subset \operatorname{ost}(\sigma)$):} Let $x \in K_\sigma$ and let $\gamma_x$ be the unique cell of $Y_i(k_i)$ with $x \in \operatorname{int}(\gamma_x)$. If $\sigma \not\le \gamma_x$, then when $d = 0$ some coordinate differs by at least $1 > 2a_0$, a contradiction; when $d \ge 1$, since $d_\infty(x, \sigma) \le 2a_d < 1$, there exists a free coordinate $j$ of $\sigma$ (interval $[n_j, n_j+1]$) with $x_j \notin (n_j, n_j+1)$. Picking a closest point $y \in \sigma$ to $x$ and replacing $y_j$ by the nearer endpoint $n_j$ or $n_j+1$ produces $\tilde y \in \partial\sigma$ with $|x_j - \tilde y_j| \le |x_j - y_j|$, whence $d_\infty(x, \partial\sigma) \le d_\infty(x, \tilde y) \le d_\infty(x, y) \le 2a_d = \frac{1}{5}b_d < \frac{1}{2}b_d$, contradicting $x \in K_\sigma$. Hence $\sigma \le \gamma_x$ for every $\sigma \in Z_i$ with $\lambda_\sigma(x) > 0$.
\item \emph{Covering of $Z_i$ ($\bigcup_{\sigma \in Z_i} U_\sigma \supset Z_i$):} For any $x \in Z_i$, let $\sigma \in Z_i$ be a cell of minimum dimension $d$ with $d_\infty(x, \sigma) \le a_d$ (nonempty since $x$ lies in some cell of $Z_i$). If $d = 0$, $x \in U_\sigma$; if $d \ge 1$, every $(d-1)$-face $\tau \subsetneq \sigma$ belongs to the subcomplex $Z_i$ and satisfies $d_\infty(x, \tau) > a_{d-1} = b_d$, so $d_\infty(x, \partial\sigma) > b_d$ and $x \in U_\sigma$.
\end{itemize}

Choose an integer subdivision depth $\ell_i \ge 1$ so large that $M L_m 3^{-\ell_i} < 1$ and $3^{q_i + \ell_i} \ge M$. In the rescaled $3^{q_i}$-coordinates, the refined subcomplex $Y_i(k_i + \ell_i) \subset I(m, q_i + \ell_i)$ has exact edge length $3^{-\ell_i}$, and every fine vertex $v \in (Y_i(k_i + \ell_i))_0$ has coordinates in $3^{-\ell_i}\mathbb{Z}$. Because $3^{\ell_i}$ is odd, no coordinate of $v$ is a half-integer, so rounding coordinatewise to the nearest integer
\[
P(v) := \big(\lfloor v_1 + \tfrac{1}{2}\rfloor, \dots, \lfloor v_m + \tfrac{1}{2}\rfloor\big) \in \mathbb{Z}^m
\]
is unambiguously defined, lies in $(\gamma_v)_0 \subset (Y_i(k_i))_0$ for the unique coarse cell $\gamma_v \in Y_i(k_i)$ with $v \in \operatorname{int}(\gamma_v)$, and maps every fine $1$-cell $[v, w] \in (Y_i(k_i + \ell_i))_1$ either to a single vertex ($P(v) = P(w)$) or to a single coarse $1$-cell $[P(v), P(w)] \in (Y_i(k_i))_1$. For each vertex $v \in (Y_i(k_i + \ell_i))_0$, set $T_0(v) := \varphi_i(P(v))$ and $r_\sigma(v) := \lfloor M \lambda_\sigma(v) \rfloor \in \{0, \dots, M\}$. Define the discrete homotopy $H_i : (I(1, q_i + \ell_i) \times Y_i(k_i + \ell_i))_0 \to \mathcal{Z}_{n,\mathrm{rel}}^0(N, \partial N; \mathbb{Z}_2)$ at step $s \in \{0, 1, \dots, 3^{q_i + \ell_i}\}$ and the deformed discrete map $\varphi'_i : (Y_i(k_i + \ell_i))_0 \to \mathcal{Z}_{n,\mathrm{rel}}^0(N, \partial N; \mathbb{Z}_2)$ by
\[
H_i(s, v) := T_0(v) + \sum_{\sigma \in Z_i} D_{\sigma,\; \min(s,\, r_\sigma(v))}, \qquad \varphi'_i(v) := H_i(3^{q_i + \ell_i}, v) = T_0(v) + \sum_{\sigma \in Z_i} D_{\sigma, r_\sigma(v)}.
\]
We verify every required estimate directly:
\begin{enumerate}
\item \emph{Simultaneously active faces and disjoint annuli:} At every vertex $v$, the active set $\mathcal{A}(v) := \{\sigma \in Z_i : r_\sigma(v) > 0\}$ consists solely of faces $\sigma \le \gamma_v$ of the unique cell $\gamma_v \in Y_i(k_i)$ with $v \in \operatorname{int}(\gamma_v)$. Hence $|\mathcal{A}(v)| \le 3^m$ (the number of faces of an $m$-cube), $\gamma_v \in \widetilde{Z}_i$ whenever $\mathcal{A}(v) \neq \emptyset$, and the thickened annuli $\{\overline{\widehat{A}(\sigma)} : \sigma \in \mathcal{A}(v)\}$ are pairwise disjoint.
\item \emph{Support, $\mathcal{Z}_{n,\mathrm{rel}}^0$-preservation, and mass fineness:} Every $H_i(s, v)$ lies in $\mathcal{Z}_{n,\mathrm{rel}}^0(N, \partial N; \mathbb{Z}_2)$ with $\mathrm{spt}(D_{\sigma, r}) \subset \widehat{A}(\sigma)$. Across any spatial edge $[v, w]$ of $Y_i(k_i + \ell_i)$, we have $\mathbf{M}(T_0(v) - T_0(w)) = \mathbf{M}(\varphi_i(P(v)) - \varphi_i(P(w))) \le \mathbf{f}_{\mathbf{M}}(\varphi_i)$ and $d_\infty(v, w) = 3^{-\ell_i}$, so $|M\lambda_\sigma(v) - M\lambda_\sigma(w)| \le M L_m 3^{-\ell_i} < 1$ forces $|r_\sigma(v) - r_\sigma(w)| \le 1$, and at most $|\mathcal{A}(v) \cup \mathcal{A}(w)| \le 2\cdot 3^m$ terms differ, giving $\mathbf{M}(H_i(s, v) - H_i(s, w)) \le \mathbf{f}_{\mathbf{M}}(\varphi_i) + 2\cdot 3^m \delta_i$; across a time step $(s, v) \to (s+1, v)$, at most $|\mathcal{A}(v)| \le 3^m$ terms advance by $1$, giving $\mathbf{M}(H_i(s+1, v) - H_i(s, v)) \le 3^m \delta_i$. Thus $\mathbf{f}_{\mathbf{M}}(\varphi'_i) \le \mathbf{f}_{\mathbf{M}}(H_i) \le \mathbf{f}_{\mathbf{M}}(\varphi_i) + 2\cdot 3^m \delta_i < \delta_0(m+1)$.
\item \emph{Exact anchor error and uniform maximal mass drop on $Z_i$ and $\widetilde{Z}_i \setminus Z_i$:} Because $\{\widehat{A}(\sigma)\}_{\sigma \in \mathcal{A}(v)}$ are pairwise disjoint and $\mathrm{spt}(D_{\sigma, r}) \subset \widehat{A}(\sigma)$, splitting the mass of $\varphi'_i(v)$ over $\{\widehat{A}(\sigma)\}_{\sigma \in \mathcal{A}(v)}$ and its complement and applying the triangle inequality inside each $\widehat{A}(\sigma)$ to $\varphi'_i(v) \llcorner \widehat{A}(\sigma) = (\tau_{\sigma, r_\sigma(v)} + (T_0(v) - \tau_{\sigma, 0})) \llcorner \widehat{A}(\sigma)$ gives
\[
\mathbf{M}(\varphi'_i(v)) - \mathbf{M}(T_0(v)) \le \sum_{\sigma \in \mathcal{A}(v)} \Big(\mathbf{M}(\tau_{\sigma, r_\sigma(v)}) - \mathbf{M}(\tau_{\sigma, 0}) + 2\mathbf{M}\big((T_0(v) - \tau_{\sigma, 0}) \llcorner \widehat{A}(\sigma)\big)\Big).
\]
For every $\sigma \in \mathcal{A}(v)$, both $P(v)$ and $a(\sigma)$ belong to $(\gamma_v)_0$ and are therefore joined by at most $m$ edges of the coarse cell $\gamma_v \in Y_i(k_i)$, yielding the exact $\mathbf{M}$-norm bound $\mathbf{M}(T_0(v) - \tau_{\sigma, 0}) = \mathbf{M}(\varphi_i(P(v)) - \varphi_i(a(\sigma))) \le m\,\mathbf{f}_{\mathbf{M}}(\varphi_i)$ (without assuming $\mathbf{M}$-continuity of Almgren's extension).
\begin{itemize}
\item If $v \in Z_i$, then $v \in U_{\sigma_*}$ for some $\sigma_* \in Z_i$, so $\lambda_{\sigma_*}(v) = 1$, $r_{\sigma_*}(v) = M$, and $\mathbf{M}(\tau_{\sigma_*, M}) - \mathbf{M}(\tau_{\sigma_*, 0}) < -\varepsilon_* \le -2\eta_1$; every other $\sigma \in \mathcal{A}(v)$ contributes $\le +\delta_i$, and $\mathbf{M}(T_0(v)) = \mathbf{M}(\varphi_i(P(v))) \le \omega_p(N, h) + \frac{1}{8}\eta_1$. Summing gives $\mathbf{M}(\varphi'_i(v)) \le \omega_p(N, h) - 2\eta_1 + \frac{1}{8}\eta_1 + 2m\cdot 3^m \mathbf{f}_{\mathbf{M}}(\varphi_i) + 3^m \delta_i < \omega_p(N, h) - \frac{3}{2}\eta_1$.
\item If $v \notin Z_i$ (covering both transition cells $\widetilde{Z}_i \setminus Z_i$ and exterior cells $Y_i \setminus \widetilde{Z}_i$), then since $Z_i$ is a closed subcomplex and $v \in \operatorname{int}(\gamma_v)$, we have $\gamma_v \notin Z_i$, so $P(v) \in (\gamma_v)_0$ satisfies $\mathbf{M}(T_0(v)) = \mathbf{M}(\varphi_i(P(v))) < \omega_p(N, h) - \eta_0 \le \omega_p(N, h) - 2\eta_1$. Every $\sigma \in \mathcal{A}(v)$ contributes at most $+\delta_i + 2m\,\mathbf{f}_{\mathbf{M}}(\varphi_i)$, yielding $\mathbf{M}(\varphi'_i(v)) \le \omega_p(N, h) - 2\eta_1 + 2m\cdot 3^m \mathbf{f}_{\mathbf{M}}(\varphi_i) + 3^m \delta_i < \omega_p(N, h) - \frac{3}{2}\eta_1$.
\end{itemize}
\item \emph{Continuous $\mathbf{M}$-homotopy and contradiction:} Applying $(m+1)$-dimensional Almgren interpolation~(d) to $H_i$ on $I(1, q_i + \ell_i) \times Y_i(k_i + \ell_i) \subset I(m+1, q_i + \ell_i)$ yields an $\mathbf{M}$-continuous homotopy $\widetilde{H}_i : [0, 1] \times Y_i \to \mathcal{Z}_{n,\mathrm{rel}}^0(N, \partial N; \mathbf{M}; \mathbb{Z}_2)$. We use the actual initial face $\widetilde{H}_i(0, \cdot)$ and terminal face $\widetilde{\Psi}'_i := \widetilde{H}_i(1, \cdot)$ of $\widetilde{H}_i$ directly (without asserting identity with separately constructed $m$-dimensional Almgren extensions): every fine cell $\beta \in Y_i(k_i + \ell_i)$ is a face of the $(1 + \dim\beta)$-cell $\alpha_0 = [0, 3^{-(q_i+\ell_i)}] \times \beta$ (at $t = 0$) and of the $(1 + \dim\beta)$-cell $\alpha_1 = [1 - 3^{-(q_i+\ell_i)}, 1] \times \beta$ (at $t = 1$), both cells of dimension $1 + \dim\beta \le m + 1$ in $I(1, q_i + \ell_i) \times Y_i(k_i + \ell_i)$, so the $(m+1)$-dimensional cellwise oscillation estimate~(d) applies to $\alpha_0$ and $\alpha_1$ and gives for every $\beta \in Y_i(k_i + \ell_i)$, every $y \in \beta$, and every $v \in \beta_0$:
\[
\max\!\Big(\mathbf{M}_h\big(\widetilde{H}_i(0, y) - \varphi_i(P(v))\big),\; \mathbf{M}_h\big(\widetilde{\Psi}'_i(y) - \varphi'_i(v)\big)\Big) \le C_0(m+1)\,\mathbf{f}_{\mathbf{M}}(H_i) \le \bar C_0\big(\mathbf{f}_{\mathbf{M}}(\varphi_i) + 2\cdot 3^m\delta_i\big).
\]
By our choices of $\mathbf{f}_{\mathbf{M}}(\varphi_i)$ and $\delta_i$, we have $\bar C_0(\mathbf{f}_{\mathbf{M}}(\varphi_i) + 2\cdot 3^m\delta_i) < \min\big(\frac{3}{8}\varepsilon'_N,\, \frac{1}{8}\eta_1\big)$. In particular, $\widetilde{\Psi}'_i = \widetilde{H}_i(1, \cdot)$ is $\mathbf{M}$-continuous (hence flat-continuous with no concentration of mass) and satisfies $\sup_{y \in Y_i} \mathbf{M}(\widetilde{\Psi}'_i(y)) \le \omega_p(N, h) - \frac{3}{2}\eta_1 + \frac{1}{8}\eta_1 < \omega_p(N, h) - \eta_1$. For the initial face $\widetilde{H}_i(0, \cdot)$, every $y \in Y_i$ lies in some fine cell $\beta \in Y_i(k_i + \ell_i)$ contained in a coarse cell $\gamma \in Y_i(k_i)$; choosing any vertex $v \in \beta_0$, we have $P(v) \in \gamma_0$, and both $\mathbf{M}_h(\widetilde{H}_i(0, y) - \varphi_i(P(v))) < \frac{3}{8}\varepsilon'_N < \varepsilon'_N \le \varepsilon_N \le (2 C_{\mathrm{iso}})^{-n}$ and $\mathbf{M}_h(\varphi_i(P(v)) - \widetilde{\Psi}_i(y)) \le \omega_i < \frac{1}{4}\varepsilon'_N < \varepsilon'_N \le (2 C_{\mathrm{iso}})^{-n}$. Applying~(b) (where $C_{\mathrm{iso}} t^{(n+1)/n} \le \frac{1}{2} t$ for $t \in [0, (2 C_{\mathrm{iso}})^{-n}]$) gives
\[
\begin{aligned}
\mathcal{F}_{\mathrm{rel}}\big(\widetilde{H}_i(0, y) - \widetilde{\Psi}_i(y)\big) &\le \mathcal{F}_{\mathrm{rel}}\big(\widetilde{H}_i(0, y) - \varphi_i(P(v))\big) + \mathcal{F}_{\mathrm{rel}}\big(\varphi_i(P(v)) - \widetilde{\Psi}_i(y)\big) \\
&\le \frac{1}{2}\!\left(\frac{3}{8} + \frac{1}{4}\right)\varepsilon'_N < \varepsilon_N \le \frac{1}{4}\operatorname{Vol}_h(N).
\end{aligned}
\]
By~(b), for every $y \in Y_i$ there is a unique smaller-volume Caccioppoli filling $Q_{\min}(y) \in \mathcal{C}(N)$ with $\operatorname{Vol}_h(Q_{\min}(y)) = \mathcal{F}_{\mathrm{rel}}(\widetilde{H}_i(0, y) - \widetilde{\Psi}_i(y)) < \varepsilon_N \le \frac{1}{4}\operatorname{Vol}_h(N)$ and $\widetilde{H}_i(0, y) - \widetilde{\Psi}_i(y) = [\partial Q_{\min}(y)]$. This both canonically identifies the pullback double covers from $\mathcal{C}(N) \to \mathcal{Z}_{n,\mathrm{rel}}^0(N, \partial N; \mathbb{Z}_2)$---giving $(\widetilde{\Psi}'_i)^*(\bar\lambda_{\mathrm{rel}}) = \widetilde{H}_i(0, \cdot)^*(\bar\lambda_{\mathrm{rel}}) = \widetilde{\Psi}_i^*(\bar\lambda_{\mathrm{rel}}) \in H^1(Y_i; \mathbb{Z}_2)$ and hence $\widetilde{\Psi}'_i \in \mathcal{P}_p(N, h)$---and supplies an explicit continuous flat homotopy with no concentration of mass between $\widetilde{\Psi}_i$ and $\widetilde{H}_i(0, \cdot)$: fixing a smooth Morse function $f : \widetilde{N} \to \mathbb{R}$ on an open collar extension $\widetilde{N} \Supset N$ with $f(N) \subset (0, 1)$ (so every level set $\{f = t\}$ has $\operatorname{Vol}_h(\{f = t\}) = 0$ and $\sup_{t \in [0, 1],\, x \in N}\mathcal{H}^n_h(\{f = t\} \cap B_r(x)) \le C_f r^n \to 0$ uniformly as $r \downarrow 0$), the map $G_i(t, y) := \widetilde{\Psi}_i(y) + [\partial(Q_{\min}(y) \cap \{f < t\})]$ ($t \in [0, 1]$) is $\mathcal{F}_{\mathrm{rel}}$-continuous in $(t, y)$ (as $y \mapsto \mathbf{1}_{Q_{\min}(y)}$ is $L^1(N)$-continuous by uniqueness of the smaller-volume filling), satisfies $G_i(0, \cdot) = \widetilde{\Psi}_i$ and $G_i(1, \cdot) = \widetilde{H}_i(0, \cdot)$, and has no concentration of mass since $\mathbf{M}_h(G_i(t, y) \llcorner B_r(x)) \le \mathbf{M}_h(\widetilde{\Psi}_i(y) \llcorner B_r(x)) + \mathbf{M}_h(\widetilde{H}_i(0, y) \llcorner B_r(x)) + C_f r^n \to 0$ uniformly. Concatenating $G_i$ with $\widetilde{H}_i$ yields a continuous flat homotopy with no concentration of mass from $\widetilde{\Psi}_i$ to $\widetilde{\Psi}'_i$, giving $\widetilde{\Psi}'_i \in \mathcal{P}_p(N, h)$ with $\sup_{y \in Y_i}\mathbf{M}(\widetilde{\Psi}'_i(y)) \le \omega_p(N, h) - \eta_1$, contradicting the definition of $\omega_p(N, h)$.
\end{enumerate}
Thus some $V \in \mathbf{C}(\mathcal{S})$ satisfies~(1) and~(2). (When starting directly from a pulled-tight discrete sequence $\mathcal{S} = \{\varphi_i : (Y_i)_0 \to \mathcal{Z}_{n,\mathrm{rel}}^0(N, \partial N; \mathbb{Z}_2)\}$ on $Y_i \subset I(m, q_i)$ with $\mathbf{f}_{\mathbf{M}}(\varphi_i) \to 0$ and continuous extensions $\widetilde{\Psi}_i \in \widetilde{\Pi}$ satisfying $\omega_i := \sup_{\gamma \in Y_i,\, y \in \gamma,\, u \in \gamma_0}\mathbf{M}_h(\widetilde{\Psi}_i(y) - \varphi_i(u)) \to 0$, where $\widetilde{\Pi}$ is closed under flat-continuous homotopies with no concentration of mass and satisfies $\mathbf{L}(\widetilde{\Pi}) > 0$, Step~3 together with the explicit homotopy $G_i$ applies verbatim with $m$ in place of $2p+1$ and $\mathbf{L}(\widetilde{\Pi})$ in place of $\omega_p(N, h)$.)
\end{proof}

We next prove a self-contained local interior regularity theorem in ambient dimension~$8$ for stationary $7$-varifolds that are mod-$2$ $\mathcal{F}$-almost minimizing in all sufficiently small annuli around every point of an open subset $U \subset N^8$. Crucially, stationarity is assumed \emph{only} on $U$ (not outside $U$), so this proposition applies directly both on closed manifolds ($U = M^8$ in Proposition~\ref{prop:nonempty-bdry}) and on the original interior $U = \mathrm{int}(U_{k,\varepsilon})$ of a smooth closed double $(D(U_{k,\varepsilon}), \hat h)$ in Theorem~\ref{thm:confined-minmax} (Section~\ref{sec:collar}).

\begin{proposition}[Local interior regularity of mod-$2$ almost-minimizing stationary $7$-varifolds]\label{prop:local-am-reg}
Let $(N^8, h)$ be a closed smooth Riemannian $8$-manifold, let $U \subset N^8$ be a nonempty open subset, and let $V \in \mathcal{V}_7(N^8)$ be a $7$-varifold satisfying:
\begin{enumerate}
\item $V$ is $h$-stationary in $U$ (i.e., $\delta_h V(X) = 0$ for every $X \in C_c^\infty(U; TU)$);
\item for every $x \in U$, there exists $r_x \in (0, \frac{1}{4}\mathrm{inj}_h(x))$ with $B_{r_x}(x) \Subset U$ such that $V$ is mod-$2$ $\mathcal{F}$-almost minimizing in $\mathcal{Z}_7^0(N^8; \mathbb{Z}_2)$ (in the sense of~\cite[Definition~3.1]{Pit81}: there exist $\varepsilon_i \downarrow 0$, $\delta_i \downarrow 0$, and $T_i \in \mathcal{A}_7(A; \varepsilon_i, \delta_i; \mathcal{F}) \subset \mathcal{Z}_7^0(N^8; \mathbb{Z}_2)$ with global varifold approximation $\mathbf{F}_{N^8}(|T_i|_h, V) \le \varepsilon_i$) in every open geodesic annulus $A = A_h(x, s, r)$ with $0 < s < r < r_x$.
\end{enumerate}
Then $V \llcorner U$ is a stationary integral $7$-varifold in $(U, h)$ with optimal regularity (no classical singularities and $\mathrm{Sing}(V \llcorner U)$ discrete in $U$, hence finite on every compact subset $K \Subset U$). Moreover, in every open geodesic annulus $A \Subset U$ in which $V$ is mod-$2$ $\mathcal{F}$-almost minimizing in $\mathcal{Z}_7^0(N^8; \mathbb{Z}_2)$, $V$ is $h$-stable on $\mathrm{Reg}(V) \cap A$ (nonnegative second variation along every smooth ambient vector field $X \in C_c^\infty(A \setminus \mathrm{Sing}(V); TA)$).
\end{proposition}

\begin{proof}
We establish the conclusion in five self-contained steps.

\emph{Step 1: Local constrained replacement in any compactly contained annulus $K \Subset A \Subset U$.}
Let $A \Subset U$ be any open geodesic annulus in which $V$ is mod-$2$ $\mathcal{F}$-almost minimizing in $\mathcal{Z}_7^0(N^8; \mathbb{Z}_2)$, with $\varepsilon_i \downarrow 0$, $\delta_i \downarrow 0$, and $T_i \in \mathcal{A}_7(A; \varepsilon_i, \delta_i; \mathcal{F}) \subset \mathcal{Z}_7^0(N^8; \mathbb{Z}_2)$ satisfying $\mathbf{F}_{N^8}(|T_i|_h, V) \le \varepsilon_i$, and let $K \Subset A$ be any closed geodesic subannulus $K = \overline{A_h(x, s', r')} \Subset A$. For each $i$, let $\mathcal{C}(T_i, K, \delta_i)$ be the Pitts constrained deformation class of all $S \in \mathcal{Z}_7^0(N^8; \mathbb{Z}_2)$ reachable from $T_i$ by a finite sequence $T_i = S_0, S_1, \dots, S_m = S$ in $\mathcal{Z}_7^0(N^8; \mathbb{Z}_2)$ satisfying $\mathrm{spt}(S_r - T_i) \subset K$, $\mathcal{F}_{N^8}(S_r - S_{r-1}) \le \delta_i$, and $\mathbf{M}_h(S_r) \le \mathbf{M}_h(T_i) + \delta_i$ ($1 \le r \le m$). Taking a mass-minimizing sequence $\{S_q\} \subset \mathcal{C}(T_i, K, \delta_i)$, BV / mod-$2$ flat compactness in $\mathcal{Z}_7^0(N^8; \mathbb{Z}_2)$ (Lemma~\ref{lem:rel-selection}(a) with $\partial N = \emptyset$) yields a subsequence $S_q \xrightarrow{\mathcal{F}} T_i^* \in \mathcal{Z}_7^0(N^8; \mathbb{Z}_2)$ with $\mathrm{spt}(T_i^* - T_i) \subset K$ and $\mathbf{M}_h(T_i^*) \le \inf_{\mathcal{C}} \mathbf{M}_h \le \mathbf{M}_h(T_i)$; appending the single step $S_q \to T_i^*$ once $\mathcal{F}_{N^8}(T_i^* - S_q) \le \delta_i$ places $T_i^* \in \mathcal{C}(T_i, K, \delta_i)$. Since $T_i \in \mathcal{A}_7(A; \varepsilon_i, \delta_i; \mathcal{F})$ and $K \Subset A$, we have $\mathbf{M}_h(T_i) - \varepsilon_i \le \mathbf{M}_h(T_i^*) \le \mathbf{M}_h(T_i)$, and concatenating any $\delta_i$-$\mathcal{F}$-fine chain starting at $T_i^*$ (with mass $\le \mathbf{M}_h(T_i^*) + \delta_i \le \mathbf{M}_h(T_i) + \delta_i$) onto the chain from $T_i$ to $T_i^*$ gives $T_i^* \in \mathcal{A}_7(A; \varepsilon_i, \delta_i; \mathcal{F})$.

Passing to a subsequence as $i \to \infty$, $|T_i^*|_h \rightharpoonup V^*$ in $\mathcal{V}_7(N^8)$. Then: (i) $V^* \llcorner (N^8 \setminus K) = V \llcorner (N^8 \setminus K)$ (since $T_i^* = T_i$ outside $K$); (ii) $\|V^*\|_h(N^8) = \|V\|_h(N^8)$ (so $\|V^*\|_h(W) = \|V\|_h(W)$ for every open $W \supset K$ with $\|V\|_h(\partial W) = 0$); and (iii) $V^*$ is $h$-stationary in all of $U$. Indeed, on $U \setminus K$ we have $V^* = V$, which is $h$-stationary in $U$. On $A \Subset U$, if some $X \in C_c^\infty(A; TA)$ satisfied $\delta_h V^*(X) < 0$, its smooth $1$-parameter diffeomorphism group $\{\psi_t\}_{t \in [0, t_0]}$ (preserving $\mathcal{Z}_7^0(N^8; \mathbb{Z}_2)$ and fixed outside $\mathrm{supp}(X) \Subset A$) would satisfy $\|(\psi_t)_\# |T_i^*|_h\|_h \le \mathbf{M}_h(T_i^*) - \alpha t$ for fixed $\alpha, t_1 > 0$ and all large $i$; discretizing $t \in [0, t_1]$ finely via the Federer--Fleming homotopy formula on $T_i^*$ once $\varepsilon_i < \alpha t_1$ lowers mass by $\alpha t_1 > \varepsilon_i$ with non-increasing intermediate mass, contradicting $T_i^* \in \mathcal{A}_7(A; \varepsilon_i, \delta_i; \mathcal{F})$. A partition of unity subordinate to $\{U \setminus K, A\}$ proves $\delta_h V^*(X) = 0$ for all $X \in C_c^\infty(U; TU)$.

\emph{Step 2: Local mod-$2$ area-minimality of $T_i^*$, stability in $\mathrm{int}(K)$, and optimal regularity of $V^* \llcorner \mathrm{int}(K)$.}
Fix $i$, any $y \in \mathrm{int}(K)$, and any geodesic normal coordinate ball $B' = B_r(y) \Subset \mathrm{int}(K)$ with $r < \mathrm{inj}_h(y)$ and $\operatorname{Vol}_h(B') < \delta_i$. For any mod-$2$ cycle $S \in \mathcal{Z}_7(N^8; \mathbb{Z}_2)$ with $\mathrm{spt}(S - T_i^*) \Subset B'$ and $\mathbf{M}_h(S) \le \mathbf{M}_h(T_i^*)$, because the normal coordinate ball $B'$ is contractible, the cycle $S - T_i^*$ bounds a unique mod-$2$ $8$-chain $Q \in \mathbf{I}_8(B'; \mathbb{Z}_2)$ supported in $B'$, so $S = T_i^* + \partial Q \in \mathcal{Z}_7^0(N^8; \mathbb{Z}_2)$ automatically with $\mathcal{F}_{N^8}(S - T_i^*) \le \mathbf{M}_h(Q) \le \operatorname{Vol}_h(B') < \delta_i$; appending the single step $T_i^* \to S$ keeps $S \in \mathcal{C}(T_i, K, \delta_i)$, forcing $\mathbf{M}_h(S) \ge \mathbf{M}_h(T_i^*)$. Thus $T_i^*$ is locally mod-$2$ area-minimizing in $\mathrm{int}(K)$ at scale $r < \mathrm{inj}_h(y)$, $\operatorname{Vol}_h(B') < \delta_i$. By Federer's interior regularity theorem for mod-$2$ area-minimizing hypersurfaces in dimension~$8$~\cite{Fed70}, \cite[Theorem~37.7]{Sim83}, $|T_i^*|_h \llcorner \mathrm{int}(K)$ is an $h$-stationary integral $7$-varifold with discrete singular set $\mathrm{Sing}(T_i^*) \cap \mathrm{int}(K)$ (in particular $\mathcal{H}^5(\mathrm{Sing}(T_i^*) \cap \mathrm{int}(K)) = 0$ and no classical singularities). Because $T_i^* = \partial[[\Omega_i^*]] \in \mathcal{Z}_7^0(N^8; \mathbb{Z}_2)$ is a global Caccioppoli boundary, $\mathrm{Reg}(T_i^*) \cap \mathrm{int}(K)$ is globally two-sided with smooth unit normal $\nu_i$ pointing out of $\Omega_i^*$.

Moreover, $T_i^*$ is globally scalar-stable throughout $\mathrm{Reg}(T_i^*) \cap \mathrm{int}(K)$: given any $\zeta \in C_c^\infty(\mathrm{Reg}(T_i^*) \cap \mathrm{int}(K))$, extend $\zeta \nu_i$ via a normal tubular neighborhood to a smooth ambient vector field $X \in C_c^\infty(\mathrm{int}(K) \setminus \mathrm{Sing}(T_i^*); T\mathrm{int}(K))$ with $1$-parameter flow $\{\psi_t\}_{t \in [-t_0, t_0]}$. Stationarity of $T_i^*$ in $\mathrm{int}(K)$ gives $\frac{d}{dt}\big|_{t=0}\mathbf{M}_h((\psi_t)_\# T_i^*) = 0$. If $\delta^2_h |T_i^*|_h(X, X) < 0$, then for small $t_1 \in (0, t_0]$ the function $t \mapsto \mathbf{M}_h((\psi_t)_\# T_i^*)$ is strictly decreasing on $[0, t_1]$ with $\mathbf{M}_h((\psi_{t_1})_\# T_i^*) < \mathbf{M}_h(T_i^*)$; a fine $\delta_i$-$\mathcal{F}$-discretization of $t \in [0, t_1] \mapsto (\psi_t)_\# T_i^*$ in $\mathcal{Z}_7^0(N^8; \mathbb{Z}_2)$ (supported in $K$, with non-increasing mass $\le \mathbf{M}_h(T_i^*)$) places $(\psi_{t_1})_\# T_i^* \in \mathcal{C}(T_i, K, \delta_i)$, contradicting mass minimality of $T_i^*$. Applying the Schoen--Simon / Wickramasekera stable compactness theorem~\cite[Theorem~2]{SS81}, \cite[Theorem~18.1]{Wic14} on geodesic balls $B \Subset \mathrm{int}(K)$ (with uniform mass bound $\mathbf{M}_h(T_i^*) \le \|V\|_h(N^8) + 1$) proves that $V^* \llcorner \mathrm{int}(K)$ is a stationary integral $7$-varifold of optimal regularity ($\mathrm{Sing}(V^*) \cap \mathrm{int}(K)$ discrete and no classical singularities). Moreover, for every $X \in C_c^\infty(\mathrm{int}(K) \setminus \mathrm{Sing}(V^*); T\mathrm{int}(K))$ the preceding flow argument gives $\delta^2_h |T_i^*|_h(X, X) \ge 0$, and letting $i \to \infty$ under varifold convergence yields $\delta^2_h V^*(X, X) \ge 0$; thus $V^*$ is $h$-stable on $\mathrm{Reg}(V^*) \cap \mathrm{int}(K)$.

\emph{Step 3: Uniform positive lower $7$-density and rectifiability of $V \llcorner U$.}
Fix $x \in \mathrm{spt}\|V\| \cap U$, and choose $r_1 \in (0, r_x/2)$ small enough that $B_{2r_1}(x) \Subset U$ is strictly $h$-convex, satisfying $\mathrm{Hess}_h(\frac{1}{2} d_h(x, \cdot)^2) \ge \frac{1}{2} h$ on $B_{2r_1}(x)$, and such that stationary integral $7$-varifolds in $(B_{2r_1}(x), h)$ obey the Riemannian monotonicity lower bound $\|W\|_h(B_\rho(y)) \ge c_0 \rho^7$ for every $y \in \mathrm{spt}\|W\| \cap B_{r_1}(x)$ and $B_\rho(y) \Subset B_{2r_1}(x)$ (with $c_0 = c_0(h, x) > 0$). For a.e.\ $r \in (0, r_1/2)$ (avoiding the at most countable set of radii with $\|V\|_h(\partial B_{2r}(x)) > 0$), apply Steps~1--2 to $K := \overline{A_h(x, r/2, 3r/2)} \Subset A := A_h(x, r/4, 2r) \Subset B_{r_x}(x)$ to obtain an $h$-stationary replacement $V^*$ in $U$ agreeing with $V$ on $B_{r/2}(x)$ and outside $B_{3r/2}(x)$, with $\|V^*\|_h(B_{2r}(x)) = \|V\|_h(B_{2r}(x))$ and $V^* \llcorner A_h(x, r/2, 3r/2)$ integral. We claim $\mathrm{spt}\|V^*\| \cap \overline{A_h(x, 3r/4, 5r/4)} \neq \emptyset$: otherwise, $\mathrm{spt}\|V^*\| \cap B_r(x)$ would be a nonempty compact subset of $B_{3r/4}(x)$ (containing $x \in \mathrm{spt}\|V\| \cap B_{r/2}(x)$); picking $\chi \in C_c^\infty(B_r(x); [0, 1])$ equal to $1$ on $B_{3r/4}(x)$ and testing $h$-stationarity of $V^*$ in $U$ against $X := \chi \nabla_h(\frac{1}{2} d_h(x, \cdot)^2) \in C_c^\infty(B_r(x); TU)$ yields
\[
0 = \delta_h V^*(X) = \int_{G_7(B_{3r/4}(x))} \operatorname{tr}_S\!\left(\mathrm{Hess}_h\!\left(\tfrac{1}{2} d_h(x, \cdot)^2\right)\right) dV^*(y, S) \ge \frac{7}{2}\|V^*\|_h(B_{3r/4}(x)) > 0,
\]
a contradiction. Picking $y_r \in \mathrm{spt}\|V^*\| \cap \overline{A_h(x, 3r/4, 5r/4)}$, we have $B_{r/5}(y_r) \Subset A_h(x, r/2, 3r/2) \subset B_{2r}(x)$, so integrality of $V^* \llcorner A_h(x, r/2, 3r/2)$ and monotonicity give
\[
\|V\|_h(B_{2r}(x)) = \|V^*\|_h(B_{2r}(x)) \ge \|V^*\|_h(B_{r/5}(y_r)) \ge c_0 (r/5)^7.
\]
Letting $r \downarrow 0$ yields $\Theta^7(\|V\|, x) \ge c_0 / (10^7 \omega_7) > 0$ for every $x \in \mathrm{spt}\|V\| \cap U$. By Allard's rectifiability theorem~\cite[Theorem~5.5(1)]{All72}, \cite[Theorem~42.4]{Sim83}, $V \llcorner U$ is a rectifiable $7$-varifold in $(U, h)$.

\emph{Step 4: Tangent-cone identification, integrality of $V \llcorner U$, and absence of classical singularities.}
Fix any $x \in \mathrm{spt}\|V\| \cap U$ and any tangent varifold $C = \lim_{j \to \infty} (\eta_{x, \rho_j})_\# V \in \mathrm{VarTan}(V, x)$ ($\rho_j \downarrow 0$, $\eta_{x, \rho}(y) := \rho^{-1}\exp_x^{-1}(y)$), which is a stationary $7$-varifold in $\mathbb{R}^8$ satisfying $\sigma^{-7}\|C\|(B_\sigma(0)) = \omega_7 \Theta^7(\|V\|, x)$ for every $\sigma > 0$. Fix arbitrary $0 < s < r < \infty$. For all large $j$ with $3r\rho_j < r_x$, apply Steps~1--2 to $K_j := \overline{A_h(x, s\rho_j, r\rho_j)} \Subset A_j := A_h(x, \frac{s}{2}\rho_j, 2r\rho_j) \Subset B_{r_x}(x)$ to obtain constrained minimizers $T_{j, i}^* \in \mathcal{Z}_7^0(N^8; \mathbb{Z}_2)$ and a replacement $V_j^* = \lim_{i \to \infty} |T_{j, i}^*|_h$ that is $h$-stationary in $U$, agrees with $V$ outside $K_j$, and satisfies $\|V_j^*\|_h(B_R(x)) = \|V\|_h(B_R(x))$ for a.e.\ $R \in (0, s\rho_j) \cup (r\rho_j, r_x)$ (avoiding the countable set with $\|V\|_h(\partial B_R(x)) > 0$). Passing to a subsequence as $j \to \infty$, the rescaled replacements $\widetilde{V}_j^* := (\eta_{x, \rho_j})_\# V_j^*$ (under rescaled metrics $h_j := \rho_j^{-2}(\exp_x \circ (\rho_j \cdot))^* h \to g_{\mathrm{Euc}}$ in $C^\infty_{\mathrm{loc}}(\mathbb{R}^8)$) converge in $\mathcal{V}_7(\mathbb{R}^8)$ to a stationary $7$-varifold $C^*$ in $\mathbb{R}^8$ agreeing with $C$ on $B_s(0)$ and on $\mathbb{R}^8 \setminus \overline{B_r(0)}$, and satisfying $\sigma^{-7}\|C^*\|(B_\sigma(0)) = \omega_7 \Theta^7(\|V\|, x)$ for a.e.\ (hence, by monotonicity, every) $\sigma \in (0, s) \cup (r, \infty)$. Because $C^*$ is stationary in $\mathbb{R}^8$, Euclidean monotonicity~\cite[Theorem~19.3]{Sim83} forces $\sigma \mapsto \sigma^{-7}\|C^*\|(B_\sigma(0))$ to be constant on all of $(0, \infty)$. For any stationary $7$-varifold $W$ in $\mathbb{R}^8$ with constant density ratio $\sigma \mapsto \sigma^{-7}\|W\|(B_\sigma(0))$, the equality case of Euclidean monotonicity~\cite[Theorem~19.3]{Sim83}, \cite[Section~5.1]{All72} gives radial tangency $y^\perp = 0$ for $W$-a.e.\ $(y, S)$ (without assuming rectifiability of $W$), so testing $\delta W(\varphi(\cdot/\lambda) y) = 0$ ($\varphi \in C_c^\infty(\mathbb{R}^8)$, $\lambda > 0$) yields $\frac{d}{d\lambda}(\lambda^{-7}\int \varphi(y/\lambda)\, d\|W\|(y)) = -\lambda^{-8}\int (7\varphi(y/\lambda) + (y/\lambda)\cdot\nabla\varphi(y/\lambda))\, d\|W\|(y) = 0$, proving dilation invariance of the \emph{weight measure} $\|W\|$. Applying this to both $C$ and $C^*$ (with $\|C^*\|(\{0\}) = \|C\|(\{0\}) = 0$) and scaling any compactly supported test function into $B_s(0)$ (where $\|C^*\| = \|C\|$) yields exact equality of weight measures $\|C^*\| = \|C\|$ everywhere on $\mathbb{R}^8$.

Before identifying the full varifolds $C$ and $C^*$, fix a smooth cutoff $\chi \in C_c^\infty(B_{3r}(0); [0, 1])$ with $\chi \equiv 1$ on $\overline{B_{2r}(0)} \Supset \overline{A(0, s, r)}$, and define the cutoff varifold distance
\[
\begin{aligned}
\mathbf{F}_\chi(W_1, W_2) := \sup\bigg\{\bigg|\int_{G_7(B_{3r}(0))} \chi(y)\, f(y, S)\, d(W_1 - W_2)(y, S)\bigg| :{}& f \in C^1\big(G_7(\overline{B_{3r}(0)})\big), \\
& \|f\|_{C^1} \le 1\bigg\}.
\end{aligned}
\]
Because $\{\chi f : \|f\|_{C^1} \le 1\}$ is precompact in $C_c^0(G_7(B_{3r}(0)))$ by the Arzel\`a--Ascoli theorem, weak varifold convergence $|(\eta_{x, \rho_j})_\# T_{j, i}^*|_{h_j} \rightharpoonup \widetilde{V}_j^*$ on $B_{3r}(0)$ as $i \to \infty$ (for each fixed $j$) directly implies $\mathbf{F}_\chi(|(\eta_{x, \rho_j})_\# T_{j, i}^*|_{h_j}, \widetilde{V}_j^*) \to 0$ (avoiding any boundary-sphere mass ambiguity). Pick $i(j)$ large enough for each $j$ that $\widetilde{T}_j^* := (\eta_{x, \rho_j})_\# T_{j, i(j)}^*$ satisfies $\mathbf{F}_\chi(|\widetilde{T}_j^*|_{h_j}, \widetilde{V}_j^*) < 1/j$. Since $\widetilde{V}_j^* \rightharpoonup C^*$ in $\mathcal{V}_7(\mathbb{R}^8)$ implies $\mathbf{F}_\chi(\widetilde{V}_j^*, C^*) \to 0$, we obtain $\mathbf{F}_\chi(|\widetilde{T}_j^*|_{h_j}, C^*) \to 0$; because $\chi \equiv 1$ on $\overline{B_{2r}(0)} \Supset \overline{A(0, s, r)}$, this gives $|\widetilde{T}_j^*|_{h_j} \rightharpoonup C^*$ in $\mathcal{V}_7(A(0, s, r))$ under $h_j \to g_{\mathrm{Euc}}$ in $C^\infty_{\mathrm{loc}}(\mathbb{R}^8)$ with uniform mass bound $\||\widetilde{T}_j^*|_{h_j}\|_{h_j}(A(0, s, r)) \le \int \chi\, d\||\widetilde{T}_j^*|_{h_j}\|_{h_j} \le \int \chi\, d\|\widetilde{V}_j^*\|_{h_j} + 1/j \to \int \chi\, d\|C^*\| < \infty$. By Step~2, each $|\widetilde{T}_j^*|_{h_j} \llcorner A(0, s, r)$ is an $h_j$-stationary, globally two-sided, globally scalar-stable integral $7$-varifold with discrete singular set ($\mathcal{H}^5 = 0$). By the Riemannian varying-metric stable compactness and regularity theorem of Schoen--Simon~\cite[Theorem~2]{SS81} and Wickramasekera~\cite[Section~18 and Theorem~18.1]{Wic14} on balls $B \Subset A(0, s, r)$, $C^* \llcorner A(0, s, r)$ is a stationary integral $7$-varifold with discrete singular set in $A(0, s, r)$. Consequently, the common weight measure $\|C\| \llcorner A(0, s, r) = \|C^*\| \llcorner A(0, s, r)$ is $7$-rectifiable with integer density $\Theta^7(\|C\|, y) = \Theta^7(\|C^*\|, y) \in \mathbb{Z}_{\ge 1}$ $\|C\|$-a.e.\ in $A(0, s, r)$. Because $C \llcorner A(0, s, r)$ is a stationary $7$-varifold in $A(0, s, r)$ with $\Theta^7(\|C\|, y) \ge 1$ $\|C\|$-a.e., Allard's rectifiability theorem~\cite[Theorem~5.5(1)]{All72}, \cite[Theorem~42.4]{Sim83} implies that $C \llcorner A(0, s, r)$ is a rectifiable $7$-varifold; since a rectifiable $7$-varifold is uniquely determined by its weight measure (its plane distribution concentrates on the unique approximate tangent $7$-plane $T_y\|C\| = T_y\|C^*\|$ at $\|C\|$-a.e.\ $y$), $\|C\| = \|C^*\|$ forces the full varifold equality $C \llcorner A(0, s, r) = C^* \llcorner A(0, s, r)$. Varying $0 < s < r < \infty$ proves that $C \llcorner (\mathbb{R}^8 \setminus \{0\})$ is a stationary integral $7$-varifold with discrete singular set in every annulus $A(0, s, r)$. Since $\|C\|$ is dilation-invariant and $C \llcorner (\mathbb{R}^8 \setminus \{0\})$ is uniquely determined by $\|C\|$, $C$ itself is a dilation-invariant stationary integral $7$-cone in $\mathbb{R}^8$ smooth away from $0$ (any nonzero singular point would generate an entire ray of singular points, contradicting discreteness in $A(0, s, r)$). Because $V \llcorner U$ is rectifiable (Step~3), at $\|V\|$-a.e.\ $x \in U$ its unique varifold tangent cone is $\Theta^7(\|V\|, x)|T_x V|$~\cite[Theorems~15.19 and~38.3]{Sim83}; integrality of this tangent cone forces $\Theta^7(\|V\|, x) \in \mathbb{Z}_{\ge 1}$ $\|V\|$-a.e., proving that $V \llcorner U$ is a stationary \emph{integral} $7$-varifold in $(U, h)$. Moreover, since no tangent cone is supported on a union of three or more half-hyperplanes meeting along a $6$-plane, $V \llcorner U$ has no classical singularities (Wickramasekera's $\alpha$-structural hypothesis~\cite[Section~3, Remark~(3)]{Wic14}).

\emph{Step 5: Direct annular stability, punctured-ball stability, and optimal regularity.}
Let $A \Subset U$ be any open geodesic annulus in which $V$ is mod-$2$ $\mathcal{F}$-almost minimizing in $\mathcal{Z}_7^0(N^8; \mathbb{Z}_2)$, and let $X \in C_c^\infty(A \setminus \mathrm{Sing}(V); TA)$ generate the $1$-parameter diffeomorphism group $\{\psi_t\}_{t \in [-t_0, t_0]}$. If $\delta^2_h V(X, X) = -2\alpha < 0$, then by continuity of second variation in the varifold topology there exist $t_1 \in (0, t_0]$ and $\gamma_0 > 0$ such that $\frac{d^2}{dt^2}\|(\psi_t)_\# W\|_h(N^8) \le -\alpha$ for all $|t| \le t_1$ and all $W \in \mathcal{V}_7(N^8)$ with $\mathbf{F}_{N^8}(W, V) < \gamma_0$. For large $i$ with $\varepsilon_i < \min(\gamma_0, \frac{1}{4}\alpha t_1^2)$, choosing $\sigma_i \in \{+1, -1\}$ so that $\sigma_i \frac{d}{dt}\big|_{t=0}\|(\psi_t)_\# |T_i|_h\|_h \le 0$ makes $t \in [0, t_1] \mapsto \|(\psi_{\sigma_i t})_\# |T_i|_h\|_h$ non-increasing with terminal drop at least $\frac{1}{2}\alpha t_1^2 > \varepsilon_i$, whose fine $\delta_i$-$\mathcal{F}$-discretization in $\mathcal{Z}_7^0(N^8; \mathbb{Z}_2)$ contradicts $T_i \in \mathcal{A}_7(A; \varepsilon_i, \delta_i; \mathcal{F})$. Thus $V$ is directly $h$-stable on $\mathrm{Reg}(V) \cap A$.

Finally, fix any $x \in U$, and set $r'_x := \min\big(r_x,\; \frac{1}{5}\mathrm{inj}_h(N^8)\big) > 0$ (where $\mathrm{inj}_h(N^8) > 0$ is the global injectivity radius of the closed manifold $(N^8, h)$), so that every open geodesic ball $\Omega = B_\rho(y) \subset B_{r'_x}(x)$ has radius $\rho \le 2r'_x \le \frac{2}{5}\mathrm{inj}_h(N^8) < \frac{1}{2}\mathrm{inj}_h(N^8) \le \frac{1}{2}\mathrm{inj}_h(y)$ and is therefore a geodesic normal coordinate ball. Since every smooth ambient vector field $X \in C_c^\infty((B_{r'_x}(x) \setminus \{x\}) \setminus \mathrm{Sing}(V); TB_{r'_x}(x))$ is supported in some open annulus $A_h(x, s, r) \Subset B_{r'_x}(x) \setminus \{x\}$ where $V$ is mod-$2$ $\mathcal{F}$-almost minimizing, $V$ is $h$-stable on $\mathrm{Reg}(V) \cap (B_{r'_x}(x) \setminus \{x\})$ for all compactly supported ambient normal variations. For any open geodesic normal coordinate ball $\Omega \subset B_{r'_x}(x)$ satisfying $\mathcal{H}^6(\mathrm{Sing}(V) \cap \Omega) = 0$ (in particular whenever $\mathcal{H}^\gamma(\mathrm{Sing}(V) \cap \Omega) = 0$ for all $\gamma > 0$, the exact conditional singular-set hypothesis of Wickramasekera~\cite[Section~3, Hypothesis~(${\mathcal S2}$); Section~18, Step~2(i)/(viii)]{Wic14} in dimension $n = 7$), Lemma~\ref{lem:local-twosided} shows that $\mathrm{Reg}(V) \cap \Omega$ is globally two-sided in $\Omega$ with a smooth unit normal $\nu$. Given any $\zeta \in C_c^1(\mathrm{Reg}(V) \cap \Omega)$, choose smooth radial cutoffs $\eta_\varepsilon \in C^\infty(\Omega \setminus \{x\}; [0, 1])$ with $\eta_\varepsilon \equiv 0$ on $B_\varepsilon(x)$, $\eta_\varepsilon \equiv 1$ outside $B_{2\varepsilon}(x)$, and $|\nabla \eta_\varepsilon|_h \le 2/\varepsilon$. Extending $(\eta_\varepsilon \zeta)\nu$ to a compactly supported ambient vector field on $(B_{r'_x}(x) \setminus \{x\}) \setminus \mathrm{Sing}(V)$ gives $\int_{\mathrm{Reg}(V) \cap \Omega} (|A_h|^2 + \mathrm{Ric}_h(\nu, \nu))(\eta_\varepsilon \zeta)^2\, d\mathcal{H}^7_h \le \int_{\mathrm{Reg}(V) \cap \Omega} |\nabla(\eta_\varepsilon \zeta)|_h^2\, d\mathcal{H}^7_h$; since $\|V\|_h(B_{2\varepsilon}(x)) \le C \varepsilon^7$ by monotonicity, $\int_{B_{2\varepsilon}(x)} |\nabla \eta_\varepsilon|_h^2 \zeta^2\, d\mathcal{H}^7_h = O(\varepsilon^5) \to 0$ as $\varepsilon \downarrow 0$, establishing the full scalar stability inequality of~\cite[Section~3 (${\mathcal S2}$) and Section~18 (${\mathcal S^\star 2}$)]{Wic14} for every $\zeta \in C_c^1(\mathrm{Reg}(V) \cap \Omega)$. Applying Wickramasekera's Riemannian regularity theorem~\cite[Theorem~18.1]{Wic14} to $V \llcorner B_{r'_x}(x)$ yields that $\mathrm{Sing}(V) \cap B_{r'_x}(x)$ is discrete; covering $U$ by $\{B_{r'_x}(x)\}_{x \in U}$ proves that $\mathrm{Sing}(V \llcorner U)$ is discrete in $U$, completing the proof.
\end{proof}

We next record the exact varying-metric compactness lemma that passes Property $(m)_{\mathrm{stab}}$ and optimal regularity to varifold limits in Theorems~\ref{thm:confined-minmax} and~\ref{thm:exhaust-limit}.

\begin{lemma}[Varying-metric compactness for Property $(m)_{\mathrm{stab}}$ and optimal regularity]\label{lem:stab-compactness}
Let $(\Omega^8, h)$ be a smooth open Riemannian $8$-manifold, let $\{h_m\}_{m \ge 1}$ be a sequence of smooth Riemannian metrics on $\Omega$ converging in $C^\infty_{\mathrm{loc}}(\Omega)$ to $h$, and let $m_0 \ge 1$ be an integer. Suppose $\{V_m\}_{m \ge 1}$ is a sequence of $h_m$-stationary integral $7$-varifolds in $(\Omega, h_m)$ satisfying:
\begin{enumerate}
\item \emph{Uniform local mass bounds:} $\sup_{m \ge 1} \|V_m\|_{h_m}(K) < \infty$ for every compact subset $K \Subset \Omega$;
\item \emph{Optimal interior regularity of the approximants:} each $V_m$ has no classical singularities and $\mathrm{Sing}(V_m) \cap \Omega$ is discrete in $\Omega$ (hence finite on every compact $K \Subset \Omega$);
\item \emph{Annular stability:} each $V_m$ satisfies Property $(m_0)_{\mathrm{stab}}$ in $(\Omega, h_m)$.
\end{enumerate}
If $V_m \rightharpoonup V$ as varifolds on $\Omega$, then $V$ is an $h$-stationary integral $7$-varifold in $(\Omega, h)$ with optimal regularity (no classical singularities and $\mathrm{Sing}(V) \cap \Omega$ discrete in $\Omega$) and Property $(m_0)_{\mathrm{stab}}$ in $(\Omega, h)$.
\end{lemma}

\begin{proof}
\emph{Step 1: $h$-stationarity and zero point masses.}
For every fixed smooth vector field $X \in C_c^\infty(\Omega; T\Omega)$, the $C^\infty_{\mathrm{loc}}(\Omega)$ convergence $h_m \to h$ implies $\operatorname{div}_{S, h_m} X \to \operatorname{div}_{S, h} X$ uniformly on $G_7(\mathrm{supp}(X))$. Combining this with the uniform local mass bound $\sup_{m \ge 1}\|V_m\|_{h_m}(\mathrm{supp}(X)) < \infty$, $h_m$-stationarity $\delta_{h_m} V_m(X) = 0$, and $V_m \rightharpoonup V$ yields
\[
\delta_h V(X) = \lim_{m \to \infty} \delta_{h_m} V_m(X) = 0.
\]
Hence $V$ is an $h$-stationary $7$-varifold in $(\Omega, h)$ with locally finite mass. In particular, the Riemannian monotonicity formula for stationary varifolds~\cite[Theorem~17.6]{Sim83} implies $\lim_{\rho \downarrow 0} \|V\|_h(B_\rho^h(x)) = 0$ and therefore $\|V\|_h(\{x\}) = 0$ for every $x \in \Omega$.

\emph{Step 2: Local integrality, optimal regularity, and normal-bundle stability on selected annuli.}
Fix any $x \in \Omega$ and any admissible $5^{m_0}$-tuple $\{A_j\}_{j=1}^{5^{m_0}}$ of concentric $h$-geodesic annuli centered at $x$ in $(\Omega, h)$: $A_j := A_h(x, s_j, r_j)$ with $0 < s_j < r_j$, $s_j > 40 r_{j+1}$, and a compact margin $\eta > 0$ satisfying $4 r_1 + \eta < \mathrm{inj}_{(\Omega, h)}(x)$ and $K_0 := \overline{B_{4 r_1 + \eta}^{(\Omega, h)}(x)} \Subset \Omega$. Choose a precompact open neighborhood $W$ with $K_0 \Subset W \Subset \Omega$. Since $h_m \to h$ in $C^\infty(\overline{W})$ and $\exp_x^h$ maps the closed $h(x)$-ball $\overline{B_{4 r_1 + 3\eta/4}(0)} \subset T_x \Omega$ diffeomorphically onto $\overline{B_{4 r_1 + 3\eta/4}^{(\Omega, h)}(x)} \Subset B_{4 r_1 + \eta}^{(\Omega, h)}(x) \Subset W$, standard ODE dependence on parameters implies that for all sufficiently large $m$, $\exp_x^{h_m}$ is defined on the closed $h_m(x)$-ball $\overline{B_{4 r_1 + 3\eta/4}(0)} \subset T_x \Omega$, converges in $C^\infty$ to $\exp_x^h$ there, and maps it diffeomorphically onto a compact neighborhood $U_m \Subset B_{4 r_1 + \eta}^{(\Omega, h)}(x) \Subset W$. By the Gauss lemma for $h_m$, every curve in $\Omega$ starting at $x$ that exits $U_m$ has $h_m$-length at least $4 r_1 + \frac{3}{4}\eta$ before its first exit from $U_m$, so $B_\rho^{(\Omega, h_m)}(x) = \exp_x^{h_m}(B_\rho(0)) \Subset W \Subset \Omega$ for every $\rho < 4 r_1 + \frac{3}{4}\eta$ and $\mathrm{inj}_{(\Omega, h_m)}(x) \ge 4 r_1 + \frac{3}{4}\eta$. Moreover, $d_{h_m}(x, \cdot) \to d_h(x, \cdot)$ uniformly on $\overline{B_{4 r_1 + \eta/2}^{(\Omega, h)}(x)}$. Consequently, for any sufficiently small $\delta \in (0, \eta/8)$ (with $r_j - 2\delta > s_j + 2\delta$ and $s_j + \delta > 40(r_{j+1} - \delta)$ for all $j$), for all sufficiently large $m$ the $h_m$-annuli $A_j^{(m)} := A_{h_m}(x, s_j + \delta, r_j - \delta)$ satisfy $4(r_1 - \delta) + \eta/2 < \mathrm{inj}_{(\Omega, h_m)}(x)$ and $\overline{B_{4(r_1 - \delta) + \eta/2}^{(\Omega, h_m)}(x)} \Subset W \Subset \Omega$ (hence form an $h_m$-admissible $5^{m_0}$-tuple in $(\Omega, h_m)$) as well as $A_h(x, s_j + 2\delta, r_j - 2\delta) \Subset A_j^{(m)} \Subset A_j$. By Property $(m_0)_{\mathrm{stab}}$ for $V_m$ and the pigeonhole principle, there exist $j(\delta) \in \{1, \dots, 5^{m_0}\}$ and a subsequence $\{m_i\}$ such that every $V_{m_i}$ is $h_{m_i}$-stable on $\mathrm{Reg}(V_{m_i}) \cap A_{j(\delta)}^{(m_i)}$, where $A_{j(\delta)}^{(m_i)} \Supset A' := A_h(x, s_{j(\delta)} + 2\delta, r_{j(\delta)} - 2\delta)$ (and hence on $\mathrm{Reg}(V_{m_i}) \cap A'$).

For any $y \in A'$, fix an $h$-geodesic ball $B := B_\rho^h(y)$ with $\overline{B_{2\rho}^h(y)} \Subset A'$ and $2\rho < \mathrm{inj}_{(\Omega, h)}(y)$. By $C^\infty$-convergence $h_{m_i} \to h$ on $\overline{B_{2\rho}^h(y)}$, for all sufficiently large $i$ the $h_{m_i}$-geodesic ball $B^{(i)} := B_{3\rho/2}^{h_{m_i}}(y)$ is a smooth $h_{m_i}$-geodesic normal coordinate ball satisfying $\overline{B} \subset B^{(i)} \subset B_{2\rho}^h(y) \Subset A_{j(\delta)}^{(m_i)}$. By~(2), $\mathrm{Sing}(V_{m_i}) \cap B^{(i)}$ is discrete (so $\mathcal{H}^6(\mathrm{Sing}(V_{m_i}) \cap B^{(i)}) = 0$ and no classical singularities), so Lemma~\ref{lem:local-twosided} applied on the contractible $h_{m_i}$-normal ball $B^{(i)}$ implies that $\mathrm{Reg}(V_{m_i}) \cap B^{(i)}$ is globally two-sided in $B^{(i)}$ and hence $h_{m_i}$-stability supplies the full scalar stability inequality on $\mathrm{Reg}(V_{m_i}) \cap B^{(i)}$. By the Riemannian varying-metric stable compactness and regularity theorem of Schoen--Simon~\cite[Theorem~2]{SS81} and Wickramasekera~\cite[Section~18 and Theorem~18.1]{Wic14} (with the uniform mass bound on $\overline{B_{2\rho}^h(y)}$ and $h_{m_i} \to h$ in $C^\infty$), $V \llcorner B$ is an $h$-stationary \emph{integral} $7$-varifold of optimal regularity (no classical singularities and $\mathrm{Sing}(V) \cap B$ discrete); covering $A'$ by such balls $B$ proves that $V \llcorner A'$ is an $h$-stationary integral $7$-varifold of optimal regularity with discrete singular set $\mathrm{Sing}(V) \cap A'$.

To transfer normal-bundle stability to $\mathrm{Reg}(V) \cap A'$, let $X \in C_c^\infty(A' \setminus \mathrm{Sing}(V); TA')$ be any smooth ambient vector field. By the standard ambient second-variation formula~\cite[Section~9]{Sim83}, for any $h'$-stationary varifold $W$ in $A'$ and any $Y \in C_c^\infty(A'; TA')$, the exact-divergence term $\int_{G_7(A')} \operatorname{div}_{S, h'}(\nabla_Y^{h'} Y)\, dW = \delta_{h'} W(\nabla_Y^{h'} Y)$ vanishes by stationarity, leaving
\[
\begin{aligned}
\delta^2_{h'} W(Y, Y) = \int_{G_7(A')} \Bigg[&(\operatorname{div}_{S, h'} Y)^2 + \sum_{a=1}^7 |(\nabla_{e_a}^{h'} Y)^\perp|_{h'}^2 - \sum_{a, b=1}^7 \langle \nabla_{e_a}^{h'} Y, e_b \rangle_{h'} \langle \nabla_{e_b}^{h'} Y, e_a \rangle_{h'} \\
&- \sum_{a=1}^7 \langle R_{h'}(Y, e_a) e_a, Y \rangle_{h'}\Bigg] dW(x, S)
\end{aligned}
\]
(where $(e_1, \dots, e_7)$ is an $h'$-orthonormal basis of $S$ and $\langle R_{h'}(u, v) v, u \rangle_{h'} = K_{h'}(u \wedge v)|u \wedge v|_{h'}^2$), which depends only on $(Y, \nabla^{h'} Y)$ (quadratically, with no second derivatives of $Y$) and continuously on $(x, S) \in G_7(A')$ and the $C^2$-jet of $h'$. For each fixed $i$, the set $\mathrm{Sing}(V_{m_i}) \cap \mathrm{supp}(X) = \{p_1, \dots, p_Q\}$ is finite by~(2); for small $\sigma > 0$, choose smooth radial cutoffs $\eta_\sigma \in C^\infty(A'; [0, 1])$ vanishing on $\bigcup_{q=1}^Q B_\sigma^{h_{m_i}}(p_q)$, equal to $1$ outside $\bigcup_{q=1}^Q B_{2\sigma}^{h_{m_i}}(p_q)$, and satisfying $|\nabla^{h_{m_i}} \eta_\sigma|_{h_{m_i}} \le 2/\sigma$. Since $\eta_\sigma X \in C_c^\infty(A' \setminus \mathrm{Sing}(V_{m_i}); TA')$, $h_{m_i}$-stability of $V_{m_i}$ on $\mathrm{Reg}(V_{m_i}) \cap A'$ gives $\delta^2_{h_{m_i}} V_{m_i}(\eta_\sigma X, \eta_\sigma X) \ge 0$. On $\bigcup_{q=1}^Q B_{2\sigma}^{h_{m_i}}(p_q)$, the integrand is $O(\sigma^{-2})$ while monotonicity yields $\|V_{m_i}\|_{h_{m_i}}(B_{2\sigma}^{h_{m_i}}(p_q)) = O(\sigma^7)$, so letting $\sigma \downarrow 0$ (error $O(\sigma^5) \to 0$) yields $\delta^2_{h_{m_i}} V_{m_i}(X, X) \ge 0$ for every $i$. Passing to $i \to \infty$ via $V_{m_i} \rightharpoonup V$ and $h_{m_i} \to h$ in $C^\infty_{\mathrm{loc}}(\Omega)$ gives $\delta^2_h V(X, X) = \lim_{i \to \infty} \delta^2_{h_{m_i}} V_{m_i}(X, X) \ge 0$. Thus $V$ is $h$-stable on $\mathrm{Reg}(V) \cap A'$.

Taking a sequence $\delta_\ell \downarrow 0$ and pigeonholing over the finite index set $\{1, \dots, 5^{m_0}\}$ yields a single $j_0 \in \{1, \dots, 5^{m_0}\}$ such that $V \llcorner A_{j_0}$ is an $h$-stationary integral $7$-varifold of optimal regularity and $h$-stable on $\mathrm{Reg}(V) \cap A_{j_0}$ (every compactly supported $X \in C_c^\infty(A_{j_0} \setminus \mathrm{Sing}(V); TA_{j_0})$ is supported in $A_h(x, s_{j_0} + 2\delta_\ell, r_{j_0} - 2\delta_\ell)$ for large $\ell$).

\emph{Step 3: Global integrality, Property $(m_0)_{\mathrm{stab}}$, and global optimal regularity.}
Fix any $x \in \Omega$, and choose $r_x > 0$ small enough that $5 r_x < \inf_{y \in \overline{B_{5 r_x}^h(x)}} \mathrm{inj}_{(\Omega, h)}(y)$ and $\overline{B_{5 r_x}^h(x)} \Subset \Omega$ (so every open $h$-geodesic ball $\Omega' \subset B_{r_x}^h(x)$ is an $h$-geodesic normal coordinate ball, and with margin $\eta := r_x > 0$ every $5^{m_0}$-tuple of concentric annuli $\{A_h(x, s_j, r_j)\}_{j=1}^{5^{m_0}}$ in $B_{r_x}^h(x) \setminus \{x\}$ with $0 < s_j < r_j < r_x$ and $s_j > 40 r_{j+1}$ satisfies $4 r_1 + \eta < 5 r_x < \mathrm{inj}_{(\Omega, h)}(x)$ and $\overline{B_{4 r_1 + \eta}^h(x)} \Subset \Omega$ and is therefore $h$-admissible in $(\Omega, h)$). Shrinking $r_x > 0$ if needed, $V \llcorner A_h(x, s, r)$ is an integral $7$-varifold of optimal regularity and $h$-stable on $\mathrm{Reg}(V) \cap A_h(x, s, r)$ for every open annulus $A_h(x, s, r) \Subset B_{r_x}^h(x) \setminus \{x\}$ (otherwise one inductively selects $5^{m_0}$ concentric separated $h$-admissible annuli in $B_{r_x}^h(x) \setminus \{x\}$ on none of which this holds, contradicting Step~2). Therefore $V \llcorner (B_{r_x}^h(x) \setminus \{x\})$ is an integral $7$-varifold with discrete singular set in $B_{r_x}^h(x) \setminus \{x\}$ and $h$-stable on $\mathrm{Reg}(V) \cap (B_{r_x}^h(x) \setminus \{x\})$. Because $\|V\|_h(\{x\}) = 0$ by Step~1, $V \llcorner B_{r_x}^h(x)$ assigns zero measure to $G_7(\{x\})$ and coincides with the zero extension of $V \llcorner (B_{r_x}^h(x) \setminus \{x\})$, proving that $V \llcorner B_{r_x}^h(x)$ is an integral $7$-varifold. Covering $\Omega$ by $\{B_{r_x}^h(x)\}_{x \in \Omega}$ proves that $V$ is globally an $h$-stationary integral $7$-varifold on $(\Omega, h)$ (matching also Song's changing-metric integrality theorem~\cite[Proposition~3]{Son23} in relatively compact coordinate charts); combined with Step~2, this establishes Property $(m_0)_{\mathrm{stab}}$ in $(\Omega, h)$. Finally, on each $B_{r_x}^h(x)$, discreteness of $\mathrm{Sing}(V) \cap (B_{r_x}^h(x) \setminus \{x\})$ implies that $\mathrm{Sing}(V) \cap B_{r_x}^h(x)$ is countable, so $\mathcal{H}^6(\mathrm{Sing}(V) \cap B_{r_x}^h(x)) = 0$ and in particular $V \llcorner B_{r_x}^h(x)$ has no classical singularities (which require a $6$-dimensional singular stratum). Extending stability across the single point $\{x\}$ by the $O(\varepsilon^5)$ radial capacity cutoff (as in Proposition~\ref{prop:local-am-reg} Step~5), Lemma~\ref{lem:local-twosided} and Wickramasekera's Riemannian regularity theorem~\cite[Theorem~18.1]{Wic14} applied to $V \llcorner B_{r_x}^h(x)$ prove that $\mathrm{Sing}(V) \cap B_{r_x}^h(x)$ is discrete; covering $\Omega$ by $\{B_{r_x}^h(x)\}_{x \in \Omega}$ proves that $\mathrm{Sing}(V) \cap \Omega$ is discrete in $\Omega$, completing the proof.
\end{proof}

Before proving Theorem~\ref{thm:confined-minmax}, we establish the key all-dimension boundary elimination lemma.

\begin{lemma}[Boundary elimination in arbitrary dimension]\label{lem:bdry-elim}
Let $(N^{n+1}, h)$ ($n \ge 2$) be a smooth compact connected Riemannian manifold with smooth boundary $\partial N$ having strictly positive outward mean curvature $H_h^{\mathrm{out}}(\partial N) > 0$ everywhere on $\partial N$ (mean curvature vector pointing strictly out of $N$). Let $r_{\mathrm{Fermi}} > 0$ be smaller than both the normal injectivity radius of $\partial N$ in $(N, h)$ and $\frac{1}{2}\mathrm{inj}(\partial N, h|_{\partial N})$, and small enough that the two-point Fermi product metric $d_{\mathrm{Fermi}}((y_1, \tau_1), (y_2, \tau_2)) := \sqrt{d_{\partial N}(y_1, y_2)^2 + (\tau_1 - \tau_2)^2}$ is $(5/4)$-bi-Lipschitz to $d_h$ on $B_{\mathrm{Fermi}}(x, r_{\mathrm{Fermi}})$, so that Fermi coordinates $(x, s) \in \partial N \times [0, r_{\mathrm{Fermi}})$ are smooth. For $x \in \partial N$ and $0 < s < r < r_{\mathrm{Fermi}}/2$, write $B_{\mathrm{Fermi}}(x, r) := \{(y, \tau) \in \partial N \times [0, r_{\mathrm{Fermi}}) : d_{\partial N}(x, y)^2 + \tau^2 < r^2\}$ and $A_{\mathrm{Fermi}}(x, s, r) := B_{\mathrm{Fermi}}(x, r) \setminus \overline{B_{\mathrm{Fermi}}(x, s)}$ for the Fermi boundary balls and annuli of~\cite[Section~2.2]{LZ21}. Let $V \in \mathcal{V}_n(N)$ be a varifold which:
\begin{itemize}
\item is stationary in $(N, h)$ with free boundary~\cite[Definition~2.1]{LZ21},
\item satisfies the free-boundary $(m)$-annulus almost-minimizing property (the boundary counterpart of Property $(m)_{\mathrm{AM}}$, in the $\mathcal{F}_{\mathrm{rel}}$-sense within $\mathcal{Z}_{n,\mathrm{rel}}^0(N, \partial N; \mathbb{Z}_2)$, cf.~\cite[Definition~3.18]{LZ21}) for some $m \ge 1$: for every $x \in \partial N$ and every $I_m := 5^m$ concentric Fermi boundary annuli $\{A_{\mathrm{Fermi}}(x, s_j, r_j)\}_{j=1}^{I_m}$ inside $B_{\mathrm{Fermi}}(x, r_{\mathrm{Fermi}}/4)$ with $0 < s_j < r_j < r_{\mathrm{Fermi}}/4$ ($1 \le j \le I_m$) and $s_j > 40 r_{j+1}$ ($1 \le j < I_m$), $V$ is almost minimizing with free boundary in at least one of them, and
\item has support isolated from the interior near $\partial N$: there exists $\rho_0 > 0$ such that
\begin{equation}\label{eq:bdry-isolated}
\mathrm{spt}\|V\| \cap \{y \in N : 0 < \operatorname{dist}_h(y, \partial N) < \rho_0\} = \emptyset.
\end{equation}
\end{itemize}
Then $\mathrm{spt}\|V\| \cap \partial N = \emptyset$.
\end{lemma}

\begin{proof}
Suppose for contradiction that there exists $x_0 \in \mathrm{spt}\|V\| \cap \partial N$. Let $(x, s) \in \partial N \times [0, \rho_1)$ be Fermi coordinates for $(N, h)$ near $\partial N$ (where $s = \operatorname{dist}_h(\cdot, \partial N)$, $\rho_1 < \min(\rho_0, r_{\mathrm{Fermi}}/4)$, and $h = g_s(x) \oplus ds^2$).

\emph{Step 1: Tangential alignment on $\partial N$ and positive mass in every small Fermi boundary annulus.}
First, pick a smooth cutoff $\zeta \in C^\infty([0, \infty))$ with $\zeta \equiv 1$ on $[0, \rho_1/2]$ and $\zeta \equiv 0$ on $[\rho_1, \infty)$, and consider the tangential vector field $X_0(x, s) := -s\,\zeta(s)\,\partial_s \in \mathfrak{X}_{\tan}(N)$ (which vanishes identically on $\partial N = \{s = 0\}$). At every $(x, 0) \in \partial N$, $\nabla_v X_0 = 0$ for all $v \in T_x \partial N$ and $\nabla_{\partial_s} X_0 = -\partial_s$, so for any $n$-plane $S \subset T_{(x,0)} N$ we have $\operatorname{div}_{S, h} X_0(x, 0) = -|(\partial_s)^S|_h^2 \le 0$. Since $\mathrm{spt}\|V\| \cap \{0 < s < \rho_1\} = \emptyset$ by~\eqref{eq:bdry-isolated}, free-boundary stationarity gives
\[
0 = \delta_h V(X_0) = -\int_{G_n(N) \cap \partial N} |(\partial_s)^S|_h^2\, dV(x, S),
\]
forcing $S = T_x \partial N$ for $V$-a.e.\ $(x, S)$ with $x \in \partial N$.

Next, let $0 < r_1 < r_2 < \rho_1$ be sufficiently small that $B_{r_2}^{\partial N}(x_0)$ is a normal coordinate ball in $(\partial N, g_0)$ on which $\mathrm{Hess}^{g_0}(\frac{1}{2} d_{\partial N}(x_0, \cdot)^2) \ge \frac{3}{4} g_0$. Suppose $\|V\|(A_{\mathrm{Fermi}}(x_0, r_1, r_2) \cap \partial N) = 0$. By~\eqref{eq:bdry-isolated}, $\mathrm{spt}\|V\| \cap B_{\mathrm{Fermi}}(x_0, r_2) \subset \overline{B_{\mathrm{Fermi}}(x_0, r_1)} \cap \partial N$. Choose a smooth cutoff $\rho \in C_c^\infty(B_{\mathrm{Fermi}}(x_0, r_2))$ with $\rho \equiv 1$ on $B_{\mathrm{Fermi}}(x_0, \frac{r_1 + r_2}{2}) \supset \overline{B_{\mathrm{Fermi}}(x_0, r_1)}$, and define the tangential vector field $X \in \mathfrak{X}_{\tan}(N)$ in Fermi coordinates by
\[
X(x, s) := \rho(x, s)\,\big(W(x),\; 0\big), \qquad W(x) := \nabla^{g_0}\!\left(\frac{1}{2} d_{\partial N}(x_0, x)^2\right).
\]
On $\overline{B_{\mathrm{Fermi}}(x_0, r_1)} \cap \partial N$ (where $\rho \equiv 1$ and $s = 0$), $\operatorname{div}_{T_x \partial N, h} X(x, 0) = \operatorname{tr}_{g_0}(\mathrm{Hess}^{g_0}(\frac{1}{2} d_{\partial N}(x_0, \cdot)^2)) \ge \frac{3}{4} n > 0$. By free-boundary stationarity of $V$, $0 = \delta_h V(X) \ge \frac{3}{4} n\|V\|(\overline{B_{\mathrm{Fermi}}(x_0, r_1)})$, forcing $\|V\|(B_{\mathrm{Fermi}}(x_0, r_1)) = 0$ and contradicting $x_0 \in \mathrm{spt}\|V\|$. Thus $\|V\|(A_{\mathrm{Fermi}}(x_0, r_1, r_2) \cap \partial N) > 0$.

\emph{Step 2: Contradicting almost-minimality via a strictly mass-decreasing outward push.}
Choose $I_m = 5^m$ concentric Fermi boundary annuli around $x_0$ inside $B_{\mathrm{Fermi}}(x_0, \rho_1)$ satisfying the separation ratios of the hypothesis. By hypothesis, $V$ is almost minimizing with free boundary in the $\mathcal{F}_{\mathrm{rel}}$-sense within $\mathcal{Z}_{n,\mathrm{rel}}^0(N, \partial N; \mathbb{Z}_2)$ in at least one such annulus $A := A_{\mathrm{Fermi}}(x_0, r_*, R_*)$. By Step~1, $\|V\|(A \cap \partial N) > 0$ and $S = T_x \partial N$ for $V$-a.e.\ $(x, S)$ on $A \cap \partial N$. Pick a smooth bump $\chi \in C_c^\infty(A \cap \partial N)$ with $0 \le \chi \le 1$ and $\int_{A \cap \partial N} \chi\, d\|V\| > 0$, and choose $\eta_0 \in (0, \rho_1/4)$ small enough that $\mathrm{supp}(\chi) \times [0, 2\eta_0] \Subset A$.

Extend $(N, h)$ smoothly across $\partial N$ to an open collar extension $(\widetilde{N}, \tilde h) := N \cup (\partial N \times (-2\eta_0, 0])$ in Fermi coordinates $(x, s) \in \partial N \times (-2\eta_0, \rho_1)$. Choose $\tilde\zeta \in C_c^\infty((-2\eta_0, 2\eta_0))$ with $\tilde\zeta \equiv 1$ on $[-\eta_0, \eta_0]$, and define the smooth outward vector field $Y(x, s) := -\chi(x)\tilde\zeta(s)\,\partial_s$ supported in $\mathrm{supp}(\chi) \times (-2\eta_0, 2\eta_0)$, generating a smooth $1$-parameter group of diffeomorphisms $\widetilde\varphi_t : \widetilde{N} \to \widetilde{N}$ ($t \in [0, \eta_0/2]$). At every $(x, 0) \in \partial N$ with $S = T_x \partial N$, we have
\[
\operatorname{div}_{T_x \partial N, \tilde h} Y(x, 0) = -\chi(x)\operatorname{div}_{\partial N, h}(\partial_s) = -\chi(x)\, H_h^{\mathrm{out}}(\partial N)(x).
\]
Since $h_0 := \min_{\partial N} H_h^{\mathrm{out}}(\partial N) > 0$ and $\mathrm{spt}\|V\| \cap (\mathrm{supp}(\chi) \times [0, 2\eta_0]) \subset \partial N$, the first variation of $V$ in $(\widetilde{N}, \tilde h)$ along $Y$ satisfies
\[
\delta_{\tilde h} V(Y) = -\int_{A \cap \partial N} \chi(x)\, H_h^{\mathrm{out}}(\partial N)(x)\, d\|V\|(x) \le -h_0 \int_{A \cap \partial N} \chi\, d\|V\| =: -2\alpha < 0.
\]
By continuity of $(W, t) \mapsto \frac{d}{dt}\|(\widetilde\varphi_t)_\# W\|_{\tilde h}(\widetilde{N}) = \delta_{\tilde h}((\widetilde\varphi_t)_\# W)(Y)$ in the varifold topology, there exist fixed constants $t_1 \in (0, \eta_0/2]$ and $\gamma_0 > 0$ (depending only on $(N, h, Y, V)$) such that for every varifold $W \in \mathcal{V}_n(N)$ with $\mathbf{F}_N(W, V) < \gamma_0$ and every $t \in [0, t_1]$,
\[
\frac{d}{dt}\big\|(\widetilde\varphi_t)_\# W\big\|_{\tilde h}(\widetilde{N}) \le -\alpha < 0, \qquad \text{hence} \qquad \big\|(\widetilde\varphi_t)_\# W\big\|_{\tilde h}(\widetilde{N}) \le \|W\|_h(N) - \alpha t.
\]

Let $\pi_N : \widetilde{N} \to N$ be the Lipschitz retraction equal to $\mathrm{Id}$ on $N = \{s \ge 0\}$ and $\pi_N(x, s) := (x, 0) \in \partial N$ on $\{s \le 0\}$, and set $\varphi_t := \pi_N \circ \widetilde\varphi_t|_N : N \to N$ ($t \in [0, t_1]$). Then $\varphi_t|_{\partial N} = \mathrm{Id}$ and $\varphi_t = \mathrm{Id}$ outside $\mathrm{supp}(\chi) \times [0, 2\eta_0] \Subset A$. Since $V$ is almost minimizing with free boundary in $A$, by definition of $\mathcal{A}_n(A; \varepsilon_i, \delta_i; \mathcal{F}_{\mathrm{rel}})$ there exist $\varepsilon_i \in (0, \min(\gamma_0, \frac{1}{2}\alpha t_1))$, $\delta_i > 0$, and $\tau_i \in \mathcal{A}_n(A; \varepsilon_i, \delta_i; \mathcal{F}_{\mathrm{rel}})$ in $\mathcal{Z}_{n,\mathrm{rel}}^0(N, \partial N; \mathbb{Z}_2)$ whose canonical representative $T_i = \partial \Omega_i \llcorner \mathrm{int}(N) \in \tau_i$ satisfies $\mathbf{F}_N(V, |T_i|) \le \varepsilon_i < \gamma_0$. For every $t \in [0, t_1]$, $\sigma_i(t) := [(\varphi_t)_\# T_i] = [\partial(\widetilde\varphi_t(\Omega_i) \cap N)] \in \mathcal{Z}_{n,\mathrm{rel}}^0(N, \partial N; \mathbb{Z}_2)$ has $\mathrm{spt}(\sigma_i(t) - \tau_i) \Subset A$; because $\pi_N = \mathrm{Id}$ on $\{s > 0\}$ and chains in $\partial N$ vanish in $\mathcal{Z}_{n,\mathrm{rel}}^0(N, \partial N; \mathbb{Z}_2)$, its relative mass satisfies
\[
\mathbf{M}(\sigma_i(t)) \le \mathbf{M}\big((\widetilde\varphi_t)_\# T_i \llcorner \{s > 0\}\big) \le \big\|(\widetilde\varphi_t)_\# |T_i|\big\|_{\tilde h}(\widetilde{N}) \le \mathbf{M}(\tau_i) - \alpha t \le \mathbf{M}(\tau_i)
\]
for all $t \in [0, t_1]$ (zero mass increase, independently of $\delta_i$), and at $t = t_1$, $\mathbf{M}(\sigma_i(t_1)) \le \mathbf{M}(\tau_i) - \alpha t_1 < \mathbf{M}(\tau_i) - \varepsilon_i$. By the Federer--Fleming homotopy formula applied to the global mod-$2$ boundary $\partial \Omega_i$ (which has $\partial(\partial \Omega_i) = 0$ as a mod-$2$ current in $N$, avoiding any boundary-mass term from $\partial N$) and projecting $(\varphi_t)_\#(\partial \Omega_i)$ to the relative quotient $\mathcal{Z}_{n,\mathrm{rel}}^0(N, \partial N; \mathbb{Z}_2)$ (where $\varphi_t(\partial N) = \partial N$, so $[(\varphi_t)_\#(\partial \Omega_i)] = [(\varphi_t)_\# T_i] = \sigma_i(t)$), choosing a sufficiently fine partition $0 = s_0 < s_1 < \dots < s_M = t_1$ gives $\mathcal{F}_{\mathrm{rel}}(\sigma_i(s_j) - \sigma_i(s_{j-1})) \le \delta_i$ for all $j = 1, \dots, M$, contradicting $\tau_i \in \mathcal{A}_n(A; \varepsilon_i, \delta_i; \mathcal{F}_{\mathrm{rel}})$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:confined-minmax}]
Fix $k \ge 1$ and $p \ge 1$. For readability we drop the superscript $(p)$ from $V_k^{(p)}$ and $V_{k,\varepsilon}^{(p)}$ during this proof.

\emph{Step 1: Min-max realization on $(U_{k,\varepsilon}, h_{k,\varepsilon})$ in $\mathcal{Z}_{7,\mathrm{rel}}^0$ and uniform interior confinement.}
Fix $\varepsilon \in (0, \tilde\tau_k/2)$ sufficiently small that $\omega_p(U_{k,\varepsilon}, h_{k,\varepsilon}) \le \omega_p(\mathcal{C}(U_k), h_k) + 1$ (since $\omega_p(U_{k,\varepsilon}, h_{k,\varepsilon}) \to \omega_p(\mathcal{C}(U_k), h_k)$ as $\varepsilon \to 0$; note also that $\omega_p(U_{k,\varepsilon}, h_{k,\varepsilon}) > 0$ for small $\varepsilon$, as $\omega_p(\mathcal{C}(U_k), h_k) \ge p A_{\max}(k) > 0$ by Lemma~\ref{lem:cyl-1width} and Proposition~\ref{prop:unif-weyl}(1)). Applying Lemma~\ref{lem:rel-selection} to $(U_{k,\varepsilon}, h_{k,\varepsilon})$ produces a varifold $V_{k,\varepsilon} \in \mathcal{V}_7(U_{k,\varepsilon})$ such that:
\begin{itemize}
\item $\|V_{k,\varepsilon}\|_{h_{k,\varepsilon}}(U_{k,\varepsilon}) = \omega_p(U_{k,\varepsilon}, h_{k,\varepsilon}) \le \omega_p(\mathcal{C}(U_k), h_k) + 1 < \infty$,
\item $V_{k,\varepsilon}$ is stationary in $(U_{k,\varepsilon}, h_{k,\varepsilon})$ with free boundary, and
\item for every $x \in U_{k,\varepsilon}$ and every valid $5^{2p+1}$-tuple of concentric separated admissible annuli centered at $x$ (interior geodesic annuli $A_{h_{k,\varepsilon}}(x, s_j, r_j)$ with $4 r_1 + \eta < \mathrm{inj}_{(\mathrm{int}(U_{k,\varepsilon}), h_{k,\varepsilon})}(x)$ and $\overline{B_{4 r_1 + \eta}^{(\mathrm{int}(U_{k,\varepsilon}), h_{k,\varepsilon})}(x)} \Subset \mathrm{int}(U_{k,\varepsilon})$ for some $\eta > 0$ when $x \in \mathrm{int}(U_{k,\varepsilon})$, or Fermi boundary annuli in $B_{\mathrm{Fermi}}(x, r_{\mathrm{Fermi}}/4)$ for $x \in \partial U_{k,\varepsilon}$, with $0 < s_j < r_j$ and $s_j > 40 r_{j+1}$), $V_{k,\varepsilon}$ is almost minimizing with free boundary in the $\mathcal{F}_{\mathrm{rel}}$-sense within $\mathcal{Z}_{7,\mathrm{rel}}^0(U_{k,\varepsilon}, \partial U_{k,\varepsilon}; \mathbb{Z}_2)$ (with global varifold approximation $\mathbf{F}_{U_{k,\varepsilon}}(|T_i|, V_{k,\varepsilon}) \le \varepsilon_i$ by canonical representatives $T_i = \partial \Omega_i \llcorner \mathrm{int}(U_{k,\varepsilon})$) in at least one of them.
\end{itemize}
To deduce interior optimal regularity and Property $(2p+1)_{\mathrm{stab}}$ on $\mathrm{int}(U_{k,\varepsilon})$, form a smooth closed double $(D(U_{k,\varepsilon}), \hat h)$ of $N := U_{k,\varepsilon}$ by gluing $N$ and a second copy $R(N)$ smoothly along $\partial N$ (with smooth reflection involution $R : D(N) \to D(N)$ fixing $\partial N$ pointwise and smooth Riemannian metric $\hat h$ on $D(N)$ restricting to $h_{k,\varepsilon}$ on $N$). Define the \emph{single fixed} absolute varifold
\[
\widehat{V} := V_{k,\varepsilon} + R_\# V_{k,\varepsilon} \in \mathcal{V}_7(D(N)),
\]
where $R_\# V_{k,\varepsilon}$ is the varifold pushforward under the fixed smooth diffeomorphism $R : (N, h_{k,\varepsilon}) \to (R(N), \hat h)$; thus $\widehat{V}$ depends \emph{only} on $V_{k,\varepsilon}$ (completely independent of any annulus or approximating sequence), satisfies $\widehat{V} \llcorner \mathrm{int}(N) = V_{k,\varepsilon} \llcorner \mathrm{int}(N)$, and is $\hat h$-stationary on $\mathrm{int}(N)$.

Now let $A \Subset \mathrm{int}(N)$ be \emph{any} interior geodesic annulus in which $V_{k,\varepsilon}$ is $\mathcal{F}_{\mathrm{rel}}$-almost minimizing in $\mathcal{Z}_{7,\mathrm{rel}}^0(N, \partial N; \mathbb{Z}_2)$, and let $\varepsilon_i \downarrow 0$, $\delta_i \downarrow 0$, and $\tau_i = [\partial \Omega_i] \in \mathcal{A}_7(A; \varepsilon_i, \delta_i; \mathcal{F}_{\mathrm{rel}})$ ($\Omega_i \in \mathcal{C}(N)$) be the approximating sequence from Lemma~\ref{lem:rel-selection}(2), with canonical representatives $T_i = \partial \Omega_i \llcorner \mathrm{int}(N)$ satisfying $\mathbf{F}_N(|T_i|_{h_{k,\varepsilon}}, V_{k,\varepsilon}) \le \varepsilon_i$. Define the reflected Caccioppoli set $\widehat{\Omega}_i := \Omega_i \cup R(\Omega_i) \in \mathcal{C}(D(N))$ and its absolute mod-$2$ boundary cycle $\widehat{T}_i := \partial [[\widehat{\Omega}_i]] \in \mathcal{Z}_7^0(D(N); \mathbb{Z}_2)$. Because $R|_{\partial N} = \mathrm{Id}_{\partial N}$, the interior traces of $\mathbf{1}_{\Omega_i}$ from $N$ and of $\mathbf{1}_{R(\Omega_i)}$ from $R(N)$ coincide $\mathcal{H}^7$-a.e.\ on $\partial N$, so by BV gluing~\cite[Theorem~16.16]{Mag12} their boundary traces cancel identically across $\partial N$ (zero seam mass: $\|\widehat{T}_i\|(\partial N) = 0$):
\[
\widehat{T}_i = T_i + R_\# T_i \in \mathcal{Z}_7^0(D(N); \mathbb{Z}_2), \qquad |\widehat{T}_i|_{\hat h} = |T_i|_{h_{k,\varepsilon}} + R_\#(|T_i|_{h_{k,\varepsilon}}).
\]
Since $|T_i|_{h_{k,\varepsilon}} \rightharpoonup V_{k,\varepsilon}$ globally on $(N, h_{k,\varepsilon})$ and $R : (N, h_{k,\varepsilon}) \to (R(N), \hat h)$ is a fixed smooth diffeomorphism, $|\widehat{T}_i|_{\hat h} \rightharpoonup V_{k,\varepsilon} + R_\# V_{k,\varepsilon} = \widehat{V}$ globally on $(D(N), \hat h)$ (with $\mathbf{F}_{D(N)}(|\widehat{T}_i|_{\hat h}, \widehat{V}) =: \hat\varepsilon_i \to 0$). Setting $\delta'_i := \delta_i / 2$, we verify all hypotheses of Pitts's interior almost-minimality~\cite[Definition~3.1]{Pit81} for this single fixed varifold $\widehat{V}$ in $A \Subset \mathrm{int}(N)$ with parameters $(\max(\varepsilon_i, \hat\varepsilon_i), \delta'_i)$:
\begin{enumerate}
\item[(i)] \emph{Global varifold approximation to the fixed varifold $\widehat{V}$:} $\mathbf{F}_{D(N)}(|\widehat{T}_i|_{\hat h}, \widehat{V}) = \hat\varepsilon_i \to 0$ on $(D(N), \hat h)$, independent of $A$, and $\widehat{V} \llcorner \mathrm{int}(N) = V_{k,\varepsilon} \llcorner \mathrm{int}(N)$.
\item[(ii)] \emph{Exact top-dimensional filling in $(D(N), \hat h)$ and reduction to $\mathcal{Z}_{7,\mathrm{rel}}^0$ (avoiding $7$-current restriction):} Let $\widehat{T}_i = \widehat{S}_0, \widehat{S}_1, \dots, \widehat{S}_m \in \mathcal{Z}_7(D(N); \mathbb{Z}_2)$ be any sequence of absolute mod-$2$ cycles with $\mathrm{spt}(\widehat{S}_r - \widehat{T}_i) \subset A$, $\mathcal{F}_{D(N)}(\widehat{S}_r - \widehat{S}_{r-1}) \le \delta'_i = \delta_i / 2$, and $\mathbf{M}_{\hat h}(\widehat{S}_r) \le \mathbf{M}_{\hat h}(\widehat{T}_i) + \delta'_i$ ($1 \le r \le m$). Set $D_r := \widehat{S}_r - \widehat{T}_i \in \mathcal{Z}_7(D(N); \mathbb{Z}_2)$, so $\mathrm{spt}(D_r) \subset A \Subset \mathrm{int}(N)$ is strictly disjoint from $\partial N \cup R(N)$, and set $\sigma_r := \tau_i + [D_r] \in \mathcal{Z}_{7,\mathrm{rel}}(N, \partial N; \mathbb{Z}_2)$. For each $1 \le r \le m$, pick $R_r \in \mathbf{I}_7(D(N); \mathbb{Z}_2)$ and $Q_r \in \mathbf{I}_8(D(N); \mathbb{Z}_2)$ with $\widehat{S}_r - \widehat{S}_{r-1} = R_r + \partial Q_r$ in $D(N)$ and $\mathbf{M}_{\hat h}(R_r) + \mathbf{M}_{\hat h}(Q_r) < \delta_i$. Since $\partial(\widehat{S}_r - \widehat{S}_{r-1}) = 0$, we have $\partial R_r = 0$, so $R_r \in \mathcal{Z}_7(D(N); \mathbb{Z}_2)$ has $\mathbf{M}_{\hat h}(R_r) < \delta_i$. Fixing a smooth Nash isometric embedding $(D(N), \hat h) \hookrightarrow \mathbb{R}^N$ with $2$-Lipschitz nearest-point retraction $\pi_{D(N)} : U_{\rho_0}(D(N)) \to D(N)$, the Euclidean mod-$2$ isoperimetric theorem (mod-$2$ counterpart of~\cite[Theorem~30.1]{Sim83}) supplies a mass-minimizing mod-$2$ filling $\widetilde{W}_r$ of $R_r$ in $\mathbb{R}^N$ with $\mathbf{M}(\widetilde{W}_r) \le c_8 \mathbf{M}(R_r)^{8/7}$ (staying inside $U_{\rho_0}(D(N))$ by interior monotonicity away from $\mathrm{spt}(R_r) \subset D(N)$ once $\delta_i$ is small, as in Lemma~\ref{lem:rel-selection}(b)), and pushing forward $W_r := (\pi_{D(N)})_\# \widetilde{W}_r \in \mathbf{I}_8(D(N); \mathbb{Z}_2)$ yields $\partial W_r = R_r$ and $\mathbf{M}_{\hat h}(W_r) \le 2^8 c_8 \mathbf{M}_{\hat h}(R_r)^{8/7} \le \frac{1}{2}\mathbf{M}_{\hat h}(R_r)$ for all large $i$. Hence the top-dimensional Caccioppoli $8$-chain $\widetilde{Q}_r := Q_r + W_r = [[E_r]] \in \mathbf{I}_8(D(N); \mathbb{Z}_2)$ satisfies $\partial \widetilde{Q}_r = \widehat{S}_r - \widehat{S}_{r-1}$ identically in $D(N)$ (zero $7$-chain remainder) and $\mathbf{M}_{\hat h}(\widetilde{Q}_r) \le \mathbf{M}_{\hat h}(Q_r) + \frac{1}{2}\mathbf{M}_{\hat h}(R_r) < \delta_i$. Because $E_r \subset D(N)$ has finite perimeter $\operatorname{Per}_{\hat h}(E_r) = \mathbf{M}_{\hat h}(\widehat{S}_r - \widehat{S}_{r-1}) < \infty$ and $\partial N$ is smooth, restricting the $8$-dimensional Caccioppoli set to $Q'_r := [[E_r \cap N]] \in \mathbf{I}_8(N; \mathbb{Z}_2)$ always has finite perimeter $\operatorname{Per}_{h_{k,\varepsilon}}(Q'_r) \le \operatorname{Per}_{\hat h}(E_r) + \mathcal{H}^7_{h_{k,\varepsilon}}(\partial N) < \infty$ and satisfies $(\partial Q'_r) \llcorner \mathrm{int}(N) = (\partial \widetilde{Q}_r) \llcorner \mathrm{int}(N) = D_r - D_{r-1}$. Therefore $\sigma_r - \sigma_{r-1} = [D_r - D_{r-1}] = [\partial Q'_r] \in \mathcal{Z}_{7,\mathrm{rel}}^0(N, \partial N; \mathbb{Z}_2)$ directly (placing every $\sigma_r \in \mathcal{Z}_{7,\mathrm{rel}}^0$ by induction from $\sigma_0 = \tau_i$) and $\mathcal{F}_{\mathrm{rel}}(\sigma_r - \sigma_{r-1}) \le \mathbf{M}_{h_{k,\varepsilon}}(Q'_r) \le \mathbf{M}_{\hat h}(\widetilde{Q}_r) < \delta_i$.
\item[(iii)] \emph{Exact mass cancellation of the reflected half:} Since $\|T_i + D_r\|(\partial N) = 0$ (as $\|T_i\|(\partial N) = 0$ and $\mathrm{spt}(D_r) \subset A \Subset \mathrm{int}(N)$) and $\|R_\# T_i\|(\partial N) = 0$, the measures $|T_i + D_r|_{h_{k,\varepsilon}}$ and $|R_\# T_i|_{\hat h}$ are carried by the disjoint open sets $\mathrm{int}(N)$ and $\mathrm{int}(R(N))$, so the canonical representative of $\sigma_r$ is $T_i + D_r$ and $\mathbf{M}_{\hat h}(\widehat{S}_r) = \mathbf{M}_{h_{k,\varepsilon}}(\sigma_r) + \mathbf{M}_{\hat h}(R_\# T_i)$ for every $r = 0, \dots, m$, so $\mathbf{M}_{h_{k,\varepsilon}}(\sigma_r) - \mathbf{M}_{h_{k,\varepsilon}}(\tau_i) = \mathbf{M}_{\hat h}(\widehat{S}_r) - \mathbf{M}_{\hat h}(\widehat{T}_i)$ identically. In particular $\mathbf{M}_{h_{k,\varepsilon}}(\sigma_r) \le \mathbf{M}_{h_{k,\varepsilon}}(\tau_i) + \delta'_i < \mathbf{M}_{h_{k,\varepsilon}}(\tau_i) + \delta_i$, and $\tau_i \in \mathcal{A}_7(A; \varepsilon_i, \delta_i; \mathcal{F}_{\mathrm{rel}})$ yields $\mathbf{M}_{\hat h}(\widehat{S}_m) \ge \mathbf{M}_{\hat h}(\widehat{T}_i) - \varepsilon_i$.
\end{enumerate}
Hence the \emph{single fixed} varifold $\widehat{V} = V_{k,\varepsilon} + R_\# V_{k,\varepsilon}$ on $(D(N), \hat h)$ is $\hat h$-stationary on $U := \mathrm{int}(N)$ and mod-$2$ $\mathcal{F}_{D(N)}$-almost minimizing in $\mathcal{Z}_7^0(D(N); \mathbb{Z}_2)$~\cite[Definition~3.1]{Pit81} in at least one of every admissible $5^{2p+1}$-tuple of concentric separated interior geodesic annuli around every $x \in \mathrm{int}(N)$. In particular, for every $x \in \mathrm{int}(N)$ there exists a radius $r_x \in (0, \frac{1}{5}\min(\mathrm{inj}_{(\mathrm{int}(N), \hat h)}(x),\, \operatorname{dist}_{\hat h}(x, \partial N)))$ with $\overline{B_{5 r_x}^{\hat h}(x)} \Subset \mathrm{int}(N)$ such that $\widehat{V}$ is mod-$2$ $\mathcal{F}_{D(N)}$-almost minimizing in $\mathcal{Z}_7^0(D(N); \mathbb{Z}_2)$ in $A_{\hat h}(x, s, r)$ for \emph{all} $0 < s < r < r_x$ (otherwise, starting from $\frac{1}{5}\min(\mathrm{inj}_{(\mathrm{int}(N), \hat h)}(x), \operatorname{dist}_{\hat h}(x, \partial N))$, one inductively selects $5^{2p+1}$ concentric separated admissible annuli with margin $\eta = r_x$ and $s_j > 40 r_{j+1}$ in none of which $\widehat{V}$ is almost minimizing, a contradiction). Applying Proposition~\ref{prop:local-am-reg} directly to $\widehat{V}$ on the open subset $U := \mathrm{int}(N) \subset (D(N), \hat h)$ (note that Proposition~\ref{prop:local-am-reg} requires stationarity \emph{only} on $\mathrm{int}(N)$, never on $R(N)$ or across $\partial N$) yields that $V_{k,\varepsilon} \llcorner \mathrm{int}(N) = \widehat{V} \llcorner \mathrm{int}(N)$ is an $h_{k,\varepsilon}$-stationary integral $7$-varifold of optimal regularity ($\mathrm{Sing}(V_{k,\varepsilon}) \cap K$ finite for every compact $K \Subset \mathrm{int}(N)$) that is directly $h_{k,\varepsilon}$-stable on $\mathrm{Reg}(V_{k,\varepsilon}) \cap A$ in every interior geodesic annulus $A \Subset \mathrm{int}(N)$ where $\widehat{V}$ is mod-$2$ $\mathcal{F}_{D(N)}$-almost minimizing; hence $V_{k,\varepsilon} \llcorner \mathrm{int}(U_{k,\varepsilon})$ satisfies Property $(2p+1)_{\mathrm{stab}}$ in $\mathrm{int}(U_{k,\varepsilon})$.

We now confine $\mathrm{spt}\|V_{k,\varepsilon}\|$ uniformly away from $\partial U_{k,\varepsilon}$ for all sufficiently small $\varepsilon > 0$:
\begin{enumerate}
\item \emph{No interior component trapped in the collar:} Since $\Sigma^{(k)}(\tau_k) = \Phi_k(\Sigma^{(k)} \times \{\tilde\tau_k\})$ separates the collar region $C_{k,\varepsilon}$ (between $\partial U_{k,\varepsilon}$ and $\Sigma^{(k)}(\tau_k)$) from the interior $U_k \setminus \Phi_k(\Sigma^{(k)} \times [0, \tilde\tau_k])$, let $W$ be any connected component of $\mathrm{spt}\|V_{k,\varepsilon}\|$ contained in $C_{k,\varepsilon}$ and disjoint from $\Sigma^{(k)}(\tau_k)$. By~\cite[Lemma~4(1) and Remark~5]{Son23}, $C_{k,\varepsilon}$ is continuously foliated by smooth closed hypersurfaces $\{\Sigma_s\}_{s \in [0, S_\varepsilon]}$ ($\Sigma_0 = \partial U_{k,\varepsilon}$, $\Sigma_{S_\varepsilon} = \Sigma^{(k)}(\tau_k)$) whose $h_{k,\varepsilon}$-mean curvature vectors are non-zero and point strictly toward $\partial U_{k,\varepsilon}$ (decreasing $s$). Let $s_{\max} := \max_{x \in W} s(x) \in [0, S_\varepsilon)$. If $s_{\max} > 0$, pick $x_0 \in W \cap \Sigma_{s_{\max}} \subset \mathrm{int}(U_{k,\varepsilon})$. Choose $\rho > 0$ so small that $B_{2\rho}(x_0) \Subset \mathrm{int}(U_{k,\varepsilon})$ contains no singular point of $V_{k,\varepsilon}$ other than possibly $x_0$. By interior optimal regularity of $V_{k,\varepsilon} \llcorner \mathrm{int}(U_{k,\varepsilon})$, $\mathrm{Reg}(V_{k,\varepsilon}) \cap (B_{2\rho}(x_0) \setminus \{x_0\})$ is a smooth minimal hypersurface; by the interior monotonicity formula, every connected component of $\mathrm{Reg}(V_{k,\varepsilon}) \cap (B_{2\rho}(x_0) \setminus \{x_0\})$ meeting $B_\rho(x_0)$ carries mass at least $c_0 \rho^7 > 0$ inside $B_{2\rho}(x_0)$, so only finitely many such components $R_1, \dots, R_L$ meet $B_\rho(x_0)$. Each $R_\ell$ whose closure contains $x_0$ belongs to the same connected component $W$ of $\mathrm{spt}\|V_{k,\varepsilon}\|$, while the finitely many remaining closures $\overline{R_\ell}$ not containing $x_0$ have positive distance from $x_0$. Shrinking $\rho > 0$ below that distance gives $\mathrm{spt}\|V_{k,\varepsilon}\| \cap B_\rho(x_0) \subset W \subset \{s \le s_{\max}\}$, so the nonzero $h_{k,\varepsilon}$-stationary integral $7$-varifold $V_{k,\varepsilon} \llcorner B_\rho(x_0)$ lies on the side $\{s \le s_{\max}\}$ into which $\Sigma_{s_{\max}}$ is strictly mean-convex and touches $\Sigma_{s_{\max}}$ at $x_0$, contradicting White's varifold maximum principle~\cite[Theorem~1]{Whi10}. Hence $s_{\max} = 0$, i.e., $W \subset \partial U_{k,\varepsilon}$.
\item \emph{Uniform penetration bound via monotonicity on the constant-stretch cylindrical zone:} On the constant-stretch region $N_{\mathrm{const},\varepsilon} := \gamma_{k,\varepsilon}(\partial U_{k,\varepsilon} \times [0, z_\varepsilon])$ (where $\vartheta_\varepsilon(\rho) \equiv \Theta_\varepsilon$ is \emph{constant}, so $\vartheta_\varepsilon' \equiv 0$), introducing the stretched arclength coordinate $\ell := \Theta_\varepsilon \rho \in [0, L_{\mathrm{const},\varepsilon}]$ ($L_{\mathrm{const},\varepsilon} = \Theta_\varepsilon z_\varepsilon \to \infty$) writes the metric as $h_{k,\varepsilon} = g_{\varepsilon, \ell/\Theta_\varepsilon} \oplus d\ell^2$. Fix $r_{\mathrm{cyl}} = r_{\mathrm{cyl}}(k) \in \big(0,\, \frac{1}{4}\min(1,\, \mathrm{inj}(\Sigma^{(k)}, (\tilde g_k)|_{\Sigma^{(k)}}))\big)$. For every point $y = (x, \ell_0) \in N_{\mathrm{const},\varepsilon}$ at stretched distance at least $3 r_{\mathrm{cyl}}$ from \emph{both} ends $\ell = 0$ and $\ell = L_{\mathrm{const},\varepsilon}$ (i.e., $\ell_0 \in [3 r_{\mathrm{cyl}},\, L_{\mathrm{const},\varepsilon} - 3 r_{\mathrm{cyl}}]$), the uniformly sized shifted product collar $P_y := \Sigma^{(k)} \times (\ell_0 - \frac{5}{2} r_{\mathrm{cyl}},\, \ell_0 + \frac{5}{2} r_{\mathrm{cyl}}) \Subset \mathrm{int}(N_{\mathrm{const},\varepsilon})$ (strictly compactly contained inside the open constant-stretch zone $\ell \in (0, L_{\mathrm{const},\varepsilon})$ with margin at least $\frac{1}{2} r_{\mathrm{cyl}}$ from both ends, avoiding both $\partial U_{k,\varepsilon}$ and the transition zone $\rho \in (z_\varepsilon, \delta_\varepsilon]$) carries the metric $g_{\varepsilon, (\ell_0 + u)/\Theta_\varepsilon} \oplus du^2$ ($u \in (-\frac{5}{2} r_{\mathrm{cyl}}, \frac{5}{2} r_{\mathrm{cyl}})$). Since $g_{\varepsilon, \rho} = \tilde g_{\varepsilon - \delta_\varepsilon + \rho}$ with $\varepsilon - \delta_\varepsilon + \rho \in [\varepsilon/2, \varepsilon]$ and every $u$-derivative of order $m \ge 1$ carries a factor $\Theta_\varepsilon^{-m} \to 0$, $(P_y, h_{k,\varepsilon})$ converges in $C^\infty$ uniformly over all $\ell_0 \in [3 r_{\mathrm{cyl}},\, L_{\mathrm{const},\varepsilon} - 3 r_{\mathrm{cyl}}]$ to the exact product cylinder $(\Sigma^{(k)}, (\tilde g_k)|_{\Sigma^{(k)}}) \times (-\frac{5}{2} r_{\mathrm{cyl}}, \frac{5}{2} r_{\mathrm{cyl}})$ as $\varepsilon \to 0$ (cf.~\cite[Lemma~6(2)]{Son23}). In the limiting product cylinder, the injectivity radius at $(x, 0)$ is $\min(\mathrm{inj}(\Sigma^{(k)}, (\tilde g_k)|_{\Sigma^{(k)}}),\, \frac{5}{2} r_{\mathrm{cyl}}) = \frac{5}{2} r_{\mathrm{cyl}} > 2 r_{\mathrm{cyl}}$; consequently, for all sufficiently small $\varepsilon > 0$, every $y \in N_{\mathrm{const},\varepsilon}$ with $\ell(y) \in [3 r_{\mathrm{cyl}},\, L_{\mathrm{const},\varepsilon} - 3 r_{\mathrm{cyl}}]$ has geodesic ball $B_{h_{k,\varepsilon}}(y, 2 r_{\mathrm{cyl}}) \Subset P_y \Subset \mathrm{int}(N_{\mathrm{const},\varepsilon})$, uniform sectional curvature bounds on $B_{h_{k,\varepsilon}}(y, 2 r_{\mathrm{cyl}})$, and intrinsic injectivity radius $\mathrm{inj}_{h_{k,\varepsilon}}(y) \ge 2 r_{\mathrm{cyl}}$. By the standard interior monotonicity formula for stationary integral $7$-varifolds, there exists a constant $c_{\mathrm{cyl}} = c_{\mathrm{cyl}}(k) > 0$, independent of $\varepsilon$, such that every $y \in \mathrm{spt}\|V_{k,\varepsilon}\| \cap N_{\mathrm{const},\varepsilon}$ with $\ell(y) \in [3 r_{\mathrm{cyl}},\, L_{\mathrm{const},\varepsilon} - 3 r_{\mathrm{cyl}}]$ satisfies $\|V_{k,\varepsilon}\|_{h_{k,\varepsilon}}(B_{h_{k,\varepsilon}}(y, r_{\mathrm{cyl}})) \ge c_{\mathrm{cyl}}$. If a connected component $W$ of $\mathrm{spt}\|V_{k,\varepsilon}\|$ meets $\Sigma^{(k)}(\tau_k)$ and reaches a point in $N_{\mathrm{const},\varepsilon}$ at stretched distance $D > 6 r_{\mathrm{cyl}}$ from the inner constant-stretch edge $\ell = L_{\mathrm{const},\varepsilon}$ (so $\ell_{\min} := L_{\mathrm{const},\varepsilon} - D \ge 0$), then by connectedness $W$ meets every intermediate slice $\ell_j := L_{\mathrm{const},\varepsilon} - (2j + 1) r_{\mathrm{cyl}}$ for $1 \le j \le J := \lfloor D/(2 r_{\mathrm{cyl}})\rfloor - 2$ (where $2J + 1 \le D/r_{\mathrm{cyl}} - 3$ implies $\ell_J \ge \ell_{\min} + 3 r_{\mathrm{cyl}} \ge 3 r_{\mathrm{cyl}}$ and $\ell_1 = L_{\mathrm{const},\varepsilon} - 3 r_{\mathrm{cyl}}$, so every center lies in $[3 r_{\mathrm{cyl}},\, L_{\mathrm{const},\varepsilon} - 3 r_{\mathrm{cyl}}]$), producing $J$ pairwise disjoint geodesic balls of radius $r_{\mathrm{cyl}}$ strictly inside $N_{\mathrm{const},\varepsilon}$ and hence $\|V_{k,\varepsilon}\|_{h_{k,\varepsilon}}(U_{k,\varepsilon}) \ge J c_{\mathrm{cyl}}$. Since $\|V_{k,\varepsilon}\|_{h_{k,\varepsilon}}(U_{k,\varepsilon}) \le \omega_p(\mathcal{C}(U_k), h_k) + 1$, every component $W$ not contained in $\partial U_{k,\varepsilon}$ penetrates $N_{\mathrm{const},\varepsilon}$ to stretched distance at most
\[
D_0 = D_0(k, p) := 2 r_{\mathrm{cyl}}\!\left(\frac{\omega_p(\mathcal{C}(U_k), h_k) + 1}{c_{\mathrm{cyl}}} + 4\right),
\]
independent of $\varepsilon$. Fix $q \in \mathrm{int}(U_k) \setminus \Phi_k(\Sigma^{(k)} \times [0, \tilde\tau_k])$ and set $\tilde R := \operatorname{diam}_{\tilde g_k}(U_k) + D_0(k, p) + 2$. To compare intrinsic distances in $\widetilde{U}_{k,\varepsilon} = U_k \setminus \Phi_k(\Sigma^{(k)} \times [0, \varepsilon))$ (where $h_{k,\varepsilon} \equiv \tilde g_k$) with $\operatorname{diam}_{\tilde g_k}(U_k)$, note that the normal-coordinate retraction $R_\varepsilon : U_k \to \widetilde{U}_{k,\varepsilon}$ equal to $\mathrm{Id}$ on $\widetilde{U}_{k,\varepsilon}$ and mapping $\Phi_k(x, r) \mapsto \Phi_k(x, \varepsilon)$ for $r \in [0, \varepsilon]$ is $(1 + O_k(\varepsilon))$-Lipschitz with respect to $\tilde g_k$; pushing any $\tilde g_k$-minimizing path in $U_k$ from $q$ to $y \in \widetilde{U}_{k,\varepsilon}$ forward by $R_\varepsilon$ yields a path in $\widetilde{U}_{k,\varepsilon}$ of $h_{k,\varepsilon}$-length at most $(1 + O_k(\varepsilon))\operatorname{diam}_{\tilde g_k}(U_k) < \operatorname{diam}_{\tilde g_k}(U_k) + 1$ for all sufficiently small $\varepsilon > 0$. Combining this with radial segments of length $< D_0(k, p) + \int_{z_\varepsilon}^{\delta_\varepsilon}\vartheta_\varepsilon(\rho)\, d\rho < D_0(k, p) + 1$ across the collar shows that every point of $\mathrm{spt}\|V_{k,\varepsilon}\| \setminus \partial U_{k,\varepsilon}$ lies in $B_{h_{k,\varepsilon}}(q, \tilde R)$.
\item \emph{Boundary elimination:} Choose $\varepsilon_0(k, p) > 0$ so small that for all $\varepsilon \in (0, \varepsilon_0)$ the uniform monotonicity bound of~(2) holds, $(1 + O_k(\varepsilon))\operatorname{diam}_{\tilde g_k}(U_k) < \operatorname{diam}_{\tilde g_k}(U_k) + 1$, $\omega_p(U_{k,\varepsilon}, h_{k,\varepsilon}) \le \omega_p(\mathcal{C}(U_k), h_k) + 1$, $\int_{z_\varepsilon}^{\delta_\varepsilon} \vartheta_\varepsilon(\rho)\, d\rho < 1$, and $L_{\mathrm{const},\varepsilon} > \tilde R + D_0(k, p) + 6$ (exceeding both $D_0(k, p) + 4$ and $\tilde R$ plus the diameter margin). Combining (1) and (2), $\mathrm{spt}\|V_{k,\varepsilon}\| \subset B_{h_{k,\varepsilon}}(q, \tilde R) \cup \partial U_{k,\varepsilon}$, and $\mathrm{spt}\|V_{k,\varepsilon}\|$ is disjoint from $\{0 < \operatorname{dist}_{h_{k,\varepsilon}}(\cdot, \partial U_{k,\varepsilon}) < 2\}$. Applying Lemma~\ref{lem:bdry-elim} (since $H_{h_{k,\varepsilon}}^{\mathrm{out}}(\partial U_{k,\varepsilon}) > 0$ strictly everywhere by~\cite[Lemma~4(1)]{Son23}) yields $\mathrm{spt}\|V_{k,\varepsilon}\| \cap \partial U_{k,\varepsilon} = \emptyset$.
\end{enumerate}
Thus, for every $\varepsilon \in (0, \varepsilon_0)$, $V_{k,\varepsilon}$ is a closed $h_{k,\varepsilon}$-stationary integral $7$-varifold supported in $B_{h_{k,\varepsilon}}(q, \tilde R) \Subset \mathrm{int}(U_{k,\varepsilon})$, with optimal regularity, Property $(2p+1)_{\mathrm{stab}}$, Property $(2p+1)_{\mathrm{AM}}$ within $\mathcal{Z}_{7,\mathrm{rel}}^0(U_{k,\varepsilon}, \partial U_{k,\varepsilon}; \mathbb{Z}_2)$, and total mass $\omega_p(U_{k,\varepsilon}, h_{k,\varepsilon})$.

\emph{Step 2: $\varepsilon \to 0$ limit, Property $(2p+1)_{\mathrm{stab}}$ compactness, and exclusion of the cylindrical end.}
Pick a sequence $\varepsilon_m \downarrow 0$. Under the explicit geometric convergence charts of~\cite[Lemmas~6--7]{Son23} (identifying $U_{k,\varepsilon_m} \setminus \gamma_{k,\varepsilon_m}(\partial U_{k,\varepsilon_m} \times [0, \delta_{\varepsilon_m}])$ with $U_k \setminus \Phi_k(\Sigma^{(k)} \times [0, \varepsilon_m])$ via the identity, the constant-stretch neck with $\Sigma^{(k)} \times (0, L_{\mathrm{const},\varepsilon_m})$ via stretched arclength, and the folding seam collar via the $h_{k,\varepsilon_m}$-normal exponential chart $\theta_{\varepsilon_m} : \Sigma^{(k)} \times [-d_1, d_1] \to U_{k,\varepsilon_m}$ of~\cite[Lemma~7]{Son23} in which $\theta_{\varepsilon_m}^* h_{k,\varepsilon_m}$ is uniformly $C^1$-bounded and converges in $C^0$ to $h_k$), since $\omega_p(U_{k,\varepsilon_m}, h_{k,\varepsilon_m}) \to \omega_p(\mathcal{C}(U_k), h_k)$ and $\mathrm{spt}\|V_{k,\varepsilon_m}\| \subset B_{h_{k,\varepsilon_m}}(q, \tilde R)$, a subsequence converges in the varifold sense to a varifold $V_k$ in $(\mathcal{C}(U_k), h_k)$ with $\mathrm{spt}\|V_k\| \subset B_{h_k}(q, 2\tilde R)$ and $\|V_k\|_{h_k}(\mathcal{C}(U_k)) = \omega_p(\mathcal{C}(U_k), h_k)$.

On the open manifold $\Omega := \mathcal{C}(U_k) \setminus \Sigma^{(k)}$, for any precompact open subset $O \Subset \Omega$, all sufficiently large $m$ satisfy $\overline{O} \Subset \mathrm{int}(U_{k,\varepsilon_m})$ under the charts of~\cite[Lemma~6]{Son23} with $h_{k,\varepsilon_m} \to h_k$ in $C^\infty(\overline{O})$. By the first-exit transfer property of admissible tuples, any $h_{k,\varepsilon_m}$-admissible $5^{2p+1}$-tuple in $(O, h_{k,\varepsilon_m})$ has its compact margin contained in $O \Subset \mathrm{int}(U_{k,\varepsilon_m})$ and is therefore $h_{k,\varepsilon_m}$-admissible in $(\mathrm{int}(U_{k,\varepsilon_m}), h_{k,\varepsilon_m})$, so each $V_{k,\varepsilon_m} \llcorner O$ inherits Property $(2p+1)_{\mathrm{stab}}$ in $(O, h_{k,\varepsilon_m})$ alongside the uniform mass bound $\le \omega_p(\mathcal{C}(U_k), h_k) + 1$ and optimal interior regularity. Applying Lemma~\ref{lem:stab-compactness} on $(O, h_k)$ proves that $V_k \llcorner O$ is an $h_k$-stationary integral $7$-varifold of optimal regularity satisfying Property $(2p+1)_{\mathrm{stab}}$ in $(O, h_k)$. Conversely, every $h_k$-admissible $5^{2p+1}$-tuple in $(\Omega, h_k)$ has its entire compact margin $\overline{B_{4 r_1 + \eta}^{(\Omega, h_k)}(x)} \Subset \Omega$ contained in some precompact open $O \Subset \Omega$ (and hence is admissible in $(O, h_k)$ with margin $\eta/2$); therefore $V_k \llcorner \Omega$ is an $h_k$-stationary integral $7$-varifold of optimal regularity (no classical singularities and discrete singular set $\mathrm{Sing}(V_k) \cap \Omega$) satisfying Property $(2p+1)_{\mathrm{stab}}$ in $(\Omega, h_k)$.

We claim $\mathrm{spt}\|V_k\| \subset U_k$. Suppose to the contrary that $s_{\max} := \sup\{s > 0 : (x, s) \in \mathrm{spt}\|V_k\| \cap (\Sigma^{(k)} \times (0, \infty))\} > 0$. Since $\mathrm{spt}\|V_k\| \subset B_{h_k}(q, 2\tilde R)$ is compact, $s_{\max} \in (0, \infty)$ is attained at some $(x_0, s_{\max})$ on a component $C \times \{s_{\max}\}$ of $\Sigma^{(k)} \times \{s_{\max}\}$. Because $V_k \llcorner (\Sigma^{(k)} \times (0, \infty))$ is a stationary integral $7$-varifold lying in $\{s \le s_{\max}\}$ and $C \times \{s_{\max}\}$ is totally geodesic (hence minimal) in $(\Sigma^{(k)} \times (0, \infty), (\tilde g_k)|_{\Sigma^{(k)}} \oplus ds^2)$, White's strong maximum principle~\cite[Theorem~4(2)]{Whi10} decomposes $V_k \llcorner (\Sigma^{(k)} \times (0, \infty)) = W_1 + W_2$ with $\mathrm{spt}\|W_1\| = C \times \{s_{\max}\}$ and $\mathrm{spt}\|W_2\| \cap (C \times \{s_{\max}\}) = \emptyset$. Choosing $\delta \in (0, s_{\max}/2)$ so that $C \times [s_{\max} - 2\delta, s_{\max} + 2\delta]$ is disjoint from $\mathrm{spt}\|W_2\| \cup U_k$, smooth convergence $h_{k,\varepsilon_m} \to h_k$ and the uniform interior monotonicity formula imply Hausdorff convergence of $\mathrm{spt}\|V_{k,\varepsilon_m}\|$ to $C \times \{s_{\max}\}$ inside $C \times [s_{\max} - 2\delta, s_{\max} + 2\delta]$, producing a connected component of $\mathrm{spt}\|V_{k,\varepsilon_m}\|$ trapped inside $C \times [s_{\max} - \delta, s_{\max} + \delta]$ and disjoint from $\Sigma^{(k)}(\tau_k)$, contradicting Step~1(1). Thus $\mathrm{spt}\|V_k\| \subset U_k$.

\emph{Step 3: Stationarity and integrality of $V_k$ in a smooth collar extension $(\widetilde{U}_k^{\mathrm{ext}}, \hat g_k)$ across $\Sigma^{(k)}$.}
To avoid differentiating the Lipschitz cylindrical metric $h_k$ across the seam $\Sigma^{(k)}$, fix a smooth open collar extension $\widetilde{U}_k^{\mathrm{ext}} := U_k \cup \Phi_k^{\mathrm{ext}}(\Sigma^{(k)} \times (-d_1, 0])$ equipped with a smooth Riemannian metric $\hat g_k$ extending $\tilde g_k$ identically across $\Sigma^{(k)}$ (with $\Phi_k^{\mathrm{ext}}|_{\Sigma^{(k)} \times [0, d_1]} = \Phi_k$ the $\tilde g_k$-Fermi collar chart, so $\Sigma^{(k)}$ is a smooth $\hat g_k$-minimal hypersurface in $(\widetilde{U}_k^{\mathrm{ext}}, \hat g_k)$). Under the common smooth coordinate identification of $\Sigma^{(k)} \times [-d_1, d_1]$ given by the $h_{k,\varepsilon_m}$-normal exponential seam charts $\theta_{\varepsilon_m} : \Sigma^{(k)} \times [-d_1, d_1] \to U_{k,\varepsilon_m}$ of~\cite[Lemma~7]{Son23} (matching $\Phi_k^{\mathrm{ext}}$ on $\Sigma^{(k)} \times [0, d_1]$ in the limit $\varepsilon_m \to 0$, with $\theta_{\varepsilon_m}(\Sigma^{(k)} \times \{0\}) = \gamma_{k,\varepsilon_m}(\partial U_{k,\varepsilon_m} \times \{\delta_{\varepsilon_m}\})$), we verify directly that $V_k$ (supported in $U_k \subset \widetilde{U}_k^{\mathrm{ext}}$) is $\hat g_k$-stationary and $\hat g_k$-integral in $(\widetilde{U}_k^{\mathrm{ext}}, \hat g_k)$ (cf.~\cite[Section~2.4, Steps~3--4, equations~(9)--(18)]{Son23}, which use only $h_{k,\varepsilon_m}$-stationarity and uniform mass bounds of $V_{k,\varepsilon_m}$, never smoothness or bounded Morse index). Since $V_k$ is $\tilde g_k$-stationary in $\mathrm{int}(U_k)$ and supported in $U_k$, by a partition of unity it suffices to test $\delta_{\hat g_k} V_k(X) = 0$ for smooth vector fields $X \in C_c^\infty(\Phi_k^{\mathrm{ext}}(\Sigma^{(k)} \times (-d_1/2, d_1/2)))$, decomposed into slice-tangential part $X_\perp$ and normal part $X_\parallel = \varphi \partial_r$:
\begin{enumerate}
\item[(a)] \emph{Vanishing tilt of seam mass:} Let $\partial_s := \vartheta_\varepsilon^{-1} \partial_\rho$ be the $h_{k,\varepsilon}$-unit inward normal to the Fermi slices $\Sigma_s := \gamma_{k,\varepsilon}(\partial U_{k,\varepsilon} \times \{\rho\})$, parameterized by signed $h_{k,\varepsilon}$-arclength $s$ vanishing on $\rho = \delta_\varepsilon$ ($s < 0$ in the stretched collar $\rho < \delta_\varepsilon$, $s > 0$ inside $\widetilde{U}_{k,\varepsilon}$). By Step~1(2)--(3), for every $\varepsilon \in (0, \varepsilon_0)$ we have $\mathrm{spt}\|V_{k,\varepsilon}\| \subset \{s \ge -(D_0 + 1)\}$ (strictly away from $\partial U_{k,\varepsilon}$, where $s \le -(D_0 + 4)$). By~\cite[Lemma~4(3)]{Son23}, the $h_{k,\varepsilon}$-second fundamental forms of the slices satisfy $A_{h_{k,\varepsilon}}(\Sigma_s) = \vartheta_\varepsilon^{-1} A_{\tilde g_k}(\Sigma_s)$ with $\vartheta_\varepsilon \ge 1$, so $C_1 := 1 + \sup_{\varepsilon, s} \|A_{h_{k,\varepsilon}}(\Sigma_s)\|_{L^\infty} < \infty$ is uniform in $\varepsilon$, while $H_{h_{k,\varepsilon}}^{\mathrm{out}}(\Sigma_s) = \vartheta_\varepsilon^{-1} H_{\tilde g_k}^{\mathrm{out}}(\Sigma_s) \to 0$ uniformly on $-(D_0 + 1) \le s \le 2\hat r$ as $\hat r, \varepsilon \downarrow 0$ (since $\Sigma^{(k)}$ is $\tilde g_k$-minimal and $\Sigma_s \subset \Phi_k(\Sigma^{(k)} \times [\varepsilon/2, \varepsilon + 2\hat r])$). For any small $\hat r \in (0, \tilde\tau_k/4)$, fix a smooth non-decreasing cutoff $\beta : \mathbb{R} \to [0, 1]$ with $\beta \equiv 0$ on $(-\infty, \hat r]$ and $\beta \equiv 1$ on $[2\hat r, \infty)$, multiply by a smooth lower cutoff equal to $1$ on $\{s \ge -(D_0 + 3/2)\}$ (an open neighborhood of $\mathrm{spt}\|V_{k,\varepsilon}\| \subset \{s \ge -(D_0 + 1)\}$) and $0$ on $\{s \le -(D_0 + 2)\}$, and set $Y^\varepsilon := (1 - \beta(s)) e^{-C_1 s} \partial_s \in C_c^\infty(\mathrm{int}(U_{k,\varepsilon}); TU_{k,\varepsilon})$ on $\{s \ge -(D_0 + 3/2)\}$. At any $(x, S) \in G_7(U_{k,\varepsilon})$ with $s \in [-(D_0 + 1), 2\hat r]$, pick an $h_{k,\varepsilon}$-orthonormal basis $(e_1, \dots, e_7)$ of $S$ with $e_1, \dots, e_6 \perp \partial_s$ and write $e_7 = \cos\theta\, v_7 + \sin\theta\, \partial_s$ ($v_7 \in T\Sigma_s$ unit, $\sin\theta = h_{k,\varepsilon}(e_7, \partial_s)$). Since $\nabla_{\partial_s}^{h_{k,\varepsilon}} \partial_s = 0$, we compute
\begin{align*}
\operatorname{div}_S^{h_{k,\varepsilon}} Y^\varepsilon ={}& e^{-C_1 s}\Big[-\big(\beta'(s) + C_1(1 - \beta(s))\big)\sin^2\theta \\
&+ (1 - \beta(s))\big(H_{h_{k,\varepsilon}}^{\mathrm{out}}(\Sigma_s) - A_{h_{k,\varepsilon}}(\Sigma_s)(v_7, v_7)\sin^2\theta\big)\Big] \\
\le{}& e^{-C_1 s}(1 - \beta(s))\Big(-|h_{k,\varepsilon}(e_7, \partial_s)|^2 + H_{h_{k,\varepsilon}}^{\mathrm{out}}(\Sigma_s)\Big),
\end{align*}
using $\beta' \ge 0$ and $C_1 + A_{h_{k,\varepsilon}}(\Sigma_s)(v_7, v_7) \ge 1$. Integrating against $\delta_{h_{k,\varepsilon}} V_{k,\varepsilon}(Y^\varepsilon) = 0$ and using the uniform weight bounds $e^{-2 C_1 \hat r} \le e^{-C_1 s} \le e^{C_1(D_0 + 1)}$ on $\mathrm{spt}\|V_{k,\varepsilon}\| \cap \{s \le 2\hat r\}$ yields the explicit quantitative $L^2$-tilt estimate
\[
\int_{\{s \le \hat r\}} |h_{k,\varepsilon}(e_7, \partial_s)|^2\, dV_{k,\varepsilon} \le e^{C_1(D_0 + 1 + 2\hat r)}\,\big(\omega_p(\mathcal{C}(U_k), h_k) + 1\big)\,\sup_{-(D_0 + 1) \le s \le 2\hat r} H_{h_{k,\varepsilon}}^{\mathrm{out}}(\Sigma_s) \xrightarrow{\varepsilon, \hat r \downarrow 0} 0.
\]
In particular, $\int_{\gamma_{k,\varepsilon}(\partial U_{k,\varepsilon} \times [0, \delta_\varepsilon + \hat r])} |h_{k,\varepsilon}(e_7, \partial_s)|\, dV_{k,\varepsilon} \to 0$ as $\hat r, \varepsilon \downarrow 0$. Under the common coordinate identification $\theta_{\varepsilon_m}$ (whose $\partial_s$-direction converges to $\partial_r$ along $\Sigma^{(k)} \times \{0\}$), this forces $V_k \llcorner \{(x, S) : x \in \Sigma^{(k)},\; S \neq T_x \Sigma^{(k)}\} = 0$.
\item[(b)] \emph{Passage of tangential and normal first variations to $\hat g_k$:} Restricting $X = X_\perp + \varphi \partial_r$ to $U_k$ (where $\hat g_k \equiv \tilde g_k$), split $V_{k,\varepsilon_m} = V'_m + V''_m$ across shrinking neighborhoods $A_m := \gamma_{k,\varepsilon_m}(\partial U_{k,\varepsilon_m} \times [0, \delta_{\varepsilon_m} + \hat r_m])$ ($\hat r_m \downarrow 0$) with $V'_m \rightharpoonup V'_\infty$ (supported on $\{(x, T_x \Sigma^{(k)}) : x \in \Sigma^{(k)}\}$) and $V''_m \rightharpoonup V''_\infty$. On $U_{k,\varepsilon_m} \setminus A_m$, $h_{k,\varepsilon_m} \equiv \tilde g_k \equiv \hat g_k$ identically, so first variations of $V''_m$ pass directly to $V''_\infty$. On $A_m$, because $h_{k,\varepsilon_m}$ stretches $\tilde g_k$ solely in the $\partial_\rho$ direction, $h_{k,\varepsilon_m}(\nabla^{h_{k,\varepsilon_m}}_{e'} X_\perp, e') = \hat g_k(\nabla^{\hat g_k}_{e'} X_\perp, e')$ for slice-tangent vectors $e'$ while $\|\nabla^{h_{k,\varepsilon_m}} X_\perp\|_{h_{k,\varepsilon_m}}$ is uniformly bounded; combined with the vanishing tilt bound of~(a), this yields $\int \operatorname{div}^{h_{k,\varepsilon_m}} X_\perp\, dV'_m \to \int \operatorname{div}^{\hat g_k} X_\perp\, dV'_\infty$ and hence $\delta_{\hat g_k} V_k(X_\perp) = \lim \delta_{h_{k,\varepsilon_m}} V_{k,\varepsilon_m}(X_\perp) = 0$. For the normal part $X_\parallel = \varphi \partial_r$, rescaling $Z^\varepsilon := \varphi \partial_s = \vartheta_\varepsilon^{-1} \varphi \partial_\rho$ (agreeing with $X_\parallel$ on $U_{k,\varepsilon} \setminus A_m$ and having uniformly bounded $\|\nabla^{h_{k,\varepsilon}} Z^\varepsilon\|_{h_{k,\varepsilon}}$) gives $\operatorname{div}_S^{h_{k,\varepsilon}} Z^\varepsilon = \varphi H_{h_{k,\varepsilon}} + O(|h_{k,\varepsilon}(e_7, \partial_s)|)$ on $A_m$, whose integral against $V'_m$ vanishes by~(a) and $H_{h_{k,\varepsilon}} \to 0$; thus $0 = \delta_{h_{k,\varepsilon_m}} V_{k,\varepsilon_m}(Z^{\varepsilon_m})$ implies $\int \operatorname{div}^{\hat g_k} X_\parallel\, dV''_\infty = 0$. Meanwhile $\int \operatorname{div}^{\hat g_k} X_\parallel\, dV'_\infty = 0$ because $V'_\infty$ is supported on $\{(x, T_x \Sigma^{(k)}) : x \in \Sigma^{(k)}\}$ and $\Sigma^{(k)}$ is $\hat g_k$-minimal. Summing gives $\delta_{\hat g_k} V_k(X) = 0$ for every $X \in C_c^\infty(\widetilde{U}_k^{\mathrm{ext}}; T\widetilde{U}_k^{\mathrm{ext}})$.
\item[(c)] \emph{Changing-metric integrality with smooth target metric $\hat g_k$:} Recall Song's changing-metric integrality theorem~\cite[Proposition~3]{Son23} (proved in all dimensions via rescaled uniform $C^1$-metric monotonicity~\cite[Lemma~2]{Son23} and Allard's rectifiability/integrality theorem): on an open coordinate domain $\Omega \subset \mathbb{R}^{n+1}$, if smooth Riemannian metrics $\{g_m\}$ satisfy uniform two-sided ellipticity $C^{-1} g_{\mathrm{Euc}} \le g_m \le C g_{\mathrm{Euc}}$ and uniform first-derivative bounds $\|\partial g_m\|_{L^\infty(\Omega)} \le C$ (uniform $C^1$-bounds on $g_m$ and $g_m^{-1}$), $V_m$ are $g_m$-integral and $g_m$-stationary converging as varifolds to a varifold $V$ that is stationary for a smooth target metric $\hat g$ on $\Omega$, and $\lim_{m \to \infty} |g_m(x) - \hat g(x)| = 0$ for every $x \in \mathrm{spt}\|V\|$, then $V$ is integral. In local coordinate charts on $\Sigma^{(k)} \times (-d_1, d_1)$, set $g_m := \theta_{\varepsilon_m}^* h_{k,\varepsilon_m}$ and $\hat g := (\Phi_k^{\mathrm{ext}})^* \hat g_k$. By~\cite[Lemma~7(3)]{Son23}, $g_m$ converges in $C^0(\Sigma^{(k)} \times [-d_1, d_1])$ to the non-degenerate Lipschitz cylindrical metric $h_k$ (matching $\hat g = (\Phi_k)^* \tilde g_k$ uniformly on $\Sigma^{(k)} \times [0, d_1]$), which directly ensures uniform two-sided ellipticity $C^{-1} g_{\mathrm{Euc}} \le g_m \le C g_{\mathrm{Euc}}$ for all large $m$, while~\cite[Lemma~7(2)]{Son23} supplies the uniform derivative bound $\|\partial g_m\|_{L^\infty} \le C$. Each $(\theta_{\varepsilon_m}^{-1})_\# V_{k,\varepsilon_m}$ is $g_m$-integral and $g_m$-stationary; the limit $V_k$ is $\hat g$-stationary by~(b); and $\mathrm{spt}\|V_k\| \subset U_k$ lies inside $\Sigma^{(k)} \times [0, d_1]$ where $g_m \to \hat g$ uniformly in $C^0$ (convergence to $\hat g$ on the negative cylindrical side $\Sigma^{(k)} \times (-d_1, 0)$ is not required because $\mathrm{spt}\|V_k\|$ is disjoint from it). Hence~\cite[Proposition~3]{Son23} implies that $V_k$ is a $\hat g_k$-stationary integral $7$-varifold on $(\widetilde{U}_k^{\mathrm{ext}}, \hat g_k)$ (and in particular a $\tilde g_k$-stationary integral $7$-varifold on $(U_k, \tilde g_k)$).
\end{enumerate}

\emph{Step 4: Strict interior confinement $\mathrm{spt}\|V_k\| \Subset \mathrm{int}(U_k)$.}
Applying White's strong maximum principle~\cite[Theorem~4(2)]{Whi10} to the $\hat g_k$-stationary integral varifold $V_k$ (supported in $U_k$) against the smooth $\hat g_k$-minimal hypersurface $\Sigma^{(k)}$ in the smooth collar extension $(\widetilde{U}_k^{\mathrm{ext}}, \hat g_k)$ decomposes $V_k = W_\partial + W_{\mathrm{int}}$ with $\mathrm{spt}\|W_\partial\| \subset \Sigma^{(k)}$ and $\mathrm{spt}\|W_{\mathrm{int}}\| \cap \Sigma^{(k)} = \emptyset$. If $W_\partial \neq 0$, pick a component $C \subset \Sigma^{(k)}$ in $\mathrm{spt}\|W_\partial\|$ and $\rho \in (0, \tilde\tau_k)$ with $\mathrm{spt}\|W_{\mathrm{int}}\| \cap \Phi_k(C \times [0, \rho]) = \emptyset$. By the uniform monotonicity formula under $h_{k,\varepsilon_m} \to h_k$ in the $C^1$-bounded chart $\theta_{\varepsilon_m}$~\cite[Lemmas~2 and~7, Proposition~3]{Son23}, $\mathrm{spt}\|V_{k,\varepsilon_m}\|$ converges in the Hausdorff sense to $\mathrm{spt}\|V_k\|$ near $\Phi_k(C \times [0, \rho])$, yielding for large $m$ a connected component of $\mathrm{spt}\|V_{k,\varepsilon_m}\|$ trapped between $\partial U_{k,\varepsilon_m}$ and $\Phi_k(C \times \{\rho/2\})$ (disjoint from $\Sigma^{(k)}(\tau_k)$), again contradicting Step~1(1).

Hence $W_\partial = 0$ and $\mathrm{spt}\|V_k\| \Subset \mathrm{int}(U_k)$, establishing (1)--(4).
\end{proof}

\begin{lemma}[Continuity of distance to the forced MCF sets]\label{lem:dist-cont}
Fix $k \ge 1$ and any nonempty compact subset $K \Subset \mathrm{int}(U_k)$ disjoint from $\overline{E_{c_0}} = \overline{\Omega_0^{(c_k)}}$. Define $d(t) := \operatorname{dist}_g(\overline{\Omega_t^{(c_k)}}, K)$ for $t \ge 0$. Then:
\begin{enumerate}
\item For every $t \ge 0$, $\bigcap_{\delta > 0} \Omega_{t+\delta}^{(c_k)} = \overline{\Omega_t^{(c_k)}}$, and for every $t > 0$, $\overline{\Omega_t^{(c_k)}} = \overline{\bigcup_{0 \le s < t} \Omega_s^{(c_k)}}$.
\item The function $t \mapsto d(t)$ is continuous and non-increasing on $[0, \infty)$, with $d(0) > 0$ and $d(T) = 0$ for some $T \in (0, \infty)$. In particular, there exists a unique first contact time $t_* \in (0, T]$ such that
\begin{equation}\label{eq:first-contact}
d(t) > 0 \quad \forall\, t \in [0, t_*), \qquad \text{and} \qquad \lim_{t \uparrow t_*} d(t) = d(t_*) = 0.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Both identities follow directly from Lemma~\ref{lem:forced-mcf}(1) on the closed ambient manifold $(\widehat{M}^8, \hat g)$ (which contains $\overline{\Omega_\infty^{(c_k)}} \Subset \mathrm{int}(\widehat{U})$ with $\hat g \equiv g$ on $\widehat{U}$): for every $t \ge 0$, $\bigcap_{\delta > 0} \Omega_{t+\delta}^{(c_k)} = \{u_{c_k}(\cdot, t) \ge 0\} = \overline{\Omega_t^{(c_k)}}$, and for every $t > 0$, $\Omega_t^{(c_k)} = \bigcup_{0 \le s < t} \Omega_s^{(c_k)}$, whence taking closures yields $\overline{\Omega_t^{(c_k)}} = \overline{\bigcup_{0 \le s < t} \Omega_s^{(c_k)}}$.

(2) Monotonicity of $d(t)$ is immediate from $\Omega_{t_1}^{(c_k)} \subset \Omega_{t_2}^{(c_k)}$. Right-continuity of $d$ follows from $\bigcap_{\delta > 0} \overline{\Omega_{t+\delta}^{(c_k)}} = \overline{\Omega_t^{(c_k)}}$ (compactness), and left-continuity follows from $\overline{\Omega_t^{(c_k)}} = \overline{\bigcup_{s < t} \Omega_s^{(c_k)}}$. Since $K \Subset \mathrm{int}(U_k) = \bigcup_{t \ge 0} \Omega_t^{(c_k)}$ is compact and disjoint from $\overline{\Omega_0^{(c_k)}}$, we have $d(0) > 0$ and $K \subset \Omega_T^{(c_k)}$ (so $d(T) = 0$) for some finite $T > 0$. Taking $t_* := \inf\{t \ge 0 : d(t) = 0\}$ gives~\eqref{eq:first-contact}.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:avoidance}]
Fix $k \ge 1$ and a component $V' := V_{k,a}$ with compact connected support $K := K_{k,a} \Subset \mathrm{int}(U_k)$. Suppose for contradiction that $K \cap \overline{E_{c_0}} = \emptyset$. By Lemma~\ref{lem:dist-cont}, $d(t) := \operatorname{dist}_g(\overline{\Omega_t^{(c_k)}}, K)$ is continuous, non-increasing, positive on $[0, t_*)$, and has unique first zero $t_* \in (0, \infty)$ (with $d(t) = 0$ for all $t \ge t_*$).

\emph{Step 1: Barrier contact time $\bar t \in (t_0, t_*)$.}
Let $r_{\mathrm{inj}}(\widehat{U}, \widetilde{U}, g) > 0$ denote the uniform ambient injectivity radius of $(\widetilde{U}, g)$ over a fixed compact smooth neighborhood of $\widehat{U}$ in $\widetilde{U}$, and recall $\eta_k := \eta_k(V_k) > 0$ from~\eqref{eq:etak}. Pick $t_0 \in [0, t_*)$ sufficiently close to $t_*$ that
\begin{equation}\label{eq:d0-choice}
0 < d_0 := d(t_0) < \min\!\left(\frac{\eta_k}{8(\Lambda_0 + 1)},\; \frac{1}{4} r_{\mathrm{inj}}(\widehat{U}, \widetilde{U}, g),\; \frac{1}{4}\operatorname{dist}_g(K, \Sigma^{(k)})\right).
\end{equation}
Set $\delta := \frac{d_0}{4}$ and $\varepsilon := \min\!\big(\frac{\eta_k}{4},\; \frac{d_0}{4(t_* - t_0)}\big) > 0$. The continuous function $t \mapsto d(t) - (d_0 - \delta - \varepsilon(t - t_0))$ is positive at $t = t_0$ ($= +\delta$) and negative at $t = t_*$ ($\le -\frac{d_0}{2}$). Hence
\[
\bar t := \min\!\left\{t \in [t_0, t_*] : d(t) = d_0 - \delta - \varepsilon(t - t_0)\right\} \in (t_0, t_*)
\]
satisfies $0 < d(\bar t) < d_0$ and
\begin{equation}\label{eq:dt-lower}
d(t) \ge d(\bar t) + \varepsilon(\bar t - t) \qquad \forall\, t \in [t_0, \bar t].
\end{equation}
Choose a minimizing pair $(\bar p, \bar q) \in \partial \Omega_{\bar t}^{(c_k)} \times K$ with $\operatorname{dist}_g(\bar p, \bar q) = d(\bar t)$, and let $\gamma : [0, d(\bar t)] \to \widetilde{U}$ be the unique unit-speed $g$-minimizing geodesic from $\bar q = \gamma(0)$ to $\bar p = \gamma(d(\bar t))$.

\emph{Step 2: Smooth local sheet $\Sigma_{\mathrm{loc}} \subset K$ through $\bar q$.}
The open $g$-geodesic ball $B_{d(\bar t)}^g(\bar p)$ is disjoint from $K$, and its smooth boundary sphere $S := \partial B_{d(\bar t)}^g(\bar p)$ touches $K$ at $\bar q$ from one side. Because $V'$ is $\tilde g_k$-stationary in $\mathrm{int}(U_k)$ with $\dim_{\mathcal{H}}(\mathrm{Sing}(V')) \le 0$ and satisfies Property $(2p+1)_{\mathrm{stab}}$ (Theorem~\ref{thm:confined-minmax}), there exists $r_0 > 0$ with $5 r_0 < \mathrm{inj}_{(\mathrm{int}(U_k), \tilde g_k)}(\bar q)$ and $\overline{B_{5 r_0}^{\tilde g_k}(\bar q)} \Subset \mathrm{int}(U_k)$ such that $V'$ is smooth on $B_{r_0}(\bar q) \setminus \{\bar q\}$ and $V'$ is $\tilde g_k$-stable on $B_{r_0}(\bar q) \setminus \{\bar q\}$ (otherwise one could inductively construct $5^{2p+1}$ concentric annuli $A_{\tilde g_k}(\bar q, s_j, r_j) \Subset B_{r_0}(\bar q) \setminus \{\bar q\}$ with $0 < s_j < r_j < r_0$, $s_j > 40 r_{j+1}$, and compact margin $\eta = r_0$, hence admissible in $(\mathrm{int}(U_k), \tilde g_k)$, on each of which $V'$ is unstable, contradicting Property $(2p+1)_{\mathrm{stab}}$). Since a single point $\{\bar q\}$ has zero $W^{1,2}$-capacity in dimension~$7$, $V'$ is $\tilde g_k$-stable on $\mathrm{Reg}(V') \cap B_{r_0}(\bar q)$. Blowing up $(U_k, \tilde g_k, V', S)$ at $\bar q$ (since $\tilde g_k(\bar q) = \phi_k(\bar q)^2 g(\bar q)$ is a constant multiple of $g(\bar q)$, $S$ blows up to a hyperplane $\partial H_+ \subset \mathbb{R}^8$), every tangent cone $C \in \mathrm{VarTan}(V', \bar q)$ is a stationary integral $7$-varifold cone in $\mathbb{R}^8$ supported in the closed half-space $H_+$ bounded by $\partial H_+$, with $0 \in \mathrm{spt}\|C\| \cap \partial H_+$. By White's strong maximum principle~\cite[Theorem~4(2)]{Whi10} (see also Solomon--White~\cite{SW89}), $C = m|\partial H_+| + C'$ for some $m \in \mathbb{Z}_{\ge 1}$ and a stationary integral $7$-varifold $C'$ with $\mathrm{spt}\|C'\| \cap \partial H_+ = \emptyset$; since $C'$ is a cone not containing $0$, $C' = 0$, so $C = m|\partial H_+|$.

Since $V' \llcorner B_{r_0}(\bar q)$ is $\tilde g_k$-stationary, $\tilde g_k$-stable on $\mathrm{Reg}(V') \cap B_{r_0}(\bar q)$, has $\mathcal{H}^6(\mathrm{Sing}(V')) = 0$, and has a multiplicity-$m$ hyperplane tangent cone $m|\partial H_+|$ at $\bar q$, the Sheeting Theorem of Schoen--Simon~\cite[Theorem~1]{SS81} and Wickramasekera~\cite[Theorem~3.3]{Wic14} implies that in a small neighborhood $B_\rho(\bar q)$ of $\bar q$, $V' = \sum_{j=1}^m |\mathrm{graph}\, u_j|$ for smooth ordered $\tilde g_k$-minimal graphs $u_1 \le u_2 \le \dots \le u_m$ over $\partial H_+$.

Let $\Sigma_{\mathrm{loc}} := \mathrm{graph}(u_1) \subset K \cap B_\rho(\bar q)$ be the lowest sheet (touching $S$ at $\bar q$). Then $\Sigma_{\mathrm{loc}}$ is a smooth embedded $\tilde g_k$-minimal hypersurface passing through $\bar q$, meeting $\gamma$ orthogonally at $\bar q$ with unit normal $\nu(\bar q) := \gamma'(0)$ pointing toward $\bar p$. By Lemma~\ref{lem:g-first-var}, its classical $g$-mean curvature at $\bar q$ satisfies
\begin{equation}\label{eq:H-loc}
|\vec{H}_g(\Sigma_{\mathrm{loc}})(\bar q)|_g \le c_k - \eta_k.
\end{equation}

\emph{Step 3: Focal-point removal and Riccati estimate along $\gamma$.}
Set $\mu := \frac{\eta_k}{100} > 0$ and bend $\Sigma_{\mathrm{loc}}$ slightly away from $\bar p$:
\[
\tilde\Sigma := \left\{\exp_x^g\!\left(-\mu\, d_{\Sigma_{\mathrm{loc}}}(x, \bar q)^2\, \nu(x)\right) : x \in \Sigma_{\mathrm{loc}} \cap B_{\rho'}(\bar q)\right\}
\]
for $\rho' \in (0, \rho/2)$ sufficiently small. Then:
\begin{enumerate}
\item $\tilde\Sigma$ is a smooth embedded hypersurface touching $\Sigma_{\mathrm{loc}}$ at $\bar q$ and lying strictly on the non-$\bar p$ side of $\Sigma_{\mathrm{loc}}$ away from $\bar q$. Because $x \mapsto \operatorname{dist}_g(\bar p, x)$ on $\Sigma_{\mathrm{loc}}$ attains a local minimum at $\bar q$ (second variation $\ge 0$), bending $\Sigma_{\mathrm{loc}}$ away from $\bar p$ by $-\mu d_{\Sigma_{\mathrm{loc}}}^2 \nu$ makes the second variation of $\operatorname{dist}_g(\bar p, \cdot)|_{\tilde\Sigma}$ strictly positive at $\bar q$. By the Morse index theorem along $\gamma$, $\tilde\Sigma$ has no focal points on the closed geodesic segment $\gamma([0, d(\bar t)])$. Therefore, shrinking $\rho' > 0$ if needed, the \emph{signed} $g$-distance function $\phi$ to $\tilde\Sigma$ (oriented positively on the $\bar p$-side of $\tilde\Sigma$) is $C^\infty$-smooth on an open neighborhood $W_\gamma$ of the entire closed segment $\gamma([0, d(\bar t)])$ (containing a small ball $B_{\sigma'}(\bar p)$ around $\bar p$), with $|\nabla_g \phi|_g \equiv 1$, $\nabla_g \phi(\gamma(s)) = \gamma'(s)$, and unique nearest-point projection from every $y \in B_{\sigma'}(\bar p)$ to an interior point of the smooth patch $\tilde\Sigma$ (away from $\partial\tilde\Sigma$).
\item For every $y \in \overline{\Omega_t^{(c_k)}} \cap B_{\sigma'}(\bar p)$ and $t \in [\bar t - \sigma', \bar t]$, the unique $g$-minimizing geodesic from $y$ to $\tilde\Sigma$ lies in $W_\gamma$ and must cross $\Sigma_{\mathrm{loc}} \subset K$ before reaching $\tilde\Sigma$, so
\begin{equation}\label{eq:phi-bound}
\phi(y) = \operatorname{dist}_g(y, \tilde\Sigma) \ge \operatorname{dist}_g(y, \Sigma_{\mathrm{loc}}) \ge \operatorname{dist}_g(y, K) \ge d(t) \ge d(\bar t) + \varepsilon(\bar t - t),
\end{equation}
with equality $\phi(\bar p) = d(\bar t)$ at $(\bar p, \bar t)$.
\item At $\bar q = \gamma(0)$, since $\tilde\Sigma$ bends away from $\nu(\bar q) = \gamma'(0)$ by $-\mu d^2$, we have $\vec{H}_g(\tilde\Sigma)(\bar q) = \vec{H}_g(\Sigma_{\mathrm{loc}})(\bar q) - 14\mu\,\nu(\bar q)$, so by~\eqref{eq:H-loc} and $\mu = \frac{\eta_k}{100}$:
\[
\Delta_g \phi(\bar q) = \operatorname{div}_{\tilde\Sigma, g}(\nu(\bar q)) = -\langle \vec{H}_g(\tilde\Sigma)(\bar q), \nu(\bar q) \rangle_g \le (c_k - \eta_k) + 14\mu < c_k - \frac{3}{4}\eta_k.
\]
\item Along $\gamma(s)$ ($s \in [0, d(\bar t)]$), the distance function $\phi$ satisfies the Riccati equation (with Hilbert--Schmidt norm $|\nabla_g^2 \phi|_g^2 = \operatorname{tr}((\nabla_g^2 \phi)^2)$)
\[
\frac{d}{ds}\Delta_g \phi(\gamma(s)) = -|\nabla_g^2 \phi(\gamma(s))|_g^2 - \mathrm{Ric}_g(\gamma'(s), \gamma'(s)) \le +\Lambda_0.
\]
Integrating from $s = 0$ to $s = d(\bar t) < \frac{\eta_k}{8(\Lambda_0 + 1)}$ (by~\eqref{eq:d0-choice}) gives
\begin{equation}\label{eq:lap-phi}
\Delta_g \phi(\bar p) \le \Delta_g \phi(\bar q) + \Lambda_0 d(\bar t) \le \left(c_k - \frac{3}{4}\eta_k\right) + \frac{\eta_k}{8} < c_k - \frac{1}{2}\eta_k.
\end{equation}
\end{enumerate}

\emph{Step 4: Viscosity subsolution contradiction at $(\bar p, \bar t)$.}
Define the smooth test function
\[
\Psi(y, t) := \phi(y) - d(\bar t) - \varepsilon(\bar t - t), \qquad \Phi(y, t) := 1 + \Psi(y, t)
\]
on a small parabolic cylinder $Q := \overline{B_r(\bar p)} \times [\bar t - r, \bar t] \subset \big((B_{\sigma'}(\bar p) \cap \mathrm{int}(U_k)) \setminus \overline{E_{c_0}}\big) \times [t_0, \bar t]$ (with $t_0 > 0$ or $\bar t - r > 0$, possible since $\bar p \notin \overline{E_{c_0}}$ and $\bar t > 0$) chosen small enough that $|\Psi| < 1$ on $Q$.

Since the level-set PDE~\eqref{eq:level-set} is geometric (invariant under composition with non-decreasing maps~\cite[Theorem~5.6]{CGG91}, \cite[Theorem~2.8]{ES91}, \cite[Theorem~4.2.1]{Gig06}), taking the arrival-time viscosity solution $\tilde u_{c_k}(x, t) = t - T_{c_k}(x)$ on $(\mathrm{int}(U_k) \setminus \overline{E_{c_0}}) \times (0, \infty)$ (Lemma~\ref{lem:forced-mcf}(1) and Lemma~\ref{lem:dist-cont}(1), so $\overline{\Omega_t^{(c_k)}} \cap B_r(\bar p) = \{\tilde u_{c_k}(\cdot, t) \ge 0\} \cap B_r(\bar p)$ with no fattening), the upper semicontinuous indicator function $v := \mathbf{1}_{\{\tilde u_{c_k} \ge 0\}} = \mathbf{1}_{\overline{\Omega_t^{(c_k)}}}$ is a viscosity subsolution of~\eqref{eq:level-set} on $Q$. By~\eqref{eq:phi-bound}:
\begin{itemize}
\item whenever $(y, t) \in Q$ satisfies $y \in \overline{\Omega_t^{(c_k)}}$, we have $\Psi(y, t) \ge 0$, so $\Phi(y, t) \ge 1 = v(y, t)$;
\item whenever $(y, t) \in Q$ satisfies $y \notin \overline{\Omega_t^{(c_k)}}$, we have $\Psi(y, t) > -1$, so $\Phi(y, t) > 0 = v(y, t)$;
\item at $(\bar p, \bar t)$, $\Phi(\bar p, \bar t) = 1 = v(\bar p, \bar t)$.
\end{itemize}
Thus $v - \Phi$ attains a local maximum at $(\bar p, \bar t)$ on the backward parabolic cylinder $Q = \overline{B_r(\bar p)} \times [\bar t - r, \bar t]$. Recall that for degenerate parabolic equations, testing viscosity subsolutions against local maxima on backward parabolic neighborhoods $B_r(\bar p) \times (\bar t - r, \bar t]$ is equivalent to the two-sided definition~\cite[Proposition~2.2.3]{Gig06}, \cite{CGG91}. Because $|\nabla_g \Phi(\bar p, \bar t)|_g = |\nabla_g \phi(\bar p)|_g = 1 \neq 0$, the viscosity subsolution inequality for~\eqref{eq:level-set} at $(\bar p, \bar t)$ gives
\[
\partial_t \Phi(\bar p, \bar t) \le |\nabla_g \Phi(\bar p, \bar t)|_g \left(\operatorname{div}_g\!\left(\frac{\nabla_g \Phi}{|\nabla_g \Phi|_g}\right)(\bar p, \bar t) - c_k\right) = \Delta_g \phi(\bar p) - c_k.
\]
Evaluating both sides using $\partial_t \Phi(\bar p, \bar t) = +\varepsilon > 0$ and~\eqref{eq:lap-phi} yields
\[
0 < +\varepsilon \le \Delta_g \phi(\bar p) - c_k < -\frac{1}{2}\eta_k < 0,
\]
a contradiction. Therefore $K_{k,a} \cap \overline{E_{c_0}} \neq \emptyset$ for every $k \ge 1$ and $a = 1, \dots, N_k$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:exhaust-limit}]
We drop the superscript $(p)$ during this proof.

\emph{Step 1: Uniform mass bounds, Allard compactness, and $g$-stationarity.}
As proved independently in Lemma~\ref{lem:Amax-bounds} and Proposition~\ref{prop:unif-weyl} (Section~\ref{sec:contradiction}) (using only the fixed ambient geometry of $(M^8, g, \widehat{U})$, the starting barrier $E_{c_0}$, inward $\mathcal{F}_{c_k}$-minimality and~(E2) from Section~\ref{sec:mcf}, and $\tilde g_k \le g$), $\sup_{k \ge 1} \omega_p(\mathcal{C}(U_k), h_k) \le C(p) < \infty$. Since $\lambda_k \le \phi_k \le 1$ with $\lambda_k \to 1$, we have
\[
\omega_p(\mathcal{C}(U_k), h_k) = \|V_k\|_{\tilde g_k}(U_k) \le \|W_k\|_g(\widetilde{U}) \le \lambda_k^{-7} \|V_k\|_{\tilde g_k}(U_k) \le 2 C(p).
\]
By Lemma~\ref{lem:g-first-var} (equation~\eqref{eq:first-var-bound}), each $W_k$ is an integral $7$-varifold supported in the compact subset $\widehat{U} \Subset (\widetilde{U}, g)$ with globally bounded generalized $g$-mean curvature $|\vec{H}_g(W_k)|_g \le c_k \to 0$ and vanishing first variation:
\[
|\delta_g W_k(Y)| \le c_k\, \|Y\|_{L^\infty(\widetilde{U}, g)}\, \|W_k\|_g(\widetilde{U}) \xrightarrow{k\to\infty} 0 \qquad \forall\, Y \in C_c^\infty(\widetilde{U}; T\widetilde{U}).
\]
By Allard's compactness theorem for integral varifolds~\cite[Theorem~6.4]{All72} (see also~\cite[Theorem~42.7]{Sim83}), passing to a subsequence, $W_k \rightharpoonup V_\infty$ as varifolds in $(\widetilde{U}, g)$, where $V_\infty$ is a $g$-stationary integral $7$-varifold in $(\widetilde{U}, g)$ with $\mathrm{spt}\|V_\infty\| \subset \widehat{U}$ and
\[
\|V_\infty\|_g(\widehat{U}) = \lim_{k\to\infty} \|W_k\|_g(\widetilde{U}) = \lim_{k\to\infty} \|V_k\|_{\tilde g_k}(U_k) = \lim_{k\to\infty} \omega_p(\mathcal{C}(U_k), h_k).
\]

\emph{Step 2: Optimal regularity and Property $(2p+1)_{\mathrm{stab}}$ on $\mathrm{int}(\widehat{U})$.}
For every compact subset $K \Subset \mathrm{int}(\widehat{U})$, choose an open neighborhood $O_K$ with $K \Subset O_K \Subset \mathrm{int}(\widehat{U})$. By the monotonic exhaustion $U_k \subset \mathrm{int}(U_{k+1})$ in~(E1) and Proposition~\ref{prop:conformal}(1) ($\tau_k \le 1/k \to 0$), there exists $k_0(K)$ such that for all $k \ge k_0(K)$ we have $\overline{O_K} \Subset U_k \setminus \gamma_k(\Sigma^{(k)} \times [0, \tau_k))$, where $\tilde g_k \equiv \lambda_k^2 g$ is a constant homothety of $g$. By the first-exit transfer property of admissible tuples, any $g$-admissible $5^{2p+1}$-tuple $\{A_g(y, s_j, r_j)\}_{j=1}^{5^{2p+1}}$ in $(O_K, g)$ with compact margin $\overline{B_{4 r_1 + \eta'}^{(O_K, g)}(y)} \Subset O_K$ and $4 r_1 + \eta' < \mathrm{inj}_{(O_K, g)}(y)$ transfers identically (scaled by $\lambda_k$) to a $\tilde g_k$-admissible $5^{2p+1}$-tuple in $(\mathrm{int}(U_k), \tilde g_k)$: since $\tilde g_k \equiv \lambda_k^2 g$ on $O_K$, any curve in $\mathrm{int}(U_k)$ from $y$ that exits $O_K$ already has $\tilde g_k$-length $> \lambda_k(4 r_1 + \eta')$ before its first exit from $O_K$, yielding $B_{\lambda_k \rho}^{(\mathrm{int}(U_k), \tilde g_k)}(y) = B_\rho^{(O_K, g)}(y)$ for all $\rho \le 4 r_1 + \eta'$, $\lambda_k(4 r_1 + \eta') \le \mathrm{inj}_{(\mathrm{int}(U_k), \tilde g_k)}(y)$, and $\overline{B_{4\lambda_k r_1 + \lambda_k \eta'/2}^{(\mathrm{int}(U_k), \tilde g_k)}(y)} \Subset O_K \Subset \mathrm{int}(U_k)$. Thus on the open set $O_K$ (with constant metric $g$ for $k \ge k_0(K)$), each $W_k$ ($k \ge k_0(K)$) is literally a $g$-stationary integral $7$-varifold with uniform mass bound $\|W_k\|_g(O_K) \le 2 C(p)$, optimal interior regularity (no classical singularities and discrete singular set), and Property $(2p+1)_{\mathrm{stab}}$ in $(O_K, g)$. Applying Lemma~\ref{lem:stab-compactness} on $(O_K, g)$ proves that $V_\infty \llcorner O_K$ has optimal regularity (no classical singularities and discrete singular set) and satisfies Property $(2p+1)_{\mathrm{stab}}$ in $(O_K, g)$. Conversely, for every $x \in \mathrm{int}(\widehat{U})$ and every $g$-admissible $5^{2p+1}$-tuple $\{A_g(x, s_j, r_j)\}_{j=1}^{5^{2p+1}}$ in $(\mathrm{int}(\widehat{U}), g)$ with compact margin $\eta > 0$ ($4 r_1 + \eta < \mathrm{inj}_{(\mathrm{int}(\widehat{U}), g)}(x)$ and $K := \overline{B_{4 r_1 + \eta}^{(\mathrm{int}(\widehat{U}), g)}(x)} \Subset \mathrm{int}(\widehat{U})$), choosing $O_K \Subset \mathrm{int}(\widehat{U})$ to contain the entire compact margin $K$ ensures (by the same first-exit property, since $\exp_x^g$ maps $B_{4 r_1 + \eta}(0)$ diffeomorphically into $O_K$) that $4 r_1 + \eta/2 < \mathrm{inj}_{(O_K, g)}(x)$ and $\overline{B_{4 r_1 + \eta/2}^{(O_K, g)}(x)} \Subset O_K$, so the exact same tuple is $g$-admissible in $(O_K, g)$. Therefore $V_\infty \llcorner \mathrm{int}(\widehat{U})$ has optimal regularity (with discrete singular set in $\mathrm{int}(\widehat{U})$) and satisfies Property $(2p+1)_{\mathrm{stab}}$ (hence is locally stable everywhere) in $(\mathrm{int}(\widehat{U}), g)$.

\emph{Step 3: Uniform component bound, Hausdorff connectedness, and $\mathrm{spt}\|V_\infty\| \cap \partial \widehat{U} = \emptyset$.}
Because every component varifold $W_{k,a}$ in~\eqref{eq:comp-decomp} is an integral $7$-varifold supported in $\widehat{U} \Subset (\widetilde{U}, g)$ with globally bounded $g$-mean curvature $|\vec{H}_g(W_{k,a})|_g \le c_k \le 1$, Allard's monotonicity formula~\cite[Section~5.1]{All72}, \cite[Section~17.6]{Sim83} yields uniform constants $\alpha_0 > 0$ and $r_0 > 0$ (independent of $k$ and $a$) such that
\begin{equation}\label{eq:unif-dens}
\|W_{k,a}\|_g(B_r^g(x)) \ge \alpha_0 r^7 \qquad \forall\, x \in K_{k,a},\; \forall\, r \in (0, r_0].
\end{equation}
In particular, $\|W_{k,a}\|_g(\widetilde{U}) \ge \alpha_0 r_0^7$, so the number of connected components is uniformly bounded: $N_k \le \frac{2 C(p)}{\alpha_0 r_0^7} < \infty$. Passing to a further subsequence, $N_k \equiv N$ is constant, and for each $a \in \{1, \dots, N\}$, $W_{k,a} \rightharpoonup V_\infty^{(a)}$ in $(\widetilde{U}, g)$, where:
\begin{itemize}
\item $V_\infty = \sum_{a=1}^N V_\infty^{(a)}$, and each $V_\infty^{(a)}$ is a $g$-stationary integral $7$-varifold in $(\widetilde{U}, g)$ with $\mathrm{spt}\|V_\infty^{(a)}\| \subset \widehat{U}$;
\item by the uniform lower density bound~\eqref{eq:unif-dens}, the compact connected sets $K_{k,a} = \mathrm{spt}\|W_{k,a}\|$ converge in the Hausdorff topology to $\mathrm{spt}\|V_\infty^{(a)}\|$, so each $\mathrm{spt}\|V_\infty^{(a)}\|$ is compact and connected;
\item by Lemma~\ref{lem:avoidance} ($K_{k,a} \cap \overline{E_{c_0}} \neq \emptyset$ for all $k$) and compactness of $\overline{E_{c_0}}$,
\begin{equation}\label{eq:lim-hit-Ec0}
\mathrm{spt}\|V_\infty^{(a)}\| \cap \overline{E_{c_0}} \neq \emptyset \qquad \forall\, a = 1, \dots, N.
\end{equation}
\end{itemize}

We now prove $\mathrm{spt}\|V_\infty^{(a)}\| \cap \partial \widehat{U} = \emptyset$ for every $a = 1, \dots, N$. Fix $a$ and suppose for contradiction that $\mathrm{spt}\|V_\infty^{(a)}\| \cap S_j \neq \emptyset$ for some connected component $S_j$ of $\partial \widehat{U}$.
\begin{enumerate}
\item Both $|S_j|$ and $V_\infty^{(a)}$ are $g$-stationary integral $7$-varifolds in $(\widetilde{U}, g)$ and $\mathrm{spt}\|V_\infty^{(a)}\| \subset \widehat{U}$ lies on one side of $S_j$. If $\mathrm{spt}\|V_\infty^{(a)}\| \cap \mathrm{Reg}(S_j) = \emptyset$, then $\mathrm{spt}\|V_\infty^{(a)}\| \cap S_j \subset \mathrm{Sing}(S_j)$ is finite, so $\mathcal{H}^6(\mathrm{spt}\|V_\infty^{(a)}\| \cap \mathrm{spt}\||S_j|\|) = 0$; Wickramasekera's sharp strong maximum principle~\cite[Theorem~19.1(a)]{Wic14} (which requires no regularity hypothesis on $V_\infty^{(a)}$ or $|S_j|$; see also Ilmanen~\cite[Theorem~A]{Ilm96}, since $\mathcal{H}^5 = 0$) immediately forces $\mathrm{spt}\|V_\infty^{(a)}\| \cap S_j = \emptyset$, a contradiction. Therefore $\mathrm{spt}\|V_\infty^{(a)}\| \cap \mathrm{Reg}(S_j) \neq \emptyset$. By Solomon--White~\cite{SW89} / White's strong maximum principle~\cite[Theorem~4(1)]{Whi10} on the connected smooth hypersurface $\mathrm{Reg}(S_j)$, $\mathrm{Reg}(S_j) \subset \mathrm{spt}\|V_\infty^{(a)}\|$, and taking closures gives $S_j \subset \mathrm{spt}\|V_\infty^{(a)}\|$.
\item Because $V_\infty^{(a)}$ is an integral $7$-varifold and $S_j \subset \mathrm{spt}\|V_\infty^{(a)}\|$, at $\mathcal{H}^7_g$-a.e.\ $x \in \mathrm{Reg}(S_j)$ the approximate tangent plane of $V_\infty^{(a)}$ equals $T_x S_j$ and the density $\Theta^7(\|V_\infty^{(a)}\|_g, x)$ is a positive integer. Let $d := \operatorname{ess\,inf}_{x \in \mathrm{Reg}(S_j)} \Theta^7(\|V_\infty^{(a)}\|_g, x) \in \mathbb{Z}_{\ge 1}$. Since $\mathcal{H}^7_g(\mathrm{Sing}(S_j)) = 0$, we have $d\, |S_j| \le V_\infty^{(a)}$ as Radon measures on $G_7(\widetilde{U})$. Therefore $W' := V_\infty^{(a)} - d\, |S_j|$ is a $g$-stationary integral $7$-varifold in $(\widetilde{U}, g)$ supported in $\widehat{U}$.
\item By definition of $d$, the set $\{x \in \mathrm{Reg}(S_j) : \Theta^7(\|V_\infty^{(a)}\|_g, x) = d\}$ has positive $\mathcal{H}^7_g$-measure; picking any point $x_0$ in this set gives $\Theta^7(\|W'\|_g, x_0) = d - d = 0$, hence $x_0 \notin \mathrm{spt}\|W'\|$ (since $\Theta^7(\|W'\|_g, y) \ge 1$ for every $y \in \mathrm{spt}\|W'\|$).
\item Repeating Step~(1) for $(|S_j|, W')$: since $x_0 \in \mathrm{Reg}(S_j) \setminus \mathrm{spt}\|W'\|$, Solomon--White~\cite{SW89} / White~\cite[Theorem~4(1)]{Whi10} on connected $\mathrm{Reg}(S_j)$ forces $\mathrm{spt}\|W'\| \cap \mathrm{Reg}(S_j) = \emptyset$, so $\mathrm{spt}\|W'\| \cap S_j \subset \mathrm{Sing}(S_j)$ is finite ($\mathcal{H}^6 = 0$), and Wickramasekera~\cite[Theorem~19.1(a)]{Wic14} (or Ilmanen~\cite[Theorem~A]{Ilm96}, since $\mathcal{H}^5 = 0$) forces $\mathrm{spt}\|W'\| \cap S_j = \emptyset$.
\item Consequently, $\mathrm{spt}\|V_\infty^{(a)}\| = S_j \sqcup \mathrm{spt}\|W'\|$ is a disjoint union of two compact subsets, with $S_j \neq \emptyset$ and $\mathrm{spt}\|W'\| \supset \mathrm{spt}\|V_\infty^{(a)}\| \cap \overline{E_{c_0}} \neq \emptyset$ by~\eqref{eq:lim-hit-Ec0} (since $\overline{E_{c_0}} \Subset \mathrm{int}(\widehat{U})$ is disjoint from $S_j$). This contradicts the connectedness of $\mathrm{spt}\|V_\infty^{(a)}\|$.
\end{enumerate}
Hence $\mathrm{spt}\|V_\infty^{(a)}\| \cap \partial \widehat{U} = \emptyset$ for all $a = 1, \dots, N$, so $\mathrm{spt}\|V_\infty\| \Subset \mathrm{int}(\widehat{U})$. Combined with Step~2, this completes the proof.
\end{proof}

\section{Proofs of the Cylindrical $1$-Width, Uniform Weyl Law, and Even Multiplicity}\label{app:weyl}

This appendix completes the proofs of Lemma~\ref{lem:cyl-1width} from Section~\ref{sec:collar} and Propositions~\ref{prop:unif-weyl} and~\ref{prop:even-mult}(2) from Section~\ref{sec:contradiction}.

\begin{proof}[Proof of Lemma~\ref{lem:cyl-1width}]
The upper bound $\omega_1(C \times [0, R]) \le \mathcal{H}^n_{h_1}(C)$ is given by the explicit $1$-sweepout $\Phi_0 : S^1 = [0, R]/(0 \sim R) \to \mathcal{Z}_{n,\mathrm{rel}}^0(C \times [0, R], \partial(C \times [0, R]); \mathbb{Z}_2)$, $t \mapsto [\partial(C \times [0, t])]$, where the endpoints $t = 0$ and $t = R$ (both mapping to $0$) are identified to form $S^1$ and the Caccioppoli lift $t \mapsto C \times [0, t]$ connects $\emptyset$ to $C \times [0, R]$ so $\Phi_0^*(\bar\lambda) \neq 0 \in H^1(S^1; \mathbb{Z}_2)$. For the lower bound, let $c_{\mathrm{iso}} = c_{\mathrm{iso}}(C, h_1) > 0$ be the isoperimetric constant of $(C, h_1)$, so $\mathcal{H}^{n-1}_{h_1}(\partial^* A) \ge c_{\mathrm{iso}} \min(\mathcal{H}^n_{h_1}(A), \mathcal{H}^n_{h_1}(C \setminus A))^{(n-1)/n}$ for every Caccioppoli set $A \subset C$. Given any continuous $1$-sweepout $\Phi : X \to \mathcal{Z}_{n,\mathrm{rel}}^0(C \times [0, R], \partial(C \times [0, R]); \mathbb{Z}_2)$ with $\Phi^*(\bar\lambda) \neq 0$, there is a continuous loop $\gamma : S^1 \to X$ on which $(\Phi \circ \gamma)^*(\bar\lambda) \neq 0 \in H^1(S^1; \mathbb{Z}_2)$. Lifting $\Phi \circ \gamma$ along the quotient map $[0, 1] \to S^1 = [0, 1]/(0 \sim 1)$ to the connected double cover $\mathcal{C}(C \times [0, R])$ of Caccioppoli sets (whose deck transformation is complementation $E \mapsto (C \times [0, R]) \setminus E$,~\cite[Section~2.2]{LMN18}, \cite[Section~2.3]{Son23}) produces a flat-continuous path $s \mapsto E(s) \in \mathcal{C}(C \times [0, R])$ with $E(1) = (C \times [0, R]) \setminus E(0)$ and $[\partial E(s)] = \Phi(\gamma(s))$. Since $s \mapsto \operatorname{Vol}(E(s))$ is continuous with $\operatorname{Vol}(E(0)) + \operatorname{Vol}(E(1)) = R\,\mathcal{H}^n_{h_1}(C)$, the intermediate value theorem yields $s_0 \in [0, 1]$ such that $E := E(s_0)$ has $\operatorname{Vol}(E) = \frac{1}{2} R\,\mathcal{H}^n_{h_1}(C)$ and $T := \Phi(\gamma(s_0)) = [\partial E]$ satisfies $\mathbf{M}(T) \ge \mathcal{H}^n(\partial^* E \cap (C \times (0, R)))$.

Set $v(t) := \mathcal{H}^n_{h_1}(E \cap (C \times \{t\}))$ and $\varepsilon_R := R^{-1/2}$. Partition $[0, R]$ into $I_0 := \{t : v(t) \le \varepsilon_R\}$, $I_1 := \{t : v(t) \ge \mathcal{H}^n_{h_1}(C) - \varepsilon_R\}$, and $I_{\mathrm{mid}} := [0, R] \setminus (I_0 \cup I_1)$.
\begin{itemize}
\item If $|I_{\mathrm{mid}}| \ge \frac{R}{4}$, then by the coarea formula on $t \in I_{\mathrm{mid}}$,
\[
\mathcal{H}^n(\partial^* E \cap (C \times (0, R))) \ge \int_{I_{\mathrm{mid}}} \mathcal{H}^{n-1}_{h_1}(\partial^*_C E_t)\, dt \ge c_{\mathrm{iso}}\, \varepsilon_R^{\frac{n-1}{n}} \frac{R}{4} = \frac{c_{\mathrm{iso}}}{4} R^{\frac{n+1}{2n}} \ge \mathcal{H}^n_{h_1}(C)
\]
for all sufficiently large $R$.
\item If $|I_{\mathrm{mid}}| < \frac{R}{4}$, then since $\int_0^R v(t)\, dt = \frac{1}{2} R\,\mathcal{H}^n_{h_1}(C)$, for large $R$ (so $\varepsilon_R < \frac{1}{8}\mathcal{H}^n_{h_1}(C)$) both $I_0$ and $I_1$ have strictly positive $1$-dimensional Lebesgue measure (indeed, if $|I_0| = 0$ then $\int_0^R v \ge \frac{3}{4} R(\mathcal{H}^n_{h_1}(C) - \varepsilon_R) > \frac{1}{2} R \mathcal{H}^n_{h_1}(C)$, and if $|I_1| = 0$ then $\int_0^R v \le \frac{1}{4} R \mathcal{H}^n_{h_1}(C) + \frac{3}{4} R \varepsilon_R < \frac{1}{2} R \mathcal{H}^n_{h_1}(C)$). Pick generic slices $t_0 \in I_0$ and $t_1 \in I_1$ (at which $E_{t_0}, E_{t_1}$ are exact BV traces of $E$). Because the orthogonal projection $\pi : C \times [0, R] \to C$ is $1$-Lipschitz and for $\mathcal{H}^n_{h_1}$-a.e.\ $x \in E_{t_1} \setminus E_{t_0}$ the fiber $\{x\} \times [\min(t_0, t_1), \max(t_0, t_1)]$ intersects $\partial^* E$, we obtain
\[
\mathcal{H}^n(\partial^* E \cap (C \times (0, R))) \ge \mathcal{H}^n_{h_1}(E_{t_1} \setminus E_{t_0}) \ge \mathcal{H}^n_{h_1}(C) - 2\varepsilon_R = \mathcal{H}^n_{h_1}(C) - 2 R^{-1/2}.
\]
\end{itemize}
Taking the infimum over $\Phi \in \mathcal{P}_1(C \times [0, R])$ and letting $R \to \infty$ gives~\eqref{eq:cyl-1width}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:unif-weyl}]
We first establish the uniform upper bound in~(2) independent of $k$ (in particular showing $\omega_p(\mathcal{C}(U_k), h_k) < \infty$ for every $k, p \ge 1$). Fix $p \ge 1$. By the Gromov--Guth sublinear upper bound on the fixed closed smooth Riemannian $8$-manifold $(M^8, g)$~\cite[Theorem~5.1]{MN17}, \cite[Section~2.2]{LMN18}, there exists a constant $C_{\mathrm{GG}} = C_{\mathrm{GG}}(M^8, g) > 0$ (independent of $p$ and $k$) such that $\omega_p(M^8, g) \le C_{\mathrm{GG}}\, p^{1/8}$. Choose a flat-continuous $p$-sweepout $\Phi : X \to \mathcal{Z}_7^0(M^8; \mathbb{Z}_2)$ (on a finite cubical complex $X$, with no concentration of mass and $\Phi^*(\bar\lambda^p) \neq 0 \in H^p(X; \mathbb{Z}_2)$) satisfying
\[
\sup_{x \in X} \mathbf{M}_g(\Phi(x)) \le C_{\mathrm{GG}}\, p^{1/8} + 1.
\]
Restricting $\Phi$ to the $p$-skeleton $X^{(p)}$ preserves $\Phi^*(\bar\lambda^p) \neq 0$ (since $X^{(p)} \hookrightarrow X$ induces an injection $H^p(X; \mathbb{Z}_2) \hookrightarrow H^p(X^{(p)}; \mathbb{Z}_2)$ in cellular cohomology); passing to a connected component of $X^{(p)}$ on which $\Phi^*(\bar\lambda^p) \neq 0$, we may assume that $X$ is a connected finite cubical complex of dimension at most $p$. Pull back Almgren's universal double cover $\partial : \mathcal{C}(M^8) \to \mathcal{Z}_7^0(M^8; \mathbb{Z}_2)$ along $\Phi$ to obtain a free $\mathbb{Z}_2$-cubical double cover $\pi_{\widetilde{X}} : \widetilde{X} \to X$ (with deck involution $\sigma : \widetilde{X} \to \widetilde{X}$ and $\dim \widetilde{X} \le p$) and an $L^1$-continuous $\mathbb{Z}_2$-equivariant lift $\widetilde{\Omega}_{\mathrm{amb}} : \widetilde{X} \to \mathcal{C}(M^8)$ satisfying $\partial \widetilde{\Omega}_{\mathrm{amb}}(\tilde x) = \Phi(\pi_{\widetilde{X}}(\tilde x))$ and $\widetilde{\Omega}_{\mathrm{amb}}(\sigma(\tilde x)) = M^8 \setminus \widetilde{\Omega}_{\mathrm{amb}}(\tilde x)$ for all $\tilde x \in \widetilde{X}$. Because $\widetilde{X}$ is a free $\mathbb{Z}_2$-CW complex of dimension at most $p$ and $\pi_{j-1}(S^p) = 0$ for every $1 \le j \le p$, inductive cellular extension over the $0, 1, \dots, p$-skeleta of $\widetilde{X}$ yields a continuous $\mathbb{Z}_2$-equivariant classifying map $f : \widetilde{X} \to S^p$ satisfying $f(\sigma(\tilde x)) = -f(\tilde x)$ for all $\tilde x \in \widetilde{X}$.

Now fix $k \ge 1$ and $L > 0$, and write $\mathcal{C}_L(U_k) := U_k \cup (\Sigma^{(k)} \times [0, L])$ equipped with the metric $h_k$. Because $U_k$ (Theorem~\ref{thm:mcf-exhaustion}) and hence $\mathcal{C}_L(U_k)$ are connected, $\mathcal{C}(\mathcal{C}_L(U_k)) \to \mathcal{Z}_{7,\mathrm{rel}}^0(\mathcal{C}_L(U_k), \partial \mathcal{C}_L(U_k); \mathbb{Z}_2)$ is a genuine $2$-to-$1$ universal double cover. Because $U_k \Subset \mathrm{int}(\widehat{U})$, the canonical projection $\pi : \mathrm{int}(\widehat{U}) \hookrightarrow M^8$ (Lemma~\ref{lem:collar-ext}(3)) embeds $U_k$ isometrically as a compact smooth $8$-dimensional submanifold of $(M^8, g)$ with smooth boundary $\Sigma^{(k)} = \partial U_k$. Restricting $\widetilde{\Omega}_{\mathrm{amb}}$ directly to $U_k$ gives an $L^1$-continuous $\mathbb{Z}_2$-equivariant family $\widetilde{\Omega}_k^{\mathrm{core}}(\tilde x) := \widetilde{\Omega}_{\mathrm{amb}}(\tilde x) \cap U_k \in \mathcal{C}(U_k)$ ($\widetilde{\Omega}_k^{\mathrm{core}}(\sigma(\tilde x)) = U_k \setminus \widetilde{\Omega}_k^{\mathrm{core}}(\tilde x)$). Since $\tilde g_k = \phi_k^2 g$ satisfies $0 < \lambda_k \le \phi_k \le 1$ everywhere on $U_k$, we have $\tilde g_k \le g$ pointwise on $U_k$, so
\[
\mathbf{M}_{\tilde g_k}\big(\partial \widetilde{\Omega}_k^{\mathrm{core}}(\tilde x) \llcorner \mathrm{int}(U_k)\big) \le \mathbf{M}_g\big(\partial \widetilde{\Omega}_{\mathrm{amb}}(\tilde x) \llcorner \mathrm{int}(U_k)\big) \le \mathbf{M}_g\big(\Phi(\pi_{\widetilde{X}}(\tilde x))\big) \le C_{\mathrm{GG}}\, p^{1/8} + 1 \qquad \forall\, \tilde x \in \widetilde{X}.
\]

To sweep out the cylindrical collar $\Sigma^{(k)} \times [0, L]$ even when $\Sigma^{(k)} = C_1 \sqcup \dots \sqcup C_m$ is disconnected without multiplying by $m$, assign the $m$ components pairwise disjoint scalar height intervals by setting $h(x, s) := (\ell - 1)(L + 1) + s$ for $(x, s) \in C_\ell \times [0, L]$ ($\ell = 1, \dots, m$), and define for $a = (a_0, \dots, a_p) \in S^p$ and $P_a(s) := \sum_{j=0}^p a_j s^j$ the $L^1$-continuous equivariant Caccioppoli family
\[
\Omega_k^{\mathrm{cyl}}(a) := \big\{y \in \Sigma^{(k)} \times [0, L] : P_a(h(y)) < 0\big\} \in \mathcal{C}\big(\Sigma^{(k)} \times [0, L]\big)
\]
(satisfying $\Omega_k^{\mathrm{cyl}}(-a) = (\Sigma^{(k)} \times [0, L]) \setminus \Omega_k^{\mathrm{cyl}}(a)$ modulo null sets). Because $P_a$ has at most $p$ real roots and the intervals $[(\ell - 1)(L + 1), (\ell - 1)(L + 1) + L]$ are pairwise disjoint, the reduced boundary $\partial^* \Omega_k^{\mathrm{cyl}}(a) \cap (\Sigma^{(k)} \times (0, L))$ in the open cylinder consists only of cross-sectional slices $C_\ell \times \{s_r\}$ at odd-multiplicity roots inside $(0, L)$ (even-multiplicity roots do not change the sign of $P_a$ and contribute zero perimeter, while the truncation faces $\Sigma^{(k)} \times \{0, L\}$ lie in the seam and relative boundary), each of area $\mathcal{H}^7_g(C_\ell) \le A_{\max}(k)$, giving
\[
\mathbf{M}_{h_k}\big(\partial \Omega_k^{\mathrm{cyl}}(a) \llcorner (\Sigma^{(k)} \times (0, L))\big) \le p A_{\max}(k) \qquad \forall\, a \in S^p.
\]

Gluing the two equivariant Caccioppoli families along $\Sigma^{(k)}$ via $\widetilde{\Omega}_k(\tilde x) := \widetilde{\Omega}_k^{\mathrm{core}}(\tilde x) \cup \Omega_k^{\mathrm{cyl}}(f(\tilde x)) \in \mathcal{C}(\mathcal{C}_L(U_k))$ ($\tilde x \in \widetilde{X}$) satisfies $\widetilde{\Omega}_k(\sigma(\tilde x)) = \mathcal{C}_L(U_k) \setminus \widetilde{\Omega}_k(\tilde x)$ (since $f(\sigma(\tilde x)) = -f(\tilde x)$) and therefore descends to a map $\kappa_L : X \to \mathcal{Z}_{7,\mathrm{rel}}^0(\mathcal{C}_L(U_k), \partial \mathcal{C}_L(U_k); \mathbb{Z}_2)$. We verify that $\kappa_L \in \mathcal{P}_p(\mathcal{C}_L(U_k))$:
\begin{itemize}
\item \emph{Flat-continuity:} $\tilde x \mapsto \widetilde{\Omega}_k(\tilde x)$ is $L^1$-continuous in $\mathcal{C}(\mathcal{C}_L(U_k))$ because $\widetilde{\Omega}_{\mathrm{amb}}$, $f$, and $a \mapsto \Omega_k^{\mathrm{cyl}}(a)$ are continuous.
\item \emph{No concentration of mass:} For every $y \in \mathcal{C}_L(U_k)$, $r > 0$, and $x = \pi_{\widetilde{X}}(\tilde x) \in X$,
\[
\begin{aligned}
\mathbf{M}_{h_k}\big(\kappa_L(x) \llcorner B_r^{h_k}(y)\big) \le{}& \mathbf{M}_g\big(\Phi(x) \llcorner (B_r^{h_k}(y) \cap \mathrm{int}(U_k))\big) \\
&+ \mathcal{H}^7_{h_k}\big(\partial^* \Omega_k^{\mathrm{cyl}}(f(\tilde x)) \cap (\Sigma^{(k)} \times (0, L)) \cap B_r^{h_k}(y)\big) + \mathcal{H}^7_g\big(\Sigma^{(k)} \cap B_r^{h_k}(y)\big).
\end{aligned}
\]
Whenever $B_r^{h_k}(y) \cap \mathrm{int}(U_k) \neq \emptyset$, picking any $z_0 \in B_r^{h_k}(y) \cap \mathrm{int}(U_k)$, every $z \in B_r^{h_k}(y) \cap \mathrm{int}(U_k)$ satisfies $d_{h_k}(z_0, z) < 2r$; projecting any cylindrical excursion of a minimizing path onto $\Sigma^{(k)}$ only decreases $h_k$-length, so using $\tilde g_k \ge \lambda_k^2 g$ on $U_k$ gives $d_g(z_0, z) < 2\lambda_k^{-1} r$ and hence $B_r^{h_k}(y) \cap \mathrm{int}(U_k) \subset B_{2\lambda_k^{-1} r}^g(z_0)$. Since $\Phi$ has no concentration of mass, the first term vanishes uniformly in $(x, y)$ as $r \downarrow 0$; the second term is at most $p$ times the maximum cross-sectional area in an $h_k$-ball of radius $r$ ($O_k(p r^7) \to 0$ uniformly); and the third term is $O_k(r^7) \to 0$ uniformly.
\item \emph{Detecting cohomology class:} By construction, $\widetilde{\Omega}_k : \widetilde{X} \to \mathcal{C}(\mathcal{C}_L(U_k))$ is a $\mathbb{Z}_2$-equivariant lift of $\kappa_L$ to the universal double cover $\mathcal{C}(\mathcal{C}_L(U_k)) \to \mathcal{Z}_{7,\mathrm{rel}}^0(\mathcal{C}_L(U_k), \partial \mathcal{C}_L(U_k); \mathbb{Z}_2)$, so $\kappa_L^*(\bar\lambda_{\mathrm{rel}}) \in H^1(X; \mathbb{Z}_2)$ classifies the same double cover $\widetilde{X} \to X$ as $\Phi^*(\bar\lambda)$; consequently $\kappa_L^*(\bar\lambda_{\mathrm{rel}}^p) = \Phi^*(\bar\lambda^p) \neq 0 \in H^p(X; \mathbb{Z}_2)$.
\end{itemize}
The gluing mismatch along the seam $\Sigma^{(k)}$ adds at most $\mathcal{H}^7_{\tilde g_k}(\Sigma^{(k)}) = \mathcal{H}^7_g(\Sigma^{(k)})$ to the relative boundary mass, yielding
\[
\omega_p(\mathcal{C}_L(U_k), h_k) \le \sup_{x \in X} \mathbf{M}_{h_k}(\kappa_L(x)) \le p A_{\max}(k) + C_{\mathrm{GG}}\, p^{1/8} + 1 + \mathcal{H}^7_g(\Sigma^{(k)}).
\]
Letting $L \to \infty$ and using Lemma~\ref{lem:Amax-bounds} ($\mathcal{H}^7_g(\Sigma^{(k)}) \le \mathcal{H}^7_g(\partial \widehat{U}) + q\varepsilon_0$) proves the uniform upper bound in~(2) with
\[
\widehat{C}_{\mathrm{unif}} := C_{\mathrm{GG}}(M^8, g) + 1 + \mathcal{H}^7_g(\partial \widehat{U}) + q\varepsilon_0,
\]
which depends only on $(M^8, g, \widehat{U}, \varepsilon_0)$ (and hence solely on $(M^8, g, \widehat{U})$ once $\varepsilon_0 > 0$ is fixed canonically by Proposition~\ref{prop:good-core}(3)) and is completely independent of $k$ and $p$. In particular, $\omega_p(\mathcal{C}(U_k), h_k) < \infty$ for all $k, p \ge 1$.

We now establish~(1) and the lower bound in~(2) directly in dimension~$8$ using only the all-dimension cylindrical $1$-width of Lemma~\ref{lem:cyl-1width} and the all-dimension relative Lusternik--Schnirelmann inequality~\cite[Lemma~2.15 and Corollary~2.13]{LMN18} (without invoking low-dimensional realization in~\cite[Theorem~9]{Son23}). Because $h_k$ is only $C^{0,1}$ across the interior seam $\Sigma^{(k)}$, we first smooth $h_k$ inside an arbitrarily thin interior collar of $\Sigma^{(k)}$ before invoking~\cite{LMN18}: in the signed $\tilde g_k$-arclength collar coordinate $w \in [-\tilde\tau_k, L]$ around $\Sigma^{(k)} = \{w = 0\}$ on any truncated cylinder $\mathcal{C}_L(U_k)$ ($L > 0$, with $w = -r \in [-\tilde\tau_k, 0]$ on $\Phi_k(\Sigma^{(k)} \times [0, \tilde\tau_k]) \subset U_k$ and $w = s \in [0, L]$ on $\Sigma^{(k)} \times [0, L]$), the metric $h_k$ has the form $h_k = g_w \oplus dw^2$, where $g_w := \tilde g_{-w}$ for $w \le 0$ and $g_w := \tilde g_0 = (\tilde g_k)|_{\Sigma^{(k)}}$ for $w \ge 0$ is Lipschitz in $w$ and smooth on each side. Fixing a standard nonnegative mollifier $\rho \in C_c^\infty((-1, 1))$ with $\int \rho = 1$ ($\rho_\eta(w) := \eta^{-1}\rho(w/\eta)$) and a smooth cutoff $\chi \in C_c^\infty((-2, 2))$ with $0 \le \chi \le 1$ and $\chi \equiv 1$ on $[-1, 1]$, for every $0 < \delta < \frac{1}{4}\min(\tilde\tau_k, L)$ we define the smooth Riemannian metric $h_{k,\delta}$ on $\mathcal{C}_L(U_k)$ by setting
\[
g_{w,\delta} := \big(1 - \chi(w/\delta)\big)\, g_w + \chi(w/\delta)\,(\rho_{\delta/2} * g_\cdot)(w), \qquad h_{k,\delta} := g_{w,\delta} \oplus dw^2
\]
on $\{|w| < 2\delta\}$ and $h_{k,\delta} := h_k$ outside $\{|w| < 2\delta\}$. Since $g_{w,\delta} = (\rho_{\delta/2} * g_\cdot)(w)$ is smooth across $w = 0$ on $\{|w| < \delta\}$, both terms in the convex combination are smooth and positive definite on $\{\delta < |w| < 2\delta\}$, and $g_{w,\delta} = g_w$ for $|w| \ge 2\delta$, $h_{k,\delta}$ is a $C^\infty$ Riemannian metric on $\mathcal{C}_L(U_k)$ agreeing identically with $h_k$ outside the interior $2\delta$-collar $\{|w| < 2\delta\} \Subset \mathrm{int}(\mathcal{C}_L(U_k))$ and satisfying $(1 + \bar C_k \delta)^{-2} h_k \le h_{k,\delta} \le (1 + \bar C_k \delta)^2 h_k$ everywhere on $\mathcal{C}_L(U_k)$ for a constant $\bar C_k > 0$ depending only on $(U_k, \tilde g_k)$. Because the identity map is $(1 + \bar C_k\delta)$-bi-Lipschitz between $(\mathcal{C}_L(U_k), h_k)$ and $(\mathcal{C}_L(U_k), h_{k,\delta})$ (preserving $\mathcal{Z}_{7,\mathrm{rel}}^0$, flat-continuity, and no concentration of mass while scaling $7$-dimensional masses by factors in $[(1 + \bar C_k\delta)^{-7}, (1 + \bar C_k\delta)^7]$), every compact smooth subdomain $D \subset \mathcal{C}_L(U_k)$ and every $q \ge 1$ satisfy
\[
(1 + \bar C_k \delta)^{-7}\, \omega_q(D, h_k) \le \omega_q(D, h_{k,\delta}) \le (1 + \bar C_k \delta)^7\, \omega_q(D, h_k), \qquad \text{hence } \lim_{\delta \downarrow 0} \omega_q(D, h_{k,\delta}) = \omega_q(D, h_k).
\]

Let $C_1 \in \pi_0(\Sigma^{(k)})$ achieve $\mathcal{H}^7_g(C_1) = A_{\max}(k)$. Applying domain monotonicity of relative widths~\cite[Lemma~2.15(1)]{LMN18} on the smooth compact Riemannian manifold $(\mathcal{C}_{L_2}(U_k), h_{k,\delta})$ for $0 < L_1 < L_2$ (and $0 < \delta < \frac{1}{4}\min(\tilde\tau_k, L_1)$) gives $\omega_q(\mathcal{C}_{L_1}(U_k), h_{k,\delta}) \le \omega_q(\mathcal{C}_{L_2}(U_k), h_{k,\delta})$, and letting $\delta \downarrow 0$ shows that $L \mapsto \omega_q(\mathcal{C}_L(U_k), h_k)$ is non-decreasing. Similarly, for any $R > 0$ and $0 < \delta < \frac{1}{4}\min(\tilde\tau_k, 1)$, $h_{k,\delta}$ agrees identically with $g|_{C_1} \oplus dt^2$ on the smooth interior subdomain $C_1 \times [1, 1 + R] \Subset \mathrm{int}(\mathcal{C}_{2 + R}(U_k))$ (with unit margin from both the seam $\Sigma^{(k)}$ and $\partial \mathcal{C}_{2 + R}(U_k)$), so~\cite[Lemma~2.15(1)]{LMN18} yields $\omega_1(\mathcal{C}_{2 + R}(U_k), h_{k,\delta}) \ge \omega_1(C_1 \times [0, R], g|_{C_1} \oplus dt^2)$; letting $\delta \downarrow 0$ and then $R \to \infty$ via Lemma~\ref{lem:cyl-1width} gives $\omega_1(\mathcal{C}(U_k), h_k) \ge A_{\max}(k)$. Next, fix $p \ge 1$ and any $\mu > 0$. Since $\omega_p(\mathcal{C}(U_k), h_k) < \infty$ by the upper bound above, choose $L_0 > 0$ so that $\omega_p(\mathcal{C}_{L_0}(U_k), h_k) \ge \omega_p(\mathcal{C}(U_k), h_k) - \mu$, and by Lemma~\ref{lem:cyl-1width} choose $R > 0$ so that $\omega_1(C_1 \times [0, R], g|_{C_1} \oplus dt^2) \ge A_{\max}(k) - \mu$. Inside the extended cylinder $\Omega := \mathcal{C}_{L_0 + 2 + R}(U_k)$, consider the two disjoint smooth subdomains $R_1 := \mathcal{C}_{L_0}(U_k)$ and $R_2 := C_1 \times [L_0 + 1, L_0 + 1 + R]$ (separated by distance~$1$ from each other and from $\partial \Omega = \Sigma^{(k)} \times \{L_0 + 2 + R\}$, so both $\partial R_1$ and $R_2$ lie strictly in $\mathrm{int}(\Omega)$ with unit boundary margin). For any $\delta \in (0, \frac{1}{4}\min(\tilde\tau_k, L_0))$, equip $\Omega$ with the smooth metric $h_{k,\delta}$ (which agrees identically with $h_k$ on $R_2$ and near $\partial R_1 \cup \partial \Omega$). By~\cite[Corollary~2.13]{LMN18} applied on the smooth Riemannian manifold $(\Omega, h_{k,\delta})$, pick an $\mathbf{M}$-continuous $(p+1)$-sweepout $\Phi : X \to \mathcal{Z}_{7,\mathrm{rel}}^0(\Omega, \partial \Omega; \mathbf{M}; \mathbb{Z}_2)$ in $\mathcal{P}_{p+1}(\Omega)$ with $\sup_{x \in X}\mathbf{M}_{h_{k,\delta}}(\Phi(x)) \le \omega_{p+1}(\Omega, h_{k,\delta}) + \mu$. Applying~\cite[Lemma~2.15(2)]{LMN18} on $(\Omega, h_{k,\delta})$ to $R_1 \subset \Omega$ (with $q = p$, $\bar\varepsilon = \mu$) and to $R_2 \subset \Omega$ (with $q = 1$, $\bar\varepsilon = \mu$) provides open neighborhoods $\widetilde{U}_1 \supset \{x \in X : \mathbf{M}_{h_{k,\delta}}(\Phi(x) \llcorner R_1) < \omega_p(R_1, h_{k,\delta}) - \mu\}$ and $\widetilde{U}_2 \supset \{x \in X : \mathbf{M}_{h_{k,\delta}}(\Phi(x) \llcorner R_2) < \omega_1(R_2, h_{k,\delta}) - \mu\}$ on which $(\Phi^*\bar\lambda_{\mathrm{rel}})^p|_{\widetilde{U}_1} = 0$ and $(\Phi^*\bar\lambda_{\mathrm{rel}})|_{\widetilde{U}_2} = 0$. Since $(\Phi^*\bar\lambda_{\mathrm{rel}})^{p+1} \neq 0 \in H^{p+1}(X; \mathbb{Z}_2)$, the cup-product property of relative cohomology forces $X \setminus (\widetilde{U}_1 \cup \widetilde{U}_2) \neq \emptyset$. Picking $x_* \in X \setminus (\widetilde{U}_1 \cup \widetilde{U}_2)$ and using $R_1 \cap R_2 = \emptyset$ yields
\[
\begin{aligned}
\omega_{p+1}(\Omega, h_{k,\delta}) + \mu \ge \mathbf{M}_{h_{k,\delta}}(\Phi(x_*)) &\ge \mathbf{M}_{h_{k,\delta}}(\Phi(x_*) \llcorner R_1) + \mathbf{M}_{h_{k,\delta}}(\Phi(x_*) \llcorner R_2) \\
&\ge \omega_p(R_1, h_{k,\delta}) + \omega_1(R_2, h_{k,\delta}) - 2\mu.
\end{aligned}
\]
Sending $\delta \downarrow 0$ first (using $\omega_q(D, h_{k,\delta}) \to \omega_q(D, h_k)$ for $D \in \{\Omega, R_1, R_2\}$) and $\omega_{p+1}(\Omega, h_k) \le \omega_{p+1}(\mathcal{C}(U_k), h_k)$ yields
\[
\omega_{p+1}(\mathcal{C}(U_k), h_k) + \mu \ge \omega_p(R_1, h_k) + \omega_1(R_2, h_k) - 2\mu \ge \omega_p(\mathcal{C}(U_k), h_k) + A_{\max}(k) - 4\mu.
\]
Letting $\mu \downarrow 0$ proves $\omega_{p+1}(\mathcal{C}(U_k), h_k) - \omega_p(\mathcal{C}(U_k), h_k) \ge A_{\max}(k)$, and induction on $p$ gives $\omega_p(\mathcal{C}(U_k), h_k) \ge p A_{\max}(k)$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:even-mult}\textup{(2)}]
Choose nested open neighborhoods $N_0 \Subset N \Subset N' \Subset \mathrm{int}(\widehat{U})$ of $\Gamma_{i_p}$ (with $\overline{N_0} \subset N$), a regular point $x_0 \in \mathrm{Reg}(\Gamma_{i_p})$, and a small $g$-geodesic ball $B_{r_0}(x_0) \Subset N_0 \setminus \mathrm{Sing}(\Gamma_{i_p})$ (with $r_0 < \frac{1}{4}\min(\mathrm{inj}_g(x_0),\, \operatorname{dist}_g(x_0, \partial N'))$) in which $\Gamma_{i_p} \cap B_{r_0}(x_0)$ is a smooth embedded $7$-disk centered at $x_0$. Fix $I_{2p+1} = 5^{2p+1}$ concentric open $g$-geodesic annuli $A_1, \dots, A_{I_{2p+1}} \Subset B_{r_0}(x_0)$ centered at $x_0$ with $A_j = A_g(x_0, s_j, r_j)$, $0 < s_j < r_j < r_0$, and $s_j > 40 r_{j+1}$ ($1 \le j < I_{2p+1}$); note that every $A_j$ meets $\Gamma_{i_p}$ non-trivially.

By Lemma~\ref{lem:rel-selection}, Theorem~\ref{thm:confined-minmax}(4), and Proposition~\ref{prop:conformal}(1), for all sufficiently large $k$ we have $\overline{N'} \Subset U_k \setminus \gamma_k(\Sigma^{(k)} \times [0, \tau_k))$, and for every fixed such $k$ and all sufficiently small $\varepsilon > 0$ we have $\overline{N'} \Subset \mathrm{int}(U_{k,\varepsilon})$ and $h_{k,\varepsilon} \equiv \tilde g_k \equiv \lambda_k^2 g$ identically on $N'$. Extracting a diagonal sequence $k_n \to \infty$, $\varepsilon_n \downarrow 0$, we keep the selection, almost-minimizing property, and constrained minimization strictly inside the approximating manifold $(U_{k_n, \varepsilon_n}, h_{k_n, \varepsilon_n})$ for $V_{k_n, \varepsilon_n}^{(p)}$, converting masses and varifolds to the fixed metric $g$ only on $N'$ where $h_{k_n, \varepsilon_n} \equiv \lambda_{k_n}^2 g$ is an exact constant homothety: thus $W_n := \lambda_{k_n}^{-7} (V_{k_n, \varepsilon_n}^{(p)} \llcorner N')$ converges as $g$-varifolds on $(N', g)$ to $V_\infty^{(p)} = m_p |\Gamma_{i_p}|_g$ and is $g$-stationary on $N'$. Because $h_{k_n, \varepsilon_n} \equiv \lambda_{k_n}^2 g$ on $N'$, each fixed $g$-geodesic annulus $A_j = A_g(x_0, s_j, r_j) \Subset N_0$ coincides identically as a point set with the $h_{k_n, \varepsilon_n}$-geodesic annulus $A_{h_{k_n, \varepsilon_n}}(x_0, \lambda_{k_n} s_j, \lambda_{k_n} r_j)$ (with identical separation ratios $\lambda_{k_n} s_j > 40 \lambda_{k_n} r_{j+1}$, $4\lambda_{k_n} r_1 + \lambda_{k_n} \eta_0 < \mathrm{inj}_{h_{k_n, \varepsilon_n}}(x_0)$, and $\overline{B_{4\lambda_{k_n} r_1 + \lambda_{k_n}\eta_0}^{h_{k_n, \varepsilon_n}}(x_0)} = \overline{B_{4r_1 + \eta_0}^g(x_0)} \Subset N' \Subset \mathrm{int}(U_{k_n, \varepsilon_n})$ for a small margin $\eta_0 > 0$, using $r_1 < r_0 < \frac{1}{4}\min(\mathrm{inj}_g(x_0), \operatorname{dist}_g(x_0, \partial N'))$ and $h_{k_n, \varepsilon_n} \equiv \lambda_{k_n}^2 g$ on $N'$ together with the first-exit distance comparison of Theorem~\ref{thm:exhaust-limit} Step~2). By Theorem~\ref{thm:confined-minmax}(4) (Property $(2p+1)_{\mathrm{AM}}$ on $U_{k_n, \varepsilon_n}$), for each $n$ the varifold $V_{k_n, \varepsilon_n}^{(p)}$ is almost minimizing in the $\mathcal{F}_{\mathrm{rel}}$-sense within $\mathcal{Z}_{7,\mathrm{rel}}^0(U_{k_n, \varepsilon_n}, \partial U_{k_n, \varepsilon_n}; \mathbb{Z}_2)$ (equipped with $h_{k_n, \varepsilon_n}$) in at least one of the $5^{2p+1}$ annuli $A_1, \dots, A_{I_{2p+1}}$. By the pigeonhole principle, after passing to a subsequence, all $V_{k_n, \varepsilon_n}^{(p)}$ are $\mathcal{F}_{\mathrm{rel}}$-almost minimizing in $(U_{k_n, \varepsilon_n}, h_{k_n, \varepsilon_n})$ in the same fixed annulus $A_{j_0} \Subset B_{r_0}(x_0) \Subset N_0$.

Pick a point $y_0 \in \Gamma_{i_p} \cap A_{j_0}$ and $g$-normal coordinates $(x', x_8)$ centered at $y_0$ in which $\Gamma_{i_p}$ is locally the smooth minimal graph $x_8 = u_0(x')$ ($u_0(0) = 0$, $\nabla u_0(0) = 0$). Choosing $\rho > 0$ sufficiently small that the cylinder $C_\rho := \{|x'| < \rho,\; |x_8| < 2\rho\} \Subset A_{j_0}$ supports a smooth $g$-minimal foliation $D_s := \{x_8 = u_s(x')\}$ ($|x'| < \rho$, $s \in [-\rho, \rho]$, solving the Dirichlet minimal surface equation with boundary data $u_0(x') + s$ on $\partial B'_\rho$ (constructed by normal-coordinate rescaling and the implicit function theorem as in Lemma~\ref{lem:bv-sep}, Step~1), strictly increasing in $s$, with $D_0 = \Gamma_{i_p} \cap C_\rho$ and $|u_s(x') - s| \le \rho/4$), the foliated open region $W_\rho := \bigcup_{|s| < \rho} D_s \subset C_\rho$ is an open neighborhood of $\overline{B_{\rho/2}(y_0)}$; fix the single open $g$-ball $B := B_{\rho/2}(y_0) \Subset W_\rho \subset C_\rho \Subset A_{j_0}$.

For each fixed $n \ge 1$, by Lemma~\ref{lem:rel-selection}(2) in $(U_{k_n, \varepsilon_n}, h_{k_n, \varepsilon_n})$ (cf.~\cite[Definition~3.18]{LZ21}), there exist sequences $\varepsilon_{n, i} \downarrow 0$, $\delta_{n, i} \downarrow 0$, and $\tau_{n, i} \in \mathcal{A}_7(A_{j_0}; \varepsilon_{n, i}, \delta_{n, i}; \mathcal{F}_{\mathrm{rel}})$ in $\mathcal{Z}_{7,\mathrm{rel}}^0(U_{k_n, \varepsilon_n}, \partial U_{k_n, \varepsilon_n}; \mathbb{Z}_2)$ whose global canonical representatives $T_{n, i} = \partial \Omega_{n, i} \llcorner \mathrm{int}(U_{k_n, \varepsilon_n})$ ($\Omega_{n, i} \in \mathcal{C}(U_{k_n, \varepsilon_n})$) satisfy $\mathbf{F}_{U_{k_n, \varepsilon_n}}(|T_{n, i}|_{h_{k_n, \varepsilon_n}}, V_{k_n, \varepsilon_n}^{(p)}) \le \varepsilon_{n, i}$ (and hence on $(N', g)$, $|T_{n, i}|_g \llcorner N' = \lambda_{k_n}^{-7}(|T_{n, i}|_{h_{k_n, \varepsilon_n}} \llcorner N') \rightharpoonup W_n$ as $i \to \infty$). For each $i$, let $\mathcal{C}(\tau_{n, i}, \overline{B}, \delta_{n, i}; \mathcal{F}_{\mathrm{rel}})$ be the Pitts constrained deformation class of all $\sigma \in \mathcal{Z}_{7,\mathrm{rel}}^0(U_{k_n, \varepsilon_n}, \partial U_{k_n, \varepsilon_n}; \mathbb{Z}_2)$ reachable from $\tau_{n, i}$ by a finite sequence $\tau_{n, i} = \sigma_0, \sigma_1, \dots, \sigma_m = \sigma$ in $\mathcal{Z}_{7,\mathrm{rel}}^0$ satisfying $\mathrm{spt}(\sigma_r - \tau_{n, i}) \subset \overline{B}$, $\mathcal{F}_{\mathrm{rel}}(\sigma_r - \sigma_{r-1}) \le \delta_{n, i}$, and $\mathbf{M}_{h_{k_n, \varepsilon_n}}(\sigma_r) \le \mathbf{M}_{h_{k_n, \varepsilon_n}}(\tau_{n, i}) + \delta_{n, i}$ ($1 \le r \le m$, with $\mathcal{F}_{\mathrm{rel}}$ and $\mathbf{M}$ computed in $h_{k_n, \varepsilon_n}$). We construct the constrained minimizer and establish replacement stationarity directly (cf.~\cite[Sections~3.10--3.11]{Pit81} and~\cite[Proposition~3.21, Proposition~5.3, and Remark~5.4]{LZ21}):
\begin{enumerate}
\item[(i)] \emph{Existence and mass control:} Take a mass-minimizing sequence $\{\sigma_q\} \subset \mathcal{C}(\tau_{n, i}, \overline{B}, \delta_{n, i}; \mathcal{F}_{\mathrm{rel}})$. Since $\mathrm{spt}(\sigma_q - \tau_{n, i}) \subset \overline{B}$ and $\mathbf{M}_{h_{k_n, \varepsilon_n}}(\sigma_q) \le \mathbf{M}_{h_{k_n, \varepsilon_n}}(\tau_{n, i}) + \delta_{n, i}$, the relative mod-$2$ BV compactness in $\mathcal{Z}_{7,\mathrm{rel}}^0(U_{k_n, \varepsilon_n}, \partial U_{k_n, \varepsilon_n}; \mathbb{Z}_2)$ proved directly in Lemma~\ref{lem:rel-selection}(a) (uniform relative perimeter control of the Caccioppoli fillings $\Omega_q$ gives $L^1$-compactness along a subsequence $\mathbf{1}_{\Omega_q} \to \mathbf{1}_{\Omega_{n,i}^*}$ with $\mathcal{F}_{\mathrm{rel}}(\sigma_q - [\partial \Omega_{n,i}^*]) \le \operatorname{Vol}_{h_{k_n, \varepsilon_n}}(\Omega_q \triangle \Omega_{n,i}^*) \to 0$; cf.~\cite[Lemma~3.10]{LZ21} in the integral-current setting) yields a subsequence $\sigma_q \xrightarrow{\mathcal{F}_{\mathrm{rel}}} \tau_{n, i}^* := [\partial \Omega_{n,i}^*] \in \mathcal{Z}_{7,\mathrm{rel}}^0(U_{k_n, \varepsilon_n}, \partial U_{k_n, \varepsilon_n}; \mathbb{Z}_2)$ with $\mathrm{spt}(\tau_{n, i}^* - \tau_{n, i}) \subset \overline{B}$ and $\mathbf{M}_{h_{k_n, \varepsilon_n}}(\tau_{n, i}^*) \le \inf_{\mathcal{C}} \mathbf{M}_{h_{k_n, \varepsilon_n}} \le \mathbf{M}_{h_{k_n, \varepsilon_n}}(\tau_{n, i})$. Choosing $q$ large enough that $\mathcal{F}_{\mathrm{rel}}(\tau_{n, i}^* - \sigma_q) \le \delta_{n, i}$ and appending the single step $\sigma_q \to \tau_{n, i}^*$ to the admissible chain from $\tau_{n, i}$ to $\sigma_q$ places $\tau_{n, i}^* \in \mathcal{C}(\tau_{n, i}, \overline{B}, \delta_{n, i}; \mathcal{F}_{\mathrm{rel}})$. Since $\tau_{n, i} \in \mathcal{A}_7(A_{j_0}; \varepsilon_{n, i}, \delta_{n, i}; \mathcal{F}_{\mathrm{rel}})$ and $\overline{B} \Subset A_{j_0}$, we obtain $\mathbf{M}_{h_{k_n, \varepsilon_n}}(\tau_{n, i}) - \varepsilon_{n, i} \le \mathbf{M}_{h_{k_n, \varepsilon_n}}(\tau_{n, i}^*) \le \mathbf{M}_{h_{k_n, \varepsilon_n}}(\tau_{n, i})$, and concatenating any $\delta_{n, i}$-$\mathcal{F}_{\mathrm{rel}}$-fine deformation of $\tau_{n, i}^*$ in $A_{j_0}$ (with mass $\le \mathbf{M}_{h_{k_n, \varepsilon_n}}(\tau_{n, i}^*) + \delta_{n, i} \le \mathbf{M}_{h_{k_n, \varepsilon_n}}(\tau_{n, i}) + \delta_{n, i}$) onto the chain from $\tau_{n, i}$ to $\tau_{n, i}^*$ shows $\tau_{n, i}^* \in \mathcal{A}_7(A_{j_0}; \varepsilon_{n, i}, \delta_{n, i}; \mathcal{F}_{\mathrm{rel}})$.
\item[(ii)] \emph{Replacement stationarity across $\partial B$ in $A_{j_0}$:} Let $T_{n, i}^* = \partial \Omega_{n, i}^* \llcorner \mathrm{int}(U_{k_n, \varepsilon_n}) \in \tau_{n, i}^*$ ($\Omega_{n, i}^* \in \mathcal{C}(U_{k_n, \varepsilon_n})$) be the canonical representative. Since every perturbation is supported in $\overline{B} \Subset A_{j_0} \Subset N_0$, $T_{n, i}^* \llcorner N' = \partial(\Omega_{n, i}^* \cap N') \llcorner N'$ agrees identically with $T_{n, i} \llcorner N'$ on $N' \setminus \overline{B}$, and its restriction $T_{n, i}^* \llcorner N = \partial(\Omega_{n, i}^* \cap N) \llcorner N$ is a global mod-$2$ boundary in the open manifold $N$ agreeing with $T_{n, i} \llcorner N$ on $N \setminus \overline{B}$. Passing to a subsequence as $i \to \infty$ (with $n$ fixed) yields a limit varifold $\widehat{V}_n^* := \lim_{i \to \infty} |T_{n, i}^*|_{h_{k_n, \varepsilon_n}}$ on $U_{k_n, \varepsilon_n}$, whose rescaled restriction $V_n^* := \lambda_{k_n}^{-7} (\widehat{V}_n^* \llcorner N') = \lim_{i \to \infty} (|T_{n, i}^*|_g \llcorner N')$ agrees with $W_n$ on $N' \setminus \overline{B}$ and satisfies $\|V_n^*\|_g(N') = \|W_n\|_g(N')$. To see that $V_n^*$ is $g$-stationary throughout $A_{j_0}$ (including across $\partial B$), suppose to the contrary that $\delta_{h_{k_n, \varepsilon_n}} \widehat{V}_n^*(X) = \lambda_{k_n}^7 \delta_g V_n^*(X) < 0$ for some $X \in C_c^\infty(A_{j_0}; TA_{j_0})$. Let $\{\psi_t\}_{t \in [0, t_0]}$ be the smooth $1$-parameter diffeomorphism group generated by $X$ (fixed outside $\mathrm{supp}(X) \Subset A_{j_0}$). By continuity of first variation in the varifold topology, there exist fixed $t_1 \in (0, t_0]$ and $\alpha > 0$ such that $\|(\psi_t)_\# |T_{n, i}^*|_{h_{k_n, \varepsilon_n}}\|_{h_{k_n, \varepsilon_n}} \le \mathbf{M}_{h_{k_n, \varepsilon_n}}(\tau_{n, i}^*) - \alpha t$ for all $t \in [0, t_1]$ and all sufficiently large $i$. Picking $i$ large enough that $\varepsilon_{n, i} < \alpha t_1$ and discretizing $t \mapsto [(\psi_t)_\# T_{n, i}^*] \in \mathcal{Z}_{7,\mathrm{rel}}^0$ along a fine partition $0 = s_0 < s_1 < \dots < s_L = t_1$ (via the Federer--Fleming homotopy formula on $\partial \Omega_{n, i}^*$ so each step has $\mathcal{F}_{\mathrm{rel}}$-norm $\le \delta_{n, i}$ and non-increasing mass) lowers mass by at least $\alpha t_1 > \varepsilon_{n, i}$ within $A_{j_0}$, contradicting $\tau_{n, i}^* \in \mathcal{A}_7(A_{j_0}; \varepsilon_{n, i}, \delta_{n, i}; \mathcal{F}_{\mathrm{rel}})$. Thus $V_n^*$ is $g$-stationary in $A_{j_0}$, and since $V_n^* = W_n$ on $N' \setminus \overline{B}$ (where $W_n$ is $g$-stationary), $V_n^*$ is $g$-stationary on all of $N'$.
\end{enumerate}
Since there are only countably many Radon measures $\{V_n^*\}_{n \ge 1}$ on $N'$, shrinking $N_0 \Subset N$ slightly if necessary ensures $\|V_n^*\|_g(\partial N_0) = 0$ for every $n \ge 1$ (while keeping $\Gamma_{i_p} \cup \overline{A_{j_0}} \Subset N_0$). Choosing one sufficiently large index $i = i(n)$ for each $n$ and setting $\delta_n' := \lambda_{k_n}^{-8} \delta_{n, i(n)} > 0$, $\Omega_n^* := \Omega_{n, i(n)}^* \cap N_0 \in \mathbf{I}_{8,\mathrm{loc}}(N_0; \mathbb{Z}_2)$ (with $\mathbf{M}_g(\Omega_n^*) \le \operatorname{Vol}_g(N_0)$), and $T_n^* := T_{n, i(n)}^* \llcorner N_0 = \partial_{N_0} \Omega_n^*$, we obtain global mod-$2$ boundaries $T_n^* = \partial_{N_0} \Omega_n^*$ in the open manifold $N_0$ (excluding the artificial boundary $\partial N_0$) with $\mathbf{F}_{N_0}(|T_n^*|_g, V_n^* \llcorner N_0) < \frac{1}{n}$. Moreover, for any $x \in B$ and any small geodesic normal coordinate ball $B' = B_r(x) \Subset B$ around $x$ with $r < \mathrm{inj}_g(x)$ and $\operatorname{Vol}_g(B') < \delta_n'$, every mod-$2$ cycle $S$ in the open manifold $N_0$ with $\mathrm{spt}(S - T_n^*) \Subset B'$ (compactly contained in $B'$) and $\mathbf{M}_g(S) \le \mathbf{M}_g(T_n^*)$ satisfies $S - T_n^* = \partial Q$ for an $8$-chain $Q \in \mathbf{I}_8(B'; \mathbb{Z}_2)$ with $\mathbf{M}_g(Q) \le \operatorname{Vol}_g(B') < \delta_n'$; extending $S$ by $T_{n, i(n)}^*$ outside $N_0$ yields a class $\tilde\sigma \in \mathcal{Z}_{7,\mathrm{rel}}^0(U_{k_n, \varepsilon_n}, \partial U_{k_n, \varepsilon_n}; \mathbb{Z}_2)$ with $\mathcal{F}_{\mathrm{rel}}(\tilde\sigma - \tau_{n, i(n)}^*) \le \lambda_{k_n}^8 \mathbf{M}_g(Q) < \delta_{n, i(n)}$ and $\mathbf{M}_{h_{k_n, \varepsilon_n}}(\tilde\sigma) \le \mathbf{M}_{h_{k_n, \varepsilon_n}}(\tau_{n, i(n)}^*)$, so appending the single step $\tau_{n, i(n)}^* \to \tilde\sigma$ to the admissible $\delta_{n, i(n)}$-$\mathcal{F}_{\mathrm{rel}}$-fine chain from $\tau_{n, i(n)}$ to $\tau_{n, i(n)}^*$ keeps $\tilde\sigma$ inside $\mathcal{C}(\tau_{n, i(n)}, \overline{B}, \delta_{n, i(n)}; \mathcal{F}_{\mathrm{rel}})$. Therefore $T_n^*$ is locally $g$-mass-minimizing in the open ball $B$, whence $|T_n^*|_g$ is $g$-stationary in $B$ (testing the linear first variation against any compactly supported vector field via a finite partition of unity subordinate to balls $B' \Subset B$ of volume $< \delta_n'$) and $\partial T_n^* = 0$ in the open set $B$.

Passing to a subsequence as $n \to \infty$, $V_n^* \rightharpoonup V_\infty^*$ on $N_0$, where $V_\infty^*$ is a $g$-stationary $7$-varifold on $N_0$ agreeing with $m_p |\Gamma_{i_p}|_g$ on $N_0 \setminus \overline{B}$ (and hence on $W_\rho \setminus \overline{B}$). Let $s_{\max} := \max\{s \in [-\rho, \rho] : \mathrm{spt}\|V_\infty^*\| \cap \overline{B} \cap D_s \neq \emptyset\}$ (nonempty since $\Gamma_{i_p} \cap \partial B \subset \mathrm{spt}\|V_\infty^*\| \cap \overline{B} \cap D_0$, and $s_{\max} < \rho$ since $\overline{B} \Subset W_\rho$). If $s_{\max} > 0$, then $V_\infty^*$ is $g$-stationary in $W_\rho$, lies in $\{x_8 \le u_{s_{\max}}(x')\}$ on $W_\rho$, and touches the minimal leaf $D_{s_{\max}}$ at an interior point of $W_\rho$; by White's strong maximum principle for stationary varifolds~\cite[Theorem~4(1)]{Whi10}, $D_{s_{\max}} \subset \mathrm{spt}\|V_\infty^*\|$, contradicting $\mathrm{spt}\|V_\infty^*\| \cap (W_\rho \setminus \overline{B}) \subset D_0$. Symmetrically $s_{\min} < 0$ is impossible, so $\mathrm{spt}\|V_\infty^*\| \cap W_\rho \subset D_0 = \Gamma_{i_p} \cap W_\rho$. By the Constancy Theorem for stationary varifolds~\cite[Theorem~41.1]{Sim83} on the connected smooth disk $\Gamma_{i_p} \cap W_\rho$, $V_\infty^* = m_p |\Gamma_{i_p}|_g$ on all of $N_0$.

Consequently $|T_n^*|_g \rightharpoonup m_p |\Gamma_{i_p}|_g$ on $N_0$. By local Federer--Fleming compactness for $\mathbf{I}_{8,\mathrm{loc}}(N_0; \mathbb{Z}_2)$ in the open manifold $N_0$, passing to a subsequence $\Omega_n^* \xrightarrow{\mathcal{F}_{\mathrm{loc}}} \Omega_\infty \in \mathbf{I}_{8,\mathrm{loc}}(N_0; \mathbb{Z}_2)$ and $T_n^* = \partial_{N_0} \Omega_n^* \xrightarrow{\mathcal{F}_{\mathrm{loc}}} T_\infty = \partial_{N_0} \Omega_\infty$ in the open manifold $N_0$. Since $\mathrm{spt}(T_\infty) \subset \Gamma_{i_p}$, $\mathcal{H}^7_g(\mathrm{Sing}(\Gamma_{i_p})) = 0$, and $\mathrm{Reg}(\Gamma_{i_p})$ is connected, the Constancy Theorem gives $T_\infty = m' [[\Gamma_{i_p}]]$ in $N_0$ for a single $m' \in \{0, 1\}$. Fix a smaller concentric open ball $B_0 := B_{\rho/4}(y_0) \Subset B = B_{\rho/2}(y_0) \Subset N_0 \Subset \mathrm{int}(\widehat{U})$, let $\iota : (M^8, g) \hookrightarrow \mathbb{R}^N$ be a fixed smooth Nash isometric embedding (with uniform second fundamental form bound $K_{\mathrm{emb}}$), and identify $B$ isometrically with the open subset $\pi(B) \subset (M^8, g)$ via Lemma~\ref{lem:collar-ext}(3). Choose an open Euclidean neighborhood $\mathcal{O} \subset \mathbb{R}^N$ of the compact set $\overline{\iota(\pi(B_0))}$ such that $\mathcal{O} \cap \iota(M^8) \Subset \iota(\pi(B))$ (in particular, $\mathcal{O}$ is strictly disjoint from $\iota(\pi(\partial B))$). Inside the open Euclidean domain $\mathcal{O}$ (with no extension by zero across $\partial B$), the pushed-forward mod-$2$ flat chains $\widetilde{T}_n := (\iota \circ \pi)_\# T_n^* \llcorner \mathcal{O}$ have $\partial \widetilde{T}_n = 0$ in $\mathcal{O}$ and associated integral $7$-varifolds $|\widetilde{T}_n|$ that are $g$-stationary on $\mathcal{O} \cap \iota(M^8)$ (hence have uniformly bounded Euclidean first variation $|\vec{H}_{\mathbb{R}^N}| \le 7 K_{\mathrm{emb}}$ in $\mathcal{O}$, tested against $X \in C_c^\infty(\mathcal{O}; \mathbb{R}^N)$ with no artificial boundary term), converging as varifolds in $\mathcal{O}$ to $m_p |\iota(\pi(\Gamma_{i_p})) \cap \mathcal{O}|$ and in local flat norm in $\mathcal{O}$ to $(\iota \circ \pi)_\# T_\infty \llcorner \mathcal{O}$. Applying White's local flat-chain convergence theorem~\cite[Theorem~1.1]{Whi09} on the open domain $\mathcal{O}$ yields $(\iota \circ \pi)_\# T_\infty \llcorner \mathcal{O} = [m_p \bmod 2]\,[[\iota(\pi(\Gamma_{i_p})) \cap \mathcal{O}]]$, hence $T_\infty \llcorner B_0 = [m_p \bmod 2]\,[[\Gamma_{i_p} \cap B_0]]$, forcing $m' \equiv m_p \pmod 2$.

Suppose for contradiction that $\Gamma_{i_p}$ is one-sided and $m_p$ is odd, so $m' = 1$ and $[[\Gamma_{i_p}]] = \partial_{N_0} \Omega_\infty$ in the open manifold $N_0$. Restricting to the open smooth manifold $N_0 \setminus \Gamma_{i_p}$, we have $\partial \Omega_\infty = 0$ on $N_0 \setminus \Gamma_{i_p}$, so by the Constancy Theorem the indicator function $\chi_{\Omega_\infty} \in \{0, 1\}$ is locally constant on $N_0 \setminus \Gamma_{i_p}$. Because $\partial_{N_0} \Omega_\infty = [[\mathrm{Reg}(\Gamma_{i_p})]]$ on $N_0 \setminus \mathrm{Sing}(\Gamma_{i_p})$, at every $x \in \mathrm{Reg}(\Gamma_{i_p})$ the function $\chi_{\Omega_\infty}$ takes value $0$ on one local side of $\mathrm{Reg}(\Gamma_{i_p})$ and value $1$ on the other. Choosing $\nu(x)$ to be the unique unit normal pointing from $\{\chi_{\Omega_\infty} = 0\}$ into $\{\chi_{\Omega_\infty} = 1\}$ defines a global smooth unit normal field on $\mathrm{Reg}(\Gamma_{i_p})$, contradicting that $\Gamma_{i_p}$ is one-sided. Hence $m_p$ must be even.
\end{proof}

\end{document}